\documentclass[11pt]{article}
\usepackage[a4paper,left=23mm,right=23mm,top=24mm,bottom=22mm,headheight=16pt,headsep=13pt,footskip=27pt]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,textcomp}
\usepackage[scaled=.98]{XCharter}
\usepackage[english]{babel}
\usepackage{amsmath,amssymb,etoolbox,newunicodechar,needspace,array,longtable,booktabs,multirow,graphicx,xcolor,tikz}
\usepackage[xcharter,scaled=.98]{newtxmath}
\usepackage[protrusion=true,expansion=false]{microtype}
\usepackage{multicol}
\usepackage{paracol}
\usepackage[unicode,colorlinks=true,bookmarksopen=true,bookmarksopenlevel=0,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage{bookmark}
\usepackage[user,abspage]{zref}
\input{glyphtounicode}\pdfgentounicode=1
\usepackage{devasource}
\input{style}
\makeatletter
\Bothfalse\newif\ifWithSa\newif\ifSan
\renewcommand{\ENset}{\normalfont\fontsize{11.4}{16.4}\selectfont\parindent=0pt\parskip=0pt\tolerance=900\emergencystretch=1.8em\relax}
\renewcommand{\SAset}{\normalfont\fontsize{12}{18.8}\selectfont\parindent=0pt\parskip=0pt\tolerance=3000\emergencystretch=1.6em\hyphenpenalty=20\exhyphenpenalty=5000\spaceskip=.31em plus .2em minus .09em\relax}
\newcommand{\WideText}{\newgeometry{left=27mm,right=27mm,top=25mm,bottom=25mm,headheight=16pt,headsep=14pt,footskip=28pt}}
\renewcommand{\RowC}[2]{\ifSan#2\else#1\fi\vskip\RowGap}
\newcommand{\InBar}[1]{\vskip 6pt{\color{Ochre}\Barred{#1}}\vskip 13pt}
\newcommand{\VerseSa}[3]{{\SAset\fontsize{#1}{#2}\selectfont\color{Ink}\raggedright\hyphenpenalty=5000\interlinepenalty=10000\noindent\strut#3\strut\par}}
\renewcommand{\VerseA}[2]{\needspace{6\baselineskip}\ifSan\InBar{\VerseSa{13.6}{21}{#2}}\else\InBar{{\let\PrSa\@gobbletwo\VerseSa{13.4}{20.6}{#2}}\nobreak\vskip 4pt{\ENset\fontsize{13}{18}\selectfont\color{Ink}\interlinepenalty=10000\noindent\strut#1\strut\par}}\fi}

\renewcommand{\HeadGap}[2]{\vskip #1pt\needspace{#2\baselineskip}}
\renewcommand{\HeadB}[6]{\par\clearpage\ifSan\Drop{s-#1}{1}{#2}\SAhead{\fontsize{21}{31}\selectfont\color{Ink}#5}\SAhead{\fontsize{12.6}{19}\selectfont#6}\else\Drop{#1}{0}{#2}\ENhead{\fontsize{21}{26}\selectfont\color{Ink}#3}\vskip 3pt\ENhead{\itshape#4}\fi\vskip 6pt\Rule\vskip 12pt}
\renewcommand{\HeadC}[6]{\HeadGap{20}{10}\ifSan\SAhead{\Drop{s-#1}{2}{#2}{\fontsize{11}{15}\selectfont\color{Ochre}#5}\\\fontsize{15}{22}\selectfont\color{Ink}#6}\else\ENhead{\Drop{#1}{1}{#2}{\sffamily\fontsize{9.4}{12}\selectfont\color{Ochre}#3}\\*[1pt]\fontsize{14}{18}\selectfont\bfseries\color{Ink}#4}\fi\nobreak\vskip\RowGap}
\renewcommand{\HeadD}[1]{\ifSan\else\HeadGap{8}{6}\ENhead{\itshape\color{Sea}#1}\nobreak\vskip\RowGap\fi}
\newcommand{\Beside}[1]{\vadjust{\vbox to 0pt{\vss\hbox to\hsize{#1}\kern\dp\strutbox}}}

\renewcommand{\PrSa}[2]{\leavevmode\AtKey{sa#1}\Beside{\llap{\normalfont\fontsize{9}{10}\selectfont\hyperlink{en#1}{\color{Ochre}\SN{#2}}\hskip 3mm\hskip\PrOut}\hfil}}
\newcommand{\Label}[2]{\hyperlink{#1}{\color{Faint}#2}}
\newcommand{\Mk}[5]{\leavevmode\AtKey{#1}\Beside{\hfil\rlap{\hskip 3.5mm\normalfont\sffamily\fontsize{7.4}{9}\selectfont\ifnum#2>0 \Label{nt#2}{\ifnum#2=#3 note #2\else notes #2--#3\fi}\ifnum#4>0 \enspace\fi\fi\ifnum#4>0 \Label{ft#4}{\ifnum#4=#5 formula #4\else formulas #4--#5\fi}\fi}}}
\newcommand{\NtHead}[3]{\par\addvspace{14pt}\needspace{6\baselineskip}\ENhead{{\sffamily\fontsize{9.4}{12}\selectfont\Go{#1}{#2}}\enspace\bfseries\color{Ink}#3}\nobreak\vskip 5pt}
\newcommand{\AtNum}[2]{\noindent\llap{\AtKey{#1}\normalfont\sffamily\scriptsize\color{Ochre}#2\hskip 3mm}}
\newcommand{\OnPage}[1]{\unskip\nobreak\hskip .5em plus .1em{\sffamily\fontsize{8}{10}\selectfont\hyperlink{#1}{\color{Faint}p.\,\PageFor{#1}}}}
\newcommand{\Nt}[4]{\par{\ENset\fontsize{10.4}{14.4}\selectfont\AtNum{nt#1}{#1}\ifx\relax#3\relax\else{\bfseries\color{Ink}#3}\hskip .5em plus .3em\relax\fi\emergencystretch=4em\relax#4\OnPage{#2}\par}\vskip 4pt}

\renewcommand{\RdP}[1]{\par\noindent\llap{\hbox to 6mm{\normalfont\sffamily\scriptsize\color{Ochre}#1\hss}}}

\makeatother
\input{own}\newunicodechar{ā}{\Uni{0101}{\={a}}}
\newunicodechar{ū}{\Uni{016B}{\={u}}}
\newunicodechar{ō}{\Uni{014D}{\={o}}}
\newunicodechar{Ā}{\Uni{0100}{\={A}}}
\newunicodechar{Ū}{\Uni{016A}{\={U}}}
\newunicodechar{ī}{\Uni{012B}{\=\i}}
\newunicodechar{ḥ}{\Uni{1E25}{\DotB{h}}}
\newunicodechar{ṣ}{\Uni{1E63}{\DotB{s}}}
\newunicodechar{ṭ}{\Uni{1E6D}{\DotB{t}}}
\newunicodechar{ḍ}{\Uni{1E0D}{\DotB{d}}}
\newunicodechar{ṇ}{\Uni{1E47}{\DotB{n}}}
\newunicodechar{ṛ}{\Uni{1E5B}{\DotB{r}}}
\newunicodechar{ṅ}{\Uni{1E45}{\.{n}}}
\newunicodechar{′}{\Uni{2032}{\ensuremath{'}}}
\newunicodechar{″}{\Uni{2033}{\ensuremath{''}}}
\newunicodechar{°}{\Uni{00B0}{\textdegree}}
\newunicodechar{−}{\Uni{2212}{\ensuremath{-}}}
\newunicodechar{×}{\Uni{00D7}{\ensuremath{\times}}}
\newunicodechar{²}{\Uni{00B2}{\textsuperscript{2}}}
\newunicodechar{Ṛ}{\Uni{1E5A}{\DotB{R}}}
\newunicodechar{ḷ}{\Uni{1E37}{\DotB{l}}}
\newunicodechar{ṃ}{\Uni{1E43}{\DotB{m}}}
\newunicodechar{π}{\Uni{03C0}{\ensuremath{\pi}}}
\newunicodechar{Ṅ}{\Uni{1E44}{\.N}}
\newunicodechar{ñ}{\Uni{00F1}{\~n}}
\newunicodechar{ś}{\Uni{015B}{\'s}}
\newunicodechar{Ś}{\Uni{015A}{\'S}}
\newunicodechar{ }{~}
\input{sa-glyphs}\AddChapter{about}{About this book}{}
\AddChapter{contents}{Contents}{}
\AddChapter{gitika}{The Ten Gītis}{गीतिकापादः}
\AddChapter{s0}{The Ten Gītis, verse 1}{}
\AddChapter{s1}{The Ten Gītis, verse 2}{}
\AddChapter{s2}{The Ten Gītis, verse 3}{}
\AddChapter{s3}{The Ten Gītis, verse 4}{}
\AddChapter{s4}{The Ten Gītis, verse 5}{}
\AddChapter{s5}{The Ten Gītis, verse 6}{}
\AddChapter{s6}{The Ten Gītis, verse 7}{}
\AddChapter{s7}{The Ten Gītis, verse 8}{}
\AddChapter{s8}{The Ten Gītis, verse 9}{}
\AddChapter{s9}{The Ten Gītis, verse 10}{}
\AddChapter{s10}{The Ten Gītis, verse 11}{}
\AddChapter{s11}{The Ten Gītis, verse 12}{}
\AddChapter{s12}{The Ten Gītis, verse 13}{}
\AddChapter{ganita}{Mathematics}{गणितपादः}
\AddChapter{s13}{Mathematics, verse 1}{}
\AddChapter{s14}{Mathematics, verse 2}{}
\AddChapter{s15}{Mathematics, verse 3}{}
\AddChapter{s16}{Mathematics, verse 4}{}
\AddChapter{s17}{Mathematics, verse 5}{}
\AddChapter{s18}{Mathematics, verse 6}{}
\AddChapter{s19}{Mathematics, verse 7}{}
\AddChapter{s20}{Mathematics, verse 8}{}
\AddChapter{s21}{Mathematics, verse 9}{}
\AddChapter{s22}{Mathematics, verse 10}{}
\AddChapter{s23}{Mathematics, verse 11}{}
\AddChapter{s24}{Mathematics, verse 12}{}
\AddChapter{s25}{Mathematics, verse 13}{}
\AddChapter{s26}{Mathematics, verse 14}{}
\AddChapter{s27}{Mathematics, verse 15}{}
\AddChapter{s28}{Mathematics, verse 16}{}
\AddChapter{s29}{Mathematics, verse 17}{}
\AddChapter{s30}{Mathematics, verse 18}{}
\AddChapter{s31}{Mathematics, verse 19}{}
\AddChapter{s32}{Mathematics, verse 20}{}
\AddChapter{s33}{Mathematics, verse 21}{}
\AddChapter{s34}{Mathematics, verse 22}{}
\AddChapter{s35}{Mathematics, verse 23}{}
\AddChapter{s36}{Mathematics, verse 24}{}
\AddChapter{s37}{Mathematics, verse 25}{}
\AddChapter{s38}{Mathematics, verses 26 and 27}{}
\AddChapter{s39}{Mathematics, verse 28}{}
\AddChapter{s40}{Mathematics, verse 29}{}
\AddChapter{s41}{Mathematics, verse 30}{}
\AddChapter{s42}{Mathematics, verse 31}{}
\AddChapter{s43}{Mathematics, verses 32 and 33}{}
\AddChapter{kala}{The Reckoning of Time}{कालक्रियापादः}
\AddChapter{s44}{The Reckoning of Time, verse 1}{}
\AddChapter{s45}{The Reckoning of Time, verse 2}{}
\AddChapter{s46}{The Reckoning of Time, verse 3}{}
\AddChapter{s47}{The Reckoning of Time, verse 4}{}
\AddChapter{s48}{The Reckoning of Time, verse 5}{}
\AddChapter{s49}{The Reckoning of Time, verse 6}{}
\AddChapter{s50}{The Reckoning of Time, verse 7}{}
\AddChapter{s51}{The Reckoning of Time, verse 8}{}
\AddChapter{s52}{The Reckoning of Time, verse 9}{}
\AddChapter{s53}{The Reckoning of Time, verse 10}{}
\AddChapter{s54}{The Reckoning of Time, verse 11}{}
\AddChapter{s55}{The Reckoning of Time, verse 12}{}
\AddChapter{s56}{The Reckoning of Time, verse 13}{}
\AddChapter{s57}{The Reckoning of Time, verse 14}{}
\AddChapter{s58}{The Reckoning of Time, verse 15}{}
\AddChapter{s59}{The Reckoning of Time, verse 16}{}
\AddChapter{s60}{The Reckoning of Time, verse 17}{}
\AddChapter{s61}{The Reckoning of Time, verse 18}{}
\AddChapter{s62}{The Reckoning of Time, verse 19}{}
\AddChapter{s63}{The Reckoning of Time, verse 20}{}
\AddChapter{s64}{The Reckoning of Time, verse 21}{}
\AddChapter{s65}{The Reckoning of Time, verse 22}{}
\AddChapter{s66}{The Reckoning of Time, verse 23}{}
\AddChapter{s67}{The Reckoning of Time, verse 24}{}
\AddChapter{s68}{The Reckoning of Time, verse 25}{}
\AddChapter{gola}{The Sphere}{गोलपादः}
\AddChapter{s69}{The Sphere, verse 1}{}
\AddChapter{s70}{The Sphere, verse 2}{}
\AddChapter{s71}{The Sphere, verse 3}{}
\AddChapter{s72}{The Sphere, verse 4}{}
\AddChapter{s73}{The Sphere, verse 5}{}
\AddChapter{s74}{The Sphere, verse 6}{}
\AddChapter{s75}{The Sphere, verse 7}{}
\AddChapter{s76}{The Sphere, verse 8}{}
\AddChapter{s77}{The Sphere, verse 9}{}
\AddChapter{s78}{The Sphere, verse 10}{}
\AddChapter{s79}{The Sphere, verse 11}{}
\AddChapter{s80}{The Sphere, verse 12}{}
\AddChapter{s81}{The Sphere, verse 13}{}
\AddChapter{s82}{The Sphere, verse 14}{}
\AddChapter{s83}{The Sphere, verse 15}{}
\AddChapter{s84}{The Sphere, verse 16}{}
\AddChapter{s85}{The Sphere, verse 17}{}
\AddChapter{s86}{The Sphere, verse 18}{}
\AddChapter{s87}{The Sphere, verse 19}{}
\AddChapter{s88}{The Sphere, verse 20}{}
\AddChapter{s89}{The Sphere, verse 21}{}
\AddChapter{s90}{The Sphere, verse 22}{}
\AddChapter{s91}{The Sphere, verse 23}{}
\AddChapter{s92}{The Sphere, verse 24}{}
\AddChapter{s93}{The Sphere, verse 25}{}
\AddChapter{s94}{The Sphere, verse 26}{}
\AddChapter{s95}{The Sphere, verse 27}{}
\AddChapter{s96}{The Sphere, verse 28}{}
\AddChapter{s97}{The Sphere, verse 29}{}
\AddChapter{s98}{The Sphere, verse 30}{}
\AddChapter{s99}{The Sphere, verse 31}{}
\AddChapter{s100}{The Sphere, verse 32}{}
\AddChapter{s101}{The Sphere, verse 33}{}
\AddChapter{s102}{The Sphere, verse 34}{}
\AddChapter{s103}{The Sphere, verse 35}{}
\AddChapter{s104}{The Sphere, verse 36}{}
\AddChapter{s105}{The Sphere, verse 37}{}
\AddChapter{s106}{The Sphere, verse 38}{}
\AddChapter{s107}{The Sphere, verse 39}{}
\AddChapter{s108}{The Sphere, verse 40}{}
\AddChapter{s109}{The Sphere, verse 41}{}
\AddChapter{s110}{The Sphere, verse 42}{}
\AddChapter{s111}{The Sphere, verse 43}{}
\AddChapter{s112}{The Sphere, verse 44}{}
\AddChapter{s113}{The Sphere, verse 45}{}
\AddChapter{s114}{The Sphere, verse 46}{}
\AddChapter{s115}{The Sphere, verse 47}{}
\AddChapter{s116}{The Sphere, verse 48}{}
\AddChapter{s117}{The Sphere, verse 49}{}
\AddChapter{s118}{The Sphere, verse 50}{}
\AddChapter{notes}{Notes}{}
\AddChapter{words}{Glossary}{}
\AddChapter{original}{The Sanskrit text}{}
\AddChapter{o-gitika}{The Ten Gītis (Sanskrit)}{}
\AddChapter{o-ganita}{Mathematics (Sanskrit)}{}
\AddChapter{o-kala}{The Reckoning of Time (Sanskrit)}{}
\AddChapter{o-gola}{The Sphere (Sanskrit)}{}
\AddChapter{readings}{Readings}{}
\AddChapter{earlier}{Who worked on this text before}{}
\AddChapter{made}{How the English was made}{}
\AddChapter{edition}{Text, sources, and credits}{}

\renewcommand{\ENtitle}{Bhāskara on the \emph{Āryabhaṭīya}}
\begin{document}
\pagestyle{nila}
\WideText\thispagestyle{empty}\AtKey{cover}\bookmark[dest=cover,level=0]{Bhaskara, Commentary on the Aryabhatiya}
\ENhead{\Series{SANSKRIT AND ENGLISH}}\vskip 8mm\SAhead{\fontsize{26}{39}\selectfont\color{Ink}आर्यभटीयभाष्यम्}\SAhead{\fontsize{13.4}{21}\selectfont\color{Ink}भास्करस्य कृतिः, अन्ते सोमेश्वरस्य}\vskip 5mm\ENhead{\fontsize{24}{29}\selectfont\color{Ink}Bhāskara}\vskip 3pt\ENhead{\fontsize{18}{23}\selectfont\color{Ink}Commentary on the \emph{Āryabhaṭīya}, 629}\vskip 4pt\ENhead{\fontsize{12.4}{16.4}\selectfont\color{Ink}The oldest explanation of Āryabhaṭa’s mathematics and astronomy that has come down to us}\vskip 5mm\Rule\vskip 5mm
{\ENset\fontsize{11.2}{15.8}\selectfont\noindent In the year 499 Āryabhaṭa put the mathematics and the astronomy of his time into 121 verses, so short that hardly one of them can be used without a teacher. In 629 Bhāskara became that teacher. He takes every verse apart word by word, lets somebody object, answers, and then calculates: with a hawk and a mouse, a lotus flower in the wind, merchants and their saffron, and planets that have to come back to the same place on a given day of the week. He shows that the circumference of a circle is not the root of ten, reads the Sines from a drawing, finds whole numbers from their remainders, and asks why the Earth does not fall. The whole commentary is here in English, and after it in Sanskrit.\par}\vskip 6mm
\begin{multicols}{2}\raggedcolumns
\CRow{about}{0}{About this book}{}{0}
\CRow{contents}{0}{Contents}{}{0}
\CRow{gitika}{0}{The Ten Gītis}{}{0}
\CRow{ganita}{0}{Mathematics}{}{0}
\CRow{kala}{0}{The Reckoning of Time}{}{0}
\CRow{gola}{0}{The Sphere}{}{0}
\CRow{notes}{0}{Notes}{}{0}
\CRow{words}{0}{Glossary}{}{0}
\CRow{original}{0}{The Sanskrit text}{}{0}
\CRow{readings}{0}{Readings}{}{0}
\CRow{earlier}{0}{Who worked on this text before}{}{0}
\CRow{made}{0}{How the English was made}{}{0}
\CRow{edition}{0}{Text, sources, and credits}{}{0}
\end{multicols}
\vfill\Rule\vskip 6pt{\ENset\sffamily\fontsize{8.6}{11.4}\selectfont\color{Ink}\noindent\textbf{Earlier translations.} Agathe Keller translated the commentary on the chapter on mathematics into English (\emph{Expounding the Mathematical Seed}, 2006, after her dissertation of 2000) and the 91 verses at its end (2014). Peng Lu translated the passage on building the sphere (2015). Gemini 3.8 Flash translated nearly the whole by machine for the library Pramāṇa (October 2026, unrevised). Āryabhaṭa’s verses are in English by G. R. Kaye (1908, the mathematics), P. C. Sengupta (1927), W. E. Clark (1930), and K. S. Shukla and K. V. Sarma (1976), and with the commentary of Parameśvara, by AI, in Source Library. No other English translation of the whole commentary is known to us. See \Go{earlier}{Who worked on this text before}.\par\vskip 5pt\noindent\textbf{Generated under the coordination of Floris Alderliefste.} Sanskrit text AI-transcribed from the edition of 1976 by Anthropic Claude Opus 5.6 and Claude Sonnet 5.6 (both effort low), with their differences settled by Claude Opus 5.6 (effort max). English AI-translated from the Sanskrit by OpenAI GPT-6.2 Sol (reasoning effort max), a part of it read again by GPT-6.3 Astra (reasoning effort max). That English read beside the Sanskrit, beside another machine translation, and beside the work of Agathe Keller by Claude Opus 5.6 (effort high). Decisions, notes, drawings, glossary, and typesetting by Claude Opus 5.6 (effort max).\par}\clearpage
\Ptitle{about}{About this book}{BEFORE THE TEXT}{About this book}{}{}\Full{\textbf{The verses.} Āryabhaṭa was 23 years old in the year 499 (\PgR{eK10.2}). His book has 121 verses: 13 with the numbers of the planets, 33 on mathematics, 25 on the reckoning of time and the motion of the planets, and 50 on the sphere. One verse gives the circumference of a circle to four decimal places, another a table of Sines. They were made to be learned by heart and to be explained by a teacher.}
\Full{\textbf{The commentary.} Bhāskara’s is the oldest explanation of them that has come down to us. He wrote it in 629. At one place he reckons with 1,986,123,730 years since the beginning of the day of Brahmā (\PgR{eA09.30-32}); 1,986,120,000 of them had gone by when the Kali age began (\PgR{eA05.47-49}); so he wrote when 3,730 years of the Kali age had passed. He is called the first Bhāskara, because another Bhāskara wrote the \emph{Līlāvatī} five hundred years later.}
\Full{\textbf{How he works.} First he takes the verse apart, word by word, in the manner of the grammarians. Somebody objects, he answers, and often it goes to and fro for a while. Then he shows the rule at work. An example, mostly in verse, gives the numbers; they are set out as they stood on the board; the working follows, and at times a check in a second way. What stands in no verse he takes from his teachers: “The teaching has come down to us without a break” (\PgR{eG32.15-18}).}
\Full{\textbf{What we know of him.} He calls Prabhākara his teacher and still says where he does not follow him (\PgR{eG11.3}, \PgR{eG12.27-28}). The travelers in his examples set out from Valabhī in Gujarat (\PgR{eG31.39}). He quotes his own book on astronomy, which is now known as the \emph{Mahābhāskarīya} (\PgR{eK10.41-44}).}
\Full{\textbf{Where his text ends.} All the manuscripts break off in the sixth verse of the last chapter (\PgR{eL06.26}). K. S. Shukla, who edited the text in 1976, closed the gap with the commentary of Someśvara, who says that he has taken what is best from Bhāskara’s. So the last 44 verses are explained more briefly than the others.}
\Full{\textbf{Some places to begin with.} Why the circumference can only be given as “close,” and why the root of ten is wrong: \PgR{eG10.23}. How the Sines come out of a drawing: \PgR{eG11.35}. The iron ball on level ground, and whether a string can be as long as its arc: \PgR{eG11.8-11}. The hawk and the mouse, the broken bamboo, the lotus, the heron and the fish: \PgR{eG17.26-28}. A bead whose price nobody knows: \PgR{eG30.3-6}. A number that leaves 5 when divided by 12 and 7 when divided by 31: \PgR{eG32.43}; the same method with the planets: \PgR{eG32.88-93}; and a table of its results in 91 verses: \PgR{eG32.422-423}. How Brahmā’s knowledge is supposed to have come to Āryabhaṭa: \PgR{eA02.98-101}. What the course of the stars is good for: \PgR{eA02.137-141}. What a yogi’s breath has to do with the measure of time: \PgR{eK02.42-45}. Where the light of the Moon comes from: \PgR{eL05.157-158}. Why the Earth does not fall, and what “down” means: \PgR{eL06.11}.}
\Full{\textbf{Numbers.} On his board the parts of a number stood one above the other. \Stk{6\\1\\4} is 6\,\Fr{1}{4}; a small ring behind a number takes it away, so \Stk{2\\1\\9\Less{}} is 2 less \Fr{1}{9}; a ring by itself, \Ring{}, is an empty place or a number that is not yet known. In verse, long numbers stand in words, from the units upward: “space, fires, mountains, Rāmas, Suns, flavors, Vasus, openings, Moon” is 0, 3, 7, 3, 12, 6, 8, 9, 1, that is, 1,986,123,730. Āryabhaṭa himself writes his numbers with letters (\PgR{eA02.2}).}
\Full{\textbf{Sine and Radius.} His Sine is a length, half the chord of twice the arc. In a circle with a circumference of 21,600 minutes the Radius measures 3,438 minutes, and today’s sine is his Sine divided by the Radius. That is why these words have a capital here.}
\Full{\textbf{The drawings.} The chapter on mathematics has 58 of them, numbered by the edition of 1976. Here they are calculated from the numbers in the text and drawn to scale; a remark says where the edition has something else. In the old palm-leaf manuscript that Agathe Keller studied, 48 are left. They stand there in small boxes, without titles and not to scale, with the lengths of the outer sides written in; the letters for the directions and some of the inner lengths came in with the edition.}
\Full{\textbf{How to read this book.} Āryabhaṭa’s verses stand in Sanskrit, in Latin letters, and in English, with a line at the side. Examples and quoted verses are set in. The titles of the passages and the headings in italics are ours. The small numbers at the left are the pages of the edition of 1976; a click on one leads to the same place in the Sanskrit and back. A small label at the right leads to the notes.}

\Ptitle{contents}{Contents}{BEFORE THE TEXT}{Contents}{}{विषयानुक्रमणी}
\begin{multicols}{2}\raggedcolumns
\CRow{about}{0}{About this book}{}{1.6}
\CRow{gitika}{0}{The Ten Gītis}{}{1.6}
\CRow{s0}{5}{1. Bowing to Ka, and the three subjects}{}{1.6}
\CRow{s1}{5}{2. Numbers written with letters}{}{1.6}
\CRow{s2}{5}{3. The revolutions of the planets}{}{1.6}
\CRow{s3}{5}{4. Apogees, nodes, and the beginning of the count}{}{1.6}
\CRow{s4}{5}{5. A day of Ka}{}{1.6}
\CRow{s5}{5}{6. Signs, minutes, and yojanas}{}{1.6}
\CRow{s6}{5}{7. How large the Earth, the Sun, and the Moon are}{}{1.6}
\CRow{s7}{5}{8. Declination and latitudes}{}{1.6}
\CRow{s8}{5}{9. Where the nodes and the slow apogees stand}{}{1.6}
\CRow{s9}{5}{10. The circles in the odd quadrants}{}{1.6}
\CRow{s10}{5}{11. The circles in the even quadrants}{}{1.6}
\CRow{s11}{5}{12. The differences of the Sines}{}{1.6}
\CRow{s12}{5}{13. What the ten gītis give}{}{1.6}
\CRow{ganita}{0}{Mathematics}{}{1.6}
\CRow{s13}{5}{1. Bowing to Brahmā, and what mathematics is}{}{1.6}
\CRow{s14}{5}{2. The places of the numbers}{}{1.6}
\CRow{s15}{5}{3. Square and cube}{}{1.6}
\CRow{s16}{5}{4. The square root}{}{1.6}
\CRow{s17}{5}{5. The cube root}{}{1.6}
\CRow{s18}{5}{6. The area of a triangle and the volume of a pyramid}{}{1.6}
\CRow{s19}{5}{7. The area of a circle and the volume of a sphere}{}{1.6}
\CRow{s20}{5}{8. The figure with two parallel sides}{}{1.6}
\CRow{s21}{5}{9. The area of any figure, and the chord of a sixth}{}{1.6}
\CRow{s22}{5}{10. The circumference of a circle}{}{1.6}
\CRow{s23}{5}{11. The Sines from triangles and quadrilaterals}{}{1.6}
\CRow{s24}{5}{12. The Sines from their differences}{}{1.6}
\CRow{s25}{5}{13. Circle, triangle, quadrilateral, level, and plumb line}{}{1.6}
\CRow{s26}{5}{14. The circle of the shadow}{}{1.6}
\CRow{s27}{5}{15. The shadow in lamplight}{}{1.6}
\CRow{s28}{5}{16. Two shadows}{}{1.6}
\CRow{s29}{5}{17. The square of the hypotenuse, and the arrows of a circle}{}{1.6}
\CRow{s30}{5}{18. Two circles that overlap}{}{1.6}
\CRow{s31}{5}{19. The sum of a series}{}{1.6}
\CRow{s32}{5}{20. The number of terms}{}{1.6}
\CRow{s33}{5}{21. The pile}{}{1.6}
\CRow{s34}{5}{22. The piles of squares and of cubes}{}{1.6}
\CRow{s35}{5}{23. A product from squares}{}{1.6}
\CRow{s36}{5}{24. Two factors from their product and their difference}{}{1.6}
\CRow{s37}{5}{25. Interest on interest}{}{1.6}
\CRow{s38}{5}{26 and 27. The rule of three}{}{1.6}
\CRow{s39}{5}{28. Working backward}{}{1.6}
\CRow{s40}{5}{29. Sums with one part missing}{}{1.6}
\CRow{s41}{5}{30. Beads and coins}{}{1.6}
\CRow{s42}{5}{31. When two bodies meet}{}{1.6}
\CRow{s43}{5}{32 and 33. The grinding}{}{1.6}
\CRow{kala}{0}{The Reckoning of Time}{}{1.6}
\CRow{s44}{5}{1. The parts of time}{}{1.6}
\CRow{s45}{5}{2. Sixty heavy syllables, six breaths}{}{1.6}
\CRow{s46}{5}{3. Meetings and vyatīpātas}{}{1.6}
\CRow{s47}{5}{4. High and low, and the years of Jupiter}{}{1.6}
\CRow{s48}{5}{5. Years, months, and days}{}{1.6}
\CRow{s49}{5}{6. Intercalary months and omitted days}{}{1.6}
\CRow{s50}{5}{7. The years of people, of the ancestors, and of the gods}{}{1.6}
\CRow{s51}{5}{8. The cycle of the planets and the day of Brahmā}{}{1.6}
\CRow{s52}{5}{9. The rise and the decline of a cycle}{}{1.6}
\CRow{s53}{5}{10. When Āryabhaṭa was twenty-three}{}{1.6}
\CRow{s54}{5}{11. The beginning of time}{}{1.6}
\CRow{s55}{5}{12. All the planets go equally fast}{}{1.6}
\CRow{s56}{5}{13. Small circles and great ones}{}{1.6}
\CRow{s57}{5}{14. Small signs and great signs}{}{1.6}
\CRow{s58}{5}{15. The order of the orbits}{}{1.6}
\CRow{s59}{5}{16. The rulers of the hours and of the days}{}{1.6}
\CRow{s60}{5}{17. Orbit and eccentric circle}{}{1.6}
\CRow{s61}{5}{18. Where the eccentric circle has its center}{}{1.6}
\CRow{s62}{5}{19. The circle of high and low}{}{1.6}
\CRow{s63}{5}{20. Forward and backward}{}{1.6}
\CRow{s64}{5}{21. Which way the circles go}{}{1.6}
\CRow{s65}{5}{22. What is added and what is subtracted}{}{1.6}
\CRow{s66}{5}{23. Mars, Jupiter, and Saturn made true}{}{1.6}
\CRow{s67}{5}{24. Venus and Mercury made true}{}{1.6}
\CRow{s68}{5}{25. The distance between the Earth and a planet}{}{1.6}
\CRow{gola}{0}{The Sphere}{}{1.6}
\CRow{s69}{5}{1. The ecliptic}{}{1.6}
\CRow{s70}{5}{2. What moves on the ecliptic}{}{1.6}
\CRow{s71}{5}{3. The latitudes of the Moon and the planets}{}{1.6}
\CRow{s72}{5}{4. When a planet can be seen}{}{1.6}
\CRow{s73}{5}{5. Light and shadow on the globes}{}{1.6}
\CRow{s74}{5}{6. The globe of the Earth}{}{1.6}
\CRow{s75}{5}{7. Living things all around}{}{1.6}
\CRow{s76}{5}{8. How the Earth grows and shrinks}{}{1.6}
\CRow{s77}{5}{9. The boat}{}{1.6}
\CRow{s78}{5}{10. The wind that turns the stars}{}{1.6}
\CRow{s79}{5}{11. Meru}{}{1.6}
\CRow{s80}{5}{12. The two poles}{}{1.6}
\CRow{s81}{5}{13. Sunrise in four cities}{}{1.6}
\CRow{s82}{5}{14. Laṅkā and Ujjayinī}{}{1.6}
\CRow{s83}{5}{15. How much of the sky is seen}{}{1.6}
\CRow{s84}{5}{16. The sky at the poles}{}{1.6}
\CRow{s85}{5}{17. Day and night at the poles and on the Moon}{}{1.6}
\CRow{s86}{5}{18. The circles of the observer}{}{1.6}
\CRow{s87}{5}{19. The six o’clock circle}{}{1.6}
\CRow{s88}{5}{20. Where the observer stands}{}{1.6}
\CRow{s89}{5}{21. The circles through the zenith}{}{1.6}
\CRow{s90}{5}{22. A sphere that turns by itself}{}{1.6}
\CRow{s91}{5}{23. The half shell of the sphere}{}{1.6}
\CRow{s92}{5}{24. The day circle}{}{1.6}
\CRow{s93}{5}{25. The rising of the signs at Laṅkā}{}{1.6}
\CRow{s94}{5}{26. The Earth Sine}{}{1.6}
\CRow{s95}{5}{27. The rising of the signs elsewhere}{}{1.6}
\CRow{s96}{5}{28. The height of the Sun from the time of day}{}{1.6}
\CRow{s97}{5}{29. The base of the gnomon}{}{1.6}
\CRow{s98}{5}{30. Where the Sun rises and sets}{}{1.6}
\CRow{s99}{5}{31. The Sun due east or due west}{}{1.6}
\CRow{s100}{5}{32. The Sun at noon}{}{1.6}
\CRow{s101}{5}{33. The ecliptic zenith distance}{}{1.6}
\CRow{s102}{5}{34. The zenith distance in longitude, and the shift of sight}{}{1.6}
\CRow{s103}{5}{35. The correction for the latitude of the place}{}{1.6}
\CRow{s104}{5}{36. The correction for the northward and the southward course}{}{1.6}
\CRow{s105}{5}{37. What covers what}{}{1.6}
\CRow{s106}{5}{38. The middle of an eclipse}{}{1.6}
\CRow{s107}{5}{39. How long the shadow of the Earth is}{}{1.6}
\CRow{s108}{5}{40. The darkness where the Moon passes}{}{1.6}
\CRow{s109}{5}{41. Half the duration}{}{1.6}
\CRow{s110}{5}{42. Half the totality}{}{1.6}
\CRow{s111}{5}{43. What stays bright}{}{1.6}
\CRow{s112}{5}{44. The bite at a given moment}{}{1.6}
\CRow{s113}{5}{45. The deflection}{}{1.6}
\CRow{s114}{5}{46. The colors of the eclipsed Moon}{}{1.6}
\CRow{s115}{5}{47. The eclipse that is not announced}{}{1.6}
\CRow{s116}{5}{48. How the planets were established}{}{1.6}
\CRow{s117}{5}{49. The jewel of true knowledge}{}{1.6}
\CRow{s118}{5}{50. The name of the book, and the end of the commentary}{}{1.6}
\CRow{notes}{0}{Notes}{}{1.6}
\CRow{words}{0}{Glossary}{}{1.6}
\CRow{original}{0}{The Sanskrit text}{}{1.6}
\CRow{o-gitika}{5}{The Ten Gītis (Sanskrit)}{}{1.6}
\CRow{o-ganita}{5}{Mathematics (Sanskrit)}{}{1.6}
\CRow{o-kala}{5}{The Reckoning of Time (Sanskrit)}{}{1.6}
\CRow{o-gola}{5}{The Sphere (Sanskrit)}{}{1.6}
\CRow{readings}{0}{Readings}{}{1.6}
\CRow{earlier}{0}{Who worked on this text before}{}{1.6}
\CRow{made}{0}{How the English was made}{}{1.6}
\CRow{edition}{0}{Text, sources, and credits}{}{1.6}
\end{multicols}

\clearpage
\HeadB{gitika}{The Ten G\81\053tis}{The Ten Gītis}{The first chapter of the \emph{Āryabhaṭīya}: the numbers of the planets}{गीतिकापादः}{}
\par\needspace{329pt}
\HeadC{s0}{Bowing to Ka, and the three subjects}{Verse 1}{Bowing to Ka, and the three subjects}{}{}
\VerseQe{\AtKey{eA01.1}}{\Leaf{1}To the four-faced one born of the lotus I bow. Bhṛgu, Aṅgiras and the others, whose understanding takes in the whole and who know the obstacles, teach that from him come the arising of all the worlds, their continuance and their dissolution.}
\Pr{\AtKey{eA01.2-3}}{\hyperlink{oA01.2-3}{\color{Ochre}}}{For the good of the whole world we now begin our explanation of the rule in ten gīti verses that issued from the lotus mouth of the master Āryabhaṭa. He placed an āryā stanza first, to clear away every obstacle and to take up the subject of his treatise, beginning with a bow to the venerable lotus-born one, the source of all learning.}
\VerseAr{\AtKey{eA01.4}}{प्रणिपत्यैकमनेकं कं सत्यां देवतां परं ब्रह्म\Dn{}\\\relax आर्यभटस्त्रीणि गदति गणितं कालक्रियां गोलम्\DDn\,१\DDn{}}{praṇipatyaikam anekaṃ kaṃ satyāṃ devatāṃ paraṃ brahma\\\relax āryabhaṭas trīṇi gadati gaṇitaṃ kālakriyāṃ golam}{Having bowed to Ka, one and many, the real deity, the highest brahman, Āryabhaṭa tells of three things, mathematics, the reckoning of time and the sphere.}
\Pr{\AtKey{eA01.5}}{\hyperlink{oA01.5}{\color{Ochre}}}{\Leaf{2}Here are its words taken separately. \emph{Praṇipatya, ekam, anekam, kam, satyām, devatām, param, brahma, āryabhaṭaḥ, trīṇi, gadati, gaṇitam, kālakriyām, golam.}}
\Pr{\AtKey{eA01.6-9}}{\hyperlink{oA01.6-9}{\color{Ochre}}}{In \emph{praṇipatya}, “having bowed,” \emph{pra} gives emphasis. To have bent down low is to have made a bow. The suffix \emph{ktvā} expresses the action that comes first. Take “having bathed, he eats.” Eating follows bathing. Here too, after bowing he tells of mathematics, the reckoning of time and the sphere. “One.” It abides undivided, without change. “Many.” \emph{Anekam} breaks up into \emph{na ekam}, “not one.” It abides in distinct forms. “Ka.” Ka is a name of Prajāpati. It is to Ka, so described, that he has bowed.}
\Pr{\AtKey{eA01.14}}{\hyperlink{oA01.14}{\color{Ochre}}}{But if Prajāpati is one, how can he be many? If many, how one? Two opposites, being one and being many, cannot both be present in the same thing at the same time, any more than shade and sunlight, or heat and cold. Our reply is this. A tree stands there as a single thing. Consider that very tree in all the detail of its roots, trunk, branches, shoots and so forth, and it is many. Just so, the highest self, changeless and unstained, is one. Consider that very self as abiding in the bodies of many living beings, and it is many. As the verse says,}
\VerseQe{\AtKey{eA01.18}\Mk{mA01.18}{1}{1}{0}{0}}{The self of beings is one alone, abiding in each and every being. It is seen in one way and in many, like the moon in water.}
\Pr{\AtKey{eA01.19-23}\Mk{mA01.19-23}{2}{2}{0}{0}}{\hyperlink{oA01.19-23}{\color{Ochre}}}{Or again, he was one alone. Then he himself became man in one half and woman in the other. Then he brought forth all living beings. Or the venerable Prajāpati has all forms. Since he has all forms, one and the same thing can be one and many at once. So there is no difficulty.}
\Pr{\AtKey{eA01.24-27}}{\hyperlink{oA01.24-27}{\color{Ochre}}}{“The real deity.” A \emph{devatā}, a deity, is just a \emph{deva}, a god. Both words apply, “real” and “deity.” It is this same Ka who is described both as real and as a deity. “Having bowed to Ka, the real deity.”}
\Pr{\AtKey{eA01.28-33}}{\hyperlink{oA01.28-33}{\color{Ochre}}}{\Leaf{3}But those two descriptions do not exhaust what he says of Ka. What else does he call him? “The highest brahman.” It is both \emph{para}, highest, and \emph{brahman}. We hear \emph{para} also in connection with Pulastya, Pulaha, Kratu and the rest. Thus the venerable Ka is the real deity and the highest brahman. “Having bowed to Ka, the real deity and the highest brahman.”}
\Pr{\AtKey{eA01.34-35}\Mk{mA01.34-35}{3}{3}{0}{0}}{\hyperlink{oA01.34-35}{\color{Ochre}}}{How, then, can the word \emph{Ka} be masculine, “real deity” feminine and “highest brahman” neuter? These words of different genders name a single thing. Surely all the words here ought to have the same gender? He says no. Each of these words has a fixed gender of its own. Words whose genders are fixed can name the very same thing. For instance, “This Brahmin woman is the cause,” “This Brahmin woman is a living being,” “This earthen jar is a receptacle.”}
\HeadD{A second way to read the verse}
\Pr{\AtKey{eA01.39-41}\Mk{mA01.39-41}{4}{4}{0}{0}}{\hyperlink{oA01.39-41}{\color{Ochre}}}{Or the master has bowed to both kinds of brahman, brahman as word and the highest brahman. The passage beginning “having bowed” describes the two. Here is the sense of the words, one by one. “One,” since in respect of knowing there is no division in its nature. Whatever the object known, the bare fact of knowing is common to them all, and it is one. “Many,” since it exists in the many forms of utterance, the Ṛg, Yajur, Sāma and Atharva Vedas, accounts of what happened, Purāṇas, instruction in sounds, ritual procedure, grammar, the explanation of words, the analysis of meters, the study of the heavenly bodies, and so on.}
\Pr{\AtKey{eA01.42-45}}{\hyperlink{oA01.42-45}{\color{Ochre}}}{Ka is a name for brahman as word. “Having bowed to Ka, one and many.” The words “the real deity” complete the description of the two kinds of brahman. Brahman as word is the real deity. As it has been said,}
\VerseQe{\AtKey{eA01.46}}{Whatever fruit follows immediately upon knowing, and whatever comes of acting once one knows, of all this it is the unfailing cause. Such is the certainty once knowledge is established. What can be known has no measure. The teachings on the rites of the Veda and the like each have a narrow range. Yet the divine eye meets no hindrance anywhere, even where the senses cannot reach.}
\Pr{\AtKey{eA01.47-50}}{\hyperlink{oA01.47-50}{\color{Ochre}}}{\Leaf{4}“The highest brahman.” \emph{Para} expresses preeminence. Brahman in its excellence is the highest brahman, what all who teach liberation seek, that is, the highest self, which grants release. Thus he has bowed to both kinds of brahman. Elsewhere too the word \emph{brahman} takes in precisely these two, brahman as word and the highest brahman. For example,}
\VerseQe{\AtKey{eA01.53}\Mk{mA01.53}{5}{5}{0}{0}}{There are two kinds of brahman to be known, brahman as word and the one that is highest. One who has mastered brahman as word reaches the highest brahman.}
\Pr{\AtKey{eA01.54-57}}{\hyperlink{oA01.54-57}{\color{Ochre}}}{Or again, “having bowed to Ka,” to Hiraṇyagarbha, one and many by nature, the great name of all living beings. Here is the distinction. “One,” because the deity presiding over each is one and the same Hiraṇyagarbha. “Many,” when we mean to distinguish the particular deities presiding over the organs.}
\Pr{\AtKey{eA01.58}\Mk{mA01.58}{6}{6}{0}{0}}{\hyperlink{oA01.58}{\color{Ochre}}}{Take the thirteen organs. Over the skin presides Wind, over the eye the Sun, over the ear space, over the tongue the waters, over the nose Earth. These are the deities that preside over the five faculties of perception. Over speech presides Fire, over the hand Indra, over the foot Viṣṇu, over the anus Mitra, over the organ of generation Prajāpati. These preside over the faculties of action. Over the mind presides the Moon, over the understanding Savitṛ and over the sense of “I” Rudra.}
\Pr{\AtKey{eA01.59-63}}{\hyperlink{oA01.59-63}{\color{Ochre}}}{“The real deity.” Each and every thing goes about its own work under the direction of the power to act as a cause that belongs to the venerable highest self, the ruler who guides from within. It is this power of the highest self that he calls “the real deity.” That is precisely why he uses the feminine. “The highest brahman.” He bows to brahman, the highest self, which has authority over it. In this way he has bowed to three forms of brahman.}
\Pr{\AtKey{eA01.64-67}}{\hyperlink{oA01.64-67}{\color{Ochre}}}{But then he ought to have put in the word \emph{ca}, “and.” No need. We can understand “and” perfectly well even when the word is absent. Take the line,}
\VerseQe{\AtKey{eA01.68}}{Give milk, with due judgment, to a child, an old person, someone wounded, someone wasted away.}
\Pr{\AtKey{eA01.69-71}}{\hyperlink{oA01.69-71}{\color{Ochre}}}{\Leaf{5}We understand “to a child and an old person and someone wounded and someone wasted away.” Here too we understand “and,” so that he bows to Ka and to the real deity and to the highest brahman.}
\Pr{\AtKey{eA01.72-74}}{\hyperlink{oA01.72-74}{\color{Ochre}}}{“Āryabhaṭa” is the master’s name. “Tells three.” He tells of three things.}
\Pr{\AtKey{eA01.75-78}}{\hyperlink{oA01.75-78}{\color{Ochre}}}{But surely he ought to say, “I, Āryabhaṭa, tell three things.” Otherwise the words sound as if somebody else were speaking. Suppose someone asks somebody else, “Who said what at court?” He answers, “When the king was addressed in those terms, Devadatta says this. Yajñadatta too says just the same.” So here too, “Āryabhaṭa tells of three things” can hardly be the master’s own words.}
\par\needspace{98pt}
\Pr{\AtKey{eA01.79-80}}{\hyperlink{oA01.79-80}{\color{Ochre}}}{Here is the answer. The master is a man of great stature. He speaks for himself, but talks about himself as if he were somebody else. So Kauṭilya says:}
\VerseQe{\AtKey{eA01.81}\Mk{mA01.81}{7}{7}{0}{0}}{Kauṭilya put this treatise together, cutting out long stretches of text so that it is easy to grasp and understand, with the principles, the meanings and the words settled.}
\Pr{\AtKey{eA01.82-84}}{\hyperlink{oA01.82-84}{\color{Ochre}}}{Or take a man of great spirit in battle. The flash of his drawn sword lights up his arm. He plunges into the thick of his enemies in full view of them all, striking out and shouting, “Here he is! Here comes Yajñadatta, born of the line of Aditi, whose strength no one has ever checked in battle. Yajñadatta strikes! If anybody has the strength, let him strike back!” So too the master had reached the far shore of the ocean of extraordinary knowledge of mathematics, the reckoning of time and the sphere. He plunged into the assembly of the learned and said, “Āryabhaṭa tells of three things, mathematics, the reckoning of time, and the sphere.”}
\HeadD{What the three subjects cover}
\Pr{\AtKey{eA01.86-89}\Mk{mA01.86-89}{8}{8}{0}{0}}{\hyperlink{oA01.86-89}{\color{Ochre}}}{“Mathematics, the reckoning of time, and the sphere.” “Mathematics” takes in figures, shadows, series, making equal, the grinding and so on. Time means breaths, vināḍīs, nāḍīs, days and nights, half months, months, years, cycles and so on. The work of finding these out is the “reckoning of time,” \emph{kālakriyā}.}
\Pr{\AtKey{eA01.90-93}}{\hyperlink{oA01.90-93}{\color{Ochre}}}{\Leaf{6}Others take time here to be inseparable from action. They break up \emph{kālakriyā} this way. It is both time, \emph{kāla}, and action, \emph{kriyā}. So we have two views. Some hold that time is something apart from action, others that action itself is time. Either way there is no difficulty for us. For in our system the time from sunrise to the next sunrise is a day and a night. The greatest separation of the Sun and Moon marks half a month, their closest approach a month. And 12 months make a year. That is time, whether it is something apart from action or action itself.}
\Pr{\AtKey{eA01.94-97}}{\hyperlink{oA01.94-97}{\color{Ochre}}}{“The sphere” gives us a way to see how the planets go around and how the Earth is situated. \emph{Gadati}, “tells,” expresses who does the telling, since it is a sentence in itself. He puts the names of mathematics, the reckoning of time and the sphere in the accusative singular, \emph{gaṇitam}, \emph{kālakriyām}, \emph{golam}. The word \emph{gaṇita} is neuter, \emph{kālakriyā} feminine and \emph{gola} masculine. When he first speaks of all three together, the master uses just the neuter, \emph{trīṇi gadati}, “tells of three things.”}
\Pr{\AtKey{eA01.98-99}}{\hyperlink{oA01.98-99}{\color{Ochre}}}{Now the word “mathematics” here covers all of mathematics. Since it covers all of mathematics, it refers to calculations for the planets just as it does to calculations for figures. The calculation of the planets is inseparable from that of figures and the like, and the reckoning of time and the sphere are inseparable from mathematics. So he could have said all that simply by saying “tells of mathematics.” In naming the reckoning of time and the sphere as well, the master lets us know what he means. “Of general mathematics I will tell you a little, figures, shadows, series, making equal, the grinding and so on. In the special part of mathematics it is the reckoning of time and the sphere I have particularly in mind.” Otherwise, since the word “mathematics” by itself covers all mathematics and would have done the work, there would be no call to name the reckoning of time and the sphere separately.}
\Pr{\AtKey{eA01.100-102}\Mk{mA01.100-102}{9}{9}{0}{0}}{\hyperlink{oA01.100-102}{\color{Ochre}}}{And indeed, in the chapter on mathematics the master has given us just an idea of the ground mathematics covers. In the chapters on the reckoning of time and the sphere he has gone into the particulars of the reckoning of time and the sphere. We simply have to understand him to mean “a little mathematics.” Think how much there is to mathematics! There are the eight kinds of practical calculation called mixture, series, figures, excavation, stacks, sawing, mounds of grain and shadows.}
\Pr{\AtKey{eA01.103-107}}{\hyperlink{oA01.103-107}{\color{Ochre}}}{\Leaf{7}“Mixture” means it mixes in a little of every subject in mathematics, touches on them all. A “series” builds up from a first term by a common difference. “Figures” means working out the areas of figures with any number of corners. “Excavation” tells you how much there is to dig out. “Stacks” tells you how much material is built up in layers, from the size of a brick. “Sawing,” \emph{krākacika}. A \emph{krakaca} is what you cut wood with. What has to do with that saw is \emph{krākacika}. It tells you how much material there is to saw. A “mound of grain” is a pile of grain or something like it. This calculation gives you the quantity of the material in it. “Shadows” tells you the time from the length of the shadow of a gnomon or the like.}
\Pr{\AtKey{eA01.111-114}\Mk{mA01.111-114}{10}{10}{0}{0}}{\hyperlink{oA01.111-114}{\color{Ochre}}}{And the mathematics of these eight kinds of practical calculation has four seeds. The first is the unknown amount, \emph{yāvattāvat}, “so much.” The second is square and nonsquare, the third cube and noncube, the fourth the uneven. Teachers like Maskari, Pūraṇa and Mudgala have written up each of these in texts with rules and examples. How could our master tell all that in so short a work? We were quite right, then, to say a little mathematics, and in particular time and the sphere. So much for the explanation of this āryā. 1.}
\par\needspace{272pt}
\HeadC{s1}{Numbers written with letters}{Verse 2}{Numbers written with letters}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eA02.1}}{\hyperlink{oA02.1}{\color{Ochre}}}{The master wants a short way of saying how many revolutions there are in a cycle and the like. To show us the rule that lays down his convention, he gives this rule in a gītikā verse:}
\VerseAr{\AtKey{eA02.2}\Mk{mA02.2}{11}{11}{0}{0}}{वर्गाक्षराणि वर्गेऽवर्गेऽवर्गाक्षराणि कात् ङ्मौ यः\Dn{}\\\relax खद्विनवके स्वरा नव वर्गेऽवर्गे नवान्त्यवर्गे वा\DDn\,२\DDn{}}{vargākṣarāṇi varge ‘varge ‘vargākṣarāṇi kāt ṅmau yaḥ\\\relax khadvinavake svarā nava varge ‘varge navāntyavarge vā}{The grouped letters, beginning with \emph{ka}, go in the square places, and the ungrouped letters go in the non-square places. \emph{Ya} is \emph{ṅa} and \emph{ma} together. Use the nine vowels in the two sets of nine places, square and non-square, or in the square place at the end of the nine.}
\Pr{\AtKey{eA02.3}}{\hyperlink{oA02.3}{\color{Ochre}}}{Here are the words of this rule in gīti meter. \emph{Vargākṣarāṇi}, the grouped letters, \emph{varge}, in the square places, \emph{avarge}, in the non-square places, \emph{avargākṣarāṇi}, the ungrouped letters, \emph{kāt}, beginning with \emph{ka}, \emph{ṅmau}, \emph{ṅa} and \emph{ma} together, \emph{yaḥ}, \emph{ya}, \emph{khadvinavake}, in two sets of nine zero places, \emph{svarāḥ}, vowels, \emph{nava}, nine, \emph{varge}, square, \emph{avarge}, non-square, \emph{nava}, nine, \emph{antyavarge}, in the square place at the end, \emph{vā}, or.}
\Pr{\AtKey{eA02.4-8}\Mk{mA02.4-8}{12}{12}{0}{0}}{\hyperlink{oA02.4-8}{\color{Ochre}}}{“The grouped letters.” The grouped letters run from \emph{ka} down to \emph{ma}. “They go in groups of five each.” We speak as if there were no difference between the two and use the word “group” for the number given by the order in which you say the letters of the groups. So what he means is the number the grouped letters stand for. It goes “in the square places.” In mathematics \emph{varga}, “square,” is a name for an odd place. It is in that odd place that the number the grouped letters stand for builds up.}
\Pr{\AtKey{eA02.9-14}\Mk{mA02.9-14}{13}{13}{0}{0}}{\hyperlink{oA02.9-14}{\color{Ochre}}}{\Leaf{8}“In the non-square places.” \emph{Na vargaḥ}, other than square, gives \emph{avarga}, a non-square place, an even place. So in the even place called non-square go “the ungrouped letters.” These run from \emph{ya} to \emph{ha}. How do we know that? “A word joined with \emph{nañ}, ‘not,’ or \emph{iva}, ‘like,’ applies to another thing of the same kind. That is how we understand it.” The grouped letters are \emph{ka} and the rest. As for \emph{ya} and the rest, say you ask someone, “Bring me a non-Brahmin.” He brings you a Kṣatriya, someone who looks like a Brahmin, and passes over people outside the four classes and the like. Just so here, we take only consonants. The number the ungrouped letters beginning with \emph{ya} stand for builds up in a non-square place.}
\Pr{\AtKey{eA02.15-19}}{\hyperlink{oA02.15-19}{\color{Ochre}}}{Now as the number of the grouped letters builds up in a square place, it may reach into a non-square place as well. Even when it does, the increase due to the grouped letters themselves is still in the square place, since that is where the last increment comes. If the number of the grouped letters builds up in the square place and there is no room, the number has nowhere to go. So we put it in both places, square and non-square. Or else a number from 10 on takes up two places. Since it is in its nature to take up two places, we put it in both. Otherwise there could be no numbers from 10 on at all. We would have to get along with just the numbers from 1 to 9.}
\Pr{\AtKey{eA02.20-24}}{\hyperlink{oA02.20-24}{\color{Ochre}}}{Or else, by bringing \emph{m} into \emph{ṅmau}, the master lets us know that when the number of a grouped letter goes beyond 10 it can go in the square and the non-square place. Otherwise he would say \emph{go yaḥ}, “\emph{ya} is \emph{ga}.” In the same way we have to allow for the number of an ungrouped letter in a square place too. The number of the grouped letters builds up in the square place “beginning with \emph{ka}.” This tells us to take the grouped letters we hear as recited in the series that starts with \emph{ka}.}
\Pr{\AtKey{eA02.25-27}\Mk{mA02.25-27}{14}{14}{0}{0}}{\hyperlink{oA02.25-27}{\color{Ochre}}}{Otherwise we have the rule, “A word stands for its own form unless it is a technical name for a word.” Each letter pronounced would tell us just its own form, and we would never get the number in the series beginning with \emph{ka}. That is why he says \emph{kāt}, “beginning with \emph{ka}.”}
\Pr{\AtKey{eA02.28-31}}{\hyperlink{oA02.28-31}{\color{Ochre}}}{\emph{Ṅmau}. Take \emph{ṅ} and \emph{m} together and you have \emph{ṅmau}. The two consonants \emph{ṅ} and \emph{m} have no vowels of their own. He names the two in the dual, \emph{ṅmau}. The numbers of \emph{ṅ} and \emph{m} taken together give the number of \emph{y}. The value of \emph{ṅ} is 5, that of \emph{m} is 25. Together those two numbers make 30, so \emph{y} has the value 30.}
\Pr{\AtKey{eA02.32-36}}{\hyperlink{oA02.32-36}{\color{Ochre}}}{\Leaf{9}But then \emph{r} and the rest, being ungrouped letters, would have to take just the value of \emph{y}. He assigns them no other value. No, \emph{r} and the rest don’t have the value of \emph{y}. Why? If \emph{r} and the rest too had just the value of \emph{y}, he would say \emph{y} everywhere. What use would he have for \emph{r} and the rest? Take “the first nodes, having gone 20, 60, 40, 80 and 100 degrees.” In \emph{navarāṣaha} he would use just one ungrouped letter for \emph{rā}, \emph{ṣa} and \emph{ha} alike. So \emph{r} and the rest don’t have the value of \emph{y}.}
\Pr{\AtKey{eA02.37-40}}{\hyperlink{oA02.37-40}{\color{Ochre}}}{What value do they have, then? Some say the values of \emph{r} and the rest go up by 1 at a time, \emph{y} is 30, \emph{r} is 31, \emph{l} is 32 and so on. No. Why? There is already another way of getting 31 and the numbers after it. \emph{Y} is 30. Join that same \emph{y} to \emph{k} and you have 31. Join it to \emph{kh} and the following letters and you have 32, 33 and so on.}
\Pr{\AtKey{eA02.41-43}}{\hyperlink{oA02.41-43}{\color{Ochre}}}{Others say the values of \emph{r} and the rest go up by 10 at a time, \emph{r} is 40, \emph{l} is 50. But we can’t get this meaning, since there is nothing corresponding for the ungrouped letters. The master has said \emph{kāt}, “beginning with \emph{ka},” so we understand that the values of the grouped letters start at 1 and go up by 1. In just the same way, for the ungrouped letters too, if he says \emph{yāt}, “beginning with \emph{ya},” we can understand that their values go up by 10.}
\Pr{\AtKey{eA02.44-45}}{\hyperlink{oA02.44-45}{\color{Ochre}}}{But even if he did say “beginning with \emph{ya},” how would that give a step of 10? Surely the step would be 1? No, he says. The letters beginning with \emph{ka} build up in the square place. That is why their numbers go up by 1. The ungrouped letters, \emph{ya} and the rest, build up by 1 at a time in the non-square place. So the increase must be 10 at a time, since the non-square place holds the tens.}
\Pr{\AtKey{eA02.46-48}\Mk{mA02.46-48}{15}{15}{0}{0}}{\hyperlink{oA02.46-48}{\color{Ochre}}}{In that case he ought to have put in \emph{yāt}. He needn’t have. How so? We understand what it means even when he leaves it out. If leaving it out comes to the very same thing as putting it in, why isn’t it in the text? It is there. Listen to \emph{ṅmau yaḥ}. There are two \emph{y}s in it. One is the \emph{y} that equals \emph{ṅ} and \emph{m}, with no vowel of its own. The other, likewise without a vowel, has the ending of the fifth case, \emph{yaḥ}, “beginning with \emph{y}.” You have to understand that one of the two has been dropped in giving the rule. Take \emph{kṅiti ca}, for instance. There a \emph{g} has been dropped in giving the rule. It means \emph{kiti giti ṅiti}, when marked with \emph{k}, \emph{g} or \emph{ṅ}. So too here.}
\Pr{\AtKey{eA02.53-56}}{\hyperlink{oA02.53-56}{\color{Ochre}}}{Or else you hear no difference even if you pronounce two \emph{y}s. So we have got the sense of \emph{yāt}, “beginning with \emph{ya}.” But if steps of 1 become steps of 10 just by being in a non-square place, why did the master go to all the trouble of saying \emph{ṅmau yaḥ}? What should he have said? \emph{Go yaḥ}, “\emph{ya} is \emph{ga}.” The value of \emph{g} is 3. Merely by being in a non-square place it will become 30.}
\Pr{\AtKey{eA02.57}}{\hyperlink{oA02.57}{\color{Ochre}}}{No. We said that just by their having a non-square place to go in, it follows that the remaining letters, \emph{r} and the rest, have the values 40 and so on, in just the way we got the number from \emph{ṅ} and \emph{m}. What the master tells us by naming \emph{ṅ} and \emph{m} when that much is settled already is that the number would then apply at once to every square place, however many there were, and the number of the ungrouped letters to all the non-square places, however many there were.}
\HeadD{Which place a vowel marks}
\Pr{\AtKey{eA02.58-62}}{\hyperlink{oA02.58-62}{\color{Ochre}}}{\Leaf{10}So, to settle the number, he says, “The nine vowels in the two sets of nine places, square and non-square.” The word \emph{kha} stands for zero. Two sets of nine zeros make a \emph{khadvinavaka}. “In the two sets of nine” means in the 18 places marked by zeros. “The nine vowels, square and non-square.” “Square.” In the square places there are nine vowels. And of the 18 places nine are square. Each of those nine square places has its vowel.}
\Pr{\AtKey{eA02.63-65}}{\hyperlink{oA02.63-65}{\color{Ochre}}}{But which nine vowels are we to take? If we take just the short ones, there aren’t enough. If we take just the long ones, that still gives only eight vowels, since \emph{ḷ} has no long form. If we take short and long together, there are too many, and we get something we don’t want. Take \emph{jhā gḍa glā rdha dḍa}, 9, 16, 53, 59, 31. Long \emph{ā} has been given as the second vowel. That would put the number of \emph{jh} in the second square place and give us 900 when we want 9. We do want 9, for the number of \emph{jh} is 9. Say you read \emph{jha} there with a short vowel. Then in \emph{nṛṣi yojanaṃ ñilā bhūvyāsaḥ}, “8,000 men to a yojana, the diameter of the Earth 1,050,” the \emph{l} would give us 5,000 instead of 50. And there you have to read \emph{lā} long, or the gīti meter breaks down.}
\Pr{\AtKey{eA02.70-72}\Mk{mA02.70-72}{16}{16}{0}{0}}{\hyperlink{oA02.70-72}{\color{Ochre}}}{So we take neither the short vowels alone nor the long alone nor the short and long together. We don’t take the vowels as they are recited in the alphabet. Where then do we take them from? We have to take them from a list where just nine vowels are recited. Where do they recite just nine? In Pāṇini’s grammar, in the series from which the short names are made, we have these nine vowels, \emph{a i u ṛ ḷ e o ai au}. There \emph{a} goes in the first square place, \emph{i} in the second, \emph{u} in the third and so on. The numbers of the grouped letters go in the square places marked in this way by the vowels. The number of an ungrouped letter goes in the non-square place following the square place marked by the vowel.}
\Pr{\AtKey{eA02.76-79}}{\hyperlink{oA02.76-79}{\color{Ochre}}}{Or else, in \emph{varge ’varge}, “square, non-square,” the repetition takes in each place in turn, square and non-square. The same nine vowels serve in a square place and in a non-square place. For instance, \emph{a} goes in the first square place and in the non-square place just after it. When \emph{a} goes with a grouped letter it belongs in the first square place, as in \emph{bhṛgubudha} and the like. When the very same \emph{a} goes with an ungrouped letter it belongs in the non-square place just after that first square place, as in \emph{navarāṣaha} and the like. Apply this to \emph{i} and the rest too, each in its own square and non-square places.}
\Pr{\AtKey{eA02.80-82}\Mk{mA02.80-82}{17}{17}{0}{0}}{\hyperlink{oA02.80-82}{\color{Ochre}}}{What do we do, then, with long \emph{ā} and the rest? Just what we do in grammar. There we take in the 18 varieties of each vowel beginning with \emph{a}, and the 12 varieties each of \emph{ḷ} and the compound vowels. We do the same here. So in \emph{ñilā bhūvyāsaḥ}, “the diameter of the Earth is 1,050,” and the like, long \emph{ā} marks the very first of the square places. That settles the values of the grouped and ungrouped letters in the square and non-square places among the 18.}
\Pr{\AtKey{eA02.83-87}}{\hyperlink{oA02.83-87}{\color{Ochre}}}{\Leaf{11}But what if somebody wants to express a number that takes us beyond the 18 places? What is he to do? Here the master says, “Or in the square place at the end of the nine.” \emph{Navānām antaḥ}, the end of nine, is \emph{navānta}. What comes at the end of nine is \emph{navāntya}. This and \emph{varga}, a square place, give \emph{navāntyavarga}. The vowels can also go in that square place at the end of nine. They go there in variant forms.}
\Pr{\AtKey{eA02.88-89}}{\hyperlink{oA02.88-89}{\color{Ochre}}}{How do we recognize a variant in any given case? Take “variants in leaf cutting,” that is, “kinds of leaf cutting.” Here too the vowels, varied in some way, go in the square place at the end of nine, the tenth square place. Say you have chosen plain \emph{a} for the first square place. In the tenth square place counting from that one you vary that same \emph{a} by giving it an \emph{anusvāra} or the like. So too for \emph{i} and the rest, each in the tenth square place counting from its own. Again and again, as far as you want to go, vary the vowels by some such addition and tell the number. The master has taught this seed of a convention for the benefit of people who want to express numbers. In his own treatise he has no use for anything beyond the square place of \emph{ḷ}.}
\Pr{\AtKey{eA02.92-94}}{\hyperlink{oA02.92-94}{\color{Ochre}}}{But the numbers of the grouped and ungrouped letters are given by letters. So every one of the letters in the gītikā rules that follow would have a number. We would get something we don’t want. We ought to be told, then, that here the letters that have a meaning of their own have no number. For instance, in \emph{yugaravibhagaṇāḥ khyughṛ} we want the number 4,320,000 given by \emph{khyughṛ}, not the number of \emph{yugaravibhagaṇāḥ}, “the Sun’s revolutions in a cycle.” Without an express prohibition, the word \emph{yugaravibhagaṇāḥ} would have a number just as the word \emph{khyughṛ} does.}
\Pr{\AtKey{eA02.95-97}}{\hyperlink{oA02.95-97}{\color{Ochre}}}{Then surely he must give the prohibition. He needn’t. If every letter put into the gītikā rules had a number, this whole treatise would be meaningless.}
\HeadD{How the master came to know}
\Pr{\AtKey{eA02.98-101}}{\hyperlink{oA02.98-101}{\color{Ochre}}}{But how did the true motions of the planets become clear to him when what was at issue lay beyond the reach of the senses? Through Brahmā’s kindness. This is the account handed down to us. By great austerities the master won Brahmā’s kindness. That is how the true motions of the planets became clear to him. There is also this verse,}
\VerseQe{\AtKey{eA02.102}}{In his austerities he grasped what lies beyond the senses and saw poetry that could benefit others. In this he followed the example of Parāśara, the enduring ornament of his line.}
\Pr{\AtKey{eA02.103-106}}{\hyperlink{oA02.103-106}{\color{Ochre}}}{Why Brahmā? Brahmā, the Self-existent, is a store of knowledge. All branches of learning have their source in him. So, for the good of the world, the master composed ten rules in gīti meter setting out the true motions of the planets and 108 āryā stanzas on mathematics, the reckoning of time and the sphere.}
\Pr{\AtKey{eA02.107-108}}{\hyperlink{oA02.107-108}{\color{Ochre}}}{\Leaf{12}The facts that account for the true motion of the planets are there all the time. They are eternal. We come to know them through words, so they have been put into words. A goldsmith takes gold and makes ornaments out of it, bracelets, armlets, earrings and the like. He can break up even a finished ornament and make it into something else. But test the gold by heating it, cutting it, rubbing it on a touchstone and so on, and you won’t find the slightest change in it. Just so, the facts stay the same however you set them out in well-chosen words, figures of speech and a variety of meters.}
\Pr{\AtKey{eA02.109-110}\Mk{mA02.109-110}{18}{18}{0}{0}}{\hyperlink{oA02.109-110}{\color{Ochre}}}{We read this too in what we hear in the Veda, in the Bṛhadāraṇyaka of the Śatapatha. For instance, “A goldsmith takes a little gold and works it into another shape, newer and fairer.” That is how the master learned the substance of this teaching from Brahmā.}
\Pr{\AtKey{eA02.111-113}}{\hyperlink{oA02.111-113}{\color{Ochre}}}{Now others think, “He watched the lights rise, reach the middle of the sky and set. He settled the matter by what he saw and what he could infer, and worked it out with his own intelligence.” That won’t do. We see the lights break through the surface of the Earth and come up in the east, pass little by little beyond the middle of the sky and enter again in the west, breaking through the very surface of the Earth.}
\Pr{\AtKey{eA02.114-115}}{\hyperlink{oA02.114-115}{\color{Ochre}}}{In all that stretch between rising and setting there is nothing in the sky to mark off their course. It is very hard to tell how far the lights move. And until you know how far they move you can’t start calculating, “If they go this far in so much time, how far will they go in such and such a time?” Without knowing the measure and the fruit, you can’t make the calculation. So you don’t know how many revolutions the planets make in a cycle. And if you don’t know their revolutions in a cycle, you don’t know their motion.}
\Pr{\AtKey{eA02.116}}{\hyperlink{oA02.116}{\color{Ochre}}}{Here on Earth we see how a horse, say, moves, and we have the distance and the time along with it. So we can start calculating. The motion of a planet is beyond the senses. There is nothing in the sky to mark off its course, so what we see can’t settle it. How then do we come to see with our own eyes the meetings of planets, the meetings of a planet with a star, eclipses and the like that we learn of from the teaching handed down to us?}
\Pr{\AtKey{eA02.117-119}}{\hyperlink{oA02.117-119}{\color{Ochre}}}{Besides, we see the lights, planets and the rest, break through the very surface of the Earth and come up in the east. Little by little they pass beyond the middle of the sky and set, breaking through the very surface of the Earth. The wind Pravaha sweeps the circle of the lights along. The planets are attached to this circle and go around eastward with a motion of their own. Even so, we see them carried west by the swift motion of the circle of the lights, like an insect riding on a potter’s wheel. So the motion of the circle of the lights is one thing and the eastward motion of the planets another.}
\Pr{\AtKey{eA02.120-122}}{\hyperlink{oA02.120-122}{\color{Ochre}}}{\Leaf{13}How do we know? Because a planet seen in Aśvinī turns up in Bharaṇī and the other asterisms that stand one east of the other on the circle of the stars. You don’t see it in Revatī and the others that stand one west of the other. So, since the circle of the lights and the planets have different motions, we can infer that they reach different places at rising and setting. That is why we say the master learned this teaching through the kindness of Brahmā.}
\Pr{\AtKey{eA02.123-125}}{\hyperlink{oA02.123-125}{\color{Ochre}}}{“But a planet always stands in some relation to the stars and the stars stay still, so we can infer the motion of the planet.” That won’t do either. There are many asterisms, and a planet traverses them one after another in all sorts of ways. The circles of latitude and declination carry it south, north and through the middle, near and far. As its motion changes it may rise, set, turn back and turn forward again all in the very same asterism. The motion of a planet varies like that, and the motion we infer by calculation is uniform. So the master learned this teaching through the kindness of Brahmā.}
\Pr{\AtKey{eA02.126-129}\Mk{mA02.126-129}{19}{20}{0}{0}}{\hyperlink{oA02.126-129}{\color{Ochre}}}{Besides, the motion of the planets varies with the differences in longitude and geographical latitude. For instance, Laṅkā has no latitude, so day and night are always equal at Laṅkā and for the people of Rohaṇa and Siṃhala who live near Laṅkā. North of there the day grows longer and the night shorter. South of there the night grows longer and the day shorter. Even an eclipse of the Sun, depending on latitude and longitude, is partial in one place, total in another, and in another place there is no eclipse at all. An eclipse of the Moon takes place here one ghaṭī into the night. Observers one ghaṭī of longitude farther west report it at the close of day. Those who have gone east report an eclipse of the Moon when it is high in the sky.}
\Pr{\AtKey{eA02.130-134}\Mk{mA02.130-134}{21}{21}{0}{0}}{\hyperlink{oA02.130-134}{\color{Ochre}}}{Thus the motion of the planets varies with their rising, their passage through the middle of the sky, their setting, the succession of their meetings with the stars and so on. The differences in longitude and latitude make it vary all the more. With all these different forms, you can’t arrive at it by the principles of calculation. And who is there to keep watch over things of this kind as they take place now here, now there, now at one time, now at another? The longest-lived man lives 100 years. Even he can’t see at once the motions of the planets that take place together at many different longitudes and latitudes as the planets meet one star after another and so on. So the master learned this teaching through the kindness of Brahmā. And he will say:}
\VerseQe{\AtKey{eA02.136}\Mk{mA02.136}{22}{22}{0}{0}}{Through the kindness of Brahmā, with my own intelligence for a boat, I drew up the finest jewel of good knowledge from the ocean of the knowledge of good and bad, where it had sunk.}
\HeadD{The course of the lights and the Veda}
\Pr{\AtKey{eA02.137-141}\Mk{mA02.137-141}{23}{23}{0}{0}}{\hyperlink{oA02.137-141}{\color{Ochre}}}{\Leaf{14}This teaching about the lights has not only been handed down to us. It is also a limb of the Veda. “Therefore a Brahmin is to study the Veda with its six limbs without asking what he gets by it.” Of the six limbs the course of the lights comes first. Why does it come first? Because even people who have never studied the sounds of speech or any of the rest study the Vedas at first under a teacher’s direction, and there is nothing wrong with the way they learn them. But people who haven’t learned the course of the lights don’t know the times the Veda gives for the offerings. Now the study of sounds tells us the places, the organs and the efforts that go into making the sounds:}
\VerseQe{\AtKey{eA02.143}\Mk{mA02.143}{24}{24}{0}{0}}{The sounds have eight places, the chest, the throat, the head, the root of the tongue, the teeth, the nose, the lips and the palate.}
\Pr{\AtKey{eA02.144-148}}{\hyperlink{oA02.144-148}{\color{Ochre}}}{And so on. When we speak, the sounds come out of the mouth quite naturally, each with its own place, organ and effort. There is no other way they come out. “\emph{A}, the \emph{k} group, \emph{h} and the final breath are sounds of the throat. \emph{Ṛ}, the \emph{ṭ} group, \emph{r} and \emph{ṣ} are sounds of the roof of the mouth.” Say \emph{a}, the \emph{k} group, \emph{h} and the final breath and they come out of the mouth from the region of the throat itself. They don’t come from the roof of the mouth. Say \emph{ṛ}, the \emph{ṭ} group, \emph{r} and \emph{ṣ} and they come from the roof of the mouth itself and nowhere else. Since their places, organs and efforts come of themselves, what is the use of working out their places, organs and efforts?}
\Pr{\AtKey{eA02.149-151}\Mk{mA02.149-151}{25}{25}{0}{0}}{\hyperlink{oA02.149-151}{\color{Ochre}}}{So too, even Brahmins who have never studied grammar study the Vedas and there is nothing wrong with the way they learn them. But people who haven’t studied the course of the lights don’t know the times the Veda gives for the offerings. Grammar, we are told, protects the Vedas. Kings too protect their subjects by keeping bad people in check and helping the good. So, since the Vedas are a body of words, we keep the bad ones in check by weeding them out, and give the good words their due by getting them right. That won’t do either.}
\Pr{\AtKey{eA02.156-160}\Mk{mA02.156-160}{26}{26}{0}{0}}{\hyperlink{oA02.156-160}{\color{Ochre}}}{The Vedas are eternal. The groups of words put into them stand on their own authority, since the language of the Veda follows the usage we find in it. For each and every word recited in the Vedas, even one for which there is no known rule, we have to work out a rule ourselves, taking account of endings, stems, losses, additions, changes of sound and so on. It is not so with the course of the lights. Each and every time for an offering that we find in the Veda is already established there by a rule of calculation.}
\Pr{\AtKey{eA02.161-163}}{\hyperlink{oA02.161-163}{\color{Ochre}}}{Besides, if, on the principle that “the language of the Veda follows the usage we find in it,” you go by just what you find in the Vedas, what use is grammar? As for the explanation of words, it falls short, since we have no explanation word by word of all the verses of the Ṛgveda, the words of the Yajurveda and the chants of the Sāmaveda. As for the study of meters, those who have gone into the meters have set down the meter of the verses, the words of the offerings and the chants, which was fixed all along.}
\Pr{\AtKey{eA02.164-168}}{\hyperlink{oA02.164-168}{\color{Ochre}}}{\Leaf{15}Nobody today sets them to a meter by first composing the words of a poem. Nor can anybody now remake the verses, the words of the offerings and the chants, whose rule allows neither too little nor too much. This is what we hear in the Veda of those who recite the Ṛgveda. “They don’t make the meters a syllable or two short.” We hear of no such way of dealing with the times the Veda gives for the offerings. Without the course of the lights we can’t tell the particular times for the rites of passage, beginning with conception. Take this example from the rites of passage:}
\VerseQe{\AtKey{eA02.170}\Mk{mA02.170}{27}{27}{0}{0}}{When he goes to a woman in this way, while she is lean, he should avoid Maghā and Mūla. With the Moon well placed, by a woman with good signs he may have a learned son.}
\Pr{\AtKey{eA02.171-172}\Mk{mA02.171-172}{28}{29}{0}{0}}{\hyperlink{oA02.171-172}{\color{Ochre}}}{Here those who haven’t studied the course of the lights don’t know when Maghā and Mūla begin and end or when the Moon is well placed or badly placed. “If she fails to conceive, let him fast and dig up the root of the white-flowered siṃhī under Puṣya.” Here those who haven’t studied the course of the lights don’t know when Puṣya begins and ends. So too for the rite for a son. “On the day the Moon joins a male asterism, let him have her fast.” The male asterisms here are Punarvasu, Puṣya, Hasta, Svāti and Śravaṇa. Those who haven’t studied the course of the lights don’t know when these begin and end, whether they are free from harm or their power to do good has been impaired.}
\Lab{\AtKey{eA02.177}}{And again:}
\VerseQe{\AtKey{eA02.178}\Mk{mA02.178}{30}{30}{0}{0}}{Have him named on the tenth or the 12th day, on a day that does good, or at a muhūrta or under an asterism with good qualities.}
\Pr{\AtKey{eA02.179-180}}{\hyperlink{oA02.179-180}{\color{Ochre}}}{Here those who haven’t studied the course of the lights don’t know when a day that does good, an asterism with good qualities or a muhūrta begins and ends.}
\Pr{\AtKey{eA02.181-182}\Mk{mA02.181-182}{31}{31}{0}{0}}{\hyperlink{oA02.181-182}{\color{Ochre}}}{Here is another case. “On the Sun’s northward course, in the half of the month when the Moon is filling out, on a day that does good, let him take the girl’s hand.” “Under the three sets of three asterisms that each begin with an Uttarā.” “Under Svāti, Mṛgaśiras and Rohiṇī.” Those who haven’t studied the course of the lights don’t know when the northward course and the rest begin and end, or the asterisms beginning with the Uttarās, or those that favor the bride and groom. In every branch of the Veda, instructions like these about the days that do good, the asterisms and the muhūrtas for the rites of passage belong to the limb called the course of the lights. You have to learn these things from the very people who know it. You can’t learn them from your teacher’s directions or by their being handed on without a break. So you must study the course of the lights.}
\Pr{\AtKey{eA02.183-185}\Mk{mA02.183-185}{32}{32}{0}{0}}{\hyperlink{oA02.183-185}{\color{Ochre}}}{\Leaf{16}Again, for the opening of the study of the Veda, “Now for the opening of study. When the plants appear, at the full moon of Śrāvaṇa with Śravaṇa, or on the fifth day of Śrāvaṇa with Hasta.” Those who haven’t studied the course of the lights don’t know when the full moon of Śrāvaṇa falls under Śravaṇa or when the fifth day of Śrāvaṇa falls under Hasta. And again, for the close of the study of the Veda, “Let them put aside their lessons under Rohiṇī in Pauṣa or on the middle eighth day.” The same goes for that.}
\Pr{\AtKey{eA02.186}\Mk{mA02.186}{33}{33}{0}{0}}{\hyperlink{oA02.186}{\color{Ochre}}}{Then there is setting up the fires under an asterism. “Let him set them up at that new moon of Vaiśākha. It coincides with Rohiṇī.” Here you have to know well ahead of time that the new moon of Vaiśākha will fall under Rohiṇī, get together the proper materials for setting up the fires and choose the men who will perform the offering. This too belongs to the limb called the course of the lights. You have to learn it from the very people who know it. You can’t learn it from your teacher’s directions or by its being handed on without a break. So you must study the course of the lights.}
\Pr{\AtKey{eA02.187}\Mk{mA02.187}{34}{34}{0}{0}}{\hyperlink{oA02.187}{\color{Ochre}}}{So too we have instructions like “Let him set up the fire under Kṛttikā,” for setting up the fires under an asterism. And “The animal offering every year, in the rains or at the beginnings of the two turns.” Those who know the Veda but haven’t studied the course of the lights don’t know when the two turns begin and end. Again we have such instructions as “Let him make the new-moon and full-moon offerings.” And in the rites of the Veda and the remembered teachings, “Let him give the meal for the ancestors in the second half of the month, or after the fourth day.”}
\VerseQe{\AtKey{eA02.189}\Mk{mA02.189}{35}{35}{0}{0}}{May someone be born in our family who will give us the offering of the 13th day, rice cooked in milk with honey, in the rains and under Maghā.}
\HeadD{When to begin work}
\Pr{\AtKey{eA02.190-191}}{\hyperlink{oA02.190-191}{\color{Ochre}}}{What need is there to say more? You can’t set about any of the rites of the Veda and the remembered teachings that depend on a lunar day or an asterism, whether you have to perform them regularly or perform them for something you want, without the course of the lights. So you must study the course of the lights.}
\Pr{\AtKey{eA02.192-193}}{\hyperlink{oA02.192-193}{\color{Ochre}}}{People in everyday life too set about things that do good only with an eye to the lunar day, the asterism and the muhūrta. Everybody goes to the astrologer with flowers and fruit in hand and asks, “What will happen to me, and when? When shall I set about farming and the like? When shall I appear with an astrologer at my side? When shall I set out on a journey? When shall I see the king? Will things go well for me if I stay here or if I go somewhere else? What work will bear fruit for me if I take it up?” It is once they have learned the answers from the astrologer that people set about things that do good.}
\Pr{\AtKey{eA02.194}}{\hyperlink{oA02.194}{\color{Ochre}}}{\Leaf{17}Even things that do harm. “When shall I set out to burn another country? When shall I march to destroy my enemies? When shall I carry off elephants and horses? When shall I have a town or a village laid waste?” Here too everybody finds out from the astrologer before he acts. Even mlecchas and the like take action only on the strength of the flight and cries of birds, signs and dreams. Whoever has any good fortune says, “I came under an asterism and at a muhūrta that do good.” Whoever has a setback says, “My asterism is under attack. The planets are against me.”}
\par\needspace{98pt}
\Pr{\AtKey{eA02.197}}{\hyperlink{oA02.197}{\color{Ochre}}}{Those who know how to train elephants too set about catching them in an enclosure and the rest of the work with elephants only on the lunar days and under the asterisms given in their own treatise:}
\VerseQe{\AtKey{eA02.198}}{At the breaks in the half month, the lunar days held to be \ldots{} for each \ldots{}}
\Pr{\AtKey{eA02.199}}{\hyperlink{oA02.199}{\color{Ochre}}}{On each of those days they avoid driving the elephants into the enclosure and catching them.}
\VerseQe{\AtKey{eA02.200}\Mk{mA02.200}{36}{36}{0}{0}}{Prajāpati himself named the asterism for elephants. For work with elephants, they say, both Hasta and the hand must be free from fault.}
\par\needspace{98pt}
\Pr{\AtKey{eA02.201-202}}{\hyperlink{oA02.201-202}{\color{Ochre}}}{And so on. So too in the training of horses:}
\VerseQe{\AtKey{eA02.203}\Mk{mA02.203}{37}{37}{0}{0}}{Have all work with horses done under Aśvinī, Revatī, Puṣya, Punarvasu, Svāti, the asterism of Varuṇa, and Hasta.}
\par\needspace{98pt}
\Pr{\AtKey{eA02.204-205}}{\hyperlink{oA02.204-205}{\color{Ochre}}}{And in the treatise on poisons:}
\VerseQe{\AtKey{eA02.206}\Mk{mA02.206}{38}{38}{0}{0}}{A man bitten by a snake under Kṛttikā, Viśākhā, Maghā, Bharaṇī, the Snake’s asterism, Mūla or Ārdrā won’t live.}
\Pr{\AtKey{eA02.207-209}}{\hyperlink{oA02.207-209}{\color{Ochre}}}{\Leaf{18}Even the Āviddhas, the mlecchas, and the rest won’t set out in disregard of good lunar days, asterisms and muhūrtas. They avoid hearing a sneeze, weeping, abuse or a stumble. They avoid seeing a load of grass or wood, salt, bones, a drunk, a madman, a eunuch or a snake. They welcome the sight of white flowers, sweet fruit, sugarcane, bamboo, a woman decked out in fine clothes, a full jar and the like. So for the good of the world we must study the course of the lights. That is the first gītikā rule. 2.}
\par\needspace{306pt}
\HeadC{s2}{The revolutions of the planets}{Verse 3}{The revolutions of the planets}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eA03.1}}{\hyperlink{oA03.1}{\color{Ochre}}}{To show how many revolutions the planets make in a cycle he gives this āryā verse:}
\VerseAr{\AtKey{eA03.2}}{युगरविभगणाः ख्युघृ शशि\\\relax चयगियिङुशुछ्लृ कु ङिशिबुण्लृष्खृ प्राक्\Dn{}\\\relax शनि ढुङ्विघ्व गुरु ख्रि-\\\relax च्युभ कुज भद्लिझ्नुखृ भृगुबुधसौराः\DDn\,३\DDn{}}{yugaravibhagaṇāḥ khyughṛ śaśi\\\relax cayagiyiṅuśuchlṛ ku ṅiśibuṇlṛṣkhṛ prāk\\\relax śani ḍhuṅvighva guru khri-\\\relax cyubha kuja bhadlijhnukhṛ bhṛgubudhasaurāḥ}{In a cycle the Sun makes 4,320,000 revolutions, the Moon 57,753,336, and the Earth 1,582,237,500 eastward. Saturn makes 146,564, Jupiter 364,224, and Mars 2,296,824. Those of Venus and Mercury are the Sun’s.}
\Pr{\AtKey{eA03.3-5}}{\hyperlink{oA03.3-5}{\color{Ochre}}}{Here are the words. \emph{Yugaravibhagaṇāḥ}, the Sun’s revolutions in a cycle, \emph{khyughṛ}, 4,320,000, given without a case ending, \emph{śaśi}, the Moon, likewise without a case ending, \emph{cayagiyiṅuśuchlṛ}, 57,753,336, without a case ending, \emph{ku}, the Earth, likewise without a case ending, \emph{ṅiśibuṇḷṣkhṛ}, 1,582,237,500, without a case ending, \emph{prāk}, eastward, \emph{śani}, Saturn, \emph{ḍhuṅvighva}, 146,564, \emph{guru}, Jupiter, \emph{khricyubha}, 364,224, \emph{kuja}, Mars, \emph{bhadlijhnukhṛ}, 2,296,824. These words from \emph{śani} on too are given without case endings. You see words given without case endings elsewhere too, as in \emph{a i u ṇ, ṛ ḷ k}, \emph{sarva viśva} and so on. Then \emph{bhṛgubudhasaurāḥ}, “Those of Venus and Mercury are the Sun’s.”}
\Pr{\AtKey{eA03.6-8}}{\hyperlink{oA03.6-8}{\color{Ochre}}}{“The Sun’s revolutions in a cycle,” \emph{yugaravibhagaṇāḥ}. Take it apart as \emph{yuge ravibhagaṇāḥ}, the Sun’s revolutions in a cycle, or \emph{yugasya ravibhagaṇāḥ}, the Sun’s revolutions of a cycle. He will tell us what a cycle is in the chapter on the reckoning of time. Now why can’t we take it as a compound of two things joined by “and”? \emph{Yugam ca ravibhagaṇāś ca}, the cycle and the Sun’s revolutions, make \emph{yugaravibhagaṇāḥ}. The cycle is 4,320,000 and the Sun’s revolutions are 4,320,000. And if he named them together like that, he could spare us just what he is going to tell us in the chapter on the reckoning of time.}
\Pr{\AtKey{eA03.11-15}}{\hyperlink{oA03.11-15}{\color{Ochre}}}{\Leaf{19}True. But then we can’t apply the rule of three. Take it as a compound with the seventh or the sixth case and the rule of three works. “If in a cycle of so many days or so many years we get the stated revolutions of the planets, how many do we get in the time given here?” That gives the mean revolutions of the planets and the rest for that time. And with the sixth case, “If for this cycle of so many days or so many years we get the stated revolutions of the planets, how many for the time we want?” That gives us the mean revolutions of the planets and the rest. We can’t get this if the two are joined by “and.”}
\par\needspace{98pt}
\Pr{\AtKey{eA03.16-20}}{\hyperlink{oA03.16-20}{\color{Ochre}}}{Now “revolutions in a cycle” is used here to carry through the whole rule. Once that is in force, just as we have the Sun’s revolutions in a cycle, so we have the Moon’s revolutions in a cycle and so on. Otherwise he would leave it open in what time or for what time these revolutions of the planets are given. So we have to explain it by one or the other of the two compounds, with the sixth or the seventh case, since it is the Sun itself that settles the cycle for the planets. And it has been said:}
\VerseQe{\AtKey{eA03.21}}{Time comes from the meeting of the rounds of the Sun, the stars and the rest at a particular place and time. The division into good and bad comes from the planet. That would be the time we use in practice.}
\Pr{\AtKey{eA03.22-23}}{\hyperlink{oA03.22-23}{\color{Ochre}}}{For what follows too we have to bring in the expression \emph{raviyugabhagaṇāḥ}, “revolutions in a cycle of the Sun,” to carry through the rule. The Moon’s revolutions in a cycle of the Sun, or of a cycle of the Sun.}
\Pr{\AtKey{eA03.24-27}}{\hyperlink{oA03.24-27}{\color{Ochre}}}{How can that be? Even with the other reading, \emph{raviyugabhagaṇāḥ}, if we have a compound with “and,” we can hardly get the sense of the sixth or seventh case, or anything to carry through the rule. In that case take it that he names two things and leaves just one of the identical words standing. \emph{Raviyugabhagaṇāḥ} and \emph{raviyugabhagaṇāḥ} give \emph{raviyugabhagaṇāḥ}. One occurrence of the word \emph{raviyugabhagaṇāḥ} gives us both the cycle of the Sun and the revolutions, and establishes the measure of the Sun’s cycle and revolutions. The second, with the compounds in the sixth and seventh cases, lets us apply the rule of three. In that case we can get this meaning from the word \emph{yugaravibhagaṇāḥ} too. There is no use at all for the other reading.}
\Pr{\AtKey{eA03.28-32}}{\hyperlink{oA03.28-32}{\color{Ochre}}}{How many revolutions does the Sun make in a cycle? Here they are. \emph{Khyughṛ}, “4,320,000.” Both \emph{kh} and \emph{y} are in the square place of \emph{u}, so we have 32 in the square place of \emph{u}. In \emph{ghṛ}, \emph{gh} is in the square place of \emph{ṛ}, so we have 4 in that place. Put them together and we have 43 lots of 100,000 and 20,000. In figures too, 4,320,000.}
\Pr{\AtKey{eA03.33-36}\Mk{mA03.33-36}{39}{39}{0}{0}}{\hyperlink{oA03.33-36}{\color{Ochre}}}{“The Moon 57,753,336,” \emph{śaśi cayagiyiṅuśuchlṛ}. Explain the word “Moon” by joining it to “revolutions in a cycle,” which we already have in force, giving “the Moon’s revolutions in a cycle.” Here too we have the very same two ways of taking the compound. The Moon’s revolutions in a cycle are \emph{cayagiyiṅuśuchlṛ}, 57,753,336. Put the numbers in the square and non-square places just as before. We get 57,753,336. In figures too, 57,753,336.}
\Pr{\AtKey{eA03.40-41}}{\hyperlink{oA03.40-41}{\color{Ochre}}}{“The Earth 1,582,237,500,” \emph{ku ṅiśibuṇḷṣkhṛ}. Just so for the Earth’s revolutions in a cycle. Put them down in their own places just as before and we get 1,582,237,500, in figures 1,582,237,500.}
\Pr{\AtKey{eA03.42-43}\Mk{mA03.42-43}{40}{40}{0}{0}}{\hyperlink{oA03.42-43}{\color{Ochre}}}{\Leaf{20}The stars are fixed to the circle of the stars and are carried west as Pravaha sweeps that circle along. It is as if the stars saw the Earth turning eastward with a motion of its own like a planet. That is the reasoning behind his giving revolutions for the Earth.}
\Pr{\AtKey{eA03.44-47}}{\hyperlink{oA03.44-47}{\color{Ochre}}}{“Eastward.” These planets, the Sun and the rest, go around eastward. Though they are borne away to the west as Pravaha sweeps along the cage of the stars, in their own motion they go due east. Their motion is so slight that it takes some time before we see them getting farther east, like an insect on a potter’s wheel. If they didn’t move eastward we would never see a planet first seen in Aśvinī turn up in Bharaṇī. If they faced west we would see planets first seen in Aśvinī turn up in Revatī. So they do go around eastward, and that is why he says “eastward.”}
\Pr{\AtKey{eA03.51-54}\Mk{mA03.51-54}{41}{41}{0}{0}}{\hyperlink{oA03.51-54}{\color{Ochre}}}{But what use is there in teaching the turns of the stars? He tells us, “The meetings of the Sun and the Earth are civil days.” It is to find the civil days. That won’t do. There is another way of getting the civil days. Even if this were the only way to find the civil days, it still wouldn’t do, because of all it takes to teach it. What does it take to teach it? I will tell you. He teaches the revolutions of the Earth in “the Earth 1,582,237,500,” and the civil days in “the meetings of the Sun and the Earth are civil days.”}
\Pr{\AtKey{eA03.55-58}}{\hyperlink{oA03.55-58}{\color{Ochre}}}{What would you say, then? Just give the number of civil days. That would be a much shorter way. So a single use hardly warrants so much instruction. He says there is another use as well.}
\Pr{\AtKey{eA03.59-61}}{\hyperlink{oA03.59-61}{\color{Ochre}}}{For instance, from the revolutions the Earth has made since the beginning of Kali we can find where every planet stands the moment the junction of Pisces and Aries rises. The sum of the Sun’s turns since the beginning of Kali and the number of days elapsed gives just the revolutions of the Earth since the beginning of Kali. Use them in the rule of three. If the known revolutions of the Earth in a cycle give us the revolutions of the planet we want, beginning at the junction of Pisces and Aries, how many do the Earth’s revolutions since the beginning of Kali give? This gives us the revolutions of the planet we want and so on.}
\Pr{\AtKey{eA03.62-63}}{\hyperlink{oA03.62-63}{\color{Ochre}}}{Or else find where the planets stand at the very moment of sunrise. How? Add the Sun’s revolutions to the number of days elapsed. Set down below them the Sun’s signs and so on for that day. Multiply each in turn by the revolutions of the planet you want. Divide by the respective denominators, 60 and so on, carrying up each result to the line above. Divide as before by the revolutions of the Earth. The quotient gives the whole turns of the planet you want. Multiply the remainder by 12 and so on, add in at each step what was left over on the line below, and divide as before. That gives the signs and so on.}
\Pr{\AtKey{eA03.65}}{\hyperlink{oA03.65}{\color{Ochre}}}{Or else multiply the sum of the Sun’s turns and the number of days by 12 and add the signs the Sun has traversed. With 30, the degrees, and so on. Having done that, set down the quantity with denominator 21,600 and use the rule of three. If the Earth’s revolutions in a cycle give us the revolutions of the planet we want, how many do these revolutions of the Earth with divisor 21,600 give? Divide by the Earth’s revolutions in a cycle multiplied by that 21,600 and you get the revolutions and so on.}
\Pr{\AtKey{eA03.66}}{\hyperlink{oA03.66}{\color{Ochre}}}{\Leaf{21}Or else the multipliers for signs and so on give 12 × 30 × 60. This multiplier equals the divisor 21,600 and they cancel. Multiply the minutes of the Earth’s revolutions by the revolutions of the planet you want. The divisor is just the Earth’s revolutions in a cycle. The result is the minutes of the planet you want.}
\Pr{\AtKey{eA03.67-68}}{\hyperlink{oA03.67-68}{\color{Ochre}}}{“Saturn 146,564,” \emph{śani ḍhuṅvighva}. Just as before, Saturn’s revolutions in a cycle, \emph{ḍhuṅvighva}, are 146,564, in figures too, 146,564. “Jupiter 364,224,” \emph{guru khricyubha}. Just as before, 364,224, in figures too, 364,224. In just the same way, “Mars 2,296,824,” \emph{kuja bhadlijhnukhṛ}, gives 2,296,824, in figures too, 2,296,824.}
\Pr{\AtKey{eA03.72-77}\Mk{mA03.72-77}{42}{42}{0}{0}}{\hyperlink{oA03.72-77}{\color{Ochre}}}{“Those of Venus and Mercury are the Sun’s,” \emph{bhṛgubudhasaurāḥ}. Bhṛgu and Budha together are \emph{bhṛgubudhau}. For those two we have the Sun’s. \emph{Sūryasya ime}, these belong to the Sun, gives \emph{saurāḥ}. Which things? The revolutions. \emph{Bhṛgubudhayoḥ saurāḥ}, the Sun’s for Bhṛgu and Budha, gives \emph{bhṛgubudhasaurāḥ}. The very revolutions the Sun makes are those of Venus and Mercury too, the number \emph{khyughṛ}, 4,320,000. We will explain how each of these numbers of revolutions in a cycle is found when we come to the verse beginning “From the meeting of the Earth and the Sun the maker of day.” That is the second gīti. 3.}
\par\needspace{220pt}
\HeadC{s3}{Apogees, nodes, and the beginning of the count}{Verse 4}{Apogees, nodes, and the beginning of the count}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eA04.1}}{\hyperlink{oA04.1}{\color{Ochre}}}{To tell us how many revolutions the apogees of the planets make in a cycle, he says:}
\VerseAr{\AtKey{eA04.2}}{चन्द्रोच्च र्जुष्खिध बुध\\\relax सुगुशिथृन भृगु जषबिखुछृ शेषार्काः\Dn{}}{candrocca rjuṣkhidha budha\\\relax suguśithṛna bhṛgu jaṣabikhuchṛ śeṣārkāḥ}{The Moon’s apogee makes 488,219, the fast apogee of Mercury 17,937,020, and that of Venus 7,022,388. Those of the others are the Sun’s.}
\Pr{\AtKey{eA04.3}}{\hyperlink{oA04.3}{\color{Ochre}}}{\emph{Candrocca}, the Moon’s apogee, \emph{rjuṣkhidha}, 488,219, \emph{budha}, Mercury, \emph{suguśithṛna}, 17,937,020, \emph{bhṛgu}, Venus, \emph{jaṣabikhuchṛ}, 7,022,388. He gives these without case endings. Then \emph{śeṣārkāḥ}, “Those of the others are the Sun’s.”}
\Pr{\AtKey{eA04.4-7}}{\hyperlink{oA04.4-7}{\color{Ochre}}}{Here too explain the words by joining them to “revolutions in a cycle,” which is still in force. “The Moon’s apogee.” \emph{Candroccasya yugabhagaṇāḥ}, “the revolutions of the Moon’s apogee in a cycle,” gives \emph{candroccayugabhagaṇāḥ}. \emph{Rjuṣkhidha}, 488,219, in figures too, 488,219. “Mercury.” So the revolutions of Mercury’s apogee in a cycle are \emph{suguśithṛna}, 17,937,020, in figures too, 17,937,020. “Venus.” Just so the revolutions of Bhṛgu’s apogee in a cycle are \emph{jaṣabikhuchṛ}, 7,022,388, in figures too, 7,022,388.}
\Pr{\AtKey{eA04.8-9}}{\hyperlink{oA04.8-9}{\color{Ochre}}}{\Leaf{22}Now is the word here \emph{bhṛgu} or \emph{bhṛguja}? Bhṛgu is the name of an honored great seer. His son is Venus, whose revolutions are given here. So he ought to call him \emph{Bhṛguja}, “born of Bhṛgu,” or \emph{Bhārgava}, “a descendant of Bhṛgu.” If the word is \emph{bhṛguja}, that gives us \emph{ṣabikhuchṛ} for the revolutions, 7,022,380. And what we want is \emph{jaṣabikhuchṛ}, 7,022,388.}
\Pr{\AtKey{eA04.10-12}}{\hyperlink{oA04.10-12}{\color{Ochre}}}{Then which are we to understand here, the word \emph{bhṛgu} itself or the word \emph{bhṛguja}? We understand just \emph{bhṛgu}. Why? Because we never hear \emph{bhṛguja} anywhere else. Nowhere in this treatise has the master called Venus \emph{Bhṛguja}.}
\Pr{\AtKey{eA04.13-16}}{\hyperlink{oA04.13-16}{\color{Ochre}}}{Then even though he uses \emph{bhṛgu} in \emph{bhṛgugurubudhaśani} and the like, he ought to have called him \emph{Bhārgava}, since the descendant of Bhṛgu is \emph{Bhārgava}. How can he call him \emph{Bhṛgu}? There is nothing wrong with that. \emph{Bhṛgoḥ apatyam}, a descendant of Bhṛgu, can also give \emph{Bhṛgu}. Take “Babhru, Maṇḍu, Lamaka.” Where you would expect \emph{Bābhravya} for a descendant of Babhru and so on, they say \emph{Babhru}. In just the same way \emph{Māṇḍavya} is \emph{Maṇḍu}. So too \emph{Bhārgava} is \emph{Bhṛgu}.}
\Pr{\AtKey{eA04.17-23}}{\hyperlink{oA04.17-23}{\color{Ochre}}}{“Those of the others are the Sun’s,” \emph{śeṣārkāḥ}. The ones left over, \emph{śeṣāḥ}, are those besides the ones he has named. They are Saturn, Jupiter and Mars. “Of those others,” \emph{śeṣāṇām}. \emph{Arkasya ime}, these belong to the Sun, gives \emph{ārkāḥ}. Which things? The revolutions. \emph{Śeṣāṇām ārkāḥ}, the Sun’s for the others, gives \emph{śeṣārkāḥ}. The revolutions of the apogees of Saturn, Jupiter and Mars are each just equal to 4,320,000.}
\Pr{\AtKey{eA04.24-25}}{\hyperlink{oA04.24-25}{\color{Ochre}}}{The Sun and the other planets have bodies, and we see them going around among the signs. So we can speak of their revolutions. But we never see these things like the Moon’s apogee at all. How can they make revolutions when we can’t see them? Here is the answer. These are the revolutions of the Moon and the rest themselves, each at its own apogee.}
\Pr{\AtKey{eA04.26-31}}{\hyperlink{oA04.26-31}{\color{Ochre}}}{Or else what we are finding here is the true motion of the planets. The means of finding it are the mean planet, the fast apogee, the slow apogee, the circumferences, the Sines and so on. We can find the true motion of the planets by these means and in no other way. It is just as we get a correct word by means of a stem, a suffix, dropping or adding a sound, changing a sound and so on. The same holds here. So the means bring about the end we have in view. There is no fixed rule for them. And it has been said:}
\VerseQe{\AtKey{eA04.33}\Mk{mA04.33}{43}{43}{0}{0}}{What we take up only to put aside again is what we call a means. And a fixed rule for the means needn’t always hold.}
\Pr{\AtKey{eA04.34-35}}{\hyperlink{oA04.34-35}{\color{Ochre}}}{So, since these are just means, there is nothing wrong with that.}
\par\needspace{98pt}
\Pr{\AtKey{eA04.36}}{\hyperlink{oA04.36}{\color{Ochre}}}{\Leaf{23}Now to show us the revolutions of the node he says:}
\VerseAr{\AtKey{eA04.37}}{बुफिनच पातविलोमा}{buphinaca pātavilomā}{The Moon’s node makes 232,226, the other way around.}
\Pr{\AtKey{eA04.38-39}}{\hyperlink{oA04.38-39}{\color{Ochre}}}{Join this to “revolutions in a cycle,” which is still in force, and we have the node’s revolutions the other way around in a cycle. \emph{Buphinaca}, 232,226, in figures too, 232,226. Those are the revolutions. The node is well known to move the other way around, backward. So here those who want to know its forward motion subtract it from a full circle. That gives the forward motion of the node. Subtract that from the Moon. From what is left of the Moon after we subtract the node we find the Moon’s latitude.}
\Pr{\AtKey{eA04.43-45}}{\hyperlink{oA04.43-45}{\color{Ochre}}}{But if the only use we have for putting the node in forward form by subtracting it from a circle is this, then we go to a great deal of trouble. First we have to subtract the node from a circle and then subtract it from the Moon. What do we do, then? Add to the Moon the very node the calculation gives. Since it goes the other way around, adding it amounts to subtracting. From that find the latitude, north or south.}
\Pr{\AtKey{eA04.46-48}}{\hyperlink{oA04.46-48}{\color{Ochre}}}{Why are we told this is the Moon’s node? Surely it belongs to all the planets? No. By elimination this can only be the Moon’s node. He will give the nodes of the planets when he says \emph{navarāṣaha}, “20, 60, 40, 80 and 100.” So the one left over belongs to the Moon alone. But isn’t there the Sun too? Since the Sun has no latitude, it has no node.}
\par\needspace{98pt}
\Pr{\AtKey{eA04.49-50}}{\hyperlink{oA04.49-50}{\color{Ochre}}}{We don’t know at what time, at what place or from what point on the circle of the lights these revolutions of the planets, their apogees and the node began. So to show us that he says:}
\VerseAr{\AtKey{eA04.51}}{बुधाह्न्यजार्कोदयाच्च लङ्कायाम्\DDn\,४\DDn{}}{budhāhny ajārkodayāc ca laṅkāyām}{All this from a Wednesday on, from the beginning of Aries, from sunrise at Laṅkā.}
\Pr{\AtKey{eA04.52}}{\hyperlink{oA04.52}{\color{Ochre}}}{\emph{Budhāhni}, on a Wednesday, \emph{ajārkodayāt}, from Aries and sunrise, \emph{ca}, and, \emph{Laṅkāyām}, at Laṅkā.}
\Pr{\AtKey{eA04.53-54}\Mk{mA04.53-54}{44}{44}{0}{0}}{\hyperlink{oA04.53-54}{\color{Ochre}}}{\emph{Budhasya ahaḥ}, the day of Mercury, gives \emph{budhāhaḥ}. On that day is \emph{budhāhni}. But by the rule “Add \emph{ṭac} after \emph{rājan}, \emph{ahan} and \emph{sakhi}” we should have an ending added to the compound and get \emph{budhāhe}.}
\Pr{\AtKey{eA04.55-59}\Mk{mA04.55-59}{45}{45}{0}{0}}{\hyperlink{oA04.55-59}{\color{Ochre}}}{There is nothing wrong with that. The rule for adding an ending to a compound needn’t always apply. When we say it needn’t always apply we mean it applies in some cases and in others it doesn’t. So \emph{budhāhni} is possible too. “On Mercury’s day.” The day of the week at the start of the most recent Kṛta age was Wednesday. So the count of days from the beginning of the Kṛta age is reckoned from a Wednesday.}
\Pr{\AtKey{eA04.60-64}}{\hyperlink{oA04.60-64}{\color{Ochre}}}{“From the beginning of Aries, from sunrise,” \emph{ajārkodayāt}. \emph{Aja}, the goat, is Aries, \emph{Meṣa}, the ram. \emph{Arkasya udayaḥ}, the rising of the Sun, gives \emph{arkodayaḥ}. \emph{Aja} and \emph{arkodaya} give \emph{ajārkodayaḥ}. He treats the two as one because “any compound of words joined by ‘and’ may be treated as one.” Hence \emph{ajārkodayāt}, from the beginning of Aries and from sunrise.}
\Pr{\AtKey{eA04.65-67}}{\hyperlink{oA04.65-67}{\color{Ochre}}}{From the beginning of Aries as their place in the circle of the stars, at sunrise at Laṅkā, these planets each began to run through their own revolutions. Since they started from the beginning of Aries, there is nothing to add to these planets or subtract from them. Since they started at sunrise, you can shift them to any particular time you like, midnight and so on, by how far each goes in that time. Since they started at Laṅkā, at other places lying east and west of the line from which longitude is counted you subtract and add the correction for longitude. \Leaf{24}The word \emph{ca}, “and,” brings just these things together, “on a Wednesday, from sunrise, at Laṅkā.” That is the third gīti. 4.}
\par\needspace{305pt}
\HeadC{s4}{A day of Ka}{Verse 5}{A day of Ka}{}{}
\Pr{\AtKey{eA05.1}}{\hyperlink{oA05.1}{\color{Ochre}}}{To show how much of a kalpa, a day of Brahmā, of a cycle, and of the time of a Manu has passed and how much is still to come, he says,}
\VerseAr{\AtKey{eA05.2}}{काहो मनवो ढ मनुयु-\\\relax गाः श्ख गतास्ते च मनुयुगाः छ्ना च\Dn{}\\\relax कल्पादेर्युगपादा\\\relax ग च गुरुदिवसाच्च भारतात्पूर्वम्\DDn\,५\DDn{}}{kāho manavo ḍha manuyu-\\\relax gāḥ śkha gatās te ca manuyugāḥ chnā ca\\\relax kalpāder yugapādā\\\relax ga ca gurudivasāc ca bhāratāt pūrvam}{A day of Ka has 14 Manus, and a Manu has 72 cycles. Since the beginning of the day 6 Manus, 27 cycles, and 3 quarters of a cycle had passed before the Thursday of the Bhāratas.}
\Pr{\AtKey{eA05.3}}{\hyperlink{oA05.3}{\color{Ochre}}}{The words are \emph{kāhaḥ}, “a day of Ka,” \emph{manavaḥ}, “Manus,” \emph{ḍha}, 14, given without a case ending, \emph{manuyugāḥ}, “a Manu’s cycles,” \emph{śkha}, 72, again without a case ending, \emph{gatāḥ}, “had passed,” \emph{te}, “they,” \emph{ca}, 6, without a case ending, \emph{manuyugāḥ}, “a Manu’s cycles,” \emph{chnā}, 27, without a case ending, \emph{ca}, “and,” \emph{kalpādeḥ}, “since the beginning of the day,” \emph{yugapādāḥ}, “quarters of a cycle,” \emph{ga}, 3, again without a case ending, \emph{ca}, “and,” \emph{gurudivasāt}, “from Thursday,” \emph{ca}, “and,” \emph{bhāratāt}, “from that of the Bhāratas,” \emph{pūrvam}, “before.”}
\Pr{\AtKey{eA05.4-8}}{\hyperlink{oA05.4-8}{\color{Ochre}}}{Ka is a name of Prajāpati. \emph{Kāha} is Ka’s day, that is, a day of Brahmā. How long is it? “Manus, \emph{ḍha}.” Fourteen Manus make up a day of Ka. In a day of Brahmā fourteen Manus succeed one another.}
\Pr{\AtKey{eA05.9-10}}{\hyperlink{oA05.9-10}{\color{Ochre}}}{How long is the interval from one Manu to the next? “Cycles of a Manu, \emph{śkha}.” The interval from one Manu to the next is 72 cycles.}
\Pr{\AtKey{eA05.11-12}\Mk{mA05.11-12}{46}{47}{0}{0}}{\hyperlink{oA05.11-12}{\color{Ochre}}}{How can you say here that the time of a Manu is 72 cycles? Others think differently: Multiply that by 71 and you have what is called here the time of a Manu. “The interval from one Manu to the next is 71 cycles of the four ages.” What of that? We reply that those who hold this view contradict what they themselves have said. For after making the interval 71 cycles of the four ages, they go on to say, \Leaf{25}Those who know that Brahmā’s day lasts a thousand cycles and that his night ends after a thousand cycles are the people who know day and night.}
\Pr{\AtKey{eA05.20-23}\Mk{mA05.20-23}{48}{48}{0}{0}}{\hyperlink{oA05.20-23}{\color{Ochre}}}{But 71 multiplied by 14 does not give a thousand cycles. That is why we speak of a contradiction. If each interval is 71, how do fourteen such intervals make a thousand cycles? In our reckoning each interval is 72 cycles of the four ages. It follows that Brahmā’s day is 1,008 cycles.}
\Pr{\AtKey{eA05.24-27}\Mk{mA05.24-27}{49}{49}{0}{0}}{\hyperlink{oA05.24-27}{\color{Ochre}}}{How many of those 14 Manus have gone by? He says, “6 Manus had passed.” The letter \emph{ca} tells us how many have passed, that is, 6. How many cycles of the seventh Manu? He says, “27 cycles of a Manu.” Of the seventh Manu 27 cycles have passed. Of the 28th cycle, \emph{ga}, 3 quarters, have passed, the ones called Kṛta, Tretā, and Dvāpara. \emph{Ca}, “and,” fills out the line of verse. “Before the Thursday of the Bhāratas.”}
\Pr{\AtKey{eA05.31-35}}{\hyperlink{oA05.31-35}{\color{Ochre}}}{\emph{Gurudivasaḥ} is \emph{guror divasaḥ}, “the day of Jupiter,” and \emph{gurudivasāt} means “from that day, from Thursday.” And \emph{bhāratāt pūrvam} means “before that of the Bhāratas.” He says quite generally “before the event of the Bhāratas that Thursday marks.” We have to take this to mean “before the beginning of the age of Kali.” Otherwise it would go beyond what the word “before” says. These Manus, these cycles, and these quarters of a cycle have gone by. The word “and” brings just these things together.}
\par\needspace{98pt}
\Pr{\AtKey{eA05.36-37}}{\hyperlink{oA05.36-37}{\color{Ochre}}}{Now are these cycles and quarters of a cycle of equal length or of different lengths? That is what we have to ask. Some say they are of different lengths. For instance:}
\VerseQe{\AtKey{eA05.38}\Mk{mA05.38}{50}{50}{0}{0}}{They say the age called Kṛta lasts 4,000 years. Its twilight lasts as many hundreds of years, and its closing twilight just as long.}
\VerseQe{\AtKey{eA05.39}}{In the other three, with their twilights and closing twilights, the thousands and the hundreds go down by one each time.}
\Pr{\AtKey{eA05.40-43}\Mk{mA05.40-43}{51}{51}{0}{0}}{\hyperlink{oA05.40-43}{\color{Ochre}}}{For us, though, all the quarters of a cycle are of equal length. Otherwise there is no way at all of knowing the past and future motions of the planets. And it is precisely to find out how the planets move that he tells us how much of the cycles and the rest has passed. Take the statement that six Manus have passed. In those 6 Manus 432 cycles have passed. Add the 27 cycles of the seventh Manu and we have 459. We turn these elapsed cycles into years.}
\Pr{\AtKey{eA05.47-49}\Mk{mA05.47-49}{52}{53}{0}{0}}{\hyperlink{oA05.47-49}{\color{Ochre}}}{How so? A cycle has the number of years expressed by \emph{khyughṛ}. Multiplying by \emph{khyughṛ} gives the number of years expressed by “Vasus, eight, Aśvins, Vasus, openings, one” times ten thousand, 1,982,880,000. Add the years of three quarters of the twenty-eighth cycle, “Kṛta, Aśvins, fires” times ten thousand, 3,240,000. The sum is “Suns, seasons, Vasus, openings, one” times ten thousand, 1,986,120,000. That much of Brahmā’s day had elapsed at the beginning of the Kali age.}
\Pr{\AtKey{eA05.50-53}}{\hyperlink{oA05.50-53}{\color{Ochre}}}{\Leaf{26}Add to this the years that have passed in the Kali age and find the number of days elapsed. For this number the days of the week start from Thursday, for the number from the beginning of the Kṛta age from Wednesday, and for the number from the beginning of Kali from Friday. From the instruction “on Wednesday, from sunrise in Aries at Laṅkā” for the beginning of Kṛta, we infer Thursday for the beginning of the day of Brahmā and Friday for the beginning of Kali. When counting from the start of the day of Brahmā or of Kṛta nothing has to be added for any of the planets.}
\Pr{\AtKey{eA05.54-55}}{\hyperlink{oA05.54-55}{\color{Ochre}}}{But when we count the days only from what has passed of the age of Kali, we have to add 3 signs for the Moon’s apogee and 6 signs for its node. How so? Multiply the number of days elapsed up to the end of Dvāpara separately by the revolutions of the node and by those of the Moon’s apogee. Divide by the civil days in a cycle. The quotients are whole circles. Multiply each remainder by 12 and divide by the civil days in a cycle. We get 6 signs for the node and 3 for the Moon’s apogee.}
\Pr{\AtKey{eA05.56-58}}{\hyperlink{oA05.56-58}{\color{Ochre}}}{Or else, if 4 equal quarters of a cycle give the revolutions of the node and those of the Moon’s apogee, how many do 3 of these equal quarters give? That gives the revolutions. Multiply the remainder by 12 and divide by 4 to get the signs. So much for the fourth gītikā rule. 5.}
\HeadC{s5}{Signs, minutes, and yojanas}{Verse 6}{Signs, minutes, and yojanas}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eA06.1}}{\hyperlink{oA06.1}{\color{Ochre}}}{The planets go around on their orbits. How big are those orbits? We have yet to learn that. To tell us, he says:}
\VerseAr{\AtKey{eA06.2}}{शशिराशयष्ठ चक्रं,\\\relax तेंऽशकलायोजनानि य-व-ञ-गुणाः\Dn{}\\\relax प्राणेनैति कलां भं,\\\relax खयुगांशे ग्रहजवो, भवांशेऽर्कः\DDn\,६\DDn{}}{śaśirāśayaṣ ṭha cakraṃ,\\\relax teṃ ‘śakalāyojanāni ya-va-ña-guṇāḥ\\\relax prāṇenaiti kalāṃ bhaṃ,\\\relax khayugāṃśe grahajavo, bhavāṃśe ‘rkaḥ}{The Moon’s revolutions, times 12, give its signs. Multiply these by 30, 60, and 10 in turn to get degrees, minutes, and yojanas. In one breath the circle of the stars moves one minute. The sky’s circumference divided by the cycle gives a planet’s speed. The Sun goes around at a 60th of the circumference of the stars.}
\Pr{\AtKey{eA06.3}}{\hyperlink{oA06.3}{\color{Ochre}}}{The words are \emph{śaśirāśayaḥ}, “the Moon’s signs,” \emph{ṭha}, 12, without a case ending, \emph{cakram}, “a circle,” \emph{te}, “these,” \emph{aṃśakalāyojanāni}, “degrees, minutes, and yojanas,” \emph{ya-va-ña-guṇāḥ}, “multiplied by 30, 60, and 10,” \emph{prāṇena}, “in one breath,” \emph{eti}, “moves,” \emph{kalām}, “one minute,” \emph{bham}, “the circle of the stars,” \emph{khayugāṃśe}, “on the part of the sky given by the cycle,” \emph{grahajavaḥ}, “a planet’s speed,” \emph{bhavāṃśe}, “at a 60th of the circumference of the stars,” \emph{arkaḥ}, “the Sun.”}
\Pr{\AtKey{eA06.4-7}}{\hyperlink{oA06.4-7}{\color{Ochre}}}{By “the Moon” he means the revolutions of the Moon he gave us earlier. We have to turn those revolutions of the Moon into signs. How? He says, “\emph{ṭha}, 12, a circle.” It takes 12 signs to make a circle. Multiply the Moon’s revolutions, called circles, by 12, and you have the signs. We have to turn these signs into degrees, minutes, and yojanas. How? He says, “Multiply these by 30, 60, and 10 in turn to get degrees, minutes, and yojanas.” The signs multiplied by \emph{ya}, 30, give degrees, these multiplied by \emph{va}, 60, give minutes, and these multiplied by \emph{ña}, 10, give yojanas. That gives us this many yojanas for the orbit of the sky.}
\Pr{\AtKey{eA06.12-14}}{\hyperlink{oA06.12-14}{\color{Ochre}}}{\Leaf{27}The orbit of the sky is “sky, air, space, flavors, mountains, arrows, space, twins, mountains, oceans, mountains, Vedas, Suns,” or in figures 12,474,720,576,000. As far as the Sun’s rays light up space on every side, so far extends the circumference of the sphere of the sky, the orbit of the sky. Otherwise how could we give a measure for space, which has no limit?}
\Pr{\AtKey{eA06.15-16}}{\hyperlink{oA06.15-16}{\color{Ochre}}}{A minute of the Moon is 10 yojanas. It is because this is so small that he gave the orbit of the sky by the Moon’s revolutions. We can certainly get it from the revolutions of the others too. Take the Sun, for instance. Turn the Sun’s revolutions in a cycle into minutes and you have 93,312 times 1,000,000, or in figures 93,312,000,000. A minute of the Sun is 133 yojanas and 12,389 parts out of 18,000 of a yojana. We can write it in figures too, 133 12,389/18,000. Multiply the Sun’s minutes in a cycle by these yojanas and parts of a yojana and you have the yojanas of the orbit of the sky.}
\Pr{\AtKey{eA06.20-22}}{\hyperlink{oA06.20-22}{\color{Ochre}}}{For Saturn too, a minute is 3,940 yojanas and 17,800 parts out of 36,641, in figures 3,940 17,800/36,641. Multiply Saturn’s minutes in a cycle by these and you have just the same number of yojanas for the orbit of the sky. In this way we get the yojanas of the orbit of the sky from the revolutions of the others too.}
\Pr{\AtKey{eA06.23-24}}{\hyperlink{oA06.23-24}{\color{Ochre}}}{“In one breath the circle of the stars moves one minute.” But surely we are talking about orbits here? What has “In one breath the circle of the stars moves one minute” to do with orbits?}
\Pr{\AtKey{eA06.25-27}\Mk{mA06.25-27}{54}{55}{0}{0}}{\hyperlink{oA06.25-27}{\color{Ochre}}}{There is nothing wrong with that. These are rules. And in rules some things bear on the subject in hand and some do not. Rules take all sorts of forms. \emph{Prāṇena}, “in one breath,” means in one exhalation. \emph{Eti}, “moves,” means goes. \emph{Kalām}, “one minute,” means \emph{liptām}, the other word for a minute. \emph{Bham} means the circle of the stars. Swept along by Pravaha, the circle of the stars goes one minute in the time it takes to breathe out once.}
\Pr{\AtKey{eA06.30-34}}{\hyperlink{oA06.30-34}{\color{Ochre}}}{The circle of the stars has 21,600 minutes. It goes all the way around in a day and night. A day and night has just as many breaths, 21,600. So the minutes of the circle of the stars and the breaths are equal in number. That is why, when we work out a shadow and the like, we use the breaths themselves to find the Sines and so on. In the chapter on the reckoning of time I will explain at length how the circle of the stars and the day and night both begin at sunrise.}
\Pr{\AtKey{eA06.35-38}}{\hyperlink{oA06.35-38}{\color{Ochre}}}{To show us the orbits of the planets he says, “The sky’s circumference divided by the cycle gives a planet’s speed.” \emph{Kha}, “sky,” stands for the orbit of the sky given earlier. By the word “cycle” we understand the revolutions of the planets in a cycle. If “cycle” here in “the sky’s circumference divided by the cycle gives a planet’s speed” meant the cycle itself, then, since there is just one cycle, all the planets would have just one orbit.}
\Pr{\AtKey{eA06.39-44}}{\hyperlink{oA06.39-44}{\color{Ochre}}}{\emph{Khayugāṃśaḥ} is \emph{khasya yugāṃśaḥ}, the share of the sky given by the cycle. Divide the orbit of the sky by the revolutions each planet makes in a cycle. The quotient is that share. \emph{Tasmin yugāṃśe}, “on that share given by the cycle.” \emph{Grahajavaḥ} is \emph{grahāṇāṃ javaḥ}, “the speed of the planets.” \emph{Java} means \emph{vegaḥ}, speed, or in other words motion. On that length of circumference the planets go around, each with its own particular motion. Divide the orbit of the sky by each planet’s revolutions in a cycle and you have each planet’s own orbit. How? By a calculation with the rule of three.}
\Pr{\AtKey{eA06.47-48}\Mk{mA06.47-48}{56}{56}{0}{0}}{\hyperlink{oA06.47-48}{\color{Ochre}}}{Where he says “In 60 solar years” he will tell us that in 4,320,000 solar years all the planets cover as many yojanas as there are in the orbit of the sky. So if this many revolutions of the planet we want in a cycle give the orbit of the sky, what does one revolution give? That gives us its own orbit.}
\Pr{\AtKey{eA06.49-50}}{\hyperlink{oA06.49-50}{\color{Ochre}}}{\Leaf{28}“The Sun goes around at a 60th of the circumference of the stars.” \emph{Bhavāṃśaḥ} is \emph{bhasya vāṃśaḥ}, the part of \emph{bha}, the stars, given by \emph{va}, 60. The Sun’s orbit is \Fr{1}{60} of the circumference of the stars.}
\Pr{\AtKey{eA06.51-54}}{\hyperlink{oA06.51-54}{\color{Ochre}}}{How can he say the Sun’s orbit is \Fr{1}{60} of the orbit of the stars when we have yet to find the orbit of the stars? He is not giving the Sun’s orbit here. What then? The orbit of the stars. How? The Sun’s orbit we have here is \Fr{1}{60} of the orbit of the stars. We already have the Sun’s orbit from “The sky’s circumference divided by the cycle gives a planet’s speed.” If that is \Fr{1}{60} of the orbit of the stars, how much is the whole orbit of the stars? Multiply by 60, and you have the size of that orbit of the stars.}
\Pr{\AtKey{eA06.55-57}}{\hyperlink{oA06.55-57}{\color{Ochre}}}{It is “Vasus, sky, air, zero, flavors, Aśvins, Rāmas, mountains, Moon,” or in figures 173,260,008. You see, there are different ways of giving a calculation. Sometimes he gives the whole quantity, sometimes part of it. Here we infer the whole quantity from one part of it, \Fr{1}{60}.}
\par\needspace{98pt}
\Pr{\AtKey{eA06.58-59}}{\hyperlink{oA06.58-59}{\color{Ochre}}}{From the orbits of any planets we choose we find their hypotenuses in yojanas. We reason like this:}
\VerseQe{\AtKey{eA06.60}\Mk{mA06.60}{57}{57}{0}{0}}{Four more than 100, times 8, and 62,000 as well.}
\Pr{\AtKey{eA06.61-63}\Mk{mA06.61-63}{58}{58}{0}{0}}{\hyperlink{oA06.61-63}{\color{Ochre}}}{If that circumference gives a radius of 10,000, what radius does the circumference of the orbit we want give? That gives the radius of that orbit in yojanas. This itself is the hypotenuse in yojanas. To find the true hypotenuse of the planet, correct this one. If the Radius in minutes gives this many yojanas for the hypotenuse, how many yojanas do we get from the distance between the Earth and the star-planet, that is, from the hypotenuse found by repeating until nothing changes? That gives the true hypotenuse in yojanas. So much for the fifth gītikā rule. 6.}
\HeadC{s6}{How large the Earth, the Sun, and the Moon are}{Verse 7}{How large the Earth, the Sun, and the Moon are}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eA07.1-3}}{\hyperlink{oA07.1-3}{\color{Ochre}}}{He spoke of “yojanas.” How long are these yojanas? We have yet to learn that. To tell us that and to give the diameters of the Earth and the planets, he says:}
\VerseAr{\AtKey{eA07.4}}{नृषि योजनं, ञिला भू-\\\relax व्यासोऽर्केन्द्वोर्घ्रिञा गिण, क मेरोः\Dn{}\\\relax भृगु-गुरु-बुध-शनि-भौमाः\\\relax शशि-ङ-ञ-ण-न-मांशकाः, समार्कसमाः\DDn\,७\DDn{}}{nṛṣi yojanaṃ, ñilā bhū-\\\relax vyāso ‘rkendvor ghriñā giṇa, ka meroḥ\\\relax bhṛgu-guru-budha-śani-bhaumāḥ\\\relax śaśi-ṅa-ña-ṇa-na-māṃśakāḥ, samārkasamāḥ}{A yojana is 8,000 men high. The diameter of the Earth is 1,050 yojanas, that of the Sun 4,410, that of the Moon 315, and that of Meru 1. Venus, Jupiter, Mercury, Saturn, and Mars are a 5th, a 10th, a 15th, a 20th, and a 25th part of the Moon. The years are years of the Sun.}
\Pr{\AtKey{eA07.5}}{\hyperlink{oA07.5}{\color{Ochre}}}{\Leaf{29}The words are \emph{nṛṣi}, “8,000 men,” without a case ending, \emph{yojanam}, “a yojana,” \emph{ñilā}, 1,050, without a case ending, \emph{bhūvyāsaḥ}, “the diameter of the Earth,” \emph{arkendvoḥ}, “of the Sun and the Moon,” \emph{ghriñā}, 4,410, \emph{giṇa}, 315, and \emph{ka}, 1, all given without case endings, \emph{meroḥ}, “of Meru,” \emph{bhṛgu-guru-budha-śani-bhaumāḥ}, “Venus, Jupiter, Mercury, Saturn, and Mars,” \emph{śaśi-ṅa-ña-ṇa-na-māṃśakāḥ}, “a 5th, a 10th, a 15th, a 20th, and a 25th part of the Moon,” \emph{samāḥ}, “years,” \emph{arkasamāḥ}, “years of the Sun.”}
\Pr{\AtKey{eA07.6-9}\Mk{mA07.6-9}{59}{59}{0}{0}}{\hyperlink{oA07.6-9}{\color{Ochre}}}{\emph{Nṛṣi} is \emph{nṛṇāṃ ṣi}, 8,000 men. “A yojana is \emph{nṛṣi}” means just this, that a yojana is 8,000 men high. \emph{Puruṣaḥ}, “a man,” \emph{dhanuḥ}, “a bow,” \emph{daṇḍaḥ}, “a staff,” and \emph{naraḥ}, “a man,” are all words for the same measure. So what this says is that 8,000 bows make a yojana. In yojanas of this size “the diameter of the Earth is 1,050.” \emph{Ñilā} is 1,050. \emph{Ñilā bhūvyāsaḥ} means that the diameter of the Earth is exactly \emph{ñilā}, 1,050. \emph{Vyāsaḥ}, \emph{viṣkambhaḥ}, and \emph{vistaraḥ} are all words for diameter.}
\Pr{\AtKey{eA07.13-15}\Mk{mA07.13-15}{60}{62}{0}{0}}{\hyperlink{oA07.13-15}{\color{Ochre}}}{Others take a different view. Start with the diameter of Jambūdvīpa. From there on the seas and the islands are each twice as wide as the one before. On this reckoning, they say, the diameter of the Earth is the sum of all the terms of a series of 14 terms, each twice the one before. In the chapter on the sphere I will examine this too at length and show why we cannot accept it. There too I will teach another way, how to find the circumference of the Earth in yojanas from the elevation of the pole. Now in the Purāṇa the distance between Gaṅgādvāra and Kumārī is said to be 1,000 yojanas. That is not what we see for ourselves. Take the distance between Laṅkā and Ujjayinī. It is 200 yojanas.}
\Pr{\AtKey{eA07.19-22}}{\hyperlink{oA07.19-22}{\color{Ochre}}}{Kumārī lies a long way north of Laṅkā. So the distance between Kumārī and Ujjayinī falls short even of 200 yojanas. From Ujjayinī to Gaṅgādvāra it is not even as much as 100 yojanas. That way the distance between Gaṅgādvāra and Kumārī falls short even of 300 yojanas. How can anybody speak of 1,000?}
\Pr{\AtKey{eA07.23-24}}{\hyperlink{oA07.23-24}{\color{Ochre}}}{Others again think the Earth must be very large because there are so many other lands. We hear, for instance, of lands like Pāraśava, the chief mountain ranges, and Kuru, with distances reckoned in hundreds of yojanas. From this they conclude that the Earth is very large.}
\Pr{\AtKey{eA07.25-28}}{\hyperlink{oA07.25-28}{\color{Ochre}}}{That does not follow either. The Earth is round like a ball. These countries lie all around the circle that runs over its surface, so all this is quite possible. Or else the yojanas we hear of there are small ones, since we are told that people travel some 20 yojanas in a single day. So the diameter of the Earth is just as great as he says.}
\Pr{\AtKey{eA07.29-31}}{\hyperlink{oA07.29-31}{\color{Ochre}}}{We can find the diameter of the Earth by calculation too. Here is how. At an eclipse of the Sun on the last lunar day we know the true lunar day for both the eastern and the western half of the sky. On that last lunar day 4 nāḍikās are subtracted or added at sunrise and sunset. At that time the Sine of the zenith distance is the Radius. With the mean motion, the Sun’s parallax in longitude is 3 minutes 56 seconds and the Moon’s 52 minutes 30 seconds.}
\Pr{\AtKey{eA07.34-36}}{\hyperlink{oA07.34-36}{\color{Ochre}}}{\Leaf{30}For both the Sun and the Moon work backward. Multiply each one’s hypotenuse in yojanas by its own minutes of parallax in longitude and divide by the Sine of the zenith distance in longitude, which is equal to the Radius. We get the radius of the Earth separately from the Sun and from the Moon. Twice that is the diameter of the Earth. So the master was quite right to say “the diameter of the Earth is 1,050.”}
\Pr{\AtKey{eA07.37-39}\Mk{mA07.37-39}{63}{63}{0}{0}}{\hyperlink{oA07.37-39}{\color{Ochre}}}{\emph{Arkaḥ} and \emph{induḥ}, the Sun and the Moon, together are \emph{arkendū}. “Of the two” is \emph{arkendvoḥ}. Carry over “diameter” and we have \emph{ghriñā}, 4,410, for the diameter of the Sun, and \emph{giṇa}, 315, for the Moon. These are the diameters of the Sun and the Moon in yojanas. Since we work in minutes, we turn the diameter into minutes. If its own hypotenuse in yojanas gives the minutes of the Radius, how many minutes do we get for the diameter in yojanas? That gives the diameter in minutes, the mean diameter with the mean hypotenuse in yojanas, the true diameter with the true one. “Of Meru 1.” Meru has a diameter of 1 yojana. I will speak of this too at the verse “Meru measures only 1 yojana.”}
\Pr{\AtKey{eA07.44-46}}{\hyperlink{oA07.44-46}{\color{Ochre}}}{“Venus, Jupiter, Mercury, Saturn, and Mars.” \emph{Bhṛguś ca guruś ca budhaś ca śaniś ca bhaumaś ca}, “Venus and Jupiter and Mercury and Saturn and Mars,” gives \emph{bhṛgugurubudhaśanibhaumāḥ}. Surely here too we ought to have the genitive, “the diameter of Venus, Jupiter, Mercury, Saturn, and Mars,” \emph{bhṛgugurubudhaśanibhaumānām}?}
\Pr{\AtKey{eA07.47-49}}{\hyperlink{oA07.47-49}{\color{Ochre}}}{No. When we mean to distinguish one thing from another we use the genitive, which marks that distinction. When we have no such distinction in mind the genitive does not come in. Say somebody tells somebody else, “Look at the disk of the Sun.” He has spoken of the Sun as something apart from the disk, or of the disk as something apart from the Sun. But when he means to make no distinction, the very disk is the Sun. Take this:}
\VerseQe{\AtKey{eA07.53}\Mk{mA07.53}{64}{64}{0}{0}}{Never look at the Sun as it rises or as it sets.}
\Pr{\AtKey{eA07.54-56}}{\hyperlink{oA07.54-56}{\color{Ochre}}}{And so on. It is just the same here. He speaks of the planets as one with their disks. “A 5th, a 10th, a 15th, a 20th, and a 25th part of the Moon.” Venus, Jupiter, Mercury, Saturn, and Mars are the parts \emph{ṅa}, \emph{ña}, \emph{ṇa}, \emph{na}, and \emph{ma} of the diameter of the Moon just given. Venus is a \emph{ṅa} part, \Fr{1}{5} of the Moon’s diameter, Jupiter a \emph{ña} part, \Fr{1}{10}, Mercury a \emph{ṇa} part, \Fr{1}{15}, Saturn a \emph{na} part, \Fr{1}{20}, and Mars a \emph{ma} part, \Fr{1}{25}.}
\Pr{\AtKey{eA07.60-61}}{\hyperlink{oA07.60-61}{\color{Ochre}}}{These are the diameters of the planets in yojanas on the scale of the Moon’s orbit. Why doesn’t he just give the yojanas that would come out on the scale of each planet’s own orbit? This is what the master has in mind. Suppose he gave the diameters of the planets in yojanas worked out on their own orbits. Then, to find the diameters in minutes, we would have to use as divisors the true hypotenuses in yojanas worked out on their own orbits, and likewise to find the minutes of parallax in longitude and in latitude.}
\Pr{\AtKey{eA07.62-65}\Mk{mA07.62-65}{65}{65}{0}{0}}{\hyperlink{oA07.62-65}{\color{Ochre}}}{\Leaf{31}That way the planets would not have the slightest parallax in longitude or latitude. And yet we see differences in their parallax in longitude and latitude. That is why he shows us the divisors here. How? By “a 5th, a 10th, a 15th, a 20th, and a 25th part of the Moon.” When we turn the Moon’s diameter in yojanas into minutes, the divisor is the Moon’s hypotenuse in yojanas. So we multiply this divisor by 5, 10, and so on. With each such denominator the Moon’s diameter becomes that of Venus or one of the others. For Venus we have 315/171,885, for Jupiter 315/343,770, for Mercury 315/515,655, for Saturn 315/687,540, and for the son of the Earth 315/859,425.}
\Pr{\AtKey{eA07.70-72}}{\hyperlink{oA07.70-72}{\color{Ochre}}}{Multiply the numerator on top by the Radius and divide by the denominator. The result is the mean diameter of the planet in minutes. To get the true values, multiply each denominator by the distance between the Earth and the star-planet in question and divide by the Radius. That gives the true denominators. At conjunctions of planets those same numbers are the divisors for the zenith distance in longitude and the zenith distance of the ecliptic for each, both multiplied by the Earth’s radius. The results are the minutes of parallax in longitude and latitude.}
\Pr{\AtKey{eA07.73-76}}{\hyperlink{oA07.73-76}{\color{Ochre}}}{He will speak of four measures of time, solar, civil, sidereal, and lunar. Now we have yet to learn which measure to use in this treatise, so he says, “The years are years of the Sun.” \emph{Samā} means a year. In this treatise the years are solar years. We have to work with the solar year here. To put this very point beyond doubt he will say “In 60 solar years” and so on. So much for the sixth gītikā rule. 7.}
\HeadC{s7}{Declination and latitudes}{Verse 8}{Declination and latitudes}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eA08.1-2}}{\hyperlink{oA08.1-2}{\color{Ochre}}}{As these planets go around on their own orbits we see them turn off to the north and south of the equator. To let us know how far, he says:}
\VerseAr{\AtKey{eA08.3}}{भापक्रमो ग्रहांशाः,\\\relax शशिविक्षेपोऽपमण्डलात् झार्धम्\Dn{}\\\relax शनि-गुरु-कुज ख-क-गार्धं,\\\relax भृगु-बुध ख, स्चाङ्गुलो घहस्तो ना\DDn\,८\DDn{}}{bhāpakramo grahāṃśāḥ,\\\relax śaśivikṣepo ‘pamaṇḍalāt jhārdham\\\relax śani-guru-kuja kha-ka-gārdhaṃ,\\\relax bhṛgu-budha kha, scāṅgulo ghahasto nā}{The greatest declination of the planets is 24 degrees. The Moon’s greatest latitude from the ecliptic is 4\,\Fr{1}{2} degrees. The greatest latitudes of Saturn, Jupiter, and Mars are 2, 1, and 1\,\Fr{1}{2} degrees, and those of Venus and Mercury are both 2 degrees. A man is 96 fingerbreadths high, or 4 cubits.}
\Pr{\AtKey{eA08.4}}{\hyperlink{oA08.4}{\color{Ochre}}}{The words are \emph{bhāpakramaḥ}, “the greatest declination is 24,” \emph{grahāṃśāḥ}, “degrees of the planets,” \emph{śaśivikṣepaḥ}, “the Moon’s latitude,” \emph{apamaṇḍalāt}, “from the ecliptic,” \emph{jhārdham}, “half of 9,” \emph{śani-guru-kuja}, “Saturn, Jupiter, and Mars,” \emph{kha-ka-gārdham}, “2, 1, and half of 3,” \emph{bhṛgu-budha}, “Venus and Mercury,” \emph{kha}, 2, \emph{scāṅgulaḥ}, “96 fingerbreadths high,” \emph{ghahastaḥ}, “4 cubits high,” \emph{nā}, “a man.”}
\Pr{\AtKey{eA08.5-9}}{\hyperlink{oA08.5-9}{\color{Ochre}}}{\Leaf{32}\emph{Bha} is 24. \emph{Bhāpakramaḥ} means that the declination is just \emph{bha}. As a planet goes east, the distance it goes south or north of the equatorial line is its declination. Whose declination is this and what are the 24? He says, “degrees of the planets.” They are the degrees of the Sun and the other planets, 30ths of a sign. In Aries, Taurus, and Gemini, in that order, a planet goes 24 degrees north of the equatorial line. In Cancer, Leo, and Virgo it comes back over just those degrees of declination in reverse order. To the south it goes through Libra, Scorpio, and Sagittarius in order, and back over the same degrees in reverse order in Capricorn, Aquarius, and Pisces.}
\Pr{\AtKey{eA08.11}}{\hyperlink{oA08.11}{\color{Ochre}}}{Why bring in the word “planets” here? To make sure these degrees of declination apply to every one of the planets. Otherwise they might apply to only some of them.}
\Pr{\AtKey{eA08.12-13}}{\hyperlink{oA08.12-13}{\color{Ochre}}}{No. The planets are already under discussion here. Since they are the subject in hand, the degrees belong to the planets alone and to nothing else. He really does have to say “planets.” He gives degrees of latitude from the ecliptic. The Moon goes half of 9 degrees away from the ecliptic. So too Saturn, Jupiter, Mars, Venus, and Mercury each go their own number of degrees away. Since he gives degrees of latitude from the ecliptic for the Moon and the others, we might take the degrees of declination too to belong just to the Moon and the others, leaving the Sun out. Once he says “planets,” we know the degrees of declination belong to all of them.}
\Pr{\AtKey{eA08.19-22}}{\hyperlink{oA08.19-22}{\color{Ochre}}}{“The Moon’s greatest latitude from the ecliptic is 4\,\Fr{1}{2} degrees.” \emph{Śaśivikṣepaḥ} is \emph{śaśino vikṣepaḥ}, “the Moon’s latitude.” It is “from the ecliptic.” \emph{Apamaṇḍala} is short for \emph{apakramamaṇḍala}, the circle of declination. From that circle the Moon has latitude to the north or south. Declination is to the north or south of the equator. Then there is the ecliptic, and latitude is to the north or south of that. “Half of 9.” The letter \emph{jha} gives 9. \emph{Jhārdham} is \emph{jhasya ardham}, half of \emph{jha}. The Moon’s latitude is half a degree short of 5 degrees. The other planets too have their latitudes from that same ecliptic.}
\Pr{\AtKey{eA08.26-27}}{\hyperlink{oA08.26-27}{\color{Ochre}}}{“Saturn, Jupiter, and Mars, 2, 1, and 1\,\Fr{1}{2}.” For Saturn, Jupiter, and Mars in that order, Saturn’s latitude is \emph{kha}, 2 degrees, Jupiter’s \emph{ka}, 1 degree, and Mars’s \emph{gārdham}. The letter \emph{ga} gives 3 degrees. \emph{Gārdham} is \emph{gasya ardham}, half of \emph{ga}, 1\,\Fr{1}{2} degrees.}
\Pr{\AtKey{eA08.28-30}\Mk{mA08.28-30}{66}{66}{0}{0}}{\hyperlink{oA08.28-30}{\color{Ochre}}}{“Venus and Mercury both 2.” Venus and Mercury have a latitude of \emph{kha}, 2 degrees. If he had said “Venus, Mercury, and Saturn, 2,” he could have saved himself one \emph{kha}. Why did the master give \emph{kha} twice in two separate places? I will tell you. He wanted to show that there are separate calculations. The calculation of latitude for Saturn, Jupiter, and Mars is one thing and that for Venus and Mercury another. The very fact that he gives them separately tells us that there are two calculations.}
\Pr{\AtKey{eA08.31-34}}{\hyperlink{oA08.31-34}{\color{Ochre}}}{In “A yojana is 8,000 men high” he spoke simply of a man. He did not tell us how many fingerbreadths or how many cubits high that man was. That is why he says, “96 fingerbreadths high.” The letter \emph{sa} gives 90 and \emph{ca} gives 6. \emph{Scāṅgulaḥ} means 96 fingerbreadths high. We learn the measure of a fingerbreadth from the definitions in mathematics, “Eight barleycorns measured across their middles make a fingerbreadth,” and so on. \emph{Ghahastaḥ}, “4 cubits high,” is \emph{caturhastaḥ}, four cubits high. \emph{Nā}, “a man,” is \emph{puruṣaḥ}, a man.}
\Pr{\AtKey{eA08.38-41}}{\hyperlink{oA08.38-41}{\color{Ochre}}}{\Leaf{33}But surely he ought to have said all this just where he says “A yojana is 8,000 men high”? This is what he has in mind. At a conjunction of any planets we choose, the distance between them comes out in minutes of latitude. Turn these into fingerbreadths and cubits to find out how far apart the two planets are. Even so you still have to know how many minutes make a fingerbreadth. Here you have to work it out for yourself, drawing on your skill in calculating the motions of the planets day by day. To give you a rough idea, I will tell you what I have observed for myself: At a conjunction a minute is a quarter of a fingerbreadth. Or go by what you see with your own eyes. So much for the seventh gītikā rule. 8.}
\HeadC{s8}{Where the nodes and the slow apogees stand}{Verse 9}{Where the nodes and the slow apogees stand}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eA09.1-3}}{\hyperlink{oA09.1-3}{\color{Ochre}}}{We work out the Moon’s latitude counting from the Moon’s node. But where do we start to work out the latitudes of the planets? We do not know, since he has not given their nodes. So to give the degrees of their nodes and the degrees of the slow apogees he says:}
\VerseAr{\AtKey{eA09.4}}{बुध-भृगु-कुज-गुरु-शनि न-व-\\\relax रा-ष-ह गत्वांशकान् प्रथमपाताः\Dn{}\\\relax सवितुरमीषां च तथा\\\relax द्वा-ञखि-सा-ह्दा-ह्ल्य-खिच्य मन्दोच्चम्\DDn\,९\DDn{}}{budha-bhṛgu-kuja-guru-śani na-va-\\\relax rā-ṣa-ha gatvāṃśakān prathamapātāḥ\\\relax savitur amīṣāṃ ca tathā\\\relax dvā-ñakhi-sā-hdā-hlya-khicya mandoccam}{The first nodes of Mercury, Venus, Mars, Jupiter, and Saturn have gone 20, 60, 40, 80, and 100 degrees. Likewise the slow apogee of the Sun stands at 78 degrees, and those of the same five at 210, 90, 118, 180, and 236.}
\Pr{\AtKey{eA09.5}}{\hyperlink{oA09.5}{\color{Ochre}}}{The words are \emph{budha-bhṛgu-kuja-guru-śani}, “Mercury, Venus, Mars, Jupiter, and Saturn,” given without a case ending, \emph{na-va-rā-ṣa-ha}, “20, 60, 40, 80, 100,” again without a case ending, \emph{gatvā}, “having gone,” \emph{aṃśakān}, “degrees,” \emph{prathamapātāḥ}, “first nodes,” \emph{savituḥ}, “of the Sun,” \emph{amīṣām}, “of these,” \emph{ca}, “and,” \emph{tathā}, “likewise,” \emph{dvā}, 78, \emph{ñakhi}, 210, \emph{sā}, 90, \emph{hdā}, 118, \emph{hlya}, 180, \emph{khicya}, 236, all these from \emph{dvā} on again without case endings, and \emph{mandoccam}, “slow apogee.”}
\Pr{\AtKey{eA09.6-8}}{\hyperlink{oA09.6-8}{\color{Ochre}}}{The group of words \emph{budha-bhṛgu-kuja-guru-śani}, “Mercury, Venus, Mars, Jupiter, Saturn,” has no case ending. In rules we have to supply what the grammar calls for. We have to do that here too. What do we supply? The case ending that shows what we are talking about, \emph{budha-bhṛgu-kuja-guru-śanīnām}, “of Mercury, Venus, Mars, Jupiter, and Saturn.” To these planets beginning with Mercury belong the degrees beginning with \emph{na}. In order, for Mercury \emph{na}, 20, for Venus \emph{va}, 60, for Mars \emph{rā}, 40, for Jupiter \emph{ṣa}, 80, and for Saturn \emph{ha}, 100. Having gone these degrees, the first nodes of Mercury, Venus, Mars, Jupiter, and Saturn stand there.}
\Pr{\AtKey{eA09.12-15}}{\hyperlink{oA09.12-15}{\color{Ochre}}}{\Leaf{34}He says “first nodes” to leave out the second nodes. Without “first nodes” the term would apply to both nodes alike. Then we would have no way of deciding how to find the latitude and the rest, since from the first node on the planets have latitude to the north, and from the second node on to the south. As has been said: From the first node on the Moon has latitude to the north of the ecliptic, and from the second node on it has latitude to the south again.}
\Pr{\AtKey{eA09.18-20}}{\hyperlink{oA09.18-20}{\color{Ochre}}}{Add 6 signs to these very nodes and they become the second nodes. Here he says, “The first nodes have gone so many degrees.” If the planets’ nodes moved, it would be right to say that the first nodes stand there after going these degrees. They certainly do move, these nodes of the planets. Otherwise the very words “having gone so many degrees” would make no sense. If these nodes of the planets move, why doesn’t the master give their revolutions in a cycle as he does for the Moon’s node? Besides, if they moved, the latitudes of the planets would not come out right.}
\Pr{\AtKey{eA09.23-24}\Mk{mA09.23-24}{67}{67}{0}{0}}{\hyperlink{oA09.23-24}{\color{Ochre}}}{Their motion is exceedingly small. Even in a long time it mounts up only a little. Since the difference is so slight, the latitudes do agree with what we see. And in telling us that the nodes move the master has told us their motion too, since “we can tell what the masters have in mind from a hint, a gesture, a blink of the eye, or a long string of rules.” So in this very wording of the rule, in teaching that the nodes of the planets move, he has pointed us straight to the separate verse for their revolutions in a cycle. Otherwise there would have been no point in telling us that they move. The elders remember the number of their revolutions in a cycle because the teaching has come down without a break. It goes like this:}
\VerseQe{\AtKey{eA09.28}}{The number of years in a cycle of the nodes is 357,502,248 times 100. Ārya is said to have given it in a separate verse.}
\VerseQe{\AtKey{eA09.29}}{In order they complete one, three, two, four and five revolutions. In every case reckon their motion from the time elapsed since the beginning of the day of Brahmā.}
\Pr{\AtKey{eA09.30-32}\Mk{mA09.30-32}{68}{68}{0}{0}}{\hyperlink{oA09.30-32}{\color{Ochre}}}{Here is the calculation. The total up to the end of the year count from the beginning of the day of Brahmā was given in the words “space, fires, mountains, Rāmas, Suns, flavors, Vasus, openings, Moon,” or in digits 1,986,123,730. Multiply by the revolutions of the nodes, starting with Mercury’s, and divide by their respective cycle. We obtain the positions of the nodes in revolutions and their subdivisions.}
\Pr{\AtKey{eA09.33-35}}{\hyperlink{oA09.33-35}{\color{Ochre}}}{\Leaf{35}For all of them the measure of the cycle of the nodes is “space, sky, eight, Kṛta, two, two, air, arrows, mountains, arrows, fires,” or in figures 35,750,224,800. In these years of the cycle Mercury’s node goes through one revolution, Venus’s three, Mars’s two, Jupiter’s four, and Saturn’s five. The degrees found for each of the nodes are just the ones given in the text. For Jupiter and Saturn we get this same amount and a sixtieth of a second of arc more.}
\Pr{\AtKey{eA09.36-38}\Mk{mA09.36-38}{69}{69}{0}{0}}{\hyperlink{oA09.36-38}{\color{Ochre}}}{Here is another way of taking it. “Mercury, Venus, Mars, Jupiter, Saturn.” Give this group of words the nominative plural ending and read \emph{budha-bhṛgu-kuja-guru-śanayaḥ}, “Mercury, Venus, Mars, Jupiter, and Saturn.” The sense is that, having gone \emph{na}, 20, \emph{va}, 60, \emph{rā}, 40, \emph{ṣa}, 80, and \emph{ha}, 100 degrees from the very first speck of Aries, they stand at their first nodes. Here “what stands in a place goes by the name of the place.” Take “the stands are shouting.” The people in the stands are shouting, and we say “the stands are shouting.” In just the same way here he has called the very planets standing at their first nodes “first nodes.” On this reading the degrees are exactly as given. These nodes do not move.}
\Pr{\AtKey{eA09.42-44}\Mk{mA09.42-44}{70}{70}{0}{0}}{\hyperlink{oA09.42-44}{\color{Ochre}}}{Some say they move, but we attach no importance to it. It makes scarcely any difference even over a very long time. By the end of the age of Kali it comes to 3 minutes for Saturn’s node, no difference at all. And when the age of Kali comes to an end, the whole world sinks back. When the world has sunk back, another world comes forth. What will happen then we do not know. And in the meantime there is no difference to speak of, nothing to tell one from the other.}
\Pr{\AtKey{eA09.45-47}}{\hyperlink{oA09.45-47}{\color{Ochre}}}{Even what the master said was meant to show that the science itself and its methods have been handed down without a break. Otherwise, since time has no end, even so small a motion of theirs would add up to something large. And we could have no way of knowing it otherwise. That is why he gives the revolutions of the nodes in a cycle.}
\HeadD{The planets’ slow apogees}
\Pr{\AtKey{eA09.48-50}}{\hyperlink{oA09.48-50}{\color{Ochre}}}{“Of the Sun and of these.” \emph{Savituḥ} is \emph{ādityasya}, “of the Sun.” And “of these” means of the planets Mercury, Venus, Mars, Jupiter, and Saturn. These are the degrees of the slow apogees. How exactly? For the Sun \emph{dvā}, 78 degrees, for Mercury \emph{ñakhi}, 210, for Venus \emph{sā}, 90, for Mars \emph{hdā}, 118, for Jupiter \emph{hlya}, 180, and for Saturn the slow apogee is \emph{khicya}, 236 degrees. These degrees give the slow apogee of each of these planets separately.}
\Pr{\AtKey{eA09.51-53}\Mk{mA09.51-53}{71}{71}{0}{0}}{\hyperlink{oA09.51-53}{\color{Ochre}}}{\Leaf{36}But there are several slow apogees. Surely it ought to be \emph{mandoccāni}, “slow apogees”? No. He puts it in general terms here. Take “Preservation, change, what has been handed down, ease, and freedom from doubt are the purpose, \emph{prayojanam}.” It is just the same here with “78, 210, 90, 118, 180, and 236, the slow apogee.”}
\Pr{\AtKey{eA09.54-56}\Mk{mA09.54-56}{72}{72}{0}{0}}{\hyperlink{oA09.54-56}{\color{Ochre}}}{Here we have a fast apogee and a slow apogee. The one that moves fast is the fast apogee. The one that has no motion at all is the slow apogee. How so? I will tell you. In ordinary life we say “Devadatta is fast.” Whoever goes more quickly is fast. “Yajñadatta is slow.” Whoever goes more slowly is slow. So here too the apogee whose motion is very much faster than the planet’s is the fast apogee. The one whose motion is slower than the planet’s is the slow apogee. This makes good sense for the planets too.}
\Pr{\AtKey{eA09.61-62}}{\hyperlink{oA09.61-62}{\color{Ochre}}}{Why then did he leave out the motion of the slow apogee? I will tell you. It is so small that the master attaches no importance to it here. Even in a long time it makes no difference at all. Besides, we know from the unbroken line of teaching that the master did give it in a separate verse. Or we can take it that the slow apogees of the Sun and the others stand where they are “having gone so many degrees.” Otherwise the word “likewise” would have no point. Just as the first nodes of Mercury and the others stand where they are after going the degrees beginning with \emph{na}, so the slow apogees of the Sun and the others stand where they are after going the degrees beginning with \emph{dvā}.}
\par\needspace{98pt}
\Pr{\AtKey{eA09.66-67}}{\hyperlink{oA09.66-67}{\color{Ochre}}}{Since the motions of these slow apogees are so small, the master gave them just by a count of years. What I give here is just what he said, as we know it from the unbroken line of teaching:}
\VerseQe{\AtKey{eA09.68}}{For the Sun with the blazing rays the cycle of the apogee is given as 119,167,416 years multiplied by the cube of 10. In that time it goes through 13 revolutions in succession.}
\VerseQe{\AtKey{eA09.69}}{For the son of the Moon they give 238,334,832 years multiplied by 100 for the cycle, and just 7 revolutions.}
\VerseQe{\AtKey{eA09.70}}{For Venus the cycle is 7,944,494,400 years and for Jupiter half that. Each of the two goes through one revolution.}
\VerseQe{\AtKey{eA09.71}}{The cycle of Saturn’s apogee is 178,751,124,000 years. That of Mars is twice as long. The two of them go through 59 revolutions each.}
\VerseQe{\AtKey{eA09.72}}{\Leaf{37}The motions of the slow apogees, reckoned from the beginning of the day of Brahmā, have been explained here by Bhāskara on the strength of the word “having gone.”}
\Pr{\AtKey{eA09.73-74}}{\hyperlink{oA09.73-74}{\color{Ochre}}}{For example, to find these apogees, take the time elapsed from the beginning of the day of Brahmā up to the end of the year count, “space, fires, mountains, Rāmas, Suns, flavors, Vasus, openings, Moon,” or 1,986,123,730 years. Multiply by the respective numbers of revolutions of the slow apogees and divide by the years in their respective cycles. This gives the positions of the slow apogees, starting with the Sun’s, in signs, degrees and so on.}
\Pr{\AtKey{eA09.75-76}\Mk{mA09.75-76}{73}{73}{0}{0}}{\hyperlink{oA09.75-76}{\color{Ochre}}}{For these too the difference is slight even by the end of the age of Kali. Even Saturn’s slow apogee gains only 7 minutes, which makes no appreciable difference to the result. What I said about the nodes of the planets, about passing on the science without a break, applies here too. So much for the eighth gītikā rule. 9.}
\par\needspace{306pt}
\HeadC{s9}{The circles in the odd quadrants}{Verse 10}{The circles in the odd quadrants}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eA10.1}}{\hyperlink{oA10.1}{\color{Ochre}}}{To give the circumferences for the slow and fast apogees he says:}
\VerseAr{\AtKey{eA10.2}\Mk{mA10.2}{74}{74}{0}{0}}{झार्धानि मन्दवृत्तं\\\relax शशिनश्छ, ग-छ-घ-ढ-छ-झ यथोक्तेभ्यः\Dn{}\\\relax झा-ग्ड-ग्ला-र्ध-द्ड तथा\\\relax शनि-गुरु-कुज-भृगु-बुधोच्चशीघ्रेभ्यः\DDn\,१०\DDn{}}{jhārdhāni mandavṛttaṃ\\\relax śaśinaś cha, ga-cha-gha-ḍha-cha-jha yathoktebhyaḥ\\\relax jhā-gḍa-glā-rdha-dḍa tathā\\\relax śani-guru-kuja-bhṛgu-budhoccaśīghrebhyaḥ}{In halves of 9 degrees, the slow circle of the Moon is 7, and those of the others, in the order in which they were named, are 3, 7, 4, 14, 7, and 9. From the fast apogees those of Saturn, Jupiter, Mars, Venus, and Mercury are likewise 9, 16, 53, 59, and 31.}
\Pr{\AtKey{eA10.3}}{\hyperlink{oA10.3}{\color{Ochre}}}{The words are \emph{jhārdhāni}, “halves of 9,” \emph{mandavṛttam}, “the slow circle,” \emph{śaśinaḥ}, “of the Moon,” \emph{cha}, 7, \emph{ga}, 3, \emph{cha}, 7, \emph{gha}, 4, \emph{ḍha}, 14, \emph{cha}, 7, and \emph{jha}, 9, all given without case endings, \emph{yathoktebhyaḥ}, “from those named in order,” \emph{jhā-gḍa-glā-rdha-dḍa}, “9, 16, 53, 59, 31,” without a case ending, \emph{tathā}, “likewise,” and \emph{śani-guru-kuja-bhṛgu-budhoccaśīghrebhyaḥ}, “from the fast apogees of Saturn, Jupiter, Mars, Venus, and Mercury.”}
\Pr{\AtKey{eA10.4-7}\Mk{mA10.4-7}{75}{75}{0}{0}}{\hyperlink{oA10.4-7}{\color{Ochre}}}{“Halves of 9.” \emph{Jhārdhāni} is \emph{jhasya ardhāni}, halves of \emph{jha}. Take half of \emph{jha} as the unit in which to measure the circles of the slow and fast apogees he is about to give. He uses the singular, \emph{mandavṛttam}, “the slow circle.” By the principle that “the sentence is complete for each one separately,” the slow circle of the Moon is \emph{cha}, 7 halves of \emph{jha}, 31\,\Fr{1}{2} degrees. “From those named in order” takes in the Sun, Mercury, Venus, Mars, Jupiter, and Saturn in the order in which he gave the degrees of the slow apogees. For the Sun \emph{ga}, 3 halves of \emph{jha}, 13\,\Fr{1}{2} degrees. For Mercury \emph{cha}, 7 halves of \emph{jha}, 31\,\Fr{1}{2} degrees. For Venus \emph{gha}, 4 halves of \emph{jha}, 18 degrees.}
\Pr{\AtKey{eA10.12-14}}{\hyperlink{oA10.12-14}{\color{Ochre}}}{For Mars \emph{ḍha}, 14 halves of \emph{jha}, 63 degrees. For Jupiter \emph{cha}, 7 halves of \emph{jha}, 31\,\Fr{1}{2} degrees. For Saturn \emph{jha}, 9 halves of \emph{jha}, 40\,\Fr{1}{2} degrees. \Leaf{38}“From those named in order.” \emph{Yathoktam} is \emph{yathā uktam}, “as stated.” \emph{Tebhyaḥ}, “from those,” gives \emph{yathoktebhyaḥ}, “from those stated.” And we mean from the slow apogees of the Sun and the others. But surely here we ought to have the genitive, the case that marks a relation, \emph{yathoktānām}, “of those stated”? No.}
\Pr{\AtKey{eA10.19-21}}{\hyperlink{oA10.19-21}{\color{Ochre}}}{The ablative \emph{yathoktebhyaḥ}, “from those stated,” tells us to take the position in signs and so on with the slow apogee subtracted, or the signs by which it exceeds the slow apogee. From these signs and so on we form the Sines part by part, and these circumferences are the multipliers for them. The very words “from those stated” tell us to subtract the slow apogee from the planet’s mean place. To add up the Sines for what is left we use the rule of three. And the point of correcting the circumferences is to make the rule of three work out.}
\Pr{\AtKey{eA10.22-25}\Mk{mA10.22-25}{76}{76}{0}{0}}{\hyperlink{oA10.22-25}{\color{Ochre}}}{If this is the Sine for a circumference of 360 degrees, what Sine do we get for the circumference of the planet we want? That very Sine is called the base result or the upright result. Divide the circumference of 360 degrees by half of \emph{jha}. The circumferences of the planets given above are divided by half of \emph{jha} too. So when we work with multiplier and divisor both divided by half of \emph{jha}, the divisor for the Sine we want is 80. The multipliers are the circumferences in the numbers given by the letters above.}
\Pr{\AtKey{eA10.26-28}}{\hyperlink{oA10.26-28}{\color{Ochre}}}{The circumferences for the fast apogees. For Saturn \emph{jhā}, 9 halves of \emph{jha}, 40\,\Fr{1}{2} degrees. For Jupiter \emph{gḍa}, 16 halves of \emph{jha}, 72 degrees. For Mars \emph{glā}, 53 halves of \emph{jha}, 238\,\Fr{1}{2} degrees. For Venus \emph{rdha}, 59 halves of \emph{jha}, 265\,\Fr{1}{2} degrees. For Mercury \emph{dḍa}, 31 halves of \emph{jha}, 139\,\Fr{1}{2} degrees. “From the fast apogees of Saturn, Jupiter, Mars, Venus, and Mercury.” \emph{Śani-guru-kuja-bhṛgu-budhānām uccaśīghrāḥ} means “the apogees fast of Saturn, Jupiter, Mars, Venus, and Mercury.” \emph{Tebhyaḥ}, “from those,” gives \emph{śani-guru-kuja-bhṛgu-budhoccaśīghrebhyaḥ}.}
\Pr{\AtKey{eA10.33-35}}{\hyperlink{oA10.33-35}{\color{Ochre}}}{The master should have said \emph{śīghroccebhyaḥ}, “from the fast apogees.” By giving it the other way around, \emph{uccaśīghrebhyaḥ}, “from the apogees fast,” he shows us that we have to subtract the planet from the fast apogee. From the remainder of this subtraction we get the Sines. With these we use the rule of three as before. Earlier the master named the planets in order of increasing slowness. We see that the Moon is faster than all the others. The Sun is slower than the Moon, Mercury slower than the Sun, and then Venus, Mars, Jupiter, and Saturn are each slower in turn.}
\Pr{\AtKey{eA10.38-40}}{\hyperlink{oA10.38-40}{\color{Ochre}}}{Here, though, the order is one of increasing speed, Saturn, Jupiter, Mars, Venus, Mercury. Beginning with Saturn each of these is faster than the one before. So much for the ninth gītikā rule. 10.}
\par\needspace{322pt}
\HeadC{s10}{The circles in the even quadrants}{Verse 11}{The circles in the even quadrants}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eA11.1}}{\hyperlink{oA11.1}{\color{Ochre}}}{To let us know the measures of the circumferences for these same slow and fast apogees in the second and fourth quadrants he says:}
\VerseAr{\AtKey{eA11.2}}{मन्दात् ङ-ख-द-ज-डा\\\relax वक्रिणां द्वितीये पदे चतुर्थे च\Dn{}\\\relax जा-ण-क्ल-छ्ल-झ्नोच्चा-\\\relax च्छीघ्रात् , गियिङश कुवायुकक्ष्यान्त्या\DDn\,११\DDn{}}{mandāt ṅa-kha-da-ja-ḍā\\\relax vakriṇāṃ dvitīye pade caturthe ca\\\relax jā-ṇa-kla-chla-jhnoccā-\\\relax cchīghrāt, giyiṅaśa kuvāyukakṣyāntyā}{In the second and in the fourth quadrant the slow circles of those that turn back are 5, 2, 18, 8, and 13, and those from the fast apogees are 8, 15, 51, 57, and 29. The outermost orbit of the Earth’s wind is 3,375 yojanas.}
\Pr{\AtKey{eA11.3}}{\hyperlink{oA11.3}{\color{Ochre}}}{\Leaf{39}The words are \emph{mandāt}, “from the slow one,” \emph{ṅa}, 5, \emph{kha}, 2, \emph{da}, 18, \emph{ja}, 8, \emph{ḍā}, 13, these without case endings, \emph{vakriṇām}, “of those that turn back,” \emph{dvitīye}, “second,” \emph{pade}, “in the quadrant,” \emph{caturthe}, “fourth,” \emph{ca}, “and,” \emph{jā}, 8, \emph{ṇa}, 15, \emph{kla}, 51, \emph{chla}, 57, \emph{jhna}, 29, these without case endings, \emph{uccāt}, “from the apogee,” \emph{śīghrāt}, “that is fast,” \emph{giyiṅaśa}, 3,375, without a case ending, \emph{kuvāyukakṣyā}, “the orbit of the Earth’s wind,” \emph{antyā}, “outermost.”}
\Pr{\AtKey{eA11.4-6}}{\hyperlink{oA11.4-6}{\color{Ochre}}}{“From the slow one.” Just as before, these multipliers called circumferences are for the Sine we get from the signs and so on after subtracting the slow apogee. And as before we measure them in halves of \emph{jha}. For Mercury \emph{ṅa}, 5 halves of \emph{jha}, 22\,\Fr{1}{2} degrees, and for Venus \emph{kha}, 2 halves of \emph{jha}, 9 degrees. For Mars \emph{da}, 18 halves of \emph{jha}, 81 degrees. For Jupiter \emph{ja}, 8 halves of \emph{jha}, 36 degrees. For Saturn \emph{ḍā}, 13 halves of \emph{jha}, 58\,\Fr{1}{2} degrees.}
\Pr{\AtKey{eA11.10-14}}{\hyperlink{oA11.10-14}{\color{Ochre}}}{“In the second and in the fourth quadrant \ldots{} of those that turn back.” \emph{Vakriṇaḥ} are those that have a backward motion. By saying “those that turn back” he leaves out the Moon and the Sun, since neither of them has any backward motion. Those that turn back are Mercury, Venus, Mars, Jupiter, and Saturn. These are their circumferences. “In the second and in the fourth quadrant.” By the general rule the circumferences he gave earlier would apply in all four quadrants. For the second and fourth quadrants of these planets he gives these circumferences as an exception. The earlier circumferences apply everywhere except in the second and fourth quadrants. The word “and” takes the two together, in the second quadrants and in the fourth quadrants.}
\Pr{\AtKey{eA11.20-22}}{\hyperlink{oA11.20-22}{\color{Ochre}}}{Or take “those that turn back in the second quadrant” together. These planets beginning with Mercury turn back in the second quadrant. That is, they go backward.}
\Pr{\AtKey{eA11.23}}{\hyperlink{oA11.23}{\color{Ochre}}}{But he says they turn back in the second quadrant just after he mentions the slow apogee. It would follow that we are to look for the backward motion in the second quadrant from the slow apogee. That is not what we want.}
\Pr{\AtKey{eA11.24-27}\Mk{mA11.24-27}{77}{77}{0}{0}}{\hyperlink{oA11.24-27}{\color{Ochre}}}{No. He says in general terms that Mercury and the others turn back in the second quadrant. We bring it down to the particular case by the principle that “general instructions come to rest in a particular case.” What particular case? We look for this backward motion of Mercury and the others in the second quadrant from the fast apogee. That is the particular case. And it has been said: \Leaf{40}Forward from the slow apogee and backward from the fast apogee. “And in the fourth.” These circumferences are the multipliers in the second and fourth quadrants. Elsewhere too we find the backward motion placed in just the second quadrant:}
\VerseQe{\AtKey{eA11.34}}{In the first they come into view. Once in the second quadrant they all go backward. In the third quadrant they go forward again and in the fourth they set.}
\Pr{\AtKey{eA11.35-36}}{\hyperlink{oA11.35-36}{\color{Ochre}}}{“8, 15, 51, 57, and 29.” These are the circumferences in the second and fourth quadrants from the fast apogee. For Saturn \emph{jā}, 8 halves of \emph{jha}, 36 degrees. For Jupiter \emph{ṇa}, 15 halves of \emph{jha}, 67\,\Fr{1}{2} degrees. For Mars \emph{kla}, 51 halves of \emph{jha}, 230 degrees less \Fr{1}{2}. For Venus \emph{chla}, 57 halves of \emph{jha}, 256\,\Fr{1}{2} degrees. For Mercury \emph{jhna}, 29 halves of \emph{jha}, 130\,\Fr{1}{2} degrees.}
\Pr{\AtKey{eA11.42-43}}{\hyperlink{oA11.42-43}{\color{Ochre}}}{“From the apogee, the fast one.” Here too the master should have said \emph{śīghroccāt}, “from the fast apogee.” By putting it the other way around, \emph{uccāc chīghrāt}, “from the apogee that is fast,” he shows us that we have to subtract the planet from the fast apogee. And his mention of four quadrants gives us four operations. First comes the operation for the slow apogee, then the fast operation, the slow operation again, and then the fast operation. From this we get the true planet. For the Sun and the Moon he gives just one circumference each, so there is just one operation each.}
\Pr{\AtKey{eA11.47-49}}{\hyperlink{oA11.47-49}{\color{Ochre}}}{Now suppose somebody wants to do the calculation without Sines. For him he says, “The outermost orbit of the Earth’s wind is 3,375 yojanas.” The orbit of the Earth’s wind measures 3,375. \emph{Kuḥ} is the Earth. \emph{Kuvāyuḥ} is the wind that belongs to the Earth. This is its outermost orbit. Beyond the sky marked off by the wind’s orbit of this size, a wind keeps to its course. That wind, Pravaha, steadily turns this circle of the stars. On the near side of the sky bounded by the orbit of the Earth’s wind, winds with no fixed course blow this way and that.}
\Pr{\AtKey{eA11.52-54}\Mk{mA11.52-54}{78}{79}{0}{0}}{\hyperlink{oA11.52-54}{\color{Ochre}}}{Here is the calculation for the planets by the orbit of the Earth’s wind. Subtract the degrees you want from the degrees of half a circle and multiply the remainder by those very degrees you want. Set the product down twice. Subtract one copy from 12 times the orbit of the Earth’s wind. A quarter of what is left is the divisor. Multiply the copy you set aside by the greatest result and divide by the divisor. The quotient is the result you want. And I have said in my work on calculation:}
\VerseQe{\AtKey{eA11.56}}{Here in brief is the calculation without the numbers beginning with 225. Subtract the degrees of the base from the degrees of half a circle.}
\VerseQe{\AtKey{eA11.57}}{Multiply the degrees of the base by what remains, write the product twice, and subtract one copy from 40,500. Multiply the other copy by the greatest result and divide by a quarter of what the subtraction left.}
\VerseQe{\AtKey{eA11.58}}{\Leaf{41}That gives the whole result for base and upright, or for the Sine and the Versed Sine.}
\Pr{\AtKey{eA11.59}}{\hyperlink{oA11.59}{\color{Ochre}}}{So much for the tenth gītikā rule. 11.}
\par\needspace{305pt}
\HeadC{s11}{The differences of the Sines}{Verse 12}{The differences of the Sines}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eA12.1}}{\hyperlink{oA12.1}{\color{Ochre}}}{All the calculations for the planets here depend on half-chords. To show us the half-chords he says:}
\VerseAr{\AtKey{eA12.2}\Mk{mA12.2}{80}{80}{0}{0}}{मखि भखि फखि धखि णखि ञखि\\\relax ङखि हस्झ स्ककि किष्ग श्घकि किघ्व\Dn{}\\\relax घ्लकि किग्र हक्य धकि किच\\\relax स्ग झश ङ्व क्ल प्त फ छ कलार्धज्याः\DDn\,१२\DDn{}}{makhi bhakhi phakhi dhakhi ṇakhi ñakhi\\\relax ṅakhi hasjha skaki kiṣga śghaki kighva\\\relax ghlaki kigra hakya dhaki kica\\\relax sga jhaśa ṅva kla pta pha cha kalārdhajyāḥ}{The half-chords in minutes increase successively by 225, 224, 222, 219, 215, 210, 205, 199, 191, 183, 174, 164, 154, 143, 131, 119, 106, 93, 79, 65, 51, 37, 22, and 7.}
\Pr{\AtKey{eA12.3-7}}{\hyperlink{oA12.3-7}{\color{Ochre}}}{The syllables beginning with \emph{makhi} are explained by the mere recitation of them. “Half-chords in minutes.” \emph{Kalārdhajyāḥ} is to be taken as \emph{kalāś ca tā ardhajyāś ca}. They are both minutes and half-chords. These chords are measured in minutes of arc. Since it is half-chords that we use in this science, he has given the half-chord alone. 12.}
\par\needspace{306pt}
\HeadC{s12}{What the ten g\81\053tis give}{Verse 13}{What the ten gītis give}{}{}
\Pr{\AtKey{eA13.1}}{\hyperlink{oA13.1}{\color{Ochre}}}{He now shows the fruit of understanding the rule in ten gītis.}
\VerseAr{\AtKey{eA13.2}}{दशगीतिकसूत्रमिदं\\\relax भूग्रहचरितं भपञ्जरे ज्ञात्वा\Dn{}\\\relax ग्रहभगणपरिभ्रमणं\\\relax स याति भित्त्वा परं ब्रह्म\DDn\,१३\DDn{}}{daśagītikasūtram idaṃ\\\relax bhūgrahacaritaṃ bhapañjare jñātvā\\\relax grahabhagaṇaparibhramaṇaṃ\\\relax sa yāti bhittvā paraṃ brahma}{Whoever understands this rule in ten gītis, the course of the planets here on earth within the cage of stars, breaks through the circuit of the planets and stars and reaches the highest brahman.}
\Pr{\AtKey{eA13.3-4}}{\hyperlink{oA13.3-4}{\color{Ochre}}}{Here he includes the gītikā verse of definitions along with the ten gītikā verses. This rule of the ten gītikā verses is “how the planets move here on Earth.” \Leaf{42}“On Earth” means in this world. Since this very rule of the ten gītikā verses sets down how the planets move, it is itself called “how the planets move.” Or else he has put it so for convenience, since it is the means of knowing how the planets move. “How the planets move here on Earth” is how the planets move in this world. Since the rule of the ten gītikā verses contains no account of how the planets move in any other world, he says “how the planets move here on Earth.”}
\Pr{\AtKey{eA13.9-10}}{\hyperlink{oA13.9-10}{\color{Ochre}}}{“Having understood within the cage of stars.” The cage of stars is the sphere. Once he understands the course of the planets on that sphere, he breaks through the path along which the planets and stars go round and reaches the highest brahman. For the sphere is the means by which one grasps the true motions of the planets. Whoever knows on the sphere the whole course of the planets set out in the rule in ten gītis reaches the highest brahman. 13}
\VerseQe{\AtKey{eA13.12}}{Bhāskara has explained the meanings of the rules in the ten gītikā verses so that even those slow to understand may grasp them fully. After all, we all strive to see everyone fare equally well.}
\Colo{\AtKey{eA13.13}}{Here ends the explanation of the rules in the ten gītikā verses in Bhāskara’s work.}
\HeadB{ganita}{Mathematics}{Mathematics}{The second chapter of the \emph{Āryabhaṭīya}}{गणितपादः}{}
\HeadC{s13}{Bowing to Brahm\81\001, and what mathematics is}{Verse 1}{Bowing to Brahmā, and what mathematics is}{}{}
\VerseQe{\AtKey{eG01.1}}{\Leaf{43}Homage to Śiva. At the mere recollection of his name good comes to gods, asuras and human beings and ill departs. The crowns of Kṛṣṇa and the lotus-born one brush against his two lotus feet.}
\VerseQe{\AtKey{eG01.2}}{The master Āryabhaṭa, having won the favor of the lotus-born one by pure austerities, obtained a lucid seed of great import bearing on the very substance of the planets’ courses. It deals deftly and clearly with matters beyond the reach of the senses. I now write down something of the explanation of this rich teaching that I received at my teacher’s feet.}
\par\needspace{98pt}
\Pr{\AtKey{eG01.3-7}}{\hyperlink{oG01.3-7}{\color{Ochre}}}{Now three subjects have come from the lotus that is the master Āryabhaṭa’s mouth. They are mathematics, the reckoning of time, and the sphere. Of these, mathematics is of two kinds and comes under four heads. The two kinds are increase and decrease. Increase is putting together, decrease is taking away. Between them these two cover the whole of mathematics. As someone says:}
\VerseQe{\AtKey{eG01.8}}{Multiplication and powers are forms of putting together, and division and the roots of powers are said to be forms of subtraction. Once you see that increase and decrease cover the whole science, you will know that its nature is just these two.}
\Pr{\AtKey{eG01.9-13}}{\hyperlink{oG01.9-13}{\color{Ochre}}}{\Leaf{44}The forms of “putting together,” of increase, are “multiplication and powers.” Multiplication is the product of two unlike quantities, as when 4 times 5 gives 20. A power is the product of like quantities, a square or a cube. The second power is the square, as when 4 times 4 gives 16. In the same way the third power is the cube, as when 4 times 4 times 4 gives 64. The \emph{ca}, “and,” in “and of subtraction” is put in to include something else. It takes in as well the increase that has no fixed form, in series, in the grinding and the like, and in everyday life.}
\Pr{\AtKey{eG01.16-19}}{\hyperlink{oG01.16-19}{\color{Ochre}}}{“And division and the roots of powers are said to be forms of subtraction.” The forms of subtraction, of decrease, are division and the roots of powers. Here too the very word “and” takes in the decrease that has no fixed form, in series, in the grinding and the like, and in everyday life. So in the science and in everyday life there is no kind of calculation that does not take the form of increase or decrease.}
\Pr{\AtKey{eG01.20-22}}{\hyperlink{oG01.20-22}{\color{Ochre}}}{In that case, how are we to understand the following calculation? Multiply a quarter by a fifth and the result is a twentieth. Multiplication is said to be a form of putting together. Here it has turned out to be a form of subtraction. Divide a twentieth by a quarter and the result is a fifth. So this form of subtraction has turned out to be a form of putting together.}
\Pr{\AtKey{eG01.25-29}}{\hyperlink{oG01.25-29}{\color{Ochre}}}{Here is the answer to both points. A rectangle of four by five holds twenty squares. Each of them has a fifth for its length and a quarter for its width. Their product, its area, is one twentieth of the figure. Dividing the twentieth by the quarter gives a fifth, so there is no difficulty. That answers the question for the mathematics of figures. For the mathematics of quantities we shall have to look for an answer. Someone else says, “Mathematics is of two kinds, that of time and that of figures.” The same goes for work with the \emph{karaṇī}:}
\VerseQe{\AtKey{eG01.32}\Mk{mG01.32}{81}{81}{0}{0}}{It is called a \emph{karaṇī} because it makes, \emph{karoti}, the hypotenuse and the sides equal.}
\Pr{\AtKey{eG01.33-35}\Mk{mG01.33-35}{82}{82}{0}{0}}{\hyperlink{oG01.33-35}{\color{Ochre}}}{Mathematics is of two kinds, the mathematics of quantities and the mathematics of figures. Particular calculations like proportion and the grinding come under the mathematics of quantities, series, shadows and the like under the mathematics of figures. So all mathematics has to do with quantities or with figures. \Leaf{45}Work with the \emph{karaṇī} in this sense belongs to the mathematics of figures alone. Even if there is work with \emph{karaṇīs} elsewhere too, it does not give us the hypotenuse, the base and the upright, so there is no difficulty. What makes this work with the \emph{karaṇī} is precisely that it gives us the hypotenuse and the like.}
\Pr{\AtKey{eG01.39-41}}{\hyperlink{oG01.39-41}{\color{Ochre}}}{It “comes under four heads.” There are four seeds, and it comes under them. That takes care of mathematics. We will teach the reckoning of time and the sphere each in its own place.}
\Pr{\AtKey{eG01.42}}{\hyperlink{oG01.42}{\color{Ochre}}}{As the master Āryabhaṭa begins his treatise, he bows in his heart to his chosen deity out of devotion.}
\VerseAr{\AtKey{eG01.43}}{ब्रह्म-कु-शशि-बुध-भृगु-रवि-\\\relax कुज-गुरु-कोण-भगणान् नमस्कृत्य\Dn{}\\\relax आर्यभटस्त्विह निगदति\\\relax कुसुमपुरेऽभ्यर्चितं ज्ञानम्\DDn\,१\DDn{}}{brahma-ku-śaśi-budha-bhṛgu-ravi-\\\relax kuja-guru-koṇa-bhagaṇān namaskṛtya\\\relax āryabhaṭas tv iha nigadati\\\relax kusumapure ‘bhyarcitaṃ jñānam}{Having bowed to Brahmā, Earth, the Moon, Mercury, Venus, the Sun, Mars, Jupiter, Saturn and the hosts of stars, Āryabhaṭa here sets out the knowledge honored at Kusumapura.}
\Pr{\AtKey{eG01.44-45}\Mk{mG01.44-45}{83}{83}{0}{0}}{\hyperlink{oG01.44-45}{\color{Ochre}}}{Brahmā is his chosen deity. Homage paid in devotion to one’s chosen deity removes the obstacles that thwart the work one wishes to accomplish. Or he bows to Brahmā first because Brahmā is foremost among all the deities. Garlands of rays from the jewels in the crowns of gods and asuras adorn his feet. Or the master has undertaken to give the substance of the Svāyambhuva system in brief. Its author is the venerable Vedhas, so it is fitting that he should bow to him first.}
\Pr{\AtKey{eG01.48-49}}{\hyperlink{oG01.48-49}{\color{Ochre}}}{The motion of a planet depends on geographical latitude and the difference in longitude, and both of these vary with the place on Earth. So next he bowed to the Earth. He bowed to the Moon and the others, each standing above the one before, because their motions are what the treatise is about. \emph{Brahmā}, Brahmā, \emph{ku}, the Earth, \emph{śaśī}, the Moon, \emph{Budha}, Mercury, \emph{Bhṛgu}, Venus, \emph{Ravi}, the Sun, \emph{Kuja}, Mars, \emph{Guru}, Jupiter, \emph{Koṇa}, Saturn, and \emph{bhagaṇāḥ}, all the stars, together make \emph{brahma-ku-śaśi-budha-bhṛgu-ravi-kuja-guru-koṇa-bhagaṇāḥ}. So it is to them, \emph{brahma-ku-śaśi-budha-bhṛgu-ravi-kuja-guru-koṇa-bhagaṇān}, that he has bowed. \emph{Namaskṛtya}, “having bowed,” means \emph{praṇamya}, “having bent down.”}
\Pr{\AtKey{eG01.52-53}\Mk{mG01.52-53}{84}{84}{0}{0}}{\hyperlink{oG01.52-53}{\color{Ochre}}}{The \emph{bhāni} are the lights, Aśvinī and the others. A group, \emph{gaṇa}, of these is a \emph{bhagaṇa}. What there is to say here about the Moon and the others standing one above another, we will say in the chapter on the reckoning of time. By giving his own name, “Āryabhaṭa,” he shows that there are other works that follow the system of the Self-existent. With so many works following the system of the Self-existent, there is no telling who wrote this one. So he gives his own name, just as in “Kauṭilya wrote this treatise.” The word \emph{tu} fills out the line of verse. The word “here,” \emph{iha}, points to his city. “Tells” means “says.”}
\Pr{\AtKey{eG01.61-64}\Mk{mG01.61-64}{85}{85}{0}{0}}{\hyperlink{oG01.61-64}{\color{Ochre}}}{\Leaf{46}“The knowledge honored at Kusumapura.” Kusumapura is Pāṭaliputra. He sets out the knowledge honored there. It is handed down that the learned inhabitants of Kusumapura held this Svāyambhuva system in honor even though the systems of Pauliśa, Romaka, Vasiṣṭha and the Sun were also available. That is why he says “the knowledge honored at Kusumapura.” 1}
\par\needspace{288pt}
\HeadC{s14}{The places of the numbers}{Verse 2}{The places of the numbers}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eG02.1}}{\hyperlink{oG02.1}{\color{Ochre}}}{To explain the places of the numbers he says:}
\VerseAr{\AtKey{eG02.2}}{एकं च दश च शतं च\\\relax सहस्रं त्वयुतनियुते तथा प्रयुतम्\Dn{}\\\relax कोट्यर्बुदं च वृन्दं\\\relax स्थानात् स्थानं दशगुणं स्यात्\DDn\,२\DDn{}}{ekaṃ ca daśa ca śataṃ ca\\\relax sahasraṃ tv ayutaniyute tathā prayutam\\\relax koṭy arbudaṃ ca vṛndaṃ\\\relax sthānāt sthānaṃ daśaguṇaṃ syāt}{One, ten, a hundred, a thousand, ten thousand, a hundred thousand, a million, ten million, a hundred million, a thousand million: from place to place it is ten times as much.}
\Pr{\AtKey{eG02.3-6}}{\hyperlink{oG02.3-6}{\color{Ochre}}}{We introduce places for the numbers to make the work light. Otherwise, without a way of specifying the places of the numbers, calculation would be a heavy business. How so? To set down a great many units you would have to put down a great many ones. Once you assign places, you can do with a single one what it would take a great many ones to do.}
\Pr{\AtKey{eG02.7-10}}{\hyperlink{oG02.7-10}{\color{Ochre}}}{“One, ten, a hundred, a thousand.” One, ten, a hundred and a thousand have the first, second, third and fourth places. \emph{Tu} fills out the line. \emph{Ayutaniyute} is \emph{ayuta} and \emph{niyuta} together. \emph{Ayuta} has the fifth place. An \emph{ayuta} is ten thousand. \emph{Niyuta} has the sixth place. A \emph{niyuta} is a \emph{lakṣa}, a hundred thousand. “Likewise,” in just the same way, \emph{prayuta} has the seventh place. Ten \emph{lakṣas} make a \emph{prayuta}.}
\Pr{\AtKey{eG02.17-22}}{\hyperlink{oG02.17-22}{\color{Ochre}}}{\emph{Koṭi}. A \emph{koṭi} has the eighth place. A hundred \emph{lakṣas} make a \emph{koṭi}. \emph{Arbuda}. An \emph{arbuda} has the ninth place. Ten \emph{koṭis} make an \emph{arbuda}. \emph{Vṛnda}. A \emph{vṛnda} has the tenth place. A hundred \emph{koṭis} make a \emph{vṛnda}.}
\Pr{\AtKey{eG02.23-24}}{\hyperlink{oG02.23-24}{\color{Ochre}}}{“From place to place it is ten times as much.” One place is ten times another. That is, whatever place you take, the one that follows is worth ten times as much.}
\Pr{\AtKey{eG02.25-28}}{\hyperlink{oG02.25-28}{\color{Ochre}}}{\Leaf{47}What is the point of saying this? Surely these places are already ten times as much, each as compared with its neighbor. If he says it to take in places beyond these, there is no point in naming the places. Why? “From place to place it is ten times as much” by itself tells us that, since it already takes in the places he names.}
\Pr{\AtKey{eG02.29-31}}{\hyperlink{oG02.29-31}{\color{Ochre}}}{There is nothing wrong with that. “From place to place it is ten times as much” is the rule. He gives the places beginning with one as examples of the rule.}
\Pr{\AtKey{eG02.32-33}}{\hyperlink{oG02.32-33}{\color{Ochre}}}{That will not do. People who write rules and want to be brief surely would not give both the rule and an example.}
\Pr{\AtKey{eG02.34-36}}{\hyperlink{oG02.34-36}{\color{Ochre}}}{That is not how we understand it. If there is no point in giving both rule and example, then what he is doing is fixing the names of the numbers from one through a thousand million. In “from place to place it is ten times as much” all he teaches is how to assign places to the numbers beginning with one. He gives no names to the numbers there, since they would serve no purpose.}
\Pr{\AtKey{eG02.37-40}}{\hyperlink{oG02.37-40}{\color{Ochre}}}{Here is a question for you. What power do these places have, that a single one becomes ten, a hundred, a thousand? If places have that power, buyers could have just the special goods they wanted, and there would be little or much to buy, as you chose to put it. That would turn everyday dealings upside down.}
\Pr{\AtKey{eG02.41-44}\Mk{mG02.41-44}{86}{87}{0}{0}}{\hyperlink{oG02.41-44}{\color{Ochre}}}{There is nothing wrong with that. The ones set in their places have not been made into tens and so on. What then? They stand for those numbers, just as a written record stands for what it says. Or else, as we said, we introduce places to make the work light. Setting out of the places: \Ring{} \Ring{} \Ring{} \Ring{} \Ring{} \Ring{} \Ring{} \Ring{} \Ring{} \Ring{}}
\HeadC{s15}{Square and cube}{Verse 3}{Square and cube}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eG03.1}}{\hyperlink{oG03.1}{\color{Ochre}}}{To show how to square he gives the first half of an āryā verse:}
\VerseAr{\AtKey{eG03.2}}{वर्गः समचतुरश्रः फलं च सदृशद्वयस्य संवर्गः\Dn{}}{vargaḥ samacaturaśraḥ phalaṃ ca sadṛśadvayasya saṃvargaḥ}{A square is a figure with four equal sides, and its area is the product of two equal quantities.}
\Pr{\AtKey{eG03.3-7}\Mk{mG03.3-7}{88}{89}{0}{0}}{\hyperlink{oG03.3-7}{\color{Ochre}}}{\emph{Varga}, \emph{karaṇī}, \emph{kṛti}, \emph{vargaṇā}, and \emph{yāvakaraṇa} are all words for a square. A figure that has four equal sides is a \emph{samacaturaśra}, a particular kind of figure. That is a square. This particular figure with four equal sides is the thing named, and “square” is the name. It is a figure of speech to speak of the name and the thing named as if they were one and say “a square is a figure with four equal sides.” Just as you say “that lump of flesh is Devadatta.”}
\Pr{\AtKey{eG03.8-9}}{\hyperlink{oG03.8-9}{\color{Ochre}}}{Otherwise every figure with four equal sides would have to be called a square, even one we do not want to include. What other figure with four equal sides would get the name “square” against our wishes? I will tell you. One with unequal diagonals:}
\FigPair{55}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (-21,0) -- (0,7.2) -- (21,0) -- (0,-7.2) -- cycle;
\node[inner sep=0pt] at (-11.38,6.15) {\FN{4}};
\node[inner sep=0pt] at (11.38,6.15) {\FN{4}};
\node[inner sep=0pt] at (11.38,-6.15) {\FN{4}};
\node[inner sep=0pt] at (-11.38,-6.15) {\FN{4}};
\end{tikzpicture}}{\textbf{Figure 1.} Four equal sides, but no square.\enspace{\color{Faint}p. 48}}{56.0mm}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (-9.5,0) -- (0,16.45) -- (9.5,0) -- (0,-16.45) -- cycle;
\draw[line width=0.5pt] (-9.5,0) -- (9.5,0);
\node[inner sep=0pt] at (-7.09,9.58) {\FN{4}};
\node[inner sep=0pt] at (7.09,9.58) {\FN{4}};
\node[inner sep=0pt] at (7.09,-9.58) {\FN{4}};
\node[inner sep=0pt] at (-7.09,-9.58) {\FN{4}};
\node[inner sep=0pt] at (0,2.4) {\FN{4}};
\end{tikzpicture}}{\textbf{Figure 2.} Two triangles with equal sides, set against each other.\enspace{\color{Faint}p. 48}}{56.0mm}
\Pr{\AtKey{eG03.12-13}}{\hyperlink{oG03.12-13}{\color{Ochre}}}{\Leaf{48}This particular figure with four equal sides in drawing 1, and this figure made of two triangles with all sides equal, set up like a peak, in drawing 2.}
\Pr{\AtKey{eG03.14}}{\hyperlink{oG03.14}{\color{Ochre}}}{What would be wrong with calling it a square? Here is the answer. By “and its area is the product of two equal quantities,” the product of two equal quantities would have to be its area. We do not want that. Where then does the name apply? We must mention the diagonals. A square is a particular figure with four equal sides and equal diagonals. Or else we understand that the name “square” is intended only for the figure with four equal sides marked out by the fact that its two diagonals measure alike. Why? Because a treatise is not undertaken to teach what was never intended. Or else in everyday usage the very name \emph{samacaturaśra} is hardly established for a figure with four equal sides shaped like this.}
\Pr{\AtKey{eG03.19-21}\Mk{mG03.19-21}{90}{90}{0}{0}}{\hyperlink{oG03.19-21}{\color{Ochre}}}{But since we square in dealing with rectangles and the like, these too would have to be called squares, unequal as their four sides are. There is nothing wrong with that. Even there the square you get is the area of a figure with four equal sides. Take an example. Draw a square, divide it into eight parts and mark off four rectangles each 3 wide and 4 long, with a diagonal of 5. In the middle there stands a square whose sides are the diagonals of the rectangles you have marked off in the square. The square there on the diagonal of the rectangle is the area of the square inside. It is just the same with a triangle, since a triangle is half of a rectangle. And here is a drawing of the figure to bring it home to the man who is too clever by half:}
\FigWith{\ENset}{\AtKey{eG03.28-30}}{\hyperlink{oG03.28-30}{\color{Ochre}}}{\Leaf{49}So every square is a particular figure with four equal sides. And in the same way, “its area is the product of two equal quantities.” With the word “product” he spells out the area of this figure with four equal sides. \emph{Sadṛśadvaya}, “two equal quantities,” means a pair of the same thing. Or else it is a pair that is itself equal. “The product of two equal quantities.” \emph{Saṃvarga}, \emph{ghāta}, \emph{guṇanā}, \emph{hati}, and \emph{udvartanā} are all words for multiplication. The product of two equal quantities is the area of that figure with four equal sides. In “the product of two equal quantities” he ought to specify the sides in question. Otherwise the product of any two equal quantities would have to be the area.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.6pt] (0,0) -- (44.8,0) -- (44.8,-44.8) -- (0,-44.8) -- cycle;
\draw[line width=0.6pt] (0,0) -- (39.2,0) -- (39.2,-39.2) -- (0,-39.2) -- cycle;
\draw[line width=0.6pt] (16.8,0) -- (39.2,-16.8) -- (22.4,-39.2) -- (0,-22.4) -- cycle;
\draw[line width=0.5pt] (16.8,0) -- (16.8,-22.4);
\draw[line width=0.5pt] (16.8,-16.8) -- (39.2,-16.8);
\draw[line width=0.5pt] (22.4,-16.8) -- (22.4,-39.2);
\draw[line width=0.5pt] (0,-22.4) -- (22.4,-22.4);
\node[inner sep=0pt] at (8.4,2.8) {\FN{3}};
\node[inner sep=0pt] at (29.12,2.8) {\FN{4}};
\node[inner sep=0pt] at (-2.8,-11.2) {\FN{4}};
\node[inner sep=0pt] at (-2.8,-30.8) {\FN{3}};
\node[inner sep=0pt] at (42,-8.4) {\FN{3}};
\node[inner sep=0pt] at (42,-28) {\FN{4}};
\node[inner sep=0pt] at (11.2,-42) {\FN{4}};
\node[inner sep=0pt] at (30.8,-42) {\FN{3}};
\node[inner sep=0pt] at (47.6,-22.4) {\FN{8}};
\node[inner sep=0pt] at (22.4,-47.88) {\FN{8}};
\node[inner sep=0pt] at (6.44,-8.96) {\FN{5}};
\node[inner sep=0pt] at (30.52,-6.44) {\FN{5}};
\node[inner sep=0pt] at (33.04,-30.8) {\FN{5}};
\node[inner sep=0pt] at (8.96,-32.76) {\FN{5}};
\end{tikzpicture}}{\textbf{Figure 3.} Four rectangles, 3 by 4, with their diagonals of 5, around a square of 1.\enspace{\color{Faint}p. 48}}{70}
\Pr{\AtKey{eG03.38-40}}{\hyperlink{oG03.38-40}{\color{Ochre}}}{Hardly. Nobody who wants the area of one figure multiplies two sides of another. If you want rice for dinner, you do not pick up dirt.}
\Lab{\AtKey{eG03.41}}{Example:}
\VerseQe{\AtKey{eG03.42}}{Tell me one by one the squares of the numbers from 1 through 9, the square of a quarter of 100, and that of 100 with that very quarter added.}
\Pr{\AtKey{eG03.43}}{\hyperlink{oG03.43}{\color{Ochre}}}{\RI{Setting out:} 1, 2, 3, 4, 5, 6, 7, 8, 9. A quarter of 100 is 25, and 100 with this added is 125.}
\Pr{\AtKey{eG03.44}}{\hyperlink{oG03.44}{\color{Ochre}}}{For the numbers from 1 through 9 in order, by “its area is the product of two equal quantities,” we get the squares. \RI{Setting out:} 1, 4, 9, 16, 25, 36, 49, 64, 81.}
\par\needspace{98pt}
\Pr{\AtKey{eG03.45}}{\hyperlink{oG03.45}{\color{Ochre}}}{Now those whose rules for this go like this:}
\VerseQe{\AtKey{eG03.46}\Mk{mG03.46}{91}{91}{0}{0}}{In squaring, square the last digit, double that same last digit and multiply it by the remaining digits, moving it along one place at a time.}
\Pr{\AtKey{eG03.47-49}}{\hyperlink{oG03.47-49}{\color{Ochre}}}{They have to tell us the squares of the single digits from 1 through 9. Why? Unless you know the number that is the square, you cannot set down the square of the last digit. With us the rule itself takes in everything.}
\Pr{\AtKey{eG03.50}}{\hyperlink{oG03.50}{\color{Ochre}}}{\Leaf{50}The square of a quarter of 100 is 625, that of 100 with that very quarter added, 15,625.}
\Pr{\AtKey{eG03.51-52}}{\hyperlink{oG03.51-52}{\color{Ochre}}}{You square a fraction in just the same way. Only, once whole and fraction have been made alike, square the denominator and numerator separately. Divide the square of the numerator by the square of the denominator. The quotient is the square of the fraction.}
\Lab{\AtKey{eG03.53}}{Example:}
\VerseQe{\AtKey{eG03.54}}{Tell me the square of 6 and a quarter, of 1 with \Fr{1}{5} added, and of 2 less \Fr{1}{9}.}
\Pr{\AtKey{eG03.55}\Mk{mG03.55}{92}{92}{0}{0}}{\hyperlink{oG03.55}{\color{Ochre}}}{\RI{Setting out:} \Stk{6\\1\\4} \Stk{1\\1\\5} \Stk{2\\1\\9\Less{}}}
\Pr{\AtKey{eG03.56-58}}{\hyperlink{oG03.56-58}{\color{Ochre}}}{\RI{Working:} “Multiply by the denominator and add the numerator.” That gives \Fr{25}{4}. The squares of these two numbers, denominator and numerator taken separately, are 16 and 625. Divide the square of the numerator by the square of the denominator and you get 39\,\Fr{1}{16}. Likewise for the other two, in order, 1\,\Fr{11}{25} and 3\,\Fr{46}{81}.}
\par\needspace{98pt}
\Pr{\AtKey{eG03.59}}{\hyperlink{oG03.59}{\color{Ochre}}}{To show how to cube he gives the second half of the āryā verse:}
\VerseAr{\AtKey{eG03.60}}{सदृशत्रयसंवर्गो घनस्तथा द्वादशाश्रिः स्यात्\DDn\,३\DDn{}}{sadṛśatrayasaṃvargo ghanas tathā dvādaśāśriḥ syāt}{The product of three equal quantities is a cube. So is the solid with twelve edges.}
\Pr{\AtKey{eG03.61-63}}{\hyperlink{oG03.61-63}{\color{Ochre}}}{\emph{Sadṛśatrayasaṃvarga} stands for \emph{sadṛśatrayasya saṃvargaḥ}, “the product of three equal quantities.” The product of three equal quantities is a cube. \emph{Ghana}, \emph{vṛnda}, and “the product of three equal quantities” all mean the same thing. It also has “twelve edges.” What has twelve edges is \emph{dvādaśāśri}. \emph{Syāt} means “is.” With the word “so,” \emph{tathā}, he shows that the cube has square faces.}
\Pr{\AtKey{eG03.67-69}}{\hyperlink{oG03.67-69}{\color{Ochre}}}{\Leaf{51}No. Even without the word “so” we can tell quite well that this cube has square faces. Why? In “the product of three equal quantities” he tells us to take a square for the area and a height equal to the side of that very square, since area times height gives volume.}
\Pr{\AtKey{eG03.70}}{\hyperlink{oG03.70}{\color{Ochre}}}{Or else “with four equal sides,” which he introduced in “a square is a figure with four equal sides,” still applies here. The edges of the cube should be shown in clay or some other material.}
\Lab{\AtKey{eG03.71}}{Example:}
\VerseQe{\AtKey{eG03.72}}{Tell me one by one the cubes of the numbers from 1 through 9, the cube of the square of 8 times 8, and that of the square of the square of a quarter of 100 as well.}
\Pr{\AtKey{eG03.73}}{\hyperlink{oG03.73}{\color{Ochre}}}{\RI{Setting out:} 1, 2, 3, 4, 5, 6, 7, 8, 9. The square of 8 times 8 is 4,096. The square of the square of a quarter of 100 is 390,625.}
\Pr{\AtKey{eG03.74}}{\hyperlink{oG03.74}{\color{Ochre}}}{For 1 through 9, by “the product of three equal quantities is a cube,” we get the cubes in order, 1, 8, 27, 64, 125, 216, 343, 512, 729.}
\Pr{\AtKey{eG03.75-76}}{\hyperlink{oG03.75-76}{\color{Ochre}}}{Here too those whose rule begins “Take the cube of the last digit” have to tell us the cubes of 1 and so on. Why? Unless you know the number that is the cube, you cannot set down the cube of the last digit. The cube of the square of 8 times 8 is 68,719,476,736, and that of the square of the square of a quarter of 100 is 59,\NumBreak{}604,\NumBreak{}644,\NumBreak{}775,\NumBreak{}390,\NumBreak{}625.}
\par\needspace{98pt}
\Pr{\AtKey{eG03.78-79}}{\hyperlink{oG03.78-79}{\color{Ochre}}}{You cube a fraction in just the same way. An example:}
\VerseQe{\AtKey{eG03.80}}{If you are clear about calculating cubes, tell me clearly what cubes you get when you take 6, 5, 10 and 8 and subtract \Fr{1}{6}, \Fr{1}{5}, \Fr{1}{10} and \Fr{1}{8} from them in that order.}
\Pr{\AtKey{eG03.81}}{\hyperlink{oG03.81}{\color{Ochre}}}{\RI{Setting out:} \Stk{5\\5\\6} \Stk{4\\4\\5} \Stk{9\\9\\10} \Stk{7\\7\\8}}
\Pr{\AtKey{eG03.82}}{\hyperlink{oG03.82}{\color{Ochre}}}{The cubes we get, in order, are 198\,\Fr{107}{216}, 110\,\Fr{74}{125}, 970 299/1,000, 488\,\Fr{191}{512}.}
\par\needspace{220pt}
\HeadC{s16}{The square root}{Verse 4}{The square root}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eG04.1}}{\hyperlink{oG04.1}{\color{Ochre}}}{\Leaf{52}To find the square root he says:}
\VerseAr{\AtKey{eG04.2}\Mk{mG04.2}{93}{94}{0}{0}}{भागं हरेदवर्गान्नित्यं द्विगुणेन वर्गमूलेन\Dn{}\\\relax वर्गाद् वर्गे शुद्धे लब्धं स्थानान्तरे मूलम्\DDn\,४\DDn{}}{bhāgaṃ hared avargān nityaṃ dviguṇena vargamūlena\\\relax vargād varge śuddhe labdhaṃ sthānāntare mūlam}{When the square has been subtracted from the square place, always divide the non-square place by twice the square root. The quotient is the root in another place.}
\Pr{\AtKey{eG04.3-5}}{\hyperlink{oG04.3-5}{\color{Ochre}}}{\emph{Bhāga}, \emph{hṛti}, \emph{bhajana}, and \emph{apavartana} are all words for division. “Take the quotient,” \emph{haret}, means “take it out.” From which place on? He says “from the non-square place.” A \emph{varga} is a square place, an \emph{avarga} is one that is not a square place. Take it from that non-square place. In this calculation a square place is an odd place. When the negative prefix denies that very place its oddness, “non-square place” means an even place, since a place is either odd or even. By what are you to divide? He says “always by twice the square root.” What has 2 for its multiplier is doubled. What is that? The square root. Divide by that doubled square root.}
\Pr{\AtKey{eG04.12-14}\Mk{mG04.12-14}{95}{95}{0}{0}}{\hyperlink{oG04.12-14}{\color{Ochre}}}{But how do you get that square root? He says, “When the square has been subtracted from the square place, the quotient is the root in another place.” “From the square place” means from the odd place. “When the square has been subtracted” means when you have subtracted the number you got by squaring. What you get here is called the root in another place. \emph{Sthānāntara} is a place other than the place you started from. It is in that other place that what you got is called the root. Where there is no other place at all, it is called the root right where it is. Why? Because there can be no other place. Repeat this very rule again and again until the calculation is finished.}
\Lab{\AtKey{eG04.18}}{Example:}
\VerseQe{\AtKey{eG04.19}\Mk{mG04.19}{96}{96}{0}{0}}{My friend, I want to know the roots of the squares beginning with 1 whose numbers we saw before, and of the square 625.}
\Pr{\AtKey{eG04.20}}{\hyperlink{oG04.20}{\color{Ochre}}}{\RI{Setting out:} 1, 4, 9, 16, 25, 36, 49, 64, 81, 625.}
\Pr{\AtKey{eG04.21}}{\hyperlink{oG04.21}{\color{Ochre}}}{Taken one by one the square roots come out in order, 1, 2, 3, 4, 5, 6, 7, 8, 9, 25.}
\par\needspace{98pt}
\Pr{\AtKey{eG04.22}}{\hyperlink{oG04.22}{\color{Ochre}}}{An example in finding the roots of fractions:}
\VerseQe{\AtKey{eG04.23}}{Work out the two square roots, of 6 and a quarter and of 13 and \Fr{4}{9}, and tell me what you get by Bhaṭa’s reckoning.}
\Pr{\AtKey{eG04.24}}{\hyperlink{oG04.24}{\color{Ochre}}}{\Leaf{53}\RI{Setting out:} \Stk{6\\1\\4} \Stk{13\\4\\9}}
\Pr{\AtKey{eG04.25-26}}{\hyperlink{oG04.25-26}{\color{Ochre}}}{\RI{Working:} Multiply the denominator by the number on top and add the numerator. That gives \Fr{25}{4} and \Fr{121}{9}. Take the roots of the numerators and denominators separately and you get \Fr{5}{2} and \Fr{11}{3}. Divide the root of the numerator by the root of the denominator and you get the square root of the fraction, 2\,\Fr{1}{2}. And the square root of the fraction 13\,\Fr{4}{9} is 3\,\Fr{2}{3}.}
\par\needspace{306pt}
\HeadC{s17}{The cube root}{Verse 5}{The cube root}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eG05.1}}{\hyperlink{oG05.1}{\color{Ochre}}}{To find the cube root he says:}
\VerseAr{\AtKey{eG05.2}\Mk{mG05.2}{97}{97}{0}{0}}{अघनाद् भजेद् द्वितीयात्\\\relax त्रिगुणेन घनस्य मूलवर्गेण\Dn{}\\\relax वर्गस्त्रिपूर्वगुणितः\\\relax शोध्यः प्रथमाद् घनश्च घनात्\DDn\,५\DDn{}}{aghanād bhajed dvitīyāt\\\relax triguṇena ghanasya mūlavargeṇa\\\relax vargas tripūrvaguṇitaḥ\\\relax śodhyaḥ prathamād ghanaś ca ghanāt}{Divide the second non-cube place by three times the square of the cube root. Subtract the square of the quotient, multiplied by three and by what came before, from the first non-cube place, and its cube from the cube place.}
\Pr{\AtKey{eG05.3-6}}{\hyperlink{oG05.3-6}{\color{Ochre}}}{A non-cube place is one that is not a cube place. “Divide” from that non-cube place means take the quotient, take it out. Since there is more than one non-cube place, he says “the second.” In this calculation there is one cube place and there are two non-cube places. Where do we get this, one cube place and two non-cube places? I will tell you. “Subtract the square, multiplied by three and by what came before, from the first non-cube place” establishes the first non-cube place. “Divide the second non-cube place” establishes the second non-cube place. There is just one cube place, since we hear nothing of a second.}
\Pr{\AtKey{eG05.9-12}}{\hyperlink{oG05.9-12}{\color{Ochre}}}{Starting with the second non-cube place, what are you to divide by? He says “by three times the square of the cube root.” What has 3 for its multiplier is tripled. What is it? The square of the cube root. Divide by that tripled square of the cube root. “Subtract the square, multiplied by three and by what came before, from the first.” “Multiplied by three and by what came before” means multiplied by 3 and by the previous number. The square of what? Supply “of the quotient” to finish the sentence. “Subtract.” You are to take it away. “From the first” goes with “non-cube place.” “And its cube from the cube place.” You must subtract the cube too. From what? From the cube. From the cube place. You must supply “then you have the cube root.”}
\Pr{\AtKey{eG05.24-25}}{\hyperlink{oG05.24-25}{\color{Ochre}}}{\Leaf{54}What you do here is to look over the number whose cube root you want and count off “one cube place, two non-cube places.” Where you come to a cube place, begin by taking the cube root from it, by “and subtract the cube from the cube place.” Then the whole rule in this āryā verse comes into play, beginning with “divide the second non-cube place.”}
\Lab{\AtKey{eG05.26}}{Example:}
\VerseQe{\AtKey{eG05.27}}{Tell me one by one the roots of the cubes beginning with 1. Quickly work out the cube root of 1,728.}
\Pr{\AtKey{eG05.28}}{\hyperlink{oG05.28}{\color{Ochre}}}{\RI{Setting out:} 1, 8, 27, 64, 125, 216, 343, 512, 729, 1,728. The cube roots you get, in order, are 1, 2, 3, 4, 5, 6, 7, 8, 9, 12.}
\Lab{\AtKey{eG05.29}}{Example:}
\VerseQe{\AtKey{eG05.30}}{Tell me exactly, following Bhaṭa’s treatise, the root of the cube whose value is 8,291,469,824.}
\Pr{\AtKey{eG05.31-32}}{\hyperlink{oG05.31-32}{\color{Ochre}}}{\RI{Setting out:} 8,291,469,824. The cube root you get is 2,024.}
\par\needspace{98pt}
\Pr{\AtKey{eG05.33}}{\hyperlink{oG05.33}{\color{Ochre}}}{An example in just the same way on finding the cube root of a fraction:}
\VerseQe{\AtKey{eG05.34}}{Calculate exactly the root, itself a fraction, of 13 and 103 parts more, where the denominator of the parts is the cube of 5.}
\Pr{\AtKey{eG05.35-36}}{\hyperlink{oG05.35-36}{\color{Ochre}}}{\RI{Setting out:} \Stk{13\\103\\125}. The cube root you get is 2\,\Fr{2}{5}.}
\HeadC{s18}{The area of a triangle and the volume of a pyramid}{Verse 6}{The area of a triangle and the volume of a pyramid}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eG06.1}}{\hyperlink{oG06.1}{\color{Ochre}}}{Now to find the area of a triangle he says:}
\VerseAr{\AtKey{eG06.2}}{त्रिभुजस्य फलशरीरं समदलकोटीभुजार्धसंवर्गः\Dn{}}{tribhujasya phalaśarīraṃ samadalakoṭībhujārdhasaṃvargaḥ}{The area of a triangle is the product of the upright that its two halves share and half its side.}
\Pr{\AtKey{eG06.3-7}}{\hyperlink{oG06.3-7}{\color{Ochre}}}{\Leaf{55}A figure that has three sides is a triangle. \emph{Bhujā}, \emph{bāhu}, and \emph{pārśva} are all words for a side. There are three figures here, one with all sides equal, one with two equal, and one with them unequal. He uses the singular “of a triangle” because he is taking the whole class of triangular figures together. “Of a triangle” of that class. “The area,” \emph{phalaśarīra}. The body of the area, \emph{phalasya śarīram}, means the measure of the area. “The product of the upright that its two halves share and half its side.” The “upright that its two halves share” is the perpendicular.}
\Pr{\AtKey{eG06.12-14}}{\hyperlink{oG06.12-14}{\color{Ochre}}}{Some explain it like this. What has two equal halves is \emph{samadalā}, and an upright, \emph{koṭi}, that is \emph{samadalā} is a \emph{samadalakoṭi}. On their account you can find the area only of a triangle with all sides equal or two sides equal, never of one with unequal sides. With us, on the other hand, who explain “the upright that its two halves share” as the perpendicular, you can find the area of all three.}
\Pr{\AtKey{eG06.15-16}}{\hyperlink{oG06.15-16}{\color{Ochre}}}{Or else even those who derive the word can find the area of all three triangles just as well. Why? “Where the use of a word is settled, the action serves to account for the derivation. It has no work to do in fixing the meaning.” \emph{Bhujārdha}, “half its side,” is half of the \emph{bhujā}. Here the word \emph{bhujā} would ordinarily make you think of all three sides, since \emph{bhujā}, \emph{bāhu}, and \emph{pārśva} all mean a side. But we take just the particular side that goes by the name \emph{bhujā}, the base. “Commands given in general terms come to rest on a particular case.”}
\Pr{\AtKey{eG06.20-22}\Mk{mG06.20-22}{98}{98}{0}{0}}{\hyperlink{oG06.20-22}{\color{Ochre}}}{In this calculation you must understand \emph{bhujā} as a word formed with one of the suffixes beginning with \emph{uṇ}. Otherwise, since the rule “\emph{bhujā} and \emph{nyubja} for the hand and for an illness respectively” expressly gives \emph{bhujā} in the sense of hand, you could not get it to mean the side of a figure. \emph{Bhujārdha} is half of that side. The product of the upright that the two halves share and half the side is what the compound \emph{samadalakoṭībhujārdhasaṃvarga} says. That is the area of the triangle.}
\Lab{\AtKey{eG06.23}}{Example:}
\VerseQe{\AtKey{eG06.24}}{What are the areas of the figures with equal sides of 7, 8 and 9? And, my friend, of the one with two equal sides, a slant side of 5 and a ground of 6?}
\Lab{\AtKey{eG06.25}}{Setting out:}
\FigWith{\ENset}{\AtKey{eG06.29-30}}{\hyperlink{oG06.29-30}{\color{Ochre}}}{\Leaf{56}All three of these have their sides equal. Set out the one with two equal sides too:}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (9.1,15.76) -- (0,0) -- (18.2,0) -- cycle;
\draw[line width=0.5pt] (37.6,18.01) -- (27.2,0) -- (48,0) -- cycle;
\draw[line width=0.5pt] (68.7,20.26) -- (57,0) -- (80.4,0) -- cycle;
\node[inner sep=0pt] at (2.21,9.23) {\FN{7}};
\node[inner sep=0pt] at (15.99,9.23) {\FN{7}};
\node[inner sep=0pt] at (9.1,-2.7) {\FN{7}};
\node[inner sep=0pt] at (30.06,10.36) {\FN{8}};
\node[inner sep=0pt] at (45.14,10.36) {\FN{8}};
\node[inner sep=0pt] at (37.6,-2.7) {\FN{8}};
\node[inner sep=0pt] at (60.51,11.48) {\FN{9}};
\node[inner sep=0pt] at (76.89,11.48) {\FN{9}};
\node[inner sep=0pt] at (68.7,-2.7) {\FN{9}};
\end{tikzpicture}}{\textbf{Figure 4.} Three triangles with equal sides.\enspace{\color{Faint}p. 55}}{40}
\FigWith{\ENset}{\AtKey{eG06.32-33}}{\hyperlink{oG06.32-33}{\color{Ochre}}}{\RI{Working:} “In a triangle with equal sides the perpendicular falls right in the middle.” So the segment cut off is half the ground, 3\,\Fr{1}{2}. By “the square of the base plus the square of the upright is the square of the hypotenuse,” the two squares, of the base and of the upright, make the square of the hypotenuse.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (10.8,14.4) -- (0,0) -- (21.6,0) -- cycle;
\node[inner sep=0pt] at (3.24,8.82) {\FN{5}};
\node[inner sep=0pt] at (18.36,8.82) {\FN{5}};
\node[inner sep=0pt] at (10.8,-2.7) {\FN{6}};
\end{tikzpicture}}{\textbf{Figure 5.} A triangle with two equal sides.\enspace{\color{Faint}p. 56}}{35}
\Pr{\AtKey{eG06.34-37}}{\hyperlink{oG06.34-37}{\color{Ochre}}}{So subtract the square of the base from the square of the hypotenuse. What is left is the square of the common upright, 36\,\Fr{3}{4}. The common upright is the root of 36\,\Fr{3}{4}. Half the side too is a root, that of 12\,\Fr{1}{4}. Now we can multiply two \emph{karaṇīs} together, so by “the product of the upright that its two halves share and half its side” the area we get is the root of 450\,\Fr{3}{16}. Likewise for the other two triangles with equal sides the areas, in order, are the root of 768 and the root of 1,230\,\Fr{3}{16}.}
\Pr{\AtKey{eG06.38}}{\hyperlink{oG06.38}{\color{Ochre}}}{In the triangle with two equal sides too “the perpendicular falls right in the middle.” So the segment cut off is 3. By the very same working as before the common upright is 4, and by that same working the area too comes out, 12.}
\Lab{\AtKey{eG06.39}}{Example:}
\VerseQe{\AtKey{eG06.40}}{The two slant sides are given as 10 each and the ground as 16. Take pains to tell me what the area of that triangle with two equal sides comes to.}
\Lab{\AtKey{eG06.41}}{Setting out:}
\FigWith{\ENset}{\AtKey{eG06.43}}{\hyperlink{oG06.43}{\color{Ochre}}}{By the same working as before we get the area, 48.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (20,15) -- (0,0) -- (40,0) -- cycle;
\node[inner sep=0pt] at (8.18,9.92) {\FN{10}};
\node[inner sep=0pt] at (31.82,9.92) {\FN{10}};
\node[inner sep=0pt] at (20,-2.7) {\FN{16}};
\end{tikzpicture}}{\textbf{Figure 6.} A triangle with two equal sides.\enspace{\color{Faint}p. 56}}{35}
\par\needspace{98pt}
\Pr{\AtKey{eG06.44}}{\hyperlink{oG06.44}{\color{Ochre}}}{An example on triangles with unequal sides:}
\VerseQe{\AtKey{eG06.45}}{Let one slant side be 13, the other 15, and the ground twice 7. What will the area of this triangle with unequal sides come to, my friend?}
\Lab{\AtKey{eG06.46}}{\Leaf{57}Setting out:}
\FigWith{\ENset}{\AtKey{eG06.48-49}\Mk{mG06.48-49}{99}{99}{0}{0}}{\hyperlink{oG06.48-49}{\color{Ochre}}}{\RI{Working:} The difference of the squares of the two sides, or the product of their sum and their difference, is, in a triangle, the product of the sum and the difference of the two segments cut off. Divide by the ground, which measures as much as the sum of the two segments. With what you get, work back from the sum and difference, taking the ground itself as the sum. “Add the difference, subtract it, and halve.” That is how you get the lengths of the two segments. From those two lengths you find the common upright of the triangle with unequal sides.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (17.1,22.8) -- (0,0) -- (26.6,0) -- cycle;
\node[inner sep=0pt] at (6.04,13.28) {\FN{15}};
\node[inner sep=0pt] at (24.81,12.63) {\FN{13}};
\node[inner sep=0pt] at (13.3,-2.7) {\FN{14}};
\end{tikzpicture}}{\textbf{Figure 7.} A triangle with unequal sides.\enspace{\color{Faint}p. 57}}{43}
\Pr{\AtKey{eG06.53-57}}{\hyperlink{oG06.53-57}{\color{Ochre}}}{Like this. The squares of the two sides are 169 and 225. Their difference is 56. Adding the two sides gives 28, and their difference is 2. Multiply the two. Divide this product, the difference of the squares of the sides, by 14, the ground, which measures as much as the sum of the two segments. You get 4. With this and the ground work back from the sum and difference. “Add the difference, subtract it.” That gives 18 and 10. “Halve.” The segments, in order, are 9 and 5.}
\Pr{\AtKey{eG06.58-59}}{\hyperlink{oG06.58-59}{\color{Ochre}}}{From these find the perpendicular of the triangle. With 15 for the hypotenuse and 9 for the segment we get 12 for the common upright. With 13 for the hypotenuse and 5 for the segment we get the very same common upright, 12. The area is “the product of the upright that its two halves share and half its side.” The side is the ground, half of it is 7, and taking the product of the common upright and half the side we get 84 for the area.}
\Lab{\AtKey{eG06.60}}{Example:}
\VerseQe{\AtKey{eG06.61}}{The ground is 50 plus 1. Let one slant side be 30 plus 7. The other is given as 20. Tell me the area of the triangle with unequal sides.}
\Lab{\AtKey{eG06.62}}{Setting out:}
\FigWith{\ENset}{\AtKey{eG06.64}}{\hyperlink{oG06.64}{\color{Ochre}}}{By the same working as before we get 16 and 35 for the two segments, 12 for the common upright, and 306 for the area.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (16,12) -- (0,0) -- (51,0) -- cycle;
\draw[line width=0.4pt,dash pattern=on 1.6pt off 1.4pt] (16,12) -- (16,0);
\node[inner sep=0pt] at (6.18,8.42) {\FN{20}};
\node[inner sep=0pt] at (34.43,8.72) {\FN{37}};
\node[inner sep=0pt] at (25.5,-2.7) {\FN{51}};
\end{tikzpicture}}{\textbf{Figure 8.} A triangle with unequal sides and its perpendicular.\enspace{\color{Faint}p. 57}}{32}
\HeadD{The pyramid with six edges}
\par\needspace{98pt}
\Pr{\AtKey{eG06.65}}{\hyperlink{oG06.65}{\color{Ochre}}}{\Leaf{58}To find the volume on this same triangle he gives the second half of the āryā verse:}
\VerseAr{\AtKey{eG06.66}\Mk{mG06.66}{100}{100}{0}{0}}{ऊर्ध्वभुजातत्संवर्गार्धं स घनः षडश्रिरिति\DDn\,६\DDn{}}{ūrdhvabhujātatsaṃvargārdhaṃ sa ghanaḥ ṣaḍaśrir iti}{Half the product of this and the upright that rises from it is the solid with six edges.}
\Pr{\AtKey{eG06.67-69}}{\hyperlink{oG06.67-69}{\color{Ochre}}}{The “upright that rises from it” is the height at the center of the figure. “This” is the area of the figure. Multiply the upright that rises from it by this and you have “the product of this and the upright that rises from it.” Half of that is “half the product of this and the upright that rises from it.” “The solid” here means the volume. And the solid has “six edges.” A solid that has six edges is \emph{ṣaḍaśri}.}
\Pr{\AtKey{eG06.70}}{\hyperlink{oG06.70}{\color{Ochre}}}{But it is only when you know the length of the upright that rises from the figure that you can say the volume is half the product of this and the upright that rises from it. As long as you do not know it, you cannot.}
\Pr{\AtKey{eG06.71-74}\Mk{mG06.71-74}{101}{101}{0}{0}}{\hyperlink{oG06.71-74}{\color{Ochre}}}{Quite true. But here you do know the length of the upright. How so? The treatise shows a way to find it. Look. It is plain to see that what we call the upright that rises from the figure is the height at its center. That height is the upright where the slanting edge of the pyramid serves as hypotenuse. The base is the distance from the foot of the hypotenuse to the center of the figure.}
\Pr{\AtKey{eG06.76-78}\Mk{mG06.76-78}{102}{102}{0}{0}}{\hyperlink{oG06.76-78}{\color{Ochre}}}{To find that distance use the rule of three. If the perpendicular of a triangle gives the side of the triangle, what side will a perpendicular measuring half the side of that same triangle give? We know this procedure with the hypotenuse, base and upright and the rule of three from other places in the book. So he has not given it here. The passages are “the square of the base plus the square of the upright is the square of the hypotenuse” and “then multiply that fruit in the rule of three by the wish.”}
\Lab{\AtKey{eG06.79}}{Example:}
\VerseQe{\AtKey{eG06.80}}{Tell me quickly and quite clearly the volume of the pyramid that stands on the figure with side 12, and the length of its upright too.}
\Lab{\AtKey{eG06.81}}{Setting out:}
\FigWith{\ENset}{\AtKey{eG06.83-84}\Mk{mG06.83-84}{103}{103}{0}{0}}{\hyperlink{oG06.83-84}{\color{Ochre}}}{\Leaf{59}\RI{Working:} If a perpendicular that is the root of 108 gives a hypotenuse that is the root of 144, what hypotenuse will a perpendicular that is the root of 36 give? Here is the figure set out to show the proof of the rule of three:}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (14.4,24.94) -- (0,0) -- (28.8,0) -- cycle;
\node[inner sep=0pt] at (4.45,14.06) {\FN{12}};
\node[inner sep=0pt] at (24.35,14.06) {\FN{12}};
\node[inner sep=0pt] at (14.4,-2.7) {\FN{12}};
\end{tikzpicture}}{\textbf{Figure 9.} A face of the first pyramid.\enspace{\color{Faint}p. 58}}{45}
\FigWith{\ENset}{\AtKey{eG06.86-89}\Mk{mG06.86-89}{104}{104}{0}{0}}{\hyperlink{oG06.86-89}{\color{Ochre}}}{The rule of three set out: 108, 144, 36. These are \emph{karaṇīs}. The inner hypotenuse comes out to the root of 48. This very hypotenuse is the base of the triangle that stands upright. The difference between the square of the hypotenuse and the square of the base is the square of the upright that rises from the figure. It is 96. Here you should show the upright with lengths of string or with little sticks or the like.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (19.2,33.26) -- (0,0) -- (38.4,0) -- cycle;
\draw[line width=0.5pt] (19.2,33.26) -- (19.2,0);
\draw[line width=0.5pt] (19.2,11.09) -- (38.4,0);
\draw[->,line width=0.4pt,dash pattern=on 1.6pt off 1.4pt] (24.7,-3.4) -- (19.2,-3.4);
\draw[->,line width=0.4pt,dash pattern=on 1.6pt off 1.4pt] (32.9,-3.4) -- (38.4,-3.4);
\node[inner sep=0pt] at (35.54,20.52) {\FN{ka 144}};
\node[inner sep=0pt] at (14,13.97) {\FN{ka 108}};
\node[inner sep=0pt] at (24.8,2.9) {\FN{ka 48}};
\node[inner sep=0pt] at (28.8,-3.4) {\FN{ka 36}};
\end{tikzpicture}}{\textbf{Figure 10.} The face of the pyramid, and in it the triangle with the corner of the ground. The sign \emph{ka} stands for \emph{karaṇī}, surd: ka 144 is the square root of 144.\enspace{\color{Faint}p. 59}}{54}
\Pr{\AtKey{eG06.93-95}}{\hyperlink{oG06.93-95}{\color{Ochre}}}{The area is the root of 3,888. Half the product of the \emph{karaṇī} for the area and the \emph{karaṇī} for the upright gives the volume. Where we say “half,” since we are dealing with \emph{karaṇīs}, we divide by 4, the \emph{karaṇī} of 2. We get the volume, the root of 93,312.}
\Lab{\AtKey{eG06.96}}{Example:}
\VerseQe{\AtKey{eG06.97}}{The slant edges of a pyramid are given as 18. My friend, I would like to know the length of its upright and its volume.}
\Lab{\AtKey{eG06.98}}{Setting out:}
\FigWith{\ENset}{\AtKey{eG06.100-101}}{\hyperlink{oG06.100-101}{\color{Ochre}}}{\Leaf{60}By the very same working as before the upright is the root of 216. The volume too comes out just as before, the root of 1,062,882.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (15.75,27.28) -- (0,0) -- (31.5,0) -- cycle;
\node[inner sep=0pt] at (5.12,15.23) {\FN{18}};
\node[inner sep=0pt] at (26.38,15.23) {\FN{18}};
\node[inner sep=0pt] at (15.75,-2.7) {\FN{18}};
\end{tikzpicture}}{\textbf{Figure 11.} A face of the second pyramid.\enspace{\color{Faint}p. 59}}{47}
\HeadC{s19}{The area of a circle and the volume of a sphere}{Verse 7}{The area of a circle and the volume of a sphere}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eG07.1}}{\hyperlink{oG07.1}{\color{Ochre}}}{Now to find the area of a circle he says:}
\VerseAr{\AtKey{eG07.2}}{समपरिणाहस्यार्धं विष्कम्भार्धहतमेव वृत्तफलम्\Dn{}}{samapariṇāhasyārdhaṃ viṣkambhārdhahatam eva vṛttaphalam}{Half the circumference of an evenly round circle, multiplied by half the diameter, is the area of the circle.}
\Pr{\AtKey{eG07.3-4}}{\hyperlink{oG07.3-4}{\color{Ochre}}}{\emph{Pariṇāha} is the circumference. It is even and it is a circumference, hence \emph{samapariṇāha}, “even circumference.” Take half of that.}
\Pr{\AtKey{eG07.5-6}}{\hyperlink{oG07.5-6}{\color{Ochre}}}{Others take the compound apart differently. A figure whose circumference is even is a \emph{samapariṇāha}. Take half of that. On their reading we should have to take half the area of the figure, since the compound \emph{samapariṇāha} now denotes another thing, the figure itself. \emph{Viṣkambha} means diameter. Half of that is “half the diameter.” “Struck by half the diameter” means multiplied by half the diameter. We are to understand that \emph{eva}, “just,” was put in to fill out the āryā verse.}
\Pr{\AtKey{eG07.9-10}}{\hyperlink{oG07.9-10}{\color{Ochre}}}{Or else he puts in “just” to restrict us to one method. Half the circumference of an evenly round circle, multiplied by half the diameter, is just what gives the area of the circle. There is no other way.}
\Pr{\AtKey{eG07.11}}{\hyperlink{oG07.11}{\color{Ochre}}}{That cannot be. Elsewhere we hear of another way, “three times the square of half the diameter is the area.” That other method is not exact. It is a practical one. So for finding the area exactly there is just the one method and no other.}
\Lab{\AtKey{eG07.14}}{Example:}
\VerseQe{\AtKey{eG07.15}}{I have measured the diameters exactly. They are 8, 12 and 6. Tell me the circumference and area of each of those evenly round circles.}
\Pr{\AtKey{eG07.16}}{\hyperlink{oG07.16}{\color{Ochre}}}{\RI{Setting out:} 8, 12, 6.}
\FigWith{\ENset}{\AtKey{eG07.20}}{\hyperlink{oG07.20}{\color{Ochre}}}{\Leaf{61}By the rule of three, with the diameter as measure and the circumference as fruit, both to be given later, we get the circumferences in order, 25\,\Fr{83}{625}, 37\,\Fr{437}{625}, 18\,\Fr{531}{625}.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (10.8,0) circle[radius=10.8];
\draw[line width=0.5pt] (0,0) -- (21.6,0);
\draw[line width=0.5pt] (45.8,0) circle[radius=16.2];
\draw[line width=0.5pt] (29.6,0) -- (62,0);
\draw[line width=0.5pt] (78.1,0) circle[radius=8.1];
\draw[line width=0.5pt] (70,0) -- (86.2,0);
\node[inner sep=0pt] at (10.8,2.3) {\FN{8}};
\node[inner sep=0pt] at (45.8,2.3) {\FN{12}};
\node[inner sep=0pt] at (78.1,2.3) {\FN{6}};
\end{tikzpicture}}{\textbf{Figure 12.} Three circles with their diameters.\enspace{\color{Faint}p. 60}}{48}
\Pr{\AtKey{eG07.21-22}}{\hyperlink{oG07.21-22}{\color{Ochre}}}{Here is the working for the area. “Half the circumference of an evenly round circle.” Half the diameter comes to 4. Multiply half that circumference, 12\,\Fr{354}{625}, by this very 4 and you get the area of the circle, 50\,\Fr{166}{625}.}
\Pr{\AtKey{eG07.23}}{\hyperlink{oG07.23}{\color{Ochre}}}{By this same working the areas for the two remaining circumferences, in order, are 113\,\Fr{61}{625} and 28 343/1,250.}
\par\needspace{98pt}
\Pr{\AtKey{eG07.24}}{\hyperlink{oG07.24}{\color{Ochre}}}{To show the volume he says:}
\VerseAr{\AtKey{eG07.25}\Mk{mG07.25}{105}{105}{0}{0}}{तन्निजमूलेन हतं घनगोलफलं निरवशेषम्\DDn\,७\DDn{}}{tan nijamūlena hataṃ ghanagolaphalaṃ niravaśeṣam}{Multiplied by its own root, this is the volume of the solid sphere, with nothing left over.}
\Pr{\AtKey{eG07.26-28}}{\hyperlink{oG07.26-28}{\color{Ochre}}}{By “this” he takes the area of the circle that came out of the calculation in the first half of the verse. “Its own root” is the root of the thing itself. That is, multiply the area by its very own root.}
\Pr{\AtKey{eG07.29-30}}{\hyperlink{oG07.29-30}{\color{Ochre}}}{Or else take “this” as the area and \emph{nija}, “genuine,” as true, in keeping with what has been handed down. “Multiplied by the root.” Since we hear of no other, it is by its own root that we multiply the area. Take the compound \emph{nijamūlahatam} apart thus, “multiplied by its own root.” Now when you take the root of that area, it takes the form of a \emph{karaṇī}, since with a \emph{karaṇī} it is the root we want. Then again, since you cannot multiply \emph{karaṇīs} by quantities that are not \emph{karaṇīs}, put the area too in the form of a \emph{karaṇī}. So we gather from the sense itself that the square of the area is multiplied by the area.}
\Pr{\AtKey{eG07.34-36}}{\hyperlink{oG07.34-36}{\color{Ochre}}}{It is solid and it is a sphere, hence “solid sphere.” A sphere is round. The volume of a solid sphere is what \emph{ghanagolaphala} means. “With nothing left over.” By this operation nothing at all is left over. The other operation people use to find the volume of a solid sphere does not give the volume of the solid sphere with nothing left over, since it is a practical operation:}
\VerseQe{\AtKey{eG07.38}\Mk{mG07.38}{106}{106}{0}{0}}{Halve the cube of half the diameter and multiply by 9. That is the volume of an iron ball.}
\Lab{\AtKey{eG07.39-40}}{\Leaf{62}Example:}
\VerseQe{\AtKey{eG07.41}}{Take 2, 5 and 10 as the diameters of the circles, in order. I would like to know, briefly, the volumes of the corresponding solid spheres.}
\Lab{\AtKey{eG07.42}}{Setting out:}
\FigWith{\ENset}{\AtKey{eG07.46}}{\hyperlink{oG07.46}{\color{Ochre}}}{By the rule of three again we get their circumferences in order, 6\,\Fr{177}{625}, 15\,\Fr{177}{250}, 31\,\Fr{52}{125}.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (3.8,0) circle[radius=3.8];
\draw[<->,line width=0.4pt] (0,0) -- (7.6,0);
\draw[line width=0.5pt] (25.1,0) circle[radius=9.5];
\draw[<->,line width=0.4pt] (15.6,0) -- (34.6,0);
\draw[line width=0.5pt] (61.6,0) circle[radius=19];
\draw[<->,line width=0.4pt] (42.6,0) -- (80.6,0);
\node[inner sep=0pt] at (3.8,1.6) {\FN{2}};
\node[inner sep=0pt] at (25.1,2.3) {\FN{5}};
\node[inner sep=0pt] at (61.6,2.3) {\FN{10}};
\end{tikzpicture}}{\textbf{Figure 13.} Three spheres with their diameters.\enspace{\color{Faint}p. 62}}{54}
\Pr{\AtKey{eG07.47}}{\hyperlink{oG07.47}{\color{Ochre}}}{\RI{Working:} By the calculation given before, the area of the figure with diameter 2 comes to 3 177/1,250. Since this is not a perfect square, take that very number as a \emph{karaṇī} for its root. Bring it to one kind and you get 3,927/1,250. Multiply this by the square of the area and you get the volume as a \emph{karaṇī} with 31 whole units under the root and a fractional part under it of 12,683,983/1,953,125,000.}
\Pr{\AtKey{eG07.49}}{\hyperlink{oG07.49}{\color{Ochre}}}{In the same way, for the other two in order, the whole and fractional parts under the root for the volume are 7,569 7,558,983/8,000,000 and 484,476 58,983/125,000.}
\par\needspace{271pt}
\HeadC{s20}{The figure with two parallel sides}{Verse 8}{The figure with two parallel sides}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eG08.1}}{\hyperlink{oG08.1}{\color{Ochre}}}{\Leaf{63}To find the measures at the crossing of the two inner diagonals here in quadrilaterals with two equal sides or with unequal sides and the like, and to find the area, he gives this āryā verse:}
\VerseAr{\AtKey{eG08.2}\Mk{mG08.2}{107}{107}{0}{0}}{आयामगुणे पार्श्वे तद्योगहृते स्वपातेलेखे ते\Dn{}\\\relax विस्तरयोगार्धगुणे ज्ञेयं क्षेत्रफलमायामे\DDn\,८\DDn{}}{āyāmaguṇe pārśve tadyogahṛte svapātelekhe te\\\relax vistarayogārdhaguṇe jñeyaṃ kṣetraphalam āyāme}{Multiply the two sides by the length and divide by their sum: these are its lines to the crossing. The length multiplied by half the sum of the widths is to be known as the area of the figure.}
\Pr{\AtKey{eG08.3-7}}{\hyperlink{oG08.3-7}{\color{Ochre}}}{\emph{Āyāma}, \emph{vistāra}, and \emph{dairghya} are all words for length. Two things that have the length for multiplier are “multiplied by the length.” What two things? The two sides. The ground is one side, the face the other. He means the ground and the face multiplied by the length. “Their sum” is the sum of the two. Which two? The two sides. “Divide by their sum.” Divide what? The two sides multiplied by the length. One’s own crossing is \emph{svapāta}. The two lines of the two crossings each on its own side are \emph{svapātalekhe}, “their own lines to the crossing.” Supply “both found separately” to complete the sentence. What we call a line to the crossing is the distance from the crossing of the two inner diagonals to the middle of the ground or the face.}
\Pr{\AtKey{eG08.15-18}\Mk{mG08.15-18}{108}{108}{0}{0}}{\hyperlink{oG08.15-18}{\color{Ochre}}}{“Width,” \emph{vistara}, is how broad a figure is. In that case you ought to get \emph{vistāra}, with a long \emph{ā}, by adding the suffix \emph{ghañ} under “after \emph{vi}, in the sense of spreading, when no words are meant.” There is nothing wrong with that. The word here is \emph{stara}, a spread, where no cloth is meant. With \emph{vi} it forms the compound \emph{vistara}, a spread in various directions.}
\Pr{\AtKey{eG08.19-23}}{\hyperlink{oG08.19-23}{\color{Ochre}}}{“The sum of the widths” is the sum of the two widths, that is, the sum of the ground and the face. “Half the sum of the widths” is half of that sum. What has half the sum of the widths for multiplier is “multiplied by half the sum of the widths.” What is that? The length. When the length is multiplied by half the sum of the widths you are to recognize the area. In other words, the length multiplied by half the sum of the widths is the area.}
\Pr{\AtKey{eG08.24-25}\Mk{mG08.24-25}{109}{109}{0}{0}}{\hyperlink{oG08.24-25}{\color{Ochre}}}{On a figure drawn by someone who has been properly instructed, show by the rule of three how long the lines to the crossing are. Likewise on either side find where the diagonal and the perpendicular cross, again by the rule of three alone. Use the earlier rule to show the areas here of the triangles with two sides equal and those with unequal sides. Find the area of the rectangle inside by the rule to come or by this one. In other figures too, to find the diagonals, perpendiculars and so on of the figures inside them use the very rules given for them. The mere fact that they are set somewhere else calls for no change in the working.}
\Lab{\AtKey{eG08.29}}{Example:}
\VerseQe{\AtKey{eG08.30}}{Let the ground be 14, the face just 4 units and the two slant sides 13 each. Tell me the measure at the crossing and the area.}
\Lab{\AtKey{eG08.31}}{\Leaf{64}Setting out:}
\FigWith{\ENset}{\AtKey{eG08.33-35}}{\hyperlink{oG08.33-35}{\color{Ochre}}}{\RI{Working:} Half the difference between the face and the ground is the base, 5. From that base we get the perpendicular by the very calculation given elsewhere. It is 12. This very perpendicular is the length. Multiply the two sides separately by this and you get 48 and 168. The sum of the sides is 18. Divide by this and you get their own lines to the crossing, 2\,\Fr{2}{3} and 9\,\Fr{1}{3}. Half the sum of the widths is 9. Multiply the length by this and you have the area, 108.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.6pt] (0,0) -- (12.5,30) -- (22.5,30) -- (35,0) -- cycle;
\draw[line width=0.35pt] (0,0) -- (22.5,30);
\draw[line width=0.35pt] (12.5,30) -- (35,0);
\draw[line width=0.35pt] (17.5,0) -- (17.5,30);
\node[inner sep=0pt] at (17.5,32.7) {\FN{4}};
\node[inner sep=0pt] at (3.29,16.23) {\FN{13}};
\node[inner sep=0pt] at (31.71,16.23) {\FN{13}};
\node[inner sep=0pt] at (17.5,-2.7) {\FN{14}};
\end{tikzpicture}}{\textbf{Figure 14.} The lines from the crossing of the diagonals.\enspace{\color{Faint}p. 64}}{54}
\Lab{\AtKey{eG08.37}}{Example:}
\VerseQe{\AtKey{eG08.38}}{The measures given for the ground, slant side and face are 20 plus 1, 10 and 9. Tell me the area and the line to the crossing.}
\Lab{\AtKey{eG08.39}}{Setting out:}
\FigWith{\ENset}{\AtKey{eG08.41-42}}{\hyperlink{oG08.41-42}{\color{Ochre}}}{By the same working as before the two lines to the crossing are 2\,\Fr{2}{5} and 5\,\Fr{3}{5}. The area is 120.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.6pt] (0,0) -- (13.8,18.4) -- (34.5,18.4) -- (48.3,0) -- cycle;
\draw[line width=0.35pt] (0,0) -- (34.5,18.4);
\draw[line width=0.35pt] (13.8,18.4) -- (48.3,0);
\draw[line width=0.35pt] (24.15,0) -- (24.15,18.4);
\draw[line width=0.35pt] (13.8,0) -- (13.8,18.4);
\draw[line width=0.35pt] (34.5,0) -- (34.5,18.4);
\node[inner sep=0pt] at (24.15,21.1) {\FN{9}};
\node[inner sep=0pt] at (4.39,11.08) {\FN{10}};
\node[inner sep=0pt] at (43.91,11.08) {\FN{10}};
\node[inner sep=0pt] at (24.15,-2.7) {\FN{21}};
\end{tikzpicture}}{\textbf{Figure 15.} Face 9, ground 21.\enspace{\color{Faint}p. 64}}{43}
\Lab{\AtKey{eG08.43}}{Example:}
\VerseQe{\AtKey{eG08.44}}{The ground is 30 plus 3. The others here are given as 17. How much will the area be, and what will the two lines to the crossing be?}
\Lab{\AtKey{eG08.45}}{\Leaf{65}Setting out:}
\FigWith{\ENset}{\AtKey{eG08.47-48}}{\hyperlink{oG08.47-48}{\color{Ochre}}}{For this quadrilateral with three equal sides we get 5\,\Fr{1}{10} and 9\,\Fr{9}{10} for the two lines to the crossing. The area is 375.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.6pt] (0,0) -- (12.8,24) -- (40,24) -- (52.8,0) -- cycle;
\draw[line width=0.35pt] (0,0) -- (40,24);
\draw[line width=0.35pt] (12.8,24) -- (52.8,0);
\draw[line width=0.35pt] (26.4,0) -- (26.4,24);
\draw[line width=0.35pt] (12.8,0) -- (12.8,24);
\draw[line width=0.35pt] (40,0) -- (40,24);
\node[inner sep=0pt] at (26.4,26.7) {\FN{17}};
\node[inner sep=0pt] at (3.59,13.5) {\FN{17}};
\node[inner sep=0pt] at (49.21,13.5) {\FN{17}};
\node[inner sep=0pt] at (26.4,-2.7) {\FN{33}};
\end{tikzpicture}}{\textbf{Figure 16.} Three equal sides.\enspace{\color{Faint}p. 65}}{48}
\par\needspace{98pt}
\Pr{\AtKey{eG08.49-51}}{\hyperlink{oG08.49-51}{\color{Ochre}}}{In quadrilaterals with unequal sides we ask for the area alone, without the two lines to the crossing, because the perpendicular is hard to find. And there is something else. The quadrilateral with unequal sides we have here is different from the one in other books of mathematics. Here is that one:}
\VerseQe{\AtKey{eG08.52}\Mk{mG08.52}{110}{110}{0}{0}}{The ground is given as 60, together with a face that is the square of 5. The two slant sides measure 13 multiplied by 4 and 3 respectively.}
\Pr{\AtKey{eG08.53-55}}{\hyperlink{oG08.53-55}{\color{Ochre}}}{Its two perpendiculars are unlike. In the one taught here the two perpendiculars measure alike. So the quadrilateral with unequal sides taught in the other book of mathematics differs from this one, even though both have unequal sides.}
\Pr{\AtKey{eG08.56-57}}{\hyperlink{oG08.56-57}{\color{Ochre}}}{But by this instruction you can actually give the area both of the quadrilateral with unequal sides taught in the other book of mathematics and of the one taught here. What if the perpendicular is hard to find? I will tell you. “In figures with unequal sides we ask for the area alone, without the two lines to the crossing.” If, on the other hand, you know the perpendicular, you can find both the area and the two lines to the crossing. How? By the very calculation given before.}
\Lab{\AtKey{eG08.60}}{\Leaf{66}Example:}
\VerseQe{\AtKey{eG08.61}}{The length is given as 12, the ground as 1 less than 20. The face is said to be 5 and the two slant sides are given as follows.}
\VerseQe{\AtKey{eG08.62}}{Add 5 and 3 to 10 separately. I want to know exactly the area and the two lines to the crossing.}
\Lab{\AtKey{eG08.63}}{Setting out:}
\FigWith{\ENset}{\AtKey{eG08.65-67}}{\hyperlink{oG08.65-67}{\color{Ochre}}}{The two lines to the crossing come to 2\,\Fr{1}{2} and 9\,\Fr{1}{2}. The area is 144. This is how to find the area and the lines to the crossing in other figures of this kind too.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.6pt] (0,0) -- (13,31.2) -- (26,31.2) -- (49.4,0) -- cycle;
\draw[line width=0.35pt] (0,0) -- (26,31.2);
\draw[line width=0.35pt] (13,31.2) -- (49.4,0);
\draw[line width=0.35pt] (20.58,0) -- (20.58,31.2);
\draw[line width=0.35pt] (13,0) -- (13,31.2);
\draw[line width=0.35pt] (26,0) -- (26,31.2);
\node[inner sep=0pt] at (19.5,33.9) {\FN{5}};
\node[inner sep=0pt] at (3.54,16.83) {\FN{13}};
\node[inner sep=0pt] at (40.21,17.48) {\FN{15}};
\node[inner sep=0pt] at (24.7,-2.7) {\FN{19}};
\node[inner sep=0pt] at (23.18,15.6) {\FN{12}};
\end{tikzpicture}}{\textbf{Figure 17.} Two unequal sides.\enspace{\color{Faint}p. 66}}{56}
\HeadC{s21}{The area of any figure, and the chord of a sixth}{Verse 9}{The area of any figure, and the chord of a sixth}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eG09.1}}{\hyperlink{oG09.1}{\color{Ochre}}}{To give us a way to check the areas of all figures he says:}
\VerseAr{\AtKey{eG09.2}}{सर्वेषां क्षेत्राणां प्रसाध्य पार्श्वे फलं तदभ्यासः\Dn{}}{sarveṣāṃ kṣetrāṇāṃ prasādhya pārśve phalaṃ tadabhyāsaḥ}{In all figures, work out the two sides. The area is their product.}
\Pr{\AtKey{eG09.3-6}}{\hyperlink{oG09.3-6}{\color{Ochre}}}{We are to give the area of any figure. How? “Work out the two sides.” The prefix \emph{pra} expresses excellence. Work out the sides to perfection. And what does perfection consist in for the two sides we are working out? Here is the answer. In being sides.}
\Pr{\AtKey{eG09.7-8}}{\hyperlink{oG09.7-8}{\color{Ochre}}}{But what does “being sides” mean? I will tell you. If we work out the figure as a whole, what we mean by “being sides” is that it comes down to just the sides, that is, to a rectangle. “The area is their product.” In all these figures, now rectangles whose sides we have worked out, the area is the product of those two sides. That is, multiply width by length. \emph{Abhyāsa}, \emph{guṇanā}, and \emph{saṃvarga} are all words for multiplication.}
\Pr{\AtKey{eG09.12}}{\hyperlink{oG09.12}{\color{Ochre}}}{\Leaf{67}But “all” means without exception, so it takes in every figure without exception. Since this one rule then gives the area of every figure, there was no point in giving the earlier rules. There was a point. He gives us both a check and an area by this rule. For figures he has dealt with it gives us a check on the area, since mathematicians like Maskari, Pūraṇa and Pūtana check the area of every figure on a rectangle. And it has been said:}
\VerseQe{\AtKey{eG09.17}}{Always follow the area through the operations given, but learn how to check it on a rectangle, since in a rectangle the area is plain to see.}
\Pr{\AtKey{eG09.18}}{\hyperlink{oG09.18}{\color{Ochre}}}{For figures he has not dealt with, find the area simply by turning the figure you want into a rectangle.}
\Pr{\AtKey{eG09.19}\Mk{mG09.19}{111}{111}{0}{0}}{\hyperlink{oG09.19}{\color{Ochre}}}{But how can you find an area and check it in one and the same move? If he has taken this up to check the area, how does it serve to find the area? If to find the area, how does it serve to check it? There is nothing wrong with that. We have seen a thing undertaken for one purpose serve another. For instance, “People dig channels for the rice. They also drink the water from them and wash with it for the rites.” It is just the same here. Take an example:}
\par\needspace{98pt}
\Pr{\AtKey{eG09.25}}{\hyperlink{oG09.25}{\color{Ochre}}}{An example on finding the area of a rectangle:}
\VerseQe{\AtKey{eG09.26}}{The widths are 8, 5 and 10. The lengths of these same figures are 16, 12 and 14. How much do the areas of the rectangles come to?}
\Lab{\AtKey{eG09.27}}{Setting out:}
\FigWith{\ENset}{\AtKey{eG09.31-33}}{\hyperlink{oG09.31-33}{\color{Ochre}}}{One side is 8, the other 16. Multiply those two sides and you get the area, 128. Just so for the other two, 60 and 140.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (0,0) -- (28,0) -- (28,14) -- (0,14) -- cycle;
\draw[line width=0.5pt] (37,0) -- (58,0) -- (58,8.75) -- (37,8.75) -- cycle;
\draw[line width=0.5pt] (67,0) -- (91.5,0) -- (91.5,17.5) -- (67,17.5) -- cycle;
\node[inner sep=0pt] at (2.6,7) {\FN{8}};
\node[inner sep=0pt] at (14,-2.8) {\FN{16}};
\node[inner sep=0pt] at (39.6,4.38) {\FN{5}};
\node[inner sep=0pt] at (47.5,-2.8) {\FN{12}};
\node[inner sep=0pt] at (69.6,8.75) {\FN{10}};
\node[inner sep=0pt] at (79.25,-2.8) {\FN{14}};
\end{tikzpicture}}{\textbf{Figure 18.} Three rectangles.\enspace{\color{Faint}p. 67}}{38}
\par\needspace{98pt}
\Pr{\AtKey{eG09.34-35}}{\hyperlink{oG09.34-35}{\color{Ochre}}}{\Leaf{68}Now I will show how to check the areas we got from the earlier rules. Take this example:}
\VerseQe{\AtKey{eG09.36}}{Tell me how we check all the areas we have found by calculation for triangles, quadrilaterals and circles.}
\Pr{\AtKey{eG09.37}}{\hyperlink{oG09.37}{\color{Ochre}}}{How do we check the area of this very triangle with equal sides we saw earlier? Set it out:}
\FigWith{\ENset}{\AtKey{eG09.39}\Mk{mG09.39}{112}{112}{0}{0}}{\hyperlink{oG09.39}{\color{Ochre}}}{Take this very figure apart and it becomes a rectangle:}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (10.5,18.19) -- (0,0) -- (21,0) -- cycle;
\node[inner sep=0pt] at (2.91,10.44) {\FN{7}};
\node[inner sep=0pt] at (18.09,10.44) {\FN{7}};
\node[inner sep=0pt] at (10.5,-2.7) {\FN{7}};
\end{tikzpicture}}{\textbf{Figure 19.} The triangle whose area is checked.\enspace{\color{Faint}p. 68}}{38}
\FigWith{\ENset}{\AtKey{eG09.41}}{\hyperlink{oG09.41}{\color{Ochre}}}{The perpendicular of the triangle is the length, the root of 36\,\Fr{3}{4}. Half the ground is the width, the root of 12\,\Fr{1}{4}. “The area is their product.” That gives the root of 450\,\Fr{3}{16}, the very one we wrote down before.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (0,0) -- (18.19,0) -- (18.19,10.5) -- (0,10.5) -- cycle;

\end{tikzpicture}}{\textbf{Figure 20.} The same triangle, laid together as a rectangle.\enspace{\color{Faint}p. 68}}{26}
\Pr{\AtKey{eG09.42-43}}{\hyperlink{oG09.42-43}{\color{Ochre}}}{Just the same with triangles having two equal sides and with those having unequal sides. Set out the one we called unequal:}
\FigWith{\ENset}{\AtKey{eG09.45}}{\hyperlink{oG09.45}{\color{Ochre}}}{Here too the perpendicular is the length, 12, and half the ground the width, 7.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (9.5,22.8) -- (0,0) -- (26.6,0) -- cycle;
\node[inner sep=0pt] at (1.79,12.63) {\FN{13}};
\node[inner sep=0pt] at (20.56,13.28) {\FN{15}};
\node[inner sep=0pt] at (13.3,-2.7) {\FN{14}};
\end{tikzpicture}}{\textbf{Figure 21.} A triangle with unequal sides.\enspace{\color{Faint}p. 68}}{43}
\FigWith{\ENset}{\AtKey{eG09.47}}{\hyperlink{oG09.47}{\color{Ochre}}}{\Leaf{69}Here too, just as before, the product of width and length is the area, 84.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (0,0) -- (27.6,0) -- (27.6,16.1) -- (0,16.1) -- cycle;
\node[inner sep=0pt] at (30,8.05) {\FN{7}};
\node[inner sep=0pt] at (13.8,-2.8) {\FN{12}};
\end{tikzpicture}}{\textbf{Figure 22.} The rectangle into which it goes.\enspace{\color{Faint}p. 69}}{36}
\Pr{\AtKey{eG09.48-50}}{\hyperlink{oG09.48-50}{\color{Ochre}}}{Or else put together half the areas of two rectangles and you have the area of this triangle. One of the two is 5 wide and 12 long, the second is 9 wide and 12 long. Add half the area of one to half the area of the other to get the area of this triangle. Set out the two, one 5 wide and 12 long, the second 9 wide and 12 long:}
\FigWith{\ENset}{\AtKey{eG09.52}}{\hyperlink{oG09.52}{\color{Ochre}}}{For 12 by 5 we multiply width by length as usual to get the area, 60. Just half of this is in the triangle with unequal sides, that is, 30. The area of the one 9 wide and 12 long is 108. Again just half of this goes into the triangle, that is, 54. The sum of the two half areas is that very 84.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (0,0) -- (29.4,0) -- (29.4,25.2) -- (0,25.2) -- cycle;
\draw[line width=0.7pt] (0,0) -- (10.5,25.2) -- (29.4,0);
\draw[line width=0.5pt] (10.5,0) -- (10.5,25.2);
\node[inner sep=0pt] at (-2.6,12.6) {\FN{12}};
\node[inner sep=0pt] at (32.2,12.6) {\FN{12}};
\node[inner sep=0pt] at (5.25,-2.8) {\FN{5}};
\node[inner sep=0pt] at (19.95,-2.8) {\FN{9}};
\end{tikzpicture}}{\textbf{Figure 23.} The triangle as two halves of rectangles.\enspace{\color{Faint}p. 69}}{46}
\par\needspace{98pt}
\Pr{\AtKey{eG09.53-56}}{\hyperlink{oG09.53-56}{\color{Ochre}}}{Show that the area comes out right in the same way for quadrilaterals with two equal sides, three equal sides and unequal sides. In the circle half the diameter is the width and half the circumference is the length. There you have the rectangle. Follow this lead in a figure of any odd shape and use your own wits to work out the area. Like this:}
\VerseQe{\AtKey{eG09.57}\Mk{mG09.57}{113}{113}{0}{0}}{I see 11 across the face. They say it is 9 across the opposite face and 20 long. What will its area be, mathematician?}
\Lab{\AtKey{eG09.58}}{Setting out:}
\FigWith{\ENset}{\AtKey{eG09.60-61}}{\hyperlink{oG09.60-61}{\color{Ochre}}}{\Leaf{70}\RI{Working:} “Work out the two sides. The area is their product.” The sum of the two unequal sides is 20. Half of this is 10. The length is 20. These are the sides, 10 and 20. Their product is the area, 200.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.6pt] (0,0) -- (0,23.1) -- (42,21) -- (42,2.1) -- cycle;
\draw[line width=0.4pt,dash pattern=on 1.6pt off 1.4pt] (0,2.1) -- (42,2.1);
\draw[line width=0.4pt,dash pattern=on 1.6pt off 1.4pt] (0,21) -- (42,21);
\node[inner sep=0pt] at (2.8,11.55) {\FN{11}};
\node[inner sep=0pt] at (39.8,11.55) {\FN{9}};
\node[inner sep=0pt] at (21,18.4) {\FN{20}};
\node[inner sep=0pt] at (21,4.7) {\FN{20}};
\end{tikzpicture}}{\textbf{Figure 24.} Two mouths of 11 and 9, length 20.\enspace{\color{Faint}p. 69}}{39}
\Lab{\AtKey{eG09.62}}{Example:}
\VerseQe{\AtKey{eG09.63}\Mk{mG09.63}{114}{114}{0}{0}}{The two mouths of a drum are 8 across apiece. The width is 2 and the length is given as 16. Tell me the area of this figure shaped just like a drum.}
\Lab{\AtKey{eG09.64}}{Setting out:}
\FigWith{\ENset}{\AtKey{eG09.66}}{\hyperlink{oG09.66}{\color{Ochre}}}{\RI{Working:} Add the mouths and you have 16, half of it 8. Add this to the width 2 and you have 10, half of it 5. So by “work out the two sides. The area is their product,” the area we get is 80.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (0,0) -- (0,20);
\draw[line width=0.5pt] (40,0) -- (40,20);
\draw[line width=0.4pt,dash pattern=on 1.6pt off 1.4pt] (0,0) -- (40,0);
\draw[line width=0.4pt,dash pattern=on 1.6pt off 1.4pt] (0,20) -- (40,20);
\draw[line width=0.5pt] (0,0) arc[start angle=131.11,end angle=48.89,radius=30.42];
\draw[line width=0.5pt] (0,20) arc[start angle=228.89,end angle=311.11,radius=30.42];
\draw[line width=0.35pt] (20,7.5) -- (20,12.5);
\node[inner sep=0pt] at (20,22.6) {\FN{16}};
\node[inner sep=0pt] at (20,-2.8) {\FN{16}};
\node[inner sep=0pt] at (-2.4,10) {\FN{8}};
\node[inner sep=0pt] at (42.4,10) {\FN{8}};
\node[inner sep=0pt] at (22.2,10) {\FN{2}};
\end{tikzpicture}}{\textbf{Figure 25.} The drum called \emph{paṇava}.\enspace{\color{Faint}p. 70}}{44}
\Lab{\AtKey{eG09.67}}{Example:}
\VerseQe{\AtKey{eG09.68}}{The width is given as 5, the belly as 9 and the back as 15. Tell me how much the area of the elephant’s tusk comes to.}
\Lab{\AtKey{eG09.69}}{Setting out:}
\FigWith{\ENset}{\AtKey{eG09.71}}{\hyperlink{oG09.71}{\color{Ochre}}}{\Leaf{71}\RI{Working:} Add the back and the belly and you have 24. Half of that is 12. Multiply this by half the width and you get the area, 30.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (0,0) -- (0,12.5);
\draw[line width=.5pt] (0,12.5) .. controls (8.5,13) and (16,16.5) .. (20.5,26);
\draw[line width=.5pt] (0,0) .. controls (16.5,0.75) and (19,13.5) .. (20.5,26);
\node[inner sep=0pt] at (-2.4,6.25) {\FN{5}};
\node[inner sep=0pt] at (9,18) {\FN{9}};
\node[inner sep=0pt] at (19.75,10.5) {\FN{15}};
\end{tikzpicture}}{\textbf{Figure 26.} An elephant’s tusk. The print has 14 at the back; the verse and the working have 15.\enspace{\color{Faint}p. 70}}{42}
\Pr{\AtKey{eG09.72}}{\hyperlink{oG09.72}{\color{Ochre}}}{This is how to give the area of any figure, by working out a pair of sides for it.}
\par\needspace{98pt}
\Pr{\AtKey{eG09.73}}{\hyperlink{oG09.73}{\color{Ochre}}}{To show which chord of an evenly round circle equals half the diameter he says:}
\VerseAr{\AtKey{eG09.74}}{परिधेः षड्भागज्या विष्कम्भार्धेन सा तुल्या\DDn\,९\DDn{}}{paridheḥ ṣaḍbhāgajyā viṣkambhārdhena sā tulyā}{The chord of a sixth of the circumference is equal to half the diameter.}
\Pr{\AtKey{eG09.75-78}}{\hyperlink{oG09.75-78}{\color{Ochre}}}{\emph{Paridhi}, \emph{pariṇāha}, and \emph{vṛtta} are all words for circumference. The chord of a sixth of that circumference equals half the diameter. A sixth of the circumference is two signs. The chord that spans the space of two signs is the chord of a sixth of the circumference. Half of it is the half-chord of a single sign. Show all this in a drawing. In this drawing, made with a pair of compasses with a little tip of white chalk fitted to the end, half the chord of a sixth is the half-chord of a sign. Once we know this half-chord, he will tell us how to get the Sines from it.}
\Pr{\AtKey{eG09.83-86}}{\hyperlink{oG09.83-86}{\color{Ochre}}}{In setting out to show us this very chord of a sixth he has shown us in passing six triangles with equal sides in the circle. Their sides here are half the diameter. Or there are six bow-shaped figures with chords equal to half the diameter. And so we have a hexagon.}
\Pr{\AtKey{eG09.87}}{\hyperlink{oG09.87}{\color{Ochre}}}{What use it is to show this chord of a sixth he will tell us in the verse beginning “Cut up a quarter of the circumference of an evenly round circle.”}
\par\needspace{220pt}
\HeadC{s22}{The circumference of a circle}{Verse 10}{The circumference of a circle}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eG10.1}}{\hyperlink{oG10.1}{\color{Ochre}}}{To show how to work out an evenly round circle by the rule of three, he says:}
\VerseAr{\AtKey{eG10.2}\Mk{mG10.2}{115}{115}{0}{0}}{चतुरधिकं शतमष्टगुणं द्वाषष्टिस्तथा सहस्राणाम्\Dn{}\\\relax अयुतद्वयविष्कम्भस्यासन्नो वृत्तपरिणाहः\DDn\,१०\DDn{}}{caturadhikaṃ śatam aṣṭaguṇaṃ dvāṣaṣṭis tathā sahasrāṇām\\\relax ayutadvayaviṣkambhasyāsanno vṛttapariṇāhaḥ}{Four more than 100, times 8, and 62,000 as well: that is close to the circumference of a circle with the diameter 20,000.}
\Pr{\AtKey{eG10.3-8}}{\hyperlink{oG10.3-8}{\color{Ochre}}}{“Four more,” \emph{caturadhikam}, means increased by 4, \emph{caturbhir adhikam}. What is? 100. “Times 8,” \emph{aṣṭaguṇam}, means multiplied by 8, \emph{aṣṭābhir guṇitam}. That makes 800 and 32 over. And 62 times 1,000. The two together come to 62,832. \Leaf{72}Take \emph{ayutadvayam}, “twice 10,000,” and \emph{viṣkambhaḥ}, “diameter,” together and you have \emph{ayutadvayaviṣkambhaḥ}. Or else a diameter whose number is twice 10,000, or whose measure is twice 10,000, is an \emph{ayutadvayaviṣkambhaḥ}. “With the diameter 20,000” gives it in the form \emph{ayutadvayaviṣkambhasya}, “of that which has a diameter of twice 10,000.” And that diameter is 20,000. “Close” means near. Close to what? To the exact circumference.}
\Pr{\AtKey{eG10.15}}{\hyperlink{oG10.15}{\color{Ochre}}}{How do we know he means close to the exact value? Might he mean close to the practical one? The words as we hear them fit both equally well.}
\Pr{\AtKey{eG10.16-18}\Mk{mG10.16-18}{116}{116}{0}{0}}{\hyperlink{oG10.16-18}{\color{Ochre}}}{There is nothing wrong with that. It is just a doubt. And in every case of doubt this holds good. “What exactly is meant becomes clear from the explanation. A doubt, after all, does not invalidate a rule.” So I shall explain it as “close to the exact value.”}
\Pr{\AtKey{eG10.19-20}}{\hyperlink{oG10.19-20}{\color{Ochre}}}{Or else the word “close” names the thing that lies nearby. And through that the word “close” designates the very thing in question.}
\Pr{\AtKey{eG10.21}}{\hyperlink{oG10.21}{\color{Ochre}}}{Then there is a slight difference. If it were close to the practical value, the circumference would be even worse than the practical one. Nobody takes the trouble to get a worse result. So it follows by reasoning that it is close to the exact value.}
\Pr{\AtKey{eG10.23}}{\hyperlink{oG10.23}{\color{Ochre}}}{Then why give a circumference that is close? Why not give the true circumference itself? The idea is that there simply is no way of finding the exact circumference.}
\par\needspace{98pt}
\Pr{\AtKey{eG10.24}}{\hyperlink{oG10.24}{\color{Ochre}}}{But surely there is one:}
\VerseQe{\AtKey{eG10.25}\Mk{mG10.25}{117}{117}{0}{0}}{The square root of 10 times the square of the diameter is the circumference of the circle.}
\Pr{\AtKey{eG10.26-28}}{\hyperlink{oG10.26-28}{\color{Ochre}}}{Here too we have only what has been handed down. There is no proof at all that for a diameter of 1 the circumference is the root of 10. Suppose you think that if we actually measure the circumference of a circle of diameter 1 we find it to be the root of 10.}
\Pr{\AtKey{eG10.30}}{\hyperlink{oG10.30}{\color{Ochre}}}{No. No definite measure has been laid down for \emph{karaṇīs}. Suppose you say, “Wind the diagonal of a rectangle 1 wide and 3 long, precisely the root of 10, around that circle. The circumference measures just that much.” That too remains to be proved.}
\Pr{\AtKey{eG10.32-34}}{\hyperlink{oG10.32-34}{\color{Ochre}}}{Here is another point. In a circle there are four bow-shaped figures and one rectangle. Their areas added together ought to give the area of the circle. When you add them up, they do not come to the area of the circle.}
\par\needspace{98pt}
\Pr{\AtKey{eG10.35}}{\hyperlink{oG10.35}{\color{Ochre}}}{Here is an example to show this:}
\VerseQe{\AtKey{eG10.36}}{In a circle of diameter 10, go in 1 unit on the east and west. The chord is 6. On the south and north go in 2 units. It is 8.}
\par\needspace{98pt}
\Pr{\AtKey{eG10.37}}{\hyperlink{oG10.37}{\color{Ochre}}}{\Leaf{73}A verse gives the rule for finding these chords:}
\VerseQe{\AtKey{eG10.38}}{Subtract the depth from the diameter and multiply what is left by the depth. Take the square root of 4 times the product. That is the chord in every such figure.}
\Pr{\AtKey{eG10.39}\Mk{mG10.39}{118}{118}{0}{0}}{\hyperlink{oG10.39}{\color{Ochre}}}{Here is how to set out the bow-shaped figures.}
\par\needspace{98pt}
\FigWith{\ENset}{\AtKey{eG10.41}}{\hyperlink{oG10.41}{\color{Ochre}}}{A verse gives the rule for finding the area of a bow-shaped figure:}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (0,0) circle[radius=17];
\draw[line width=0.5pt] (-17,0) -- (17,0);
\draw[line width=0.5pt] (0,-17) -- (0,17);
\draw[line width=0.5pt] (-10.2,-13.6) -- (10.2,-13.6) -- (10.2,13.6) -- (-10.2,13.6) -- cycle;
\draw[<->,line width=0.4pt,dash pattern=on 1.6pt off 1.4pt] (-9.6,10.88) -- (9.6,10.88);
\draw[<->,line width=0.4pt,dash pattern=on 1.6pt off 1.4pt] (-7.82,-13) -- (-7.82,13);
\node[inner sep=0pt] at (0,20) {\FN{E}};
\node[inner sep=0pt] at (19.8,0) {\FN{S}};
\node[inner sep=0pt] at (0,-20) {\FN{W}};
\node[inner sep=0pt] at (-19.8,0) {\FN{N}};
\node[inner sep=0pt] at (1.7,15.3) {\FN{1}};
\node[inner sep=0pt] at (1.7,-15.3) {\FN{1}};
\node[inner sep=0pt] at (-13.6,-2.2) {\FN{2}};
\node[inner sep=0pt] at (13.6,-2.2) {\FN{2}};
\node[inner sep=0pt] at (-4.76,8.58) {\FN{6}};
\node[inner sep=0pt] at (-5.95,-4.76) {\FN{8}};
\end{tikzpicture}}{\textbf{Figure 27.} A circle of diameter 10 cut into a rectangle and four bows. In his drawings east is above.\enspace{\color{Faint}p. 73}}{59}
\VerseQe{\AtKey{eG10.42}\Mk{mG10.42}{119}{119}{0}{0}}{Multiply the chord by a quarter of the arrow. You have a \emph{karaṇī} with factor 10. Work out the square root. Know this as the calculation for the strip of the bow in the figure.}
\Pr{\AtKey{eG10.43}}{\hyperlink{oG10.43}{\color{Ochre}}}{By this verse the areas of the eastern and western bows are the root of \Fr{90}{4} and the root of \Fr{90}{4}. Add these two areas by the rule for adding \emph{karaṇīs}. A verse gives the rule for adding \emph{karaṇīs}:}
\VerseQe{\AtKey{eG10.45}}{\Leaf{74}Reduce by 10. Square the sum of the roots and multiply by the number you reduced by. Know this as the sum of the \emph{karaṇīs}.}
\Pr{\AtKey{eG10.46-49}\Mk{mG10.46-49}{120}{120}{0}{0}}{\hyperlink{oG10.46-49}{\color{Ochre}}}{Doing this gives the root of 90. In the same way the areas of the southern and northern bows are the root of 160 and the root of 160. Their sum is the root of 640. Add the two sums together and you get the root of 1,210. The area of the rectangle in the middle is the root of 2,304. Try adding this to the sum of the areas of the bows by the operation for adding \emph{karaṇīs}. The two quantities will not reduce.}
\par\needspace{98pt}
\Pr{\AtKey{eG10.52}}{\hyperlink{oG10.52}{\color{Ochre}}}{Nor can you always get the length of the arc by assuming the rule that makes the circumference the root of 10. For the rule for finding the arc is given in half an āryā verse:}
\VerseQe{\AtKey{eG10.53}}{Add a quarter of the chord to half the arrow. Multiply the sum by itself and by 10. Take the root of that.}
\Pr{\AtKey{eG10.54}\Mk{mG10.54}{121}{121}{0}{0}}{\hyperlink{oG10.54}{\color{Ochre}}}{Take the diameter 52 and the depth 2.}
\Pr{\AtKey{eG10.55-56}\Mk{mG10.55-56}{122}{122}{0}{0}}{\hyperlink{oG10.55-56}{\color{Ochre}}}{By “Subtract the depth from the diameter” we get a chord of 20. Find the arc from this chord. A quarter of the chord, \Fr{20}{4}, is 5. Add half the arrow, 1, and you have 6. Multiply it by itself and you have 36. Multiply by 10 and you have 360. The root of that is the arc. \Leaf{75}The square of the full chord is 400 and the arc is the root of 360. How does that hang together? The arc ought to be longer than the chord. Here are people who claim the utmost precision, and when we look into it, out comes an arc shorter than its chord. So let me bow to this root of 10, so charming until you look into it!}
\Pr{\AtKey{eG10.60-61}}{\hyperlink{oG10.60-61}{\color{Ochre}}}{Here is another example. In a circle of diameter 26, go in 1.}
\Pr{\AtKey{eG10.62-64}}{\hyperlink{oG10.62-64}{\color{Ochre}}}{By the same calculation as before, the chord is 10. As before, its arc is the root of 90. The square of the chord is 100.}
\Pr{\AtKey{eG10.65-66}\Mk{mG10.65-66}{123}{123}{0}{0}}{\hyperlink{oG10.65-66}{\color{Ochre}}}{So when we look into it, this turns out to be very rough indeed. We were quite right, then, to say there simply is no such way.}
\Pr{\AtKey{eG10.67}}{\hyperlink{oG10.67}{\color{Ochre}}}{Why give these two large numbers? Why not give them already reduced? The master likes to be brief. It hardly becomes a man who likes to be brief to give such large numbers. Forgive the master this once.}
\Pr{\AtKey{eG10.69-70}}{\hyperlink{oG10.69-70}{\color{Ochre}}}{Or else it takes very few syllables to say \emph{ayutadvayaviṣkambham}, “with a diameter of twice 10,000.” It would take more to give the diameter in reduced form.}
\Pr{\AtKey{eG10.71}\Mk{mG10.71}{124}{124}{0}{0}}{\hyperlink{oG10.71}{\color{Ochre}}}{Or else he thinks that if he gives a large circumference and diameter, then in Sines for a large diameter it will make no difference to the result if we take a little more or a little less, since the difference is so small. And so in the numbers beginning with 225 he has sometimes taken in something that was not there and sometimes left out something that was.}
\Pr{\AtKey{eG10.72-74}}{\hyperlink{oG10.72-74}{\color{Ochre}}}{“Circumference,” \emph{pariṇāhaḥ}, means the distance around, \emph{paridhiḥ}. The “circle” is the figure. \emph{Vṛttasya pariṇāhaḥ}, “the circumference of the circle,” gives \emph{vṛttapariṇāhaḥ}. He means the distance around the circle. With this rule, if you know the diameter, you can find the circumference, and if you know the circumference, the diameter. How? If this diameter gives this circumference, what will the diameter I want give? If this circumference gives this diameter, what will the circumference I want give?}
\Lab{\AtKey{eG10.75}}{Example:}
\VerseQe{\AtKey{eG10.76}}{My friend, follow the calculation and work out the circumferences for diameters of 2, 4, 7, and 8, close to the exact values.}
\Pr{\AtKey{eG10.77}}{\hyperlink{oG10.77}{\color{Ochre}}}{\Leaf{76}Set out the figures like this.}
\FigWith{\ENset}{\AtKey{eG10.82}}{\hyperlink{oG10.82}{\color{Ochre}}}{The circumferences come out, in order, to 6\,\Fr{177}{625}, 12\,\Fr{354}{625}, 21 1,239/1,250, and 25\,\Fr{83}{625}.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (3.4,0) circle[radius=3.4];
\draw[line width=0.5pt] (0,0) -- (6.8,0);
\fill (3.4,0) circle[radius=.35];
\draw[line width=0.5pt] (20.6,0) circle[radius=6.8];
\draw[line width=0.5pt] (13.8,0) -- (27.4,0);
\fill (20.6,0) circle[radius=.35];
\draw[line width=0.5pt] (46.3,0) circle[radius=11.9];
\draw[line width=0.5pt] (34.4,0) -- (58.2,0);
\fill (46.3,0) circle[radius=.35];
\draw[line width=0.5pt] (78.8,0) circle[radius=13.6];
\draw[line width=0.5pt] (65.2,0) -- (92.4,0);
\fill (78.8,0) circle[radius=.35];
\node[inner sep=0pt] at (3.4,-1.8) {\FN{2}};
\node[inner sep=0pt] at (20.6,-2.3) {\FN{4}};
\node[inner sep=0pt] at (46.3,-2.3) {\FN{7}};
\node[inner sep=0pt] at (78.8,-2.3) {\FN{8}};
\end{tikzpicture}}{\textbf{Figure 28.} Four circles with their diameters.\enspace{\color{Faint}p. 76}}{43}
\par\needspace{98pt}
\Pr{\AtKey{eG10.83}}{\hyperlink{oG10.83}{\color{Ochre}}}{Here is an example on finding the diameter when you know the circumference:}
\VerseQe{\AtKey{eG10.84}\Mk{mG10.84}{125}{125}{0}{0}}{Work out the diameters for 3,299 less \Fr{8}{25} and for 21,600, and tell me what they are.}
\Pr{\AtKey{eG10.85}}{\hyperlink{oG10.85}{\color{Ochre}}}{\RI{Setting out:} \Stk{3299\\8\Less{}\\25}\GBar{}21600}
\Pr{\AtKey{eG10.86-87}}{\hyperlink{oG10.86-87}{\color{Ochre}}}{The diameters come out, in order, to 1,050 and 6,875 625/1,309.}
\par\needspace{238pt}
\HeadC{s23}{The Sines from triangles and quadrilaterals}{Verse 11}{The Sines from triangles and quadrilaterals}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eG11.1}}{\hyperlink{oG11.1}{\color{Ochre}}}{\Leaf{77}Now to show how to find the Sines, he says:}
\VerseAr{\AtKey{eG11.2}\Mk{mG11.2}{126}{126}{0}{0}}{समवृत्तपरिधिपादं छिन्द्यात् त्रिभुजाच्चतुर्भुजाच्चैव\Dn{}\\\relax समचापज्यार्धानि तु विष्कम्भार्धे यथेष्टानि\DDn\,११\DDn{}}{samavṛttaparidhipādaṃ chindyāt tribhujāc caturbhujāc caiva\\\relax samacāpajyārdhāni tu viṣkambhārdhe yatheṣṭāni}{Cut up a quarter of the circumference of an evenly round circle with triangles and quadrilaterals. That gives, on half the diameter, the Sines of even arcs, as many as you want.}
\Pr{\AtKey{eG11.3}\Mk{mG11.3}{127}{127}{0}{0}}{\hyperlink{oG11.3}{\color{Ochre}}}{A figure whose circumference, \emph{paridhiḥ}, is an evenly round circle, \emph{samavṛttam}, is a \emph{samavṛttaparidhiḥ}. A quarter of that figure is a \emph{samavṛttaparidhipādaḥ}. If we take it this way, we shall have to take the area of the figure. This is just how the teacher Prabhākara broke up the compound. He is my teacher, so I shall find no fault with him.}
\Pr{\AtKey{eG11.7}}{\hyperlink{oG11.7}{\color{Ochre}}}{Another point. That same teacher rejected a string as long as its arc, saying even somebody ignorant of the science knows it is not right to speak of such a string.}
\Pr{\AtKey{eG11.8-11}\Mk{mG11.8-11}{128}{128}{0}{0}}{\hyperlink{oG11.8-11}{\color{Ochre}}}{But I say there is one. If no arc were as long as its string, an iron ball could not come to rest on level ground at all. From this I infer that there is some spot on which the ball stays still on the level ground. And that spot is a ninety-sixth of the circumference. Other teachers too have admitted a string as long as its arc:}
\VerseQe{\AtKey{eG11.13}}{Of the body of the ball, a hundredth of its circumference touches the ground.}
\Pr{\AtKey{eG11.14-16}}{\hyperlink{oG11.14-16}{\color{Ochre}}}{This circumference, \emph{paridhiḥ}, is evenly round, \emph{samavṛttaḥ}. That gives \emph{samavṛttaparidhiḥ}. A quarter of that circumference, \emph{samavṛttaparidheḥ pādaḥ}, gives \emph{samavṛttaparidhipādaḥ}. “Cut up” that “quarter of the circumference of an evenly round circle.” Supply the rest of the sentence, “by dividing it up with chords.” When you divide the circumference of an evenly round circle into pieces by chords, the triangle and the quadrilateral give you Sines of even arcs, never of odd ones. We take only certain of these, those of 2, 4, 8, 16, 32 arcs, and so on, doubling each time. The word \emph{tu}, “and,” lets us take 2, 4, 6, 8, 10, 12, 14, and so on as well.}
\Pr{\AtKey{eG11.20-21}}{\hyperlink{oG11.20-21}{\color{Ochre}}}{The triangle is formed “on half the diameter.” So the triangle and the quadrilateral give the Sines for the figure.}
\Pr{\AtKey{eG11.22}}{\hyperlink{oG11.22}{\color{Ochre}}}{\Leaf{78}But how are a triangle and a quadrilateral formed on half the diameter? Here is the answer. A figure that has the radius for its base or its hypotenuse is formed on the radius.}
\Pr{\AtKey{eG11.23-24}}{\hyperlink{oG11.23-24}{\color{Ochre}}}{Or else the Sines are formed within half the diameter itself. That is, since they are parts of half the diameter, they never exceed half the diameter.}
\Pr{\AtKey{eG11.25-28}\Mk{mG11.25-28}{129}{129}{0}{0}}{\hyperlink{oG11.25-28}{\color{Ochre}}}{Or else, given half the diameter, you get the Sines. For you can construct the chord when you know half the diameter, and only then. How? He has told us, “The chord of a sixth of the circumference is equal to half the diameter.” “As many as you want” means as many Sines of even arcs as you wish.}
\Pr{\AtKey{eG11.29-30}}{\hyperlink{oG11.29-30}{\color{Ochre}}}{In this verse the master has told us just what gives rise to the Sines. He has left out the working, since it is well known from elsewhere. Or else the working for deriving the Sines is entirely a matter of drawing, and he left it out because you learn the drawing from the explanation.}
\Pr{\AtKey{eG11.31}}{\hyperlink{oG11.31}{\color{Ochre}}}{Then why cut up just a quarter of the circumference of an evenly round circle with chords? Why not cut up the whole circumference?}
\Pr{\AtKey{eG11.32-34}}{\hyperlink{oG11.32-34}{\color{Ochre}}}{There is nothing wrong with that. Three signs measure just a quarter of the circumference of an evenly round circle. The same holds for all four quarters. The quarters are all the same length and so the Sines in all four quarters are equal. He has given them simply as the Sines of a quarter circumference so that people can readily use them.}
\HeadD{Drawing the Sines for half signs}
\Lab{\AtKey{eG11.35}}{Example:}
\VerseQe{\AtKey{eG11.36}}{When half the diameter is 3,438, how long are the Sines?}
\Pr{\AtKey{eG11.37-38}\Mk{mG11.37-38}{130}{130}{0}{0}}{\hyperlink{oG11.37-38}{\color{Ochre}}}{Take arcs of half a sign. Half the diameter is 3,438.}
\Pr{\AtKey{eG11.39-40}}{\hyperlink{oG11.39-40}{\color{Ochre}}}{Here is how to do it. Set the compasses to half the diameter, marked off to whatever measure you please. Draw a circle and divide it into 12 parts. Take those 12 parts as the signs. \Leaf{79}Now that you have divided the circle into 12, on the east draw a line north and south in the shape of a string, taking in the ends of two signs. Do the same on the west. In just the same way, on the south and north draw a chord running east and west. Again, on the east, west, south, and north, draw lines in the same way that take in the ends of four signs. Then make the triangles.}
\Pr{\AtKey{eG11.46-47}}{\hyperlink{oG11.46-47}{\color{Ochre}}}{This is how you draw the figure formed on the circumference, with compasses that have a tip of chalk fitted to the end. Show everything on the figure drawn this way.}
\FigWith{\ENset}{\AtKey{eG11.49-51}\Mk{mG11.49-51}{131}{131}{0}{0}}{\hyperlink{oG11.49-51}{\color{Ochre}}}{In this drawing the full chord of four arcs equals the radius. Half of that is the Sine of two arcs. It is 1,719. This is the base and the radius is the hypotenuse. The square root of the difference of the squares of the base and the hypotenuse is the perpendicular. That is the Sine of four arcs. It is 2,978. Subtract that from the radius. What is left is the arrow for two arcs. The square root of the sum of the squares of the arrow and the Sine of two arcs is the hypotenuse. This is the full chord of two arcs, 1,780. Half of it is the Sine of one arc, 890.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (0,0) circle[radius=25];
\draw[line width=0.4pt] (-25,0) -- (25,0);
\draw[line width=0.4pt] (0,-25) -- (0,25);
\draw[line width=0.4pt] (12.5,21.65) -- (-12.5,21.65) -- (-12.5,-21.65) -- (12.5,-21.65) -- cycle;
\draw[line width=0.4pt] (21.65,12.5) -- (-21.65,12.5) -- (-21.65,-12.5) -- (21.65,-12.5) -- cycle;
\draw[line width=0.4pt] (21.65,12.5) -- (-21.65,-12.5);
\draw[line width=0.4pt] (12.5,21.65) -- (-12.5,-21.65);
\draw[line width=0.4pt] (-12.5,21.65) -- (12.5,-21.65);
\draw[line width=0.4pt] (-21.65,12.5) -- (21.65,-12.5);
\draw[line width=0.4pt] (0,25) -- (25,0);
\draw[line width=0.4pt] (0,0) -- (17.68,17.68);
\node[inner sep=0pt] at (0,28) {\FN{E}};
\node[inner sep=0pt] at (27.8,0) {\FN{S}};
\node[inner sep=0pt] at (0,-28) {\FN{W}};
\node[inner sep=0pt] at (-27.8,0) {\FN{N}};
\end{tikzpicture}}{\textbf{Figure 29.} The Sines for half signs, from triangles and quadrilaterals.\enspace{\color{Faint}p. 79}}{75}
\Pr{\AtKey{eG11.58-62}\Mk{mG11.58-62}{132}{132}{0}{0}}{\hyperlink{oG11.58-62}{\color{Ochre}}}{This is the base and the radius is the hypotenuse. The square root of the difference of the squares of the base and the hypotenuse is the perpendicular. It is the Sine of five arcs, 3,321. Since the number is odd we get no further Sines from it. That explains five Sines from the triangle.}
\Pr{\AtKey{eG11.63-68}}{\hyperlink{oG11.63-68}{\color{Ochre}}}{The sides of the square inside are equal to the radius. Its diagonal is the square root of the sum of the squares of the two radii, 4,862. Half of that is the Sine of three arcs. It is 2,431. So we get one Sine from the quadrilateral. Since the number is odd, we get no more.}
\Pr{\AtKey{eG11.69-70}}{\hyperlink{oG11.69-70}{\color{Ochre}}}{\Leaf{80}For a given radius we have found six Sines, taking half a sign for each arc. For the same radius we shall now explain the Sines for arcs of a quarter of a sign. Here is how. Draw the figure as before. The radius itself is the full chord of eight arcs. Half of it is the Sine of four arcs, 1,719. Take this for the base and the radius for the hypotenuse. The square root of the difference of the squares of the base and the hypotenuse is the upright. This is the Sine of eight arcs, 2,978.}
\Pr{\AtKey{eG11.75-78}}{\hyperlink{oG11.75-78}{\color{Ochre}}}{Subtract this from the radius. What is left is the arrow for the Sine of four arcs. The square root of the sum of the squares of the arrow and the Sine of four arcs is the hypotenuse. It is the full chord of four arcs, 1,780. Half of it is the Sine of two arcs, 890. This is the base and the radius is the hypotenuse. The square root of the difference of their squares is the upright. This is the Sine of ten arcs, 3,321.}
\Pr{\AtKey{eG11.81-84}}{\hyperlink{oG11.81-84}{\color{Ochre}}}{Subtract this from the radius. The remainder is the arrow for two arcs. The square root of the sum of the squares of the arrow and the Sine of two arcs is the hypotenuse. This is the full chord of two arcs, 898. Half of it is the Sine of one arc, 449. This is the base and the radius is the hypotenuse. The square root of the difference of their squares is the upright. This is the Sine of 11 arcs, 3,409. Since the number is odd, we get no further Sine from it.}
\Pr{\AtKey{eG11.88-91}}{\hyperlink{oG11.88-91}{\color{Ochre}}}{Now subtract the Sine of two arcs from the radius. What is left is the arrow for ten arcs. The square root of the sum of the squares of the arrow and the Sine of ten arcs is the hypotenuse. That very line is the full chord of ten arcs, 4,186. Half of it is the Sine of five arcs, 2,093. This is the base and the radius is the hypotenuse. The square root of the difference of the squares of the base and the hypotenuse is the upright. It is the Sine of seven arcs, 2,728. Since the number is odd we get no further Sine from it. So we have nine Sines from the triangle.}
\Pr{\AtKey{eG11.96-98}\Mk{mG11.96-98}{133}{133}{0}{0}}{\hyperlink{oG11.96-98}{\color{Ochre}}}{In the square we spoke of before, with the radius for its side, the square root of the sum of the squares of the two radii is the diagonal. It is the full chord of 12 arcs, 4,862. Half of it is the Sine of six arcs, 2,431. Subtract that from the radius. What is left is the arrow for six arcs. The square root of the sum of the squares of the arrow and the Sine of six arcs is the hypotenuse. That very line is the full chord of six arcs, 2,630. Half of it is the Sine of three arcs, 1,315.}
\Pr{\AtKey{eG11.102-107}}{\hyperlink{oG11.102-107}{\color{Ochre}}}{\Leaf{81}This is the base and the radius is the hypotenuse. The square root of the difference of the squares of the base and the hypotenuse is the upright. It is the Sine of nine arcs, 3,177. Since the number is odd we get no further Sine from it. So we have three Sines from the quadrilateral. That makes 12 on half the diameter.}
\HeadD{Eighths of a sign}
\Pr{\AtKey{eG11.108-109}}{\hyperlink{oG11.108-109}{\color{Ochre}}}{We have explained the 12 Sines for arcs of a quarter of a sign. With the very same radius we shall now give the Sines for eighths of a sign. Here is how. Draw the figure as before. The radius itself is the full chord of 16 arcs. Half of it is the Sine of eight arcs, 1,719. Take this for the base and the radius for the hypotenuse. The square root of the difference of their squares is the upright. This is the Sine of 16 arcs, 2,978.}
\Pr{\AtKey{eG11.114-118}}{\hyperlink{oG11.114-118}{\color{Ochre}}}{Subtract this from the radius. The remainder is the arrow for eight arcs. The square root of the sum of the squares of the arrow and the Sine of eight arcs is the hypotenuse. This is the full chord of eight arcs, 1,780. Half of it is the Sine of four arcs, 890. This is the base and the radius is the hypotenuse. The square root of the difference of their squares is the upright. This is the Sine of 20 arcs, 3,321. Subtract this from the radius. The remainder is the arrow for four arcs. The square root of the sum of the squares of the arrow and the Sine of four arcs is the hypotenuse. This is the full chord of four arcs, 898. Half of it is the Sine of two arcs, 449.}
\Pr{\AtKey{eG11.125-126}}{\hyperlink{oG11.125-126}{\color{Ochre}}}{This is the base and the radius is the hypotenuse. The square root of the difference of their squares is the upright. This is the Sine of 22 arcs, 3,409. Subtract this from the radius. The remainder is the arrow for two arcs. The square root of the sum of the squares of the arrow and the Sine of two arcs is the hypotenuse. This is the full chord of two arcs, 450. Half of it is the Sine of one arc, 225. This is the base and the radius is the hypotenuse. The square root of the difference of the squares of the base and the hypotenuse is the upright. It is the Sine of 23 arcs, 3,431. Since the number is odd we get no further Sine.}
\Pr{\AtKey{eG11.135-139}}{\hyperlink{oG11.135-139}{\color{Ochre}}}{Now subtract the Sine of four arcs from the radius. What is left is the arrow for 20 arcs. The square root of the sum of the squares of the arrow and the Sine of 20 arcs is the hypotenuse. It is the full chord of 20 arcs, 4,186. Half of it is the Sine of ten arcs, 2,093. This is the base and the radius is the hypotenuse. The square root of the difference of the squares of the base and the hypotenuse is the upright. It is the Sine of 14 arcs, 2,728.}
\Pr{\AtKey{eG11.141-145}}{\hyperlink{oG11.141-145}{\color{Ochre}}}{\Leaf{82}Subtract that from the radius. What is left is the arrow for ten arcs. The square root of the sum of the squares of the arrow and the Sine of ten arcs is the hypotenuse. That very line is the full chord of ten arcs, 2,210. Half of it is the Sine of five arcs, 1,105. This is the base and the radius is the hypotenuse. The square root of the difference of the squares of the base and the hypotenuse is the upright. It is the Sine of 19 arcs, 3,256. Since the number is odd we get no further Sine.}
\Pr{\AtKey{eG11.149-154}}{\hyperlink{oG11.149-154}{\color{Ochre}}}{Now subtract the Sine of two arcs from the radius. What is left is the arrow for 22 arcs. The square root of the sum of the squares of the arrow and the Sine of 22 arcs is the hypotenuse. That very line is the full chord of 22 arcs. It is 4,534. Half of it is the Sine of 11 arcs, 2,267. This is the base and the radius is the hypotenuse. The square root of the difference of the squares of the base and the hypotenuse is the upright. It is the Sine of 13 arcs, 2,585. Since the number is odd we get no further Sine.}
\Pr{\AtKey{eG11.158-162}}{\hyperlink{oG11.158-162}{\color{Ochre}}}{Now subtract the Sine of ten arcs from the radius. What is left is the arrow for 14 arcs. The square root of the sum of the squares of the arrow and the Sine of 14 arcs is the hypotenuse. That very line is the full chord of 14 arcs, 3,040. Half of it is the Sine of seven arcs, 1,520. This is the base and the radius is the hypotenuse. The square root of the difference of the squares of the base and the hypotenuse is the upright. It is the Sine of 17 arcs, 3,084. Since the number is odd we get no further Sine.}
\Pr{\AtKey{eG11.166-167}}{\hyperlink{oG11.166-167}{\color{Ochre}}}{That explains the Sines for arcs of an eighth of a sign from the triangle. Now I shall explain them from the quadrilateral. The sides of the square inside are equal to the radius. The square root of the sum of the squares of two of them is the diagonal. That very line is the full chord of 24 arcs, 4,862. Half of it is the Sine of 12 arcs, 2,431. Subtract that from the radius. What is left is the arrow for 12 arcs. The square root of the sum of the squares of the arrow and the Sine of 12 arcs is the hypotenuse. That very line is the full chord of 12 arcs, 2,630. Half of it is the Sine of six arcs, 1,315.}
\Pr{\AtKey{eG11.177-178}}{\hyperlink{oG11.177-178}{\color{Ochre}}}{This is the base and the radius is the hypotenuse. The square root of the difference of their squares is the upright. This is the Sine of 18 arcs, 3,177. Subtract this from the radius. The remainder is the arrow for six arcs. The square root of the sum of the squares of the arrow and the Sine of six arcs is the hypotenuse. This is the full chord of six arcs, 1,342. Half of it is the Sine of three arcs, 671. \Leaf{83}This is the base and the radius is the hypotenuse. The square root of the difference of the squares of the base and the hypotenuse is the upright. It is the Sine of 21 arcs, 3,372. Since the number is odd we get no further Sine.}
\Pr{\AtKey{eG11.186-190}}{\hyperlink{oG11.186-190}{\color{Ochre}}}{Now subtract the Sine of six arcs from the radius. What is left is the arrow for 18 arcs. The square root of the sum of the squares of the arrow and the Sine of 18 arcs is the hypotenuse. That very line is the full chord of 18 arcs, 3,820. Half of it is the Sine of nine arcs, 1,910. This is the base and the radius is the hypotenuse. The square root of the difference of the squares of the base and the hypotenuse is the upright. It is the Sine of 15 arcs, 2,859. Since the number is odd we get no further Sine.}
\Pr{\AtKey{eG11.194-195}}{\hyperlink{oG11.194-195}{\color{Ochre}}}{That makes 24 Sines for arcs of an eighth of a sign. In just this way you are to work out on half the diameter as many Sines as you want.}
\par\needspace{238pt}
\HeadC{s24}{The Sines from their differences}{Verse 12}{The Sines from their differences}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eG12.1}\Mk{mG12.1}{134}{134}{0}{0}}{\hyperlink{oG12.1}{\color{Ochre}}}{To show how the half-chords are divided up, he says:}
\VerseAr{\AtKey{eG12.2}\Mk{mG12.2}{135}{135}{0}{0}}{प्रथमाच्चापज्यार्धाद् यैरूनं खण्डितं द्वितीयार्धम्\Dn{}\\\relax तत्प्रथमज्यार्धांशैस्तैस्तैरूनानि शेषाणि\DDn\,१२\DDn{}}{prathamāc cāpajyārdhād yair ūnaṃ khaṇḍitaṃ dvitīyārdham\\\relax tatprathamajyārdhāṃśais tais tair ūnāni śeṣāṇi}{The piece cut off for the second half-chord falls short of the half-chord of the first arc by a certain number of parts. The others fall short by that many parts of the first half-chord in each case.}
\Pr{\AtKey{eG12.3-5}}{\hyperlink{oG12.3-5}{\color{Ochre}}}{“Of the first,” \emph{prathamāt}, means of the initial one, the half-chord of the arc. “Falls short \ldots{} by a certain number of parts” means that it lacks so many parts, that it does not quite equal the other. What falls short? “The piece cut off for the second half-chord.” “Cut off” means cut by the method of construction given in the preceding āryā stanza. It is the half-chord of the second arc.}
\Pr{\AtKey{eG12.6-7}}{\hyperlink{oG12.6-7}{\color{Ochre}}}{“By so many parts of the first half-chord,” \emph{tatprathamajyārdhāṃśaiḥ}. The word \emph{tad}, “so many,” takes in just as many parts as the half-chord of the second arc falls short of the half-chord of the first. Half of a chord, \emph{jyāyā ardham}, is a half-chord, \emph{jyārdham}. It is both first, \emph{prathamam}, and a half-chord, \emph{jyārdham}, hence \emph{prathamajyārdham}. Or take it this way. It is both first, \emph{prathamā}, and a chord, \emph{jyā}, hence \emph{prathamajyā}. It is both the first chord, \emph{prathamajyā}, and a half, \emph{ardham}, hence \emph{prathamajyārdham}. A part, \emph{aṃśaḥ}, of the first half-chord, \emph{prathamajyārdhasya}, is a \emph{prathamajyārdhāṃśaḥ}. You obtain such a part by dividing by the first half-chord, just as you obtain a fifth or a sixth. They are both “those,” \emph{te}, and “parts of the first half-chord,” \emph{prathamajyārdhāṃśāḥ}, hence \emph{tatprathamajyārdhāṃśāḥ}. “By those” gives \emph{tatprathamajyārdhāṃśaiḥ}.}
\Pr{\AtKey{eG12.8-10}}{\hyperlink{oG12.8-10}{\color{Ochre}}}{\Leaf{84}There is a point to the repetition in \emph{tais taiḥ}, “by those parts in each case.” “The others fall short.” To fall short is to lack those parts. “The others” are the half-chords from the third on.}
\Pr{\AtKey{eG12.11-13}}{\hyperlink{oG12.11-13}{\color{Ochre}}}{For example, the construction gives 225 for the half-chord of the first arc. The piece cut off for the half-chord of the second arc is 224. This is 1 less than the half-chord of the first arc. The part for the half-chord of the second arc and the half-chord of the first together make 449. Divide this by the half-chord of the first arc. Since the remainder exceeds half the divisor, we get 2 units. Take these and the previous 1 from the half-chord of the first arc. This gives the third increment, 222.}
\Pr{\AtKey{eG12.18-21}\Mk{mG12.18-21}{136}{136}{0}{0}}{\hyperlink{oG12.18-21}{\color{Ochre}}}{The three together make 671. Divide this by the half-chord of the first arc. Since the remainder exceeds half the divisor, we get 3 units. Take these and the 3 previously obtained from the half-chord of the first arc. This gives the fourth increment, 219. The four increments together make 890. Divide this by the first half-chord. The quotient is 4 units, since the remainder exceeds half the divisor. Take these and the previous 6 from the half-chord of the first arc. This gives the fifth increment, 215. These examples explain the rest.}
\Pr{\AtKey{eG12.27-28}}{\hyperlink{oG12.27-28}{\color{Ochre}}}{This is the explanation given by the teacher Prabhākara. But it is wrong to explain the rule without rejecting it as one that serves no purpose.}
\Pr{\AtKey{eG12.29}}{\hyperlink{oG12.29}{\color{Ochre}}}{How does it serve no purpose? In this science of mathematics we introduce another rule to show either a shorter way or a different way of doing something. Here there is not so much as a whiff of either. How so? We carry out this calculation with the half-chords of the first two arcs already known from the construction given in the preceding āryā stanza. Since the calculation now extends over two rules, it is no shorter. And since it depends on the preceding rule, it gives us no different method either.}
\Pr{\AtKey{eG12.34}}{\hyperlink{oG12.34}{\color{Ochre}}}{\Leaf{85}So this rule serves no purpose.}
\Pr{\AtKey{eG12.35-38}}{\hyperlink{oG12.35-38}{\color{Ochre}}}{But how are we to find the individual half-chord increments? What a childish thing to say! From the very construction of those half-chords. We have given the half-chords of one arc, two arcs, three arcs, and so on. Even someone who knows no mathematics knows that their differences give the individual increments. How much more so a maker of calendars! Still, for the sake of anyone slow to grasp it, we shall set it all out. Here are the values.}
\Pr{\AtKey{eG12.41}}{\hyperlink{oG12.41}{\color{Ochre}}}{225, 449, 671, 890, 1105, 1315, 1520, 1719, 1910, 2093, 2267, 2431, 2585, 2728, 2859, 2978, 3084, 3177, 3256, 3321, 3372, 3409, 3431, 3438.}
\Pr{\AtKey{eG12.42}}{\hyperlink{oG12.42}{\color{Ochre}}}{Subtract from each the one immediately before it. The individual half-chord increments in order are as follows.}
\Pr{\AtKey{eG12.43}}{\hyperlink{oG12.43}{\color{Ochre}}}{225, 224, 222, 219, 215, 210, 205, 199, 191, 183, 174, 164, 154, 143, 131, 119, 106, 93, 79, 65, 51, 37, 22, 7.}
\Pr{\AtKey{eG12.44}\Mk{mG12.44}{137}{137}{0}{0}}{\hyperlink{oG12.44}{\color{Ochre}}}{These very increments, taken in reverse order starting with the last, are the increments of the Versed Sines.}
\par\needspace{220pt}
\HeadC{s25}{Circle, triangle, quadrilateral, level, and plumb line}{Verse 13}{Circle, triangle, quadrilateral, level, and plumb line}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eG13.1}}{\hyperlink{oG13.1}{\color{Ochre}}}{Just to give you an idea of how to make a circle and the rest, he says:}
\VerseAr{\AtKey{eG13.2}}{वृत्तं भ्रमेण साध्यं त्रिभुजं च चतुर्भुजं च कर्णाभ्याम्\Dn{}\\\relax साध्या जलेन समभूरध ऊर्ध्वं लम्बकेनैव\DDn\,१३\DDn{}}{vṛttaṃ bhrameṇa sādhyaṃ tribhujaṃ ca caturbhujaṃ ca karṇābhyām\\\relax sādhyā jalena samabhūr adha ūrdhvaṃ lambakenaiva}{The circle is made by turning, the triangle and the quadrilateral by their two slanting lines, level ground by water, and down and up by the plumb line alone.}
\Pr{\AtKey{eG13.3-5}\Mk{mG13.3-5}{138}{138}{0}{0}}{\hyperlink{oG13.3-5}{\color{Ochre}}}{You make the figure called a “circle” by “turning.” By “turning” he means the compasses. With those compasses you mark out an evenly round figure to the measure of the line that goes around it. “The triangle and the quadrilateral by their two slanting lines.” You make the triangular figure and the four-sided figure with the two slanting lines, \emph{karṇābhyām}. Take the triangle first. Stretch a string out on level ground and draw a line. Here it is.}
\FigWith{\ENset}{\AtKey{eG13.11-12}\Mk{mG13.11-12}{139}{139}{0}{0}}{\hyperlink{oG13.11-12}{\color{Ochre}}}{Set the compasses first at one end and then at the other and make a fish. A second string running out through its mouth and tail is the perpendicular.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.8pt] (0,0) -- (32,0);

\end{tikzpicture}}{\textbf{Figure 30.} The first line.\enspace{\color{Faint}p. 85}}{18}
\FigWith{\ENset}{\AtKey{eG13.14-17}}{\hyperlink{oG13.14-17}{\color{Ochre}}}{\Leaf{86}Put one end of a string at the tip of this perpendicular. Hold the other end fast at one end of the ground line and draw a line. Do the same at the other end. That gives you the two sloping strings. Here is the triangle made with those two sloping strings.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (-0.93,-13.47) arc[start angle=-68.25,end angle=68.25,radius=14.5];
\draw[line width=0.5pt] (0.93,13.47) arc[start angle=111.75,end angle=248.25,radius=14.5];
\draw[line width=0.5pt] (-17,0) -- (17,0);
\draw[line width=0.5pt] (0,-14.56) -- (0,14.56);

\end{tikzpicture}}{\textbf{Figure 31.} The “fish” of two arcs, and the perpendicular through its mouth and tail.\enspace{\color{Faint}p. 86}}{45}
\FigWith{\ENset}{\AtKey{eG13.19-20}}{\hyperlink{oG13.19-20}{\color{Ochre}}}{For the quadrilateral, stretch out a string on a slant, as long as the diagonal of the quadrilateral you want. Here is the string.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (-0.93,-13.47) arc[start angle=-68.25,end angle=68.25,radius=14.5];
\draw[line width=0.5pt] (0.93,13.47) arc[start angle=111.75,end angle=248.25,radius=14.5];
\draw[line width=0.5pt] (-17,0) -- (17,0);
\draw[line width=0.5pt] (0,-14.56) -- (0,14.56);
\draw[line width=0.7pt] (-17,0) -- (0,13.06) -- (17,0);

\end{tikzpicture}}{\textbf{Figure 32.} The triangle.\enspace{\color{Faint}p. 86}}{45}
\FigWith{\ENset}{\AtKey{eG13.22-23}}{\hyperlink{oG13.22-23}{\color{Ochre}}}{Stretch a second string out on a slant too, so that it forms a cross in the middle of the first. There you have the two diagonal strings.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.8pt] (0,17) -- (20,0);

\end{tikzpicture}}{\textbf{Figure 33.} The first diagonal.\enspace{\color{Faint}p. 86}}{33}
\FigWith{\ENset}{\AtKey{eG13.25}}{\hyperlink{oG13.25}{\color{Ochre}}}{Fill in the sides between them, and you have the quadrilateral.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.8pt] (0,15) -- (22,0);
\draw[line width=0.8pt] (0,0) -- (22,15);

\end{tikzpicture}}{\textbf{Figure 34.} The second one across it.\enspace{\color{Faint}p. 86}}{31}
\FigWith{\ENset}{\AtKey{eG13.27-28}}{\hyperlink{oG13.27-28}{\color{Ochre}}}{\Leaf{87}“Level ground by water.” You get level ground by using water. Here is how. Take ground you have leveled by eye and by string, in a place out of the wind. Set a water jar on three sticks and make a hole underneath so that the water runs out in an even stream. Where the water runs out in a circle on all sides, the ground is level. Where the water breaks the circle and settles, the ground is low. Where it fails to reach, the ground is high.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (0,0) -- (24,0) -- (24,16) -- (0,16) -- cycle;
\draw[line width=0.5pt] (0,0) -- (24,16);
\draw[line width=0.5pt] (0,16) -- (24,0);

\end{tikzpicture}}{\textbf{Figure 35.} The sides filled in.\enspace{\color{Faint}p. 87}}{32}
\Pr{\AtKey{eG13.31-34}}{\hyperlink{oG13.31-34}{\color{Ochre}}}{“Down and up by the plumb line alone.” Once you have marked a spot below, the plumb line alone gives you the spot straight above it. Or if you have the upper spot, the plumb line alone gives you the lower one too. A plumb line is a string with something heavy tied to one end.}
\par\needspace{220pt}
\HeadC{s26}{The circle of the shadow}{Verse 14}{The circle of the shadow}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eG14.1}}{\hyperlink{oG14.1}{\color{Ochre}}}{To find the radius of its own circle, he says:}
\VerseAr{\AtKey{eG14.2}}{शङ्कोः प्रमाणवर्गं छायावर्गेण संयुतं कृत्वा\Dn{}\\\relax यत्तस्य वर्गमूलं विष्कम्भार्धं स्ववृत्तस्य\DDn\,१४\DDn{}}{śaṅkoḥ pramāṇavargaṃ chāyāvargeṇa saṃyutaṃ kṛtvā\\\relax yat tasya vargamūlaṃ viṣkambhārdhaṃ svavṛttasya}{Add the square of the gnomon’s measure to the square of its shadow. The square root of the sum is the radius of its own circle.}
\Pr{\AtKey{eG14.3-5}\Mk{mG14.3-5}{140}{140}{0}{0}}{\hyperlink{oG14.3-5}{\color{Ochre}}}{Astronomers disagree about the shape and measure of the gnomon. Some say, “Make it 12 fingerbreadths high, square in the bottom third, three-edged in the middle third, and shaped like a spear in the top third. Its body is slender, the single fine point makes the tip of the shadow easy to pick out, and it is hard to achieve this with the others.” No. You cannot set a plumb line on a spear point, so even getting the gnomon straight is hard. Without that, all its good points go. The round one shaped like a cow’s tail we reject simply because the plumb line slips off.}
\Pr{\AtKey{eG14.9}}{\hyperlink{oG14.9}{\color{Ochre}}}{Others say, “Make it square. You can set plumb lines on all four sides. You can take the shadow by two corners and find the direction at whichever corner you want.” \Leaf{88}That too makes sense. But a craftsman who can make a perfect square like that is hard to find nowadays. Even if once in a while you should find somebody well versed in his craft, you have to keep the gnomon facing the Sun every instant, and that means turning its face again and again. The trouble is that by the time even a man with very keen eyes has done that, the shadow he wanted may have passed. So this gnomon too is to be given up. Yet this is just how gnomons have been used everywhere.}
\Pr{\AtKey{eG14.13-15}}{\hyperlink{oG14.13-15}{\color{Ochre}}}{The followers of Āryabhaṭa, intent on establishing their own view, give this account. A good gnomon is made of good sound wood, solid, free of streaks, knots, and scars. Turn it on a lathe, evenly round and of the same girth at the foot, the middle, the top, and everywhere between. Give it a good diameter and a good length. Set it upright with three or four plumb lines.}
\Pr{\AtKey{eG14.16-18}}{\hyperlink{oG14.16-18}{\color{Ochre}}}{But until you have the center line of the gnomon it is hard even to get the plumb line into place. So I shall show how to find the gnomon’s center line. Secure the gnomon on a high spot. With a plumb line find the midpoints at its foot and head. Stretch out a string fastened at the end and draw a line on either side. These are the middle lines of the two sides. Then take iron compasses and make a fish from the two center lines at the foot and top. That gives the remaining middle lines.}
\Pr{\AtKey{eG14.19-20}}{\hyperlink{oG14.19-20}{\color{Ochre}}}{But there is a difficulty even here. The gnomon’s head is round and wide in every direction, so the tip of the shadow is too. It is hard to make out the middle of the shadow. And without it you cannot find the directions. There is no difficulty. At the center on top of the gnomon fit another little rod, evenly round, longer than the radius, made of iron or wood, to give the middle. Then you can find the directions and tell where the middle is.}
\Pr{\AtKey{eG14.24-26}}{\hyperlink{oG14.24-26}{\color{Ochre}}}{Or a clever man can tell where the middle is with the very string of the plumb line he set up earlier, by lifting it a little. Then nick the gnomon very slightly with a sharp knife at the divisions into fingerbreadths. Otherwise there would be no point in taking a measure. So the gnomon can have any measure you please. When we speak of 12 fingerbreadths we go along with what everybody knows. I shall show this in the examples. The thicker and heavier the gnomon, the less the wind can move it. And the longer it is, the easier it is to make out even the fine subdivisions of a fingerbreadth. So give preference to thick, heavy, long ones. That takes care of the shape of the gnomon.}
\Pr{\AtKey{eG14.31-35}\Mk{mG14.31-35}{141}{141}{0}{0}}{\hyperlink{oG14.31-35}{\color{Ochre}}}{\Leaf{89}Now I shall tell you its measure. Some say, “Half a cubit, with its body divided into 12.” There is no such restriction. Divide its body into as many as you want. That is, divide it up into whatever number you please. Even where you have taken a particular measure, practice until you are good at marking off equal fingerbreadths and at marking out the center.}
\Pr{\AtKey{eG14.36-37}}{\hyperlink{oG14.36-37}{\color{Ochre}}}{“The square of the gnomon’s measure.” Now that we have gone into the measure of the gnomon at such length, we can say what the mention of “measure” is for. It shows that the measure is up to you. If the gnomon had just one fixed measure, he need only have said “the square of the gnomon” and we should have understood that fixed measure. The square, \emph{vargaḥ}, of the measure, \emph{pramāṇasya}, gives \emph{pramāṇavargaḥ}. As the thing to be added it is \emph{pramāṇavargam}. “To the square of its shadow.” The square, \emph{vargaḥ}, of the shadow, \emph{chāyāyāḥ}, gives \emph{chāyāvargaḥ}. “With that square of the shadow” is \emph{chāyāvargeṇa}. “Add” means put the two together.}
\Pr{\AtKey{eG14.41-42}}{\hyperlink{oG14.41-42}{\color{Ochre}}}{“The square root of the sum.” Whatever the square root of the quantity formed by putting them together, that is “the radius of its own circle.” What circle is it whose radius he says this is? It is the radius of the circle drawn with the compasses opened as wide as that square root.}
\Pr{\AtKey{eG14.43}}{\hyperlink{oG14.43}{\color{Ochre}}}{In that case any number at all is the radius of its own circle.}
\Pr{\AtKey{eG14.44-46}\Mk{mG14.44-46}{142}{143}{0}{0}}{\hyperlink{oG14.44-46}{\color{Ochre}}}{There is nothing wrong with that. If every number really is the radius of its own circle, what have we lost by it? Here we mean just one particular radius, the square root of the sum of the squares of the gnomon’s measure and its shadow. So there is no occasion here to take the radius of any other circle. And it is only when the difficulty arises that you have to provide for removing it. He says “the radius of its own circle” here to let us apply the rule of three. If for this radius of its own circle we have this gnomon and shadow, what two shall we have for the radius of the sphere? That gives the gnomon and shadow for the sphere. At the equinox these very two are called the Sine of the colatitude and the Sine of the geographical latitude.}
\Lab{\AtKey{eG14.49}}{Example:}
\VerseQe{\AtKey{eG14.50}}{With the Sun at midday at the equinox, on level ground a gnomon divided into 12 parts casts a shadow observed to be 5, 9, or 3\,\Fr{1}{2}.}
\Pr{\AtKey{eG14.51}}{\hyperlink{oG14.51}{\color{Ochre}}}{\RI{Setting out:} gnomon 12, shadow 5; gnomon 12, shadow 9; gnomon 12, shadow \Stk{3\\1\\2}}
\Pr{\AtKey{eG14.52-55}}{\hyperlink{oG14.52-55}{\color{Ochre}}}{\RI{Working:} The squares of the gnomon and the shadow are 144 and 25, together 169. The square root of this is the radius of its own circle. Here it is 13. Set out the figure like this.}
\FigWith{\ENset}{\AtKey{eG14.57-58}}{\hyperlink{oG14.57-58}{\color{Ochre}}}{\Leaf{90}What we call “the radius of its own circle” is the string that runs from the tip of the shadow to the head of the gnomon. Put your eye to the ground and look along that string. You see the Sun touching the head of the gnomon. To find the Sine of the geographical latitude, the rule of three is set out: 13\GBar{}5\GBar{}3438. The Sine of the geographical latitude comes to 1,322. This is the base and the radius is the hypotenuse. The square root of the difference of the squares of the base and the hypotenuse is the Sine of the colatitude, 3,174. By the rule of three too, set down 13\GBar{}12\GBar{}3438. The Sine of the colatitude comes to 3,174.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (0,0) -- (0,25.2) -- (10.5,0) -- cycle;
\node[inner sep=0pt] at (-3.25,12.6) {\FN{12}};
\node[inner sep=0pt] at (8.21,13.83) {\FN{13}};
\node[inner sep=0pt] at (5.25,-2.8) {\FN{5}};
\end{tikzpicture}}{\textbf{Figure 36.} Gnomon, shadow, and the radius of its own circle.\enspace{\color{Faint}p. 90}}{46}
\Pr{\AtKey{eG14.68-69}}{\hyperlink{oG14.68-69}{\color{Ochre}}}{There are other figures here too. This is how you put the rule of three into words. If for this radius of its own circle the base equals the shadow and the perpendicular equals the gnomon, what are the base and perpendicular for this radius of the sphere?}
\Pr{\AtKey{eG14.70-73}}{\hyperlink{oG14.70-73}{\color{Ochre}}}{You follow this same rule for the radius of its own circle when you find the time in ghaṭikās from the shadow and when you find the Sun’s place from the shadow at noon. Only, in finding the time from the shadow you need the gnomon, so it is the gnomon itself that you find. The same holds when you find the Sun’s place from its shadow on the prime vertical. In finding the Sun’s place from the noon shadow you need the Sine of the zenith distance, so it is the shadow itself that you find.}
\Pr{\AtKey{eG14.74-76}}{\hyperlink{oG14.74-76}{\color{Ochre}}}{For the other two cases the radii of their own circles are 15 and 12\,\Fr{1}{2}. By the rule of three alone the Sine of the geographical latitude and the Sine of the colatitude are 2,063 and 2,750, then 963 and 3,300.}
\Lab{\AtKey{eG14.77}}{Example:}
\VerseQe{\AtKey{eG14.78}}{At noon on the day of the equinox a gnomon of 15 fingerbreadths casts a shadow of 6 fingerbreadths and a quarter. Tell me the Sine of the geographical latitude and the Sine of the colatitude here.}
\Pr{\AtKey{eG14.79-81}}{\hyperlink{oG14.79-81}{\color{Ochre}}}{\RI{Setting out:} gnomon 15, shadow \Stk{6\\1\\4}. The radius of its own circle comes to 16\,\Fr{1}{4}. With this radius of its own circle we get 1,322 and 3,174 for the Sine of the geographical latitude and the Sine of the colatitude.}
\Lab{\AtKey{eG14.82}}{Example:}
\VerseQe{\AtKey{eG14.83}}{When the shadow of a gnomon measuring 30 is seen to be 16 fingerbreadths long, tell me from that how far the Sun with its rays spread wide has gone from the middle.}
\Pr{\AtKey{eG14.84-86}\Mk{mG14.84-86}{144}{144}{0}{0}}{\hyperlink{oG14.84-86}{\color{Ochre}}}{\RI{Setting out:} gnomon 30, shadow 16. The radius of its own circle comes to 34. We get 1,618 for the Sine of that geographical latitude.}
\par\needspace{238pt}
\HeadC{s27}{The shadow in lamplight}{Verse 15}{The shadow in lamplight}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eG15.1}}{\hyperlink{oG15.1}{\color{Ochre}}}{He gives the calculation for the shadow cast by lamplight:}
\VerseAr{\AtKey{eG15.2}\Mk{mG15.2}{145}{145}{0}{0}}{शङ्कुगुणं शङ्कुभुजाविवरं शङ्कुभुजयोर्विशेषहृतम्\Dn{}\\\relax यल्लब्धं सा छाया ज्ञेया शङ्कोः स्वमूलाद्धि\DDn\,१५\DDn{}}{śaṅkuguṇaṃ śaṅkubhujāvivaraṃ śaṅkubhujayor viśeṣahṛtam\\\relax yal labdhaṃ sā chāyā jñeyā śaṅkoḥ svamūlād dhi}{Multiply the distance between the gnomon and the base by the gnomon and divide by the difference between the gnomon and the base. What comes out is to be known as the gnomon’s shadow, from its own foot.}
\Pr{\AtKey{eG15.3-5}\Mk{mG15.3-5}{146}{146}{0}{0}}{\hyperlink{oG15.3-5}{\color{Ochre}}}{\Leaf{91}Whatever has the gnomon for its multiplier is “multiplied by the gnomon.” What is it? He tells us, “the distance between the gnomon and the base.” By “base” he means the height of the lamp. The space between the height of the lamp and the gnomon is “the distance between the gnomon and the base.” Multiply that by the gnomon. “Divide by the difference between the gnomon and the base.” The difference between the gnomon and the height of the lamp is “the difference between the gnomon and the base.” Divide by that, that is, take the quotient. “What comes out is \ldots{} the gnomon’s shadow,” that same gnomon’s shadow, “from its own foot.” We get the shadow starting from the foot of that very gnomon.}
\Lab{\AtKey{eG15.8}}{An example:}
\VerseQe{\AtKey{eG15.9}}{Tell me the two shadows of a gnomon standing 80 from the foot of a lamp on a pole 72 high, and 20 from the foot of one 30 high.}
\Lab{\AtKey{eG15.10}}{Setting out:}
\FigWith{\ENset}{\AtKey{eG15.12}}{\hyperlink{oG15.12}{\color{Ochre}}}{The distance between the gnomon and the base is 80. Multiply by the gnomon and you get 960. The base is 72 and the gnomon 12. The difference between them is 60. Divide the distance between the gnomon and the base, multiplied by the gnomon, by this. The shadow comes to 16.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (0,0) -- (0,39.6) -- (52.8,0) -- cycle;
\draw[line width=0.5pt] (44,0) -- (44,6.6);
\draw[->,line width=0.4pt,dash pattern=on 1.6pt off 1.4pt] (19.4,-3.6) -- (0,-3.6);
\draw[->,line width=0.4pt,dash pattern=on 1.6pt off 1.4pt] (24.6,-3.6) -- (44,-3.6);
\node[inner sep=0pt] at (41.4,3.3) {\FN{12}};
\node[inner sep=0pt] at (-3.25,19.8) {\FN{72}};
\node[inner sep=0pt] at (22,-3.6) {\FN{80}};
\end{tikzpicture}}{\textbf{Figure 37.} A lamp of 72, a gnomon 80 away.\enspace{\color{Faint}p. 91}}{61}
\Pr{\AtKey{eG15.13}}{\hyperlink{oG15.13}{\color{Ochre}}}{Set out the second example.}
\FigWith{\ENset}{\AtKey{eG15.15-17}\Mk{mG15.15-17}{147}{147}{0}{0}}{\hyperlink{oG15.15-17}{\color{Ochre}}}{\Leaf{92}Exactly the same calculation as before gives a shadow of 13\,\Fr{1}{3}. This operation is the rule of three. How? If the part of the base up above that exceeds the gnomon gives a shadow as long as the space between the gnomon and the base, what shadow will the gnomon give? That gives the shadow.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (0,0) -- (0,33) -- (36.67,0) -- cycle;
\draw[line width=0.5pt] (22,0) -- (22,13.2);
\draw[->,line width=0.4pt,dash pattern=on 1.6pt off 1.4pt] (8.4,-3.6) -- (0,-3.6);
\draw[->,line width=0.4pt,dash pattern=on 1.6pt off 1.4pt] (13.6,-3.6) -- (22,-3.6);
\node[inner sep=0pt] at (19.4,6.6) {\FN{12}};
\node[inner sep=0pt] at (-3.25,16.5) {\FN{30}};
\node[inner sep=0pt] at (11,-3.6) {\FN{20}};
\end{tikzpicture}}{\textbf{Figure 38.} A lamp of 30, a gnomon 20 away.\enspace{\color{Faint}p. 91}}{54}
\par\needspace{98pt}
\Pr{\AtKey{eG15.18}}{\hyperlink{oG15.18}{\color{Ochre}}}{An example to work backward:}
\VerseQe{\AtKey{eG15.19}}{The shadow is seen to be 16 when the lamp is 72 high. Tell me how far the foot of the lamp is from a gnomon of 12.}
\Lab{\AtKey{eG15.20}}{Setting out:}
\FigWith{\ENset}{\AtKey{eG15.22-23}\Mk{mG15.22-23}{148}{148}{0}{0}}{\hyperlink{oG15.22-23}{\color{Ochre}}}{\RI{Working:} We got the shadow by dividing by this difference of 60 between the gnomon and the base. Now “divisors become multipliers,” so multiply the shadow, 16, by that. You get 960. This is just “the distance between the gnomon and the base” multiplied by the gnomon. Here too the gnomon was a multiplier, and “multipliers become divisors.” So divide by the gnomon, 12. That gives the distance between the gnomon and the base. It is 80.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (0,0) -- (0,39.6) -- (52.8,0) -- cycle;
\draw[line width=0.5pt] (44,0) -- (44,6.6);
\node[inner sep=0pt] at (41.4,3.3) {\FN{12}};
\node[inner sep=0pt] at (-3.25,19.8) {\FN{72}};
\node[inner sep=0pt] at (48.4,-2.8) {\FN{16}};
\end{tikzpicture}}{\textbf{Figure 39.} The shadow is known.\enspace{\color{Faint}p. 92}}{60}
\Lab{\AtKey{eG15.24}}{Example:}
\VerseQe{\AtKey{eG15.25}}{A gnomon stands 50 away from the foot of a lamp on a pole. Its shadow is 10. Tell me how high the lamp is in this case.}
\Lab{\AtKey{eG15.26}}{\Leaf{93}Setting out:}
\FigWith{\ENset}{\AtKey{eG15.28-29}}{\hyperlink{oG15.28-29}{\color{Ochre}}}{\RI{Working:} By the calculation he will give presently, “The upright, multiplied by the gnomon and divided by the shadow, is the base.” The shadow with the distance between the gnomon and the base added to it is the upright. The distance between the gnomon and the base is 50. The shadow is 10. Together they make 60. Multiply by the gnomon and you get 720. Divide by the shadow and the base measures 72.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (0,0) -- (0,44.64) -- (37.2,0) -- cycle;
\draw[line width=0.5pt] (31,0) -- (31,7.44);
\draw[->,line width=0.4pt,dash pattern=on 1.6pt off 1.4pt] (12.9,-3.6) -- (0,-3.6);
\draw[->,line width=0.4pt,dash pattern=on 1.6pt off 1.4pt] (18.1,-3.6) -- (31,-3.6);
\node[inner sep=0pt] at (28.4,3.72) {\FN{12}};
\node[inner sep=0pt] at (15.5,-3.6) {\FN{50}};
\node[inner sep=0pt] at (34.1,-3.6) {\FN{10}};
\end{tikzpicture}}{\textbf{Figure 40.} The height of the lamp is asked.\enspace{\color{Faint}p. 93}}{66}
\par\needspace{255pt}
\HeadC{s28}{Two shadows}{Verse 16}{Two shadows}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eG16.1}}{\hyperlink{oG16.1}{\color{Ochre}}}{To show how to find the height of a lamp and the distance to its foot when both are unknown, by two shadows of a gnomon, he says:}
\VerseAr{\AtKey{eG16.2}\Mk{mG16.2}{149}{149}{0}{0}}{छायागुणितं छायाग्रविवरमूनेन भाजितं कोटी\Dn{}\\\relax शङ्कुगुणा कोटी सा छायाभक्ता भुजा भवति\DDn\,१६\DDn{}}{chāyāguṇitaṃ chāyāgravivaram ūnena bhājitaṃ koṭī\\\relax śaṅkuguṇā koṭī sā chāyābhaktā bhujā bhavati}{Multiply the distance between the tips of the shadows by the shadow and divide by the difference: that is the upright. The upright, multiplied by the gnomon and divided by the shadow, is the base.}
\Pr{\AtKey{eG16.3-4}}{\hyperlink{oG16.3-4}{\color{Ochre}}}{“By the shadow,” \emph{chāyāguṇitam}, means multiplied by the shadow, \emph{chāyayā guṇitam}. What is? “The distance between the tips of the shadows,” \emph{chāyāgravivaram}, from \emph{chāyāgrayoḥ}, “between the two shadow tips,” and \emph{vivaram}, “distance.” He means the ground between them. Say we set a gnomon some distance from a lamp on a pole of unknown height. We know the gnomon’s shadow, of course. Set a second gnomon a measured distance from that shadow’s tip. From its shadow tip to the first gnomon’s shadow tip is “the distance between the tips of the shadows.”}
\Pr{\AtKey{eG16.8-11}}{\hyperlink{oG16.8-11}{\color{Ochre}}}{Multiply it by whichever shadow you please, the first or the second. “Divide by the difference.” The difference is what one shadow falls short of the other by. Divide by that difference. “The upright” is the stretch of ground to the foot of the lamp. If you multiplied by the first shadow, you get the distance from the tip of the first shadow to the lamp on the pole. If by the second shadow, the distance from its tip to the lamp on the pole.}
\Pr{\AtKey{eG16.12-14}}{\hyperlink{oG16.12-14}{\color{Ochre}}}{“The upright, multiplied by the gnomon.” An upright whose multiplier is the gnomon is an upright multiplied by the gnomon, \emph{śaṅkuguṇā koṭī}. “Divided by the shadow, is the base.” The base is the height of the lamp on the pole. You can also find the two shadows from their respective uprights.}
\Lab{\AtKey{eG16.15}}{\Leaf{94}Example:}
\VerseQe{\AtKey{eG16.16}}{Two equal gnomons are seen to cast shadows of 10 and 16 fingerbreadths in that order. The distance between their tips is seen to be 30. Tell me the upright and the base.}
\Lab{\AtKey{eG16.17}}{Setting out:}
\FigWith{\ENset}{\AtKey{eG16.19-20}}{\hyperlink{oG16.19-20}{\color{Ochre}}}{\RI{Working:} The distance between the tips of the shadows is 30. Multiply by the first shadow and you have 300. The difference between the shadows is 6. Divide by that and you get the upright, 50. Multiply that very upright by the gnomon and you have 600. Divide by the shadow and you have the base, 60. With the second shadow we get an upright of 80, and the same base, 60.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (0,0) -- (0,48) -- (64,0) -- cycle;
\draw[line width=0.5pt] (0,48) -- (40,0);
\draw[line width=0.5pt] (32,0) -- (32,9.6);
\draw[line width=0.5pt] (51.2,0) -- (51.2,9.6);
\draw[->,line width=0.4pt,dash pattern=on 1.6pt off 1.4pt] (49.4,-3.8) -- (40,-3.8);
\draw[->,line width=0.4pt,dash pattern=on 1.6pt off 1.4pt] (54.6,-3.8) -- (64,-3.8);
\node[inner sep=0pt] at (52,-3.8) {\FN{30}};
\node[inner sep=0pt] at (29.5,4.8) {\FN{12}};
\node[inner sep=0pt] at (48.7,4.8) {\FN{12}};
\node[inner sep=0pt] at (35.4,2.2) {\FN{10}};
\node[inner sep=0pt] at (56.8,2.2) {\FN{16}};
\end{tikzpicture}}{\textbf{Figure 41.} Two gnomons, and the distance between the tips of their shadows.\enspace{\color{Faint}p. 94}}{69}
\Lab{\AtKey{eG16.21}}{Example:}
\VerseQe{\AtKey{eG16.22}}{Two equal gnomons are said to cast shadows of 5 and 7 respectively. The distance between the tips is seen to be 8. Tell me the base and the upright then.}
\Lab{\AtKey{eG16.23}}{Setting out:}
\FigWith{\ENset}{\AtKey{eG16.25-26}}{\hyperlink{oG16.25-26}{\color{Ochre}}}{\Leaf{95}As before, we get an upright of 20 and a base of 48. With the second shadow too we have an upright of 28 and the same base, 48.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (0,0) -- (0,64.8) -- (37.8,0) -- cycle;
\draw[line width=0.5pt] (0,64.8) -- (27,0);
\draw[line width=0.5pt] (20.25,0) -- (20.25,16.2);
\draw[line width=0.5pt] (28.35,0) -- (28.35,16.2);
\draw[->,line width=0.4pt,dash pattern=on 1.6pt off 1.4pt] (30.3,-3.8) -- (27,-3.8);
\draw[->,line width=0.4pt,dash pattern=on 1.6pt off 1.4pt] (34.5,-3.8) -- (37.8,-3.8);
\node[inner sep=0pt] at (32.4,-3.8) {\FN{8}};
\node[inner sep=0pt] at (17.75,9.45) {\FN{12}};
\node[inner sep=0pt] at (25.92,8.37) {\FN{12}};
\node[inner sep=0pt] at (22.82,1.9) {\FN{5}};
\node[inner sep=0pt] at (31.86,1.9) {\FN{7}};
\end{tikzpicture}}{\textbf{Figure 42.} Two gnomons nearer to each other.\enspace{\color{Faint}p. 94}}{86}
\Pr{\AtKey{eG16.27-28}\Mk{mG16.27-28}{150}{150}{0}{0}}{\hyperlink{oG16.27-28}{\color{Ochre}}}{Some people find how many yojanas separate Vivasvat from the Earth’s surface at the equinox, with Savitṛ in midheaven. They use the distance in yojanas between shadow tips at two places due north and south of each other, the difference between the shadows, and the gnomon. They are wrong. It makes no sense even to bring up the calculation with a lamp and two shadows here.}
\Pr{\AtKey{eG16.29-30}\Mk{mG16.29-30}{151}{152}{0}{0}}{\hyperlink{oG16.29-30}{\color{Ochre}}}{Why? Because he says, “Divide the distance between the Earth and the Sun.” The Earth is the gnomon, the Sun’s hypotenuse in yojanas is the distance between the gnomon and the base, and the honored Bhāskara himself, the one lamp of the whole world, is the height of the lamp. So it will never do to find the distance in yojanas from Vivasvat to the surface of the Earth this way. In saying “the distance between the Earth and the Sun” he gives us a number of yojanas already known.}
\Pr{\AtKey{eG16.31}}{\hyperlink{oG16.31}{\color{Ochre}}}{But suppose we say, “Savitṛ himself is the height of the lamp. We are finding the measure of Savitṛ’s diameter.”}
\Pr{\AtKey{eG16.32}}{\hyperlink{oG16.32}{\color{Ochre}}}{That will not do either. We see him seated in the middle of the sky, lighting up the worlds, as many yojanas from the Earth as the hypotenuse of his own orbit measures. So Savitṛ himself cannot be the height of the lamp.}
\Pr{\AtKey{eG16.33-34}}{\hyperlink{oG16.33-34}{\color{Ochre}}}{Or take Vivasvat as the height of the lamp, and the distance in yojanas from Savitṛ to the center of the Earth as the distance to a gnomon as long as the diameter of the whole disk of the Earth. That will not do either. For one thing, there is nowhere for a second gnomon of that size to stand. So I was quite right to say, “It makes no sense even to bring up the calculation with a lamp and two shadows.”}
\Pr{\AtKey{eG16.35-36}\Mk{mG16.35-36}{153}{153}{0}{0}}{\hyperlink{oG16.35-36}{\color{Ochre}}}{Besides, we read that this Earth is round like a ball. We live on its surface. Since the circumference curves, we cannot set up the gnomon and shadow here as the base and upright for the calculation. The gnomon and its shadow make a figure with a base, an upright, and a hypotenuse on ground leveled with water. There is no way of leveling so much of the Earth. Still, let us grant it and take an example. At Ujjayinī at the equinox, when the Sun with its hot rays is at midday, the shadow is 5 fingerbreadths. That gives a geographical latitude of 22 degrees 37 minutes. From this geographical latitude we get 207 yojanas for the distance between Laṅkā and Ujjayinī.}
\Pr{\AtKey{eG16.40-42}\Mk{mG16.40-42}{154}{155}{0}{0}}{\hyperlink{oG16.40-42}{\color{Ochre}}}{North of Ujjayinī, at Sthāneśvara, the noon shadow at that same equinox is 7 fingerbreadths. That gives a geographical latitude of 30\,\Fr{1}{4} degrees. From this geographical latitude we get 275 yojanas for the distance between Laṅkā and Sthāneśvara.}
\Pr{\AtKey{eG16.43-45}}{\hyperlink{oG16.43-45}{\color{Ochre}}}{Here the difference between these numbers of yojanas, 68, is the distance between the two gnomons. Add the difference between the shadows, 2, to 68. The distance between the tips of the shadows is 70. Now do the calculation. By the operation that begins “Multiply the distance between the tips of the shadows by the shadow” you get the upright in yojanas. And when you use the second shadow to get it, the number of yojanas ought to be precisely the distance in yojanas from Laṅkā to Sthāneśvara, since at that time the place directly below Vivasvat is Laṅkā.}
\Pr{\AtKey{eG16.46-47}\Mk{mG16.46-47}{156}{156}{0}{0}}{\hyperlink{oG16.46-47}{\color{Ochre}}}{\Leaf{96}Whether the base is Vivasvat or the height of Vivasvat, then, the upright has to measure as many yojanas as there are between Laṅkā and Sthāneśvara. So the arithmetic too fails us here. And for a start the upright from which the base is to be found has yet to be established. To take that unestablished quantity and use it to establish a base already established makes no sense. There is another point. We have seen for ourselves the shadow cast by a gnomon of 12 fingerbreadths. How can we take that shadow, measured in fingerbreadths, and do the calculation in yojanas?}
\Pr{\AtKey{eG16.49-50}}{\hyperlink{oG16.49-50}{\color{Ochre}}}{Suppose you say, “A gnomon 12 yojanas high casts a shadow of 5 yojanas or 7 yojanas.” With a gnomon of that size you cannot tell with a plumb line whether it stands straight. You cannot even lift it and set it up. And you have to find the shadow on level ground. Over so many yojanas there are hollows, rises, rivers, and all sorts of unevenness. So there is no way of knowing the shadow. The height and diameter of the thousand-rayed Sun therefore stand just as we know them from what has been handed down. So there is no call here to spread this net of all the different ways of calculating.}
\HeadC{s29}{The square of the hypotenuse, and the arrows of a circle}{Verse 17}{The square of the hypotenuse, and the arrows of a circle}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eG17.1}}{\hyperlink{oG17.1}{\color{Ochre}}}{To find the hypotenuse he says:}
\VerseAr{\AtKey{eG17.2}}{यश्चैव भुजावर्गः कोटीवर्गश्च कर्णवर्गः सः\Dn{}}{yaś caiva bhujāvargaḥ koṭīvargaś ca karṇavargaḥ saḥ}{The square of the base plus the square of the upright is the square of the hypotenuse.}
\Pr{\AtKey{eG17.3}}{\hyperlink{oG17.3}{\color{Ochre}}}{Take the square of the base and the square of the upright. Those two squares together give the square of the hypotenuse.}
\Lab{\AtKey{eG17.4}}{Example:}
\VerseQe{\AtKey{eG17.5}}{When the base and upright are 3 and 4, when the two measure 6 and 8, and when they are 12 and 9, give the hypotenuses in that order.}
\Lab{\AtKey{eG17.6}}{\Leaf{97}Setting out:}
\FigWith{\ENset}{\AtKey{eG17.10-12}}{\hyperlink{oG17.10-12}{\color{Ochre}}}{\RI{Working:} Here are the base and upright, 3 and 4. Their squares are 9 and 16. Together they give the square of the hypotenuse, 25. Its square root is the hypotenuse, 5. This is how to apply the rule for the hypotenuse in a right triangle, or for the diagonal in a rectangle. In this way we get 10 and 15 for the hypotenuses in the two remaining figures.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (0,0) -- (0,8.1) -- (10.8,0) -- cycle;
\draw[line width=0.5pt] (19.8,0) -- (19.8,16.2) -- (41.4,0) -- cycle;
\draw[line width=0.5pt] (50.4,0) -- (50.4,32.4) -- (74.7,0) -- cycle;
\node[inner sep=0pt] at (-2.5,4.05) {\FN{3}};
\node[inner sep=0pt] at (5.4,-2.8) {\FN{4}};
\node[inner sep=0pt] at (17.3,8.1) {\FN{6}};
\node[inner sep=0pt] at (30.6,-2.8) {\FN{8}};
\node[inner sep=0pt] at (47.9,16.2) {\FN{12}};
\node[inner sep=0pt] at (62.55,-2.8) {\FN{9}};
\end{tikzpicture}}{\textbf{Figure 43.} Base and upright; the hypotenuse is asked.\enspace{\color{Faint}p. 97}}{53}
\par\needspace{98pt}
\Pr{\AtKey{eG17.13}}{\hyperlink{oG17.13}{\color{Ochre}}}{To find the chord at a given depth in a circle, he gives the second half of the āryā verse:}
\VerseAr{\AtKey{eG17.14}\Mk{mG17.14}{157}{157}{0}{0}}{वृत्ते शरसंवर्गोऽर्धज्यावर्गः स खलु धनुषोः\DDn\,१७\DDn{}}{vṛtte śarasaṃvargo ‘rdhajyāvargaḥ sa khalu dhanuṣoḥ}{In a circle, the product of the arrows of the two arcs is the square of the half-chord.}
\Pr{\AtKey{eG17.15-16}}{\hyperlink{oG17.15-16}{\color{Ochre}}}{“In a circle” means in the circular figure. \emph{Śarayoḥ saṃvargaḥ}, “the product of the two arrows,” gives \emph{śarasaṃvargaḥ}. That is the square of the half-chord. “Of the two arcs.” It is the square of the half-chord of just those two arcs.}
\Lab{\AtKey{eG17.17}}{Example:}
\VerseQe{\AtKey{eG17.18}}{In a circle of diameter 10, I saw two arrows measuring 2 and 8. In that same circle I saw two measuring 9 and 1. Tell me the two half-chords in order.}
\Lab{\AtKey{eG17.19}}{Setting out:}
\FigWith{\ENset}{\AtKey{eG17.22-25}}{\hyperlink{oG17.22-25}{\color{Ochre}}}{\Leaf{98}\RI{Working:} The two arrows are 2 and 8. Their product is the square of the half-chord, 16. Its square root is 4. That is the half-chord. In the second example the half-chord comes to 3.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (16,0) circle[radius=16];
\draw[line width=0.5pt] (16,-16) -- (16,16);
\draw[line width=0.5pt] (3.2,9.6) -- (28.8,9.6);
\draw[line width=0.5pt] (57,0) circle[radius=16];
\draw[line width=0.5pt] (57,-16) -- (57,16);
\draw[line width=0.5pt] (47.4,12.8) -- (66.6,12.8);
\node[inner sep=0pt] at (18.1,12.8) {\FN{2}};
\node[inner sep=0pt] at (18.1,-3.2) {\FN{8}};
\node[inner sep=0pt] at (13.2,0) {\FN{10}};
\node[inner sep=0pt] at (59.1,14.4) {\FN{1}};
\node[inner sep=0pt] at (59.1,-1.6) {\FN{9}};
\node[inner sep=0pt] at (54.2,0) {\FN{10}};
\end{tikzpicture}}{\textbf{Figure 44.} Two arrows of a circle, 2 and 8, 1 and 9.\enspace{\color{Faint}p. 97}}{48}
\Pr{\AtKey{eG17.26-28}\Mk{mG17.26-28}{158}{158}{0}{0}}{\hyperlink{oG17.26-28}{\color{Ochre}}}{This is just where they explain the examples about the hawk and the mouse. Take the half-chord as the base, and the distance between the half-chord and the center of the circle as the upright. The square root of the sum of their squares is the hypotenuse, the radius of the circle. Let me show you:}
\Lab{\AtKey{eG17.29}}{Setting out:}
\FigWith{\ENset}{\AtKey{eG17.31-32}\Mk{mG17.31-32}{159}{159}{0}{0}}{\hyperlink{oG17.31-32}{\color{Ochre}}}{This half-chord is the height of the hawk’s perch. The distance between the half-chord and the circumference is the ground the mouse has to run over. Half the diameter, the hypotenuse, is the hawk’s path. The center of the circle is where the mouse is killed. Here the height of the hawk’s perch is the half-chord, so take its square. The ground the mouse has to run over is the arrow, so divide by that. The quotient is the second arrow. Use this to carry out “add the difference, subtract the difference.” You get the ground the mouse still has to cover to get home and the length of the hypotenuse along which the hawk flies.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (0,0) circle[radius=17];
\draw[line width=0.4pt] (-17,0) -- (17,0);
\draw[line width=0.9pt] (-11.5,0) -- (17,0);
\draw[line width=0.9pt] (-11.5,-12.52) -- (-11.5,12.52);
\draw[line width=0.9pt] (0,0) -- (-11.5,12.52);

\end{tikzpicture}}{\textbf{Figure 45.} The hawk and the mouse in the circle. The hawk sits at the upper end of the chord, the mouse runs along the diameter from its right end, and they meet in the center.\enspace{\color{Faint}p. 98}}{50}
\Pr{\AtKey{eG17.35-37}\Mk{mG17.35-37}{160}{160}{0}{0}}{\hyperlink{oG17.35-37}{\color{Ochre}}}{This very second arrow, the long one, appears in the example of the broken bamboo in the shape of half a triangle. We have shown that too. In this way just the seed of the calculation has been taught.}
\Lab{\AtKey{eG17.38}}{An example:}
\Pr{\AtKey{eG17.39-42}}{\hyperlink{oG17.39-42}{\color{Ochre}}}{\Leaf{99}A hawk was perched on a wall 12 cubits high. He saw a mouse that had come out 24 cubits from the foot of the wall, and the mouse saw him. In terror the mouse made off as fast as it could for its home in the wall. On the way the hawk flew down the hypotenuse and killed it. I want to know how much ground the mouse covered and how far the hawk came.}
\Lab{\AtKey{eG17.43}}{Setting out:}
\FigWith{\ENset}{\AtKey{eG17.45-46}\Mk{mG17.45-46}{161}{161}{0}{0}}{\hyperlink{oG17.45-46}{\color{Ochre}}}{\RI{Working:} The square of the hawk’s height is 144. Divide this by 24, the measure of the ground the mouse has to run over. You get 6. Add this difference to the ground the mouse has to run over and you have 30. Subtract it and you have 18. Halve the two. The hawk’s flight and the distance to the mouse’s home are 15 and 9, respectively.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.6pt] (0,22.8) -- (0,0) -- (45.6,0);
\draw[line width=0.6pt] (0,22.8) -- (17.1,0);
\draw[->,line width=0.4pt,dash pattern=on 1.6pt off 1.4pt] (20.2,-3.6) -- (0,-3.6);
\draw[->,line width=0.4pt,dash pattern=on 1.6pt off 1.4pt] (25.4,-3.6) -- (45.6,-3.6);
\node[inner sep=0pt] at (-2.8,11.4) {\FN{12}};
\node[inner sep=0pt] at (22.8,-3.6) {\FN{24}};
\end{tikzpicture}}{\textbf{Figure 46.} The hawk on the wall and the mouse.\enspace{\color{Faint}p. 99}}{44}
\Lab{\AtKey{eG17.47}}{Example:}
\VerseQe{\AtKey{eG17.48}}{A hawk sits on a post 18 high. A mouse has come 81 away from home. Afraid of the hawk,}\RunOn 
\VerseQe{\AtKey{eG17.49}}{it runs with its eye on home, and on the way the cruel bird strikes it down. Tell me how much farther it has to go to reach its hole, or how far the hawk has flown.}
\Lab{\AtKey{eG17.50}}{Setting out:}
\FigWith{\ENset}{\AtKey{eG17.52}}{\hyperlink{oG17.52}{\color{Ochre}}}{We get 38\,\Fr{1}{2} for the ground the mouse still had to cover and 42\,\Fr{1}{2} for the hawk’s flight.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.6pt] (0,12.96) -- (0,0) -- (58.32,0);
\draw[line width=0.6pt] (0,12.96) -- (27.72,0);
\draw[->,line width=0.4pt,dash pattern=on 1.6pt off 1.4pt] (26.56,-3.6) -- (0,-3.6);
\draw[->,line width=0.4pt,dash pattern=on 1.6pt off 1.4pt] (31.76,-3.6) -- (58.32,-3.6);
\node[inner sep=0pt] at (-2.8,6.48) {\FN{18}};
\node[inner sep=0pt] at (29.16,-3.6) {\FN{81}};
\end{tikzpicture}}{\textbf{Figure 47.} The hawk on the pillar and the mouse.\enspace{\color{Faint}p. 99}}{34}
\par\needspace{98pt}
\Pr{\AtKey{eG17.53}}{\hyperlink{oG17.53}{\color{Ochre}}}{Here is an example on a broken bamboo, to be done in just the same way:}
\VerseQe{\AtKey{eG17.54}\Mk{mG17.54}{162}{162}{0}{0}}{The wind brought down a bamboo 18 high. It fell 6 away from its foot, making a triangle. Where must it have broken?}
\Lab{\AtKey{eG17.55}}{\Leaf{100}Setting out:}
\FigWith{\ENset}{\AtKey{eG17.57}}{\hyperlink{oG17.57}{\color{Ochre}}}{The bamboo is 18. The distance away from the foot gives the measure of the half-chord, 6. Its square is 36. Divide by the length of the bamboo, 18, and you get 2. As before, “add the difference, subtract the difference, and halve.” The two pieces of bamboo are 10 and 8.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.6pt] (0,39.6) -- (0,0) -- (13.2,0) -- (0,17.6);
\draw[->,line width=0.4pt,dash pattern=on 1.6pt off 1.4pt] (-4.6,17.4) -- (-4.6,0);
\draw[->,line width=0.4pt,dash pattern=on 1.6pt off 1.4pt] (-4.6,22.2) -- (-4.6,39.6);
\node[inner sep=0pt] at (-4.6,19.8) {\FN{18}};
\node[inner sep=0pt] at (6.6,-2.8) {\FN{6}};
\end{tikzpicture}}{\textbf{Figure 48.} The bamboo of 18.\enspace{\color{Faint}p. 100}}{60}
\Lab{\AtKey{eG17.58}}{Example:}
\VerseQe{\AtKey{eG17.59}\Mk{mG17.59}{163}{163}{0}{0}}{The wind brought down a bamboo 16 cubits high. It fell 8 away from its own foot. Tell me where Marutvat broke it.}
\Lab{\AtKey{eG17.60}}{Setting out:}
\FigWith{\ENset}{\AtKey{eG17.62}}{\hyperlink{oG17.62}{\color{Ochre}}}{The two pieces of bamboo come to 10 and 6.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.6pt] (0,35.2) -- (0,0) -- (17.6,0) -- (0,13.2);
\draw[->,line width=0.4pt,dash pattern=on 1.6pt off 1.4pt] (-4.6,15.2) -- (-4.6,0);
\draw[->,line width=0.4pt,dash pattern=on 1.6pt off 1.4pt] (-4.6,20) -- (-4.6,35.2);
\node[inner sep=0pt] at (-4.6,17.6) {\FN{16}};
\node[inner sep=0pt] at (8.8,-2.8) {\FN{8}};
\end{tikzpicture}}{\textbf{Figure 49.} The bamboo of 16.\enspace{\color{Faint}p. 100}}{56}
\Pr{\AtKey{eG17.63-65}}{\hyperlink{oG17.63-65}{\color{Ochre}}}{In the lotus examples the visible length of the lotus is one arrow. The distance the lotus goes before it sinks is the half-chord. As before, divide the square of the half-chord by the arrow to get the long arrow. With the visible part of the lotus, apply the rule for finding two quantities from their sum and difference. That gives the water’s depth and the lotus’s length.}
\Lab{\AtKey{eG17.66}}{\Leaf{101}Example:}
\VerseQe{\AtKey{eG17.67}\Mk{mG17.67}{164}{164}{0}{0}}{A lotus in bloom shows 8 fingerbreadths above the water. A gust of wind carries it over, and at one cubit it sinks. Quick, tell me the length of the lotus and the depth of the water.}
\Lab{\AtKey{eG17.68}}{Setting out:}
\FigWith{\ENset}{\AtKey{eG17.70}}{\hyperlink{oG17.70}{\color{Ochre}}}{The visible part of the lotus is 8. The ground it covers before it sinks is 24.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\filldraw[line width=0.5pt,fill=black!12] (0,0) circle[radius=21];
\draw[line width=0.35pt] (-21,0) -- (21,0);
\draw[line width=0.35pt] (-12.6,16.8) -- (12.6,16.8);
\draw[line width=0.8pt] (0,0) -- (0,21);
\draw[line width=0.8pt] (0,0) -- (12.6,16.8);
\begin{scope}[shift={(0,19.8)}]\filldraw[fill=white,line width=.35pt] (0,0) .. controls (-1.7,.7) and (-1.4,2) .. (0,2.7) .. controls (1.4,2) and (1.7,.7) .. (0,0);\draw[line width=.3pt] (0,0) .. controls (-2.6,.2) and (-2.4,1.5) .. (-1.7,2) (0,0) .. controls (2.6,.2) and (2.4,1.5) .. (1.7,2);\end{scope}
\begin{scope}[shift={(12.6,16)}]\filldraw[fill=white,line width=.35pt] (0,0) .. controls (-1.7,.7) and (-1.4,2) .. (0,2.7) .. controls (1.4,2) and (1.7,.7) .. (0,0);\draw[line width=.3pt] (0,0) .. controls (-2.6,.2) and (-2.4,1.5) .. (-1.7,2) (0,0) .. controls (2.6,.2) and (2.4,1.5) .. (1.7,2);\end{scope}
\node[inner sep=0pt] at (-2.6,18.9) {\FN{8}};
\node[inner sep=0pt] at (6.3,14.4) {\FN{24}};
\end{tikzpicture}}{\textbf{Figure 50.} The lotus that goes under at a distance of 24.\enspace{\color{Faint}p. 101}}{59}
\Pr{\AtKey{eG17.71-73}}{\hyperlink{oG17.71-73}{\color{Ochre}}}{\RI{Working:} The square of the half-chord, 24, is 576. Divide by 8, the visible part of the lotus. You get 72. Add the visible part of the lotus to that and you have 80. Subtract it and you have 64. Halve these two. The length of the lotus and the depth of the water are 40 and 32.}
\Lab{\AtKey{eG17.74}}{Example:}
\VerseQe{\AtKey{eG17.75}\Mk{mG17.75}{165}{165}{0}{0}}{A lotus that shows 6 fingerbreadths sinks when it has gone two cubits from its root. I want to know how long the flower born in the mud is and how deep the water.}
\Lab{\AtKey{eG17.76}}{\Leaf{102}Setting out:}
\FigWith{\ENset}{\AtKey{eG17.78-79}}{\hyperlink{oG17.78-79}{\color{Ochre}}}{The part you can see is 6. The ground it covers before it sinks is 48. As before, we get 195 for the length of the flower born in the mud and 189 for the depth of the water.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\filldraw[line width=0.5pt,fill=black!12] (0,0) circle[radius=21];
\draw[line width=0.35pt] (-21,0) -- (21,0);
\draw[line width=0.35pt] (-12.6,16.8) -- (12.6,16.8);
\draw[line width=0.8pt] (0,0) -- (0,21);
\draw[line width=0.8pt] (0,0) -- (12.6,16.8);
\begin{scope}[shift={(0,19.8)}]\filldraw[fill=white,line width=.35pt] (0,0) .. controls (-1.7,.7) and (-1.4,2) .. (0,2.7) .. controls (1.4,2) and (1.7,.7) .. (0,0);\draw[line width=.3pt] (0,0) .. controls (-2.6,.2) and (-2.4,1.5) .. (-1.7,2) (0,0) .. controls (2.6,.2) and (2.4,1.5) .. (1.7,2);\end{scope}
\begin{scope}[shift={(12.6,16)}]\filldraw[fill=white,line width=.35pt] (0,0) .. controls (-1.7,.7) and (-1.4,2) .. (0,2.7) .. controls (1.4,2) and (1.7,.7) .. (0,0);\draw[line width=.3pt] (0,0) .. controls (-2.6,.2) and (-2.4,1.5) .. (-1.7,2) (0,0) .. controls (2.6,.2) and (2.4,1.5) .. (1.7,2);\end{scope}
\node[inner sep=0pt] at (-2.6,18.9) {\FN{6}};
\node[inner sep=0pt] at (6.3,14.4) {\FN{48}};
\end{tikzpicture}}{\textbf{Figure 51.} The lotus that goes under at a distance of 48. Not to scale: the lotus is 195 fingerbreadths long.\enspace{\color{Faint}p. 102}}{59}
\Pr{\AtKey{eG17.80}}{\hyperlink{oG17.80}{\color{Ochre}}}{It is just the same in the examples about the fish and the heron. One side of the rectangle is the half-chord and the two sides together are the long arrow. The rest of the calculation is as in the example about the mouse.}
\Lab{\AtKey{eG17.81}}{Example:}
\VerseQe{\AtKey{eG17.82}}{A pond measures 6 by 12. A fish is in the northeast corner and a heron in the northwest corner. In fear of the heron, the fish at once}\RunOn 
\VerseQe{\AtKey{eG17.83}}{cuts across the pond on a slant to the south. The heron comes along the side and kills it. Tell me how far the two went.}
\Lab{\AtKey{eG17.84}}{Setting out:}
\FigWith{\ENset}{\AtKey{eG17.86-89}}{\hyperlink{oG17.86-89}{\color{Ochre}}}{\Leaf{103}Here is the calculation for the heron and fish. The side of the pond is the half-chord, so its square is 36. The two sides together are the long arrow, which comes to 18. Divide by that and you get 2. From this and 18, by taking half the sum and half the difference, we get the distance the fish and the heron each went and the remainder of the side of the pond, 10 and 8. Subtract the remainder of the side from the side. What is left is the distance from the southwest corner to the place the fish reached.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.6pt] (0,0) -- (38.4,0) -- (38.4,19.2) -- (0,19.2) -- cycle;
\draw[line width=0.5pt] (38.4,19.2) -- (12.8,0);
\draw[->,line width=0.5pt] (38.4,19.2) -- (24.64,8.88);
\draw[->,line width=0.5pt] (0,19.2) -- (0,9.6);
\draw[->,line width=0.5pt] (0,0) -- (6.72,0);
\node[inner sep=0pt] at (-2.4,9.6) {\FN{6}};
\node[inner sep=0pt] at (19.2,21.8) {\FN{12}};
\node[inner sep=0pt] at (19.2,25.8) {\FN{N}};
\node[inner sep=0pt] at (41.8,9.6) {\FN{E}};
\node[inner sep=0pt] at (19.2,-3.4) {\FN{S}};
\end{tikzpicture}}{\textbf{Figure 52.} The fish swims across, the heron walks along two sides.\enspace{\color{Faint}p. 102}}{48}
\Lab{\AtKey{eG17.90}}{Example:}
\VerseQe{\AtKey{eG17.91}}{A pond measures 12 by 10. The heron is in the southeast corner and the fish in the northeast. The fish goes west and is killed. Tell me how far.}
\Lab{\AtKey{eG17.92}}{Setting out:}
\FigWith{\ENset}{\AtKey{eG17.94-97}\Mk{mG17.94-97}{166}{166}{0}{0}}{\hyperlink{oG17.94-97}{\color{Ochre}}}{Calculating as before, we find that the heron went 3\,\Fr{3}{11} from the southwest corner. The fish’s course reaches 8\,\Fr{8}{11} along the west side. We have done all this by working the seed calculation backward. In every one of these figures the way to check is by this rule alone, “The square of the base plus the square of the upright is the square of the hypotenuse.”}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.6pt] (0,0) -- (34.8,0) -- (34.8,29) -- (0,29) -- cycle;
\draw[line width=0.5pt] (0,29) -- (25.31,0);
\draw[->,line width=0.5pt] (0,29) -- (12.65,14.5);
\draw[->,line width=0.5pt] (34.8,29) -- (34.8,14.5);
\draw[->,line width=0.5pt] (34.8,0) -- (29.87,0);
\node[inner sep=0pt] at (17.4,26.4) {\FN{12}};
\node[inner sep=0pt] at (31.6,12.18) {\FN{10}};
\node[inner sep=0pt] at (17.4,32.2) {\FN{E}};
\node[inner sep=0pt] at (38,14.5) {\FN{S}};
\node[inner sep=0pt] at (17.4,-3.4) {\FN{W}};
\node[inner sep=0pt] at (-3.2,14.5) {\FN{N}};
\end{tikzpicture}}{\textbf{Figure 53.} The second pond.\enspace{\color{Faint}p. 103}}{55}
\par\needspace{238pt}
\HeadC{s30}{Two circles that overlap}{Verse 18}{Two circles that overlap}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eG18.1}}{\hyperlink{oG18.1}{\color{Ochre}}}{To find the arrows that measure how far the circles go into each other, he says:}
\VerseAr{\AtKey{eG18.2}\Mk{mG18.2}{167}{167}{0}{0}}{ग्रासोने द्वे वृत्ते ग्रासगुणे भाजयेत्पृथक्त्वेन\Dn{}\\\relax ग्रासोनयोगलब्धौ संपातशरौ परस्परतः\DDn\,१८\DDn{}}{grāsone dve vṛtte grāsaguṇe bhājayet pṛthaktvena\\\relax grāsonayogalabdhau saṃpātaśarau parasparataḥ}{Subtract the bite from each of the two circles, multiply by the bite, and divide each by the sum of the two without the bite. What comes out are the arrows at the crossing, each belonging to the other circle.}
\Pr{\AtKey{eG18.3-6}}{\hyperlink{oG18.3-6}{\color{Ochre}}}{\Leaf{104}“Subtract the bite,” \emph{grāsone}, means the two with the bite taken off, \emph{grāsena ūne}. Which two? “The two circles,” the pair of disks, the one that is seized and the one that seizes it. “Multiply by the bite,” \emph{grāsaguṇe}. The two that have the bite for their multiplier are \emph{grāsaguṇe}. “Divide each,” one at a time. By what? “By the sum of the two without the bite.” The sum, \emph{yogaḥ}, of the two without the bite, \emph{grāsonayoḥ}, gives \emph{grāsonayogaḥ}. It is those very two circles, each with the bite removed, added together. The two results of division by that sum, \emph{grāsonayogena labdhau}, give \emph{grāsonayogalabdhau}.}
\Pr{\AtKey{eG18.9-10}}{\hyperlink{oG18.9-10}{\color{Ochre}}}{The arrows, \emph{śarau}, at the crossing, \emph{saṃpāte}, are the \emph{saṃpātaśarau}, “arrows at the crossing.” They measure how far the circles overlap. “Each belonging to the other circle” means each comes from the other. For the one with the great diameter has a small arrow, because the circle is large. The one with the small diameter has a large arrow. For even a little piece of a small circle is seen to curve sharply. It is otherwise with a large circle. That is why each of the two arrows at the crossing comes from the other circle.}
\Lab{\AtKey{eG18.14}}{Example:}
\VerseQe{\AtKey{eG18.15}\Mk{mG18.15}{168}{168}{0}{0}}{When the one made of darkness, 80 across, hides 8 of the Moon’s 32, how long are the two arrows, that of Rāhu and that of the Moon, whose disk is quite full? That is what I want to know.}
\Lab{\AtKey{eG18.16}}{Setting out:}
\FigWith{\ENset}{\AtKey{eG18.18-21}}{\hyperlink{oG18.18-21}{\color{Ochre}}}{\Leaf{105}\RI{Working:} Take the bite from the two circles and you have 72 and 24. Multiply by the bite, 576 and 192. The sum of the two without the bite is 96. Divide by this and we get the two arrows, 6 for the Moon and 2 for Rāhu, each belonging to the other circle.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (9.92,0) circle[radius=9.92];
\draw[line width=0.5pt] (39.68,0) circle[radius=24.8];
\draw[line width=0.4pt] (0,0) -- (64.48,0);
\node[inner sep=0pt] at (7.44,2.4) {\FN{32}};
\node[inner sep=0pt] at (17.36,2.4) {\FN{8}};
\node[inner sep=0pt] at (39.68,2.4) {\FN{80}};
\end{tikzpicture}}{\textbf{Figure 54.} The darkness of diameter 80 and the Moon of 32, with a bite of 8.\enspace{\color{Faint}p. 104}}{66}
\par\needspace{256pt}
\HeadC{s31}{The sum of a series}{Verse 19}{The sum of a series}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eG19.1}}{\hyperlink{oG19.1}{\color{Ochre}}}{Now, to show how to reckon with a series, he says:}
\VerseAr{\AtKey{eG19.2}\Mk{mG19.2}{169}{169}{0}{0}}{इष्टं व्येकं दलितं सपूर्वमुत्तरगुणं समुखं मध्यम्\Dn{}\\\relax इष्टगुणितमिष्टधनं त्वथवाऽऽद्यन्तं पदार्धहतम्\DDn\,१९\DDn{}}{iṣṭaṃ vyekaṃ dalitaṃ sapūrvam uttaraguṇaṃ samukhaṃ madhyam\\\relax iṣṭaguṇitam iṣṭadhanaṃ tv athavā’’dyantaṃ padārdhahatam}{Take the number of terms you want, subtract 1, halve it, add the number of terms that come before, multiply by the common difference, and add the first term. That is the middle amount. Multiplied by the number you want, it is the sum you want. Or else add the first and the last and multiply by half the number of terms.}
\Pr{\AtKey{eG19.3-5}}{\hyperlink{oG19.3-5}{\color{Ochre}}}{\emph{Iṣṭam}, “what you want,” is what you wish for. \emph{Vyekam}, “less 1,” means with 1 taken away. \emph{Dalitam}, “halved,” means divided in half. \emph{Sapūrvam}, “with what comes before.” The word \emph{pūrva} refers to the terms that stand before the term you want. \emph{Sapūrvam} means with the number of those terms added. \emph{Uttaraguṇam}, “multiplied by the common difference,” means that the common difference is the multiplier. \emph{Samukham}, “with the first term added.” \emph{Mukha} means the beginning, and \emph{samukham} means with that beginning added. This gives the value of the middle amount. \emph{Iṣṭaguṇitam}, “multiplied by the number you want,” means multiplied by that number. \emph{Iṣṭadhanam}, “the sum you want,” is the sum for the number of terms you want.}
\Pr{\AtKey{eG19.12-14}\Mk{mG19.12-14}{170}{170}{0}{0}}{\hyperlink{oG19.12-14}{\color{Ochre}}}{There are several rules here, each standing on its own. How they go together depends on how you combine the words. “Take the number of terms you want, subtract 1, halve it, multiply by the common difference, and add the first term” is the rule for finding the middle amount. “The middle amount multiplied by the number you want is the sum you want” gives the sum of the series.}
\Pr{\AtKey{eG19.15-18}}{\hyperlink{oG19.15-18}{\color{Ochre}}}{“Take the number of terms you want, subtract 1, add the number of terms that come before, multiply by the common difference, and add the first term” gives the last term, the next to last, and so on. “Take the number of terms you want, subtract 1, halve it, add the number of terms that come before, multiply by the common difference, and add the first term. Multiplied by the number you want, it is the sum you want.” This gives the sum for as many terms as you like partway through the series. That is how he has tied all these rules together in three quarters of an āryā verse. I will show you how they work, in order, in the examples themselves.}
\Lab{\AtKey{eG19.19}}{Example:}
\VerseQe{\AtKey{eG19.20}}{The first term of a series is 2. They give the common difference as 3 and the number of terms as 5. Tell me the middle amount and the sum of all the terms.}
\Pr{\AtKey{eG19.21}}{\hyperlink{oG19.21}{\color{Ochre}}}{\RI{Setting out:} first term 2, common difference 3, number of terms 5.}
\Pr{\AtKey{eG19.22-23}}{\hyperlink{oG19.22-23}{\color{Ochre}}}{\RI{Working:} The number you want is the number of terms, 5. Subtract 1 and you have 4. Halve it, 2. Multiply by the common difference, 6. Add the first term, 8. This is the middle amount. Multiply this very amount by the number of terms you want and the sum of all the terms comes to 40.}
\Lab{\AtKey{eG19.24}}{\Leaf{106}Example:}
\VerseQe{\AtKey{eG19.25}}{A series begins with 8 and they give its common difference as 5. It has 18 terms. Give the middle amount and the sum of all the terms.}
\Pr{\AtKey{eG19.26-27}}{\hyperlink{oG19.26-27}{\color{Ochre}}}{\RI{Setting out:} first term 8, common difference 5, number of terms 18. As before, we get 50\,\Fr{1}{2} for the middle amount and 909 for the sum of all the terms.}
\par\needspace{98pt}
\Pr{\AtKey{eG19.28}}{\hyperlink{oG19.28}{\color{Ochre}}}{An example on finding the last term, the next to last, and so on:}
\VerseQe{\AtKey{eG19.29}}{A series with common difference 11 and first term 7 has 25 terms. Tell me quickly what the last and next to last terms are. And how much is the 20th?}
\Pr{\AtKey{eG19.30}}{\hyperlink{oG19.30}{\color{Ochre}}}{\RI{Setting out:} first term 7, common difference 11, number of terms 25.}
\Pr{\AtKey{eG19.31}\Mk{mG19.31}{171}{171}{0}{0}}{\hyperlink{oG19.31}{\color{Ochre}}}{\RI{Working:} We want the 25th. It takes just one term to complete the 25, so take one unit, 1. Subtract 1 from this and you have zero, 0. “Add the number of terms that come before.” Add zero to 24 and you have 24. Multiply by the common difference, 264. Add the first term, 271. This is the last term. To find the next to last term, we have 23 terms before it. With these, the calculation we used before gives 260 for the next to last term. The 20th has 19 terms before it. With these we get 216 as before for the value of the 20th term.}
\par\needspace{98pt}
\Pr{\AtKey{eG19.36}}{\hyperlink{oG19.36}{\color{Ochre}}}{An example on finding the sum of as many terms as you like partway through the series:}
\VerseQe{\AtKey{eG19.37}\Mk{mG19.37}{172}{172}{0}{0}}{Day after day in the month of Kārttika a king makes gifts in succession, starting with 2 and increasing each gift by 3. When fifteen days have passed, a Brahmin}\RunOn 
\VerseQe{\AtKey{eG19.38}}{deeply versed in brahman arrives. He is given the sum for ten days and another man the amount that accrues in five days. Tell me the sums the two receive.}
\Pr{\AtKey{eG19.39}\Mk{mG19.39}{173}{173}{0}{0}}{\hyperlink{oG19.39}{\color{Ochre}}}{\RI{Setting out:} first term 2, common difference 3, number of terms 30. \Leaf{107}The man versed in brahman arrived after fifteen days. What he received was the sum that accumulated over the ten days beginning with the sixteenth. So take 10 as the number wanted. “Less one” gives 9. “Halve it” gives 4\,\Fr{1}{2}. “Add the number of terms that come before” gives 19\,\Fr{1}{2}. “Multiply by the common difference” gives 58\,\Fr{1}{2}. “Add the first term” gives 60\,\Fr{1}{2}. “Multiplied by the number wanted, the sum wanted.” Multiplying by 10 gives 605. For the other man it is 415.}
\Lab{\AtKey{eG19.42}}{Example:}
\VerseQe{\AtKey{eG19.43}}{The first term is 15, the common difference is said to be 18, and there are 30 terms. Quickly work out the sum of the middle ten.}
\Pr{\AtKey{eG19.44-46}}{\hyperlink{oG19.44-46}{\color{Ochre}}}{\RI{Setting out:} first term 15, common difference 18, number of terms 30. Leave ten out at each end and the terms in the middle number 10. The calculation we used before gives 2,760.}
\par\needspace{98pt}
\Pr{\AtKey{eG19.47}}{\hyperlink{oG19.47}{\color{Ochre}}}{He gives another way of finding the sum of all the terms in one more quarter of the āryā:}
\VerseQe{\AtKey{eG19.48}}{Or else add the first and the last and multiply by half the number of terms.}
\Pr{\AtKey{eG19.49-52}}{\hyperlink{oG19.49-52}{\color{Ochre}}}{“Or else.” Here is another way. \emph{Ādyantam} is \emph{ādi}, “first,” and \emph{anta}, “last.” By “first” we understand the value of the first term, and by “last” the value of the last term. Those together make up \emph{ādyantam}. \emph{Pada} means the number of terms. \emph{Padārdha} is half that number and \emph{padārdhahatam} means multiplied by half the number of terms. Multiply the sum of the first and last by half the number of terms and you get the sum you want, since “it is the sum you want” carries over.}
\Lab{\AtKey{eG19.55}}{Example:}
\VerseQe{\AtKey{eG19.56}}{The first conch costs 5 and the last costs 95. Tell me the price of all 11 conchs.}
\Pr{\AtKey{eG19.57-58}}{\hyperlink{oG19.57-58}{\color{Ochre}}}{\RI{Setting out:} price of the first conch 5, of the last 95, conchs 11.}
\Pr{\AtKey{eG19.59}}{\hyperlink{oG19.59}{\color{Ochre}}}{\RI{Working:} The prices of the first and last come to 100. Half the number of terms is 5\,\Fr{1}{2}. Multiply by this and the price of all the conchs is 550.}
\Lab{\AtKey{eG19.60}}{\Leaf{108}Example:}
\VerseQe{\AtKey{eG19.61}}{Those who know give the first term as 1, the last as 100, and the number of terms as just as many. How much does it all come to?}
\Pr{\AtKey{eG19.62-64}}{\hyperlink{oG19.62-64}{\color{Ochre}}}{\RI{Setting out:} first term 1, last term 100, number of terms the same, 100. As before, the sum of all the terms comes to 5,050.}
\par\needspace{256pt}
\HeadC{s32}{The number of terms}{Verse 20}{The number of terms}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eG20.1}}{\hyperlink{oG20.1}{\color{Ochre}}}{To find the number of terms, he says:}
\VerseAr{\AtKey{eG20.2}\Mk{mG20.2}{174}{174}{0}{0}}{गच्छोऽष्टोत्तरगुणिताद् द्विगुणाद्युत्तरविशेषवर्गयुतात्\Dn{}\\\relax मूलं द्विगुणाद्यूनं स्वोत्तरभजितं सरूपार्धम्\DDn\,२०\DDn{}}{gaccho ‘ṣṭottaraguṇitād dviguṇādyuttaraviśeṣavargayutāt\\\relax mūlaṃ dviguṇādyūnaṃ svottarabhajitaṃ sarūpārdham}{Multiply the sum by 8 and by the common difference, and add the square of the difference between twice the first term and the common difference. Take the root, subtract twice the first term, divide by the common difference, add 1, and halve it. That is the number of terms.}
\Pr{\AtKey{eG20.3-5}}{\hyperlink{oG20.3-5}{\color{Ochre}}}{By \emph{gaccha}, “the number of terms,” we understand here the sum of those terms. \emph{Aṣṭottaraguṇitam} means multiplied by 8 and by the common difference. \emph{Aṣṭottaraguṇitāt} means “from that product.”}
\Pr{\AtKey{eG20.6}}{\hyperlink{oG20.6}{\color{Ochre}}}{“Add the square of the difference between twice the first term and the common difference.” \emph{Dviguṇādi} is the first term doubled. \emph{Dviguṇādyuttaraviśeṣa} is the difference between twice the first term and the common difference. \emph{Dviguṇādyuttaraviśeṣavarga} is the square of that difference. \emph{Dviguṇādyuttaraviśeṣavargayuta} means with the square of that difference added. Take the root of the sum of the series, the sum of all the terms, multiplied by 8 and by the common difference, with the square of the difference between twice the first term and the common difference added. “Subtract twice the first term.” \emph{Dviguṇādi} is the first term doubled, and \emph{dviguṇādyūnam} means less that doubled first term. \emph{Svottarabhajitam} means divided by the series’ own common difference. \emph{Sarūpam} means with 1 added. “Half” means halved. This gives the number of terms.}
\Lab{\AtKey{eG20.7}}{Example:}
\VerseQe{\AtKey{eG20.8}}{The first term of a series is given as 5 and its common difference as 7. The total is 95. Tell me how many terms there are.}
\Pr{\AtKey{eG20.9-10}}{\hyperlink{oG20.9-10}{\color{Ochre}}}{\RI{Setting out:} first term 5, common difference 7, sum of all the terms 95.}
\Pr{\AtKey{eG20.11-12}}{\hyperlink{oG20.11-12}{\color{Ochre}}}{\Leaf{109}\RI{Working:} “The sum multiplied by 8 and by the common difference.” Multiply the sum of the series by 8 and by the common difference and it comes to 5,320. Twice the first term is 10. Its difference from the common difference is 3. The square of this is 9. Add it and we have 5,329. The root of this is 73. Subtract twice the first term, 63. Divide by the common difference of this series, 7, and we have 9. Add 1 and we have 10. Half of this gives the number of terms, 5.}
\Lab{\AtKey{eG20.13}}{Example:}
\VerseQe{\AtKey{eG20.14}\Mk{mG20.14}{175}{175}{0}{0}}{The increase and the first term are 9 and 8 respectively, and the sum is given as 583. Tell me the number of terms.}
\Pr{\AtKey{eG20.15-17}}{\hyperlink{oG20.15-17}{\color{Ochre}}}{\RI{Setting out:} first term 8, common difference 9, sum of the series 583. As before, we get 11 for the number of terms.}
\par\needspace{256pt}
\HeadC{s33}{The pile}{Verse 21}{The pile}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eG21.1}}{\hyperlink{oG21.1}{\color{Ochre}}}{To find the sum of the sums, he says:}
\VerseAr{\AtKey{eG21.2}\Mk{mG21.2}{176}{176}{0}{0}}{एकोत्तराद्युपचितेर्गच्छाद्येकोत्तरत्रिसंवर्गः\Dn{}\\\relax षड्भक्तः स चितिघनस्सैकपदघनो विमूलो वा\DDn\,२१\DDn{}}{ekottarādyupaciter gacchādyekottaratrisaṃvargaḥ\\\relax ṣaḍbhaktaḥ sa citighanas saikapadaghano vimūlo vā}{For a pile that begins with 1 and grows by 1, multiply three numbers, the first the number of terms and each 1 more than the one before. A sixth of the product is the solid pile. Or add 1 to the number of terms, cube it, subtract the root of that cube, and take a sixth of what is left.}
\Pr{\AtKey{eG21.3-7}\Mk{mG21.3-7}{177}{177}{0}{0}}{\hyperlink{oG21.3-7}{\color{Ochre}}}{\emph{Uttarādī} are the common difference and the first term. \emph{Ekottarādi} means having 1 for both the common difference and the first term. \emph{Ekottarādyupaciti} is a pile with that common difference and first term. He singles out the \emph{upaciti}, the series, by saying that its common difference and first term are 1. It is just this pile that begins with 1 and grows by 1 that we call a sum.}
\Pr{\AtKey{eG21.8-10}}{\hyperlink{oG21.8-10}{\color{Ochre}}}{For this pile that begins with 1 and grows by 1, the one we call a sum, take the “product of three, the first the number of terms and each 1 more than the one before.” Multiply three numbers beginning with the number of terms and going up by 1. They are the number of terms, that number plus 1, and 1 more again. In other words, the number of terms, that same number plus 1, and that same number plus 2. Multiply the three. “A sixth” means divide by 6. “That is the solid pile.” \emph{Citighana} is the solid made up of the pile. He means the sum of the sums.}
\Pr{\AtKey{eG21.11-12}}{\hyperlink{oG21.11-12}{\color{Ochre}}}{Now for another way of working it out. \emph{Saikapada} is the number of terms with 1 added. \emph{Saikapadaghana} is the cube of the number of terms with 1 added. \emph{Vimūla} means with the root taken away. “Divide by 6” carries over. Or, then, cube the number of terms with 1 added, take away its own root and divide by 6. That gives the solid pile.}
\Lab{\AtKey{eG21.13}}{Example:}
\VerseQe{\AtKey{eG21.14}\Mk{mG21.14}{178}{178}{0}{0}}{Tell me in order the triangular piles for 5, 8, and 14, with as many layers as there are terms, and how the units are arranged.}
\Lab{\AtKey{eG21.15}}{\Leaf{110}Setting out:}
\FigWith{\ENset}{\AtKey{eG21.19}}{\hyperlink{oG21.19}{\color{Ochre}}}{The numbers of terms are 5, 8, and 14, in that order.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (0,0) -- (9.5,0) -- (4.75,8.23) -- cycle;
\draw[line width=0.4pt] (4.75,2.74) -- (0,0);
\draw[line width=0.4pt] (4.75,2.74) -- (9.5,0);
\draw[line width=0.4pt] (4.75,2.74) -- (4.75,8.23);
\draw[line width=0.5pt] (18.5,0) -- (33.7,0) -- (26.1,13.16) -- cycle;
\draw[line width=0.4pt] (26.1,4.39) -- (18.5,0);
\draw[line width=0.4pt] (26.1,4.39) -- (33.7,0);
\draw[line width=0.4pt] (26.1,4.39) -- (26.1,13.16);
\draw[line width=0.5pt] (42.7,0) -- (69.3,0) -- (56,23.04) -- cycle;
\draw[line width=0.4pt] (56,7.68) -- (42.7,0);
\draw[line width=0.4pt] (56,7.68) -- (69.3,0);
\draw[line width=0.4pt] (56,7.68) -- (56,23.04);
\node[inner sep=0pt] at (4.75,-2.8) {\FN{5}};
\node[inner sep=0pt] at (26.1,-2.8) {\FN{8}};
\node[inner sep=0pt] at (56,-2.8) {\FN{14}};
\end{tikzpicture}}{\textbf{Figure 55.} Piles on a triangular ground, from above.\enspace{\color{Faint}p. 110}}{43}
\Pr{\AtKey{eG21.20-24}}{\hyperlink{oG21.20-24}{\color{Ochre}}}{\RI{Working:} The number of terms is 5. Add 1 and we have 6. Add 1 again and we have 7. The product of these three is 210. Divide by 6 and we get the sum of the sums, 35.}
\Pr{\AtKey{eG21.25-26}}{\hyperlink{oG21.25-26}{\color{Ochre}}}{Now work it out the second way. The number of terms plus 1 is 6. Its cube is 216. “Subtract its root” means take away 6 itself, leaving 210. Divide by 6 as before and we get the sum of the sums, 35. For the other two we get 120 and 560, in that order.}
\par\needspace{238pt}
\HeadC{s34}{The piles of squares and of cubes}{Verse 22}{The piles of squares and of cubes}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eG22.1}}{\hyperlink{oG22.1}{\color{Ochre}}}{To find the sums of the squares and the cubes, he says:}
\VerseAr{\AtKey{eG22.2}\Mk{mG22.2}{179}{179}{0}{0}}{सैकसगच्छपदानां क्रमात् त्रिसंवर्गितस्य षष्ठोंऽशः\Dn{}\\\relax वर्गचितिघनः स भवेच्चितिवर्गो घनचितिघनश्च\DDn\,२२\DDn{}}{saikasagacchapadānāṃ kramāt trisaṃvargitasya ṣaṣṭhoṃ ‘śaḥ\\\relax vargacitighanaḥ sa bhavec citivargo ghanacitighanaś ca}{Multiply together the number of terms plus 1, this with the number of terms added, and the number of terms. A sixth of the product is the solid pile of squares. And the square of the pile is the solid pile of cubes.}
\Pr{\AtKey{eG22.3-7}}{\hyperlink{oG22.3-7}{\color{Ochre}}}{\emph{Saika} means with 1 added. \emph{Sagaccha} means with the number of terms added. It is what we have just been talking about, the number with 1 added, that we add the number of terms to. \emph{Pada} is the number of terms. So \emph{saikasagacchapadāni} are the number with 1 added, that number with the number of terms added, and the number of terms itself. Take these “in order,” one after the other. \emph{Trisaṃvargitam} is the product of three. Which three? The ones we are talking about, the number of terms plus 1, this with the number of terms added, and the number of terms. “A sixth.” Take one sixth part of that product of three.}
\Pr{\AtKey{eG22.12-14}}{\hyperlink{oG22.12-14}{\color{Ochre}}}{“That is the solid pile of squares.” \emph{Vargaciti} is a pile of squares and \emph{vargacitighana} is the solid made up of the pile of squares. He means the sum of the squares. “And the square of the pile is the solid pile of cubes.” The square of the pile is just the square of the sum. That very square of the pile is the solid pile of cubes.}
\Lab{\AtKey{eG22.18}}{\Leaf{111}Example:}
\VerseQe{\AtKey{eG22.19}}{Give the four-sided piles for 7, 8, and 17 and say how the units are arranged. They have as many layers as there are terms and go by the name of squares.}
\Lab{\AtKey{eG22.20}}{Setting out:}
\FigWith{\ENset}{\AtKey{eG22.24-26}}{\hyperlink{oG22.24-26}{\color{Ochre}}}{\RI{Working:} The number of terms is 7. Add 1 and we have 8. Add the number of terms to this very number and we have 15. The product of these three is 840. Divide by 6 and we get 140 for the size of the solid pile of squares. For the other two we get 204 and 1,785, in that order.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (0,0) -- (11.9,0) -- (11.9,11.9) -- (0,11.9) -- cycle;
\draw[line width=0.4pt] (0,0) -- (11.9,11.9);
\draw[line width=0.4pt] (11.9,0) -- (0,11.9);
\draw[line width=0.5pt] (20.9,0) -- (34.5,0) -- (34.5,13.6) -- (20.9,13.6) -- cycle;
\draw[line width=0.4pt] (20.9,0) -- (34.5,13.6);
\draw[line width=0.4pt] (34.5,0) -- (20.9,13.6);
\draw[line width=0.5pt] (43.5,0) -- (72.4,0) -- (72.4,28.9) -- (43.5,28.9) -- cycle;
\draw[line width=0.4pt] (43.5,0) -- (72.4,28.9);
\draw[line width=0.4pt] (72.4,0) -- (43.5,28.9);
\node[inner sep=0pt] at (5.95,-2.8) {\FN{7}};
\node[inner sep=0pt] at (27.7,-2.8) {\FN{8}};
\node[inner sep=0pt] at (57.95,-2.8) {\FN{17}};
\end{tikzpicture}}{\textbf{Figure 56.} Piles of squares, from above.\enspace{\color{Faint}p. 111}}{49}
\par\needspace{98pt}
\Pr{\AtKey{eG22.27}}{\hyperlink{oG22.27}{\color{Ochre}}}{An example on a pile of cubes:}
\VerseQe{\AtKey{eG22.28}}{Give, in order, the solid square piles with five, four, and nine layers. They are made up of square bricks and go down by one at a time.}
\Lab{\AtKey{eG22.29}}{Setting out:}
\FigPair{68}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.4pt] (10.4,10.4) -- (15.6,10.4) -- (15.6,15.6) -- (10.4,15.6) -- cycle;
\draw[line width=0.4pt] (7.8,7.8) -- (18.2,7.8) -- (18.2,18.2) -- (7.8,18.2) -- cycle;
\draw[line width=0.4pt] (5.2,5.2) -- (20.8,5.2) -- (20.8,20.8) -- (5.2,20.8) -- cycle;
\draw[line width=0.4pt] (2.6,2.6) -- (23.4,2.6) -- (23.4,23.4) -- (2.6,23.4) -- cycle;
\draw[line width=0.4pt] (0,0) -- (26,0) -- (26,26) -- (0,26) -- cycle;
\draw[line width=0.4pt] (0,0) -- (26,26);
\draw[line width=0.4pt] (26,0) -- (0,26);
\draw[line width=0.4pt] (46.8,7.8) -- (52,7.8) -- (52,13) -- (46.8,13) -- cycle;
\draw[line width=0.4pt] (44.2,5.2) -- (54.6,5.2) -- (54.6,15.6) -- (44.2,15.6) -- cycle;
\draw[line width=0.4pt] (41.6,2.6) -- (57.2,2.6) -- (57.2,18.2) -- (41.6,18.2) -- cycle;
\draw[line width=0.4pt] (39,0) -- (59.8,0) -- (59.8,20.8) -- (39,20.8) -- cycle;
\draw[line width=0.4pt] (39,0) -- (59.8,20.8);
\draw[line width=0.4pt] (59.8,0) -- (39,20.8);
\node[inner sep=0pt] at (13,-2.8) {\FN{5}};
\node[inner sep=0pt] at (49.4,-2.8) {\FN{4}};
\end{tikzpicture}}{\textbf{Figure 57.} Piles of cubes, from above, with 5 and 4 layers.\enspace{\color{Faint}p. 111}}{63.8mm}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.4pt] (18.4,18.4) -- (23,18.4) -- (23,23) -- (18.4,23) -- cycle;
\draw[line width=0.4pt] (16.1,16.1) -- (25.3,16.1) -- (25.3,25.3) -- (16.1,25.3) -- cycle;
\draw[line width=0.4pt] (13.8,13.8) -- (27.6,13.8) -- (27.6,27.6) -- (13.8,27.6) -- cycle;
\draw[line width=0.4pt] (11.5,11.5) -- (29.9,11.5) -- (29.9,29.9) -- (11.5,29.9) -- cycle;
\draw[line width=0.4pt] (9.2,9.2) -- (32.2,9.2) -- (32.2,32.2) -- (9.2,32.2) -- cycle;
\draw[line width=0.4pt] (6.9,6.9) -- (34.5,6.9) -- (34.5,34.5) -- (6.9,34.5) -- cycle;
\draw[line width=0.4pt] (4.6,4.6) -- (36.8,4.6) -- (36.8,36.8) -- (4.6,36.8) -- cycle;
\draw[line width=0.4pt] (2.3,2.3) -- (39.1,2.3) -- (39.1,39.1) -- (2.3,39.1) -- cycle;
\draw[line width=0.4pt] (0,0) -- (41.4,0) -- (41.4,41.4) -- (0,41.4) -- cycle;
\draw[line width=0.4pt] (0,0) -- (41.4,41.4);
\draw[line width=0.4pt] (41.4,0) -- (0,41.4);
\node[inner sep=0pt] at (20.7,-2.8) {\FN{9}};
\end{tikzpicture}}{\textbf{Figure 58.} A pile of cubes with 9 layers.\enspace{\color{Faint}p. 112}}{56.0mm}
\Pr{\AtKey{eG22.33-34}}{\hyperlink{oG22.33-34}{\color{Ochre}}}{\Leaf{112}\RI{Working:} The pile is the sum. We find it by the rule “Or else add the first and the last and multiply by half the number of terms”: Here the first term is 1 and the last term is 5. Together they make 6. Multiply by half the number of terms, half of 5, and the sum, the pile for 5, comes to 15. Its square is the solid pile of cubes. That is 225. For the other two we get 100 and 2,025, in that order.}
\par\needspace{220pt}
\HeadC{s35}{A product from squares}{Verse 23}{A product from squares}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eG23.1}}{\hyperlink{oG23.1}{\color{Ochre}}}{He gives another way to find the product of two quantities:}
\VerseAr{\AtKey{eG23.2}\Mk{mG23.2}{180}{180}{0}{0}}{सम्पर्कस्य हि वर्गाद्विशोधयेदेव वर्गसम्पर्कम्\Dn{}\\\relax यत्तस्य भवत्यर्धं विद्याद् गुणकारसंवर्गम्\DDn\,२३\DDn{}}{samparkasya hi vargād viśodhayed eva vargasamparkam\\\relax yat tasya bhavaty ardhaṃ vidyād guṇakārasaṃvargam}{From the square of the sum subtract the sum of the squares. Half of what is left is the product of the two factors.}
\Pr{\AtKey{eG23.3-6}}{\hyperlink{oG23.3-6}{\color{Ochre}}}{\emph{Samparka}, “sum,” means putting together. Since it takes two quantities to make a sum, we understand the sum of just two here. “Of the sum” refers to that sum. \emph{Hi} fills out the quarter verse. “From the square,” from the second power. “Subtract,” take away. What? He says, “the sum of the squares.” \emph{Vargasamparka} is the sum we get by putting the two quantities together after squaring them, the sum of the squares. Subtract that sum of the squares from the square of the sum.}
\Pr{\AtKey{eG23.11-13}}{\hyperlink{oG23.11-13}{\color{Ochre}}}{“Half of what is left,” one of the two equal parts of the remainder after subtraction. \emph{Vidyāt} means you should understand. \emph{Guṇakārasaṃvarga} is the product of the two factors. You should understand that to be the product of the two factors.}
\Lab{\AtKey{eG23.14}}{Example:}
\VerseQe{\AtKey{eG23.15}}{What is the product of 5 and 4? Of 7 and 9? Of 8 and 10? Give each answer separately, and be quick about it.}
\Pr{\AtKey{eG23.16}}{\hyperlink{oG23.16}{\color{Ochre}}}{\Leaf{113}\RI{Setting out:} \Stk{5\\4} \Stk{7\\9} \Stk{8\\10}.}
\Pr{\AtKey{eG23.17-20}}{\hyperlink{oG23.17-20}{\color{Ochre}}}{\RI{Working:} The sum of 5 and 4 is 9. Its square is 81. The square of 5 is 25 and the square of 4 is 16. Together they make 41. Subtract this sum of the square of 5 and the square of 4 from the square of the sum. That leaves 40. Half of this gives 20 for the product of 5 and 4. For the other two we get 63 and 80, in that order.}
\par\needspace{238pt}
\HeadC{s36}{Two factors from their product and their difference}{Verse 24}{Two factors from their product and their difference}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eG24.1}}{\hyperlink{oG24.1}{\color{Ochre}}}{To find the two factors, he says:}
\VerseAr{\AtKey{eG24.2}\Mk{mG24.2}{181}{181}{0}{0}}{द्विकृतिगुणात् संवर्गाद् द्व्यन्तरवर्गेण संयुतान्मूलम्\Dn{}\\\relax अन्तरयुक्तं हीनं तद्गुणकारद्वयं दलितम्\DDn\,२४\DDn{}}{dvikṛtiguṇāt saṃvargād dvyantaravargeṇa saṃyutān mūlam\\\relax antarayuktaṃ hīnaṃ tad guṇakāradvayaṃ dalitam}{Multiply the product by the square of 2, add the square of the difference between the two, and take the root. Add the difference to it, and also subtract the difference from it, and halve each result. Those are the two factors.}
\Pr{\AtKey{eG24.3-4}}{\hyperlink{oG24.3-4}{\color{Ochre}}}{\emph{Dvikṛti} is the square of 2. \emph{Dvikṛtiguṇa} means having the square of 2 as multiplier. \emph{Dvikṛtiguṇāt}, “from what is multiplied by the square of 2.” From what? He says, “the product.” “Add the square of the difference between the two.” \emph{Dvyantara} is the difference between the two of them. \emph{Dvyantaravarga} is the square of that difference. Take it with the square of the difference between the two added. Take the root of the product multiplied by the square of 2, with the square of the difference between the two added to it. To that root “add the difference.” \emph{Antarayukta} means with the difference added. “Subtract” means take it away. “The two factors” are the two factors of that product. “Halve” means divide in half.}
\Lab{\AtKey{eG24.12}}{Example:}
\VerseQe{\AtKey{eG24.13}\Mk{mG24.13}{182}{182}{0}{0}}{The product is 8 and the difference is known to be 2. For a product of 18 the difference is 7. Give the two factors in each case.}
\Pr{\AtKey{eG24.14-15}}{\hyperlink{oG24.14-15}{\color{Ochre}}}{\RI{Setting out:} product 8, difference 2; product 18, difference 7.}
\Pr{\AtKey{eG24.16-18}}{\hyperlink{oG24.16-18}{\color{Ochre}}}{\RI{Working:} The product is 8. Multiply by the square of 2 and we have 32. The difference between the two is 2. Its square is 4. Add this and we have 36. Its root is 6. Add the difference to this and we have 8. Take it away and we have 4. Halve the two in turn and we have the two numbers that multiply each other, 4 and 2.}
\Pr{\AtKey{eG24.19-20}}{\hyperlink{oG24.19-20}{\color{Ochre}}}{For the second example we get 9 and 2 for the factors. He speaks here of “the two factors” because it makes no difference which is the multiplicand and which the multiplier.}
\par\needspace{238pt}
\HeadC{s37}{Interest on interest}{Verse 25}{Interest on interest}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eG25.1}}{\hyperlink{oG25.1}{\color{Ochre}}}{\Leaf{114}To find the interest on the capital, he says:}
\VerseAr{\AtKey{eG25.2}\Mk{mG25.2}{183}{183}{0}{0}}{मूलफलं सफलं कालमूलगुणमर्धमूलकृतियुक्तम्\Dn{}\\\relax तन्मूलं मूलार्धोनं कालहृतं स्वमूलफलम्\DDn\,२५\DDn{}}{mūlaphalaṃ saphalaṃ kālamūlaguṇam ardhamūlakṛtiyuktam\\\relax tanmūlaṃ mūlārdhonaṃ kālahṛtaṃ svamūlaphalam}{Take the interest on the capital together with the interest on this interest, multiply by the time and by the capital, and add the square of half the capital. Take the root, subtract half the capital, and divide by the time. That is the interest on the capital.}
\Pr{\AtKey{eG25.3-5}\Mk{mG25.3-5}{184}{184}{0}{0}}{\hyperlink{oG25.3-5}{\color{Ochre}}}{\emph{Mūla}, “capital,” is the 100 or whatever the amount may be. \emph{Phala} is the increase. \emph{Mūlaphala} is the interest on the capital. \emph{Saphala} means with interest, that is, the interest on the capital with its own increase added. “Multiply by the time and by the capital.” \emph{Kālamūle} are the time and the capital. \emph{Kālamūlaguṇa} describes the interest on the capital that has the time and the capital for multipliers. “Add the square of half the capital.” \emph{Mūlakṛti} is the square of the capital. \emph{Ardhamūlakṛti} is half of the square of the capital. Half of a square is a fourth part. Since it is a square, we divide by the square of 2, so the division is by 4. \emph{Ardhamūlakṛtiyukta} means with this added.}
\Pr{\AtKey{eG25.7-10}}{\hyperlink{oG25.7-10}{\color{Ochre}}}{\emph{Tanmūla}, “the root of that,” is the root of the very quantity we have just worked out. \emph{Mūlārdhona} means less half the capital, half the 100 or whatever it is. \emph{Kālahṛta} means divided by the time. \emph{Svamūlaphala} is the interest on the capital in question.}
\Lab{\AtKey{eG25.11}}{Example:}
\VerseQe{\AtKey{eG25.12}}{I do not know the interest on 100. But I do know that the interest on 100, together with the interest it earned in four months, came to 6. Tell me the interest on 100 for one month.}
\Pr{\AtKey{eG25.13}\Mk{mG25.13}{185}{185}{0}{0}}{\hyperlink{oG25.13}{\color{Ochre}}}{\RI{Setting out:} \Stk{100\\1\\\Ring{}} \Stk{\Ring{}\\4\\6}. Months 4, interest 6.}
\Pr{\AtKey{eG25.14-16}}{\hyperlink{oG25.14-16}{\color{Ochre}}}{\RI{Working:} The interest on the capital together with its own interest is 6. Multiply by the time and by the capital, 2,400. The square of half the capital is 2,500. Add this and we have 4,900. Its root is 70. Subtract half the capital and we have 20. Divide by the time and the interest on the capital comes to 5.}
\Pr{\AtKey{eG25.17}}{\hyperlink{oG25.17}{\color{Ochre}}}{Check it by the rule of five. If the monthly interest on 100 is 5, how much interest will that sum of 5, the interest on 100, earn in four months?}
\Pr{\AtKey{eG25.18-20}}{\hyperlink{oG25.18-20}{\color{Ochre}}}{\Leaf{115}\RI{Setting out:} \Stk{1\\100\\5} \Stk{4\\5\\\Ring{}}. We get 1. The interest on 100 together with this comes to 6 units.}
\Pr{\AtKey{eG25.21-24}}{\hyperlink{oG25.21-24}{\color{Ochre}}}{An example. The monthly interest on 25 is unknown. That month’s interest on 25 was lent out elsewhere at the very same rate. In five months it came to 3 units less \Fr{1}{5}, interest included. We want to know how much interest 25 earns in a month and how much the interest on 25 earns when lent out for five months.}
\Pr{\AtKey{eG25.25-26}}{\hyperlink{oG25.25-26}{\color{Ochre}}}{\RI{Setting out:} \Stk{25\\1\\\Ring{}} \Stk{\Ring{}\\5\\2\\4\\5}. The calculation we used before gives 2 for the monthly interest on 25 and 0\,\Fr{4}{5} for the interest earned in five months by the interest on 25.}
\Pr{\AtKey{eG25.27-30}}{\hyperlink{oG25.27-30}{\color{Ochre}}}{An example. The monthly interest on 100 is unknown. But the interest on 100 was lent out elsewhere and in five months it came to 15 units, interest included. We want to know how much interest 100 earns in a month and how much the interest on 100 earns when lent out for five months.}
\Pr{\AtKey{eG25.31-33}}{\hyperlink{oG25.31-33}{\color{Ochre}}}{\RI{Setting out:} \Stk{100\\1\\\Ring{}} \Stk{\Ring{}\\5\\15}. Months 5, amount with interest 15. As before we get 10 for the interest on 100 and 5 for what that interest earns when lent out for five months.}
\par\needspace{220pt}
\HeadC{s38}{The rule of three}{Verses 26 and 27}{The rule of three}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eG26.1}}{\hyperlink{oG26.1}{\color{Ochre}}}{To explain the rule of three he gives an āryā and a half:}
\VerseAr{\AtKey{eG26.2}}{त्रैराशिकफलराशिं तमथेच्छाराशिना हतं कृत्वा\Dn{}\\\relax लब्धं प्रमाणभजितं तस्मादिच्छाफलमिदं स्यात्\DDn\,२६\DDn{}}{trairāśikaphalarāśiṃ tam athecchārāśinā hataṃ kṛtvā\\\relax labdhaṃ pramāṇabhajitaṃ tasmād icchāphalam idaṃ syāt}{Now in the rule of three, multiply the fruit by the wish and divide what you get by the measure. That is the fruit of the wish.}
\VerseAr{\AtKey{eG26.3}}{छेदाः परस्परहता भवन्ति गुणकारभागहाराणाम्\Dn{}}{chedāḥ parasparahatā bhavanti guṇakārabhāgahārāṇām}{\Leaf{116}The denominators of the multipliers and the divisor multiply crosswise.}
\Pr{\AtKey{eG26.4-7}\Mk{mG26.4-7}{186}{186}{0}{0}}{\hyperlink{oG26.4-7}{\color{Ochre}}}{Three quantities taken together make a \emph{trirāśi}, a set of three quantities. The calculation that calls for a set of three is called \emph{trairāśika}, the rule of three. \emph{Trairāśikaphalarāśi} is the quantity called the fruit in the rule of three. Take that fruit of the rule of three. The word \emph{atha}, “now,” takes in what one needs to know and ushers in what the text goes on to teach. What is it that he teaches here in this way? I will tell you. The convention. It varies from one subject to the next in everyday dealings, so he has left everyday usage itself to show us what it is.}
\Pr{\AtKey{eG26.11-13}}{\hyperlink{oG26.11-13}{\color{Ochre}}}{He could not do otherwise. The conventions differ from one subject to the next, and there are more subjects than we could count. So the convention cannot be taught in full. That is why he uses the word \emph{atha} to convey the convention that everybody knows. “Multiply by the wish.” It is that quantity, the fruit, that you multiply by the wish. Take it times the wish, that is, multiply it by the wish. “What you get” is what you obtain. How? He says, “divided by the measure.” \emph{Pramāṇabhajita} means divided by the quantity called the measure.}
\Pr{\AtKey{eG26.17-19}}{\hyperlink{oG26.17-19}{\color{Ochre}}}{\emph{Tasmāt}, “from that,” means from a quantity of this kind, divided by the measure. \emph{Icchāphala}, “the fruit of the wish,” is the fruit belonging to the wish, that is, the fruit for the quantity called the wish. When he says “that,” he points to the very result you have in front of you.}
\Pr{\AtKey{eG26.20-22}}{\hyperlink{oG26.20-22}{\color{Ochre}}}{“Here the master Āryabhaṭa has given only the rule of three. How are we to learn the other kinds of proportion, the rule of five and so on?” Here is the answer. The master has taught just the seed of proportion. From this seed of proportion we get all the rest, the rule of five and so on. “How so?” Because the rule of five and the others are combinations of the rule of three. “How are the rule of five and the others put together out of the rule of three?” In the rule of five we put two rules of three together, in the rule of seven three, in the rule of nine four, and so on. We will teach you this in the examples themselves.}
\par\needspace{98pt}
\Pr{\AtKey{eG26.23}}{\hyperlink{oG26.23}{\color{Ochre}}}{And what are we to do when the quantities have denominators? He says:}
\VerseQe{\AtKey{eG26.24}}{The denominators of the multipliers and the divisor multiply crosswise.}
\Pr{\AtKey{eG26.25-29}}{\hyperlink{oG26.25-29}{\color{Ochre}}}{“The denominators multiply crosswise,” each multiplying what stands on the other side. Whose denominators? He says, “of the multipliers and the divisor.” The multiplicand and the multiplier are each a multiplier in relation to the other. You can multiply the multiplicand by the multiplier or the multiplier by the multiplicand. It makes no difference at all to the result. That is why he uses “multipliers” for both the multiplicand and the multiplier. \emph{Guṇakārabhāgahārāḥ} takes in the two multipliers and the divisor.}
\Pr{\AtKey{eG26.30-32}}{\hyperlink{oG26.30-32}{\color{Ochre}}}{So the denominators of these multipliers and the divisor multiply crosswise. Multiply the divisor by the denominators of the multipliers and they become divisors. Multiply the multipliers by the denominators of the divisors and they become multipliers. We understand this even though he has not said it, since the denominators are taken across to do the work of what is on the other side. The product of the divisors is the divisor. It follows that the product of the multipliers is the multiplier.}
\HeadD{Prices, weights, and distances}
\Lab{\AtKey{eG26.33}}{\Leaf{117}Example:}
\VerseQe{\AtKey{eG26.34}}{I bought 5 palas of sandalwood for 9 coins. How much sandalwood can I get for just 1 coin?}
\Pr{\AtKey{eG26.35-36}}{\hyperlink{oG26.35-36}{\color{Ochre}}}{Here we set the quantities down in order. It has been said: In setting down the quantities to work out the rule of three, those who know put the two of the same kind at the ends and the one of a different kind in the middle.}
\Pr{\AtKey{eG26.39}}{\hyperlink{oG26.39}{\color{Ochre}}}{\RI{Setting out:} 9\GBar{}5\GBar{}1.}
\Pr{\AtKey{eG26.40-42}}{\hyperlink{oG26.40-42}{\color{Ochre}}}{\RI{Working:} “For 9 coins, 5 palas of sandalwood.” So 9 is the measure and 5 the fruit. “How much for 1 coin?” So 1 is the wish. Multiply the fruit by that wish, 1, and we have 5. Divide by the measure, 9, and we have \Fr{5}{9}. Here the division gives us no whole palas. Since “a pala is 4 karṣas,” multiply by 4 and we have \Fr{20}{9}. We get 2 karṣas and 2 ninths of a karṣa. That is 2 karṣas and \Fr{2}{9} of a karṣa.}
\Lab{\AtKey{eG26.46}}{Example:}
\VerseQe{\AtKey{eG26.47}\Mk{mG26.47}{187}{187}{0}{0}}{A bhāra of fresh ginger sells for 10\,\Fr{1}{5}. Tell me quickly what 100\,\Fr{1}{2} palas will cost at that price.}
\Pr{\AtKey{eG26.48-49}}{\hyperlink{oG26.48-49}{\color{Ochre}}}{\RI{Setting out:} 2,000 \Stk{10\\1\\5} \Stk{100\\1\\2}. Brought to one kind, the setting is: 2,000 \Stk{51\\5} \Stk{201\\2}.}
\Pr{\AtKey{eG26.50-53}\Mk{mG26.50-53}{188}{188}{0}{0}}{\hyperlink{oG26.50-53}{\color{Ochre}}}{“The denominators multiply crosswise.” The denominators of the two multipliers go over to the divisor. Multiply the divisor by these two denominators, 5 and 2, and we get 20,000. 201 times 51 is 10,251. As before we get 10 viṃśopakas and 251/1,000 of a viṃśopaka.}
\Lab{\AtKey{eG26.54}}{\Leaf{118}Example:}
\VerseQe{\AtKey{eG26.55}}{For 8\,\Fr{1}{3} one gets 1\,\Fr{1}{2} palas of musk. Let Kṛtavīrya work out how much I can get for 1\,\Fr{1}{5}.}
\Pr{\AtKey{eG26.56-58}\Mk{mG26.56-58}{189}{189}{0}{0}}{\hyperlink{oG26.56-58}{\color{Ochre}}}{\RI{Setting out:} \Stk{8\\1\\3} \Stk{1\\1\\2} \Stk{1\\1\\5}. Brought to one kind: \Stk{25\\3} \Stk{3\\2} \Stk{6\\5}. Working as before, Kṛtavīrya gets 13 māṣakas, 4 guñjās, and \Fr{3}{25} of a guñjā of musk.}
\Lab{\AtKey{eG26.59}}{Example:}
\VerseQe{\AtKey{eG26.60}\Mk{mG26.60}{190}{190}{0}{0}}{A snake 20 cubits long goes half a fingerbreadth into its hole in one muhūrta and slips back a fifth. How many days does it take to get into the hole?}
\Pr{\AtKey{eG26.61-64}}{\hyperlink{oG26.61-64}{\color{Ochre}}}{\RI{Setting out:} snake 480 in fingerbreadths; goes in half a fingerbreadth \Stk{1\\2}; slips back a fifth of a fingerbreadth \Stk{1\\5}. Here half a fingerbreadth less \Fr{1}{5} gives the snake’s motion in a muhūrta. Take the fifth from the half. \RI{Setting out:} \Stk{3\\10}, muhūrta 1, length of the snake in fingerbreadths 480. We get 53\,\Fr{1}{3} days.}
\par\needspace{98pt}
\Pr{\AtKey{eG26.65-67}}{\hyperlink{oG26.65-67}{\color{Ochre}}}{The very same seed of proportion applies to mixed quantities too. For instance, here is an example:}
\VerseQe{\AtKey{eG26.68}}{Of the cattle, they say, eight are broken in and three have yet to be broken in. Out of 1,001 how many are broken in and how many are the others?}
\Pr{\AtKey{eG26.69-71}}{\hyperlink{oG26.69-71}{\color{Ochre}}}{\Leaf{119}\RI{Setting out:} broken in 8, still to be broken in 3, the two together 1,001. Here is the setting for the rule of three: both kinds together 11, broken in 8, the whole lot 1,001.}
\Pr{\AtKey{eG26.72}}{\hyperlink{oG26.72}{\color{Ochre}}}{This is how we put it. If 11 head of cattle of the two kinds give us 8 broken in, how many broken in will 1,001 give us? We get 728 broken in and in just the same way 273 still to be broken in.}
\par\needspace{98pt}
\Pr{\AtKey{eG26.73}}{\hyperlink{oG26.73}{\color{Ochre}}}{Here is an example on sharing out the proceeds of a joint investment in the same way:}
\VerseQe{\AtKey{eG26.74}}{Five merchants go into partnership. Their capital contributions begin at 1 and go up by 1. The profit is 1,000. Tell me what each is to be paid.}
\Pr{\AtKey{eG26.75-76}}{\hyperlink{oG26.75-76}{\color{Ochre}}}{\RI{Setting out:} amounts 1, 2, 3, 4, 5; profit 1,000.}
\Pr{\AtKey{eG26.77-78}}{\hyperlink{oG26.77-78}{\color{Ochre}}}{\RI{Working:} For this capital of 15 put in, we have this profit of 1,000. Take 1, 2, and so on in order and we get the shares of the profit. For the first 66\,\Fr{2}{3}, the second 133\,\Fr{1}{3}, the third 200, the fourth 266\,\Fr{2}{3}, and the fifth 333\,\Fr{1}{3}.}
\par\needspace{98pt}
\Pr{\AtKey{eG26.79}}{\hyperlink{oG26.79}{\color{Ochre}}}{An example with fractions too:}
\VerseQe{\AtKey{eG26.80}}{Merchants put in \Fr{1}{2}, \Fr{1}{3}, and \Fr{1}{8}. Their profit is 70 less 1. How much of it goes to each?}
\Pr{\AtKey{eG26.81-82}}{\hyperlink{oG26.81-82}{\color{Ochre}}}{\RI{Setting out:} \Stk{1\\2} \Stk{1\\3} \Stk{1\\8}, profit 69.}
\Pr{\AtKey{eG26.83-86}\Mk{mG26.83-86}{191}{191}{0}{0}}{\hyperlink{oG26.83-86}{\color{Ochre}}}{Here we use the principle for reckoning with fractions, “multiply by the denominator, denominator and all.” Brought to one kind they come to \Fr{12}{24}, \Fr{8}{24}, \Fr{3}{24}. We have no use for the denominators, so take just the numerators 12, 8, 3. Add these together as before by the rule for contributions and we get 23. Multiply the profit, 69, by each man’s own numerator separately and divide by this total contribution. Share it out by the rule of three and the shares come to 36, 24, 9.}
\HeadD{The rules of five and seven}
\par\needspace{98pt}
\Pr{\AtKey{eG26.87}}{\hyperlink{oG26.87}{\color{Ochre}}}{An example for the rule of five:}
\VerseQe{\AtKey{eG26.88}\Mk{mG26.88}{192}{192}{0}{0}}{If 100 earns 5 in a month, how much will 20 earn when lent out for six months? Tell me the interest, if you have understood Bhaṭa’s mathematics.}
\Pr{\AtKey{eG26.89}}{\hyperlink{oG26.89}{\color{Ochre}}}{\Leaf{120}\RI{Setting out:} \Stk{100\\1\\5} \Stk{20\\6}.}
\Pr{\AtKey{eG26.90-92}}{\hyperlink{oG26.90-92}{\color{Ochre}}}{\RI{Working:} The first rule of three takes 100, 5, 20. We get 1 coin. The second rule of three asks, if we get 1 coin for a month, how many for six? We get 6 coins.}
\Pr{\AtKey{eG26.93-97}\Mk{mG26.93-97}{193}{193}{0}{0}}{\hyperlink{oG26.93-97}{\color{Ochre}}}{Do this very calculation all at once and you have the rule of five. Here too, “100 in a month” gives us the two measures, 100 and 1. “5” is the fruit. “How much for 20 in six months?” So 20 and 6 make up the wish. Just as before, multiply the wish by the fruit and divide by the two measures. The fruit is just as before. This is simply the rule of three set out twice. The denominators of the multipliers and the divisors go across to the other side as before too.}
\Pr{\AtKey{eG26.98-100}}{\hyperlink{oG26.98-100}{\color{Ochre}}}{An example. The interest on 100 lent out for two months is 5. What is the interest on 25 lent out for five months?}
\Pr{\AtKey{eG26.101}}{\hyperlink{oG26.101}{\color{Ochre}}}{\RI{Setting out:} \Stk{100\\2\\5} \Stk{25\\5}. We get 3\,\Fr{1}{8}.}
\Pr{\AtKey{eG26.102-104}}{\hyperlink{oG26.102-104}{\color{Ochre}}}{An example. The interest on 100 lent out for 3\,\Fr{1}{2} months is 4\,\Fr{1}{2} coins. What then is the interest on 50 lent out for ten months?}
\Pr{\AtKey{eG26.105-106}}{\hyperlink{oG26.105-106}{\color{Ochre}}}{\RI{Setting out:} \Stk{100\\3\\1\\2\\4\\1\\2} \Stk{50\\10}. We get 6 coins and \Fr{3}{7} of a coin.}
\Lab{\AtKey{eG26.107}}{\Leaf{121}Example:}
\VerseQe{\AtKey{eG26.108}}{On 20\,\Fr{1}{2} the interest is 1\,\Fr{1}{3} coins in 1\,\Fr{1}{5} months. On 7 less \Fr{1}{4},}\RunOn 
\VerseQe{\AtKey{eG26.109}}{tell me what the interest will be in 6\,\Fr{1}{10} months, once you have thoroughly understood how to handle the denominators by the rule in Bhaṭa’s treatise.}
\Pr{\AtKey{eG26.110-111}}{\hyperlink{oG26.110-111}{\color{Ochre}}}{Brought to one kind, the setting is: \Stk{41\\2\\6\\5\\4\\3} \Stk{27\\4\\61\\10\\\Ring{}}. We get 2 coins, 4 viṃśopakas, and \Fr{26}{41} of a viṃśopaka.}
\par\needspace{98pt}
\Pr{\AtKey{eG26.112}}{\hyperlink{oG26.112}{\color{Ochre}}}{An example for the rule of seven:}
\VerseQe{\AtKey{eG26.113}\Mk{mG26.113}{194}{194}{0}{0}}{If an elephant 7 high, 30 around, and 9 long regularly gets 9 kuḍuvas of well-cleaned, flattened śāli rice,}\RunOn 
\VerseQe{\AtKey{eG26.114}}{tell me what a tusker 5 high, 7 long, and 28 around would get. Tell me how much flattened rice he should get.}
\Pr{\AtKey{eG26.115-116}\Mk{mG26.115-116}{195}{195}{0}{0}}{\hyperlink{oG26.115-116}{\color{Ochre}}}{\RI{Setting out:} \Stk{7\\30\\9\\9} \Stk{5\\28\\7\\\Ring{}}. We get 4 kuḍuvas of flattened rice, 2 setikās, and \Fr{2}{3} of a setikā.}
\Pr{\AtKey{eG26.117-118}}{\hyperlink{oG26.117-118}{\color{Ochre}}}{An example. If a fine elephant 4 cubits high, 6 long, and 5 around gets 2\,\Fr{1}{2} kuḍuvas of black gram, what does one 3 high, 5 long, and 4\,\Fr{1}{2} around get?}
\Pr{\AtKey{eG26.119-120}}{\hyperlink{oG26.119-120}{\color{Ochre}}}{\Leaf{122}\RI{Setting out:} \Stk{4\\6\\5\\\textperiodcentered{}\\5\\2} \Stk{3\\5\\9\\2\\\Ring{}}. We get 1 kuḍuva, 1 setikā, 2 mānakas, and \Fr{1}{2} a mānaka.}
\Pr{\AtKey{eG26.121}}{\hyperlink{oG26.121}{\color{Ochre}}}{Put the rules of three together in the same way for the rule of nine and so on.}
\Pr{\AtKey{eG26.122-125}}{\hyperlink{oG26.122-125}{\color{Ochre}}}{The inverse rule of three is just this too. The one difference is that the multiplier and the divisor change places. For instance, here is an example:}
\Pr{\AtKey{eG26.126}\Mk{mG26.126}{196}{196}{0}{0}}{\hyperlink{oG26.126}{\color{Ochre}}}{A quantity of gold comes to 16 palas when the pala is 5 suvarṇas. How many palas will it be when the pala is 4 suvarṇas?}
\Pr{\AtKey{eG26.127}}{\hyperlink{oG26.127}{\color{Ochre}}}{\RI{Setting out:} 5\GBar{}16\GBar{}4.}
\Pr{\AtKey{eG26.128-130}}{\hyperlink{oG26.128-130}{\color{Ochre}}}{Here we have “16 palas with 5 suvarṇas to the pala.” Multiply 16 by 5 and we get suvarṇas. Divide these suvarṇas by 4 and we have palas of 4 suvarṇas each. In this way we get 20 palas.}
\Pr{\AtKey{eG26.131}\Mk{mG26.131}{197}{197}{0}{0}}{\hyperlink{oG26.131}{\color{Ochre}}}{And in our own system of astronomy, if we get this base result on the circle whose radius is the Radius, what will we get on the circle whose radius is the hypotenuse we find for that moment? When the hypotenuse is long the base result has fewer minutes, and when it is short there are more. So the Radius is the multiplier and the hypotenuse the divisor.}
\Lab{\AtKey{eG26.132}}{Example:}
\VerseQe{\AtKey{eG26.133}\Mk{mG26.133}{198}{198}{0}{0}}{We have 8 baskets by a measure of 14 prasṛtis. Tell me how many baskets that would make by a measure of 8 prasṛtis.}
\Pr{\AtKey{eG26.134-135}}{\hyperlink{oG26.134-135}{\color{Ochre}}}{\RI{Setting out:} 8\GBar{}14\GBar{}8. We get 14 baskets.}
\HeadD{Giving fractions a common denominator}
\par\needspace{98pt}
\Pr{\AtKey{eG26.136}}{\hyperlink{oG26.136}{\color{Ochre}}}{To show how to bring fractions to one kind, he gives the second half of the āryā:}
\VerseAr{\AtKey{eG26.137}}{छेदगुणं सच्छेदं परस्परं तत् सवर्णत्वम्\DDn\,२७\DDn{}}{chedaguṇaṃ sacchedaṃ parasparaṃ tat savarṇatvam}{Numbers multiplied, together with their own denominators, by each other’s denominators are of one kind.}
\Pr{\AtKey{eG26.138-140}}{\hyperlink{oG26.138-140}{\color{Ochre}}}{\Leaf{123}\emph{Sacchedam} means together with its denominator. What goes with the denominator? The quantity as written down. Here we write the quantity down with its denominator and he says, “Multiply, together with their own denominators, by each other’s denominators.” \emph{Chedaguṇa} describes a quantity as written down that has a denominator for its multiplier. \emph{Parasparam} means each by the other. Multiply the second quantity, denominator and all, by the denominator of the first. Then multiply the first, set down in the same way, by the denominator of the second. “Of one kind.” The very operation we have carried out brings them to one kind. Once the two are of one kind you can add or subtract as you please.}
\Lab{\AtKey{eG26.145}}{Example:}
\VerseQe{\AtKey{eG26.146}}{How much is there altogether if you add \Fr{1}{2}, \Fr{1}{6}, \Fr{1}{12}, and \Fr{1}{4}? Show it in just that order.}
\Pr{\AtKey{eG26.147}}{\hyperlink{oG26.147}{\color{Ochre}}}{\RI{Setting out:} \Stk{1\\2} \Stk{1\\6} \Stk{1\\12} \Stk{1\\4}.}
\Pr{\AtKey{eG26.148-151}}{\hyperlink{oG26.148-151}{\color{Ochre}}}{\RI{Working:} Take the two, \Fr{1}{2} and \Fr{1}{6}. Multiply each of these quantities, denominator and all, by the other’s denominator. We have \Fr{6}{12}, \Fr{2}{12}. Together they come to \Fr{2}{3}. Setting out again, with the third quantity: \Stk{2\\3} \Stk{1\\12}. Add it and we have \Fr{3}{4}. Do the same with the fourth quantity, \Fr{3}{4}, \Fr{1}{4}, and we get 1 unit.}
\Lab{\AtKey{eG26.152}}{Example:}
\VerseQe{\AtKey{eG26.153}}{How much is \Fr{1}{2} and \Fr{1}{6} together with \Fr{1}{3}? And \Fr{1}{2}, \Fr{1}{6}, \Fr{1}{12}, \Fr{1}{20}, and \Fr{1}{5}?}
\Pr{\AtKey{eG26.154-156}}{\hyperlink{oG26.154-156}{\color{Ochre}}}{\RI{Setting out:} \Stk{1\\2} \Stk{1\\6} \Stk{1\\3}. Setting out for the second example: \Stk{1\\2} \Stk{1\\6} \Stk{1\\12} \Stk{1\\20} \Stk{1\\5}. By our earlier calculation we get a single unit in both cases, 1 and 1.}
\Lab{\AtKey{eG26.157}}{Example:}
\VerseQe{\AtKey{eG26.158}}{How much is \Fr{1}{2} less \Fr{1}{6}, or \Fr{1}{5} less \Fr{1}{7}, or \Fr{1}{3} less \Fr{1}{4}? Work it out, you mathematicians.}
\Pr{\AtKey{eG26.159-160}\Mk{mG26.159-160}{199}{199}{0}{0}}{\hyperlink{oG26.159-160}{\color{Ochre}}}{\Leaf{124}\RI{Setting out:} \Stk{1\\2} \Stk{1\Less{}\\6} \Stk{1\\5} \Stk{1\Less{}\\7} \Stk{1\\3} \Stk{1\Less{}\\4}. We get, in order, \Fr{1}{3}, \Fr{2}{35}, \Fr{1}{12}.}
\par\needspace{220pt}
\HeadC{s39}{Working backward}{Verse 28}{Working backward}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eG28.1}}{\hyperlink{oG28.1}{\color{Ochre}}}{To show how to work backward, he says:}
\VerseAr{\AtKey{eG28.2}}{गुणकारा भागहरा भागहरास्ते भवन्ति गुणकाराः\Dn{}\\\relax यः क्षेपः सोऽपचयोऽपचयः क्षेपश्च विपरीते\DDn\,२८\DDn{}}{guṇakārā bhāgaharā bhāgaharās te bhavanti guṇakārāḥ\\\relax yaḥ kṣepaḥ so ‘pacayo ‘pacayaḥ kṣepaś ca viparīte}{When you work backward, multipliers become divisors and divisors multipliers, what is added is subtracted, and what is subtracted is added.}
\Pr{\AtKey{eG28.3-6}}{\hyperlink{oG28.3-6}{\color{Ochre}}}{“Multipliers become divisors.” What were multipliers become divisors when you work backward. “Divisors become multipliers.” Whatever the divisors were, they become multipliers. “What is added is subtracted.” What you added before you subtract when working backward. “And what is subtracted is added.” What you subtracted you add in the reverse calculation.}
\Pr{\AtKey{eG28.7-10}}{\hyperlink{oG28.7-10}{\color{Ochre}}}{We have already seen most of the examples that come under this rule. In our own treatise too, to find the time in ghaṭikās from the Sine of the altitude found from the shadow, the Radius was the divisor, so it is the multiplier, and the Sine of the colatitude was the multiplier, so it is the divisor. In the northern half of the sphere the rule was “add the Earth Sine,” so we take it away. In the southern half it was “take it away,” so we add it. Then, just because we are working backward, the Radius is the multiplier and the radius of the Sun’s own day circle is the divisor.}
\Pr{\AtKey{eG28.11-13}}{\hyperlink{oG28.11-13}{\color{Ochre}}}{It is again by working backward that we turn the Sine we get into its arc. In the northern half of the sphere add the breaths of the ascensional difference to that arc, since we subtracted them. In the southern half subtract them, since we added them. And so on. This is how to apply the reverse calculation throughout our own treatise.}
\par\needspace{98pt}
\Pr{\AtKey{eG28.14}}{\hyperlink{oG28.14}{\color{Ochre}}}{Here is an example from elsewhere too:}
\VerseQe{\AtKey{eG28.15}}{Double a number, add 1, divide by 5, multiply by 3, then subtract 2 and divide by 7. You get 1. How much was it to begin with?}
\Pr{\AtKey{eG28.16}\Mk{mG28.16}{200}{200}{0}{0}}{\hyperlink{oG28.16}{\color{Ochre}}}{\Leaf{125}\RI{Setting out:} 2 multiply, 1 add, 5 divide, 3 multiply, 2 subtract, 7 divide. The quotient on dividing by 7 is 1 unit.}
\Pr{\AtKey{eG28.17}}{\hyperlink{oG28.17}{\color{Ochre}}}{Here is how to work it out. We got 1 unit. Multiply by 7 and we have 7. Add 2, giving 9. Divide by 3, giving 3. Multiply by 5, giving 15. Take away 1, leaving 14. Halve it and we get 7.}
\Lab{\AtKey{eG28.18}}{Example:}
\VerseQe{\AtKey{eG28.19}}{Triple a number, subtract 1, halve it, add 2, then divide by 3 and subtract 2 from that. You get 1. What was the number?}
\Pr{\AtKey{eG28.20-21}}{\hyperlink{oG28.20-21}{\color{Ochre}}}{\RI{Setting out:} 3 multiply, 1 subtract, 2 divide, 2 add, 3 divide, 2 subtract. The result is 1 unit. Working as before we get 5.}
\par\needspace{220pt}
\HeadC{s40}{Sums with one part missing}{Verse 29}{Sums with one part missing}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eG29.1}}{\hyperlink{oG29.1}{\color{Ochre}}}{He tells us how to find the total when one quantity at a time has been left out:}
\VerseAr{\AtKey{eG29.2}\Mk{mG29.2}{201}{201}{0}{0}}{राश्यूनं राश्यूनं गच्छधनं पिण्डितं पृथक्त्वेन\Dn{}\\\relax व्येकेन पदेन हृतं सर्वधनं तद् भवत्येवम्\DDn\,२९\DDn{}}{rāśyūnaṃ rāśyūnaṃ gacchadhanaṃ piṇḍitaṃ pṛthaktvena\\\relax vyekena padena hṛtaṃ sarvadhanaṃ tad bhavaty evam}{Add up, keeping them separate, the sums from which one quantity at a time is missing. Divide by the number of terms less 1. That gives the sum of them all.}
\Pr{\AtKey{eG29.3-7}}{\hyperlink{oG29.3-7}{\color{Ochre}}}{\emph{Rāśyūnam} means short by one quantity. By repeating \emph{rāśyūnam}, “one quantity at a time,” he shows that there is no end to the number of times we can do the calculation. \emph{Gaccha}, \emph{pada}, and \emph{paryavasāna} all mean the number of terms. \emph{Gacchadhana} is the sum for that number, the sum of the terms. Here \emph{gacchadhana} is the sum of the terms that remain when one quantity has been left out.}
\Pr{\AtKey{eG29.8-12}\Mk{mG29.8-12}{202}{202}{0}{0}}{\hyperlink{oG29.8-12}{\color{Ochre}}}{“Add up, keeping them separate.” “Add up” means put together. By “keeping them separate” he shows that the terms we get by leaving out one quantity after another are to be kept as they are. What do we gain by keeping them? We have the sum of them all, and when we take from it the value of a term we kept, we get the value of each term separately in turn. If all we wanted to know was the sum of them all, “keeping them separate” would serve no purpose, since we can get that sum even without keeping them separate.}
\Pr{\AtKey{eG29.13-17}\Mk{mG29.13-17}{203}{203}{0}{0}}{\hyperlink{oG29.13-17}{\color{Ochre}}}{\Leaf{126}\emph{Vyeka} means with 1 gone. Divide by that, by the number of terms with 1 gone. “But surely he should have used the plural here, \emph{vyekaiḥ padaiḥ}.” There is nothing wrong with that. He has taken \emph{pada} as the name of a class and used the singular in keeping with the rule “Where a word names a class, the plural may also be used of a single thing.” So we understand the singular \emph{vyekena padena} to mean just what the plural \emph{vyekaiḥ padaiḥ} would mean.}
\Pr{\AtKey{eG29.18-20}}{\hyperlink{oG29.18-20}{\color{Ochre}}}{\emph{Hṛtam}, “divided,” means shared out. “The sum of them all.” Put the values of all the terms together in order and we call that the sum of them all. “That gives it.” What we get when we do the calculation this way is the sum of them all.}
\Lab{\AtKey{eG29.21}}{Example:}
\VerseQe{\AtKey{eG29.22}}{In the forest are herds of elephants made up of bulls in rut, bulls out of rut, cows, and calves. Count them here by leaving out one group at a time and the numbers come to 30, the square of 6, the square of 7, and that same square plus 1. Count all the elephants and give a precise account of the reckoning for each separate group in the herds.}
\Pr{\AtKey{eG29.23}}{\hyperlink{oG29.23}{\color{Ochre}}}{\RI{Setting out:} 30, 36, 49, 50.}
\Pr{\AtKey{eG29.24-27}}{\hyperlink{oG29.24-27}{\color{Ochre}}}{\RI{Working:} Keep these amounts as they are. Together they come to 165. The number of terms less 1 is 3. Divide by this and we get 55 for the sum of them all. Take the first term from this and we get 25 bulls in rut. Take away the second and we get 19 out of rut. Take away the third and we get 6 cows. Take away the fourth and we get 5 calves.}
\Lab{\AtKey{eG29.28}}{Example:}
\VerseQe{\AtKey{eG29.29}}{Leave out in turn the elephants, horses, goats, donkeys, camels, mules, and cattle. The counts begin at 28 and go down by 1, with the last one short by 1 again. Give me the exact total and each separate number by the rule. You have gone through the whole of Āryabhaṭa’s mathematics at your teacher’s side.}
\Pr{\AtKey{eG29.30-32}}{\hyperlink{oG29.30-32}{\color{Ochre}}}{\RI{Setting out:} 28, 27, 26, 25, 24, 23, 21. We get 29 for the total. Separately we have 1, 2, 3, 4, 5, 6, 8.}
\par\needspace{220pt}
\HeadC{s41}{Beads and coins}{Verse 30}{Beads and coins}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eG30.1}}{\hyperlink{oG30.1}{\color{Ochre}}}{\Leaf{127}To show us an example on making two amounts equal, he says:}
\VerseAr{\AtKey{eG30.2}\Mk{mG30.2}{204}{204}{0}{0}}{गुलिकान्तरेण विभजेद् द्वयोः पुरुषयोस्तु रूपकविशेषम्\Dn{}\\\relax लब्धं गुलिकामूल्यं यद्यर्थकृतं भवति तुल्यम्\DDn\,३०\DDn{}}{gulikāntareṇa vibhajed dvayoḥ puruṣayos tu rūpakaviśeṣam\\\relax labdhaṃ gulikāmūlyaṃ yady arthakṛtaṃ bhavati tulyam}{Divide the difference between the coins of two people by the difference between their beads. What comes out is the price of a bead, if what the two own is of equal worth.}
\Pr{\AtKey{eG30.3-6}\Mk{mG30.3-6}{205}{205}{0}{0}}{\hyperlink{oG30.3-6}{\color{Ochre}}}{By the word “bead” he means a thing whose price we do not know. “By the difference between their beads.” \emph{Gulikāntara} is the difference in the number of beads, so he means by the difference in the number of things whose price we do not know. “Divide the difference between the coins of two people.” By “two” he shows that this calculation is for just two people. It does not apply to three or more. By “the difference between the coins” we understand money whose amount we know. A coin can be a dīnāra or the like. “What comes out is the price of a bead.” The quotient we get here is the price of a bead. “If what the two own is of equal worth,” if what it comes to in money is equal, the same for both.}
\Lab{\AtKey{eG30.11}}{Example:}
\VerseQe{\AtKey{eG30.12}}{I saw that the first merchant had seven horses with all the right marks, always strong, and 100 in cash.}
\VerseQe{\AtKey{eG30.13}}{The second is said to have nine horses and 80 in money. Give the price of a horse. At one and the same price the two men are equally rich.}
\Pr{\AtKey{eG30.14}}{\hyperlink{oG30.14}{\color{Ochre}}}{\RI{Setting out:} \Stk{7\\9} \Stk{100\\80}.}
\Pr{\AtKey{eG30.15-16}}{\hyperlink{oG30.15-16}{\color{Ochre}}}{\RI{Working:} The difference between the beads is 2. The difference between the coins is 20. Divide this by the difference between the beads and the price of a single horse is 10 in money. At this price the first man’s horses are worth 70 and the second man’s 90. Add what each man has in hand and the two are equally rich, 170 for each of them.}
\Lab{\AtKey{eG30.17}}{Example:}
\VerseQe{\AtKey{eG30.18}}{One man has 8 palas of saffron and 90 coins in money. Take the other to have 12 palas and 30 coins in money.}
\VerseQe{\AtKey{eG30.19}}{\Leaf{128}Both bought the saffron at the same price. At what price a pala? I want to know the price. The two have exactly the same wealth.}
\Pr{\AtKey{eG30.20-22}}{\hyperlink{oG30.20-22}{\color{Ochre}}}{\RI{Setting out:} \Stk{8\\12} \Stk{90\\30}. We get 15 as before for the price of a single pala of saffron. Both have the same wealth, 210 each.}
\Pr{\AtKey{eG30.23-26}\Mk{mG30.23-26}{206}{206}{0}{0}}{\hyperlink{oG30.23-26}{\color{Ochre}}}{These very beads of unknown value are called “so much,” \emph{yāvattāvat}. The coins are called coins there too. Examples are also put in terms of “so much.” For instance, here is an example:}
\Pr{\AtKey{eG30.27}}{\hyperlink{oG30.27}{\color{Ochre}}}{Seven times so much and 7 coins equal twice so much and 12 coins. How many coins does “so much” stand for?}
\Pr{\AtKey{eG30.28}}{\hyperlink{oG30.28}{\color{Ochre}}}{\RI{Setting out:} \Stk{7\\2} \Stk{7\\12}.}
\Pr{\AtKey{eG30.29-33}}{\hyperlink{oG30.29-33}{\color{Ochre}}}{\RI{Working:} Subtract at the top as before and the difference between the beads, the lots of “so much,” is 5. Subtract at the bottom and the difference between the coins is 5. Divide the difference between the coins by the difference between the lots of “so much” and we get 1 for the value of “so much.” At this value of “so much” the beads, the lots of “so much,” come to 7 and 2, in that order. Add each man’s own units and the two are equal. For the first man 14, for the second just the same, 14.}
\Lab{\AtKey{eG30.34}}{Example:}
\VerseQe{\AtKey{eG30.35}}{Nine beads and 7 coins equal three beads and 13 coins. What then is the price of a bead?}
\Pr{\AtKey{eG30.36-37}}{\hyperlink{oG30.36-37}{\color{Ochre}}}{\RI{Setting out:} \Stk{9\\3} \Stk{7\\13}. We get 1 for the price of a bead.}
\par\needspace{98pt}
\Pr{\AtKey{eG30.38-39}}{\hyperlink{oG30.38-39}{\color{Ochre}}}{Now suppose there are coins to be subtracted. An example:}
\VerseQe{\AtKey{eG30.40}}{Nine beads with a debt of 24 coins equal two beads and 18 coins. Tell me the price of a bead.}
\par\needspace{98pt}
\Pr{\AtKey{eG30.41-43}\Mk{mG30.41-43}{207}{207}{0}{0}}{\hyperlink{oG30.41-43}{\color{Ochre}}}{\Leaf{129}\RI{Setting out:} \Stk{9\\2} \Stk{24\Less{}\\18}. Here we can subtract the beads at the top. The coins to be subtracted at the bottom will not come off. So:}
\VerseQe{\AtKey{eG30.44}\Mk{mG30.44}{208}{208}{0}{0}}{What is to be subtracted may be a credit or a debt. A debt from a debt, by the rule, by the rule, is to be subtracted. When you work backward, what is to be subtracted? What is there to puzzle over?}
\Pr{\AtKey{eG30.45-47}}{\hyperlink{oG30.45-47}{\color{Ochre}}}{Here at the top we can subtract the beads to be taken away from the beads. At the bottom we cannot do that with the coins. Since they are to be subtracted, we do the reverse and add them. When we add them we get 42. Divide by 7, the difference between the beads, and we get 6. The first man has 9 lots of “so much.” Multiply by 6 and we have 54. Subtract the 24 coins he owes and we have 30 left. The second man’s two beads multiplied by 6 give 12. Add 18 and we have 30. So the two are equally rich.}
\Pr{\AtKey{eG30.51}}{\hyperlink{oG30.51}{\color{Ochre}}}{Apply this in the same way wherever you have to make two amounts equal.}
\par\needspace{238pt}
\HeadC{s42}{When two bodies meet}{Verse 31}{When two bodies meet}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eG31.1}}{\hyperlink{oG31.1}{\color{Ochre}}}{To find the time of a meeting, he says:}
\VerseAr{\AtKey{eG31.2}}{भक्ते विलोमविवरे गतियोगेनानुलोमविवरे द्वौ\Dn{}\\\relax गत्यन्तरेण लब्धौ द्वियोगकालावतीतैष्यौ\DDn\,३१\DDn{}}{bhakte vilomavivare gatiyogenānulomavivare dvau\\\relax gatyantareṇa labdhau dviyogakālāv atītaiṣyau}{When they go in opposite directions, divide the distance between them by the sum of their motions. When they go in the same direction, divide it by the difference of their motions. That is the time since the two met, or until they meet.}
\Pr{\AtKey{eG31.3-6}}{\hyperlink{oG31.3-6}{\color{Ochre}}}{\Leaf{130}“Divide,” take the quotient. \emph{Vilomavivara}, “the distance between them when they go in opposite directions.” One goes on and the other comes back to meet him face to face. That is the distance for opposite directions, the distance between the one moving forward and the one moving backward. Here we have to supply the word \emph{anuloma}, “forward,” which he has left out. Or take the distance for opposite directions in just this sense. If both were moving backward, it would be a distance for the same direction.}
\Pr{\AtKey{eG31.7-10}}{\hyperlink{oG31.7-10}{\color{Ochre}}}{Divide that distance for opposite directions. By what? He says, “by the sum of their motions.” \emph{Gatiyoga} is the sum of the two motions. Divide by that sum. \emph{Anulomavivara}, “the distance between them when they go in the same direction,” is the distance between two moving forward. With “two” he refers to the two times of meeting, for opposite directions and for the same direction. \emph{Gatyantara} is the difference between the two motions, the amount by which one exceeds the other. Divide by that difference.}
\Pr{\AtKey{eG31.13-15}}{\hyperlink{oG31.13-15}{\color{Ochre}}}{“That is the time since the two met, or until they meet.” \emph{Dviyoga} is the meeting of two. \emph{Dviyogakālau} are the two times for the meeting of two. \emph{Atītaiṣyau} means past and to come. Past is what has gone by and to come is what lies ahead.}
\Pr{\AtKey{eG31.16-20}}{\hyperlink{oG31.16-20}{\color{Ochre}}}{For instance, suppose one planet is ahead and retrograde, the other behind and moving forward. The minutes between the two are the distance for opposite directions. Here one moves forward and the other comes back toward it, so they will meet in a little while. Divide by the sum of their daily motions, for that is just how much ground they cover between them in a day. Use the rule of three. If this day’s motion gives 1 day, how much time will this distance for opposite directions give? We get days or ghaṭikās. That much time has gone by if the meeting is past, and that much is still to come if the meeting lies ahead.}
\Pr{\AtKey{eG31.21-23}}{\hyperlink{oG31.21-23}{\color{Ochre}}}{To bring them to the same minute, use the rule of three with the daily motion. If in 60 ghaṭikās we get the planet’s true motion, how far does it go in the ghaṭikās we found for opposite directions? Add what you get to the planet moving forward and subtract it from the one moving backward. This brings both planets to the same minute at the time we wanted. Now let the retrograde planet be behind and the one moving forward ahead. Add the result to the retrograde one, since the meeting is past, and subtract it from the one moving forward for that very reason.}
\Pr{\AtKey{eG31.24-26}}{\hyperlink{oG31.24-26}{\color{Ochre}}}{When both move forward, divide the distance for the same direction by the difference of the daily motions. The difference in the two motions over a day equals just that difference of the daily motions. Then if we get 60 nāḍikās for this difference in motion that comes from the difference of the daily motions, how much time for the distance in the same direction? We get ghaṭikās. With these and the planet’s true daily motion use the rule of three. If 60 give the true daily motion, what do these ghaṭikās give?}
\Pr{\AtKey{eG31.27-30}\Mk{mG31.27-30}{209}{209}{0}{0}}{\hyperlink{oG31.27-30}{\color{Ochre}}}{If the faster planet is behind, add both results, each to its own planet. If the faster planet is ahead, subtract both results, each from its own planet. This gives the two times for the meeting of two, past and to come. When both are retrograde, the calculation is just the same. \Leaf{131}In my treatise on calculation I have put the very same procedure this way:}
\VerseQe{\AtKey{eG31.32}}{Divide the distance between two planets by the sum of their daily motions when one goes backward and the other forward, and in the other case by the number that gives the difference of their motions.}
\VerseQe{\AtKey{eG31.33}}{You get the time in days and so on that brings the two together. Since their daily motions vary, we understand this to be a rough time.}
\Pr{\AtKey{eG31.34-35}}{\hyperlink{oG31.34-35}{\color{Ochre}}}{So one who knows the treatise should use his reasoning to bring them to the same minute. He learns how from his teacher’s instruction or from constant practice.}
\par\needspace{98pt}
\Pr{\AtKey{eG31.36}}{\hyperlink{oG31.36}{\color{Ochre}}}{For the Sun and the Moon too:}
\VerseQe{\AtKey{eG31.37}\Mk{mG31.37}{210}{210}{0}{0}}{Multiply the motions of the Sun and the Moon by what remains to go of the lunar day, or by what has gone by of it, and divide each by the difference of their daily motions. Add the results to the Moon and to the Sun of piercing rays in the first case, and subtract them from both in the second. Know that the two are then equal, the two to whom the ordering of the whole world is due.}
\par\needspace{98pt}
\Pr{\AtKey{eG31.38}}{\hyperlink{oG31.38}{\color{Ochre}}}{Here is an example in everyday mathematics too:}
\VerseQe{\AtKey{eG31.39}\Mk{mG31.39}{211}{211}{0}{0}}{One man goes from Valabhī at 1\,\Fr{1}{2} yojanas in a single day. Another comes from Harukaccha at 1\,\Fr{1}{4} yojanas.}
\VerseQe{\AtKey{eG31.40}}{A traveler saw 18 yojanas between them. Tell me, mathematician, how long did it take the two to meet?}
\Pr{\AtKey{eG31.41}}{\hyperlink{oG31.41}{\color{Ochre}}}{\RI{Setting out:} motion of the man who left Valabhī \Stk{3\\2}, motion of the man coming from Harukaccha \Stk{5\\4}, distance between them for opposite directions 18.}
\Pr{\AtKey{eG31.42-43}}{\hyperlink{oG31.42-43}{\color{Ochre}}}{\RI{Working:} The sum of their motions is \Fr{11}{4}. Divide the distance for opposite directions by this and we get 6 days and \Fr{6}{11} of a day.}
\par\needspace{98pt}
\Pr{\AtKey{eG31.44}}{\hyperlink{oG31.44}{\color{Ochre}}}{An example on the distance when they go in the same direction:}
\VerseQe{\AtKey{eG31.45}}{A man goes from Valabhī to the Gaṅgā at 1\,\Fr{1}{2} yojanas a day. At the same time another sets out from Śivabhāgapura at 1 yojana less \Fr{1}{3}. Those who know put the distance between them at 8 times 3 yojanas. They go by the same road. How long did it take them to come together?}
\Pr{\AtKey{eG31.46}}{\hyperlink{oG31.46}{\color{Ochre}}}{\Leaf{132}\RI{Setting out:} motion of the man who left Valabhī \Stk{3\\2}, motion of the man who left Śivabhāgapura \Stk{2\\3}, distance for the same direction 24.}
\Pr{\AtKey{eG31.47-48}}{\hyperlink{oG31.47-48}{\color{Ochre}}}{\RI{Working:} The difference of their motions is \Fr{5}{6}. The distance for the same direction is 24. Divide this by the difference of their motions and we get 28 days and \Fr{4}{5} of a day.}
\par\needspace{238pt}
\HeadC{s43}{The grinding}{Verses 32 and 33}{The grinding}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eG32.1-2}\Mk{mG32.1-2}{212}{212}{0}{0}}{\hyperlink{oG32.1-2}{\color{Ochre}}}{Now for the calculation called the grinding. There are two rules in āryā verse for it:}
\VerseAr{\AtKey{eG32.3}}{अधिकाग्रभागहारं छिन्द्यादूनाग्रभागहारेण\Dn{}\\\relax शेषपरस्परभक्तं मतिगुणमग्रान्तरे क्षिप्तम्\DDn\,३२\DDn{}}{adhikāgrabhāgahāraṃ chindyād ūnāgrabhāgahāreṇa\\\relax śeṣaparasparabhaktaṃ matiguṇam agrāntare kṣiptam}{Divide the divisor with the greater remainder by the divisor with the smaller remainder. Divide what is left and the other by each other in turn. Multiply by a number found by thinking, and add this to the difference of the remainders.}
\VerseAr{\AtKey{eG32.4}\Mk{mG32.4}{213}{213}{0}{0}}{अधउपरिगुणितमन्त्ययुगूनाग्रच्छेदभाजिते शेषम्\Dn{}\\\relax अधिकाग्रच्छेदगुणं द्विच्छेदाग्रमधिकाग्रयुतम्\DDn\,३३\DDn{}}{adhaupariguṇitam antyayug ūnāgracchedabhājite śeṣam\\\relax adhikāgracchedaguṇaṃ dvicchedāgram adhikāgrayutam}{Multiply the one above by the one below and add the last. Divide by the divisor with the smaller remainder. Multiply what is left by the divisor with the greater remainder and add the greater remainder. That is the number for the two divisors.}
\Pr{\AtKey{eG32.5-9}}{\hyperlink{oG32.5-9}{\color{Ochre}}}{“Divide the divisor with the greater remainder.” \emph{Agra} is what is left over. The one whose remainder is greater is called \emph{adhikāgra}, “with the greater remainder.” It is both \emph{adhikāgra}, “with the greater remainder,” and a \emph{bhāgahāra}, a divisor. Together they make \emph{adhikāgrabhāgahāra}, “the divisor with the greater remainder.” “Divide” that divisor with the greater remainder. \emph{Chindyāt}, “cut,” means divide.}
\Pr{\AtKey{eG32.10-14}}{\hyperlink{oG32.10-14}{\color{Ochre}}}{By what? He says, “By the divisor with the smaller remainder.” “Divide what is left and the other by each other in turn.” We have no use for the quotient. We work with the remainder. \emph{Parasparabhaktam}, “divided by each other,” means divided one by the other in turn. Do this with the remainder and you have \emph{śeṣaparasparabhaktam}, “divide what is left and the other by each other in turn.”}
\Pr{\AtKey{eG32.15-18}\Mk{mG32.15-18}{214}{214}{0}{0}}{\hyperlink{oG32.15-18}{\color{Ochre}}}{“Multiply by a number found by thinking.” That is, multiply by a number that you find by your own wits. But how do you decide what to multiply by? Ask yourself, “What can I multiply this number by so that, when I add or subtract this difference of the remainders, I can divide by that number without remainder?” “Add this to the difference of the remainders.” The teaching has come down to us without a break, and this is how we explain it. When there are an even number of terms, add the difference. When there are an odd number, subtract it.}
\Pr{\AtKey{eG32.19-22}}{\hyperlink{oG32.19-22}{\color{Ochre}}}{Set down in order the terms you got by dividing one by the other. Below them put the number found by thinking, and below the number found by thinking put the last quotient. “Multiply the one above by the one below.” Multiply the number above by the number below. “Add the last.” Add the last number, the last quotient. Do this over and over until the work is done.}
\Pr{\AtKey{eG32.23-27}}{\hyperlink{oG32.23-27}{\color{Ochre}}}{\Leaf{133}“Divide by the divisor with the smaller remainder.” Take what is left when you divide by the divisor that has the smaller remainder, that is, what is left when you divide the number you just worked out by that divisor with the smaller remainder. “Multiply what is left by the divisor with the greater remainder.” Multiply it by the divisor that has the greater remainder. “The number for the two divisors” is the \emph{agra} of the two divisors. Here \emph{agra} means a number. “Add the greater remainder.” \emph{Adhikāgrayutam} means “with the greater remainder added.” What this says is that if you multiply what is left after division by the divisor with the smaller remainder by the divisor with the greater remainder and add the greater remainder, you have the dividend for both divisors.}
\par\needspace{98pt}
\Pr{\AtKey{eG32.28-30}}{\hyperlink{oG32.28-30}{\color{Ochre}}}{That explains the grinding with remainders. Further on he will also tell us about the grinding without a remainder. An example:}
\VerseQe{\AtKey{eG32.31}}{A quantity leaves 1 over when divided by 5 and 2 when divided by 7. Work it out. What is the number?}
\Pr{\AtKey{eG32.32-34}}{\hyperlink{oG32.32-34}{\color{Ochre}}}{\RI{Setting out:} \Stk{1\\5} \Stk{2\\7}. \RI{Working:} Divide 7, the divisor with the greater remainder, by 5, the divisor with the smaller remainder. Put the remainder, 2, above and 5 below. The number is small, so we choose the number found by thinking right here.}
\Pr{\AtKey{eG32.35-38}}{\hyperlink{oG32.35-38}{\color{Ochre}}}{What can I multiply this upper number by so that when I add 1, the difference of the remainders, I can divide by 5 without remainder? The number found by thinking comes to 2. The quotient is 1 and the remainder 0. \RI{Setting out:} \Stk{2\\1}. There cannot be a third term, so this is what we get as it stands. “Divide by the divisor with the smaller remainder.” That leaves 2. Multiply by 7, the divisor with the greater remainder, and you get 14. Add the greater remainder, 2, and you get 16. This is the very number for the two divisors. This number, when divided by 5, leaves 1, and when divided by 7, leaves 2.}
\Lab{\AtKey{eG32.42}}{Example:}
\VerseQe{\AtKey{eG32.43}}{I have seen a number that leaves 5 when divided by 12, and the same number leaves 7 when divided by 31. What one number can it be?}
\Pr{\AtKey{eG32.44-47}}{\hyperlink{oG32.44-47}{\color{Ochre}}}{\RI{Setting out:} \Stk{5\\12} \Stk{7\\31}. \RI{Working:} “Divide the divisor with the greater remainder by the divisor with the smaller remainder.” Put the remainder, 7, above and 12 below. Divide the two by each other in turn. The quotient is 1, then 1 again. Put the remainder, 2, above and 5 below. Here we choose the number found by thinking. \Leaf{134}There are an even number of terms. What can I multiply this number by so that when I add 2, the difference of the remainders, I can divide by 5 without remainder? We get 4 for the number found by thinking. Set it below the preceding quotient. The quotient from the division is 2. Set the quotient you have just found below that.}
\Pr{\AtKey{eG32.51-52}}{\hyperlink{oG32.51-52}{\color{Ochre}}}{By the principle “Multiply the one above by the one below and add the last,” we get 10. This itself is what is left when we “divide by the divisor with the smaller remainder.” “Multiply what is left by the divisor with the greater remainder.” We get 310. “Add the greater remainder. That is the number for the two divisors.” Here it is, 317.}
\Lab{\AtKey{eG32.53}}{Example:}
\VerseQe{\AtKey{eG32.54}}{It leaves 5 when divided by 8, and they say it leaves 4 when divided by 9. When divided by 7 it leaves 1. Work it out. What can the number be?}
\Pr{\AtKey{eG32.55-56}}{\hyperlink{oG32.55-56}{\color{Ochre}}}{\RI{Setting out:} \Stk{5\\8} \Stk{4\\9} \Stk{1\\7}. \RI{Working:} Take \Stk{5\\8} \Stk{4\\9}. Grinding these two gives 1, and the number is 13. Here the product of the divisors is the divisor. So the setting out is \Stk{13\\72} \Stk{1\\7}. As before, we get 85 for the number. This number leaves 5 when divided by 8, 4 when divided by 9, and 1 when divided by 7.}
\Lab{\AtKey{eG32.60}}{Example:}
\VerseQe{\AtKey{eG32.61}}{A number leaves 1 over when divided by each number from 2 through 6, but 7 divides it exactly. Quick, mathematician, tell me what it can be.}
\Pr{\AtKey{eG32.62-65}\Mk{mG32.62-65}{215}{215}{0}{0}}{\hyperlink{oG32.62-65}{\color{Ochre}}}{\RI{Setting out:} \Stk{1\\2} \Stk{1\\3} \Stk{1\\4} \Stk{1\\5} \Stk{1\\6} \Stk{0\\7}. Here you can choose whichever number you like as the one with the greater remainder. As before, we find the value of the number, 301. That explains the grinding with remainders.}
\HeadD{The grinding without a remainder}
\par\needspace{98pt}
\Pr{\AtKey{eG32.66}\Mk{mG32.66}{216}{216}{0}{0}}{\hyperlink{oG32.66}{\color{Ochre}}}{\Leaf{135}I will now explain those very same two rules for the grinding without a remainder. “Divide the divisor with the greater remainder.” Here “divide” means reduce. By what? He says, “By the divisor with the smaller remainder.” \emph{Agra} means a number. It is both \emph{ūna}, “smaller,” and an \emph{agra}, a number, so we have \emph{ūnāgra}, “a smaller number.” It is both \emph{ūnāgra} and a \emph{bhāgahāra}, a divisor, so we have \emph{ūnāgrabhāgahāra}, “a divisor that is a smaller number.” Reduce by that divisor, the smaller number. That is what it means. Just as you reduce 21 by 7. Reduce the dividend by the very number by which you reduced the divisor. How do we know that we have to reduce the dividend by the very number by which we reduced the divisor? The teaching has come down to us without a break. Or else it is a matter of principle. A reduced divisor must go with a reduced dividend, just as 21 parts reduced by 7 are three parts. Or else, in telling us to reduce the divisor the master has told us to reduce the dividend too. Why? Because divisor and dividend go together. When somebody says, “Wipe the plates,” the cups get wiped too. By the words “Divide the divisor with the greater remainder” and what follows he tells us to do the grinding with the divisor and dividend reduced. “Divide what is left and the other by each other in turn.” Divide divisor and dividend by each other in turn. “Multiply by a number found by thinking.” This is the same as before. “Add this to the difference of the remainders.” \emph{Agra} is a number. \emph{Agrāntara} is the difference of the \emph{agras}, that is, the difference of the numbers. Choose this difference as you please. What can I multiply by so that when I add or subtract this difference of the numbers I can divide by that number without remainder? “Multiply the one above by the one below and add the last.” All this is the same as before. “Divide by the divisor with the smaller remainder.” It means take what is left on division by the reduced divisor. To complete the sentence, “That is the grinder.” Divide the upper number by the divisor and the lower number by the dividend. In mathematics too it is said, in the passage beginning:}
\VerseQe{\AtKey{eG32.67}}{Or the number may come out when you divide the one above by the divisor.}
\Pr{\AtKey{eG32.68-70}}{\hyperlink{oG32.68-70}{\color{Ochre}}}{The two remainders are the grinder and the quotient. We have no use for “Multiply what is left by the divisor with the greater remainder” and what follows in the grinding without a remainder.}
\Lab{\AtKey{eG32.71}}{Here is an example:}
\VerseQe{\AtKey{eG32.72}}{What must you multiply 8 by so that, when you add 6 and divide by 13, the division comes out exactly? What is the multiplier, and what is the quotient?}
\Pr{\AtKey{eG32.73-76}}{\hyperlink{oG32.73-76}{\color{Ochre}}}{\Leaf{136}\RI{Setting out:} \Stk{8\\13} 6. The dividend is 8, the divisor 13, the difference of the numbers 6. \RI{Working:} Reduce the dividend and divisor by 1. We have \Stk{8\\13}. “Divide what is left and the other by each other in turn.” We get \Stk{1\\1\\1\\1}. What is left of the divisions by each other is \Stk{1\\2}. “Multiply by a number found by thinking, and add this to the difference of the remainders.” What must we multiply this 1 by so that, when we add 6, we can divide by 2 without remainder? The number found by thinking is 2. Multiply by the number found by thinking and we get \Stk{2\\2}. Add 6, and we have \Stk{8\\2}. The quotient is 4. Set all this down in order: \Stk{1\\1\\1\\1\\2\\4}.}
\Pr{\AtKey{eG32.81-83}}{\hyperlink{oG32.81-83}{\color{Ochre}}}{“Multiply the one above by the one below and add the last.” We get \Stk{22\\14}. “Divide by the divisor with the smaller remainder.” Set down what is left when we divide by the reduced divisor and dividend: \Stk{9\\6}. These are the grinder and the quotient.}
\Lab{\AtKey{eG32.84}}{Example:}
\VerseQe{\AtKey{eG32.85}}{What must you multiply 11 by so that, when you subtract 3 and divide by 23, the division comes out exactly? Tell me the quotient and the multiplier.}
\Pr{\AtKey{eG32.86-87}}{\hyperlink{oG32.86-87}{\color{Ochre}}}{\RI{Setting out:} \Stk{11\\23}. With 3 subtracted, we get the grinder and the quotient in just the same way as before: \Stk{17\\8}.}
\Pr{\AtKey{eG32.88-93}\Mk{mG32.88-93}{217}{217}{0}{0}}{\hyperlink{oG32.88-93}{\color{Ochre}}}{\Leaf{137}Now we apply the grinding to the calculation of the planets. What must we multiply the Sun’s revolutions by so that, when we subtract the remainder for revolutions, the civil days will divide the result exactly? Set down the Sun’s revolutions and the civil days: \Stk{4320000\\1577917500}. Divide these two by each other in turn to get the smaller divisor. The remainder, the smaller divisor, is 7,500. Reduce both by this, and we get \Stk{576\\210389}. These are what is left when the two are divided by the smaller divisor. From these two we have to find the grinder for the honored Sun.}
\Lab{\AtKey{eG32.94}}{Example:}
\VerseQe{\AtKey{eG32.95}\Mk{mG32.95}{218}{218}{0}{0}}{I saw the mean Sun at sunrise in Leo, halfway through the ninth part that belongs to Sagittarius. Work out the number of days by Bhaṭa’s science and the revolutions the Sun has completed since the beginning of Kali.}
\Pr{\AtKey{eG32.96-98}}{\hyperlink{oG32.96-98}{\color{Ochre}}}{\RI{Setting out:} the mean Sun, 4, 28, 20.}
\Pr{\AtKey{eG32.99-102}\Mk{mG32.99-102}{219}{219}{0}{0}}{\hyperlink{oG32.99-102}{\color{Ochre}}}{To find the remainder for revolutions, use “Multipliers become divisors.” Here is how. Turn the Sun’s position into minutes. We get 8,900. Multiply this by 210,389 and divide by 21,600. We get 86,688 for the remainder for revolutions. Take this very remainder for revolutions as the difference of the numbers and do the grinding.}
\Pr{\AtKey{eG32.103-106}}{\hyperlink{oG32.103-106}{\color{Ochre}}}{\RI{Setting out:} \Stk{576\\210389}, with 86,688 for the difference of the numbers. By the principle of grinding we get \Stk{8201068565\\22452768}. The remainders on division by the reduced divisor and dividend are \Stk{105345\\288}. The time elapsed in Kali is 288, and the number of days elapsed is 105,345.}
\Pr{\AtKey{eG32.107-110}\Mk{mG32.107-110}{220}{220}{0}{0}}{\hyperlink{oG32.107-110}{\color{Ochre}}}{Or else do the grinding with 1 subtracted to get the number of days elapsed and the revolutions. Like this. With 1 subtracted the grinder and the quotient are \Stk{94602\\259}. Use this and the remainder for revolutions in the rule of three. If subtracting 1 gives this grinder, what do we get when we subtract the remainder for revolutions? Setting out: 1, 94602, 86688. Divide what you get by the civil days in lowest terms. What is left is the number of days elapsed, just as we wrote it before.}
\Pr{\AtKey{eG32.111-112}}{\hyperlink{oG32.111-112}{\color{Ochre}}}{\Leaf{138}To find the revolutions, if subtracting 1 gives this quotient, what do we get when we subtract the remainder for revolutions? Setting out: 1, 259, 86688. Divide what you get by the revolutions in lowest terms. What is left is the number of revolutions, just as we wrote it before.}
\par\needspace{98pt}
\Pr{\AtKey{eG32.113-114}}{\hyperlink{oG32.113-114}{\color{Ochre}}}{Or else take the divisor and dividend in lowest terms, take what is still to go in the revolution as the additive, and do the grinding. Here is an example:}
\VerseQe{\AtKey{eG32.115}\Mk{mG32.115}{221}{222}{0}{0}}{They say the Sun still has 100 minutes of an eighth sign to go. Think it over and tell me quickly, if you know the mathematics of the man from Aśmaka. How many years of Kali have gone by in all up to today, my clever friend? Tell me plainly the number of days too that have gone by since the beginning of Kali.}
\Pr{\AtKey{eG32.116-118}}{\hyperlink{oG32.116-118}{\color{Ochre}}}{\RI{Setting out:} what the Sun still has to go, \Stk{7\\1\\40}. From this amount still to go in the revolution, by “Multipliers become divisors,” we get 123,701 for what is still to go in the revolution. With this remainder to be added, as before, we get the number of days elapsed and the time elapsed in Kali: \Stk{105345\\288}.}
\Pr{\AtKey{eG32.119-120}}{\hyperlink{oG32.119-120}{\color{Ochre}}}{With 1 added the grinder and quotient are \Stk{115787\\317}. We can use these too, as before. If adding 1 gives this grinder or this quotient, what are the grinder and quotient when we add 123,701, what is still to go in the revolution? Divide the results by the divisor and dividend in lowest terms. The remainders are the number of days elapsed and the quotient.}
\Pr{\AtKey{eG32.121-123}\Mk{mG32.121-123}{223}{223}{0}{0}}{\hyperlink{oG32.121-123}{\color{Ochre}}}{Here we have 1 too many because we added what was still to go in the revolution. So we subtract 1 revolution. That explains the grinding for revolutions.}
\HeadD{Signs, degrees, minutes, and seconds}
\par\needspace{98pt}
\Pr{\AtKey{eG32.124-126}}{\hyperlink{oG32.124-126}{\color{Ochre}}}{Now I will tell you about the grinding for signs. Here is an example:}
\VerseQe{\AtKey{eG32.127}}{A whirlwind has carried off the signs of the lord of day, the ones we found from the number of days, along with the revolutions. What is left is 21 degrees and 59 minutes. Tell me how far the Sun has gone, together with the number of days.}
\Pr{\AtKey{eG32.128-132}}{\hyperlink{oG32.128-132}{\color{Ochre}}}{\Leaf{139}\RI{Setting out:} \Stk{0\\0\\21\\59}. \RI{Working:} By “Multipliers become divisors” we get the remainder for signs, 154,168. Multiply the Sun’s reduced revolutions by 12 to get signs. So the setting out is \Stk{6912\\210389}. The remainder for signs is 154,168. By the method of grinding we get the number of days elapsed and the quotient: \Stk{176564\\5800}.}
\Pr{\AtKey{eG32.133-136}\Mk{mG32.133-136}{224}{224}{0}{0}}{\hyperlink{oG32.133-136}{\color{Ochre}}}{Divide the quotient by 12. The quotient from that is the revolutions completed. What is left is the signs. They are 483 and 4. The number of days elapsed is 176,564. Or go as far as the person who asks wants you to.}
\Pr{\AtKey{eG32.137-139}}{\hyperlink{oG32.137-139}{\color{Ochre}}}{We can also do the grinding with 1 subtracted. We get \Stk{113078\\3715}. With these two too, the rule of three gives the number of days elapsed and the quotient: \Stk{176564\\5800}. The rest is the same.}
\Pr{\AtKey{eG32.140-143}}{\hyperlink{oG32.140-143}{\color{Ochre}}}{Others do the grinding with 12 and the civil days, subtracting 1, and then use the rule of three. For 12 is the multiplier of the remainder for revolutions. What you get then is the signs gone by and the remainder for revolutions. Like this.}
\Pr{\AtKey{eG32.144-146}}{\hyperlink{oG32.144-146}{\color{Ochre}}}{\RI{Setting out:} \Stk{12\\210389}. Here we get the grinder and the quotient: \Stk{122727\\7}. I leave out the rest because I have told you already.}
\par\needspace{98pt}
\Pr{\AtKey{eG32.147}}{\hyperlink{oG32.147}{\color{Ochre}}}{\Leaf{140}An example on the remainder for degrees:}
\VerseQe{\AtKey{eG32.148}}{The wind has carried off all the revolutions, signs, and degrees. I saw 5 minutes that the Sun had traveled. Tell me in a moment, if you know, the number of days by the reckoning of the man from Aśmaka, and how far the lord of day has gone in revolutions and so on.}
\Pr{\AtKey{eG32.149-152}}{\hyperlink{oG32.149-152}{\color{Ochre}}}{\RI{Setting out:} \Stk{0\\0\\0\\5}. We get 17,532 for the remainder for degrees. As before we get the number of days elapsed and the quotient: \Stk{62715\\61812}. Even if we do the grinding with 1 subtracted and use the rule of three we get the very same number of days and the very same quotient. Like this. With 1 subtracted we get a grinder and a quotient too. They are \Stk{59873\\59011}. From these, by the rule of three, we get just the number of days elapsed and the quotient we got before. Divide the quotient by 360. We get 171 revolutions gone by, 8 signs, and 12 degrees.}
\Pr{\AtKey{eG32.157-162}}{\hyperlink{oG32.157-162}{\color{Ochre}}}{Others do the grinding with 30 and the civil days in lowest terms and use the rule of three to find the degrees gone by and the remainder for signs. Like this. \RI{Setting out:} \Stk{30\\210389}. The grinder and quotient here are \Stk{7013\\1}. The rule of three with these gives the remainder for signs and the degrees gone by: \Stk{84740\\12}. I have told you how to find the number of days elapsed from this remainder for signs, so I leave it out.}
\par\needspace{98pt}
\Pr{\AtKey{eG32.163-165}}{\hyperlink{oG32.163-165}{\color{Ochre}}}{\Leaf{141}This is how we do the grinding when we see the remainder for minutes. Here is an example:}
\VerseQe{\AtKey{eG32.166}}{The wind has swept away the revolutions, signs, degrees, and minutes. One second can be seen. Tell me the number of days and the revolutions, signs, degrees, and minutes the Sun has traveled.}
\Pr{\AtKey{eG32.167-169}}{\hyperlink{oG32.167-169}{\color{Ochre}}}{\RI{Setting out:} \Stk{0\\0\\0\\0\\1}. As before we get 3,506 for the remainder for minutes. \RI{Working:} Multiply the Sun’s reduced revolutions by 21,600. \RI{Setting out:} \Stk{12441600\\210389}.}
\Pr{\AtKey{eG32.170-172}\Mk{mG32.170-172}{225}{225}{0}{0}}{\hyperlink{oG32.170-172}{\color{Ochre}}}{Here divide the dividend by the divisor and set the quotient aside, kept as it is. Do the grinding with the remainder and the civil days. Multiply the upper number you get, the grinder, by the number you kept aside, and add the quotient from the grinding. That gives the quotient. This way we get the number of days elapsed and the quotient. \RI{Setting out:} \Stk{125342\\7412246}. Divide the quotient by 21,600 and we have the revolutions gone by and the signs, degrees, and minutes: \Stk{343\\1\\27\\26}.}
\Pr{\AtKey{eG32.176-178}}{\hyperlink{oG32.176-178}{\color{Ochre}}}{Or do the grinding with 1 subtracted and use the rule of three. Like this. With 1 subtracted the grinder and the quotient are \Stk{81647\\4828291}. I leave out the rest because I have told you already.}
\Pr{\AtKey{eG32.179-181}}{\hyperlink{oG32.179-181}{\color{Ochre}}}{\Leaf{142}Or do the grinding with 60 and the civil days, subtracting 1. By proportion we get the remainder for degrees and the minutes gone by. Like this. With 1 subtracted, for 60 and the civil days we get the grinder and the quotient: \Stk{108701\\31}. Apply this to the remainders for minutes and thirds too.}
\HeadD{When the planets come back}
\Pr{\AtKey{eG32.182}}{\hyperlink{oG32.182}{\color{Ochre}}}{Now suppose somebody points to the Sun and asks, “How long before the Sun is like this again?” Tell him, “As many days as there are civil days in lowest terms.” For if you add on the civil days in lowest terms, you get the Sun just as it was.}
\Pr{\AtKey{eG32.183-184}\Mk{mG32.183-184}{226}{226}{0}{0}}{\hyperlink{oG32.183-184}{\color{Ochre}}}{Suppose somebody points to the Sun on a Sunday and asks how long it will take before the Sun is like that again on a Sunday, a Monday, or the day of any other planet. Here is what you do. Divide the civil days in lowest terms by 7 and do the grinding with what is left. Start with the day of the planet that follows the one specified. Choose the number to be subtracted, increasing it by 1 for each day from then on. The grinder you get this way is the multiplier for the civil days in lowest terms. Multiply the civil days in lowest terms by it and add the number of days elapsed that you found from the given Sun. Give as the time as many days as come out.}
\Lab{\AtKey{eG32.185-186}}{Here is an example:}
\VerseQe{\AtKey{eG32.187}\Mk{mG32.187}{227}{227}{0}{0}}{On the day of the son of the guardian of the night, they put the mean Sun in Sagittarius, at 25 degrees, 36 minutes, and 10 seconds besides. Tell me plainly when the Sun will be in the same place on the days of Jupiter, Venus, and Mercury.}
\Pr{\AtKey{eG32.188-192}\Mk{mG32.188-192}{228}{229}{0}{0}}{\hyperlink{oG32.188-192}{\color{Ochre}}}{Here is the mean Sun on Mercury’s day: \Stk{8\\25\\36\\10}. With this Sun, by the earlier calculation, we get 1,000 for the number of days elapsed. This count of days brings us to Mercury’s day. Now to find the grinder. Divide the civil days in lowest terms by 7 and we have 4 left. \Leaf{143}For Jupiter’s day, subtract 1. The grinder is 2. Multiply the civil days in lowest terms by it and we get 420,778. Add the number of days elapsed that we got before and the time comes to 421,778. For Venus’s day subtract 2 in the grinding. As before, we get 842,556 for the time. For Mercury’s day the grinder is 7 and the time is 1,473,723. In this way work out the time and the grinder for the day of any planet at all, as the case calls for.}
\par\needspace{98pt}
\Pr{\AtKey{eG32.199-201}}{\hyperlink{oG32.199-201}{\color{Ochre}}}{The grinding in which the remainder is added can also be used for the remainders for signs, degrees, and minutes. Here is an example:}
\VerseQe{\AtKey{eG32.202}\Mk{mG32.202}{230}{230}{0}{0}}{The wind has swept away what the Sun has traveled, signs and degrees along with it. You can see the minutes it has still to travel. They come to 36. Tell me the number of days and where the Sun is.}
\Pr{\AtKey{eG32.203-206}}{\hyperlink{oG32.203-206}{\color{Ochre}}}{\RI{Setting out:} \Stk{0\\0\\36}. Here turn the reduced revolutions into degrees. Do the grinding as before, with the remainder to be added. We get the number of days elapsed and the quotient: \Stk{66027\\65077}. Here the quotient is 1 too many. Take off 1, divide what is left by 360, and give the Sun’s revolutions, signs, and degrees in reply.}
\Pr{\AtKey{eG32.207-209}}{\hyperlink{oG32.207-209}{\color{Ochre}}}{You can also do the grinding with 1 added and use the rule of three with this remainder still to go, 126,233. This too gives just the number of days elapsed and the quotient we wrote down before. Apply the grinding to the other planets as well in this same way.}
\Pr{\AtKey{eG32.210-213}}{\hyperlink{oG32.210-213}{\color{Ochre}}}{Now somebody asks, “On Sunday or Monday the Sun and Moon have such and such positions. In how much time will the two of them have those very positions again?” Here is how to do the grinding. A certain number leaves 0 when divided by the Sun’s civil days in lowest terms. It leaves 0 when divided by the Moon’s too. In this example what links the two is the product for both divisors, as it is called. It makes the number alike for both.}
\Pr{\AtKey{eG32.214-219}\Mk{mG32.214-219}{231}{231}{0}{0}}{\hyperlink{oG32.214-219}{\color{Ochre}}}{\Leaf{144}Here reduce the Sun’s days in lowest terms by 3,449 and we get 61. Reduce the Moon’s by the same factor and we get 625. So the multiplier for the Sun’s days in lowest terms is the Moon’s days after this reduction. We have written them down right here. Multiply and we get 131,493,125. Multiply the Moon’s days too by the Sun’s reduced days, and we get 131,493,125. With this number do the grinding for the planets as before. Here is an example:}
\VerseQe{\AtKey{eG32.223}\Mk{mG32.223}{232}{232}{0}{0}}{At the beginning of the Sun’s day I saw the Sun and the Moon quite distinctly in the man holding the scales, the one at 12 degrees, the other at 2, with 1 minute and 40 minutes respectively. In how many days will they be there again on Jupiter’s day, on Venus’s, and then on Saturn’s?}
\VerseQe{\AtKey{eG32.224}}{Take the Sun to be 17 seconds further on, and subtract 18 seconds from the lord of night.}
\Pr{\AtKey{eG32.225-226}}{\hyperlink{oG32.225-226}{\color{Ochre}}}{\RI{Setting out:} \Stk{Sun\\6\\12\\1\\17} \Stk{Moon\\6\\2\\39\\42}. From these two we get 7,500 for the number of days elapsed.}
\Pr{\AtKey{eG32.227-229}\Mk{mG32.227-229}{233}{233}{0}{0}}{\hyperlink{oG32.227-229}{\color{Ochre}}}{\RI{Working:} Divide the days in lowest terms common to the Sun and Moon by the number of planets. The remainder is \Stk{1\\7}. From the day specified, Jupiter’s is the fourth day after it, Venus’s the fifth, and Saturn’s the sixth. With these numbers and what is left on division by the number of planets we get, in order, 4 for Jupiter, 5 for Venus, and 6 for Saturn. These themselves are the multipliers of the days in lowest terms common to the Sun and Moon. Multiply by the multipliers and add the number of days elapsed that we found. In order, we get 525,980,000, 657,473,125, and 788,966,250 days.}
\par\needspace{98pt}
\Pr{\AtKey{eG32.232-234}\Mk{mG32.232-234}{234}{234}{0}{0}}{\hyperlink{oG32.232-234}{\color{Ochre}}}{\Leaf{145}Now somebody adds the places of two planets together and asks for the number of days elapsed. Here is how to do it. Add the revolutions of the planets specified, reduce the sum and the civil days together, and do the grinding. Here is an example:}
\VerseQe{\AtKey{eG32.235}}{The Moon and the Sun, added together, were seen to make 1 sign, 5 degrees, 30 minutes. Tell me the number of days and the revolutions they have made.}
\Pr{\AtKey{eG32.236-240}}{\hyperlink{oG32.236-240}{\color{Ochre}}}{\RI{Setting out:} \Stk{1\\5\\30}. \RI{Working:} The Moon’s and Sun’s revolutions are 62,073,336, and the number of civil days in a cycle is 1,577,917,500. Reduce the two by 12 and we have \Stk{5172778\\131493125}. The remainder for revolutions is 12,966,683. As before, we get the number of days elapsed and the quotient: \Stk{87942886\\3459565}. We get the same number of days and the same quotient if we subtract 1 and use the rule of three. Here is how. With 1 subtracted the grinder and the quotient are \Stk{57699692\\2269835}.}
\Pr{\AtKey{eG32.245-246}}{\hyperlink{oG32.245-246}{\color{Ochre}}}{Set up the grinding in this way for examples on the sums of other planets too, and for remainders for signs, degrees, and minutes as well. With sums of three or four, too, explain it in full in just the same way.}
\HeadD{One planet from another}
\par\needspace{98pt}
\Pr{\AtKey{eG32.247-249}}{\hyperlink{oG32.247-249}{\color{Ochre}}}{Now somebody gives the position of a traveler in the sky calculated for the instant when the Sun has just used up the remainder of its revolution. He asks about the Sun and the revolutions of the traveler in the sky. Here is how to do it. Reduce the revolutions of the specified traveler in the sky and those of the Sun together, and apply the grinding. Here is an example:}
\VerseQe{\AtKey{eG32.250}\Mk{mG32.250}{235}{236}{0}{0}}{I made out the son of the Earth’s heart just as the Sun finished a revolution. His place in signs and so on was 2, 15, 5. Tell me the revolutions completed by Mars and the Sun.}
\Pr{\AtKey{eG32.251-255}}{\hyperlink{oG32.251-255}{\color{Ochre}}}{\Leaf{146}\RI{Setting out:} \Stk{2\\15\\5}. \RI{Working:} The revolutions of Mars and the Sun are \Stk{2296824\\4320000}. Reduce these by 24 and we have \Stk{95701\\180000}. The remainder for revolutions is 37,542. We get 68,142 and 36,229 for the revolutions completed by the Sun and Mars.}
\Pr{\AtKey{eG32.256-259}}{\hyperlink{oG32.256-259}{\color{Ochre}}}{Even if we do the grinding with 1 subtracted and use the rule of three we get the same revolutions. Like this. With 1 subtracted the grinder and the quotient are \Stk{174301\\92671}. It is just the same for the other planets too. Or somebody might give you a planet and ask you about another planet altogether. There too choose the divisor and dividend to suit the case and set up the grinding.}
\par\needspace{98pt}
\Pr{\AtKey{eG32.260-262}}{\hyperlink{oG32.260-262}{\color{Ochre}}}{Now suppose you are given the revolutions and so on of a planet computed for some time other than the end of a revolution, and somebody asks you to find from the planet’s revolutions how far the Sun has gone in revolutions, signs, degrees, and minutes. Here is how to get at the grinder for that too. Multiply the Sun’s revolutions by 21,600, reduce the product together with the revolutions specified, and follow the rule for grinding. Here is an example:}
\VerseQe{\AtKey{eG32.263}\Mk{mG32.263}{237}{237}{0}{0}}{When great Indra’s teacher has climbed halfway through his degree of exaltation, somebody asks how far the Sun has gone by the reckoning of the man from Aśmaka, the Sun that has swept the faces of the quarters clear with the spread of its light. Quick, man of great understanding, tell me what to say to him.}
\Pr{\AtKey{eG32.264-268}}{\hyperlink{oG32.264-268}{\color{Ochre}}}{\Leaf{147}\RI{Setting out:} \Stk{0\\3\\4\\30}. \RI{Working:} Reduce Jupiter’s revolutions and the Sun’s revolutions multiplied by 21,600 together by 192 and we get \Stk{1897\\486000000}. Subtract the remainder, 127,575,000. We get 78,975,000 minutes traveled by the Sun and 308 revolutions of Jupiter. Divide the minutes by 21,600. We have the Sun’s revolutions, signs, degrees, and minutes: \Stk{3656\\3\\0\\0}.}
\Pr{\AtKey{eG32.269-271}}{\hyperlink{oG32.269-271}{\color{Ochre}}}{Do the grinding with 1 subtracted and the rule of three gives just the same result. Like this. With 1 subtracted the grinder and the quotient are \Stk{135014233\\527}. Apply this to remainders for signs and so on as well.}
\par\needspace{98pt}
\Pr{\AtKey{eG32.272-275}\Mk{mG32.272-275}{238}{238}{0}{0}}{\hyperlink{oG32.272-275}{\color{Ochre}}}{Now for the grinding for the time of day. Somebody shows you a planet’s position calculated for some time other than sunrise and asks how many days have elapsed. Here is how to find it. Multiply the civil days in lowest terms by the denominator of the time you want, work out the grinder as before, and divide by the denominator of the time you want. That gives the number of days elapsed. Here is an example:}
\VerseQe{\AtKey{eG32.276}}{I saw the lord of day as calculated for midnight, halfway through Capricorn, with 32 minutes over and 2 pieces of a third of a minute besides. Quickly tell me the days and so on and the revolutions by the reckoning of the man from Aśmaka.}
\Pr{\AtKey{eG32.277-281}\Mk{mG32.277-281}{239}{239}{0}{0}}{\hyperlink{oG32.277-281}{\color{Ochre}}}{\Leaf{148}\RI{Setting out:} \Stk{9\\15\\32\\40}. \RI{Working:} The number of days elapsed is short by a quarter, so 4 is the multiplier of the days in lowest terms. So reduce the Sun’s revolutions by 4. \RI{Setting out:} \Stk{144\\210389}. The remainder for revolutions is 166,876. We get the grinder, 7,003, as before. A quarter of this gives us the number of days elapsed, 1,750.}
\par\needspace{98pt}
\Pr{\AtKey{eG32.282}}{\hyperlink{oG32.282}{\color{Ochre}}}{An example like it for sunset:}
\VerseQe{\AtKey{eG32.283}}{The Sun’s body is hidden behind the high peak of the mountain of setting. I have quite forgotten all the numbers I got by calculating one after another the rows of figures for the revolutions the hot-rayed one has made and so on. I saw the remainder left over for minutes. The figures are quite clear, 103. Tell me quickly the number of days counted from the beginning of the Kali age, and where the shining Sun is, in revolutions and so on.}
\Pr{\AtKey{eG32.284-286}\Mk{mG32.284-286}{240}{240}{0}{0}}{\hyperlink{oG32.284-286}{\color{Ochre}}}{\RI{Setting out:} \Stk{288 $\times$ 21600\\210389}, with 103 for the remainder. Subtract this and set down the number of days elapsed as before, 99,275. The quotient gives the revolutions, signs, degrees, and minutes the Sun has traveled: \Stk{271\\9\\16\\13}.}
\Pr{\AtKey{eG32.287-288}}{\hyperlink{oG32.287-288}{\color{Ochre}}}{With 1 subtracted the grinder and quotient are \Stk{163294\\4828291}. With these too the rule of three gives just the number of days elapsed we found before, the same quotient, and the same revolutions and so on.}
\par\needspace{98pt}
\Pr{\AtKey{eG32.289}}{\hyperlink{oG32.289}{\color{Ochre}}}{An example for noon:}
\VerseQe{\AtKey{eG32.290}}{I saw the remainder for revolutions of the Sun as it reached the middle of the sky, lighting up the faces of the quarters with the full force of its rays. It came to 154,790. Whoever has duly learned the teaching of the man from Aśmaka on the grinding must tell us the number of days and the sum of all the revolutions that the Sun has made in that time.}
\Pr{\AtKey{eG32.291-294}\Mk{mG32.291-294}{241}{241}{0}{0}}{\hyperlink{oG32.291-294}{\color{Ochre}}}{\Leaf{149}\RI{Setting out:} \Stk{144\\210389}, with 154,790 for the remainder for revolutions. From this remainder for revolutions, by the earlier calculation, we get the grinder and the quotient: \Stk{3997\\2}. A quarter of the grinder is the number of days elapsed, 999. With 1 subtracted the grinder and the quotient are \Stk{168019\\115}. With these, use the rule of three to find the number of days elapsed as before.}
\par\needspace{98pt}
\Pr{\AtKey{eG32.295-297}}{\hyperlink{oG32.295-297}{\color{Ochre}}}{In the same way, when the time is given in watches, muhūrtas, nāḍikās, or vināḍikās, vary the grinding according to what is called for, using your judgment. Here is an example:}
\VerseQe{\AtKey{eG32.298}}{Here a whirlwind has just swept away the hot-rayed Sun’s revolutions and so on that came out when some nāḍikās were added to the number of days. I saw 70 plus 1 as the remainder for minutes. Tell me the number of days, how far the Sun has gone, and exactly how many nāḍikās there were.}
\Pr{\AtKey{eG32.299-303}}{\hyperlink{oG32.299-303}{\color{Ochre}}}{The remainder for minutes is 71. \RI{Working:} Reduce the Sun’s reduced revolutions and 60 together. A twelfth of 60 is 5. A twelfth of the Sun’s reduced revolutions is 48. Multiply the civil days and the remainder by 5 and set them down.}
\Pr{\AtKey{eG32.304-307}\Mk{mG32.304-307}{242}{242}{0}{0}}{\hyperlink{oG32.304-307}{\color{Ochre}}}{We have \Stk{48 $\times$ 21600\\1051945}, with 71 × 5 for the remainder, and that is \Stk{207360\\210389} and 71. Do the grinding as before and we get 720 for the number of days elapsed and 3 nāḍikās. And the revolutions the Sun has made and so on are \Stk{1\\11\\19\\41}.}
\Pr{\AtKey{eG32.308-309}}{\hyperlink{oG32.308-309}{\color{Ochre}}}{With 1 subtracted, too, the grinder and the quotient are \Stk{59873\\59011}. As before, get the number of days elapsed and the quotient by the rule of three.}
\HeadD{A day count from two remainders}
\Pr{\AtKey{eG32.310-312}\Mk{mG32.310-312}{243}{243}{0}{0}}{\hyperlink{oG32.310-312}{\color{Ochre}}}{\Leaf{150}Now somebody gives you the remainder itself before reduction and asks for the number of days elapsed and how far the planet has gone. Here is how to find that too. Reduce divisor, dividend, and remainder by a single common factor and do the grinding as before. But suppose he sets the problem in such a way that divisor, dividend, and remainder cannot be reduced by a single divisor. Then there is no such number at all, so we cannot find one.}
\Lab{\AtKey{eG32.313}}{Example:}
\VerseQe{\AtKey{eG32.314}}{The Sun’s remainder for revolutions comes to 825 times 100. It came from the revolutions and the civil days just as they were. From it tell me the number of days and the revolutions.}
\Pr{\AtKey{eG32.315-316}}{\hyperlink{oG32.315-316}{\color{Ochre}}}{\RI{Setting out:} \Stk{4320000\\1577917500}, with 82,500 for the remainder. Reduce these numbers by 7,500. Grinding gives the number of days elapsed and the revolutions completed by the Sun: \Stk{199066\\545}.}
\par\needspace{98pt}
\Pr{\AtKey{eG32.317-318}}{\hyperlink{oG32.317-318}{\color{Ochre}}}{Now somebody gives you the remainders for the revolutions of two planets, with different remainders, and asks for a single count of days by the principle of the number for two divisors. Here too, find that number by “Divide the divisor with the greater remainder” and what follows. An example:}
\VerseQe{\AtKey{eG32.319}}{A certain number of days was divided by the days of the Sun and those of Mars. I do not know the two quotients, and I did not notice the two remainders either. They multiplied each of the remainders by the revolutions and divided again, each by its own days. The wind has carried the quotients off. Now the two remainders are still there.}
\VerseQe{\AtKey{eG32.320}}{The Sun’s remainder is said to be 38,472, and Mars’s 77,180,625. Mathematicians, work out separately from these the two counts of days gone by for the Sun and the son of the Earth, then the number that gives both remainders, and tell me each in turn.}
\Pr{\AtKey{eG32.321-324}}{\hyperlink{oG32.321-324}{\color{Ochre}}}{\Leaf{151}\RI{Setting out:} for the Sun 38472, for Mars 77180625. With these two remainders for revolutions, do the grinding for each separately, as before. We get the two counts of days, 8,833 for the Sun and 640,000 for Mars. With these as the two remainders, do the grinding by “Divide the divisor with the greater remainder by the divisor with the smaller remainder.”}
\Pr{\AtKey{eG32.325-329}}{\hyperlink{oG32.325-329}{\color{Ochre}}}{So the setting out is: for the Sun \Stk{8833\\210389}, for Mars \Stk{640000\\131493125}. The difference of the remainders is 631,167. Reduce the divisors and the difference of the remainders by 210,389. \RI{Setting out:} \Stk{1\\625} 3.}
\Pr{\AtKey{eG32.330-333}}{\hyperlink{oG32.330-333}{\color{Ochre}}}{Here the divisor with the smaller remainder is 1. Every number divides out by that, so I will explain it with the numbers reversed. So the setting out is 1. Here we have a unit. What must I multiply this 1 by so that, when I subtract 3, the difference of the remainders, and divide by 625, the division comes out exactly? The number we get is 3.}
\Pr{\AtKey{eG32.334-336}\Mk{mG32.334-336}{244}{245}{0}{0}}{\hyperlink{oG32.334-336}{\color{Ochre}}}{Divide this by 625, still taking the numbers in reverse order. What is left is the grinder, 3. Multiply the divisor with the greater remainder by it and we have 1,875. Multiply this divisor with the greater remainder, 131,493,125, by that and add the greater remainder. We have the number for the two divisors: five, seven, three, nine, four, two, zero, five, five, six, four, two. Set it down in figures too: 246,550,249,375. This is the number for the two divisors.}
\Pr{\AtKey{eG32.337-339}}{\hyperlink{oG32.337-339}{\color{Ochre}}}{When you do the grinding with another divisor and remainder in the same way, the product found for the two divisors becomes the divisor. Do the grinding with the number for the two divisors and the other number, and you get the number for the three divisors. Use your own wits to see how to get numbers with four remainders too.}
\par\needspace{98pt}
\Pr{\AtKey{eG32.340}\Mk{mG32.340}{246}{246}{0}{0}}{\hyperlink{oG32.340}{\color{Ochre}}}{Now an example on counting the days from the orbits:}
\VerseQe{\AtKey{eG32.341}}{We calculated two remainders for the Sun and Moon by counting off their orbits. The Sun’s is said to be 19,350,444,582. The other is 1,269 multiplied by the square of 1,000. Tell me the number that has both remainders, the number of days elapsed in Kali, and the revolutions the two have made.}
\Pr{\AtKey{eG32.342-345}\Mk{mG32.342-345}{247}{247}{0}{0}}{\hyperlink{oG32.342-345}{\color{Ochre}}}{\Leaf{152}\RI{Setting out:} for the Sun \Stk{19350444582\\49797813966}, for the Moon \Stk{1269000000\\3724920000}. The difference of the remainders is 18,081,444,582. These numbers allow us to reduce both the divisors and the remainders. Reduce by 20,694 and set down the results. Divide the Sun’s orbit by 20,694 and we get 2,406,389. For the Moon’s we get 180,000. The difference of the remainders reduced is 873,753.}
\Pr{\AtKey{eG32.350-352}}{\hyperlink{oG32.350-352}{\color{Ochre}}}{With these reduced divisors and the reduced difference of the remainders we get, by the principle of grinding, three, two, seven, three, six, five, six, seven, one, two, in figures too: 2,176,563,723. “Divide by the divisor with the smaller remainder.” Divide this number by 180,000, the divisor with the smaller remainder. We have 3,723 left.}
\Pr{\AtKey{eG32.353-356}}{\hyperlink{oG32.353-356}{\color{Ochre}}}{Multiply the divisor with the greater remainder, 2,406,389, by this remainder and we get seven, four, two, six, eight, nine, eight, five, nine, eight, in figures too: 8,958,986,247. Multiply this number by the factor we reduced by, 20,694, and we get eight, one, four, five, nine, three, one, six, two, seven, nine, three, five, eighteen, in figures too: 185,397,261,395,418. Add the greater remainder to this very number and we have zero, zero, zero, zero, four, eight, eleven, six, six, one, four, five, eighteen, in figures too: 185,416,611,840,000. This is the number for the two divisors.}
\Pr{\AtKey{eG32.357-360}}{\hyperlink{oG32.357-360}{\color{Ochre}}}{Divide this by the orbit of the sky reduced together with the civil days and we get the number of days elapsed. But how do we reduce the orbit of the sky and the civil days? I will tell you. When we find a planet from the orbits, the number of days elapsed is the multiplier of the orbit of the sky. The product of the planet’s own orbit and the civil days is the divisor. So reduce the orbit of the sky and the civil days by 91,500. From the orbit of the sky we get four, four, seven, five, three, three, six, three, one, in figures too: 136,335,744. From the civil days we get five, four, two, seven, one, in figures too: 17,245. Multiply each planet’s own orbit by this quotient from the civil days. These are the divisors for the product of the number of days elapsed and the reduced orbit of the sky.}
\Pr{\AtKey{eG32.361-364}}{\hyperlink{oG32.361-364}{\color{Ochre}}}{The number we wrote down before, the one for the two divisors, is the product of the reduced orbit of the sky and the number of days elapsed. So divide by the two divisors, each by its own, and the quotients are the revolutions the Sun and Moon have made. For the Sun, 3,723, for the Moon, 49,777. The two remainders here are the remainders for their revolutions, just as given, in order. Divide this same number for the two divisors by the reduced orbit of the sky. The quotient, the number of days elapsed, is 136 times the square of 100, in figures too, 1,360,000.}
\HeadD{Working back from the minutes}
\Lab{\AtKey{eG32.365}}{Example:}
\VerseQe{\AtKey{eG32.366}}{We calculated the remainders for minutes, in order, by the procedure called the method of orbits. The Sun’s is 16,550,354,562. The Moon’s is 243,864 times 10,000. From these two tell me exactly the revolutions and so on of both, the number of days, and the number that has both remainders.}
\Pr{\AtKey{eG32.367-368}}{\hyperlink{oG32.367-368}{\color{Ochre}}}{\Leaf{153}\RI{Setting out:} for the Sun \Stk{16550354562\\49797813966}, for the Moon \Stk{2438640000\\3724920000}.}
\Pr{\AtKey{eG32.369-372}\Mk{mG32.369-372}{248}{248}{0}{0}}{\hyperlink{oG32.369-372}{\color{Ochre}}}{Here we cannot do the grinding for both at once. Work back separately, by grinding with the proper divisor of each, to the Sun’s and the Moon’s remainders for revolutions. Then find the number of days elapsed by the procedure “Divide the divisor with the greater remainder by the divisor with the smaller remainder.” Here is how. Reduce the Sun’s remainder and divisor by 6. We get \Stk{2758392427\\8299635661}. Think how to do the grinding with this reduced remainder and divisor. We multiply the remainder for degrees by 60 and divide by this very same reduced divisor to get the Sun’s minutes, with a remainder for minutes left over. We have already written that down.}
\Pr{\AtKey{eG32.373-377}}{\hyperlink{oG32.373-377}{\color{Ochre}}}{So we think it out this way. What must I multiply 60 by so that, when I subtract the remainder for minutes, the reduced divisor will divide the result exactly? This gives us the remainder for degrees, 7,377,318,041. Or else, what must I multiply 60 by so that, when I subtract 1, the divisor reduced by 6 will divide the result exactly? Find the grinder for subtracting 1 too, and use it to find the remainder for degrees and the minutes. With 1 subtracted the grinder and the quotient are \Stk{8161308400\\59}.}
\Pr{\AtKey{eG32.378-381}}{\hyperlink{oG32.378-381}{\color{Ochre}}}{This grinder gives the remainder for degrees written above. Now do the grinding again with that remainder for degrees and 30. What must I multiply 30 by so that, when I subtract the remainder for degrees, the divisor reduced by 6 will divide the result exactly? We get the remainder for signs, and it is 5,502,346,520. Do the grinding with this yet again. What must I multiply 12 by so that, when I subtract the remainder for signs, that same divisor reduced by 6 will divide the result exactly? We get the remainder for revolutions, and it is 3,225,074,097. This came from a reduced divisor and dividend, so multiply it by 6 and we have the remainder for revolutions in the example set out before. We have written it down already.}
\Pr{\AtKey{eG32.386-387}}{\hyperlink{oG32.386-387}{\color{Ochre}}}{With 1 subtracted the grinder and the quotient are \Stk{7607999356\\11}. From the separate quotients find the signs, degrees, and minutes.}
\Pr{\AtKey{eG32.388-391}}{\hyperlink{oG32.388-391}{\color{Ochre}}}{\Leaf{154}Likewise for the Moon. Reduce the remainder and divisor in turn by 108 times 10,000. \RI{Setting out:} \Stk{2258\\3449}. With these two do the grinding step by step as before. With 60 we get the remainder for degrees, and it is 2,222. With 1 subtracted too we get the grinder and the quotient: \Stk{1782\\31}. Do the grinding again with 30, subtracting the remainder for degrees, and we get the remainder for signs. It is 304. With 1 subtracted too we get the grinder and the quotient: \Stk{115\\1}.}
\Pr{\AtKey{eG32.395-397}\Mk{mG32.395-397}{249}{249}{0}{0}}{\hyperlink{oG32.395-397}{\color{Ochre}}}{Do the grinding yet again with 12, subtracting the remainder for signs, and we get the remainder for revolutions, 1,175. With 1 subtracted too we get the grinder and the quotient: \Stk{2012\\7}. Here multiply the very remainder for revolutions we have found by 108 times 10,000. That gives the remainder for revolutions in the example set out before, “The Moon’s is 243,864 times 10,000” and so on. We have written it all down already.}
\Pr{\AtKey{eG32.398}}{\hyperlink{oG32.398}{\color{Ochre}}}{Once we know the Sun’s and Moon’s remainders for revolutions this way, “Divide the divisor with the greater remainder by the divisor with the smaller remainder” gives us, by the earlier procedure, just the revolutions completed and the number of days elapsed that we wrote down before.}
\Pr{\AtKey{eG32.399-400}}{\hyperlink{oG32.399-400}{\color{Ochre}}}{Or else take the remainder for revolutions that we found before by this procedure. Multiply by 21,600 and divide by the divisor for the planet’s own orbit. That leaves the remainder for minutes just as given. So consider this. What must I multiply 21,600 by so that, when I subtract the remainder for minutes given separately for the Sun or the Moon and divide by the divisor stated for its own orbit, the division comes out exactly in each case? Do the grinding in this way and we get separately for the Sun and the Moon the revolutions gone by and their two remainders for revolutions. Those revolutions and the two remainders for revolutions are just as we wrote them down before.}
\par\needspace{98pt}
\Pr{\AtKey{eG32.401-403}}{\hyperlink{oG32.401-403}{\color{Ochre}}}{We work out the grinding for three remainders this way too. Here is an example:}
\VerseQe{\AtKey{eG32.404}}{The hot-rayed Sun’s remainder for revolutions is given as 330,463,534,120,230, and the Moon’s as 25,707,922,430,400. Now we come to Jupiter’s remainder.}
\VerseQe{\AtKey{eG32.405}\Mk{mG32.405}{250}{250}{0}{0}}{\Leaf{155}We find it to be 3,\NumBreak{}691,\NumBreak{}566,\NumBreak{}987,\NumBreak{}755,\NumBreak{}400. These are by the account of the orbits. From their values tell me by rule the number that has all three remainders, the number of days elapsed, and the revolutions, if you have grasped the many ways of grinding by the procedure taught by the man from Aśmaka.}
\Pr{\AtKey{eG32.406-409}\Mk{mG32.406-409}{251}{251}{0}{0}}{\hyperlink{oG32.406-409}{\color{Ochre}}}{\RI{Setting out:} for the Sun \Stk{330463534120230\\472332265467510}, for the Moon \Stk{25707922430400\\35330866200000}, for Jupiter \Stk{3691566987755400\\5602254071175000}.}
\Pr{\AtKey{eG32.410-412}}{\hyperlink{oG32.410-412}{\color{Ochre}}}{The difference between these two remainders, the Sun’s and the Moon’s, is zero, three, eight, nine, eight, six, eleven, six, five, five, seven, four, zero, three, in figures too: 304,755,611,689,830. Reduce the divisors and remainders by zero, nine, five, two, eight, two, six, nine, one, in figures too: 196,282,590. By this reduction we have for the Sun nine, eight, three, six, zero, four, two, in figures too: 2,406,389; and for the Moon zero, zero, zero, zero, eight, one, in figures too: 180,000. The reduced difference of the remainders is 1,552,637.}
\Pr{\AtKey{eG32.413-415}}{\hyperlink{oG32.413-415}{\color{Ochre}}}{With these two reduced divisors and the reduced difference of the remainders we get the grinder, seven, six, seven, three, six, six, seven, six, eight, three, in figures too: 3,867,663,767. Divide this by the reduced divisor with the smaller remainder and there is 3,767 left. Multiply this by the reduced divisor with the greater remainder, multiply again by the factor we reduced by, 196,282,590, and add the greater remainder. We have the number for the two divisors: zero, zero, four, zero, three, two, zero, five, five, seven, zero, one, six, zero, six, nine, seven, seven, one, in figures too: 1,\NumBreak{}779,\NumBreak{}606,\NumBreak{}107,\NumBreak{}550,\NumBreak{}230,\NumBreak{}400.}
\Pr{\AtKey{eG32.416-418}\Mk{mG32.416-418}{252}{252}{0}{0}}{\hyperlink{oG32.416-418}{\color{Ochre}}}{When we do the grinding with this number for the two divisors and with the third divisor and its remainder, the product of the two divisors we have finished with becomes the divisor: two, six, one, seven, five, two, six, seven, four, five, seven, one, three, seven, zero, eight, zero, nine, seven, eight, six, sixteen. Set it down in figures too: 16,\NumBreak{}687,\NumBreak{}908,\NumBreak{}073,\NumBreak{}175,\NumBreak{}476,\NumBreak{}257,\NumBreak{}162. Here divide the divisor with the greater remainder by the third divisor we set down. That leaves 0. That very 0 is the grinder, so the number for the two divisors, the one we worked out before, is the number with three remainders. We have written it down already.}
\Pr{\AtKey{eG32.419-420}}{\hyperlink{oG32.419-420}{\color{Ochre}}}{\Leaf{156}Divide this by the very number of yojanas that comes from the orbit of the sky, 1,293,144,531,840. The quotient is the number of days elapsed, 1,376,185.}
\Pr{\AtKey{eG32.421}}{\hyperlink{oG32.421}{\color{Ochre}}}{Think the method of grinding through this way and there is no measuring it, any more than there is measuring what it takes to swim across the waters of the great ocean. So I will stop here.}
\HeadD{Planetary grinders and their quotients}
\par\needspace{98pt}
\Pr{\AtKey{eG32.422-423}\Mk{mG32.422-423}{253}{253}{0}{0}}{\hyperlink{oG32.422-423}{\color{Ochre}}}{I will put these grinders for the planets into verses too. Here they are:}
\VerseQe{\AtKey{eG32.424}\Mk{mG32.424}{254}{254}{0}{0}}{I bow to Śambhu, whose body is the Sun and the rest, whose light is that of 10,000 suns, who brings the world into being and draws it back.}
\VerseQe{\AtKey{eG32.425}\Mk{mG32.425}{255}{255}{0}{0}}{For the pleasure of those who know the subject, I give here the grinder and the quotient in pairs in order, beginning with the revolutions.}
\VerseQe{\AtKey{eG32.426}\Mk{mG32.426}{256}{256}{0}{0}}{For revolutions of the hot-rayed Sun the grinder is 94,602 and its quotient 259. For signs the grinder is 113,078, and the quotient comes to 3,715.}
\VerseQe{\AtKey{eG32.427}}{For degrees the grinder is 59,873 and the quotient given here is 59,011. For minutes it is 81,647, with 4,828,291 below it.}
\VerseQe{\AtKey{eG32.428}}{\Leaf{157}For seconds the multiplier comes out to exactly 60,971, and the quotient here is 216,335,491. Next come its thirds.}
\VerseQe{\AtKey{eG32.429}}{Here they take 144,782 for the multiplier, with 30,822,671,491 below.}
\VerseQe{\AtKey{eG32.430}}{Know that for fourths the multiplier comes to 9,426, and here the quotient is 120,402,191,491.}
\VerseQe{\AtKey{eG32.431}\Mk{mG32.431}{257}{257}{0}{0}}{For the Sun they give just one divisor, 7,500, for all the measures from revolutions through fourths.}
\VerseQe{\AtKey{eG32.432}}{Grinding with the revolutions of the cool-rayed Moon gives 776,837. The quotient comes to 28,433.}
\VerseQe{\AtKey{eG32.433}}{For signs too the multiplier is 2,040,726. Here they give the quotient as 896,311.}
\VerseQe{\AtKey{eG32.434}}{340,121 is what they call the multiplier for the remainder for degrees. The quotient is 4,481,555.}
\VerseQe{\AtKey{eG32.435}}{\Leaf{158}For minutes they give 21,158 after working it out. The calculation here gives 16,727,119.}
\VerseQe{\AtKey{eG32.436}}{For seconds of the cool-rayed Moon we have 16,134. They give 765,314,315 for the other number.}
\VerseQe{\AtKey{eG32.437}\Mk{mG32.437}{258}{258}{0}{0}}{For thirds they specify 6,518 as the value of the multiplier. The other number is 18,550,831,927.}
\VerseQe{\AtKey{eG32.438}}{For what comes after thirds too, the numbers they give in order are 2,293 and 391,565,427,511.}
\VerseQe{\AtKey{eG32.439}\Mk{mG32.439}{259}{259}{0}{0}}{For the cool-rayed Moon, beginning with degrees, the successive factors are 5, then 5 again, at each step. Form the divisors in order from 732.}
\VerseQe{\AtKey{eG32.440}}{For the Moon’s apogee, in revolutions of the circle of the stars, the multiplier here comes to 718,667,879 and the quotient to 222,361.}
\VerseQe{\AtKey{eG32.441}}{\Leaf{159}The multiplier comes to 61,202,254 and the quotient to 227,237 when we work it out here in signs.}
\VerseQe{\AtKey{eG32.442}}{They give 18,966,584 for the next number. Working in degrees, we get 2,112,623 for the quotient.}
\VerseQe{\AtKey{eG32.443}}{For minutes the multiplier here is 5,087,032. They give the quotient here as 33,997,627.}
\VerseQe{\AtKey{eG32.444}}{For seconds the value of the multiplier is 73,271. Those who know the subject take 29,381,063 for the quotient.}
\VerseQe{\AtKey{eG32.445}}{For thirds the number here comes to 93,768, and the quotient is 2,256,011,395.}
\VerseQe{\AtKey{eG32.446}}{For fourths the number next in order comes to 169,874 and the quotient is 245,225,031,811.}
\VerseQe{\AtKey{eG32.447}\Mk{mG32.447}{260}{260}{0}{0}}{\Leaf{160}From signs on, in order [\ldots{}]. Take 12, and then 5 each time, 5 at each step as far as thirds.}
\VerseQe{\AtKey{eG32.448}}{For revolutions of the node they give the multiplier as 625,606,177 and the quotient as exactly 92,072.}
\VerseQe{\AtKey{eG32.449}}{Those who know the subject give 115,563,401. The quotient here, when we come to signs, is 204,093.}
\VerseQe{\AtKey{eG32.450}}{The multiplier is 23,643,671. Next they give 1,252,691 for the quotient when we count in degrees.}
\VerseQe{\AtKey{eG32.451}}{They give 4,161,858 for the value of the multiplier for minutes and put the quotient at 13,230,235.}
\VerseQe{\AtKey{eG32.452}}{The rule for the multiplier for seconds gives 872,794. Here the quotient in turn comes to 166,472,807.}
\VerseQe{\AtKey{eG32.453}}{\Leaf{161}The multiplier here for thirds is 37,668, and the quotient comes to 431,077,507.}
\VerseQe{\AtKey{eG32.454}}{For fourths they give 168,939 as the number to multiply by, and 116,001,597,571 for the quotient.}
\VerseQe{\AtKey{eG32.455}}{For revolutions the divisor is 2, and for signs they give 12. For all the quantities from degrees on, those who know give 5.}
\VerseQe{\AtKey{eG32.456}}{For the revolutions of Mars through the stars the multiplier comes to 16,101,213. Here the quotient is given in turn as 23,437.}
\VerseQe{\AtKey{eG32.457}}{The value of the multiplier here is 34,215,049. In the calculation by signs, they put the quotient at 597,643.}
\VerseQe{\AtKey{eG32.458}}{Counting in degrees, they give 1,319,404 for the number to multiply by. Here they put the value of the quotient at 691,391.}
\VerseQe{\AtKey{eG32.459}\Mk{mG32.459}{261}{261}{0}{0}}{\Leaf{162}Those who know multipliers give 1,863,192 for the multiplier for minutes. Here we find the quotient comes to 58,580,731.}
\VerseQe{\AtKey{eG32.460}}{For seconds the multiplier is known to be 155,266. They say the quotient comes to 292,903,655.}
\VerseQe{\AtKey{eG32.461}}{Counting in thirds in our turn, we have 188,263 for the number to multiply by, and 21,309,077,635 for the quotient.}
\VerseQe{\AtKey{eG32.462}}{For fourths the multiplier amounts to 48,722 and the quotient to 330,884,203,651.}
\VerseQe{\AtKey{eG32.463}}{They give 12 for the divisor for both revolutions and signs. For the others beginning with degrees, 5 each time, 5 at every step. That is the practice.}
\HeadD{From Mercury to Saturn}
\VerseQe{\AtKey{eG32.464}\Mk{mG32.464}{262}{262}{0}{0}}{\Leaf{163}For the revolutions of the Moon’s son through the stars the number to multiply by is 23,587,276 and the quotient in turn is 268,129.}
\VerseQe{\AtKey{eG32.465}}{Going on to signs the multiplier comes to 5,896,819, and by the rule the quotient amounts to 804,387.}
\VerseQe{\AtKey{eG32.466}}{For degrees they give 1,859,424 as the multiplier. Here the quotient comes to 7,609,339.}
\VerseQe{\AtKey{eG32.467}}{For minutes they give the multiplier they found as 154,952. The mathematicians put the quotient at 38,046,695.}
\VerseQe{\AtKey{eG32.468}}{The number called the multiplier for seconds comes to 153,172. By the rule we get 2,256,578,179 for the quotient.}
\VerseQe{\AtKey{eG32.469}\Mk{mG32.469}{263}{263}{0}{0}}{\Leaf{164}Here they give the multiplier for thirds as 184,890 and the quotient comes to 163,431,465,091.}
\VerseQe{\AtKey{eG32.470}}{For fourths the multiplier is 108,276. Now the quotient is 5,742,562,165,891.}
\VerseQe{\AtKey{eG32.471}\Mk{mG32.471}{264}{264}{0}{0}}{For revolutions and signs the divisors are 20 and 60 respectively. For degrees and so on the wise give 5 at each step.}
\VerseQe{\AtKey{eG32.472}}{For Jupiter in revolutions the multiplier comes to 76,053,038 and the quotient to 17,555.}
\VerseQe{\AtKey{eG32.473}}{28,253,274 is the multiplier found by the procedure for signs. The calculation here gives the quotient as 78,259.}
\VerseQe{\AtKey{eG32.474}}{The number called the multiplier that we get for degrees is 4,708,879. Those who know the subject put the quotient at 391,295.}
\VerseQe{\AtKey{eG32.475}}{For minutes those who know the subject take 830,717 for the number to multiply by. The quotient for minutes, worked out, is given as 4,141,819.}
\VerseQe{\AtKey{eG32.476}}{\Leaf{165}For seconds the multiplier comes to 682,861. They give the quotient here as 204,277,991.}
\VerseQe{\AtKey{eG32.477}}{Here the multiplier for thirds comes to 179,632 and they give the quotient as 3,224,216,707.}
\VerseQe{\AtKey{eG32.478}}{For fourths the multiplier comes to 185,331. Here the quotient is 199,590,487,171.}
\VerseQe{\AtKey{eG32.479}}{They give 12 for the divisor of both revolutions and signs. For the quantities in degrees, minutes, and so on, they say the divisor is just 5.}
\VerseQe{\AtKey{eG32.480}}{For the revolutions of the fast apogee of Venus the multiplier is 70,046,049. Counting in order by the rule for the numbers, they give the quotient as 311,734.}
\VerseQe{\AtKey{eG32.481}}{They specify 38,710,452 for the multiplier for signs. The quotient comes to 2,067,331.}
\VerseQe{\AtKey{eG32.482}}{\Leaf{166}The number to multiply by for degrees comes to 6,451,742. Here the quotient then amounts to 10,336,655.}
\VerseQe{\AtKey{eG32.483}}{For minutes the multiplier comes to 1,414,266 and the quotient here to 135,951,931.}
\VerseQe{\AtKey{eG32.484}}{They say the number called the multiplier for seconds comes to 643,828. The quotient here comes to 3,713,431,271.}
\VerseQe{\AtKey{eG32.485}}{Next in the count the number to multiply by for thirds is 123,782, and the quotient here comes to 42,836,529,283.}
\VerseQe{\AtKey{eG32.486}}{For fourths the multiplier comes to 9,076, and the quotient is 188,452,766,851.}
\VerseQe{\AtKey{eG32.487}\Mk{mG32.487}{265}{265}{0}{0}}{They give 12 as the divisor for revolutions together with signs. For the teacher of the enemies of Indra take just 5 each time, 5 at each step from degrees on.}
\VerseQe{\AtKey{eG32.488}\Mk{mG32.488}{266}{266}{0}{0}}{\Leaf{167}For the revolutions of the son of the hot-rayed Sun those who know the subject put the multiplier at 113,065,211 and the quotient at 10,502.}
\VerseQe{\AtKey{eG32.489}\Mk{mG32.489}{267}{267}{0}{0}}{Here the multiplier is 61,139,584. The number they give for the quotient by signs is 68,147.}
\VerseQe{\AtKey{eG32.490}}{The number called the multiplier comes to 18,956,139. Through degrees we get 633,863 for the quotient.}
\VerseQe{\AtKey{eG32.491}}{We find the multiplier comes to 264,747. When we work it out for minutes here the quotient comes to 531,163.}
\VerseQe{\AtKey{eG32.492}}{The multiplier for seconds is 811,021 and the quotient here is set at 97,629,287.}
\VerseQe{\AtKey{eG32.493}}{\Leaf{168}They give the number to multiply by for thirds as 190,312 and the quotient as 1,374,565,507.}
\VerseQe{\AtKey{eG32.494}}{For fourths the multiplier is 185,509. Then the quotient is 80,392,494,211.}
\VerseQe{\AtKey{eG32.495}\Mk{mG32.495}{268}{268}{0}{0}}{The divisor for revolutions is 4, and for signs just 12. For Saturn, from degrees on, the divisor is given plainly as 5 at each step.}
\HeadD{The Moon’s anomaly and the calendar}
\VerseQe{\AtKey{eG32.496}\Mk{mG32.496}{269}{269}{0}{0}}{For revolutions of the cool-rayed Moon’s anomaly the number to multiply by comes to 341,213,953 and the quotient to 12,383,193.}
\VerseQe{\AtKey{eG32.497}}{For its signs the multiplier comes to 78,227,703. The mathematicians give the quotient as 34,068,082.}
\VerseQe{\AtKey{eG32.498}}{For degrees the multiplier comes to 26,187,263. They put the quotient at 342,135,761.}
\VerseQe{\AtKey{eG32.499}}{\Leaf{169}For minutes the multiplier here is 4,373,824, and the quotient comes to 3,428,632,315.}
\VerseQe{\AtKey{eG32.500}}{For seconds the multiplier comes to 13,837. The quotient here comes to 650,807,879.}
\VerseQe{\AtKey{eG32.501}}{For thirds we find the multiplier comes to 123,880 and the quotient is 349,593,467,011.}
\VerseQe{\AtKey{eG32.502}}{For fourths the multiplier is 142,324. Here the quotient is 24,098,582,789,251.}
\VerseQe{\AtKey{eG32.503}}{Know that the divisor, the factor for reduction, is 12 for signs. For degrees and so on in turn, those who know have found the divisors to be 5 at each step.}
\VerseQe{\AtKey{eG32.504}\Mk{mG32.504}{270}{270}{0}{0}}{For the extra months the multiplier comes to 672,509. The quotient in turn is 20,670.}
\VerseQe{\AtKey{eG32.505}\Mk{mG32.505}{271}{271}{0}{0}}{\Leaf{170}For the omitted lunar days the multiplier is 6,247,031, and they give the quotient as 97,749.}
\VerseQe{\AtKey{eG32.506}\Mk{mG32.506}{272}{272}{0}{0}}{For the declination the multiplier in turn is 347. We find the quotient in turn to be 141.}
\VerseQe{\AtKey{eG32.507}\Mk{mG32.507}{273}{273}{0}{0}}{With the intercalary months in a cycle we always find 18,900,317 for the number to multiply by here in revolutions, and 19,085 for the quotient.}
\VerseQe{\AtKey{eG32.508}}{The multiplier comes to 122,110,391. Here the quotient we get for signs comes to 1,479,643.}
\VerseQe{\AtKey{eG32.509}}{The multiplier comes to 24,734,836 and the quotient found in turn by the calculation for degrees is 8,991,551.}
\VerseQe{\AtKey{eG32.510}}{For minutes we find the multiplier comes to 3,814,478. They give the quotient as 83,197,819.}
\VerseQe{\AtKey{eG32.511}}{\Leaf{171}For seconds the multiplier works out to 142,549. They give the quotient as 186,548,711.}
\VerseQe{\AtKey{eG32.512}}{And for thirds too the value of the multiplier is 134,606, and the quotient is 10,569,239,683.}
\VerseQe{\AtKey{eG32.513}}{For fourths they put the multiplier at 93,412. Here the quotient comes to 440,081,638,531.}
\VerseQe{\AtKey{eG32.514}}{The factor for reducing both revolutions and signs is just 12. For the rest the divisor in this reduction is 5 each time, just 5 at every step.}
\Colo{\AtKey{eG32.515}}{Here ends the chapter on mathematics in Bhāskara’s work, the Commentary on Āryabhaṭa’s Treatise.}
\HeadB{kala}{The Reckoning of Time}{The Reckoning of Time}{The third chapter of the \emph{Āryabhaṭīya}}{कालक्रियापादः}{}
\HeadC{s44}{The parts of time}{Verse 1}{The parts of time}{}{}
\VerseQe{\AtKey{eK01.1}\Mk{mK01.1}{274}{274}{0}{0}}{\Leaf{172}I bow to Śiva beyond all measure, that the three worlds may endure. Of his own accord, compassion in person, he took eight forms for the good of all the world, the Sun, Moon, space, fire, wind, water, Earth, and the man prepared for the offering.}
\Pr{\AtKey{eK01.2-5}\Mk{mK01.2-5}{275}{275}{0}{0}}{\hyperlink{oK01.2-5}{\color{Ochre}}}{Now, after mathematics, we come to the reckoning of time, \emph{kālakriyā}. What is \emph{kāla}, time, then, and what is \emph{kriyā}, activity? Some say, “Time is something over and above activity.” Others say, “Activity itself is time.” Let time be something over and above activity, or let it be activity. What does it matter?}
\Pr{\AtKey{eK01.6-8}}{\hyperlink{oK01.6-8}{\color{Ochre}}}{For us, when the Sun and Moon are farthest apart, that is half a month. When they come together, that is a month. Twelve such months are a year, and so on. That is time. \emph{Kriyā} means doing something. \emph{Kālasya kriyā}, the activity of time, gives \emph{kālakriyā}, “the reckoning of time.” That is, an activity by which to tell the time. And that activity is motion. He will show how we know time by that activity. Here is how:}
\VerseAr{\AtKey{eK01.15}}{वर्षं द्वादशमासास्त्रिंशद्दिवसो भवेत् स मासस्तु\Dn{}\\\relax षष्टिर्नाड्यो दिवसः षष्टिश्च विनाडिका नाडी\DDn\,१\DDn{}}{varṣaṃ dvādaśamāsās triṃśaddivaso bhavet sa māsas tu\\\relax ṣaṣṭir nāḍyo divasaḥ ṣaṣṭiś ca vināḍikā nāḍī}{A year has 12 months. A month has 30 days, a day has 60 nāḍikās, and a nāḍikā has 60 vināḍikās.}
\Pr{\AtKey{eK01.16-20}}{\hyperlink{oK01.16-20}{\color{Ochre}}}{\emph{Varṣam}, \emph{abdaḥ}, \emph{samāḥ}, and \emph{saṃvatsaraḥ} are all words for “year.” The word \emph{varṣa} here is neuter and means a year. That year measures 12 months. 2 and 10 make 12. The months are the branches of the year. \Leaf{173}“A month has 30 days.” “Thirty” is a number. \emph{Divasāḥ}, \emph{dināni}, and \emph{ahāni} all mean “days.” \emph{Bhavet} means \emph{syāt}, “would be.” The month he spoke of would be one of 30 days. That is what it means. “A day has 60 nāḍikās.” A single day measures 60 nāḍikās. Nāḍikās are ghaṭikās. “And a nāḍikā has 60 vināḍikās.” That nāḍikā measures 60 vināḍikās. Vināḍikās are vighaṭikās.}
\Pr{\AtKey{eK01.32-34}}{\hyperlink{oK01.32-34}{\color{Ochre}}}{Here somebody objects. Why start in on “A year has 12 months” and so on? Everybody knows that. In every case we ought to accept this principle, to go by what people know and what is known from the Veda. People know that a year has 12 months and so on even without a definition. They go by that when they pay hired hands their wages for the time they have worked.}
\Pr{\AtKey{eK01.35-37}}{\hyperlink{oK01.35-37}{\color{Ochre}}}{If we are to state even what everybody knows, we shall have a great deal to say here. At “A yojana is 8,000 men high” and “A man is 96 fingerbreadths high, or 4 cubits,” we shall have to give the sizes of a barleycorn, a mustard seed, a louse, a nit, the tip of a hair, a speck of dust raised by a cart, a mote in the air, and the coarser and finer ultimate particles. And in the rule of three we shall have to lay down the conventions in use in one country after another.}
\Pr{\AtKey{eK01.38-39}}{\hyperlink{oK01.38-39}{\color{Ochre}}}{But even if we accept what everybody knows, surely, at “The grouped letters go in the square places,” we must still say what the grouped and ungrouped letters and the vowels are. Why? Because people in general do not know that.}
\Pr{\AtKey{eK01.40}}{\hyperlink{oK01.40}{\color{Ochre}}}{In that case it serves no purpose to explain the grouped and ungrouped letters and the vowels in grammar.}
\Pr{\AtKey{eK01.41-43}}{\hyperlink{oK01.41-43}{\color{Ochre}}}{There is nothing wrong with that. We have said whom we mean by “people.” They are the earlier teachers who wrote on the sciences that belong to our subject. When it comes to explaining the grouped and ungrouped letters and the vowels in “The grouped letters go in the square places,” grammar is a science that belongs to our subject.}
\Pr{\AtKey{eK01.44}}{\hyperlink{oK01.44}{\color{Ochre}}}{Then at “A vināḍikā is 60 heavy syllables” we shall have to define heavy syllables. Leave out the passage beginning “A year has 12 months,” and all this will follow from what people know. So let him give us no instruction on it at all.}
\Pr{\AtKey{eK01.47-49}}{\hyperlink{oK01.47-49}{\color{Ochre}}}{There is nothing wrong with that. If he left out this definition, these divisions would belong to the civil measure alone and would not apply to the solar, lunar, or sidereal measures. For the civil measure alone is familiar to people. They do not know the solar, lunar, or sidereal measures. He has to give the rule so that the very same definition will hold for all the measures.}
\Pr{\AtKey{eK01.50-51}}{\hyperlink{oK01.50-51}{\color{Ochre}}}{\Leaf{174}Otherwise, at “the lunar months beyond the solar months” we could not get 12 as the multiplier of the Sun’s revolutions, and at “the lunar days less the civil days are to be known as the omitted lunar days” we could not get 30 as the number that turns lunar months into lunar days. Even in “a day has 60 nāḍikās,” the 60 nāḍikās are fixed so as to agree with the science of the horoscope. Otherwise we could divide up a day any way we liked.}
\par\needspace{98pt}
\Pr{\AtKey{eK01.52}}{\hyperlink{oK01.52}{\color{Ochre}}}{But if we divided it any way we liked, where would we go against the science of the horoscope? Here is the answer:}
\VerseQe{\AtKey{eK01.53}}{The first and last signs take two muhūrtas apiece to rise. That is the fixed time laid down for each.}
\HeadC{s45}{Sixty heavy syllables, six breaths}{Verse 2}{Sixty heavy syllables, six breaths}{}{}
\Pr{\AtKey{eK02.1-3}}{\hyperlink{oK02.1-3}{\color{Ochre}}}{Here a muhūrta is explained as two nāḍikās. And a nāḍikā is a 60th of a day. Divide the day up differently and that statement would mean something different.}
\Pr{\AtKey{eK02.4}\Mk{mK02.4}{276}{276}{0}{0}}{\hyperlink{oK02.4}{\color{Ochre}}}{How do we get a 60th of a day? On this point some say, “Take a bowl of any one of three metals, gold, silver, or copper, in the shape of half a sphere, holding 60 palas of water. Whether it fills or drains, that is a ghaṭikā.” There is no such hard and fast rule. The time it takes 60 palas of water to run out or fill the bowl is the time of a nāḍikā.}
\Pr{\AtKey{eK02.7-8}}{\hyperlink{oK02.7-8}{\color{Ochre}}}{But those who know say that is not how to do it. How then? For a rough measure, take a 60th of the water that runs out in a day and a night as the measure of a ghaṭikā. For an exact one, set up a gnomon of the prescribed shape on level ground. Mark its shadow at the ghaṭikā and so find the length of a ghaṭikā. Adjust the opening of the water clock by reasoning from the time the shadow gives.}
\VerseAr{\AtKey{eK02.9}}{गुर्वक्षराणि षष्टिर्विनाडिकार्क्षी षडेव वा प्राणाः\Dn{}\\\relax एवं कालविभागः क्षेत्रविभागस्तथा भगणात्\DDn\,२\DDn{}}{gurvakṣarāṇi ṣaṣṭir vināḍikārkṣī ṣaḍ eva vā prāṇāḥ\\\relax evaṃ kālavibhāgaḥ kṣetravibhāgas tathā bhagaṇāt}{A vināḍikā of the stars is 60 heavy syllables, or 6 breaths. So time is divided, and so is space, from the revolution on.}
\Pr{\AtKey{eK02.10-12}}{\hyperlink{oK02.10-12}{\color{Ochre}}}{“A vināḍikā of the stars is 60 heavy syllables.” They are heavy, \emph{gurūṇi}, and they are syllables, \emph{akṣarāṇi}, hence \emph{gurvakṣarāṇi}, “heavy syllables.” Together, 60 make a vināḍikā of the stars. The time it takes to recite 60 heavy syllables is what we call a vināḍikā. “A vināḍikā is 60 heavy syllables” would make a vināḍikā take the same time in all the measures, solar, civil, sidereal, and lunar. To make clear just where this holds, he says “of the stars.” Which vināḍikā is 60 heavy syllables? The one of the stars alone.}
\Pr{\AtKey{eK02.15-18}}{\hyperlink{oK02.15-18}{\color{Ochre}}}{\emph{Ṛkṣāṇi} are \emph{nakṣatrāṇi}, “stars.” The word “stars” here gives us the sidereal measure. A time belonging to the stars, \emph{ṛkṣāṇām}, is \emph{ārkṣaḥ}, “of the stars.” And since that time takes the feminine gender when we call it a \emph{vināḍikā}, he puts it in the feminine, \emph{vināḍikā}.}
\Pr{\AtKey{eK02.19-22}\Mk{mK02.19-22}{277}{279}{0}{0}}{\hyperlink{oK02.19-22}{\color{Ochre}}}{\Leaf{175}“Or 6 breaths.” Breaths are exhalations. That is the measure of a vināḍikā of the stars. And what we measure by the stars is the time it takes the circle of the stars to turn. For he says, “In one breath the circle of the stars moves one minute.” In the time of an exhalation the circle of the stars moves one minute. By \emph{bhacakra} he means \emph{ṛkṣacakra}, the circle of the stars. Here then a vināḍikā of the stars is equal to 6 breaths. 10 vināḍikās of the stars make 1 degree. So there are as many breaths for the circle of the lights as there are minutes, and we can use breaths to work out Sines and the like. Otherwise how could we get a Sine from breaths when he says “22 and 7, the Sines in minutes”?}
\Pr{\AtKey{eK02.27-29}}{\hyperlink{oK02.27-29}{\color{Ochre}}}{Besides, if he simply said “or 6 breaths are a vināḍikā” without qualification, a vināḍikā would take the same time in every measure. In the measures that are left, a vināḍikā is simply a 60th of a nāḍikā. He gives no measure for the parts of that vināḍikā, since we have no use for it.}
\Pr{\AtKey{eK02.30-33}}{\hyperlink{oK02.30-33}{\color{Ochre}}}{With the heavy syllables, take the middle rate of recitation. At “60 heavy syllables” he ought to say that 60 heavy syllables at the middle rate take the time of a vināḍikā. Otherwise all three rates would apply equally. For instance, at the quick rate it takes little time to recite 60 heavy syllables, at the slow rate a long time. At the middle rate it takes neither a short time nor a long one.}
\Pr{\AtKey{eK02.34}}{\hyperlink{oK02.34}{\color{Ochre}}}{Then he has to specify the middle rate.}
\Pr{\AtKey{eK02.35-36}\Mk{mK02.35-36}{280}{280}{0}{0}}{\hyperlink{oK02.35-36}{\color{Ochre}}}{How do we know what he means if he does not say it? From what people know. In everyday life, when there are no particular instructions for a job, people take the middle course. Here too. “My love, at the end of the fortnight do not sleep in an open place. At night cruel Rāhu, thin with hunger, might take your lovely round face for the full Moon and devour it. So make your bed in the dark, inside the house, in a secluded spot.” These 60 heavy syllables take one vināḍikā. “Or 6 breaths.” Breaths are exhalations. Six of these again give the time of that very vināḍikā of the stars.}
\Pr{\AtKey{eK02.42-45}}{\hyperlink{oK02.42-45}{\color{Ochre}}}{Here too we take the breaths of a yogi who is at ease, rested, and free from illness. Here again, a man at ease takes no long time to breathe out. The same holds for a man who is rested. And thanks to the breath called Vyāna, a yogi takes no long time to breathe out.}
\Pr{\AtKey{eK02.46-47}}{\hyperlink{oK02.46-47}{\color{Ochre}}}{Why does he leave out such divisions of time as the truṭi and the parts of a truṭi? He thinks people have no dealings in those units. And he takes up divisions of time so that people can use them.}
\Pr{\AtKey{eK02.48-49}}{\hyperlink{oK02.48-49}{\color{Ochre}}}{“So time is divided.” Years, months, days, ghaṭikās, and breaths are how time is divided.}
\Pr{\AtKey{eK02.50-53}}{\hyperlink{oK02.50-53}{\color{Ochre}}}{\Leaf{176}Why does he say this, “So time is divided”? Surely he has already given the division of time. “So time is divided” simply takes up what he has given. Even if he left it out, we could tell that time is divided by the measures he has set out.}
\Pr{\AtKey{eK02.54-56}\Mk{mK02.54-56}{281}{281}{0}{0}}{\hyperlink{oK02.54-56}{\color{Ochre}}}{There is nothing wrong with that. “So time is divided” means that time is divided in ways like this. Take “so” to mean “in ways like this,” and it covers other divisions of time too. For instance, five years are a cycle, 12 months a year, two months a season. The seasons are called spring, summer, the rains, fall, early winter, and late winter. Three seasons are half a year. Half a month is a fortnight, bright or dark. A quarter of a day or of a night is a watch, two nāḍikās a muhūrta, and so on.}
\Pr{\AtKey{eK02.58-61}}{\hyperlink{oK02.58-61}{\color{Ochre}}}{“And so is space, from the revolution on.” “Space” is the sphere of the stars. It is that space that we divide. “So” means in just the same way. As we divide time, so we divide space, beginning with the revolution. He told us how to divide time beginning with the year. With space we begin with the revolution. Here is how it goes. Twelve signs make a revolution, 30 degrees a sign, 60 minutes a degree, 60 seconds a minute, and 60 thirds a second. Here is the list:}
\VerseQe{\AtKey{eK02.66}\Mk{mK02.66}{282}{282}{0}{0}}{Revolution, sign, degree, minute, second, and third. These names for the divisions of space match the divisions of time.}
\HeadC{s46}{Meetings and vyat\81\053p\81\001tas}{Verse 3}{Meetings and vyatīpātas}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eK03.1}}{\hyperlink{oK03.1}{\color{Ochre}}}{To show how to find the meetings of two planets, he gives the first half of the āryā verse:}
\VerseAr{\AtKey{eK03.2}}{भगणा द्वयोर्द्वयोर्ये विशेषशेषा युगे द्वियोगास्ते\Dn{}}{bhagaṇā dvayor dvayor ye viśeṣaśeṣā yuge dviyogās te}{For any two of them, the difference between their revolutions is the number of times they meet in a cycle.}
\Pr{\AtKey{eK03.3-5}}{\hyperlink{oK03.3-5}{\color{Ochre}}}{He has already given the planets’ “revolutions” in the gītikā verses. He repeats \emph{dvayoḥ}, “of two,” to take them pair by pair and rule out groups of three or more. “The difference” is the number of revolutions left when we take the difference between the revolutions of each pair of planets. That is how many times the two met or will meet in a cycle.}
\Pr{\AtKey{eK03.6-9}\Mk{mK03.6-9}{283}{283}{0}{0}}{\hyperlink{oK03.6-9}{\color{Ochre}}}{\Leaf{177}How can we tell that the number of meetings of any two is precisely the difference between their revolutions? Why couldn’t it be the product or the sum? I will tell you. Picture two horses going around on a circular track. One has a course of 60 bow lengths, the other of 30. Each goes at a pace of five staffs. In the time it takes one to go a quarter of the way around the big circle, the other goes halfway around the little one. While one goes halfway around the big circle, the other goes all the way around the little one. So in the time it takes one to go around the big circle once, the other goes around the little circle twice, and in that time the two meet once. Apply this to the planets too. That works if the planets go equally fast.}
\Pr{\AtKey{eK03.15}\Mk{mK03.15}{284}{284}{0}{0}}{\hyperlink{oK03.15}{\color{Ochre}}}{He will show that the planets go equally fast.}
\Pr{\AtKey{eK03.16}}{\hyperlink{oK03.16}{\color{Ochre}}}{An example. How often do Jupiter and Mars meet in a cycle?}
\Pr{\AtKey{eK03.17-18}}{\hyperlink{oK03.17-18}{\color{Ochre}}}{We get 1,932,600 meetings. Do the same for all the others.}
\Pr{\AtKey{eK03.19-22}}{\hyperlink{oK03.19-22}{\color{Ochre}}}{Now what use can we make of these meetings of two planets? Here is one. If the number of days in the cycle of the four ages gives us the meetings of any two planets we choose, how many does the number of days elapsed in Kali give us? The quotient is the number of meetings already past. Take the remainder for the part gone by or work out from it the part still to go. Divide by the number of meetings in a cycle. The quotient gives the days gone by or still to go. That is one use.}
\Pr{\AtKey{eK03.23-24}}{\hyperlink{oK03.23-24}{\color{Ochre}}}{If the number of days in the cycle of the four ages gives us the meetings of any two planets we choose, how many does the number of days elapsed in Kali give us? The quotient is the number of meetings already past. Multiply the remainder by 12 and so on to get signs and the rest. Add those signs and so on for the meeting to the slower planet and you have the faster planet. Take those signs and so on for the meeting away from the faster planet and you have the slower planet. That is another use.}
\Pr{\AtKey{eK03.27}}{\hyperlink{oK03.27}{\color{Ochre}}}{From the meetings find the signs and so on by which the two planets differ. From the sum of their revolutions find the revolutions, signs, and so on that they have traveled together. Then, by “with the difference added and taken away,” add the difference to one copy of the sum, subtract it from another, and halve both results. Those are their revolutions, signs, degrees, and minutes traveled. That is another use. I have already shown how to use it in the grinding.}
\par\needspace{98pt}
\Pr{\AtKey{eK03.29}}{\hyperlink{oK03.29}{\color{Ochre}}}{\Leaf{178}To show how to find the vyatīpātas he gives the second half of the āryā verse:}
\VerseAr{\AtKey{eK03.30}}{रविशशिनक्षत्रगणाः सम्मिश्राश्च व्यतीपाताः\DDn\,३\DDn{}}{raviśaśinakṣatragaṇāḥ sammiśrāś ca vyatīpātāḥ}{The revolutions of the Sun and of the Moon among the stars, and these added together, are the vyatīpātas.}
\Pr{\AtKey{eK03.31-34}}{\hyperlink{oK03.31-34}{\color{Ochre}}}{\emph{Nakṣatrāṇāṃ gaṇāḥ}, counts of the stars, gives \emph{nakṣatragaṇāḥ}. The stars are the asterisms Aśvinī and the rest. \emph{Raviḥ}, the Sun, and \emph{śaśī}, the Moon, together give \emph{raviśaśī}. Their counts among the stars simply mean the revolutions of the Moon and Sun. Those come to 62,073,336. These are the vyatīpātas. “And these added together are the vyatīpātas.” “Added together” means made into one. Added to what? Since we hear of nothing else, the revolutions of the Sun and the Moon must be added to the very counts among the stars. So we have twice as many of those same vyatīpātas. That gives 124,146,672.}
\Pr{\AtKey{eK03.42-44}}{\hyperlink{oK03.42-44}{\color{Ochre}}}{Now he has spoken of these two vyatīpātas, one of 12 signs and one of 6. Here we must ask, is this an example of the two vyatīpātas or their definition? If it is an example, everything we want will follow. Let it be an example, then. For instance, if the places of the Moon and Sun, made true and put together, come to 12 signs, there is a vyatīpāta. “But isn’t the one of 12 signs commonly called Vaidhṛta?” “There is nothing wrong with that.”}
\Pr{\AtKey{eK03.46-47}}{\hyperlink{oK03.46-47}{\color{Ochre}}}{The distinction lies in the names. As far as the outcome goes, the honored Garga and the others have taught that a vyatīpāta and a Vaidhṛta have the same outcome. If the true places of that same Sun and Moon together make 6 signs, that too is a vyatīpāta.}
\Pr{\AtKey{eK03.48}}{\hyperlink{oK03.48}{\color{Ochre}}}{Now use the rule of three to find how long it has been since the vyatīpāta or how long it will be until it comes. If the sum of the true daily motions of the Sun and the Moon gives 60 ghaṭikās, how many does this distance already covered or still to go give? The quotient gives ghaṭikās and vighaṭikās.}
\Pr{\AtKey{eK03.49-50}}{\hyperlink{oK03.49-50}{\color{Ochre}}}{Or suppose you want to know where the Sun and the Moon stood at the past vyatīpāta or will stand at the coming one. Then use the rule of three with the distance already covered or still to go. If the sum of the true daily motions of the Sun and the Moon gives the daily motion of the Sun, or that of the Moon, how much of this distance, which the two cover together, belongs to each? You get the motion of each. Subtract it from the place of the Sun or the Moon, or add it, and you have their places at the vyatīpāta. \Leaf{179}This gives a rough measure of the motion up to the vyatīpāta. I will show how to make it exact. It has been said:}
\VerseQe{\AtKey{eK03.54}}{When the two are on different courses and their declinations are equal, there is a vyatīpāta. Look for it at half a circle with the latitude added or subtracted.}
\Pr{\AtKey{eK03.55-57}\Mk{mK03.55-57}{285}{285}{0}{0}}{\hyperlink{oK03.55-57}{\color{Ochre}}}{When the Sun and Moon are on different courses and have equal declinations, there is a vyatīpāta. For the Moon take its declination with its latitude added or subtracted. They say that at this meeting called vyatīpāta, if you cut a branch off a tree that gives milky sap, there is no milk in it.}
\HeadC{s47}{High and low, and the years of Jupiter}{Verse 4}{High and low, and the years of Jupiter}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eK04.1}}{\hyperlink{oK04.1}{\color{Ochre}}}{To show how to find the turns on the circle of high and low, he says:}
\VerseAr{\AtKey{eK04.2}}{स्वोच्चभगणाः स्वभगणैर्विशेषिताः स्वोच्चनीचपरिवर्ताः\Dn{}}{svoccabhagaṇāḥ svabhagaṇair viśeṣitāḥ svoccanīcaparivartāḥ}{The difference between the revolutions of a planet and those of its own apogee is the number of its turns on its circle of high and low.}
\Pr{\AtKey{eK04.3-4}}{\hyperlink{oK04.3-4}{\color{Ochre}}}{“The difference between the revolutions of a planet and those of its own apogee.” \emph{Svakīyam uccam}, “its own apogee,” gives \emph{svocca}. The revolutions of that apogee of its own are \emph{svoccabhagaṇāḥ}. Now the planets have two apogees, the slow apogee and the fast apogee. Which of the two are we to take here? The fast apogee, he says. Though we grant that the slow apogee moves, we have no occasion to use its revolutions in a cycle. So we take only the revolutions of the fast apogee.}
\Pr{\AtKey{eK04.8-11}\Mk{mK04.8-11}{286}{286}{0}{0}}{\hyperlink{oK04.8-11}{\color{Ochre}}}{“The difference” from the planet’s own revolutions gives “the number of its turns on its circle of high and low.” The difference between the revolutions of the apogee and the planet’s own revolutions is a turn on the circle of high and low. Why have we taken such a thing as a turn from the apogee? Because from one zero of the degrees to the next we have the planet’s rising and setting, its turning back and its turning forward again. The days between two zeros are the days of a turn.}
\Pr{\AtKey{eK04.12-14}}{\hyperlink{oK04.12-14}{\color{Ochre}}}{Both the turns and the planets started at the beginning of Aries at the beginning of the cycle. A revolution of the fast apogee comes to an end at the end of Pisces. We take the fast apogee to travel farther than the planet. “Turns on its circle of high and low.” There are as many turns from high as from low. From one zero to the next the planet can reach both.}
\Pr{\AtKey{eK04.17-18}}{\hyperlink{oK04.17-18}{\color{Ochre}}}{But what is high and what is low? We call the part of the sky where the planets look small because the hypotenuse is long the high point. We call the part of the sky where that very same planet shows a large disk because the hypotenuse is short the low point.}
\Pr{\AtKey{eK04.19-20}}{\hyperlink{oK04.19-20}{\color{Ochre}}}{Now you can also find the apogee or the anomaly from the turns. How? If the number of days in the cycle of the four ages gives this many turns on the circle of high and low, how many does the number of days elapsed in Kali give? The quotient is the number of turns completed. Multiply the remainder by 12 and so on, and you have the distance traveled in the turn in signs and so on.}
\Pr{\AtKey{eK04.21-24}\Mk{mK04.21-24}{287}{287}{0}{0}}{\hyperlink{oK04.21-24}{\color{Ochre}}}{\Leaf{180}Subtract the distance traveled in the turn from the planet’s place, or add the planet’s place to the distance traveled in the turn. That gives the place of the apogee. Add the place of the apogee to the distance traveled in the turn, or subtract the distance traveled in the turn from the place of the apogee. That gives the place of the planet. The distance traveled in the turn is itself the anomaly. Everything else goes just as I said for the meetings of two planets.}
\Pr{\AtKey{eK04.25}}{\hyperlink{oK04.25}{\color{Ochre}}}{But surely he has covered just this point in the verse “For any two of them, the difference between their revolutions is the number of times they meet in a cycle.” Why say it here? To give it the name “turn on the circle of high and low.” There he taught only the meeting of two, defined by the difference in revolutions between two planets. He never said between apogee and planet. Hence the separate statement.}
\par\needspace{98pt}
\Pr{\AtKey{eK04.29}}{\hyperlink{oK04.29}{\color{Ochre}}}{To explain the years of Jupiter he says:}
\VerseAr{\AtKey{eK04.30}}{गुरुभगणा राशिगुणा अश्वयुजाद्या गुरोरब्दाः\DDn\,४\DDn{}}{gurubhagaṇā rāśiguṇā aśvayujādyā guror abdāḥ}{The revolutions of Jupiter, multiplied by the signs, are the years of Jupiter, which begin with Āśvayuja.}
\Pr{\AtKey{eK04.31-33}}{\hyperlink{oK04.31-33}{\color{Ochre}}}{“The revolutions of Jupiter, multiplied by the signs.” \emph{Guror bhagaṇāḥ} gives \emph{gurubhagaṇāḥ}, “the revolutions of Jupiter,” that is, of Bṛhaspati. “Multiplied by the signs” means multiplied by 12. “The years of Jupiter, which begin with Āśvayuja.” \emph{Aśvayuk} is a year. What comes at the beginning, \emph{ādau}, is \emph{ādyaḥ}, “first.” Those that have Aśvayuk for their first are \emph{aśvayujādyāḥ}. “Years of Jupiter,” \emph{guror abdāḥ}, means Jupiter’s years, \emph{guroḥ saṃvatsarāḥ}. They are called Aśvayuk, Kārttika, Mārgaśīrṣa, Pauṣa, Māgha, Phālguna, Caitra, Vaiśākha, Jyeṣṭha, Āṣāḍha, Śrāvaṇa, and Prauṣṭhapada.}
\Pr{\AtKey{eK04.38-40}}{\hyperlink{oK04.38-40}{\color{Ochre}}}{Here use the rule of three. If the number of days in the cycle of the four ages gives these 4,370,688 years of Jupiter, how many does the number of days elapsed in Kali give? The quotient gives the years that have passed. Divide the years you get by 12. The remainder gives the years beginning with Āśvayuja.}
\Pr{\AtKey{eK04.41}}{\hyperlink{oK04.41}{\color{Ochre}}}{\Leaf{181}How do we know that the years begin with Āśvayuja? Because he says “the years of Jupiter, which begin with Āśvayuja.”}
\Pr{\AtKey{eK04.42-43}\Mk{mK04.42-43}{288}{288}{0}{0}}{\hyperlink{oK04.42-43}{\color{Ochre}}}{But those very words are what we called in question. We give the answer too. At the beginning of the cycle, the teacher of the king of the immortals climbed to the peak of the mountain of sunrise in Aśvinī. That is why Jupiter’s years begin with Āśvayuja.}
\par\needspace{98pt}
\Pr{\AtKey{eK04.44}}{\hyperlink{oK04.44}{\color{Ochre}}}{And it has been said:}
\VerseQe{\AtKey{eK04.45}\Mk{mK04.45}{289}{289}{0}{0}}{See in which asterism Aṅgiras rises after his stay away from home. They reckon the year of Jupiter from that asterism on.}
\Pr{\AtKey{eK04.46-48}}{\hyperlink{oK04.46-48}{\color{Ochre}}}{Now with that number, 4,370,688, the rule of three gives us Bṛhaspati himself too. How? If the number of days in the cycle of the four ages gives 4,370,688 signs of Jupiter, how many does the number of days elapsed in Kali give? The quotient gives signs. Multiply the remainder by 30 and so on for degrees, minutes, and so on. This, then, follows of itself. The signs Jupiter has gone through are the years of Jupiter that have gone by, beginning with Āśvayuja, and the remainder gives the current year.}
\Pr{\AtKey{eK04.52-54}\Mk{mK04.52-54}{290}{290}{0}{0}}{\hyperlink{oK04.52-54}{\color{Ochre}}}{Now we are told that Jupiter’s years number 4,370,688. But shouldn’t there be as many of them as there are years in a cycle? No, he says. The years of the cycle are reckoned by the solar measure, these years of Jupiter by Jupiter’s measure. Measure that same cycle by the Sun and you count 4,320,000 years. Measure the very same cycle by Jupiter and you count 4,370,688. A year of Jupiter is the time it takes Jupiter to travel through one sign. So a solar year and a year of Jupiter differ in length.}
\par\needspace{238pt}
\HeadC{s48}{Years, months, and days}{Verse 5}{Years, months, and days}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eK05.1}}{\hyperlink{oK05.1}{\color{Ochre}}}{To show the solar, lunar, civil, and sidereal measures of time he says:}
\VerseAr{\AtKey{eK05.2}}{रविभगणा रव्यब्दा रविशशियोगा भवन्ति शशिमासाः\Dn{}\\\relax रविभूयोगा दिवसा भावर्ताश्चापि नाक्षत्राः\DDn\,५\DDn{}}{ravibhagaṇā ravyabdā raviśaśiyogā bhavanti śaśimāsāḥ\\\relax ravibhūyogā divasā bhāvartāś cāpi nākṣatrāḥ}{The revolutions of the Sun are solar years. The meetings of the Sun and the Moon are lunar months. The meetings of the Sun and the Earth are civil days, and the turns of the stars are sidereal days.}
\Pr{\AtKey{eK05.3-5}}{\hyperlink{oK05.3-5}{\color{Ochre}}}{“The revolutions of the Sun are solar years.” \emph{Raver bhagaṇāḥ}, the revolutions of the Sun, gives \emph{ravibhagaṇāḥ}. “Solar years,” \emph{ravyabdāḥ}, means \emph{ravivarṣāṇi}, years of the Sun. The very revolutions of the Sun are the solar years. \Leaf{182}In the same way, even without his saying so, we understand that the Sun’s signs, degrees, and minutes are solar months, days, and nāḍikās. For 12 signs make a revolution, 30 degrees a sign, a minute is a 60th of a degree, and 6 signs make half the year, the northward half from the beginning of Capricorn and the southward half from the beginning of Cancer.}
\par\needspace{98pt}
\Pr{\AtKey{eK05.8}\Mk{mK05.8}{291}{291}{0}{0}}{\hyperlink{oK05.8}{\color{Ochre}}}{How do we know that they start at the beginning of Capricorn and Cancer? Why not at the beginning of Dhaniṣṭhā and halfway through Āśleṣā? For it has been said:}
\VerseQe{\AtKey{eK05.9}}{Halfway through Āśleṣā and at the beginning of Śraviṣṭhā the Sun of burning light sets out on his southward and northward courses, known for safety, good crops, and plenty to eat.}
\Pr{\AtKey{eK05.10-12}\Mk{mK05.10-12}{292}{292}{0}{0}}{\hyperlink{oK05.10-12}{\color{Ochre}}}{Here is the answer. Where two passages of the Veda differ, take them as separate statements. We can certainly say so there, for they concern things we cannot see. “For one who looks for his fruit in carrying out what the Veda says, there is one rite made known by all the branches.”}
\Pr{\AtKey{eK05.13-14}}{\hyperlink{oK05.13-14}{\color{Ochre}}}{But when the Veda and the remembered teachings differ, we accept the remembered teaching that agrees with what we see. Our teaching here never departs from what we see. For we can see with our own eyes that the Sun starts north at the very beginning of Capricorn and south at the very beginning of Cancer.}
\Pr{\AtKey{eK05.15-17}}{\hyperlink{oK05.15-17}{\color{Ochre}}}{How? When the honored Sun has driven away every last mass of darkness and reached midday at the end of Sagittarius, at the beginning of Capricorn, we see a noon shadow longer than any other noon shadow. And it begins to grow shorter little by little at the very beginning of Capricorn. It does not wait for the beginning of Śraviṣṭhā. At the beginning of Cancer the noon shadow is shorter than any other noon shadow, and it begins to grow longer little by little at the very beginning of Cancer. It does not wait for the middle of Āśleṣā. So we know the Sun’s course from what we see.}
\Pr{\AtKey{eK05.18-20}\Mk{mK05.18-20}{293}{293}{0}{0}}{\hyperlink{oK05.18-20}{\color{Ochre}}}{Or else that passage has quite another point in view. It is precisely because we accept that the Sun goes south from the beginning of Cancer and north from the beginning of Capricorn that we say this. When the honored Sun starts on his way south halfway through Āśleṣā, passing over the beginning of the fourth quarter of Punarvasu, there will be safety, good crops, and plenty to eat. And when he passes over the beginning of Capricorn and takes the road north from the beginning of Śraviṣṭhā, the passage means that there will be that same outcome.}
\Pr{\AtKey{eK05.21-23}\Mk{mK05.21-23}{294}{294}{0}{0}}{\hyperlink{oK05.21-23}{\color{Ochre}}}{But how does this Sun, Vivasvān, come to go that way? Here is the answer. The planets have two kinds of motion, the one that follows the numbers and the one that comes as an omen. When the motion that comes as an omen is of this kind, we have the two courses known for safety, good crops, and plenty to eat. When the Sun sets out and turns back on his southward and northward courses before he even reaches the beginnings of Cancer and Capricorn, what this shows is that there will be danger, no crops, and too little to eat.}
\par\needspace{98pt}
\Pr{\AtKey{eK05.24}\Mk{mK05.24}{295}{295}{0}{0}}{\hyperlink{oK05.24}{\color{Ochre}}}{\Leaf{183}On this very point the Romans, who have missed the real meaning, recite:}
\VerseQe{\AtKey{eK05.25}\Mk{mK05.25}{296}{297}{0}{0}}{The sages said that the Sun turns at the beginning of the asterism of the Vasus and halfway through the Serpents’ asterism. We see him turn at the beginning of Capricorn and Cancer. How could that be unless the turning points move?}
\par\needspace{98pt}
\Pr{\AtKey{eK05.26-27}}{\hyperlink{oK05.26-27}{\color{Ochre}}}{So begins their passage. Then, just as if they were setting out to scare away the petty-minded, they tell us the revolutions in a cycle:}
\VerseQe{\AtKey{eK05.28}\Mk{mK05.28}{298}{298}{0}{0}}{So here the cycle is 1,894,110, the revolutions 137, from the end of Aditi’s asterism, backward and forward.}
\Pr{\AtKey{eK05.29-31}\Mk{mK05.29-31}{299}{299}{0}{0}}{\hyperlink{oK05.29-31}{\color{Ochre}}}{How can this work if, going backward or forward, the Sun starts south even from Punarvasu or the beginning of Aries, instead of always from the beginning of Cancer? On that showing the rains could begin at the beginning of Aries and spring at the beginning of Capricorn. Then the times would be turned upside down. And that would keep us from doing what the Veda says. “One should make an offering in spring.” Caitra and Vaiśākha are spring. “Madhu and Mādhava are the two months of spring.” Again, “In the fall one should make the Vājapeya offering.” Aśvayuk and Kārttika are fall. “Iṣa and Ūrja are the two months of fall.”}
\par\needspace{98pt}
\Pr{\AtKey{eK05.34-37}\Mk{mK05.34-37}{300}{302}{0}{0}}{\hyperlink{oK05.34-37}{\color{Ochre}}}{And this course of the lights is a limb of the Veda. So the turning points do not move. The Sun turns at the beginning of Capricorn and Cancer. The teacher Lāṭadeva, master of all the systems of astronomy, says:}
\VerseQe{\AtKey{eK05.38}\Mk{mK05.38}{303}{303}{0}{0}}{The northward half of the year begins at the beginning of Capricorn and the southward half at the beginning of the Moon’s house.}
\par\needspace{98pt}
\Pr{\AtKey{eK05.39-40}}{\hyperlink{oK05.39-40}{\color{Ochre}}}{\Leaf{184}To settle the seasons he says:}
\VerseQe{\AtKey{eK05.41}}{The seasons are late winter, spring, summer, the coming of the clouds, fall, and the coming of frost. Each lasts just as long as it takes the Sun to travel through two signs, starting from Capricorn.}
\Pr{\AtKey{eK05.42-46}}{\hyperlink{oK05.42-46}{\color{Ochre}}}{Besides, declination increases right up to the very ends of Sagittarius and Gemini. It is at the very beginnings of Capricorn and Cancer, and nowhere else, that night and day reach their greatest lengths. We know this from what we see. So it is pointless to invent revolutions of the turning points in a cycle.}
\HeadD{True motion and mean motion}
\par\needspace{98pt}
\Pr{\AtKey{eK05.47-49}}{\hyperlink{oK05.47-49}{\color{Ochre}}}{Now we must ask, do we take these measures by the true motion or by the mean motion? If by the mean motion, then everything we are told to find with the solar measure will come out by the mean motion. But we want it by the true motion. What are those things? I will tell you:}
\VerseQe{\AtKey{eK05.50}}{The gathering force of the wind, the forming of clouds, the strength of the eyes, the coming of cold, heat, and rain, and the clearing of water,}\RunOn 
\VerseQe{\AtKey{eK05.51}}{the onset of the rut in animals and the monthly flow in women, the coming out of fruit and flowers, the sprouting of leaves and shoots,}\RunOn 
\VerseQe{\AtKey{eK05.52}}{the appearance of the halves of the year, the seasons, and the muhūrtas, the forming of halos and of bars of light as well,}\RunOn 
\VerseQe{\AtKey{eK05.53}\Mk{mK05.53}{304}{304}{0}{0}}{of the cities of the Gandharvas and of Indra’s bows, of meteors and thunderbolts, and of lightning at both twilights,}\RunOn 
\VerseQe{\AtKey{eK05.54}}{the rumbling of the Earth, chariots, and clouds, the fall of the stars, the changes of color of the lights, and the doings of the planets,}\RunOn 
\VerseQe{\AtKey{eK05.55}}{the heat of fire, and the two powers of passing away and coming into being. Know that the solar measure sets all these going and brings them to a stop.}
\Pr{\AtKey{eK05.56}}{\hyperlink{oK05.56}{\color{Ochre}}}{\Leaf{185}These and things like them are what we use it for.}
\Pr{\AtKey{eK05.57-58}}{\hyperlink{oK05.57-58}{\color{Ochre}}}{If we take the true motion, we have all these uses covered. But how then can we take account of intercalary months and omitted lunar days? For we reckon intercalary months and omitted lunar days by the mean measure.}
\Pr{\AtKey{eK05.59-60}}{\hyperlink{oK05.59-60}{\color{Ochre}}}{How can a statement meant for the true motion tell us the mean motion? Or if it tells us the mean motion, how can it be meant for the true one?}
\Pr{\AtKey{eK05.61-64}\Mk{mK05.61-64}{305}{306}{0}{0}}{\hyperlink{oK05.61-64}{\color{Ochre}}}{There is nothing wrong with that. We all know the saying, “People dig channels for the rice. They drink water from them too, and wash in them for the rites.” Since we have to take both into account, the rule covers both, by the mean motion and by the true motion. The mean motion gives us the intercalary months and omitted lunar days. The true motion gives us the uses the authors of the collections describe.}
\Pr{\AtKey{eK05.65-67}}{\hyperlink{oK05.65-67}{\color{Ochre}}}{“The meetings of the Sun and the Moon are lunar months.” Meetings of the Sun, \emph{raveḥ}, and of the Moon, \emph{śaśinaḥ}, are \emph{raviśaśiyogāḥ}, “the meetings of the Sun and the Moon.” They “are lunar months.” The meetings of the Sun and Moon he spoke of in a cycle are the lunar months. I explained earlier how we get them. The lunar months explain lunar days and ghaṭikās as well. And what do we use the lunar measure for?}
\VerseQe{\AtKey{eK05.72}}{The new-moon and full-moon offerings and rites here on Earth such as making offerings, knowing the times of new and full moon and making sure of the lunar days,}\RunOn 
\VerseQe{\AtKey{eK05.73}}{the strength of plants and the coming out of flavors, the waxing and waning of the Moon and the rise and fall of the salt sea,}\RunOn 
\VerseQe{\AtKey{eK05.74}}{the life and growth of children in the womb and the coming of Rāhu, all depend on the lunar measure.}
\Pr{\AtKey{eK05.75}}{\hyperlink{oK05.75}{\color{Ochre}}}{These and things like them are what we use it for.}
\Pr{\AtKey{eK05.76-78}}{\hyperlink{oK05.76-78}{\color{Ochre}}}{“The meetings of the Sun and the Earth are civil days.” The meetings of the Sun, \emph{raveḥ}, and the Earth, \emph{bhuvaḥ}, are \emph{ravibhūyogāḥ}. As many times as the Sun and Earth meet in a cycle, so many civil days are there in the cycle. \Leaf{186}A day of the Earth runs from the moment the Sun is halfway up at sunrise to the next time it is halfway up at sunrise. We call the civil day a day of the Earth. The Romans give that same day of the Earth the name “sunrise.” And what do we use the civil measure for?}
\VerseQe{\AtKey{eK05.83}}{Knowing the times of the offerings, the pressings at the offerings, the resolve, the time of preparation for an offering, the first haircut, and the day a boy is brought to his teacher,}\RunOn 
\VerseQe{\AtKey{eK05.84}}{keeping a record of lengths of life and of the amounts by which investments grow, knowing the courses of the planets, going where one is sent, and anything of the kind specified by number, all these are counted by the civil measure alone. That is settled.}
\Pr{\AtKey{eK05.85}}{\hyperlink{oK05.85}{\color{Ochre}}}{These are its uses.}
\HeadD{Where the stars begin their turn}
\Pr{\AtKey{eK05.86-88}}{\hyperlink{oK05.86-88}{\color{Ochre}}}{“And the turns of the stars are sidereal days.” \emph{Bhānām āvartāḥ}, “the turns of the stars,” gives \emph{bhāvartāḥ}, the rotations of the circle of the stars. Now we must consider where that circle of the stars begins.}
\Pr{\AtKey{eK05.89-90}}{\hyperlink{oK05.89-90}{\color{Ochre}}}{Suppose it began with Aries. When the Sun stood at the beginning of Aries, the Sun and the beginning of the circle of the stars would rise together. But the second time the beginning of the circle rose, the Sun would still be below the horizon. There would be less than 60 nāḍikās between the two risings of the beginning of the circle. And then, on the rule “In one breath the circle of the stars moves one minute,” the minutes in the circle could not equal the minutes corresponding to the ghaṭikās in a day and night. For the beginning of the circle of the stars would rise before the day and night were over.}
\Pr{\AtKey{eK05.91-93}}{\hyperlink{oK05.91-93}{\color{Ochre}}}{But take sunrise as the beginning of the circle of the stars. Then the breaths in a day and night equal the breaths the signs take to rise at your own place. There are 21,600 of them, and just as many minutes in the circle of the stars. That works out.}
\Pr{\AtKey{eK05.94-96}}{\hyperlink{oK05.94-96}{\color{Ochre}}}{\Leaf{187}Besides, the rule for finding the ascendant starts from the Sun itself, the Sun at sunrise. Work out the ascendant at any time you want from the sign the Sun is in at the time you have chosen. Right up to the next sunrise this makes no difference. That is why, for the purposes of everyday reckoning, the circle of the stars begins at sunrise itself.}
\Pr{\AtKey{eK05.97-98}}{\hyperlink{oK05.97-98}{\color{Ochre}}}{But then wouldn’t the signs traveled by the planets start right where the Sun stands in its sign? There is nothing wrong with that. He gives Aries as their start in “from a Wednesday on, from the beginning of Aries, from sunrise at Laṅkā.” The Earth’s revolutions begin and end the cycle at sunrise with Aries, so they too start with Aries. Those very turns of the circle of the stars in a cycle are the sidereal days, civil days. We carry the word “days” over. But which are these turns of the stars? They are the revolutions of the Earth given in the gītikā verses, “the Earth 1,582,237,500.”}
\Pr{\AtKey{eK05.101-104}\Mk{mK05.101-104}{307}{307}{0}{0}}{\hyperlink{oK05.101-104}{\color{Ochre}}}{Why does he call these revolutions of the Earth turns of the stars? The stars are fastened to the circle of the stars. Driven by the wind Pravaha, the circle carries them westward. With their own motion the stars see the Earth as though it were turning to the east. It is by this motion that he gives the revolutions of the Earth. That is why he says “and the turns of the stars are sidereal days.”}
\Pr{\AtKey{eK05.105-106}\Mk{mK05.105-106}{308}{308}{0}{0}}{\hyperlink{oK05.105-106}{\color{Ochre}}}{Others read “and the turns of the Earth are sidereal days.” With their reading everything follows from the words alone.}
\par\needspace{98pt}
\Pr{\AtKey{eK05.107}}{\hyperlink{oK05.107}{\color{Ochre}}}{Still others explain it differently:}
\VerseQe{\AtKey{eK05.108}}{From new moon to new moon is a lunar month, and 30 days are a civil month. The Sun’s passage through one sign is a solar month and the Moon’s circuit a sidereal month.}
\Pr{\AtKey{eK05.109-112}}{\hyperlink{oK05.109-112}{\color{Ochre}}}{“From new moon to new moon is a lunar month.” The closest approach of Sun and Moon is what the word “new moon” names, and that is their meeting. So the definition agrees with “The meetings of the Sun and the Moon are lunar months.” Again, “30 days are a civil month” agrees with “30 sunrises.” And “The Sun’s passage through one sign is a solar month” gives the same definition as “The revolutions of the Sun are solar years” and “The signs of the Sun are solar months too.”}
\Pr{\AtKey{eK05.113-117}\Mk{mK05.113-117}{309}{309}{0}{0}}{\hyperlink{oK05.113-117}{\color{Ochre}}}{\Leaf{188}“And the Moon’s circuit a sidereal month.” The Moon’s circuit is the sidereal month. What the Moon travels each day is part of that month. We divide the asterisms too. For instance, a 30th of a revolution of the Moon is a sidereal day. So a sidereal day is \Fr{9}{10} of an asterism, and this definition is a different one.}
\Pr{\AtKey{eK05.118-119}}{\hyperlink{oK05.118-119}{\color{Ochre}}}{Our teacher said “and the turns of the stars are sidereal days” to teach a procedure that agrees with another part of his own treatise. What procedure in another part of his treatise? “In one breath the circle of the stars moves one minute.” The stars go one minute in one breath. If there are as many minutes in the circle of the lights as breaths in a turn of the stars, the rules for the Sines and the rest work. Otherwise they do not. That is the procedure.}
\Pr{\AtKey{eK05.120-122}\Mk{mK05.120-122}{310}{310}{0}{0}}{\hyperlink{oK05.120-122}{\color{Ochre}}}{Those who define it by “and the Moon’s circuit a sidereal month” say this to meet the needs the authors of the collections describe. Here a single definition does not cover what we need, and so we want both definitions. How? The word is repeated and only one copy left standing. Explain \emph{bhāvartāḥ} by this rule of leaving just one. \emph{Bhāvartāś ca bhāvartāś ca}, “turns of the stars and turns of the stars,” gives \emph{bhāvartāḥ}, “turns of the stars.”}
\Pr{\AtKey{eK05.123-126}}{\hyperlink{oK05.123-126}{\color{Ochre}}}{The stars, \emph{bhāni}, are the lights, Aśvinī and the others. Their turns are \emph{bhāvartāḥ}, that is, circuits of the stars. And by the circuit of the asterisms we understand just what concerns the Moon, for that is how people speak. People go by the very asterisms the Moon occupies.}
\Pr{\AtKey{eK05.127-128}}{\hyperlink{oK05.127-128}{\color{Ochre}}}{Or else, what we take up for one purpose serves another as well. “People dig channels for the rice, and they wash in them for the rites.” Or the singular “a turn of the stars is a sidereal day” would have done. By putting it in the plural, “the turns of the stars are sidereal days,” the teacher lets us know that there is more than one definition of the sidereal measure. Or again, here he uses \emph{ca}, “and.” It does no work here, and yet he uses it. So we think the sidereal measure has more than one definition. And I have explained how the different definitions apply, each in its place. So both definitions stand in our own system of astronomy.}
\Pr{\AtKey{eK05.131}}{\hyperlink{oK05.131}{\color{Ochre}}}{Well then, what do we use the sidereal measure for?}
\VerseQe{\AtKey{eK05.132}}{Finding when the years, months, seasons, new and full moons, and all the halves of the year come to an end,}\RunOn 
\VerseQe{\AtKey{eK05.133}}{\Leaf{189}what is good and bad for people, or measuring and weighing.}
\Pr{\AtKey{eK05.134}}{\hyperlink{oK05.134}{\color{Ochre}}}{Such are its uses.}
\Pr{\AtKey{eK05.135}}{\hyperlink{oK05.135}{\color{Ochre}}}{Now you can tell from the uses they put forward for the sidereal measure, “the years, months, seasons,” and so on, that this saying is a snare of words meant to scare off small minds. To begin with, the sidereal measure does not tell us where to draw the line between one year and the next. In the treatise the year starts with the beginning of the bright fortnight of Caitra, and we tell when that is by the lunar measure. And the year that the authors of the collections speak of in their accounts of Jupiter’s course starts when Jupiter rises in an asterism:}
\VerseQe{\AtKey{eK05.139}}{The asterism in which Aṅgiras rises after his stay away from home.}
\Pr{\AtKey{eK05.140-143}\Mk{mK05.140-143}{311}{311}{0}{0}}{\hyperlink{oK05.140-143}{\color{Ochre}}}{Nor does it tell us where to divide the months. Take a month, or a half month, in which the Moon meets the Kṛttikās. It is called Kārttika. That particular meeting of the Moon with an asterism is a particular lunar measure. We have already shown that we find the seasons and the halves of the year by the solar measure. So this is no sidereal measure.}
\Pr{\AtKey{eK05.146}}{\hyperlink{oK05.146}{\color{Ochre}}}{Some carry “and the Moon’s circuit a sidereal month” over into the explanation of “and the turns of the stars are sidereal days.” Because of “and,” they say, the plural here cannot come from leaving just one word standing. How those clever men who know what it all really means have worn their mouths out! So the sidereal measure is just what our master Āryabhaṭa, who sees what lies beyond the senses, says. How well it was put! “You can tell from the uses they give for the sidereal measure that this saying is a snare of words to scare off small minds.”}
\par\needspace{98pt}
\Pr{\AtKey{eK05.149-151}}{\hyperlink{oK05.149-151}{\color{Ochre}}}{Now the solar, civil, lunar, and sidereal measures have been set out by the mean motion. We have been told to take them by the true motion for the purposes they serve. But the teacher Lāṭadeva set them out by the true motion alone in the passage beginning:}
\VerseQe{\AtKey{eK05.152}}{From new moon to new moon is a lunar month, and 30 days are a civil month.}
\Pr{\AtKey{eK05.153}}{\hyperlink{oK05.153}{\color{Ochre}}}{So begins that passage.}
\HeadD{Counting days and finding lunar dates}
\Pr{\AtKey{eK05.154}}{\hyperlink{oK05.154}{\color{Ochre}}}{Here is a question. “Find the number of days without using omitted lunar days or intercalary months.” \Leaf{190}Turn the years gone by into months and add the months of the current year. Now use the rule of three. If the solar months in a cycle give the lunar months in a cycle, how many lunar months do these solar months give? The quotient gives lunar months. Multiply them by 30 and add the current lunar day. Now use the rule of three. If the lunar days in a cycle give the number of days in a cycle, what do these lunar days give? You get the number of days elapsed. Here add 1.}
\Pr{\AtKey{eK05.159-161}}{\hyperlink{oK05.159-161}{\color{Ochre}}}{What is this 1 that we add? I will tell you. The day count we get is for days already past. The remainder is for the current day. We want the day count including the current day, so we add 1. “From that, the Sun and the Moon.” We shall come to that later. From the two of them we find the true time of new or full moon.}
\Pr{\AtKey{eK05.164-167}\Mk{mK05.164-167}{312}{312}{0}{0}}{\hyperlink{oK05.164-167}{\color{Ochre}}}{To find the true lunar day without the Moon and Sun, do this. If the number of days in a cycle gives 4,452,778 lunar years, how many does the number of days you have chosen give? You get years. Multiply the remainder by 12 and so on for months, days, ghaṭikās, and vighaṭikās. That gives the mean lunar day. Now use the rule of three with the Moon’s turns on its circle of high and low. If the number of days in a cycle gives the Moon’s turns on its circle of high and low, how many does the number of days you have chosen give? You get the turns completed. Multiply the remainder by 12 and so on for signs and the rest. Subtract 3 signs and you have the Moon’s anomaly.}
\Pr{\AtKey{eK05.171-173}\Mk{mK05.171-173}{313}{315}{0}{0}}{\hyperlink{oK05.171-173}{\color{Ochre}}}{From this find the correction and the Moon’s daily motion. Divide the correction by 12 to get nāḍikās and vināḍikās. Subtract that much from the mean lunar day or add it, as the rule directs. To find the Sun use the rule of three. If the number of days in a cycle gives 132,778 excess years, how many does the number of days gone by in Kali give? You get years, months, days, and ghaṭikās. Subtract these from the years and so on of the mean lunar day, which you set down separately. What is left is the Sun’s years and so on. Take away 2 months and 18 days and you have the Sun’s anomaly.}
\Pr{\AtKey{eK05.177-181}}{\hyperlink{oK05.177-181}{\color{Ochre}}}{From it find the correction and the daily motion. Divide the correction by 12. The quotient gives nāḍikās and vināḍikās. In applying it to the lunar day reverse the subtraction and addition. Why reverse them? What we subtract for the Sun increases the lunar day, and what we add decreases it. So we have the lunar day. Now do this. If the difference between the mean daily motions gives 60 nāḍikās, how many does the difference between the true motions give? You get the nāḍikās for the difference of the motions. With them use the rule of three. If these nāḍikās for the difference of the motions give 60 nāḍikās, how many does this remainder of the lunar day give? You get the nāḍikās and vināḍikās of the lunar day.}
\Pr{\AtKey{eK05.184-185}\Mk{mK05.184-185}{316}{316}{0}{0}}{\hyperlink{oK05.184-185}{\color{Ochre}}}{Or cancel between the two rules of three and do the calculation this way. Multiply the remainder of the lunar day by the difference between the mean daily motions and divide by the difference between the true daily motions. You get ghaṭikās and vighaṭikās.}
\Pr{\AtKey{eK05.186-189}}{\hyperlink{oK05.186-189}{\color{Ochre}}}{\Leaf{191}How did we cancel between the two rules of three? Here is the answer. If the difference between the mean daily motions gives 60 nāḍikās, how many does the difference between the true motions give? That is one rule of three. Again, if the result we get gives 60 nāḍikās, how many does this remainder of the lunar day give? What was the multiplier in the first rule of three is in effect the divisor here. Apply in the proper way the correction that arises from the particular difference in longitude and the particular geographical latitude as well.}
\par\needspace{220pt}
\HeadC{s49}{Intercalary months and omitted days}{Verse 6}{Intercalary months and omitted days}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eK06.1}}{\hyperlink{oK06.1}{\color{Ochre}}}{To show how to find the intercalary months and the omitted lunar days, he says:}
\VerseAr{\AtKey{eK06.2}\Mk{mK06.2}{317}{317}{0}{0}}{अधिमासका युगे ते रविमासेभ्योऽधिकास्तु ये चान्द्राः\Dn{}\\\relax शशिदिवसा विज्ञेया भूदिवसोनास्तिथिप्रलयाः\DDn\,६\DDn{}}{adhimāsakā yuge te ravimāsebhyo ‘dhikās tu ye cāndrāḥ\\\relax śaśidivasā vijñeyā bhūdivasonās tithipralayāḥ}{The lunar months that a cycle has beyond its solar months are the intercalary months. The lunar days less the civil days are the omitted lunar days.}
\Pr{\AtKey{eK06.3-6}}{\hyperlink{oK06.3-6}{\color{Ochre}}}{The lunar months beyond the solar months are the intercalary months in a cycle. The lunar days less the civil days are the disappearances of lunar days in a cycle. \emph{Pralaya}, “disappearance,” is destruction. \emph{Tithīnāṃ pralayāḥ}, disappearances of lunar days, gives \emph{tithipralayāḥ}. He means the omitted nights. In saying this he has shown that the difference between the solar and lunar measures is the part of the intercalary month traversed, and that the civil measure with the omitted days put in is the lunar measure. He has said that the extras and omissions build up at the mean motion. If it were at the true motion, once the second lunar day was under way there would be no ending of the first and beginning of the third.}
\Pr{\AtKey{eK06.10}}{\hyperlink{oK06.10}{\color{Ochre}}}{What do we find by means of intercalary months and omitted lunar days? The number of days elapsed, he says.}
\Pr{\AtKey{eK06.11}}{\hyperlink{oK06.11}{\color{Ochre}}}{That cannot be. We have already found the number of days elapsed without either intercalary months or omitted lunar days.}
\Pr{\AtKey{eK06.12-14}}{\hyperlink{oK06.12-14}{\color{Ochre}}}{There is nothing wrong with that. It is another way of doing it. We have shown how to find the number of days without intercalary months or omitted lunar days. We have still to show the way to find it by means of intercalary months and omitted lunar days.}
\Pr{\AtKey{eK06.15-18}}{\hyperlink{oK06.15-18}{\color{Ochre}}}{That cannot be. There is only one way. That way and this one are one and the same. How are they one? The lunar months include the extra months. Since they include them, the total number of months we get already includes the extra months. Again, the civil days leave out the omitted days. So the day count we get by the rule of three already leaves out the omitted days.}
\Pr{\AtKey{eK06.19-21}\Mk{mK06.19-21}{318}{318}{0}{0}}{\hyperlink{oK06.19-21}{\color{Ochre}}}{Now somebody who wants to shorten the work might subtract the divisor from the multiplier. He should multiply by the remainder, divide, and add the quotient to the multiplicand he set down separately. If the divisor is the one with something left over, multiply by that remainder, divide, and subtract the quotient from the multiplicand set down separately. That is the principle of calculation. Here we add months because the multiplier is greater, and take away days because the divisor is greater. So there is just one way.}
\Pr{\AtKey{eK06.22-24}\Mk{mK06.22-24}{319}{319}{0}{0}}{\hyperlink{oK06.22-24}{\color{Ochre}}}{\Leaf{192}Then there is no need for this verse. All the same we must teach intercalary months and omitted lunar days for everyday use. People reckon with intercalary months and omitted days. And it has been said, “One should put in an intercalary month on the authority of a handbook,” and “The working year has 354 days and nights.” For the intercalary months use the rule of three. If the years or months in a cycle give the intercalary months in a cycle, how many do the years and so on that have gone by give? That gives the intercalary months. Do just the same for the omitted lunar days, using lunar days.}
\Pr{\AtKey{eK06.27}}{\hyperlink{oK06.27}{\color{Ochre}}}{Here is another question. “From that, the Sun and the Moon.” Find the Moon and Sun without the number of days elapsed. Multiply the elapsed years by 12 and add the elapsed months. Multiply by 30 and add the days. Now use the rule of three. If the 1,555,200,000 solar days in a cycle give the intercalary months in a cycle, how many do these days give? The quotient gives intercalary months.}
\Pr{\AtKey{eK06.30-31}}{\hyperlink{oK06.30-31}{\color{Ochre}}}{Here is what to add to the remainder. If a remainder for omitted days equal to the number of civil days gives an increase in the intercalary month remainder equal to the number of intercalary months in a cycle, how much does this remainder for omitted days give? Add what you get to the intercalary month remainder and divide by the 53,433,336 lunar months in a cycle. The quotient gives degrees. Multiply the remainder by 60 for minutes.}
\Pr{\AtKey{eK06.32-33}}{\hyperlink{oK06.32-33}{\color{Ochre}}}{Make up the number of days with the extra months multiplied by 30 and added in. Now use the rule of three. If the lunar days in a cycle give the omitted days in a cycle, what do these give? The quotient gives omitted days. Multiply the remainder by 60 and divide by the 1,577,917,500 civil days. The quotient gives ghaṭikās.}
\Pr{\AtKey{eK06.34-35}}{\hyperlink{oK06.34-35}{\color{Ochre}}}{Now why divide the two remainders, the one for the extra months by the lunar months and the one for omitted days by the civil days? I will tell you. The intercalary month remainder is part of a lunar month. So take it with its denominator and use the rule of three. If the lunar months in a cycle give the Sun’s revolutions, how many does this part of a lunar month give?}
\Pr{\AtKey{eK06.36-39}}{\hyperlink{oK06.36-39}{\color{Ochre}}}{Reduce the Sun’s revolutions against the denominator of the part of a lunar month. Divide the Sun’s revolutions by the number of those very revolutions and the multiplier is 1. Divide the denominator by the same number and it is 360. This gives no whole revolution, so take 12 and 30 for multipliers. Divide that by 360 and we get 1. Divide the denominator by the very same number and we get 1 there too. That leaves just the lunar months for divisor.}
\Pr{\AtKey{eK06.40-42}}{\hyperlink{oK06.40-42}{\color{Ochre}}}{\Leaf{193}The remainder for omitted days too is part of a day of the Earth. Use the rule of three. If civil days give lunar days, what does this part of a day of the Earth give, with the lunar days for denominator? The multiplier and divisor are equal, so they cancel. Multiply the remainder by 60 and divide by the civil days. That gives ghaṭikās. Now count the years gone by as revolutions, the months as signs, the days as degrees, and the ghaṭikās you got from the remainder for omitted days as minutes. From these subtract what you got from the remainder for extra months. What is left is the mean Sun. Multiply those very quantities by 13, and from the product subtract what the remainder for extra months gave. What is left is the mean Moon.}
\HeadD{From extra months to omitted days}
\Pr{\AtKey{eK06.48-49}}{\hyperlink{oK06.48-49}{\color{Ochre}}}{You can find omitted lunar days from intercalary months too. Here is how. Turn the years you want into days and use the rule of three. If the Sun’s days in a cycle give the intercalary months in a cycle, how many do these solar days of your choice give? You get the intercalary months gone by and the remainder for the current one.}
\Pr{\AtKey{eK06.50-51}}{\hyperlink{oK06.50-51}{\color{Ochre}}}{Now the rule of three. If the intercalary months in a cycle give the omitted nights in a cycle, how many do these intercalary months of your choice give? By the rule of arithmetic bring them to one kind and multiply by the omitted days in a cycle. Or multiply the whole number of intercalary months you want and the numerator of the fraction separately by the omitted days in a cycle. Divide the product for the numerator by the Sun’s days in a cycle. Add the quotient to the number above and divide by the intercalary months in a cycle. The quotient gives the omitted days at the time you want.}
\Pr{\AtKey{eK06.52-55}}{\hyperlink{oK06.52-55}{\color{Ochre}}}{Or you can get them by canceling between two rules of three. If the Sun’s days in a cycle give the intercalary months, how many do the days you want give? That is one rule of three. Then again, if the intercalary months in a cycle give the omitted days in a cycle, how many do the intercalary months found by the first rule of three give? Here the intercalary months in a cycle are the multiplier in the first rule of three and the divisor in the second. Since multiplier and divisor are equal, they cancel. For the days you want the multiplier is the omitted days in a cycle and the divisor is the solar days in a cycle. The quotient gives the omitted days you want.}
\Pr{\AtKey{eK06.56-59}}{\hyperlink{oK06.56-59}{\color{Ochre}}}{\Leaf{194}You can also find intercalary months from the omitted days for the time you want. To the years and months you want add the intercalary months they give. Multiply by 30 and use two rules of three. If the lunar days in a cycle give the omitted days in a cycle, how many do the lunar days you want give? You get omitted days. That is one rule of three. Again, if the omitted days in a cycle give the intercalary months in a cycle, how many do the omitted days you want, worked out by the first rule of three, give? You get intercalary months.}
\Pr{\AtKey{eK06.60-62}}{\hyperlink{oK06.60-62}{\color{Ochre}}}{There the omitted days in a cycle were the multiplier in the first rule of three. Here they are the divisor. Since multiplier and divisor are equal, they cancel. The lunar days in a cycle are the divisor, the intercalary months in a cycle the multiplier. The result gives the intercalary months you want. Or else, as before, you may do the work by each rule of three separately.}
\Pr{\AtKey{eK06.63-66}}{\hyperlink{oK06.63-66}{\color{Ochre}}}{Now you can find any planets you want from the intercalary months too. For instance, if the intercalary months in a cycle give the revolutions of the planet you want, how many do the intercalary months you have chosen give? You get the revolutions and so on of the planet you want up to the moment the intercalary month falls due. Bring that same planet up to the time you want.}
\Pr{\AtKey{eK06.67-68}\Mk{mK06.67-68}{320}{320}{0}{0}}{\hyperlink{oK06.67-68}{\color{Ochre}}}{How? Multiply the revolutions of the planet you want by the intercalary month remainder and divide by the product of the intercalary months and the lunar days. You get revolutions and so on. Add them to the planet’s revolutions you got before from the intercalary months. That brings it up to the time the omitted night falls due. Now multiply the remainder for the omitted night by 60 and divide just by the lunar days. The quotient gives ghaṭikās. Then if 60 ghaṭikās give the daily motion of the planet you want, what do these ghaṭikās give? Add the quotient to the planet’s place you set down before. You have the planet’s place up to sunrise on the day you want.}
\Pr{\AtKey{eK06.73-74}}{\hyperlink{oK06.73-74}{\color{Ochre}}}{Now by the omitted days too. If the omitted days in a cycle give the revolutions of the planet you want, how many do the omitted days past give? You get the revolutions and so on of the planet you want up to the time the omitted night is over. From there bring it to sunrise on the day you want.}
\Pr{\AtKey{eK06.75-78}}{\hyperlink{oK06.75-78}{\color{Ochre}}}{How? Multiply the revolutions of the planet you want by the remainder for the omitted night and divide by the product of the omitted days in a cycle and the civil days. The quotient gives revolutions and so on. Add them to the revolutions and so on you got before. You have the planet at sunrise.}
\Lab{\AtKey{eK06.79}}{\Leaf{195}Here is a question:}
\VerseQe{\AtKey{eK06.80}}{Whoever can work out the extra months from the omitted days, or the omitted days from the extra months, or the planet he wants from the two, I will go and be his pupil.}
\Pr{\AtKey{eK06.81-84}}{\hyperlink{oK06.81-84}{\color{Ochre}}}{I have told you how to find the Sun and Moon from the two remainders for intercalary months and omitted lunar days. Now I will tell you how to find all the planets from the remainder for omitted days alone. Do it this way. Reduce the omitted days in a cycle by 60 and set down 418,043. First, to find the Sun, do the grinding. By what must we multiply these reduced omitted days so that, when we subtract the reduced revolutions of the Sun, the reduced civil days for the Sun divide what is left without remainder? The grinder we get is 87,617. In figures too, 87,617. Multiply the remainder for omitted days by this and divide by those very reduced civil days. The remainder here is the remainder of the Sun’s revolutions. That explains how to find the Sun.}
\Lab{\AtKey{eK06.90}}{Example:}
\VerseQe{\AtKey{eK06.91}}{The remainder from the omitted days is 20,751,576. From it give the remainder of the Sun’s revolutions and the place of the radiant Sun down to minutes.}
\Pr{\AtKey{eK06.92-95}}{\hyperlink{oK06.92-95}{\color{Ochre}}}{Remainder for omitted days, 20,751,576. We get 49,665 for the remainder of the Sun’s revolutions, and for the Sun 2 signs, 24 degrees, 58 minutes.}
\Pr{\AtKey{eK06.96-98}\Mk{mK06.96-98}{321}{321}{0}{0}}{\hyperlink{oK06.96-98}{\color{Ochre}}}{\Leaf{196}Find the grinder for the Moon just as before. By what must we multiply the reduced omitted days so that, when we subtract the reduced revolutions of the Moon, the reduced civil days divide what is left without remainder? By the rule of grinding we get the grinder 2,119,236. Find the Moon from the remainder for omitted days set in the example.}
\Pr{\AtKey{eK06.99-100}}{\hyperlink{oK06.99-100}{\color{Ochre}}}{Or start from the mean Sun. Turn its place, together with the revolutions already completed, into minutes and use the rule of three. If the Sun’s minutes in a cycle give the Moon’s revolutions in a cycle, how many do these minutes the Sun has traveled give? The quotient gives revolutions. Multiply the remainder by 12 and so on and you have the mean Moon. Or reduce the Sun’s minutes in a cycle by 21,600. Then the Sun’s revolutions are the divisor and the Moon’s revolutions the multiplier of the minutes the Sun has traveled. The result gives the minutes of the mean Moon.}
\Pr{\AtKey{eK06.102-103}}{\hyperlink{oK06.102-103}{\color{Ochre}}}{By the same principle you can find any planet you want from the Moon or from any other planet you choose. How? For the minutes the known planet has traveled, take the revolutions of the planet you want as the multiplier. Take the known planet’s minutes in a cycle or its revolutions as the divisor. The result gives revolutions or minutes.}
\Lab{\AtKey{eK06.104}}{Here is a question:}
\VerseQe{\AtKey{eK06.105}}{Whoever finds the Moon from the Sun and the star-planets from the Moon’s place by a method outside our system is called foremost among those who know time.}
\Pr{\AtKey{eK06.106}}{\hyperlink{oK06.106}{\color{Ochre}}}{So runs the question.}
\par\needspace{220pt}
\HeadC{s50}{The years of people, of the ancestors, and of the gods}{Verse 7}{The years of people, of the ancestors, and of the gods}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eK07.1}}{\hyperlink{oK07.1}{\color{Ochre}}}{To explain the length of a year for human beings, the ancestors, and the gods, he says:}
\VerseAr{\AtKey{eK07.2}}{रविवर्षं मानुष्यं तदपि त्रिंशद्गुणं भवति पित्र्यम्\Dn{}\\\relax पित्र्यं द्वादशगुणितं दिव्यं वर्षं विनिर्दिष्टम्\DDn\,७\DDn{}}{ravivarṣaṃ mānuṣyaṃ tad api triṃśadguṇaṃ bhavati pitryam\\\relax pitryaṃ dvādaśaguṇitaṃ divyaṃ varṣaṃ vinirdiṣṭam}{A year of the Sun is a year of human beings. Thirty of these are a year of the ancestors, and 12 years of the ancestors are what is called a year of the gods.}
\Pr{\AtKey{eK07.3-6}\Mk{mK07.3-6}{322}{322}{0}{0}}{\hyperlink{oK07.3-6}{\color{Ochre}}}{\Leaf{197}“A year of the Sun.” \emph{Raver varṣam}, “a year of the Sun,” gives \emph{ravivarṣam}. He has already given the measure of the Sun’s year in “The revolutions of the Sun are solar years.” The time it takes the Sun to travel through one revolution is a year of human beings. The very year that is the Sun’s is a year of human beings. “Thirty of these are a year of the ancestors.” Multiply that year of human beings by 30 and you have a year of the ancestors, since a month is a day and night for them. And he has said, “The ancestors for half a lunar month.”}
\Pr{\AtKey{eK07.10-12}}{\hyperlink{oK07.10-12}{\color{Ochre}}}{“And 12 years of the ancestors are what is called a year of the gods.” Multiply a year of the ancestors by 12 and you have one year of the gods, since a year of the ancestors is a month for the gods. In order, the years of human beings, the ancestors, and the gods are 1, 30, and 360 times a year of the Sun.}
\par\needspace{220pt}
\HeadC{s51}{The cycle of the planets and the day of Brahm\81\001}{Verse 8}{The cycle of the planets and the day of Brahmā}{}{}
\Pr{\AtKey{eK08.1}}{\hyperlink{oK08.1}{\color{Ochre}}}{To tell us the length of a cycle of the four ages and of Brahmā’s day he says,}
\VerseAr{\AtKey{eK08.2}}{दिव्यं वर्षसहस्रं ग्रहसामान्यं युगं द्विषट्कगुणम्\Dn{}\\\relax अष्टोत्तरं सहस्रं ब्राह्मो दिवसो ग्रहयुगानाम्\DDn\,८\DDn{}}{divyaṃ varṣasahasraṃ grahasāmānyaṃ yugaṃ dviṣaṭkaguṇam\\\relax aṣṭottaraṃ sahasraṃ brāhmo divaso grahayugānām}{A thousand years of the gods multiplied by twelve make the cycle common to the planets. A day of Brahmā lasts a thousand and eight cycles of the planets.}
\Pr{\AtKey{eK08.3-6}}{\hyperlink{oK08.3-6}{\color{Ochre}}}{Take the year of the gods just described and multiply it by twelve and by a thousand. That gives the cycle common to the planets. What is common to the planets? Their cycle. For all the planets together with their fast apogees are at the join of Pisces and Aries at the same time. That is why they have a cycle in common. It comes to 4,320,000 years. That is just the number of years in Kṛta, Tretā, Dvāpara, and Kali. On our reckoning all four quarters of the cycle last just as long as one another. The authors of the Purāṇas give them different lengths:}
\VerseQe{\AtKey{eK08.11}\Mk{mK08.11}{323}{323}{0}{0}}{They say the Kṛta age lasts 4,000 years. Its dawn lasts as many hundreds of years, and so does its twilight.}
\VerseQe{\AtKey{eK08.12}}{In each of the other three, with their dawns and their twilights, the thousands and the hundreds go down by one each time.}
\Pr{\AtKey{eK08.13-18}}{\hyperlink{oK08.13-18}{\color{Ochre}}}{The length of Kṛta is 1,728,000 years, that of Tretā 1,296,000, that of Dvāpara 864,000, and that of Kali 432,000. The sum is 4,320,000. \Leaf{198}Which is right here? Should we take Kṛta and the rest to be of different lengths, as the authors of the Purāṇas explain them, or of equal length, as our master teaches? “As we know them,” he says.}
\Pr{\AtKey{eK08.20-23}}{\hyperlink{oK08.20-23}{\color{Ochre}}}{If we accept the lengths of the quarters of a cycle given in the Purāṇas, the planets going at their mean rates would not all be at the join of Pisces and Aries at the same instant at the beginning of the Kali age. How so? I will tell you. The first three quarters of the cycle together come to 3,888,000 years. Work out the number of days elapsed from these years and follow the directions for calculating the mean planets. You do not find the mean planets all at the join of Pisces and Aries at the same instant. Even if you work out the motion of the planets for today by this very method, you do not get the motion of the planets you want.}
\Pr{\AtKey{eK08.24-25}\Mk{mK08.24-25}{324}{324}{0}{0}}{\hyperlink{oK08.24-25}{\color{Ochre}}}{If, on the other hand, Kṛta and the rest are of equal length, the three quarters together come to 3,240,000 years. Take that much time to have passed and everything we want works out. So he was quite right to say “as we know them.”}
\Pr{\AtKey{eK08.26-28}}{\hyperlink{oK08.26-28}{\color{Ochre}}}{“A day of Brahmā lasts a thousand and eight cycles of the planets.” By a cycle of the planets he means this very cycle common to the planets. Multiply it by 1,008 and you have the length of one day of Prajāpati.}
\Pr{\AtKey{eK08.29-30}}{\hyperlink{oK08.29-30}{\color{Ochre}}}{But here again he disagrees with those who follow the Purāṇas. How so? They say,}
\VerseQe{\AtKey{eK08.31}\Mk{mK08.31}{325}{325}{0}{0}}{Those who know that Brahmā’s day lasts a thousand cycles and that his night ends after a thousand cycles are the people who know day and night.}
\Pr{\AtKey{eK08.32-33}\Mk{mK08.32-33}{326}{326}{0}{0}}{\hyperlink{oK08.32-33}{\color{Ochre}}}{So they give a thousand cycles as the length of Brahmā’s day, whereas here we have 1,008 cycles of the four ages. Let us look into this. Those who follow the Purāṇas say, “They know that Brahmā’s day lasts a thousand cycles.” Yet they themselves say that the interval of a Manu is 71 cycles of the four ages and that fourteen Manus make up Brahmā’s day. But 71 times 14 falls short of a thousand. To say both that fourteen such intervals make up Brahmā’s day and that a thousand cycles of the four ages do so is to contradict oneself.}
\Pr{\AtKey{eK08.38-39}}{\hyperlink{oK08.38-39}{\color{Ochre}}}{\Leaf{199}By our reckoning the interval of a Manu is 72 cycles of the four ages and Brahmā’s day is 1,008. The calculation bears this out. But how do we know that the interval is 72 cycles of the four ages? It is stated in the gītikās.}
\VerseQe{\AtKey{eK08.40}\Mk{mK08.40}{327}{327}{0}{0}}{“A day of Ka, fourteen Manus. Cycles of a Manu, seventy-two.”}
\par\needspace{238pt}
\HeadC{s52}{The rise and the decline of a cycle}{Verse 9}{The rise and the decline of a cycle}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eK09.1}}{\hyperlink{oK09.1}{\color{Ochre}}}{To teach us how to tell the rise and the decline, the good times and the bad, he says:}
\VerseAr{\AtKey{eK09.2}\Mk{mK09.2}{328}{328}{0}{0}}{उत्सर्पिणी युगार्धं पश्चादपसर्पिणी युगार्धं च\Dn{}\\\relax मध्ये युगस्य सुषमाऽऽदावन्ते दुष्षमेन्दूच्चात्\DDn\,९\DDn{}}{utsarpiṇī yugārdhaṃ paścād apasarpiṇī yugārdhaṃ ca\\\relax madhye yugasya suṣamā’’dāv ante duṣṣamendūccāt}{The first half of a cycle is the rise, the half after it is the decline. In the middle of a cycle things are good, at the beginning and at the end they are bad, reckoned from the Moon’s apogee.}
\Pr{\AtKey{eK09.3-7}}{\hyperlink{oK09.3-7}{\color{Ochre}}}{The time when living beings gain in length of life, fame, strength, happiness, and the like is called “the rise.” It lasts “half a cycle.” \emph{Yugārdham} means half of a cycle. I have already said how long a cycle is. The rise lasts half that many years, 2,160,000. “The half after it is the decline.” With “after” he shows that the time of decline follows immediately on the time of the rise. We say “after” with reference to what has begun before. The time when living beings lose in length of life, fame, strength, happiness, and the like is called “the decline.” It takes up the latter half of the cycle, 2,160,000 years.}
\Pr{\AtKey{eK09.13-16}}{\hyperlink{oK09.13-16}{\color{Ochre}}}{And so, “In the middle of a cycle things are good, at the beginning and at the end they are bad, reckoned from the Moon’s apogee.” Within that first half come both good times and bad. “At the beginning and at the end” too. At the beginning things are good, at the end they are bad. Good times and bad times last a quarter of a cycle each. How do you know? From his saying “in the middle.” Half of half a cycle is a quarter of a cycle. Cycles differ from planet to planet, so he says “reckoned from the Moon’s apogee.” We are to take the times of rise and decline, the good times and the bad, from the cycle we work out from the Moon’s apogee.}
\Pr{\AtKey{eK09.22-25}}{\hyperlink{oK09.22-25}{\color{Ochre}}}{But why say “reckoned from the Moon’s apogee”? Didn’t he say it was a cycle all the planets shared? True. That is so. But each planet gives a different reduction, and so its cycle is different. The Sun, for instance, goes around 576 times, and its cycle, measured in days, is 210,389. The Moon’s cycle, measured in days, is 2,155,625. So too for the others.}
\par\needspace{98pt}
\Pr{\AtKey{eK09.29-30}}{\hyperlink{oK09.29-30}{\color{Ochre}}}{\Leaf{200}Then what makes a cycle? Here is the answer. A planet starts at the join of Pisces and Aries on the first day of the bright half of Caitra, when the Sun is half risen at Laṅkā. The time it takes to come back to the join of Pisces and Aries on the first day of the bright half of Caitra, with the Sun half risen at Laṅkā, is a cycle. It has also been said:}
\VerseQe{\AtKey{eK09.31}}{A planet that set out at the beginning of Aries at the start of the bright half of Caitra, with the Sun half risen at the equinox, reaches the end of Pisces under just the same conditions.}
\Pr{\AtKey{eK09.32-33}}{\hyperlink{oK09.32-33}{\color{Ochre}}}{How to bring cycles with different remainders to a single remainder was explained under the grinder, in the example beginning “A certain number leaves 1 over when divided by 2, and 2 over when divided by 3.” Or it may mean that we are to use the Moon’s apogee to find out how much has gone by and how much is still to come of the rise, the decline, the good times, and the bad. But how do we make out that we can tell this from the Moon’s apogee? By calculating with the grinder. For the remainder of the motion of the Moon’s apogee we take the revolutions of the Moon’s apogee as dividend and the years or days in a cycle as divisor. Here, for instance, is an example made up with actual quantities:}
\VerseQe{\AtKey{eK09.37}}{When the apogee of the lord of the nights has gone three signs, how much of the cycle has passed? Quickly work it out for me and give me the remainders in years and in days.}
\Pr{\AtKey{eK09.38}\Mk{mK09.38}{329}{329}{0}{0}}{\hyperlink{oK09.38}{\color{Ochre}}}{We get 3,240,000 for the remainder in years and 1,183,438,125 for the remainder in days.}
\Pr{\AtKey{eK09.39-42}}{\hyperlink{oK09.39-42}{\color{Ochre}}}{Or here is another way of taking it. “The first half of a cycle is the rise.” We call it \emph{utsarpiṇī} because it rises, \emph{utsarpati}. That is, it increases. What is it that rises? We must supply “the daily motion of a planet.” And how long does it go on rising? He says “half of a cycle.” The planets come together, \emph{yujyante}, in it. That is why it is called a cycle, \emph{yuga}. Here we take it to be the very circle of the stars, since it is on one and the same circle that a planet can come together with the other planets. Half of this cycle, “half a cycle,” is six signs. “The half after it is the decline.” After that the motion declines, again for just half a cycle, that is, for six signs.}
\Pr{\AtKey{eK09.49-52}}{\hyperlink{oK09.49-52}{\color{Ochre}}}{“In the middle of a cycle things are good.” “In the middle” of this cycle means in the interval between. Things are “good,” \emph{suṣamā}, when the motions counted from the beginning and from the end agree, that is, from the beginning of one quadrant and from the end of the other. “At the beginning and at the end” we find they are “bad,” \emph{duṣṣamā}. To complete the sentence supply “when taken the other way.”}
\Pr{\AtKey{eK09.53-55}\Mk{mK09.53-55}{330}{330}{0}{0}}{\hyperlink{oK09.53-55}{\color{Ochre}}}{\Leaf{201}But how are we to recognize a planet’s daily motions that rise, decline, agree, or disagree? To this he says “reckoned from the Moon’s apogee,” that is, from the Moon’s anomaly. Take the Moon. When its anomaly is 3 signs, 2 degrees, and 28 minutes, the daily motion begins to increase from the mean and goes on increasing until the anomaly comes to 6 signs. From that anomaly of 6 signs the daily motions that have increased decrease in reverse order until the anomaly comes to 8 signs, 27 degrees, and 32 minutes.}
\Pr{\AtKey{eK09.56-58}}{\hyperlink{oK09.56-58}{\color{Ochre}}}{These very motions, counted back from the end of the second quadrant, are equal. So things are good at the beginning and at the end. Or take “at the beginning and at the end” this way. The daily motions counted forward from the anomaly given for the second quadrant equal those counted backward from the anomaly given for the third. The same holds for the fourth and first quadrants. So things are good at the beginning and at the end. Otherwise they are bad.}
\Pr{\AtKey{eK09.59-60}\Mk{mK09.59-60}{331}{331}{0}{0}}{\hyperlink{oK09.59-60}{\color{Ochre}}}{Here the master has shown us the rise and the decline and the good and the bad by taking the Moon’s anomaly. Understand that the same rule applies to the other planets. For instance, when the Sun’s anomaly is 3 signs and 54 minutes, the Sun’s hypotenuse equals the Radius and its daily motion is the mean. When 8 signs, 29 degrees, and 6 minutes have passed, the hypotenuse again equals the Radius and the daily motion is the mean. For Mars and the others too the distance between the Earth and the star-planet comes to the Radius. He will tell us as much in the verse that begins “All the planets go around on the eccentric circles of their orbits.”}
\par\needspace{220pt}
\HeadC{s53}{When \81\000ryabha\9036\155a was twenty-three}{Verse 10}{When Āryabhaṭa was twenty-three}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eK10.1}}{\hyperlink{oK10.1}{\color{Ochre}}}{To tell us the time of his own birth, the master Āryabhaṭa says:}
\VerseAr{\AtKey{eK10.2}\Mk{mK10.2}{332}{332}{0}{0}}{षष्ट्यब्दानां षष्टिर्यदा व्यतीतास्त्रयश्च युगपादाः\Dn{}\\\relax त्र्यधिका विंशतिरब्दास्तदेह मम जन्मनोऽतीताः\DDn\,१०\DDn{}}{ṣaṣṭyabdānāṃ ṣaṣṭir yadā vyatītās trayaś ca yugapādāḥ\\\relax tryadhikā viṃśatir abdās tadeha mama janmano ‘tītāḥ}{When 60 times 60 years had passed, and three quarters of the cycle, 23 years had passed here since my birth.}
\Pr{\AtKey{eK10.3-6}}{\hyperlink{oK10.3-6}{\color{Ochre}}}{\Leaf{202}“60 times 60 years.” It means 60 years multiplied by 60. “When” they “had passed.” “When,” \emph{yadā}, means at the time at which. “Had passed,” \emph{vyatītāḥ}, means had gone by. “And three quarters of the cycle.” \emph{Yugapādāḥ} are the quarters of a cycle, and when three of these had passed, “23 years,” \emph{tryadhikā viṃśatir abdāḥ}. \emph{Tryadhikā} means three over, so 20 years and 3 over. “Then,” at that time, they “had passed here since my birth.”}
\Pr{\AtKey{eK10.14-15}\Mk{mK10.14-15}{333}{333}{0}{0}}{\hyperlink{oK10.14-15}{\color{Ochre}}}{Perhaps it was when he was explaining the treatise to Pāṇḍuraṅgasvāmin, Lāṭadeva, Niśaṅku, and the others that the master Āryabhaṭa said just this to them. Now we have a question to ask here. What good does it do to explain this? I will tell you. Once we know how much time has passed, it is easy to give the time for the Sun and the other planets, past or future.}
\Pr{\AtKey{eK10.16}}{\hyperlink{oK10.16}{\color{Ochre}}}{But we know how much time has passed because it has been handed on without a break.}
\Pr{\AtKey{eK10.17-20}}{\hyperlink{oK10.17-20}{\color{Ochre}}}{That won’t do. If he left it unsaid there would be a great deal to remember here. There is the number of years in three quarters of a cycle, 3,240,000, and there is what has passed of the Kali age. By giving a single statement he saves us the trouble of seeing to it that all that much is handed on without a break. We need only find out how much time has passed since the date of the master’s birth, by having that alone handed on without a break.}
\Pr{\AtKey{eK10.23-27}}{\hyperlink{oK10.23-27}{\color{Ochre}}}{I will give you another use for his saying “60 times 60 years.” What he has in mind is this. Work out the number of days elapsed from the beginning of the Kṛta age. Otherwise an additive comes in for the Moon’s apogee and node. If you count the days from the beginning of the Kṛta age, there is no additive at all for the Moon’s apogee or node. “From a Wednesday on, from the beginning of Aries, from sunrise at Laṅkā.” In counting the days, the days of the week begin with Wednesday.}
\Pr{\AtKey{eK10.28-31}}{\hyperlink{oK10.28-31}{\color{Ochre}}}{Nowadays, to make the calculations short, we count the days from the Kali age. The days of the week begin with Friday. The additive is 3 signs for the Moon’s apogee and 6 signs for Rāhu. In the case of the darkness, subtract from a revolution, since it goes the other way around. Or else add the darkness just as it comes out in the calculation to the true Moon for the time you want, and work out the latitude by the rule for telling south from north.}
\Pr{\AtKey{eK10.32-33}}{\hyperlink{oK10.32-33}{\color{Ochre}}}{Now to find a planet’s motion once you have the number of days elapsed. If the number of days in a cycle gives the revolutions of the planets stated in the gītikās, how many does this number of days give? The quotient is the revolutions completed. Multiply the remainder by 12 and so on and you have the mean planet in signs and so on.}
\Pr{\AtKey{eK10.34-37}\Mk{mK10.34-37}{334}{334}{0}{0}}{\hyperlink{oK10.34-37}{\color{Ochre}}}{The Romans work out the Sun by a subtraction for each year, and from that Sun they work out all the planets. We ought to show that here too. What we call the subtraction for each year is the time the Sun at sunrise still needs to cover what is left of its revolution, counting from the time the Sun is half risen on the first day of the bright half of Caitra.}
\Pr{\AtKey{eK10.38-39}}{\hyperlink{oK10.38-39}{\color{Ochre}}}{\Leaf{203}At the end of a cycle, if the measure and the wish are both the Sun’s revolutions in a cycle, the result is just the days. For any number of revolutions use the rule of three. If the Sun’s revolutions in a cycle give the count of civil days, what do the revolutions we want give? The quotient gives days. Multiply the remainder by 60 and so on for ghaṭikās and so on. We have the day count up to the moment the Sun completes its revolutions.}
\Pr{\AtKey{eK10.40}}{\hyperlink{oK10.40}{\color{Ochre}}}{From that subtract the count at the end of the year worked out up to the bright half of Caitra. That gives the times when the Sun completes its revolutions, reckoned from the beginning of the bright half of Caitra onward.}
\Pr{\AtKey{eK10.41-44}\Mk{mK10.41-44}{335}{335}{0}{0}}{\hyperlink{oK10.41-44}{\color{Ochre}}}{Or use the rule of three with the count of days at the end of the year. If the number of days in a cycle of four ages gives 4,320,000 revolutions of the Sun, how many does this count of days elapsed in Kali give? The quotient is the revolutions. From the remainder work out how far the Sun has gone or how far it has to go. Divide the quantity for what it has gone or has to go by the Sun’s revolutions in a cycle. The quotient is days. Multiply the remainder by 60 and so on for ghaṭikās and so on. These are the days and so on from the beginning of the bright half of Caitra forward or backward to the times when the Sun completes its revolutions. I gave a shorter way of doing this very subtraction for each year in my work on procedures. Here it is:}
\VerseQe{\AtKey{eK10.47}}{Multiply the years by 11 and also by 389/6,000. Always add the two products together. Divide by 30 and you have the months. The remainder on division gives the days.}
\VerseQe{\AtKey{eK10.48}\Mk{mK10.48}{336}{336}{0}{0}}{Multiply by 29 and take a 36th. Multiply again by 43 and take a part in 72,000. Add them together and divide by 1,125. The result, in days, is the lunar days that drop out.}
\VerseQe{\AtKey{eK10.49}}{Multiply the years by 149 and divide by 576. You get days and so on. Add these to the years multiplied by 10. I hold that these are what we call the days that come from the Sun.}
\VerseQe{\AtKey{eK10.50}\Mk{mK10.50}{337}{337}{0}{0}}{\Leaf{204}To the days that come from the Sun add the omitted days found here. Always subtract the intercalary months multiplied by 30. What is left is to be subtracted for the year. If you have subtracted too much, the rule is to add it.}
\par\needspace{98pt}
\Pr{\AtKey{eK10.51-52}}{\hyperlink{oK10.51-52}{\color{Ochre}}}{Once we have the subtraction for each year in this way, we work out the Sun from it. How? I said that there too:}
\VerseQe{\AtKey{eK10.53}}{Count the days from the first day of the bright half of Madhu, less the omitted days. Divide by 7. The remainder tells the weekday, beginning with the ruler of the year. From this too subtract the amount to be subtracted for the year. Take here only what equals or exceeds the amount that has dropped out, nothing else.}
\VerseQe{\AtKey{eK10.54}\Mk{mK10.54}{338}{338}{0}{0}}{Take a 70th of the days and so on, and also two fifths of the days as vighaṭikās. The body of the planet less both of these gives the Sun, Mercury, and Venus as stated.}
\Pr{\AtKey{eK10.55-59}}{\hyperlink{oK10.55-59}{\color{Ochre}}}{That gives the Sun. Now multiply the revolutions by 12 and add the signs the Sun has gone through. Then multiply by 30 and add the degrees. That gives the number of solar days elapsed. The Sun goes through as many degrees as there are solar days elapsed.}
\Pr{\AtKey{eK10.60-62}}{\hyperlink{oK10.60-62}{\color{Ochre}}}{Now to find how far all the planets go in a solar day. Multiply the solar years in a cycle by 360 to get the solar days in a cycle. If these days give the revolutions of the planet we want, how many does 1 solar day give? By the principle of the rule of three, the quotient gives the planet’s motion in revolutions.}
\Pr{\AtKey{eK10.63-65}\Mk{mK10.63-65}{339}{339}{0}{0}}{\hyperlink{oK10.63-65}{\color{Ochre}}}{To get signs, degrees, and minutes, the multipliers are 12, 30, and 60. Their product is 21,600. Now 21,600 divided by 21,600 is 1, and the solar days in a cycle divided by 21,600 give 72,000. So divide each planet’s own revolutions by 72,000 and you have the motions of the planets in a solar day. Here I write them down just as they come out. The Moon, 22 minutes and 389/3,000 of a minute. Mars, 31 minutes and 2,701/3,000 of a minute. Jupiter, 5 minutes and \Fr{22}{375} of a minute. Saturn, 2 minutes and 641/18,000 of a minute. Mercury’s apogee, 9 minutes and 451/3,600 of a minute. Venus, 37 minutes and 3,199/6,000 of a minute.}
\Pr{\AtKey{eK10.66-68}}{\hyperlink{oK10.66-68}{\color{Ochre}}}{\Leaf{205}Multiply the number of solar days elapsed by the motions of the planets in a solar day as I have just written them down. Add what you get by the rule of three with the minutes the Sun has gone through, and divide by 21,600. The remainder is the minutes the planet has gone through. There is just this difference. For the Moon add 13 times the Sun, for Mercury’s apogee 4 times the Sun, and for Venus’s apogee the Sun multiplied by 1. In my work on procedures I have also shown a shorter way to work out all the planets. Look for it there.}
\par\needspace{238pt}
\HeadC{s54}{The beginning of time}{Verse 11}{The beginning of time}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eK11.1}}{\hyperlink{oK11.1}{\color{Ochre}}}{To tell us how time begins to run and how it goes on without end, he says:}
\VerseAr{\AtKey{eK11.2}}{युगवर्षमासदिवसाः समं प्रवृत्तास्तु चैत्रशुक्लादेः\Dn{}\\\relax कालोऽयमनाद्यन्तो ग्रहभैरनुमीयते क्षेत्रे\DDn\,११\DDn{}}{yugavarṣamāsadivasāḥ samaṃ pravṛttās tu caitraśuklādeḥ\\\relax kālo ‘yam anādyanto grahabhair anumīyate kṣetre}{The cycle, the year, the month, and the day all began together, with the bright half of Caitra. This time, which has no beginning and no end, is inferred from the planets and the stars in space.}
\Pr{\AtKey{eK11.3-5}}{\hyperlink{oK11.3-5}{\color{Ochre}}}{\emph{Yugavarṣamāsadivasāḥ} is the cycle and the year and the month and the day. They “all began together,” that is, all at the same instant. From what point? He says “with the bright half of Caitra.” Caitra is a month. Take its bright half, and in that bright half take the very beginning, that is, the time the Sun is half risen. From that beginning of the bright half of Caitra, the cycle and the rest all began at the same instant.}
\Pr{\AtKey{eK11.6-7}}{\hyperlink{oK11.6-7}{\color{Ochre}}}{But if the cycle began with the bright half of Caitra, all of them would have begun together. So let him just say the cycle began with the bright half of Caitra.}
\par\needspace{98pt}
\Pr{\AtKey{eK11.8-9}}{\hyperlink{oK11.8-9}{\color{Ochre}}}{No, he says. Another treatise gives a different starting point for the years and the rest:}
\VerseQe{\AtKey{eK11.10}\Mk{mK11.10}{340}{340}{0}{0}}{In the first quarter of the asterism of the Vasus, the second of that of Aja, the third of Revatī, and the fourth of that of Yama,}\RunOn 
\VerseQe{\AtKey{eK11.11}}{\Leaf{206}in the first quarter of that of Soma, the second of Punarvasu, the third of that of the Serpents, and the fourth of that of Bhaga,}\RunOn 
\VerseQe{\AtKey{eK11.12}}{in the first quarter of that of Tvaṣṭṛ, the second of Viśākhā, the third of that of Indra, and the fourth of that of the Waters,}\RunOn 
\VerseQe{\AtKey{eK11.13}}{when Jupiter, the ruler of the years, rises from these places or at the end of the quarter, we have the first round.}
\Pr{\AtKey{eK11.14-16}\Mk{mK11.14-16}{341}{341}{0}{0}}{\hyperlink{oK11.14-16}{\color{Ochre}}}{So the years begin at a very different time. And once the years begin at a different time the months and the days too must begin at different times. Or you might say this. The men who compiled the collections gave all these different beginnings of the years with a view to telling what would come of them. People at large know nothing of this reckoning, nor do we find it in other systems. So we will take the beginning that is familiar both in other systems and to people at large.}
\Pr{\AtKey{eK11.20-22}\Mk{mK11.20-22}{342}{342}{0}{0}}{\hyperlink{oK11.20-22}{\color{Ochre}}}{That won’t do either. In Surāṣṭra, for instance, the year, the month, and the day begin on the first day of the bright half of Kārttika and end on the 15th of the dark half of Āśvayuja. In Magadha the year, the month, and the day begin on the first day of the dark half of Āṣāḍha and end on the 15th of the bright half of Āṣāḍha. The Arthaśāstra too says, “The working year has 354 days and nights. He should pay for it, short or full, closing it at the full moon of Āṣāḍha.” And Siṃharāja put this in the Sahasrākṣara:}
\VerseQe{\AtKey{eK11.25}\Mk{mK11.25}{343}{343}{0}{0}}{The cycle begins at sunrise at Laṅkā on the full moon of Āṣāḍha, on a Monday, when 44 years have passed since the time of the Śaka king.}
\Pr{\AtKey{eK11.26-27}}{\hyperlink{oK11.26-27}{\color{Ochre}}}{That settles it. He did have to say that the cycle and the rest began with the bright half of Caitra.}
\par\needspace{98pt}
\Pr{\AtKey{eK11.28}}{\hyperlink{oK11.28}{\color{Ochre}}}{Now we have to ask, didn’t Siṃharāja teach in his own system that the month ends with the bright half? Besides, everyone knows the month ends with the bright half. In the Horā too:}
\VerseQe{\AtKey{eK11.29}}{The ninth part occupied by the Moon tells the month, which is named after the end of its bright half.}
\Pr{\AtKey{eK11.30-31}}{\hyperlink{oK11.30-31}{\color{Ochre}}}{\Leaf{207}Here is the answer. What Siṃharāja said expresses his own view. He took the intercalary months and the omitted days to begin together and so reckoned a year from the full moon of Āṣāḍha through the 14th day. As for your saying “everyone knows the month ends with the bright half,” that isn’t so. Surely there are months in every country? And there are countries, Surāṣṭra for one, where people reckon months that end with the dark half. You quote this too:}
\VerseQe{\AtKey{eK11.36}}{The ninth part occupied by the Moon tells the month, which is named after the end of its bright half.}
\Pr{\AtKey{eK11.37-41}\Mk{mK11.37-41}{344}{344}{0}{0}}{\hyperlink{oK11.37-41}{\color{Ochre}}}{That too means quite something else. From the ninth part occupied by the Moon we are to tell the person asking which month it is. It agrees in name with the end of the bright half. For it is from the end of the bright half that we know the name of the month. When the Moon is with the Kṛttikās at that time, the month is Kārttika, and so on.}
\Pr{\AtKey{eK11.42}\Mk{mK11.42}{345}{345}{0}{0}}{\hyperlink{oK11.42}{\color{Ochre}}}{Besides, if the month ended with the bright half, the planets could never be at the join of Pisces and Aries at the end of a month or a year.}
\HeadD{Which half of the month comes first}
\par\needspace{98pt}
\Pr{\AtKey{eK11.43}\Mk{mK11.43}{346}{346}{0}{0}}{\hyperlink{oK11.43}{\color{Ochre}}}{On this point Yavaneśvara says:}
\VerseQe{\AtKey{eK11.44}}{When the month begins with the first day of the bright half, the Moon has little strength in the first ten days.}
\par\needspace{98pt}
\Pr{\AtKey{eK11.45-47}}{\hyperlink{oK11.45-47}{\color{Ochre}}}{So the month begins with the bright half. And when the month begins with the bright half, we can carry out what the Veda says. For this is what we read in the Veda:}
\VerseQe{\AtKey{eK11.48}\Mk{mK11.48}{347}{347}{0}{0}}{The very first night of the year is this one, the full moon of Phālguna that comes later.}
\Pr{\AtKey{eK11.49-50}}{\hyperlink{oK11.49-50}{\color{Ochre}}}{If a month began on the first day of the dark half, how could this later full moon belong to Phālguna? It would be the month of Caitra. Why? At the full moon of Phālguna the month of Phālguna would be over. Then the next full moon would belong to Caitra, since a month would begin with the first day of the dark half. \Leaf{208}So we think the month of Phālguna has not yet come to an end, since it says:}
\VerseQe{\AtKey{eK11.53}}{The full moon of Phālguna that comes later.}
\Lab{\AtKey{eK11.54-55}}{And again:}
\VerseQe{\AtKey{eK11.56}\Mk{mK11.56}{348}{348}{0}{0}}{He should set up the fire at the new moon of Vaiśākha. It coincides with Rohiṇī.}
\Pr{\AtKey{eK11.57-60}\Mk{mK11.57-60}{349}{349}{0}{0}}{\hyperlink{oK11.57-60}{\color{Ochre}}}{If we suppose the month ends with the bright half, there is no meeting of the Moon with Rohiṇī at the new moon of Vaiśākha. At the full moon of Caitra the Moon meets Citrā, and once that full moon of Caitra has passed it is the first day of Vaiśākha. Count from that first day with Svāti and the asterisms that follow it. The new moon meets Bharaṇī, not Rohiṇī. Perhaps it can, owing to the way the Moon moves on that occasion? No. You can gain or lose half an asterism or a whole one, never two asterisms.}
\Pr{\AtKey{eK11.63-64}}{\hyperlink{oK11.63-64}{\color{Ochre}}}{But if the month begins with the bright half, after the full moon of Vaiśākha comes the new moon of that very same Vaiśākha. Count from the first day of the dark half with Anurādhā and the asterisms that follow it, and the new moon can indeed meet Rohiṇī.}
\par\needspace{98pt}
\Pr{\AtKey{eK11.65}}{\hyperlink{oK11.65}{\color{Ochre}}}{Again:}
\VerseQe{\AtKey{eK11.66}\Mk{mK11.66}{350}{350}{0}{0}}{In the latter half of the month he enters the waters and the plants.}
\par\needspace{98pt}
\Pr{\AtKey{eK11.67-70}}{\hyperlink{oK11.67-70}{\color{Ochre}}}{That is how we read it in the Śatapatha. There the latter half is the dark half, not the bright. There is also this saying from the remembered teachings:}
\VerseQe{\AtKey{eK11.71}\Mk{mK11.71}{351}{351}{0}{0}}{Give the meal for the ancestors in the latter half of the month, or after the fourth day.}
\Pr{\AtKey{eK11.72-74}}{\hyperlink{oK11.72-74}{\color{Ochre}}}{\Leaf{209}Here, if the month began with the dark half, the first half would be the dark one and the latter the bright. Since the bright half would come last, we would have a rule to give the meal for the ancestors in the bright half itself, not in the dark. We want it in the dark half. So the month begins with the bright half. Hence “The cycle, the year, the month, and the day all began together, with the bright half of Caitra.”}
\Pr{\AtKey{eK11.75-79}}{\hyperlink{oK11.75-79}{\color{Ochre}}}{Here you must see for yourself what objection he has in mind. Since the cycle and the rest began with the bright half of Caitra, time itself would have a beginning. So he says “This time, which has no beginning and no end.” We spoke of this time in the form of the cycle and the rest and said that it began with the bright half of Caitra. It has no end and no beginning. We have assigned it a beginning and an end for everyday use.}
\Pr{\AtKey{eK11.80-81}}{\hyperlink{oK11.80-81}{\color{Ochre}}}{If time had a beginning, what would follow? He says that the round of birth and death would have a beginning. And we hold that this round has no beginning. So he is quite right to say “this time, which has no beginning and no end.”}
\Pr{\AtKey{eK11.82-84}\Mk{mK11.82-84}{352}{352}{0}{0}}{\hyperlink{oK11.82-84}{\color{Ochre}}}{But how do we assign it a beginning for everyday use? He says it “is inferred from the planets and the stars in space.” \emph{Grahabhāni} means the planets and the stars. From these planets and stars we infer the beginning and the end. The root given as “\emph{māṅ}, to measure” has the sense of measuring in the expression “inferring fire from smoke.” Here too, when he says “is inferred from the planets and the stars,” he means just measuring. We measure heaps of rice and the like by prasthas and the like, or saffron and the like by palas and the like. That is how it is with the planets and stars.}
\Pr{\AtKey{eK11.88-89}}{\hyperlink{oK11.88-89}{\color{Ochre}}}{When all the planets are together at the join of Pisces and Aries and in conjunction with the Earth, that is the beginning of a cycle. What conjunction can there be between the Earth and a planet when the two are so very far apart?}
\Pr{\AtKey{eK11.90-92}}{\hyperlink{oK11.90-92}{\color{Ochre}}}{There is nothing wrong with that. Since a conjunction in the primary sense is impossible, we take “conjunction” in a secondary sense. Where a planet appears to touch the Earth, there you have a conjunction of the Earth and the planet. That can happen at rising and setting, so we take either rising or setting.}
\par\needspace{98pt}
\Pr{\AtKey{eK11.93-95}}{\hyperlink{oK11.93-95}{\color{Ochre}}}{Others again give quite a different explanation of “is inferred from the planets and the stars.” We assign a beginning and an end to time by the planets and the asterisms. For instance:}
\VerseQe{\AtKey{eK11.96}\Mk{mK11.96}{353}{353}{0}{0}}{When Aṅgiras rises after his stay away from home, count the year of Jupiter from the month that goes with the asterism in which he rises.}
\Pr{\AtKey{eK11.97-98}}{\hyperlink{oK11.97-98}{\color{Ochre}}}{\Leaf{210}Here the beginning of a time is assigned by the course of Jupiter. People too say things like “We will set out at sunrise when Svāti has risen,” “He set out when Venus set,” “Dāruka left today when the Kṛttikās were in the middle of the sky.” “In space.” \emph{Kṣetra}, “space,” is the sphere of the stars. It is there in the sphere of the stars that we assign a beginning and an end by the course of the stars and the planets.}
\par\needspace{238pt}
\HeadC{s55}{All the planets go equally fast}{Verse 12}{All the planets go equally fast}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eK12.1}}{\hyperlink{oK12.1}{\color{Ochre}}}{To show that the planets move equally fast, he says:}
\VerseAr{\AtKey{eK12.2}}{षष्ट्या सूर्याब्दानां प्रपूरयन्ति ग्रहा भपरिणाहम्\Dn{}\\\relax दिव्येन नभःपरिधिं समं भ्रमन्तः स्वकक्ष्यासु\DDn\,१२\DDn{}}{ṣaṣṭyā sūryābdānāṃ prapūrayanti grahā bhapariṇāham\\\relax divyena nabhaḥparidhiṃ samaṃ bhramantaḥ svakakṣyāsu}{In 60 solar years the planets go through the circumference of the stars, and in a cycle of the gods through the circumference of the sky, all of them moving equally fast on their own orbits.}
\Pr{\AtKey{eK12.3-4}\Mk{mK12.3-4}{354}{355}{0}{0}}{\hyperlink{oK12.3-4}{\color{Ochre}}}{“In 60 solar years,” in 60 years of the Sun, the planets go all the way around the orbit of the stars. That is, each on its own orbit goes as many yojanas as there are in the orbit of the stars. But how many yojanas of the orbit of the stars do the planets cover in 60 solar years? I will tell you. 173,260,008. We haven’t seen this measure of the orbit of the stars. What then? Where did he give it? Here is the answer. “The Sun goes around at a 60th of the circumference of the stars.”}
\Pr{\AtKey{eK12.7-10}}{\hyperlink{oK12.7-10}{\color{Ochre}}}{But how does this alone tell us the planets go as many yojanas as there are in the orbit of the stars? If in 4,320,000 solar years the planets each make their own number of revolutions, how many do they make in 60 solar years? Divide by 60. The 60 give 1, and dividing these 4,320,000 solar years by 60 gives 72,000. Set down the quantities left after making the division in each case. Then again, if 1 revolution gives a planet’s own orbit, what does the distance it goes in 60 years give? With every planet you get the orbit of the stars.}
\Pr{\AtKey{eK12.11-14}}{\hyperlink{oK12.11-14}{\color{Ochre}}}{\Leaf{211}“In a cycle of the gods through the circumference of the sky.” \emph{Divyam}, “of the gods,” is what takes place in the sky, \emph{divi}. He means a cycle. But how does the word \emph{divya} stand for a cycle? Because the planets traveling in the sky meet in one place. So he called the cycle \emph{divya}. In that cycle they go through the circumference of the sky. \emph{Nabhaḥparidhiḥ} means the circumference of the sky, that is, the orbit of space.}
\Pr{\AtKey{eK12.15-18}}{\hyperlink{oK12.15-18}{\color{Ochre}}}{How can you say that? Don’t we hear that space extends for more yojanas than we can measure? How can it have an orbit of a definite number of yojanas? I will tell you. What we call space extends just as far as the Sun, the store of rays that makes the day, lights it up. Beyond that, space is immeasurable. In speaking of the orbit of space here he shows us just how far into space the rays of the Sun reach.}
\Pr{\AtKey{eK12.19-21}}{\hyperlink{oK12.19-21}{\color{Ochre}}}{“All of them moving equally fast.” That is, going around at equal speeds. Saturn goes just as many yojanas on its own orbit as the Moon goes on its orbit. For instance, if 1 revolution gives a planet’s own orbit, what do its revolutions in a cycle give? You get the orbit of space. Or else, if what the planet covers in 60 years gives the orbit of the stars, what do its own revolutions in a cycle give? You get the orbit of space. That is how the planets move equally fast in yojanas.}
\Pr{\AtKey{eK12.25}}{\hyperlink{oK12.25}{\color{Ochre}}}{Now to find the mean planets from their orbits. If in the civil days of a cycle all the planets moving equally fast on their own orbits go as many yojanas as there are in the orbit of space, how many do they go in 1 day? That gives the daily motion of all the planets in yojanas. So divide the orbit of space by the civil days and you have the planets’ daily motion in yojanas.}
\par\needspace{98pt}
\Pr{\AtKey{eK12.26-28}}{\hyperlink{oK12.26-28}{\color{Ochre}}}{Use this to work out the mean planets by breaking up the rule of three. If the yojanas in a planet’s own orbit give 1 revolution, what do the yojanas of its motion give? That gives its daily motion. Once more, if 1 day gives this motion, what does the number of days elapsed give? Here 1 is the multiplier in the first rule of three and the divisor in the other. The multiplier and divisor are equal and cancel. That leaves the yojanas of daily motion to multiply the number of days elapsed and the yojanas of the planet’s own orbit to divide by. The quotient gives revolutions and so on. It has also been said:}
\VerseQe{\AtKey{eK12.29}}{Divide the orbit of the sky by the civil days. The result is in yojanas. Multiply these by the days elapsed and divide by the orbit of the planet in question. You have revolutions and so on.}
\Pr{\AtKey{eK12.30-31}}{\hyperlink{oK12.30-31}{\color{Ochre}}}{Or multiply the orbit of space by the number of days elapsed and divide by the product of the planet’s own orbit and the civil days. That gives revolutions and so on.}
\par\needspace{220pt}
\HeadC{s56}{Small circles and great ones}{Verse 13}{Small circles and great ones}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eK13.1}}{\hyperlink{oK13.1}{\color{Ochre}}}{To show how the orbits of the planets moving equally fast are arranged, he says:}
\VerseAr{\AtKey{eK13.2}}{मण्डलमल्पमधस्तात् कालेनाल्पेन पूरयति चन्द्रः\Dn{}\\\relax उपरिष्टात् सर्वेषां महच्च महता शनैश्चारी\DDn\,१३\DDn{}}{maṇḍalam alpam adhastāt kālenālpena pūrayati candraḥ\\\relax upariṣṭāt sarveṣāṃ mahac ca mahatā śanaiścārī}{The Moon, the lowest of them all, goes around its small circle in a short time. Saturn, above them all, goes around its great circle in a long time.}
\Pr{\AtKey{eK13.3-4}}{\hyperlink{oK13.3-4}{\color{Ochre}}}{\Leaf{212}“Its small circle,” the lowest of them all. In a short time the Moon goes around the small circle that lies below all the others. “The lowest” by itself tells us the circle is small. He needn’t say “small.” How do we know the circle is small if he says just “the lowest”? I will tell you. The orbits lie one above another. Of orbits lying one above another, the one at the bottom is the smallest of all. So let him just say “the Moon below.”}
\Pr{\AtKey{eK13.9-10}}{\hyperlink{oK13.9-10}{\color{Ochre}}}{That won’t do. He will tell us that the orbits lie one above another where he says “below the stars are Saturn” and so on.}
\Pr{\AtKey{eK13.11}}{\hyperlink{oK13.11}{\color{Ochre}}}{But others say the Moon’s orbit is above them all. That is unreasonable. He tells us the Moon’s orbit is below all the planets. If it were above, when the Moon crosses a planet or a star we should see the points of light of the planets and the stars on the Moon, where the markings show the deer so clearly. And take the Sun. If the Moon were above it, the Sun would stand on our side of the Moon, and we should always see the side nearest us as a whole disk. We don’t see it as we would if it were above. So the Moon is below them all.}
\par\needspace{98pt}
\Pr{\AtKey{eK13.16}\Mk{mK13.16}{356}{356}{0}{0}}{\hyperlink{oK13.16}{\color{Ochre}}}{Others again, the followers of the Sugata, say the Sun and Moon have a single orbit:}
\VerseQe{\AtKey{eK13.17}\Mk{mK13.17}{357}{357}{0}{0}}{The Moon and the Sun are halfway up Meru and measure 50 and 51 yojanas. Midnight and setting, noon and rising come at one and the same time.}
\Pr{\AtKey{eK13.18-19}}{\hyperlink{oK13.18-19}{\color{Ochre}}}{This won’t work. If the Moon measures 50 yojanas and the Sun 51, why doesn’t the Sun look bigger? At full moon we see the two equally large, one half risen and the other half set. If you say the Sun looks no bigger because it is so far away, no. Then, of the Sun and Moon halfway up Mandara, it is the Sun that has got farther away. Besides, if the Sun and Moon lay on the same orbit there could be no eclipse of the Sun at all. And apart from the Moon there is no other Rāhu to cover the Sun. Even if the Moon were lower, the disk of the Sun is so large that the Sun could never be covered entirely. If you say the Moon never covers the Sun at all, I will explain that too further on.}
\Pr{\AtKey{eK13.25-27}}{\hyperlink{oK13.25-27}{\color{Ochre}}}{“The Moon goes around in a short time.” It completes the circuit in a “short” time, a little time. What circuit? That small circle that lies below. Above all the circles Saturn goes around its great circle in a long time. He has named these two planets, whose orbit circles are small and great. The same holds for the others. \Leaf{213}The Moon, for instance, goes around its circle in a little over 27 days, Mercury, Venus, and the Sun in a little under a year, Mars in a little under two years, Jupiter in a little under 12 years, and Saturn in a little under 30 years. That explains how these planets on different orbits move equally fast in yojanas.}
\Pr{\AtKey{eK13.32-34}}{\hyperlink{oK13.32-34}{\color{Ochre}}}{Now if they were on the same orbit and moved equally fast in yojanas, having started out at the beginning of a cycle they would never part company. And if their speeds in yojanas were different, when we worked out from the yojanas the minutes they go through, we would not get the minutes of motion we know for each of them. So for all their different orbits the planets do move equally fast in yojanas.}
\par\needspace{237pt}
\HeadC{s57}{Small signs and great signs}{Verse 14}{Small signs and great signs}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eK14.1}}{\hyperlink{oK14.1}{\color{Ochre}}}{Since orbits are small and great, you might wonder whether there are more or fewer signs, degrees, and minutes on them. To clear that up he says:}
\VerseAr{\AtKey{eK14.2}}{अल्पे हि मण्डलेऽल्पा महति महान्तश्च राशयो ज्ञेयाः\Dn{}\\\relax अंशाः कलास्तथैवं विभागतुल्याः स्वकक्ष्यासु\DDn\,१४\DDn{}}{alpe hi maṇḍale ‘lpā mahati mahāntaś ca rāśayo jñeyāḥ\\\relax aṃśāḥ kalās tathaivaṃ vibhāgatulyāḥ svakakṣyāsu}{On a small circle the signs are small, on a great circle they are great, and so are the degrees and the minutes. On their own orbits the divisions are the same.}
\Pr{\AtKey{eK14.3-4}}{\hyperlink{oK14.3-4}{\color{Ochre}}}{On a small circle the signs are small, on a great circle they are great. So too the degrees and minutes. It is only in the way the circle is divided that they are alike. Take a small circle or a great one. A sign is \Fr{1}{12} of the circle, a degree is \Fr{1}{360} of it, and a minute is 1/21,600 of it, since the circle of the lights is the same on each of their orbits.}
\par\needspace{220pt}
\HeadC{s58}{The order of the orbits}{Verse 15}{The order of the orbits}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eK15.1}}{\hyperlink{oK15.1}{\color{Ochre}}}{To teach us the order in which the orbits lie above and below one another, he says:}
\VerseAr{\AtKey{eK15.2}\Mk{mK15.2}{358}{358}{0}{0}}{भानामधः शनैश्चरसुरगुरुभौमार्कशुक्रबुधचन्द्राः\Dn{}\\\relax एषामधश्च भूमिर्मेधीभूता खमध्यस्था\DDn\,१५\DDn{}}{bhānām adhaḥ śanaiścarasuragurubhaumārkaśukrabudhacandrāḥ\\\relax eṣām adhaś ca bhūmir medhībhūtā khamadhyasthā}{Below the stars are Saturn, Jupiter, Mars, the Sun, Venus, Mercury, and the Moon, and below these is the Earth, in the middle of space, like the stake on a threshing floor.}
\Pr{\AtKey{eK15.3-6}}{\hyperlink{oK15.3-6}{\color{Ochre}}}{The “stars” are the lights beginning with Aśvinī. Below them is Saturn, below Saturn in turn is Jupiter, then Mars, and so on. “And below these is the Earth.” The Earth is below all these, the stars and the rest. “Like the stake on a threshing floor.” The word \emph{bhūta} has many senses. Here take it in the sense of \emph{iva}, “like.” The Earth stands like the stake on a threshing floor. “In the middle of space.” \emph{Kha} is space. Its middle is \emph{khamadhya}, the middle of space. What stands there is \emph{khamadhyastha}, “in the middle of space.” “And below these is the Earth.”}
\Pr{\AtKey{eK15.13-14}\Mk{mK15.13-14}{359}{359}{0}{0}}{\hyperlink{oK15.13-14}{\color{Ochre}}}{\Leaf{214}Here is an objection. When the planets and the stars are in the half of the circle we can see, the Earth is below them. When they are in the other houses, those of love, enemies, children, home, brothers, and wealth, how is the Earth below them? It would be above them. That isn’t the way to understand it. For everyone like us the Earth is below and space is above. So the planets are always above and the Earth below. And he will say:}
\VerseQe{\AtKey{eK15.18}\Mk{mK15.18}{360}{360}{0}{0}}{Just as the head of a kadamba flower is thick with blossoms on every side, so is the globe of the Earth with all living beings, those born in water and those born on land.}
\Pr{\AtKey{eK15.19}\Mk{mK15.19}{361}{361}{0}{0}}{\hyperlink{oK15.19}{\color{Ochre}}}{Others take quite a different view of this arrangement. They take the host of stars, Saturn, Jupiter, Mars, the Sun, Venus, Mercury, and the Moon to lie one above the other in that order and to move equally fast. For instance, in the time the stars go around their small circle, Saturn and the rest cannot get all the way around their great circles. So we see them lagging behind, in the order of their orbit circles. I have shown the answer to that already, in the passage beginning “If it were above, when the Moon crosses a planet or a star we should see the points of light of the planets and the stars on the Moon, where the markings show the deer so clearly.”}
\Pr{\AtKey{eK15.21-24}}{\hyperlink{oK15.21-24}{\color{Ochre}}}{Others think the host of stars, Saturn, Jupiter, Mars, the Sun, Venus, Mercury, and the Moon are all on one and the same orbit, but differ in speed in the order just given. So the swift stars gain a little on one that moves a little slower, and a great deal on one that moves much slower. They gain a little on Saturn because it is a little slower, and a great deal on the Moon because it is very slow.}
\Pr{\AtKey{eK15.25-27}}{\hyperlink{oK15.25-27}{\color{Ochre}}}{Here too, if the planets and the rest are heading east, a planet seen in Aśvinī, as the swift stars heading east overtake it, would next be seen in Revatī, not in Bharaṇī. And even when retrograde, being on the move in the opposite direction, a planet seen in Aśvinī would be seen in Bharaṇī itself. If we suppose the planets and the rest head west, even then, when retrograde, a planet seen in Aśvinī would be seen in Bharaṇī, since it is going the other way.}
\Pr{\AtKey{eK15.28-31}}{\hyperlink{oK15.28-31}{\color{Ochre}}}{Nor could there be any difference in parallax among bodies on the same orbit. Besides, they could never cover one another’s disks. Nor can you account for an eclipse of a planet if they are on the same orbit. So he was quite right to say “below the stars are Saturn” and so on.}
\par\needspace{238pt}
\HeadC{s59}{The rulers of the hours and of the days}{Verse 16}{The rulers of the hours and of the days}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eK16.1}}{\hyperlink{oK16.1}{\color{Ochre}}}{To tell us who rules the hours of time and the days, he says:}
\VerseAr{\AtKey{eK16.2}\Mk{mK16.2}{362}{362}{0}{0}}{सप्तैते होरेशाः शनैश्चराद्या यथाक्रमं शीघ्राः\Dn{}\\\relax शीघ्रक्रमाच्चतुर्था भवन्ति सूर्योदयाद्दिनपाः\DDn\,१६\DDn{}}{saptaite horeśāḥ śanaiścarādyā yathākramaṃ śīghrāḥ\\\relax śīghrakramāc caturthā bhavanti sūryodayād dinapāḥ}{These seven, beginning with Saturn and each faster than the one before, are the rulers of the hours. In the order of speed, every fourth of them is the ruler of a day, beginning at sunrise.}
\Pr{\AtKey{eK16.3-5}\Mk{mK16.3-5}{363}{365}{0}{0}}{\hyperlink{oK16.3-5}{\color{Ochre}}}{Though these planets beginning with Saturn move equally fast, each looks faster than the one before, since each circle is smaller than the one before. Those very planets rule the hours in that order. For instance, once Saturn’s hour is over it is Jupiter’s hour, then Mars’s, then the Sun’s, and so on. \Leaf{215}So from sunrise up to the time the Sun is half set there are 12 hours. From then, with the Sun half set, until it is half risen there are 12 more. That makes 24 hours in a day and night. What we call an hour of time is the time it takes half of the sign on the ascendant to rise. Each day we are to reckon the hours beginning with the ruler of the day. And Sphujidhvaja Yavaneśvara has said:}
\VerseQe{\AtKey{eK16.12}}{The Sun, Venus, Mercury, the Moon, Saturn, Jupiter, and Mars rule the hours by day and by night, in order beginning with the ruler of that day. There are 6 times 4 such hours.}
\Pr{\AtKey{eK16.13-14}\Mk{mK16.13-14}{366}{366}{0}{0}}{\hyperlink{oK16.13-14}{\color{Ochre}}}{Count in this way from the ruler of the day at sunrise. At the very moment the Sun is half risen the next day, the fourth in the order of speed is the ruler of that next day. The ruler of the day is the fourth in the order of speed given in “below the stars are Saturn” and so on. For instance, the Sun, fourth from Saturn, rules the day, the Moon is fourth from the Sun, Mars from the Moon, and so on. Find the rulers of the months and the rulers of the years in this same order. How? The ruler on the first day is the ruler of the month and the ruler of the year.}
\Pr{\AtKey{eK16.17-19}}{\hyperlink{oK16.17-19}{\color{Ochre}}}{“The rulers of the days, beginning at sunrise.” \emph{Sūryodaya} means the rising of the Sun. He has left something unsaid here, and we have to supply it. “Sunrise” means the time the Sun is half risen.}
\Pr{\AtKey{eK16.20-21}}{\hyperlink{oK16.20-21}{\color{Ochre}}}{Why? Even if he named a part of the disk, we could not pin down the time that measures off a part of that size. Half risen is easy to tell because it has a clear mark, so we take the Sun half risen. Or else, when nothing is specified we take the middle. So we begin with the Sun half risen and go on to the next time it is half risen.}
\par\needspace{98pt}
\Pr{\AtKey{eK16.22-24}}{\hyperlink{oK16.22-24}{\color{Ochre}}}{Some people here think the weekday begins when the Sun is half set. That is unreasonable, for it has been said:}
\VerseQe{\AtKey{eK16.25}\Mk{mK16.25}{367}{367}{0}{0}}{All this was darkness, unrecognized, with no mark to tell it by, beyond reasoning, beyond knowing, as if fast asleep on every side.}
\Pr{\AtKey{eK16.26-28}}{\hyperlink{oK16.26-28}{\color{Ochre}}}{Then there were no inhabited lands and no circle of the lights, so the practice of reckoning weekdays and the like had yet to begin. From the moment the one with a thousand rays came forth, people began reckoning weekdays and the like. So he was quite right to say “the rulers of the days, beginning at sunrise.”}
\par\needspace{220pt}
\HeadC{s60}{Orbit and eccentric circle}{Verse 17}{Orbit and eccentric circle}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eK17.1}}{\hyperlink{oK17.1}{\color{Ochre}}}{We don’t yet know on which circle these planets go around. To settle that he says:}
\VerseAr{\AtKey{eK17.2}}{कक्ष्याप्रतिमण्डलगा भ्रमन्ति सर्वे ग्रहाः स्वचारेण\Dn{}\\\relax मन्दोच्चादनुलोमं प्रतिलोमं चैव शीघ्रोच्चात्\DDn\,१७\DDn{}}{kakṣyāpratimaṇḍalagā bhramanti sarve grahāḥ svacāreṇa\\\relax mandoccād anulomaṃ pratilomaṃ caiva śīghroccāt}{All the planets go around on their orbits and their eccentric circles, each at its own pace, forward from the slow apogee and backward from the fast apogee.}
\Pr{\AtKey{eK17.3}}{\hyperlink{oK17.3}{\color{Ochre}}}{\Leaf{216}\emph{Kakṣyāpratimaṇḍala} is the eccentric circle of the orbit. They go on it, so they are called \emph{kakṣyāpratimaṇḍalagāḥ}, “going on the eccentric circles of their orbits.”}
\Pr{\AtKey{eK17.4-5}}{\hyperlink{oK17.4-5}{\color{Ochre}}}{Or else \emph{kakṣyāpratimaṇḍale} are the orbit and the eccentric circle. They go on those two, so they are called \emph{kakṣyāpratimaṇḍalagāḥ}, “going on the orbit and the eccentric circle.” Here the mean planets go on the orbit and the true planets on the eccentric circle.}
\Pr{\AtKey{eK17.6-7}}{\hyperlink{oK17.6-7}{\color{Ochre}}}{Or else the word \emph{kakṣyāpratimaṇḍala} stands for the place where the orbit and the eccentric circle meet. They go to that place, so they are called \emph{kakṣyāpratimaṇḍalagāḥ}, “going to the meeting of the orbit and the eccentric circle.”}
\Pr{\AtKey{eK17.8-11}}{\hyperlink{oK17.8-11}{\color{Ochre}}}{Since there is more than one way to take the word apart, you may wonder which to accept. Here is the answer. We accept the one that says \emph{kakṣyāpratimaṇḍale} are the orbit and the eccentric circle and \emph{kakṣyāpratimaṇḍalagāḥ} means going on those two. Why? Because it gives the sense we want and it expresses the senses of the other ways of taking it apart too. The mean planets go on the orbit since the daily motion of each is always the same, and the true planets go on the eccentric circle since theirs changes from day to day.}
\Pr{\AtKey{eK17.12-13}}{\hyperlink{oK17.12-13}{\color{Ochre}}}{But which planets are mean and which are true? Surely there is only one Sun, only one Moon, only one Mars, and so on. If we admit both mean and true we shall have two of each planet. That isn’t what we understand by a mean planet and a true planet. What then? The expression “mean planet” stands for the motion of the mean planet, and “true planet” for the motion of the true planet. Take a man who asks a maker of calendars, “What is the Sun?” The maker of calendars tells him “1 sign, 15 degrees, 30 minutes.”}
\Pr{\AtKey{eK17.16}}{\hyperlink{oK17.16}{\color{Ochre}}}{But then the one who asks the question and the one who answers it would each have two things in mind.}
\Pr{\AtKey{eK17.17-21}}{\hyperlink{oK17.17-21}{\color{Ochre}}}{There is nothing wrong with that. The mean motion is a way of working out the true motion. Otherwise, since the true motion is irregular, we could never know it. And just so, we imagine a mean planet to get to know the eccentric circle. From the point where the distance between the Earth and this star-planet equals the Radius, the planet lies above or below the orbit circle.}
\Pr{\AtKey{eK17.22-25}\Mk{mK17.22-25}{368}{368}{0}{0}}{\hyperlink{oK17.22-25}{\color{Ochre}}}{Now which point is that? Here is the answer. In the third operation, when the slow anomaly is in the second quadrant at 3 signs, 2 degrees, and 50 minutes, Jupiter’s hypotenuse for the slow apogee equals the Radius. In the fourth operation, when the fast anomaly is 3 signs, 5 degrees, and 20 minutes, the hypotenuse for the fast apogee equals the Radius. Here the distance between the Earth and the star-planet equals the Radius. From this point on the distance between the Earth and the star-planet grows less every day.}
\Pr{\AtKey{eK17.26-27}}{\hyperlink{oK17.26-27}{\color{Ochre}}}{\Leaf{217}By the same reasoning work out where the distance between the Earth and each of the other star-planets equals the Radius. “All the planets go around, each at its own pace.” The words explain themselves. “Forward from the slow apogee.” In \emph{mandoccāt}, “from the slow apogee,” the fifth case gives the cause. So we explain it as “forward because of the slow apogee,” since the slow apogee gives us no way to tell when the planet goes retrograde.}
\par\needspace{98pt}
\Pr{\AtKey{eK17.31-34}}{\hyperlink{oK17.31-34}{\color{Ochre}}}{“And backward from the fast apogee.” Backward because of the fast apogee, since we can tell from the fast apogee when a planet goes retrograde. But how do we tell that from the fast apogee? I will tell you. When the fast anomaly is in the second quadrant all the planets go retrograde. When the fast anomaly is in the third quadrant they have the motion that follows retrogression. It has been said:}
\VerseQe{\AtKey{eK17.35}\Mk{mK17.35}{369}{369}{0}{0}}{Subtract the planets from their fast planets. At 4, 6, and 8 in turn, the motion is retrograde, very retrograde, and then curving back the other way.}
\Pr{\AtKey{eK17.36-37}}{\hyperlink{oK17.36-37}{\color{Ochre}}}{But there is also this more exact procedure. Here it is. When tomorrow’s planet is equal to today’s, retrogression begins. Or when today’s planet is equal to yesterday’s, that too is the beginning of retrogression. When, in the third quadrant, tomorrow’s planet is greater than today’s, retrogression ends. Or when, in the third quadrant, today’s planet is greater than yesterday’s, that too is the end of retrogression. When a planet turns back through many minutes, its motion is very retrograde.}
\Pr{\AtKey{eK17.43}\Mk{mK17.43}{370}{370}{0}{0}}{\hyperlink{oK17.43}{\color{Ochre}}}{But how is it that mathematicians know how to do this from the fast apogee alone and not from the slow apogee? Here is the answer. The planets depend on the Sun for their rising and setting, their retrograde motion and the motion that follows it. If so, what about Mercury and Venus? Their fast apogee is something else, and their mean planet is the Sun. Here too it is by the Sun alone that we can tell when they rise and set. But as the two have one and the same mean planet, we find out about their retrograde motion some other way.}
\Pr{\AtKey{eK17.47-50}\Mk{mK17.47-50}{371}{372}{0}{0}}{\hyperlink{oK17.47-50}{\color{Ochre}}}{Or else, there is no rule laid down to limit the means we use to work out the true motion, such things as high and low, the mean, and the circumference. Means have only one task, to bring about what we are after. So this whole procedure by which we work out the true motion of the planets is untrue. Through what is untrue one comes to what is true. Physicians, for instance, practice puncturing and other such work on lotus stalks and the like. Barbers practice shaving on pots and such things. Those versed in the science of the offerings practice the offerings and the like with a dry offering. Grammarians tell us what words are by means of bases, endings, changes, insertions, the dropping of sounds, changes of place, and so on.}
\Pr{\AtKey{eK17.53-54}}{\hyperlink{oK17.53-54}{\color{Ochre}}}{Here too astronomers tell us the true motion of the planets by working with the mean, the slow and fast apogees, their circumferences, Sines, arcs, bases, uprights, hypotenuses, and so on. So we have no quarrel with means that are untrue when all they are meant to do is bring us to the truth.}
\Pr{\AtKey{eK17.55-57}}{\hyperlink{oK17.55-57}{\color{Ochre}}}{Now what do these planets go around for day after day? In ordinary life when somebody goes around, he goes around for a reason. Besides, we never see anybody who keeps going without a break the way these star-planets go around, anyone we could bring in as an example to go by.}
\par\needspace{98pt}
\Pr{\AtKey{eK17.58-59}}{\hyperlink{oK17.58-59}{\color{Ochre}}}{\Leaf{218}Here is the answer. At the beginning of the coming forth, they say, the honored Prajāpati told the planets, “Go around among the groups beginning with Aries to bring living beings the good and bad that come to them.” Sphujidhvaja Yavaneśvara has said:}
\VerseQe{\AtKey{eK17.60}\Mk{mK17.60}{373}{373}{0}{0}}{They say that Prajāpati, the one who arranges everything, wanting to bring forth living beings, first took up a resolve. Having brought forth his own body, the source of the 12 limbs, he first brought forth the host of stars.}
\VerseQe{\AtKey{eK17.61}}{From them he brought forth the groups beginning with Aries, and from these others again by dividing them in various ways. Hence the mighty one who guides the host of stars holds the power to determine whether living beings come to be or cease to be. And so on.}
\Pr{\AtKey{eK17.62-64}\Mk{mK17.62-64}{374}{374}{0}{0}}{\hyperlink{oK17.62-64}{\color{Ochre}}}{Or else we infer the thing from the word. We hear other words too that express motion here. Take this example. With the rule “\emph{pathaḥ ṣkan},” the suffix \emph{ṣkan} after the word for road, still in force, by “\emph{pantho ṇa nityam},” the suffix \emph{ṇa} after the word for road in the sense of “always,” we get the word \emph{pāntha}, “wayfarer,” in the sense “one who is always going along the road.” Here in this world we see nobody going along the road without a break. So these planets alone are the wayfarers. Nor does this word apply to something that has no existence, as do the words “a hare’s horn,” “a tortoise’s hair,” and “the son of a barren woman.” So we are quite right to say we infer the thing from the word. The planets are the wayfarers.}
\Pr{\AtKey{eK17.68-69}}{\hyperlink{oK17.68-69}{\color{Ochre}}}{Or here is another way of taking it. “Forward from the slow apogee and backward from the fast apogee.” “From the slow apogee,” since the result we get from the slow anomaly by the method of the eccentric circle increases day by day. Where? At the slow apogee itself, since we hear of no other. Hence “forward from the slow apogee.” “And backward from the fast apogee,” since the result we get by the method of the eccentric circle is always decreasing. From what? From the fast apogee itself, since we hear of no other. Hence “and backward from the fast apogee.”}
\par\needspace{237pt}
\HeadC{s61}{Where the eccentric circle has its center}{Verse 18}{Where the eccentric circle has its center}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eK18.1}}{\hyperlink{oK18.1}{\color{Ochre}}}{\Leaf{219}We have said that the true planets go around on the eccentric circle. To show us what it is he says:}
\VerseAr{\AtKey{eK18.2}}{कक्ष्यामण्डलतुल्यं स्वं स्वं प्रतिमण्डलं भवत्येषाम्\Dn{}\\\relax प्रतिमण्डलस्य मध्यं घनभूमध्यादतिक्रान्तम्\DDn\,१८\DDn{}}{kakṣyāmaṇḍalatulyaṃ svaṃ svaṃ pratimaṇḍalaṃ bhavaty eṣām\\\relax pratimaṇḍalasya madhyaṃ ghanabhūmadhyād atikrāntam}{Each of them has its own eccentric circle, as large as the orbit circle. The center of the eccentric circle lies away from the center of the solid Earth.}
\Pr{\AtKey{eK18.3-5}}{\hyperlink{oK18.3-5}{\color{Ochre}}}{“As large as the orbit circle.” \emph{Kakṣyāmaṇḍalatulyam} means equal to the orbit circle in size. I explained the measure of the orbit circle in the rule “The Moon’s signs, 12 to a revolution.” “Its own eccentric circle.” \emph{Svaṃ svam} means each its very own. Each “of them,” of these planets, has its own eccentric circle. “The center of the eccentric circle.” Its middle, its center, lies away from the center of the solid Earth. The Earth, \emph{bhū}, is solid, \emph{ghana}, and so is called \emph{ghanabhū}, “the solid Earth.” The middle of that solid Earth is \emph{ghanabhūmadhya}. \emph{Ghanabhūmadhyāt} means “from the center of the solid Earth.” “Lies away,” \emph{atikrāntam}, means it has come out and lies above it.}
\Pr{\AtKey{eK18.11-12}}{\hyperlink{oK18.11-12}{\color{Ochre}}}{For instance, set up the orbit circle upright from east to west, of whatever size you have chosen, marked off into 360 degrees. Take another circle just like it, above and below the orbit circle at the distance I will give. The circle that you fasten on the sphere at the two points where they meet, to the east and to the west, is called the eccentric circle. That explains the orbit and the eccentric circle.}
\par\needspace{238pt}
\HeadC{s62}{The circle of high and low}{Verse 19}{The circle of high and low}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eK19.1}}{\hyperlink{oK19.1}{\color{Ochre}}}{To tell us how far apart the orbit and the eccentric circle are, he says:}
\VerseAr{\AtKey{eK19.2}}{प्रतिमण्डलभूविवरं व्यासार्धं स्वोच्चनीचवृत्तस्य\Dn{}\\\relax वृत्तपरिधौ ग्रहास्ते मध्यमचाराद् भ्रमन्त्येवम्\DDn\,१९\DDn{}}{pratimaṇḍalabhūvivaraṃ vyāsārdhaṃ svoccanīcavṛttasya\\\relax vṛttaparidhau grahās te madhyamacārād bhramanty evam}{The distance between the eccentric circle and the Earth is the radius of the planet’s own circle of high and low. On the circumference of the circle the planets go around with their mean motion.}
\Pr{\AtKey{eK19.3-5}}{\hyperlink{oK19.3-5}{\color{Ochre}}}{\emph{Pratimaṇḍalabhūvivaram} is “the distance between the eccentric circle and the Earth,” the distance between the eccentric circle and the circle of the Earth. “The radius of the planet’s own circle of high and low.” The circle of high and the circle of low together make \emph{uccanīcavṛttam}, “the circle of high and low.” \emph{Svoccanīcavṛttam} is the planet’s own circle of high and low. The radius of that planet’s own circle of high and low is the distance between the eccentric circle and the Earth.}
\Pr{\AtKey{eK19.6}\Mk{mK19.6}{375}{375}{0}{0}}{\hyperlink{oK19.6}{\color{Ochre}}}{For instance, under the heading “In halves of 9 degrees, the slow circle,” he says “of the Moon is 7.” The Moon’s circle of high and low comes to 7 halves of 9 degrees. That means it measures 31\,\Fr{1}{2} degrees. We get the radius of each by the rule of three. If the circumference given in the rule beginning “Four more than 100, times 8” gives a radius of 10,000, what does a circumference of 31\,\Fr{1}{2} degrees give? We get 5 degrees and 1 minute, rounding up because the fraction is more than half.}
\Pr{\AtKey{eK19.9}}{\hyperlink{oK19.9}{\color{Ochre}}}{\Leaf{220}For the Sun too, the slow circle is 3 halves of 9 degrees, that is, 13\,\Fr{1}{2} degrees. By the rule of three we get half the diameter of its own circle, 2 degrees and 9 minutes, again rounding up because the fraction is more than half. Or if a circumference of 360 degrees gives a radius of 3,438 minutes, what does the circumference of high and low give? We get for the Moon a radius of high and low of 301 minutes, the last one again for a fraction of more than half. In the same way for the Sun we get 129. Now lay off the distance between the centers of the orbit and the eccentric circle in degrees or in minutes. So much for the Sun and the Moon.}
\Pr{\AtKey{eK19.14}\Mk{mK19.14}{376}{376}{0}{0}}{\hyperlink{oK19.14}{\color{Ochre}}}{It is different for the others. Since the circles differ for the even and the odd quadrants, and for the slow and the fast apogee, there would be the danger of having to admit many eccentric circles. So further on he will say “the distance between the Earth and a star-planet.” “The circumference of the circle” is the orbit circle. On that circumference the planets go around with their mean motion. It follows from the sense that they go around on the eccentric circles with their true motion.}
\par\needspace{237pt}
\HeadC{s63}{Forward and backward}{Verse 20}{Forward and backward}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eK20.1}}{\hyperlink{oK20.1}{\color{Ochre}}}{To show us how to find a planet’s daily motion and tell when it turns back and when it goes forward again, he says:}
\VerseAr{\AtKey{eK20.2}}{यः शीघ्रगतिः स्वोच्चात् प्रतिलोमगतिः स्ववृत्तकक्ष्यायाम्\Dn{}\\\relax अनुलोमगतिर्वृत्ते मन्दगतिर्यो ग्रहो भवति\DDn\,२०\DDn{}}{yaḥ śīghragatiḥ svoccāt pratilomagatiḥ svavṛttakakṣyāyām\\\relax anulomagatir vṛtte mandagatir yo graho bhavati}{A planet that is faster than its own apogee goes backward on its own circle in the orbit. A planet that is slower goes around forward on the circle.}
\Pr{\AtKey{eK20.3-4}\Mk{mK20.3-4}{377}{377}{0}{0}}{\hyperlink{oK20.3-4}{\color{Ochre}}}{One whose motion is fast is \emph{śīghragati}. It is fast, \emph{śīghragati}, and it is its own apogee, \emph{svocca}. That gives us \emph{śīghragatiḥ svoccam}, its own fast apogee. The planet that goes backward goes backward from this fast apogee of its own, \emph{śīghragatiḥ svoccāt}. By “its own apogee” we are to understand the daily motion of its own fast apogee.}
\Pr{\AtKey{eK20.5-9}}{\hyperlink{oK20.5-9}{\color{Ochre}}}{If you cannot subtract this daily motion of the fast apogee from the true mean daily motion found from the Sine at the end of the planet’s own anomaly, subtract the other way around. Subtract that very true mean daily motion, found from the Sine at the end of its own anomaly, from the daily motion of its own fast apogee. Then we say that the motion of its own apogee is fast. And by “backward” we are to understand the minutes left when you subtract the other way around. Now we have the sense of the words taken apart. One whose motion is backward is \emph{pratilomagati}, one that “goes backward.”}
\Pr{\AtKey{eK20.10-12}\Mk{mK20.10-12}{378}{378}{0}{0}}{\hyperlink{oK20.10-12}{\color{Ochre}}}{\Leaf{221}I will tell you how to find this daily motion, right from the beginning. Take the Sine at the end of the slow anomaly, found in order or in reverse order, and multiply it by the minutes of the planet’s own mean daily motion. Multiply again by the circumference at the time and divide by 18,000. Halve the quotient and, according to the quadrant of the anomaly, add it to the minutes of the planet’s mean daily motion or subtract it from them. Subtract the result from the minutes of daily motion of its own fast apogee.}
\Pr{\AtKey{eK20.13-16}}{\hyperlink{oK20.13-16}{\color{Ochre}}}{Multiply the remainder by the Sine at the end of its own fast anomaly, taken in order or in reverse order, and multiply by the circumference for the fast apogee at the time. Divide by 18,000. Multiply the quotient by the Radius and divide by its own hypotenuse. According to the quadrant of the anomaly, add half the quotient to the minutes of the planet’s mean daily motion or subtract it from them.}
\Pr{\AtKey{eK20.17-19}\Mk{mK20.17-19}{379}{379}{0}{0}}{\hyperlink{oK20.17-19}{\color{Ochre}}}{Now take what you have after this addition or subtraction and do the third operation. Multiply the Sine at the end of the slow anomaly, taken in order or in reverse order, by the circumference at the time and divide by 18,000. According to the quadrant of the slow anomaly, add the whole quotient to the minutes of the planet’s mean daily motion or subtract it from them. What you have after adding, or what is left after subtracting, is the true mean daily motion in minutes. Keep these minutes as they are and subtract them from the minutes of daily motion of the planet’s own fast apogee.}
\Pr{\AtKey{eK20.20-24}}{\hyperlink{oK20.20-24}{\color{Ochre}}}{Take the remainder and do the fourth operation. Multiply the Sine at the end of the fast anomaly, taken in order or in reverse order, by the circumference at the time and divide by 18,000. Multiply the quotient by the Radius and divide by the hypotenuse. If what you get is to be added, add it to the minutes of true mean daily motion. You now have the planet’s true daily motion. But if it is to be subtracted and you cannot subtract it from the true mean daily motion, the planet goes backward. Subtract the minutes of true mean daily motion themselves the other way around. What is left is the retrograde daily motion. It is in this sense that the verse says:}
\VerseQe{\AtKey{eK20.26}}{A planet that is faster than its own apogee goes backward on its own circle in the orbit.}
\Pr{\AtKey{eK20.27}}{\hyperlink{oK20.27}{\color{Ochre}}}{“Goes backward” means that it goes retrograde.}
\Pr{\AtKey{eK20.28-31}}{\hyperlink{oK20.28-31}{\color{Ochre}}}{“Goes around forward on the circle.” It goes forward. When the minutes found from the fast apogee by the Sine at the end of the fast anomaly have been subtracted from the minutes of true mean daily motion, the planet is going forward again. The word “forward” stands for the minutes of difference. So the sense tells us how to take the word apart. One whose motion is forward is \emph{anulomagati}, one that “goes forward.” And since it goes only a little way, he calls it “slower.”}
\par\needspace{220pt}
\HeadC{s64}{Which way the circles go}{Verse 21}{Which way the circles go}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eK21.1}}{\hyperlink{oK21.1}{\color{Ochre}}}{He gives another way of finding the true places of the planets:}
\VerseAr{\AtKey{eK21.2}}{अनुलोमगानि मन्दाच्छीघ्रात् प्रतिलोमगानि वृत्तानि\Dn{}\\\relax कक्ष्यामण्डललग्नस्ववृत्तमध्ये ग्रहो मध्यः\DDn\,२१\DDn{}}{anulomagāni mandāc chīghrāt pratilomagāni vṛttāni\\\relax kakṣyāmaṇḍalalagnasvavṛttamadhye graho madhyaḥ}{From the slow apogee the circles go forward, from the fast apogee they go backward. The mean planet is in the middle of its own circle, which is fixed to the orbit circle.}
\Pr{\AtKey{eK21.3-6}}{\hyperlink{oK21.3-6}{\color{Ochre}}}{\Leaf{222}One that goes forward is \emph{anulomagati}, one that has forward motion. He has told us where it starts, “from the slow,” that is, from the mean planet, counting from the slow apogee already spoken of. Then here too, to go on in the same way, it ought to be from the mean planet, counting from the fast apogee. No, he says, “from the fast apogee they go backward.” The starting point is the other way around.}
\Pr{\AtKey{eK21.7-10}}{\hyperlink{oK21.7-10}{\color{Ochre}}}{The “circles” that go backward from the fast apogee, that move the other way, are the circumferences. Here he also calls them circumferences because the word “circle” is used for a part of a circle. Take the arcs belonging to the Sines of the slow and fast anomalies. The arcs that come from the slow anomaly grow in the forward order, those from the fast anomaly in reverse order. Hence “From the slow apogee the circles go forward, from the fast apogee they go backward.”}
\par\needspace{98pt}
\Pr{\AtKey{eK21.11-12}}{\hyperlink{oK21.11-12}{\color{Ochre}}}{But how can the circles, the arcs belonging to the Sines of the slow and fast anomalies, have forward and backward \emph{gati}, “motion”? Because \emph{gati} can also say what state a thing is in. For instance:}
\VerseQe{\AtKey{eK21.13}}{The heart of a living creature grows tender at the thought “There is a way out for me.” Yet the cart, like an ox, goes on bearing the load it has taken up, day and night.}
\Lab{\AtKey{eK21.14}}{And again:}
\VerseQe{\AtKey{eK21.15}\Mk{mK21.15}{380}{380}{0}{0}}{There are three ways wealth can go. Give it away, enjoy it, or lose it. For the man who neither gives nor enjoys, it goes the third way.}
\Pr{\AtKey{eK21.16}}{\hyperlink{oK21.16}{\color{Ochre}}}{So it is the very arcs that go with the Sines that have backward and forward motion.}
\Pr{\AtKey{eK21.17-20}\Mk{mK21.17-20}{381}{381}{0}{0}}{\hyperlink{oK21.17-20}{\color{Ochre}}}{Now there is a question to ask here. The arcs belonging to the Sines for the slow apogee increase from the slow apogee, those for the fast apogee decrease from the fast apogee. How do we know this? Because the teaching has been handed on without a break. Or again, “It is from the explanation that we learn which sense is meant. The fact that we are in doubt does not make it any less a rule.” Or else, since we hear the slow apogee and the fast apogee named, we understand just those two apogees. We hear of no other.}
\Pr{\AtKey{eK21.21-23}}{\hyperlink{oK21.21-23}{\color{Ochre}}}{\Leaf{223}I will show you by working it out how this sense fits the rule in the āryā verse. From the planet you want subtract its slow apogee. What is left, in signs and so on, is reckoned from the slow apogee. We got it on the orbit circle. We transfer it to the eccentric circle, for it is on the eccentric circle that the true planet goes around.}
\Pr{\AtKey{eK21.24-28}\Mk{mK21.24-28}{382}{382}{0}{0}}{\hyperlink{oK21.24-28}{\color{Ochre}}}{So the arc that starts from that slow apogee counts for little on a great circle. “On a great circle the signs are great, and so are the degrees and the minutes.” On a small eccentric circle the very same arc counts for much more, because the unit of measure is small. Measure rice or the like with a large measure and it comes to a small number of prasthas or whatever the measure is. Measure the same rice with a small measure and it comes to a large number of prasthas. So it is here too.}
\Pr{\AtKey{eK21.29}}{\hyperlink{oK21.29}{\color{Ochre}}}{But how do you measure on the eccentric circle an arc you got on the orbit circle? Here is how. Reckon how many quadrants the arc has passed through. With the Sines of the base and upright for the present quadrant, do this. “The center of the eccentric circle lies away from the center of the solid Earth.” So in the first and fourth quadrants add the distance between the eccentric circle and the Earth to the upright. In the second and third subtract it.}
\HeadD{Drawing the eccentric circle}
\Pr{\AtKey{eK21.30-33}}{\hyperlink{oK21.30-33}{\color{Ochre}}}{To show this, mark the center of a circle on level ground. Open your compasses to a radius of any length you please and draw a circle. Draw the east–west and north–south lines of the circle. From its center lay out a string as long as the Sine of the greatest result, toward the slow apogee in the south. With the compasses open to the radius of the orbit circle draw a circle there. This is called the eccentric circle. In the first and fourth quadrants it lies above the orbit circle, in the second and third below it.}
\Pr{\AtKey{eK21.34-36}}{\hyperlink{oK21.34-36}{\color{Ochre}}}{The Cosine that we have is the one we got on the orbit circle. It measures the distance between the orbit circle and the Earth. So in the first and fourth quadrants the upright falls short of the eccentric circle by just the distance between the eccentric circle and the Earth. That is why we add it. In the second and third quadrants the upright goes just that far past the eccentric circle. That is why we subtract it. Now we have the upright on the eccentric circle.}
\Pr{\AtKey{eK21.37-39}\Mk{mK21.37-39}{383}{383}{0}{0}}{\hyperlink{oK21.37-39}{\color{Ochre}}}{If you cannot subtract the distance between the eccentric circle and the Earth from the Cosine, subtract the Cosine from that distance. That gives the length of the upright on the eccentric circle. Take the square root of the sum of the squares of the upright so found and the Sine of the base. That is the hypotenuse.}
\Pr{\AtKey{eK21.40-44}\Mk{mK21.40-44}{384}{384}{0}{0}}{\hyperlink{oK21.40-44}{\color{Ochre}}}{\Leaf{224}If you want it exact, repeat until nothing changes, for what the eye sees changes as the hypotenuse of the eccentric circle grows or shrinks. If a hypotenuse of the eccentric circle equal to the Radius gives the distance between the eccentric circle and the Earth as stated, what does this hypotenuse of the eccentric circle give? Add what you get to the original Cosine or subtract it. Take the square root of the sum of the squares of this and the Sine of the base. That is the hypotenuse. With this find the distance between the eccentric circle and the Earth again, and go on until nothing changes.}
\Pr{\AtKey{eK21.45-46}}{\hyperlink{oK21.45-46}{\color{Ochre}}}{With the hypotenuse that no longer changes, use the inverse rule of three. If we get this Sine of the base for the orbit circle with the Radius for half its diameter, what do we get with this hypotenuse found on the eccentric circle? Since it is the inverse rule of three, the Radius is the multiplier, the hypotenuse the divisor. The quotient is the Sine of the base on the eccentric circle.}
\Pr{\AtKey{eK21.47-51}}{\hyperlink{oK21.47-51}{\color{Ochre}}}{If the slow anomaly is in the first quadrant, add the arc of that Sine to the slow apogee and you have the true planet. In the second quadrant we found the base by subtracting from 6 signs. So subtract the arc from 6 signs and add what is left to the slow apogee. In the third quadrant the base lies beyond half a circle. So add its arc together with half a circle to the slow apogee. In the fourth quadrant the base is what was left when we subtracted from 12 signs. So subtract the arc from a circle and add what is left to the slow apogee. This gives the true planet for a planet that has no fast apogee.}
\Pr{\AtKey{eK21.52-55}}{\hyperlink{oK21.52-55}{\color{Ochre}}}{For those that do have a fast apogee I will tell you what else to do. For both slow and fast apogees, multiply the Radius by the circumference made true by applying the shift of the circumference, and divide by 80. The quotient is the distance between the eccentric circle and the Earth. Use the operation with the slow apogee that I have just given to find the result for the slow apogee. Now you have the planet corrected by the whole of it.}
\Pr{\AtKey{eK21.56-58}}{\hyperlink{oK21.56-58}{\color{Ochre}}}{Take half the difference between the planet so found and the mean planet. Add this half to the mean planet if the planet found from the slow apogee is greater than the mean. Subtract it if it is smaller. That is the correction for the slow apogee. It is just this operation that the words “For Saturn, Jupiter, and Mars, at the slow apogee half is subtracted or added first” tell us to do.}
\Pr{\AtKey{eK21.59-60}}{\hyperlink{oK21.59-60}{\color{Ochre}}}{How? “For Saturn, Jupiter, and Mars,” \emph{śanigurukujeṣu}, means for mean \emph{Manda}, \emph{Āra}, and \emph{Guru}, that is, for Saturn, Mars, and Jupiter as found by calculating their mean places. “Half is subtracted or added first.” Half of what is subtracted or added? The teaching has been handed on without a break, so we take it to be the difference between the planet found from the slow apogee and the mean planet. Is half of this added to or subtracted from the mean planet in the operation with the slow apogee that we have already worked out? This operation is known to apply to the slow and fast apogees alike. Why? Because he repeats no particular qualification.}
\Pr{\AtKey{eK21.63-65}}{\hyperlink{oK21.63-65}{\color{Ochre}}}{\Leaf{225}Here is how. Subtract the mean planet, corrected by half the result as we have just seen, from the planet’s fast apogee. Take the Sine and Cosine according to the quadrant of the anomaly. Multiply the Radius by the true circumference for the planet’s own fast apogee and divide by 80. Take the quotient, the distance between the eccentric circle and the Earth, and make the correction just as before. From that find the hypotenuse. Here there is no arriving at a value that stays the same, so the operation of repeating until nothing changes does not apply.}
\Pr{\AtKey{eK21.66-69}}{\hyperlink{oK21.66-69}{\color{Ochre}}}{Now multiply the Sine of the base by the Radius and divide by the hypotenuse. If the fast anomaly is in the first quadrant, subtract the arc of the quotient from the fast apogee. In the second quadrant subtract it from 6 signs and subtract the remainder from the fast apogee. In the third subtract the arc together with half a circle, in the fourth what is left when you subtract the arc from 12 signs, for he says, “From the fast apogee they go backward.” This gives the planet corrected by the whole result for the fast apogee. As before, take half the difference between this and the planet found from the slow apogee. Add it to the planet found from the slow apogee or subtract it, on the very same understanding as before.}
\Pr{\AtKey{eK21.70-73}\Mk{mK21.70-73}{385}{385}{0}{0}}{\hyperlink{oK21.70-73}{\color{Ochre}}}{Keep what you have found with the slow and fast apogees as it is. Subtract the slow apogee from it and work out the slow correction just as before. Take the full difference between this planet found from the slow apogee and the twice-corrected planet you kept as it is. Subtract it from the mean if the planet found from the slow apogee is less than the twice-corrected one, and add it to the mean if it is greater. Subtract the planet so obtained from the fast apogee. What you get by the familiar operation with the fast apogee will be the true planet. I gave this very operation in brief in my account of the operations:}
\VerseQe{\AtKey{eK21.75}}{Anyone who knows how should apply the method of the eccentric circle here too. At the slow apogee do as before. From the fast apogee subtract it.}
\VerseQe{\AtKey{eK21.76}}{Subtract the arc itself, or subtract it from half a circle and subtract the remainder from the fast apogee. In the two remaining quadrants take the arc together with half a circle and what is left when you subtract it from a circle.}
\VerseQe{\AtKey{eK21.77}}{Multiply the Radius by the true circle and divide by 80. Subtract the quotient from the upright or add it, according to the quadrant, and work out the hypotenuse as before. Take half the difference between the planet found from the slow apogee and its mean. If the one found from the slow apogee is greater, add this half to the mean planet. If smaller, subtract it.}
\VerseQe{\AtKey{eK21.78}}{\Leaf{226}Work it out again from the fast apogee. Halve the difference between the two results and apply it as before to the planet found the first time.}
\VerseQe{\AtKey{eK21.79}}{For the planet so obtained work it out once more from the slow apogee. There is this difference in dealing with the planet found from the slow apogee. I will tell you what it is.}
\VerseQe{\AtKey{eK21.80}}{Take the difference between the planet found by applying the slow correction to the planet found twice and the planet found twice. Apply it as before to the mean. The planet then found with the fast correction is the true planet.}
\Pr{\AtKey{eK21.81-82}}{\hyperlink{oK21.81-82}{\color{Ochre}}}{He names Saturn, Jupiter, and Mars to indicate the planets that have a fast apogee. So we do this for Mercury and Venus too.}
\Pr{\AtKey{eK21.83-87}}{\hyperlink{oK21.83-87}{\color{Ochre}}}{“In the middle of its own circle, which is fixed to the orbit circle.” What is fixed to the orbit circle is \emph{kakṣyāmaṇḍalalagna}, “fixed to the orbit circle.” What is fixed there? \emph{Svavṛttamadhya}, “the middle of its own circle,” the center of its own circular ring. It is both “fixed to the orbit circle” and “the middle of its own circle.” Together we have \emph{kakṣyāmaṇḍalalagnasvavṛttamadhya}. The form \emph{kakṣyāmaṇḍalalagnasvavṛttamadhye} means “in” that middle fixed to the orbit circle.}
\Pr{\AtKey{eK21.88-90}}{\hyperlink{oK21.88-90}{\color{Ochre}}}{“The mean planet.” The mean planet is in the middle of its own circle, which is fixed to the orbit circle. What this says is that where the orbit and the eccentric circle meet, the mean planet there is itself the true planet.}
\HeadD{Another explanation of the circles}
\Pr{\AtKey{eK21.91-93}}{\hyperlink{oK21.91-93}{\color{Ochre}}}{Now others explain it differently. \emph{Anulomagāni}, “they go forward,” means things that travel forward. What things? The “circles,” that is, the circumferences. “From the slow apogee.” The circles of the slow apogee go forward starting from the slow apogee, because the slow anomaly increases day by day. “From the fast apogee they go backward.” The circles of the fast apogee go backward starting from the fast apogee, because the fast anomaly decreases day by day.}
\Pr{\AtKey{eK21.98}}{\hyperlink{oK21.98}{\color{Ochre}}}{Here is a question. How does the slow anomaly increase day by day and how does the fast anomaly decrease day by day? Here is the answer. When you subtract the slow apogee from the planet, the amounts traversed in the slow anomaly increase. When you subtract the fast apogee from the planet, the amounts traversed in the fast anomaly decrease.}
\Pr{\AtKey{eK21.99-102}}{\hyperlink{oK21.99-102}{\color{Ochre}}}{\Leaf{227}But then you cannot subtract the fast apogee from the planet, since it is greater. Well, add a circle and subtract it. The order is to subtract revolutions from revolutions, signs from signs, degrees from degrees, minutes from minutes. Now to begin with, you cannot even subtract the revolutions of the fast apogee from the revolutions of the planet. Where will you get that revolution you are to add so as to subtract the fast apogee? So by the reasoning of the calculation even the fast circles go forward.}
\Pr{\AtKey{eK21.103-106}}{\hyperlink{oK21.103-106}{\color{Ochre}}}{But the master said “the circles go backward” to save work. What work does it save? You are free to choose. If you can subtract the planet from the fast apogee, subtract the planet from the fast apogee. When you can subtract the fast apogee from the planet, subtract the fast apogee from the planet.}
\Pr{\AtKey{eK21.107-109}}{\hyperlink{oK21.107-109}{\color{Ochre}}}{Quite true. But then the way of taking the Sine and the circumference breaks down. Subtract the fast apogee from the planet and you have one way of taking the Sine and one way of taking the circumference. At that very same instant, subtract the planet from the fast apogee and you have quite another Sine and quite another circumference. Suppose you say that when you have subtracted the planet from the fast apogee, what is the first quadrant counts as the fourth, the second as the third, the third as the second, and the fourth as the first. That would take more working out. So subtract the slow apogee from the planet, and the planet from the fast apogee. The slow and fast circles do go in order and in reverse order respectively.}
\Pr{\AtKey{eK21.113-117}}{\hyperlink{oK21.113-117}{\color{Ochre}}}{“Fixed to the orbit circle,” \emph{kakṣyāmaṇḍalalagnaḥ}. The circle of the orbit is the “orbit circle.” Or else it is both the orbit and a circle, hence “orbit circle.” \emph{Kakṣyāmaṇḍalalagnaḥ} means “fixed to that orbit circle.” What is? “The mean planet.” “In the middle of its own circle.” The circle that belongs to it is \emph{svavṛtta}, “its own circle.” This takes in the slow circle and the fast circle alike. The center of its own slow circle and of its own fast circle is “the middle of its own circle.” There we have the planet’s mean place, and it is fastened to the orbit circle.}
\Pr{\AtKey{eK21.123-126}}{\hyperlink{oK21.123-126}{\color{Ochre}}}{Fasten the planet’s own circle so that its center lies on the orbit circle. On its own circle picture the Sine as lying just as it does on the orbit circle. How? On the orbit circle the arc whose Sine we take is \Fr{1}{96} of the circle. Here too take the Sine of an arc of \Fr{1}{96} of the circle. For instance, start from the apogee and use the rule of three with the Sine and Cosine. If these are the Sine and Cosine for a circumference of 360, what are they for the circumference of the circle of high and low? Or else, if these are the Sine and Cosine for the Radius, what are they for the radius of the circle of high and low, which equals the greatest result? You get the Sine and Cosine of the circle of high and low.}
\Pr{\AtKey{eK21.130-133}}{\hyperlink{oK21.130-133}{\color{Ochre}}}{In the first and fourth quadrants the length found for the upright lies above the Radius. So add it to the Radius. In the second and third quadrants it runs short of the Radius, so subtract it from the Radius. This gives the upright. The square root of the sum of the squares of the base and upright is the hypotenuse. That is how we get the hypotenuse for both slow and fast.}
\par\needspace{238pt}
\HeadC{s65}{What is added and what is subtracted}{Verse 22}{What is added and what is subtracted}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eK22.1}}{\hyperlink{oK22.1}{\color{Ochre}}}{\Leaf{228}To tell us what to subtract and what to add for the planets, he says:}
\VerseAr{\AtKey{eK22.2}}{क्षयधनधनक्षयाः स्युर्मन्दोच्चाद् व्यत्ययेन शीघ्रोच्चात्\Dn{}\\\relax शनिगुरुकुजेषु मन्दादर्धमृणं धनं भवति पूर्वे\DDn\,२२\DDn{}}{kṣayadhanadhanakṣayāḥ syur mandoccād vyatyayena śīghroccāt\\\relax śanigurukujeṣu mandād ardham ṛṇaṃ dhanaṃ bhavati pūrve}{From the slow apogee on it is subtracted, added, added, subtracted; from the fast apogee on it is the other way around. For Saturn, Jupiter, and Mars, half of what comes from the slow apogee is subtracted or added first.}
\Pr{\AtKey{eK22.3-7}}{\hyperlink{oK22.3-7}{\color{Ochre}}}{“Subtracted, added, added, subtracted.” \emph{Kṣayadhanadhanakṣayāḥ} is \emph{kṣaya}, subtraction, and \emph{dhana}, addition, and \emph{dhana}, addition, and \emph{kṣaya}, subtraction. Take these subtractions and additions for the quadrants in the order given. That is, in the first quadrant subtract, in the second add, in the third add again, and in the fourth subtract. So much for the order starting with subtraction.}
\Pr{\AtKey{eK22.8-10}}{\hyperlink{oK22.8-10}{\color{Ochre}}}{And where do we begin counting the quadrants? He says, “from the slow apogee.” That is, with the planet reckoned from the slow apogee. Why? In \emph{mandoccāt}, “from the slow apogee,” the ending of the fifth case marks the point from which to count. So by “from the slow apogee” we are to understand the planet reckoned from the slow apogee.}
\Pr{\AtKey{eK22.11-13}}{\hyperlink{oK22.11-13}{\color{Ochre}}}{How are we to know this planet reckoned from the slow apogee? There is nothing here to find out at all. However far the planet is ahead of the slow apogee, that is how far we are to reckon the planet from the slow apogee. So to find this out we subtract the slow apogee from the planet. The remainder in signs and so on gives us the planet reckoned from the slow apogee. From this take the Sine in order in the first quadrant. Find its result by the rule of three. If this is the Sine for a circumference of 360, what is it for the circumference of the planet we want? That gives the result. This is the whole rule of three.}
\Pr{\AtKey{eK22.17-20}\Mk{mK22.17-20}{386}{386}{0}{0}}{\hyperlink{oK22.17-20}{\color{Ochre}}}{Reduce 360, the circumference, by half of 9 and you have 80. For the degrees of the planet’s own circumference you have the number given by the syllables as stated. So when we multiply the Sine by that circumference, 80 is the divisor. The number in the syllables for the planet’s own circumference is the multiplier. The result you get is to be subtracted. In the second quadrant the Sine is taken in reverse order, so the result from the Versed Sine is added. In the third quadrant the Sine is again taken in order, so the result from the Sine in order is added. In the fourth quadrant the Sine is taken in reverse order, so the result from the Versed Sine is subtracted.}
\Pr{\AtKey{eK22.24-26}}{\hyperlink{oK22.24-26}{\color{Ochre}}}{When the slow anomaly is still in the first quadrant, subtract from the mean planet just the result found there. When the anomaly is in the second quadrant, subtract the whole result found from the Sine equal to the Radius in the first quadrant, and add the result from the Versed Sine in the second quadrant. What we have said about the first and second quadrants explains the third and fourth too.}
\HeadD{How to shorten the calculation}
\Pr{\AtKey{eK22.27-29}}{\hyperlink{oK22.27-29}{\color{Ochre}}}{Or else, to save work, do it this way. In the first quadrant subtract the result from the Sine taken in order. In the second quadrant take what has been traversed in signs and so on beyond the first. The three signs called the first quadrant count as subtraction, and what has been traversed of the second counts as addition. Subtract what has been traversed of the second from those three signs and what is left still counts as subtraction. So subtract the result found from it from the mean planet. Thus at the end of the second quadrant, since the subtraction and the addition are equal, nothing is left.}
\Pr{\AtKey{eK22.30-34}}{\hyperlink{oK22.30-34}{\color{Ochre}}}{\Leaf{229}So this is what it comes to. In the first quadrant subtract the result from the Sine of the part traversed. In the second quadrant too subtract the result, here from the Sine of the part still to go. On this reckoning the result from the slow anomaly in the half beginning with Aries is subtracted. What we call the base is the part traversed in the first quadrant and the part still to go in the second. What we call the upright is the part still to go in the first and the part traversed in the second. So too in the third and fourth.}
\Pr{\AtKey{eK22.35-38}}{\hyperlink{oK22.35-38}{\color{Ochre}}}{In the third quadrant add the result from the Sine taken in order. From the three signs of the third quadrant, which count as addition, subtract what has been traversed of the fourth in signs and so on, which counts as subtraction. What is left still counts as addition. Thus at the end of the fourth quadrant, since the addition and the subtraction are equal, nothing is left. So here too it comes to the same thing. When the anomaly is in the half beginning with Libra, add the base result.}
\Pr{\AtKey{eK22.39-46}}{\hyperlink{oK22.39-46}{\color{Ochre}}}{We understand that perfectly well. It would be so if the circumferences were equal in all the quadrants. But the circumferences as given are unequal. And with unequal circumferences even the way the eccentric circle lies is inconsistent. Why? For Venus the circumference in the first quadrant is 4. The moment it reaches the second quadrant the circumference is 2. Half the result disappears at once. A planet moves along step by step. It doesn’t leap like a deer. There is no difficulty there. The circumferences are equal.}
\Pr{\AtKey{eK22.49}}{\hyperlink{oK22.49}{\color{Ochre}}}{But didn’t we just say that the circumferences as given are unequal?}
\Pr{\AtKey{eK22.50-54}\Mk{mK22.50-54}{387}{387}{0}{0}}{\hyperlink{oK22.50-54}{\color{Ochre}}}{That is not so. Here is how to understand it. These circumferences grow and shrink. Since, by the way the forward and reverse orders are laid down, they grow and shrink by equal amounts, the same circumferences recur. That is why they are called equal. For instance, in the first quadrant multiply the Sine taken in order by the difference between the circumferences and divide by the Radius. If the circumference for the odd quadrant is the smaller, add the quotient to it. If it is the greater, subtract the quotient. The first and second quadrants explain the third and fourth.}
\Pr{\AtKey{eK22.55-59}}{\hyperlink{oK22.55-59}{\color{Ochre}}}{“From the fast apogee on it is the other way around.” With the fast anomaly reverse what you do with the result from the Sine in order or in reverse order according to the quadrant. The reversal is this. In the first and fourth quadrants add, in the second and third subtract. Or take the base result found by the procedure for the fast apogee. In the half beginning with Aries add it, in the half beginning with Libra subtract it. The shift of the circumference and everything else go just as before.}
\Pr{\AtKey{eK22.60-62}}{\hyperlink{oK22.60-62}{\color{Ochre}}}{Here multiply the fast result by the Radius and divide by the hypotenuse found in that calculation. The quotient is the result to add or subtract. This too is the rule of three. If you have this result on the circle of the Radius, how much do you have on the circle of the hypotenuse for the fast apogee? By the inverse rule of three the Radius is the multiplier, the hypotenuse the divisor. Why the inverse rule of three here? Because “On a small circle the signs are small, on a great circle they are great.”}
\Pr{\AtKey{eK22.63-66}\Mk{mK22.63-66}{388}{388}{0}{0}}{\hyperlink{oK22.63-66}{\color{Ochre}}}{Then why do we not do this with the result for the slow apogee? Because even if we did, the result would be just the same. Why? For the hypotenuse of the slow apogee we repeat until nothing changes. Take the result when nothing more changes. Multiply it by the Radius and divide by the hypotenuse and you have the very result we found before. Then why do we not repeat until nothing changes for the hypotenuse of the fast apogee? Because there is no such operation for it.}
\Pr{\AtKey{eK22.67-68}}{\hyperlink{oK22.67-68}{\color{Ochre}}}{\Leaf{230}Now there is this to ask. On the orbit circle, the hypotenuse in its own yojanas is the Radius, and measured in its own minutes it is 3,438. It is just this Radius that the eccentric circle has too. So there is no rule of three to apply to the minutes of the result from the Sine on the orbit circle, since the orbit and the eccentric circle have equal radii. Suppose you say that the radius of the eccentric circle is the hypotenuse found from the base and upright worked out for the time in question. That accounts for the rule of three. Well then, the eccentric circle is not equal to the orbit circle.}
\Pr{\AtKey{eK22.72-75}}{\hyperlink{oK22.72-75}{\color{Ochre}}}{Here is the answer. At the beginning of the fourth quadrant the orbit and the eccentric circle are equal. So they have equal radii. From there on the radius of the eccentric circle gradually grows. It goes on growing like this until, when the planet stands at the apogee, it has grown by half the diameter of its own apogee circle. From the beginning of the first quadrant it shrinks in reverse order, and at the end of the first quadrant it is just the Radius again. It goes on shrinking in order until at the end of the second quadrant it has shrunk by half the diameter of the apogee circle. In the third it grows in reverse order, and at the end of the quadrant it is just the radius of the orbit circle.}
\Pr{\AtKey{eK22.79-84}}{\hyperlink{oK22.79-84}{\color{Ochre}}}{He teaches the eccentric circle because it grows and shrinks as the planet goes high and low in turn. We know how high or low the planet is from the center of the solid Earth itself. So it is the Radius itself that we increase or decrease by the upright result. If the Radius grew and shrank from the center of the eccentric circle, we should have to suppose a third circle. The hypotenuse grows and shrinks from the center of the solid Earth. That is what accounts for using the inverse rule of three with that hypotenuse. The principles of calculation themselves establish this.}
\HeadD{Where to apply half the result}
\Pr{\AtKey{eK22.85-88}}{\hyperlink{oK22.85-88}{\color{Ochre}}}{“For Saturn, Jupiter, and Mars.” \emph{Śani}, Saturn, and \emph{Guru}, Jupiter, and \emph{Kuja}, Mars, together give \emph{śanigurukujāḥ}. So for these three, Saturn, Jupiter, and Mars, take the result “from the slow apogee,” that is, starting from the slow apogee, and subtract or add half of it. “First,” \emph{pūrve}, means in the first operation, starting from the slow apogee. For these planets halve the result from the fast apogee too, in the first operation with the fast apogee. Elsewhere, in the second operation for each of the two, slow and fast, the sense tells us to take the whole result. It is the arcs of the slow and fast results that we take for subtraction or addition. For the planet travels by the arc.}
\Pr{\AtKey{eK22.93-96}}{\hyperlink{oK22.93-96}{\color{Ochre}}}{Where do we subtract this result, or where do we add it? “For Saturn, Jupiter, and Mars.” Here we are to take the mean Saturn, Jupiter, and Mars. Why? Because this is a way of making the mean planet true. That is when these planets become true.}
\Pr{\AtKey{eK22.97-98}}{\hyperlink{oK22.97-98}{\color{Ochre}}}{If we do this with mean Saturn, Jupiter, and Mars, once we have subtracted half the result for the slow apogee from the mean or added it, what we have after the subtraction or addition ceases to be mean. So we ought to add half the arc of the result for the fast apogee to the unaltered mean or subtract it from that.}
\Pr{\AtKey{eK22.99-102}\Mk{mK22.99-102}{389}{389}{0}{0}}{\hyperlink{oK22.99-102}{\color{Ochre}}}{\Leaf{231}No. We apply it to the very place we got by adding or subtracting half the arc of the result for the slow apogee. Why? “A thing altered in one part counts as the same thing.” Even with one part altered it is still the mean. Devadatta, dressed up as finely as you please, keeps his own name. He keeps it even if his ears and nose are cut off. It is the same here. Each time we do the operation on the mean we have at that point.}
\Pr{\AtKey{eK22.103-106}}{\hyperlink{oK22.103-106}{\color{Ochre}}}{Or else, half the result we get with the slow apogee from the first mean comes from the mean, so we apply it to the mean. Half the result we get with the fast apogee from the planet corrected once comes from that very planet corrected once, so we apply it to the planet corrected once. Then take the result for the slow apogee from the planet found by the two operations and apply the whole of it to the mean planet. It becomes the true mean planet.}
\Pr{\AtKey{eK22.107-108}\Mk{mK22.107-108}{390}{390}{0}{0}}{\hyperlink{oK22.107-108}{\color{Ochre}}}{Now there is this to ask. Why not apply what we get with the slow apogee from the planet found by the two operations to that very planet found by the two operations? The answer is that we apply it to the mean because he says, “By the slow apogee they are to be known as true mean planets.”}
\Pr{\AtKey{eK22.109-113}}{\hyperlink{oK22.109-113}{\color{Ochre}}}{But the planet found by the two operations is mean too. Why? Because he says, “A thing altered in one part counts as the same thing.” Well then, since that is already settled, the master tells us by expressly saying “true mean” again that he means the unaltered mean. Otherwise the words “true mean” would be superfluous. So apply the whole of the second result from the slow apogee to the mean planet.}
\Pr{\AtKey{eK22.114-115}}{\hyperlink{oK22.114-115}{\color{Ochre}}}{“And by the fast apogee as true planets.” The true mean planet so obtained becomes true by the operation with the fast apogee. So apply the whole arc of the result for the fast apogee to the true mean planet. It becomes true.}
\Pr{\AtKey{eK22.116-119}\Mk{mK22.116-119}{391}{391}{0}{0}}{\hyperlink{oK22.116-119}{\color{Ochre}}}{To show the reason for subtracting and adding, open your compasses to the Radius and draw an evenly round circle on level ground. Draw the mother and father lines. That is the orbit circle, with lines drawn for the Sines of the signs. South of its center, at a distance of as many minutes as there are in the greatest result for the planet you want, mark a center. With the compasses still open to the Radius draw an evenly round circle there in the same way. That is the eccentric circle.}
\Pr{\AtKey{eK22.120-123}}{\hyperlink{oK22.120-123}{\color{Ochre}}}{For a radius take the distance the eccentric circle projects beyond the orbit circle. With centers at the two points where the north–south line meets the orbit circle draw two circles, one at each end. These are the circles of low and high. Lay out the Sines of the signs on them as on the orbit circle. In the first and fourth quadrants the eccentric circle lies above the orbit circle, so we found the hypotenuse by adding the length for the upright to the Radius. Where a string of that length touches the circumference of the eccentric circle, there is the true planet. The Sine on the orbit circle is ahead of it.}
\Pr{\AtKey{eK22.124-127}}{\hyperlink{oK22.124-127}{\color{Ochre}}}{\Leaf{232}In the first and fourth quadrants subtract the result found in this way from the mean planet. In the second and third quadrants the eccentric circle lies below the orbit circle, so we found the hypotenuse by subtracting the length for the upright from the Radius. Stretch a string of that length from the center of the orbit circle. Where it touches the circumference of the eccentric circle, there is the true planet. It stands ahead of the place of the Sine on the orbit circle. So in the second and third quadrants increase the mean planet by the result so found.}
\Pr{\AtKey{eK22.128-129}}{\hyperlink{oK22.128-129}{\color{Ochre}}}{For the fast apogee too there are those who read “From the slow apogee on it is subtracted, added, added, subtracted, and just so from the fast apogee.” For them this is the proof of the subtractions and additions. For those who read “from the fast apogee on it is the other way around,” the very same proof goes the other way.}
\Pr{\AtKey{eK22.130-131}}{\hyperlink{oK22.130-131}{\color{Ochre}}}{How? The true planet is on the eccentric circle and the mean on the orbit circle in the construction for the fast apogee. Now take the Sine of the anomaly again. In the first and fourth quadrants the mean planet lies behind. So in finding the planet from the Sine of the anomaly, add the result from the Sine of the anomaly, since the planet given by that Sine lies ahead. In the second and third quadrants the planet given by the Sine of the anomaly lies behind, so subtract the result.}
\Pr{\AtKey{eK22.132-133}}{\hyperlink{oK22.132-133}{\color{Ochre}}}{It is because the proofs for the slow and fast apogees run in opposite directions that the master has shown us the place of the planet that is true in the strict sense, the place at the distance between the Earth and the star-planet. So take a string as long as the distance between the Earth and the star-planet. Stretch it out according to the quadrant from the center of the orbit circle to the circumference of the eccentric circle. Where it touches, there is the true planet.}
\Pr{\AtKey{eK22.134-136}}{\hyperlink{oK22.134-136}{\color{Ochre}}}{Others again read differently. “For Saturn, Jupiter, and Mars, at the slow apogee half is subtracted or added first.” “At the slow,” that is, at the slow apogee, half the result is subtracted or added. The sense tells us that if it is subtracted from the planet or added to it, at the slow apogee it is added or subtracted respectively. Which result is it that changes from subtraction to addition and from addition to subtraction at the slow apogee? Here is the answer. The result from the fast apogee, since there are two results, this and the one from the slow apogee.}
\Pr{\AtKey{eK22.137-140}}{\hyperlink{oK22.137-140}{\color{Ochre}}}{The slow apogee carries them both. The two results are what it carries. So we apply the result from the fast apogee. And since four operations are specified, we apply the result that comes of that at the same place. Here is how. Find the fast result first and subtract half of it from the slow apogee or add it. Do the same with what comes from the slow apogee. Correct the planet with the slow apogee corrected by these two results and you have the true mean planet. The fast operation makes it true. This is another procedure.}
\par\needspace{238pt}
\HeadC{s66}{Mars, Jupiter, and Saturn made true}{Verse 23}{Mars, Jupiter, and Saturn made true}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eK23.1}}{\hyperlink{oK23.1}{\color{Ochre}}}{He gives another way of making the planets true:}
\VerseAr{\AtKey{eK23.2}}{मन्दोच्चाच्छीघ्रोच्चादर्धमृणं धनं ग्रहेषु मन्देषु\Dn{}\\\relax मन्दोच्चात् स्फुटमध्याः शीघ्रोच्चाच्च स्फुटा ज्ञेयाः\DDn\,२३\DDn{}}{mandoccāc chīghroccād ardham ṛṇaṃ dhanaṃ graheṣu mandeṣu\\\relax mandoccāt sphuṭamadhyāḥ śīghroccāc ca sphuṭā jñeyāḥ}{Half of what comes from the slow and from the fast apogee is subtracted or added for the planets, for the slow apogees. By the slow apogee they are to be known as true mean planets, and by the fast apogee as true planets.}
\Pr{\AtKey{eK23.3}}{\hyperlink{oK23.3}{\color{Ochre}}}{\Leaf{233}“From the slow apogee.” Take the result that comes from the slow apogee. Subtract or add half its arc. Subtract it from or add it to the planets or to the slow apogees.}
\Pr{\AtKey{eK23.4-5}}{\hyperlink{oK23.4-5}{\color{Ochre}}}{Then he ought to put in \emph{ca}, “and.” Without the word \emph{ca} we cannot get the sense of “and” in “for the planets and for the slow apogees.” There is no need to put in \emph{ca}. Even without the word \emph{ca} we understand “and.” How? Like this:}
\VerseQe{\AtKey{eK23.9}}{Use milk judiciously for a child, an old person, someone wounded, someone wasted away.}
\Pr{\AtKey{eK23.10-11}\Mk{mK23.10-11}{392}{392}{0}{0}}{\hyperlink{oK23.10-11}{\color{Ochre}}}{Here we understand “and” without the word \emph{ca}. So too in this verse. He ought also to say \emph{sva}, “their own,” with “slow apogees,” so that we apply the correction to their own mean places and their own slow apogees. There is no need to put in the word \emph{sva} either. The operation works out precisely for the mean place of the planet itself and its own slow apogee. Take “You must treat your mother well. You must wait on your father.” Nobody says there “your own mother” or “your own father.” It is the same here.}
\Pr{\AtKey{eK23.18-21}}{\hyperlink{oK23.18-21}{\color{Ochre}}}{Now we add half this result from the slow apogee to the mean planet or subtract it, following the order of subtraction and addition. But what do we do with it at the slow apogee, since he gives no order of subtraction and addition for the slow apogee? The slow apogee always counts as a negative quantity for the planet. So what is negative for the planet we add to the slow apogee, since it is negative. What is positive for the planet we take away from the slow apogee, precisely because the slow apogee is negative. And this is the principle of calculation:}
\VerseQe{\AtKey{eK23.23}}{For two negatives or two positives take the sum, for a negative and a positive the difference.}
\Pr{\AtKey{eK23.24-27}}{\hyperlink{oK23.24-27}{\color{Ochre}}}{So it is in this order that half the result increases or decreases the slow apogee. Half the result from the fast apogee too we add to the slow apogee or subtract from it in just this way, the opposite of what we do for the planet. We do not apply it to the planets themselves, since that would serve no purpose.}
\Pr{\AtKey{eK23.28-31}\Mk{mK23.28-31}{393}{393}{0}{0}}{\hyperlink{oK23.28-31}{\color{Ochre}}}{“By the slow apogee.” We are to take the slow apogee corrected by half the result for the slow apogee and half the result for the fast apogee. Why? Because he mentions the slow apogee after the two operations have taken place. So subtract the slow apogee as it now stands from the mean. Apply the whole result you get to the mean places by subtraction or addition. “True mean planets.” They are true because the true already lies in them, and mean because we apply the result to the mean places we have worked out. Or else they are the means of the true places, hence “true mean planets.” We have got them by one operation and they still need a second, different operation.}
\Pr{\AtKey{eK23.36-39}}{\hyperlink{oK23.36-39}{\color{Ochre}}}{“And by the fast apogee as true planets.” Correct them by the result that comes from the fast apogee and they are true. The word \emph{ca}, “and,” brings the two results together. “Are to be known” means just “are to be understood,” “are to be grasped.”}
\par\needspace{238pt}
\HeadC{s67}{Venus and Mercury made true}{Verse 24}{Venus and Mercury made true}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eK24.1}}{\hyperlink{oK24.1}{\color{Ochre}}}{\Leaf{234}He gives the operation for Venus and Mercury:}
\VerseAr{\AtKey{eK24.2}}{शीघ्रोच्चादर्धोनं कर्तव्यमृणं धनं स्वमन्दोच्चे\Dn{}\\\relax स्फुटमध्यौ तु भृगुबुधौ सिद्धान्मन्दात् स्फुटौ भवतः\DDn\,२४\DDn{}}{śīghroccād ardhonaṃ kartavyam ṛṇaṃ dhanaṃ svamandocce\\\relax sphuṭamadhyau tu bhṛgubudhau siddhān mandāt sphuṭau bhavataḥ}{Half of what comes from the fast apogee is to be subtracted or added at the planet’s own slow apogee. By the slow apogee so established Venus and Mercury become true mean planets, and then true.}
\Pr{\AtKey{eK24.3-6}}{\hyperlink{oK24.3-6}{\color{Ochre}}}{“From the fast apogee.” We are to take the result found before from the fast apogee. That very result for the fast apogee comes first. Here \emph{ardhonam}, “less by half,” means half of it. “Is to be subtracted or added.” If it is subtracted from the planet, add it. It follows that if it is added, subtract it. Where? He says, “at the planet’s own slow apogee.” \emph{Svamandocca} is the slow apogee that belongs to the planet itself. \emph{Svamandocce} means “at” that slow apogee of its own.}
\Pr{\AtKey{eK24.11-14}}{\hyperlink{oK24.11-14}{\color{Ochre}}}{“Venus and Mercury become true mean planets.” How? “By the slow apogee so established.” The slow apogee corrected by half the result for the fast apogee is what he calls “established.” By the slow apogee so established they become true mean planets.}
\Pr{\AtKey{eK24.15-16}}{\hyperlink{oK24.15-16}{\color{Ochre}}}{What this says is that we subtract this established slow apogee from the mean planet. Subtract or add the result found from the remainder and the mean places of the two, Venus and Mercury, become true mean places. The word \emph{tu}, “and then,” directs us to carry out “and by the fast apogee as true planets.”}
\par\needspace{238pt}
\HeadC{s68}{The distance between the Earth and a planet}{Verse 25}{The distance between the Earth and a planet}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eK25.1}}{\hyperlink{oK25.1}{\color{Ochre}}}{To find the distance between the Earth and a star-planet, he says:}
\VerseAr{\AtKey{eK25.2}\Mk{mK25.2}{394}{394}{0}{0}}{भूताराग्रहविवरं व्यासार्धहृतः स्वकर्णसंवर्गः\Dn{}\\\relax कक्ष्यायां ग्रहवेगो यो भवति स मन्दनीचोच्चे\DDn\,२५\DDn{}}{bhūtārāgrahavivaraṃ vyāsārdhahṛtaḥ svakarṇasaṃvargaḥ\\\relax kakṣyāyāṃ grahavego yo bhavati sa mandanīcocce}{The distance between the Earth and a star-planet is the product of its own hypotenuses, divided by half the diameter. The swing the planet has on its orbit is the one it has on the slow circle of low and high.}
\Pr{\AtKey{eK25.3-4}}{\hyperlink{oK25.3-4}{\color{Ochre}}}{He tells us how to find the distance between the star-planets and the Earth. “The distance between the Earth and a star-planet.” The space between \emph{bhū}, the Earth, and a \emph{tārāgraha}, a star-planet, is what he will call \emph{bhūtārāgrahavivara}, “the distance between the Earth and a star-planet.” “The product of its own hypotenuses, divided by half the diameter.” Half the diameter, \emph{vyāsārdha}, is the Radius, \emph{trijyā}. \emph{Vyāsārdhahṛta} means “divided by the Radius.” \emph{Svakarṇasaṃvarga} is “the product of its own two hypotenuses.” What this says is that the product of the hypotenuse for the slow apogee and the hypotenuse for the fast apogee is “the product of its own hypotenuses.” Divide it by half the diameter.}
\Pr{\AtKey{eK25.10-12}}{\hyperlink{oK25.10-12}{\color{Ochre}}}{\Leaf{235}“The swing the planet has on its orbit.” The swing the planet gets from the results for the slow and fast apogees on the orbit at that height is the swing it has at the far end of that distance between the Earth and the star-planet. That is just why the distance between the Earth and the star-planet is the divisor in finding the latitude.}
\Pr{\AtKey{eK25.13-15}}{\hyperlink{oK25.13-15}{\color{Ochre}}}{Others say the distance between the Earth and the star-planet is not the divisor. What is, then? Half the diameter. For this is the rule of three here. If the Radius gives the latitude stated for the planet itself, what does this Sine of the base give, the Sine of the degrees between the planet we want and its own node?}
\Pr{\AtKey{eK25.16-18}\Mk{mK25.16-18}{395}{395}{0}{0}}{\hyperlink{oK25.16-18}{\color{Ochre}}}{That is hardly a sound way to take it. If that were the whole rule of three, at conjunctions of the stars, the star-planets, and the Moon the separations in latitude would always be the same and in the very same direction, since the stars of the asterisms cannot move higher or lower. Yet we see how the planets pass the stars according as they are far away or near. One covers the other, their rays press against one another, they meet to the left or to the right. If half the diameter alone were the divisor, they would all pass alike.}
\Pr{\AtKey{eK25.19-22}}{\hyperlink{oK25.19-22}{\color{Ochre}}}{“The distance between the Earth and a star-planet.” It is according to the distance between the Earth and the star-planet that we get a small or a great latitude at conjunctions of the stars and the star-planets. Whether the latitude is small or great, its direction south or north accounts for the direction in which the two are found separated in latitude at conjunction. So the divisor is the distance between the Earth and the star-planet itself.}
\Pr{\AtKey{eK25.23-24}}{\hyperlink{oK25.23-24}{\color{Ochre}}}{This operation too consists of two rules of three. How? If the Sine of the base for the distance from the node, when equal to the Radius, gives the latitude proper to each planet, small or great, what does this Sine of the base, found from the distance from the node, give? This gives the latitude.}
\Pr{\AtKey{eK25.25-27}}{\hyperlink{oK25.25-27}{\color{Ochre}}}{Then once again the inverse rule of three. If we get this latitude on the orbit circle with the Radius for half its diameter, how much do we get on the actual eccentric circle with the distance between the Earth and the star-planet for half its diameter? In the first rule of three the Radius was the divisor. In the second the same Radius is the multiplier, since the rule is inverted. So the multiplier and the divisor cancel. For the Sine of the base of the distance from the node, the latitude is the multiplier, the distance between the Earth and the star-planet the divisor. The result is the latitude of the planet we want.}
\Pr{\AtKey{eK25.28-31}}{\hyperlink{oK25.28-31}{\color{Ochre}}}{If the latitudes so found for the two planets we want run in the same direction, take their difference, since both are reckoned from the ecliptic. Then the distance between the two equals that difference. Which of the two is south of the other and which north depends here too on which has the smaller latitude and which the greater. Add the latitudes if they run in different directions. One planet is south of the ecliptic and the other north, so the distance between them measures the sum of the latitudes.}
\Pr{\AtKey{eK25.32-34}}{\hyperlink{oK25.32-34}{\color{Ochre}}}{A quarter of the difference in latitude in minutes gives the measure in fingerbreadths. When there are no minutes between them, or very few, one covers the other completely or in part. Here, as for an eclipse, find half the duration in nāḍikās from half the sum of the diameters of the two planets you want, with their difference in latitude subtracted from it or added to it.}
\Pr{\AtKey{eK25.35-37}\Mk{mK25.35-37}{396}{396}{0}{0}}{\hyperlink{oK25.35-37}{\color{Ochre}}}{\Leaf{236}Here is what we do now to find the parallax in latitude and in longitude at conjunctions of the stars and the star-planets. When we came to “a 5th, a 10th, a 15th, a 20th, and a 25th part of the Moon,” I explained that multiplying the Moon’s hypotenuse in yojanas by the numbers beginning with \emph{ṅa} gives the divisors for Venus and the others. So multiply the Moon’s hypotenuse in yojanas by 5 for the hypotenuse of Venus in yojanas, by 10 for Jupiter’s, by 15 for Mercury’s, by 20 for Saturn’s, by 25 for Mars’s.}
\Pr{\AtKey{eK25.38-40}}{\hyperlink{oK25.38-40}{\color{Ochre}}}{But then this conflicts with what he tells us about the planets’ orbits. There is nothing wrong with it. The planets are on their orbits all right. Here we use the multipliers beginning with \emph{ṅa} to correct for what the eye sees. Multiply this hypotenuse in yojanas by the distance between the Earth and the star-planet and divide by the Radius. That makes it true. This too is the rule of three. If the minutes of the Radius give so many yojanas, how many do the minutes of the distance between the Earth and the star-planet give? Or you can find the true hypotenuse in yojanas of the planet you want by putting the two rules of three together.}
\Pr{\AtKey{eK25.43-46}}{\hyperlink{oK25.43-46}{\color{Ochre}}}{How? In finding the distance between the Earth and the star-planet the divisor was the Radius. Here again the divisor of the product of the distance between the Earth and the star-planet and its own mean hypotenuse in yojanas is the Radius. So the product of the two divisors divides the product of the hypotenuses for the slow and fast apogees and the planet’s own mean hypotenuse in yojanas. The result is the true hypotenuse in yojanas. This is what the two rules come to. Multiply the mean hypotenuse in yojanas by the slow and fast hypotenuses and divide by the square of the Radius. That is the true hypotenuse in yojanas.}
\Pr{\AtKey{eK25.47}}{\hyperlink{oK25.47}{\color{Ochre}}}{“On the slow circle of low and high.” At the high and low points of the slow, that is, of the slow apogee, it is the slow hypotenuse itself, once found, that we make true by this method.}
\HeadD{Reckoning from the Sun’s rising}
\Pr{\AtKey{eK25.48-49}\Mk{mK25.48-49}{397}{397}{0}{0}}{\hyperlink{oK25.48-49}{\color{Ochre}}}{Now I will give a special rule for finding true places. It is common to all the planets and depends on whether the Sun’s result is added or subtracted, and on sunrise and sunset. Multiply the daily motions of the Sun and the others by the Sun’s base result and divide by 21,600. Add or subtract the minutes you get for each planet as you add or subtract the base result.}
\Pr{\AtKey{eK25.50-52}\Mk{mK25.50-52}{398}{398}{0}{0}}{\hyperlink{oK25.50-52}{\color{Ochre}}}{Let us look into this. How do we know this operation if he has never taught it? No difficulty. He has taught it expressly, “and from a Wednesday on, from the beginning of Aries, from sunrise at Laṅkā.” He teaches that the motions of these planets begin and end at sunrise. And the Sun that sits on the peak of Sunrise is the very Sun whose motion we know by the true calculation. So we are to take the rising of the true Sun.}
\Pr{\AtKey{eK25.53-54}}{\hyperlink{oK25.53-54}{\color{Ochre}}}{Now the true motion is just the mean motion increased or decreased by the minutes of its own base result and the like. So we use the rule of three with the minutes of the base result, which are equal to breaths. If the breaths in a day and night, 21,600, give the true daily motions of the Sun and the rest, what do the minutes of the base result, equal to breaths, give? But how do these minutes of the base result come to be equal to breaths?}
\Pr{\AtKey{eK25.55-58}}{\hyperlink{oK25.55-58}{\color{Ochre}}}{\Leaf{237}Here is the answer. We have explained that it is at the rising of the Sun itself that the beginning of the circle of the stars rises too. So, swept along by Pravaha, the mean Sun is always ahead or behind by its own base result. When it is ahead, the Sun’s motion gains on the circle of the stars by as many minutes as there are in the base result. If it is behind, the Sun’s motion takes just so many minutes off the circle of the stars. On this reckoning the minutes of the base result belong to the circle of the stars, and minutes of the circle of the stars are equal to breaths.}
\Pr{\AtKey{eK25.59-61}}{\hyperlink{oK25.59-61}{\color{Ochre}}}{So there are no such minutes of the base result equal to breaths when the Sun is at its own apogee. Only then does the full place of the Sun as found from the number of days elapsed give its place at sunrise. Otherwise even there we have to apply the result for the difference of the bases. For the Sun that sits on the peak of Sunrise is the very Sun we know by the true calculation.}
\Pr{\AtKey{eK25.62-63}}{\hyperlink{oK25.62-63}{\color{Ochre}}}{In this way the true motions of these planets, the Sun and the others, are reckoned from sunrise. So it is the Sun itself that determines the result we apply by way of increase or decrease. The corrections for difference of longitude and for the ascensional difference rest on the very same proof. For the Sun at midnight, sunset, or midday, use the rule of three. If 60 nāḍikās give the mean daily motion proper to each planet, what do 15 ghaṭikās give, what do 30 give, and what do 45 give? Subtract the minutes of the results from the planets at sunrise. That gives the Sun and the other planets at the times in question. To make them true, follow the procedure given before.}
\Pr{\AtKey{eK25.66-69}}{\hyperlink{oK25.66-69}{\color{Ochre}}}{At midday and midnight there is no correction for the ascensional difference. Only at sunrise and sunset does the Sun reach and pass the horizon circle. That is how the Sun’s motion sets the limit for the planets. When we take another planet as we did the Sun, use what you know of moonrise to find the exact time of rising and reckon the planets from then.}
\Pr{\AtKey{eK25.70-72}}{\hyperlink{oK25.70-72}{\color{Ochre}}}{Now I will tell you how to find the beginning and end of a lunar day by the method of calculation given. Subtract the true Sun from the true Moon. A lunar day depends on the lunar month, and “the meetings of the Sun and the Moon are lunar months.” That is why we take the Sun from the true Moon. Here there can be no whole revolution to speak of, so we subtract just signs and so on from signs and so on. Alternatively, subtract the revolutions the Sun has completed since the start of the day of Brahmā from those of the Moon, signs from signs and so on. What remains gives lunar months and their subdivisions. Since we have no use for the months, discard them.}
\Pr{\AtKey{eK25.76-78}}{\hyperlink{oK25.76-78}{\color{Ochre}}}{\Leaf{238}The signs and so on that are left are parts of the present lunar month. Turn them into minutes and use the rule of three. If a difference of 21,600 between the Sun and Moon gives a lunar month, how much of a lunar month do these minutes of difference between the Moon and Sun give? Since they do not give a whole month, turn the month into days. “That month has 30 days.” So 30 is the multiplier. Reduce the multiplier and divisor. A 30th of 30 is 1, and the same part of 21,600 is 720.}
\Pr{\AtKey{eK25.79-80}\Mk{mK25.79-80}{399}{399}{0}{0}}{\hyperlink{oK25.79-80}{\color{Ochre}}}{Divide the minutes between the Sun and Moon by 720. The quotient is the number of lunar days past in the present lunar month, starting with the first day of the bright half. The minutes left are those already traversed of the present lunar day. Subtract them from the minutes of the divisor and you have those still to go.}
\Pr{\AtKey{eK25.81-82}}{\hyperlink{oK25.81-82}{\color{Ochre}}}{Now use the rule of three with these minutes traversed and still to go. If the difference in minutes between the true daily motions of the Sun and Moon for that day gives one lunar day, how much of a lunar day do these minutes traversed and still to go give? Since they do not give a whole day, turn the day into nāḍikās. “A day has 60 nāḍikās.” Multiply by 60 and divide by the minutes of difference between the true daily motions. The quotients are the nāḍikās of the lunar day used up and still to come, those that have gone by or are still to go, reckoning from sunrise.}
\Pr{\AtKey{eK25.83-84}}{\hyperlink{oK25.83-84}{\color{Ochre}}}{Or, from any chosen time, find when the Sun and Moon have equal minutes at new or full moon. Find how far past or ahead it is and use those minutes in the rule of three. If the difference in minutes between the true daily motions of the Sun and Moon for that day gives their respective true daily motions, how many minutes of true motion do these minutes of the lunar day past or still to go give? For a new or full moon still to come, add the minutes you get to the Sun and to the Moon. For a new or full moon past, subtract from each the minutes you get for it by the rule of three.}
\Pr{\AtKey{eK25.87}\Mk{mK25.87}{400}{400}{0}{0}}{\hyperlink{oK25.87}{\color{Ochre}}}{Thus the two have equal minutes at the instant of new or full moon, whether past or still to come. I put this briefly in the chapter on mathematics too, at the āryā verse “by the difference of their motions in reverse order.” So here I have shown it in full.}
\Pr{\AtKey{eK25.88-89}}{\hyperlink{oK25.88-89}{\color{Ochre}}}{In everyday affairs we go by the asterism the Moon is with. So every day we find the beginning and end of the asterism the Moon is with. Here is how. Use the rule of three with the Moon’s minutes. If the minutes in a circle, 21,600, give 27 asterisms, what do these minutes the Moon has traversed give? Here we reduce the multiplier and divisor. \Leaf{239}A 27th of 27 is 1, and the same part of 21,600 is 800. So divide the Moon’s minutes by 800 and you have the number of asterisms, beginning with Aśvinī. From the remainder find how much has gone by and how much is still to go. Work out the nāḍikās past and still to go of the present asterism.}
\Pr{\AtKey{eK25.92-93}}{\hyperlink{oK25.92-93}{\color{Ochre}}}{How? If the true daily motion gives 60 nāḍikās, how many do these minutes past and still to go give? That gives the nāḍikās past and still to go. We use 60 in the rule of three because we worked out the Moon’s motion for the span of a day and night, and a day and night measure 60 nāḍikās.}
\Colo{\AtKey{eK25.94}}{Here ends the chapter on the reckoning of time in Bhāskara’s commentary on the treatise of Āryabhaṭa.}
\HeadB{gola}{The Sphere}{The Sphere}{The fourth chapter of the \emph{Āryabhaṭīya}}{गोलपादः}{}
\HeadC{s69}{The ecliptic}{Verse 1}{The ecliptic}{}{}
\VerseQe{\AtKey{eL01.1}}{\Leaf{240}I bow to the radiant one who arranges all things, a jar full of the knowledge that brings good, whose footstool the gods and asuras have worn smooth with their heads.}
\Pr{\AtKey{eL01.2-4}}{\hyperlink{oL01.2-4}{\color{Ochre}}}{After the reckoning of time comes the sphere, for he said, “He tells of three things: mathematics, the reckoning of time, and the sphere.” Why \emph{gola}, “sphere”? Because from it one gets to know, \emph{gamyate}. And what do we get to know from it? Everything. How the planets go around, what shape the Earth is, and so on.}
\Pr{\AtKey{eL01.5-6}\Mk{mL01.5-6}{401}{402}{0}{0}}{\hyperlink{oL01.5-6}{\color{Ochre}}}{You see, people who want to know how things really are start with something unreal and so get at what is real. Doctors learn to pierce a vein and the like by practicing on the stalks of water lilies and so on. Those who know the science of the offerings learn to make offerings and the like by rehearsing an offering. Grammarians get at the right word by way of stems and suffixes, leaving out letters, putting them in, changing them and so on. Just so here the astronomers get at the real sphere by way of particular constructions in geometry with rings, rods, strings, plumb lines and the like.}
\Pr{\AtKey{eL01.7-8}}{\hyperlink{oL01.7-8}{\color{Ochre}}}{So all I set out to do here is to show you the way. It is impossible to show everything. Who ever painted a picture and painted in even the opening and closing of the eyes?}
\HeadD{How to build the sphere}
\Pr{\AtKey{eL01.9-12}\Mk{mL01.9-12}{403}{403}{0}{0}}{\hyperlink{oL01.9-12}{\color{Ochre}}}{So take either śrīparṇī or vañjula wood and have the sawyers cut you a ring in the shape of half a wheel. Then have a whole ring made of two well-fitted half rings or of three well-fitted pieces of a ring. You can cut the joints between the pieces three ways, with a notch like the one at the tail of an arrow, with a side cut or with a cut halfway through each piece. Use any one of these to fit the pieces together.}
\Pr{\AtKey{eL01.13-14}}{\hyperlink{oL01.13-14}{\color{Ochre}}}{With copper pins make up one ring in this way and set it east and west. Set a second one north and south so the two cross at the top and at the bottom. Where they cross, cut halfway through both rings and fit them together so that you seem to see a single ring. Slot the two together at the four arms of the cross where you have made the half cuts. Hold them still and fix them with copper pins.}
\Pr{\AtKey{eL01.15-19}}{\hyperlink{oL01.15-19}{\color{Ochre}}}{\Leaf{241}Now put another ring around the outside of these two like a belt, crossing them at the four points of the compass. Make the same half cuts, slot the four crossings together and fix it in place. Have 60 marks put on the east-west ring, 15 in each quarter. Those are the ghaṭikās of the day and night. Have the other two rings marked in the same way, each with 360 marks. These are the equator, the meridian and the horizon.}
\Pr{\AtKey{eL01.20-21}}{\hyperlink{oL01.20-21}{\color{Ochre}}}{Take another ring of just the same size, marked off in 360. At the eastern and western crossings cut across to a third of the depth and fit two thirds of the local thickness of the ring into the crossing. Or work out the cut so that where the three rings meet they look like one. From the lower crossing of the east-west and north-south rings count 24 degrees to the north on the northern arm and make a crossing there by the same half cut. Do just the same above, making a crossing at the 24th degree on the southern arm south of the upper crossing. Fasten every joint with copper pins. There you have it set at a slant, with the signs for its divisions. This very ring is called the ecliptic.}
\Pr{\AtKey{eL01.27-29}}{\hyperlink{oL01.27-29}{\color{Ochre}}}{Take another ring just as large, one you can move, and fasten it where the Moon’s path crosses the ecliptic. At the 90th degree from there set it on the north side so as to leave 4\,\Fr{1}{2} degrees between it and the ecliptic, and fasten it at the node half a circle away. Set it in the same way on the south at the 90th degree from there, with 4\,\Fr{1}{2} degrees between it and the ecliptic. That gives you the \emph{vimaṇḍala}. The same ring is called the inclined circle, \emph{vikṣepamaṇḍala}.}
\Pr{\AtKey{eL01.30-32}}{\hyperlink{oL01.30-32}{\color{Ochre}}}{Do the same for the other planets’ circles, each from its own node in degrees. For Mercury and Venus start from their fast apogees. The day circles too must move. The day circle of Aries runs east and west north of the equator, at a distance equal to the arc of declination of Aries. That of Taurus is an arc away equal to the declination at the end of Taurus, that of Gemini an arc equal to the declination at the end of Gemini. The same circles in reverse order serve for Cancer, Leo and Virgo. Make the day circles of Libra, Scorpio and Sagittarius the same way south of the equator. In reverse order they serve for Capricorn, Aquarius and Pisces.}
\Pr{\AtKey{eL01.33-38}}{\hyperlink{oL01.33-38}{\color{Ochre}}}{\Leaf{242}Tie strings running north and south to the several day circles. Their halves are the Sines of declination. Tie one end of a string where the day circle of Aries meets the six o’clock circle and the second end where the day circle of Pisces meets the six o’clock circle. Tie a string across the equator through the center of the Earth. Where it meets the first string you have the halfway point of the first string. Halve the other strings in the same way. All these halves are Sines of declination on the day circles.}
\Pr{\AtKey{eL01.39-41}}{\hyperlink{oL01.39-41}{\color{Ochre}}}{But we show them only here and there, since we can’t show them all. We leave out the inclined circles, the ecliptic and the several day circles we have been talking about. Otherwise there would be so many rings that you couldn’t turn the sphere in step with time.}
\Pr{\AtKey{eL01.42-46}}{\hyperlink{oL01.42-46}{\color{Ochre}}}{Now take a very smooth straight iron rod, round and tapered like a cow’s tail and strong enough to take the weight of the cage. Pass it through the northern and southern crossings so that both ends stick out. In the middle of it make the Earth, evenly round, out of clay or something else. In this way there is just this one cage for all the planets. Though they are in different orbits, the planets look as though they were all in one orbit. That is why there is just this one cage. Or you can show a separate cage for every one of them, each the size of its own orbit on whatever scale you choose.}
\Pr{\AtKey{eL01.47-48}}{\hyperlink{oL01.47-48}{\color{Ochre}}}{Or else, outside the cage at the northern and southern crossings, fix a smooth piece of reed, three or four fingerbreadths long, on the iron rod. Then take a ring to represent the orbit of the sky on whatever scale you choose, with a hole drilled on either side half a circle apart. Set it north and south, put the cage inside it and pass the iron rod through the holes on the two sides so that the reed spans the space between the two cages.}
\Pr{\AtKey{eL01.49-53}}{\hyperlink{oL01.49-53}{\color{Ochre}}}{As before, set another ring of just the same size east and west, crossing the first above and below. This is the prime vertical. Once again put a ring of just this size around them like a belt, crossing them at the four points of the compass. Drill it where the northern and southern crossings come and pass the iron rod through on both sides to hold it fast. This is the horizon. That sets the sphere level, just as it stands at the equator.}
\Pr{\AtKey{eL01.54-56}}{\hyperlink{oL01.54-56}{\color{Ochre}}}{\Leaf{243}For a place north of the equator, have a hole drilled in the sphere of the sky above the north crossing, as many degrees up as there are in your geographical latitude. On the south have a hole drilled the same distance below. Take the iron rod out of the first two holes and slip it into the two you have laid out to suit the degrees of latitude of your own place. The sphere is now set for the latitude of your own place. Show everything on it.}
\Pr{\AtKey{eL01.57-61}}{\hyperlink{oL01.57-61}{\color{Ochre}}}{Now take another ring the size of the sphere of the sky, with a hole drilled on either side half a circle apart, and slip the projecting north end of the iron rod into it. Slip the south end of the iron rod into the second hole. Fix it there, and where this ring meets the east and west crossings, make the cross cuts as before and fix the ring at those crossings. They call it the six o’clock circle. Have all the rings marked off in 360 degrees.}
\Pr{\AtKey{eL01.62-65}}{\hyperlink{oL01.62-65}{\color{Ochre}}}{Others dig a pit on level ground big enough for half the sphere of the sky and show things with the sphere sunk halfway into it, the horizon ring uppermost. That is how to make the sphere of wood. Where there is no wood to be had you can also make a sphere with rings of smooth canes of well-seasoned bamboo with a small hollow. Once you have put the sphere together this way, all the rest of the treatise can be explained.}
\par\needspace{98pt}
\Pr{\AtKey{eL01.66}}{\hyperlink{oL01.66}{\color{Ochre}}}{He begins with the ecliptic:}
\VerseAr{\AtKey{eL01.67}}{मेषादेः कन्यान्तं सममुदगपमण्डलार्धमपयातम्\Dn{}\\\relax तौल्यादेर्मीनान्तं शेषार्धं दक्षिणेनैव\DDn\,१\DDn{}}{meṣādeḥ kanyāntaṃ samam udag apamaṇḍalārdham apayātam\\\relax taulyāder mīnāntaṃ śeṣārdhaṃ dakṣiṇenaiva}{From the beginning of Aries to the end of Virgo half of the ecliptic has turned off to the north, and from the beginning of Libra to the end of Pisces the other half has turned off just as far to the south.}
\Pr{\AtKey{eL01.68-70}}{\hyperlink{oL01.68-70}{\color{Ochre}}}{\emph{Meṣādeḥ}, “from the beginning of Aries.” \emph{Meṣasya ādiḥ}, the beginning of Aries, is \emph{meṣādiḥ}. From that, \emph{meṣādeḥ}. \emph{Kanyāntam}, “to the end of Virgo.” \emph{Antam}, the end, is where it finishes. \emph{Kanyāyā antam}, the end of Virgo, is \emph{kanyāntam}. Start at the beginning of Aries and go as far as the end of Virgo. \emph{Samam}, “just as far,” means equally. \emph{Udak}, “to the north,” means on the north side. \emph{Apamaṇḍalārdham}, “half of the ecliptic.” Half, \emph{ardham}, of the \emph{apamaṇḍala}, that is, of the \emph{apakramamaṇḍala}, is \emph{apakramamaṇḍalārdham}. “Has turned off” means it lies at a slant.}
\Pr{\AtKey{eL01.74-78}}{\hyperlink{oL01.74-78}{\color{Ochre}}}{\emph{Taulyādeḥ}, “from the beginning of Libra.” \emph{Taulinaḥ ādiḥ}, the beginning of Libra, is \emph{taulyādiḥ}. From that, \emph{taulyādeḥ}. \emph{Mīnasya antam}, the end of Pisces, is \emph{mīnāntam}. Start at the beginning of Libra and go as far as the end of Pisces. \emph{Śeṣārdham}, “the other half.” It is what is left, \emph{śeṣam}, and it is half, \emph{ardham}. That makes \emph{śeṣārdham}. Or take \emph{śeṣārdham} as half of what is left of the circle of the stars called the ecliptic. That half lies “to the south,” on the south side. The word \emph{eva} is there to fill out the āryā meter. Or else he makes it clear in the second half of the verse that here too it is just a half. Just as the ecliptic lies at a slant to the north, so here to the south half of that very same ecliptic lies at just the same slant.}
\Pr{\AtKey{eL01.79}}{\hyperlink{oL01.79}{\color{Ochre}}}{\Leaf{244}But even without the word \emph{sama}, “equal,” we can tell the northern and southern halves of the ecliptic are equal, since he gives six signs as the measure. “Equal” is one word too many.}
\Pr{\AtKey{eL01.80-81}}{\hyperlink{oL01.80-81}{\color{Ochre}}}{No, it isn’t. We find that the signs take unequal times to rise, as the latitude varies from place to place. Without “equal” we might take the signs to be of unequal size. Then the Sines of declination for Aries and the other signs would vary from place to place with the latitude. Once he says “equal,” we know to take signs of equal size, since every sign is \Fr{1}{12} of the circle of the stars and each measures 30 degrees.}
\Pr{\AtKey{eL01.82-84}}{\hyperlink{oL01.82-84}{\color{Ochre}}}{So from the beginning of Aries to the end of Virgo the ecliptic lies at a slant north of the equator. From the beginning of Libra to the end of Pisces the very same circle lies just so south of the equator. How do you get “of the equator” when he never says it?}
\Pr{\AtKey{eL01.85-90}}{\hyperlink{oL01.85-90}{\color{Ochre}}}{There is nothing wrong with that. By saying “to the north” and “to the south” the master points to the equator as something already established. Otherwise “to the north” and “to the south” would have no sense. “North” and “south” are words for directions, and a direction depends on where you take your bearings from. So first you fit the equator and then you fit the ecliptic. All the rings are marked off in 360, because there are 360 degrees in the circle of the stars.}
\par\needspace{220pt}
\HeadC{s70}{What moves on the ecliptic}{Verse 2}{What moves on the ecliptic}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eL02.1}}{\hyperlink{oL02.1}{\color{Ochre}}}{And who goes around on this ecliptic? He tells us:}
\VerseAr{\AtKey{eL02.2}}{ताराग्रहेन्दुपाता भ्रमन्त्यजस्रमपमण्डलेऽर्कश्च\Dn{}\\\relax अर्काच्च मण्डलार्धे भ्रमति हि तस्मिन् क्षितिच्छाया\DDn\,२\DDn{}}{tārāgrahendupātā bhramanty ajasram apamaṇḍale ‘rkaś ca\\\relax arkāc ca maṇḍalārdhe bhramati hi tasmin kṣiticchāyā}{The nodes of the star-planets and of the Moon move without end on the ecliptic, and so does the Sun. And half a circle from the Sun the shadow of the Earth moves on it.}
\Pr{\AtKey{eL02.3-4}}{\hyperlink{oL02.3-4}{\color{Ochre}}}{The “star-planets” are Mars, Mercury, Jupiter, Venus and Saturn. “The nodes of the star-planets and of the Moon move without end,” without a break, “on the ecliptic,” the \emph{apamaṇḍala} or \emph{apakramamaṇḍala}. “And so does the Sun.” Besides these nodes of the star-planets and of the Moon, the Sun too goes around on the ecliptic. There on the ecliptic the Sun too goes around without end. “And half a circle from the Sun,” that is, half a circle away from the Sun, six signs away, the shadow of the Earth “moves on it,” there at that half circle. Just as the shadow of a post or the like moves around as you move a lamp, so the Earth’s shadow moves around as the Sun moves. There is more going around than just the nodes of the star-planets and of the Moon.}
\Pr{\AtKey{eL02.7-9}}{\hyperlink{oL02.7-9}{\color{Ochre}}}{\Leaf{245}He has told us that the nodes move on the ecliptic. Why say now that the shadow of the Earth moves half a circle from the Sun? The Moon has no node apart from the shadow of the Earth.}
\Pr{\AtKey{eL02.10-13}\Mk{mL02.10-13}{404}{404}{0}{0}}{\hyperlink{oL02.10-13}{\color{Ochre}}}{There is nothing wrong with that. The nodes of all the star-planets go around on the ecliptic. As for the Moon, its node goes around on the ecliptic half a circle away from the Sun. That is just what he means when he says, “And half a circle from the Sun the shadow of the Earth moves on it.”}
\Pr{\AtKey{eL02.14}\Mk{mL02.14}{405}{405}{0}{0}}{\hyperlink{oL02.14}{\color{Ochre}}}{But the nodes of Mercury and the others stand still. How can he speak of their moving on the ecliptic when they stand still? They don’t stand still. When he says, “The first nodes have gone 20, 60, 40, 80, and 100 degrees,” the very word “gone,” \emph{gatvā}, tells you they move.}
\Pr{\AtKey{eL02.15-17}}{\hyperlink{oL02.15-17}{\color{Ochre}}}{What is the point of beginning this āryā verse, “The nodes of the star-planets and of the Moon”? We know that the star-planets and the others move on the ecliptic. Besides, he has said, “The declination of the planets is 24 degrees.” Those are the degrees of declination for everything that moves. If he is going to say again here even what he said in the gīti verses, then he will have a great deal to say here. Or perhaps he has to show that the Earth’s shadow goes around half a circle from the Sun? No, he shows that elsewhere. At “Divide the distance between the Earth and the Sun” he will teach us to find the Earth’s shadow by the proof from the shadow cast by lamplight.}
\Pr{\AtKey{eL02.20-21}}{\hyperlink{oL02.20-21}{\color{Ochre}}}{He shows here that the shadow of the Earth moves half a circle from the Sun. You see, when a gnomon stands upright its shadow runs straight out in line with the lamp. So he does have to give this āryā verse.}
\par\needspace{220pt}
\HeadC{s71}{The latitudes of the Moon and the planets}{Verse 3}{The latitudes of the Moon and the planets}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eL03.1}}{\hyperlink{oL03.1}{\color{Ochre}}}{To show the inclined circles of the planets he says:}
\VerseAr{\AtKey{eL03.2}}{अपमण्डलस्य चन्द्रः पाताद् यात्युत्तरेण दक्षिणतः\Dn{}\\\relax कुजगुरुकोणाश्चैवं शीघ्रोच्चेनापि बुधशुक्रौ\DDn\,३\DDn{}}{apamaṇḍalasya candraḥ pātād yāty uttareṇa dakṣiṇataḥ\\\relax kujagurukoṇāś caivaṃ śīghroccenāpi budhaśukrau}{From its node on the Moon goes to the north of the ecliptic, and to the south. So do Mars, Jupiter, and Saturn, and so do Mercury and Venus, by their fast apogees as well.}
\Pr{\AtKey{eL03.3-8}\Mk{mL03.3-8}{406}{406}{0}{0}}{\hyperlink{oL03.3-8}{\color{Ochre}}}{\emph{Apamaṇḍalasya}, “of the ecliptic.” \emph{Apamaṇḍala} means \emph{apakramamaṇḍala}, the ecliptic. \emph{Apakramamaṇḍalasya candraḥ}, “the Moon of the ecliptic.” He calls the Moon that has to do with the ecliptic “the Moon of the ecliptic.” Or “the Moon of the ecliptic” is the Moon on the ecliptic, just as we say “the rice of the granary.” Or else this genitive has the sense of a locative. The genitive has 101 meanings. Here it means “the Moon on the ecliptic.”}
\Pr{\AtKey{eL03.9-11}}{\hyperlink{oL03.9-11}{\color{Ochre}}}{\Leaf{246}That Moon on the ecliptic “goes,” travels, “from its node.” The word \emph{pāta}, “node,” names the place where the Moon’s inclined circle and the ecliptic join. Now the place where they join moves every instant, so by an extension of the word they call the motion itself \emph{pāta}.}
\Pr{\AtKey{eL03.12-14}}{\hyperlink{oL03.12-14}{\color{Ochre}}}{So look at the sign and the degree where this node, which goes by the name of the motion, now stands. In that sign at that very degree fasten another ring to the ecliptic, just the size of the ecliptic. Fasten the second half in the same way half a circle away, so that the first half lies to the north of the ecliptic and the second half shows to the south. So from the first node on, the inclined circle lies north of the ecliptic, and from the second node on, south. Fasten the inclined circle so that on either side, a quarter of a circle away, there are 4\,\Fr{1}{2} degrees between it and the ecliptic. The Moon goes around on it. That ecliptic lies north or south of the equator. Show the inclined circle north or south of that ecliptic.}
\Pr{\AtKey{eL03.17}\Mk{mL03.17}{407}{407}{0}{0}}{\hyperlink{oL03.17}{\color{Ochre}}}{Here is how to find the distance between the Moon on its inclined circle and the equator. Use the rule of three with the Sine of the base for the true Moon. If a Sine of the base equal to the Radius gives the Sine of 24 degrees of declination, what will the Sine of the Moon’s base give? You get the Sine of the degrees of declination.}
\Pr{\AtKey{eL03.18-19}\Mk{mL03.18-19}{408}{408}{0}{0}}{\hyperlink{oL03.18-19}{\color{Ochre}}}{Then he said that from its node the Moon on the ecliptic goes south or north. To find out how far it has gone from its node, subtract the node from the true Moon. Take the Sine of the difference and use the rule of three. If the Sine equal to the Radius gives the Sine of the Moon’s degrees of latitude, what will this particular Sine give? You get the Sine of the latitude you want.}
\Pr{\AtKey{eL03.20-24}}{\hyperlink{oL03.20-24}{\color{Ochre}}}{Turn the Sines of latitude and declination into their arcs. If both go the same way, add them, because the Moon lies beyond the ecliptic. If they go different ways, take their difference, because the inclined circle and the Moon lie on the near side of the ecliptic. Show it as it really is on the sphere. The distance between the equator and the Moon is the Sine of the degrees in the sum or difference. By giving the length of the Sine I have given the length of the arc.}
\Pr{\AtKey{eL03.25-28}}{\hyperlink{oL03.25-28}{\color{Ochre}}}{\Leaf{247}“So do Mars, Jupiter, and Saturn.” \emph{Kuja}, \emph{Guru} and \emph{Koṇa} are Bhauma, Bṛhaspati and Śanaiścara. Just as the Moon on the ecliptic goes north or south from its own node, so do Mars, Jupiter and Saturn. Understand their inclined circles and the reasons for adding or subtracting latitude and declination just as you did for the Moon. The word \emph{ca}, “and,” brings in just this much.}
\Pr{\AtKey{eL03.29-32}}{\hyperlink{oL03.29-32}{\color{Ochre}}}{“And so do Mercury and Venus, by their fast apogees as well.” By the motion that comes from the fast apogee, Mercury and Venus go around on their inclined circles from the node on. Their two fast apogees move on the ecliptic as far as the degrees of the nodes. Starting at the degree of the node, fasten each inclined circle at the place that belongs to it.}
\Pr{\AtKey{eL03.33-35}}{\hyperlink{oL03.33-35}{\color{Ochre}}}{In that case you find their declination too from the fast apogee itself. Why? In speaking of latitude from the ecliptic starting at the node, he shows that their apogees stand on the ecliptic, since it is what stands on the ecliptic that starts out on the inclined circle. So we understand quite clearly that the declination of these two too comes from the fast apogee.}
\Pr{\AtKey{eL03.36-38}}{\hyperlink{oL03.36-38}{\color{Ochre}}}{How so? It is only the latitude. By “and so do Mercury and Venus, by their fast apogees as well” he tells us how to find their latitude from the fast apogee as it sets out from the node, not how to find their declination. So we find their declination from their own positions, and not from the fast apogee. Even so, it still makes sense that these two, starting on the ecliptic, enter the inclined circle.}
\Pr{\AtKey{eL03.39}}{\hyperlink{oL03.39}{\color{Ochre}}}{What makes you say that all we find for these two is their latitude? The displacement is found by another method. But he teaches us outright that it is from the ecliptic itself, and that suggests just the point he showed us in the case of the Moon’s latitude. All of them have latitude to the north and to the south of the ecliptic. Show it so that a quarter of a circle away from the node the stated degrees of latitude lie between the inclined circle and the ecliptic just as they should.}
\Pr{\AtKey{eL03.42-45}}{\hyperlink{oL03.42-45}{\color{Ochre}}}{“From its node on the Moon goes to the north of the ecliptic” too has to be understood in keeping with the node taught in the gīti verses. Unless he says it we don’t know that the Moon sets off on the inclined circle from the node that lies on that circle. He has to say “And so do Mercury and Venus, by their fast apogees as well,” too. So he must give this rule in āryā verse.}
\par\needspace{238pt}
\HeadC{s72}{When a planet can be seen}{Verse 4}{When a planet can be seen}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eL04.1}}{\hyperlink{oL04.1}{\color{Ochre}}}{To tell when the planets rise and set he gives their distances from the Sun in degrees:}
\VerseAr{\AtKey{eL04.2}}{चन्द्रोंऽशैर्द्वादशभिरविक्षिप्तोऽर्कान्तरस्थितो दृश्यः\Dn{}\\\relax नवभिर्भृगुर्भृगोस्तैर्द्व्यधिकैर्द्व्यधिकैर्यथा श्लक्ष्णाः\DDn\,४\DDn{}}{candroṃ ‘śair dvādaśabhir avikṣipto ‘rkāntarasthito dṛśyaḥ\\\relax navabhir bhṛgur bhṛgos tair dvyadhikair dvyadhikair yathā ślakṣṇāḥ}{The Moon, when it has no latitude, can be seen when it stands 12 degrees from the Sun, Venus at 9 degrees, and from Venus on the others at 2 degrees more each, the finer they are.}
\Pr{\AtKey{eL04.3-8}}{\hyperlink{oL04.3-8}{\color{Ochre}}}{\Leaf{248}“The Moon \ldots{} 12 degrees.” The word \emph{aṃśa} by itself just means a division. Now “general directions apply to particular cases.” So we take a particular kind of division here. What kind? Degrees of time. These are divisions of time. They are called degrees of time. He said, “In one breath the circle of the stars moves one minute.” That gives a single breath, the time of breathing out, the name “minute.” So 12 degrees come to 720 breaths, that is, 2 ghaṭikās. For there are 720 breaths in 2 ghaṭikās.}
\Pr{\AtKey{eL04.13-17}}{\hyperlink{oL04.13-17}{\color{Ochre}}}{Or else they are degrees of time because you can see a planet when there is an interval of time between it and the Sun, behind or ahead. So the Moon stands 12 degrees of time away. \emph{Avikṣiptaḥ}, “when it has no latitude.” \emph{Na vikṣiptaḥ}, not displaced, makes \emph{avikṣiptaḥ}. \emph{Arkāntarasthitaḥ}, “when it stands \ldots{} from the Sun.” \emph{Arkād antaram}, the distance from the Sun, is \emph{arkāntaram}. When the Moon stands at that distance from the Sun, 12 degrees of time, with no latitude, you can make it out in a sky clear of clouds and darkness.}
\Pr{\AtKey{eL04.18-20}}{\hyperlink{oL04.18-20}{\color{Ochre}}}{But when it has latitude you can see it at an interval of less or more than 2 ghaṭikās. When the Moon has latitude north of the Sun you can see it even at less than 2 ghaṭikās, since the sphere rises higher in the north. When it has latitude south, owing again to the tilt of the sphere, you can see it on the south side at more than 2 ghaṭikās. That is why he said “when it has no latitude.” So apply the correction for latitude and then look at this distance.}
\Pr{\AtKey{eL04.21-23}}{\hyperlink{oL04.21-23}{\color{Ochre}}}{“Venus at 9 degrees.” In just the same way you can see Venus without latitude when it stands 9 degrees of time away from the Sun. At 9 degrees of time too, when there is latitude, the correction for latitude works just as it does for the Moon. “From Venus on.” Take the degrees of \emph{Bhṛgu}, Venus. It would have been enough to say, “Venus at 9 degrees, at 2 degrees more each than that.” When the master names Venus a second time he makes it clear that this arc for Venus is 9 degrees and it is from those very 9 that you work out the distances in degrees for Jupiter and the rest. Otherwise, when Venus is retrograde we can actually see it rise and set at a smaller distance than that, even at 3 or 4 degrees. That is why he names Venus again.}
\Pr{\AtKey{eL04.28-29}}{\hyperlink{oL04.28-29}{\color{Ochre}}}{And he repeats “2 more, 2 more” so that we take them at intervals of 2 degrees. Otherwise it would be just 9 degrees for every one of them.}
\par\needspace{98pt}
\Pr{\AtKey{eL04.30-32}}{\hyperlink{oL04.30-32}{\color{Ochre}}}{“The finer they are.” He has given these planets in order of fineness, their bodies growing smaller. In that order, each 2 degrees farther from the Sun than the one before, you can see them when they have no latitude. He has already given the order of fineness:}
\VerseQe{\AtKey{eL04.33}}{\Leaf{249}Venus, Jupiter, Mercury, Saturn, and Mars are \Fr{1}{5}, \Fr{1}{10}, \Fr{1}{15}, \Fr{1}{20}, and \Fr{1}{25} of the Moon.}
\Pr{\AtKey{eL04.34-35}}{\hyperlink{oL04.34-35}{\color{Ochre}}}{So he has told us they are seen at these intervals in degrees of time. Jupiter is seen at 2 degrees more than Venus, in 2 ghaṭikās less \Fr{1}{6}. Mercury at 2 degrees more than Jupiter, at 13 degrees, in 2 ghaṭikās and \Fr{1}{6}. Saturn at 2 degrees more than Mercury, in 2\,\Fr{1}{2} ghaṭikās. Mars at 2 degrees more than Saturn, in 3 ghaṭikās less \Fr{1}{6}.}
\Pr{\AtKey{eL04.36-39}\Mk{mL04.36-39}{409}{409}{0}{0}}{\hyperlink{oL04.36-39}{\color{Ochre}}}{How do we know when they are invisible? Some say, “At these very same degrees.” Why? “The reading comes out the same when you run the words together. Take ‘standing at a distance from the Sun.’ What follows can mean ‘visible’ or ‘invisible.’” How can it be visible and invisible at the very same number of degrees? “When a planet comes out from the Sun you can see it at just that many degrees. When that same planet goes into the Sun you can’t see it at just that distance.”}
\Pr{\AtKey{eL04.40-42}}{\hyperlink{oL04.40-42}{\color{Ochre}}}{That won’t do. The distance is the same whether the planet’s coming out or going in. At that distance you must either see it or fail to see it. As it happens, at the degrees of time in question we do see it. So the explanation that makes the wording the same in both cases won’t do.}
\Pr{\AtKey{eL04.43-44}}{\hyperlink{oL04.43-44}{\color{Ochre}}}{How then? Here is the answer. At just that many degrees from the Sun you can see it whether it is coming out or going in. It follows that at fewer degrees you can’t see it. And even somebody who knows nothing of the science knows that at more degrees you see it all the better.}
\Pr{\AtKey{eL04.45-47}}{\hyperlink{oL04.45-47}{\color{Ochre}}}{Now to find the time here we reckon with the rising times of the signs, which vary with the geographical latitude from one place to another. If 30 degrees give the time the sign takes to rise in your own country, what will the degrees you have worked out between the Sun and the planet give? You get the time. If it equals the time of separation for the planet you want, you can see that planet. At less it has set. At more you see it all the better.}
\Pr{\AtKey{eL04.48-49}}{\hyperlink{oL04.48-49}{\color{Ochre}}}{Or use the rule of three with the rising time of a sign in your own country and 30 to find the distance in degrees for every sign. If the time a sign takes to rise gives 30 degrees, how many will the time stated for the separation of the planet you want give? You get the distance in degrees in every sign. Or, once you have found these distances in degrees, you can use them to tell when the planet will be seen at the place you want.}
\Pr{\AtKey{eL04.50-51}}{\hyperlink{oL04.50-51}{\color{Ochre}}}{This is what to do for the rising and setting of planets in the east. For their rising and setting in the west make the same reckoning with the rising time of the seventh sign from that one. You see, the signs set according to the sign that is rising.}
\par\needspace{220pt}
\HeadC{s73}{Light and shadow on the globes}{Verse 5}{Light and shadow on the globes}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eL05.1}}{\hyperlink{oL05.1}{\color{Ochre}}}{\Leaf{250}To show what makes the Earth, the planets and the stars of the asterisms shine he says:}
\VerseAr{\AtKey{eL05.2}}{भूग्रहभानां गोलार्धानि स्वच्छायया विवर्णानि\Dn{}\\\relax अर्धानि यथासारं सूर्याभिमुखानि दीप्यन्ते\DDn\,५\DDn{}}{bhūgrahabhānāṃ golārdhāni svacchāyayā vivarṇāni\\\relax ardhāni yathāsāraṃ sūryābhimukhāni dīpyante}{Of the globes of the Earth, the planets, and the stars, one half is dark with its own shadow. The other half, the one that faces the Sun, shines, each according to its bulk.}
\Pr{\AtKey{eL05.3-6}}{\hyperlink{oL05.3-6}{\color{Ochre}}}{\emph{Bhūḥ} is the Earth. The “planets” are the Sun and the others. The “stars,” \emph{bhāni}, are the lights, the stars in the sky. Together \emph{bhūḥ}, the Earth, \emph{grahāḥ}, the planets, and \emph{bhāni}, the stars, give \emph{bhūgrahabhāni}. “Of the Earth, the planets, and the stars” is \emph{bhūgrahabhānām}. “One half” of each globe. He uses the word “globe” for the bodies of the Earth and the others. So the halves of those globes are halves of bodies shaped like a sphere.}
\Pr{\AtKey{eL05.10}}{\hyperlink{oL05.10}{\color{Ochre}}}{How do we know that these planets and the rest have bodies shaped like a sphere? To begin with, some think the Earth is shaped like a cart and others that it is round like a mirror. It isn’t so. I will tell you later how we know the Earth is shaped like a sphere.}
\Pr{\AtKey{eL05.13-14}}{\hyperlink{oL05.13-14}{\color{Ochre}}}{But how do we know that these planets here are shaped like spheres? After all, the Sun and the Moon look round like mirrors, and so do the others. Besides, the way of drawing half the duration of an eclipse and so on won’t work for bodies shaped like spheres.}
\Pr{\AtKey{eL05.15-17}}{\hyperlink{oL05.15-17}{\color{Ochre}}}{That is not so. Though these planets and the rest have spherical bodies, they look round like mirrors because they are so far away. As for the way of drawing half the duration and so on, it is a matter of what you see. And since it is a matter of what you see, the master gave it taking the shapes of the disks just as they appear to the eye. Or you can give the proof of half the duration and the rest even for spheres. For latitude and the like start from the center of the disk. Once you know how much they are, half the disk of a globe is just as it would be in a round mirror. Take a box turned on a lathe. Its inside looks just as round as a mirror. So even with a sphere the proof of half the duration and the rest goes through.}
\par\needspace{98pt}
\Pr{\AtKey{eL05.20-22}}{\hyperlink{oL05.20-22}{\color{Ochre}}}{They really are spheres, then. Otherwise, with a disk round like a mirror, the waning and waxing of the Moon’s bright part wouldn’t agree with what we see. So these bodies are spherical. And it has been said:}
\VerseQe{\AtKey{eL05.23}}{The Sun is a globe of fire. The Moon is made of water and clear by nature.}
\Pr{\AtKey{eL05.24-26}}{\hyperlink{oL05.24-26}{\color{Ochre}}}{\Leaf{251}“Dark with its own shadow.” \emph{Svā chāyā}, its own shadow, is \emph{svacchāyā}. With that shadow of their own these halves are dark. There is no other reason for their being dark. It is just as one side of a pot standing out in the sun is dark with its own shadow. So it is here too. The halves that give light are the ones that face the Sun. “The other half.” Take the halves of the globes that are left when you leave out those that are dark with their own shadow. “Each according to its bulk.” The small ones have small halves, the great ones great halves. “The one that faces the Sun,” \emph{sūryābhimukha}, faces Āditya. “Shines” means gleams.}
\Pr{\AtKey{eL05.34-35}}{\hyperlink{oL05.34-35}{\color{Ochre}}}{If the halves of the planets that face the Sun gleam, why doesn’t half the Moon’s disk gleam all the time? It does. Why don’t we see it? I will tell you. At new moon the Sun is above the Moon. Then it lights up the whole upper half of the Moon’s disk. The farther the Sun hangs down to the west from the center of the Moon’s upper disk as we marked it out at new moon, the farther the center of the disk too hangs down to the west. As that center shifts, as much of the half disk of the Moon as hangs down past the semicircle we marked out at new moon, that much of the Moon’s disk we see. We can’t see the rest because it is up above. Even what faces the Sun we can’t see when the Sun’s rays cover it.}
\Pr{\AtKey{eL05.40-42}\Mk{mL05.40-42}{410}{410}{0}{0}}{\hyperlink{oL05.40-42}{\color{Ochre}}}{So however little the Moon’s disk hangs down from the Sun’s, just that much of the Moon’s clear bright part we can make out. From it come these rays of the Moon that light up the whole spread of moonlight. So then it is the rays of Savitṛ gathered together on the Moon’s disk, which is made of water and is clear by nature, that drive off the darkness of the night, just as the rays of the maker of day gathered together in a mirror or in water clear away the darkness inside a house.}
\Pr{\AtKey{eL05.43-44}}{\hyperlink{oL05.43-44}{\color{Ochre}}}{Here is something else. When you look at the elevation of the Moon’s horn, you see just that part of the Moon’s disk that lies straight in the path of the Sun, no other. And people who want to know about that do their calculation accordingly.}
\Pr{\AtKey{eL05.45-48}\Mk{mL05.45-48}{411}{411}{0}{0}}{\hyperlink{oL05.45-48}{\color{Ochre}}}{Here is how. From the first lunar day of the bright half on, work out the places of the Sun and Moon for the time when half the Sun has set. Subtract the Sun from the Moon and take the Versed Sine. As this grows day by day the bright part of the Moon grows. And the Versed Sine does go on increasing in size. So use the rule of three with that Versed Sine. If a Versed Sine equal to the Radius gives half the true disk of the Moon, how much will this Versed Sine give? You get the measure of the bright part at that moment.}
\Pr{\AtKey{eL05.49-51}}{\hyperlink{oL05.49-51}{\color{Ochre}}}{After the eighth lunar day of the bright half we find that the bright part increases as the Sine in the regular order increases, so take the Sine in the regular order. Add these Sines to the Sine equal to the Radius that is already built up, and use the rule of three. Or use the rule of three with those same Sines and half the Moon’s disk. Add what you get to half the Moon’s disk and you have the measure of the bright part.}
\Pr{\AtKey{eL05.52-53}}{\hyperlink{oL05.52-53}{\color{Ochre}}}{\Leaf{252}Just as the measure of the bright part of the Moon grows from the first lunar day of the bright half on, so from the first lunar day of the dark half on it shrinks in reverse order. So take 6 signs off the difference between the Sun and the Moon and do the very same calculation.}
\HeadD{When the Moon can be seen}
\Pr{\AtKey{eL05.54-55}}{\hyperlink{oL05.54-55}{\color{Ochre}}}{The time of visibility is how long the Moon can be seen. Here is how to find the time taken in rising. In the bright half, to begin with, the motion of the circle of the stars depends on the sign that is rising. So for as many signs and degrees as the Moon is from the Sun take the breaths those signs and degrees take to rise at your place, counting from the point that is rising.}
\Pr{\AtKey{eL05.56-59}}{\hyperlink{oL05.56-59}{\color{Ochre}}}{Like this. Add 6 signs to the Sun at sunset. That brings you to the seventh sign counting from the Sun. Add 6 signs to the Moon too. Subtract the degrees the Sun has gone in its sign from 30. What is left is the number of degrees it has yet to go in the sign. Multiply that by the rising time of the sign the Sun with 6 signs added is in, and divide by 30. You get breaths. Put them down to one side.}
\Pr{\AtKey{eL05.60-61}}{\hyperlink{oL05.60-61}{\color{Ochre}}}{Add the degrees the Sun has yet to go in its sign to the Sun with 6 signs added. From there add up the breaths the signs take to rise at your own place till you come to the degrees the Moon with 6 signs added has gone in its sign. Now multiply the degrees the Moon with 6 signs added has gone by the breaths that sign takes to rise and divide by 30. You get breaths. Add those breaths and all the breaths you summed up before to the breaths you put down to one side. Divide by 6. You get vighaṭikās. Divide by 60 and you get ghaṭikās. That gives the time of visibility in ghaṭikās and so on.}
\Pr{\AtKey{eL05.64-66}}{\hyperlink{oL05.64-66}{\color{Ochre}}}{Now the Sun and Moon move different amounts in that time, so we begin repeating until nothing changes. If 60 ghaṭikās give the daily motion of the Sun or of the Moon, how much will each of them travel in this time of visibility? Add what you get for the Sun’s motion to the Sun with 6 signs added. Add what you get for the Moon’s motion to the Moon with 6 signs added too. Keep this up until nothing changes. The time that no longer changes is the time of visibility. For that long in the night the Moon can be seen. Take the Moon with 6 signs added when it no longer changes and subtract half a circle from it. That is where the Moon sets at the end of the time of visibility.}
\Pr{\AtKey{eL05.70-74}}{\hyperlink{oL05.70-74}{\color{Ochre}}}{\Leaf{253}Now if you want to know how long before sunset the Moon will rise, do this. Add up the breaths starting at the degrees of the Sun at sunset, left as they are, and going as far as the breaths for the degrees the cool-rayed Moon has gone, also left as they are. Turn them into ghaṭikās as before and subtract them from the ghaṭikās in the length of the day. What is left is the daylight still to come. The Moon will rise with just that much of the day left.}
\Pr{\AtKey{eL05.75-78}}{\hyperlink{oL05.75-78}{\color{Ochre}}}{Here too you repeat the calculation for the Sun and Moon until nothing changes. You see, the Sun and the Moon are each ahead by the distance each travels in these nāḍikās. So subtract those distances from the two, over and over, until nothing changes. When the time of visibility has stopped changing, that is how much of the day is still left when the Moon rises. The place of the Moon when it stops changing is its place then, when it rises with that much of the day left.}
\Pr{\AtKey{eL05.79-83}}{\hyperlink{oL05.79-83}{\color{Ochre}}}{Or multiply the Moon’s daily motion by the time you first found for moonrise, the daylight left, and divide by 60. Subtract the quotient from the Moon. You now have the Moon at the time when that much daylight is left. Then find the ascendant for the time of day you first found. When that ascendant equals the Moon at the time of rising with that much daylight left, that amount of daylight left gives you the time of moonrise.}
\Pr{\AtKey{eL05.84-86}\Mk{mL05.84-86}{412}{412}{0}{0}}{\hyperlink{oL05.84-86}{\color{Ochre}}}{But if the Moon falls short of that ascendant it has risen earlier. Subtract the breaths between the ascendant and the Moon from the time you first found for the daylight left. Use the rule of three to find how far the Moon travels in those breaths and subtract that from the Moon at the first time you found for moonrise before the end of the day. That is the Moon at rising with daylight left, and that is how much daylight is left.}
\Pr{\AtKey{eL05.87-88}}{\hyperlink{oL05.87-88}{\color{Ochre}}}{When the Moon is ahead, add the breaths between them to the daylight left as before, and add the Moon’s motion for that many breaths to the Moon. Repeat until nothing changes. Or always go back to the original Moon at sunset and subtract the Moon’s motion in the time left in the day that you get at each step. Repeat with the ascendant at that time until nothing changes.}
\Pr{\AtKey{eL05.89-91}}{\hyperlink{oL05.89-91}{\color{Ochre}}}{Now if the Moon is ahead of the ascendant, how many nāḍikās will it take the Moon to rise? Add the breaths between them to the daylight left as you first found it. Add the motion for that time to the Moon. Go on till nothing changes. That gives you the ascendant and the Moon and also the time of moonrise in terms of the daylight left. That is how to find the time of visibility up to full moon. At full moon itself, if the ghaṭikās of separation are fewer than the ghaṭikās in the day, the Moon rises before the Sun has set. If there are more it rises after sunset. In either case take the amount of time between them and repeat until nothing changes, just as in the calculation you have just done.}
\Pr{\AtKey{eL05.95-96}\Mk{mL05.95-96}{413}{413}{0}{0}}{\hyperlink{oL05.95-96}{\color{Ochre}}}{\Leaf{254}From the first lunar day of the dark half on, subtract the ghaṭikās of daylight from the ghaṭikās between the Moon and Sun. For the ghaṭikās left over find their motions by the rule of three, move the Sun and Moon on and subtract the ghaṭikās of daylight again from the ghaṭikās between them. With the ghaṭikās left over find the Moon and Sun, then the ghaṭikās between them, and so on till nothing changes. With the time that no longer changes you have the rising of the Moon, before sunrise.}
\Pr{\AtKey{eL05.97-99}}{\hyperlink{oL05.97-99}{\color{Ochre}}}{Now if you want to know how long before sunset the Moon will set, do this. Find the Moon at sunrise and add 6 signs to it. Find when the Moon rose before that.}
\Pr{\AtKey{eL05.100-104}}{\hyperlink{oL05.100-104}{\color{Ochre}}}{Now take the number of ghaṭikās from the Sun at sunrise to the Moon with 6 signs added, by the rule for the rising times of signs at your own place. Repeat till this number no longer changes. How? Find the Moon’s motion in those ghaṭikās by the rule of three and add it to the Moon. Then once more find the ghaṭikās from that same Sun to the Moon with 6 signs added, just as before, until nothing changes. When that many ghaṭikās of the day have gone by, the Moon sets. Subtract them from the length of the day and what is left is the ghaṭikās remaining in the day. The Moon that no longer changes is the Moon’s place at that time, and the Moon with 6 signs added is the ascendant then.}
\Pr{\AtKey{eL05.105-106}}{\hyperlink{oL05.105-106}{\color{Ochre}}}{Now suppose you want to know, after the eighth lunar day of the bright half, how long it will take the Moon to reach the middle of the sky or where the Moon will be then. Do this. For some time after that make your own estimate of where the point of the ecliptic on the meridian and the maker of night will come close together. If the point on the meridian and the maker of night are equal, the Moon at that very place will climb to the middle of the sky in just that time.}
\Pr{\AtKey{eL05.107-110}}{\hyperlink{oL05.107-110}{\color{Ochre}}}{If the Moon is ahead it hasn’t yet reached the middle of the sky. Add the time between the point on the meridian and the Moon to your own estimate of the time and work out the point on the meridian and the Moon. Go on till they are equal. If the Moon falls short of the point on the meridian, subtract the time between them from your own estimate of the time and work out the point on the meridian and the Moon over and over till the point on the meridian and the Moon are equal. Once you have found this way where the Moon with its rays of nectar climbs to the middle of the sky, find the meridian shadow from its declination and latitude and the geographical latitude.}
\HeadD{Which horn of the Moon is higher}
\Pr{\AtKey{eL05.111-114}}{\hyperlink{oL05.111-114}{\color{Ochre}}}{\Leaf{255}Now take the Sine of the Moon’s amplitude and the base of the Moon’s gnomon. Add them if they go the same way, take their difference if they go different ways. That sum or difference is the Moon’s base at the time you want. Take the difference between this and the Sine of the Sun’s amplitude if they go the same way, since we want the Moon north or south of the Sun itself, not of the equator. Add them if they go different ways, for then the sum is the distance between Sun and Moon. Show this in a drawing or on the sphere.}
\Pr{\AtKey{eL05.115-119}}{\hyperlink{oL05.115-119}{\color{Ochre}}}{From the Sun lay off the base of the length you have just settled on, along a north-south line. The Sine of the Moon’s altitude is the upright. If the Moon is north of the Sun, lay it off east and west from the north end of the base. When the Moon is south of the Sun, lay it off east and west from the south end of that base. Once you have laid out the base and upright to the lengths you found, draw the hypotenuse through the tips of the base and upright and carry its end a long way past. Put the center where the tip of the upright meets the hypotenuse and draw the disk of the Moon.}
\Pr{\AtKey{eL05.120-125}}{\hyperlink{oL05.120-125}{\color{Ochre}}}{From the west side of the rim of that disk measure off the bright part along the hypotenuse and make a dot. The hypotenuse gives you east and west at the center of the Moon’s disk. Make a fish on it to find south and north. Mark two dots where the north-south line meets the rim of the Moon. Now take those two and the dot you made before and use the method of drawing to draw a circle that touches the tips of all three dots. What lies between this circle and the rim of the Moon’s disk is the Moon’s bright part. That is just how you see the elevation of the horn in the sky.}
\Pr{\AtKey{eL05.126-131}}{\hyperlink{oL05.126-131}{\color{Ochre}}}{After the eighth lunar day of the bright half, use the Sine of the amplitude of the ascendant at sunset just as you used the Sine of the Sun’s amplitude. Find the Sine of the altitude from the breaths between the Moon and the ascendant and lay off the upright just as before, facing west. Subtract the measure of the bright part as you found it from the measure of the Moon’s disk. What is left is the dark part. From the east side of the rim of the Moon measure off the dark part into the disk along the hypotenuse and make a dot. With that dot and the ones to the south and north draw a circle touching the tips of all three dots as before. What lies between it and the rim of the Moon’s disk is the dark part.}
\Pr{\AtKey{eL05.132-133}}{\hyperlink{oL05.132-133}{\color{Ochre}}}{From the first lunar day of the dark half on, draw the Moon at the tip of the hypotenuse, the upright facing west. From the west rim go in toward the east along the hypotenuse by the measure of the dark part and make a dot. Through that dot and the south and north dots draw a circle as before. At any time you want, take the Sine for the point of the ecliptic then setting or rising, whichever is nearer, for the Sine of the Sun’s amplitude. Find the base of the Moon’s gnomon for that time. Draw the Moon with the Sine of the altitude you get from the breaths between the ascendant for that time and the Moon as your upright. That is how to draw the Moon anywhere above the horizon.}
\Pr{\AtKey{eL05.136-138}}{\hyperlink{oL05.136-138}{\color{Ochre}}}{\Leaf{256}Now look inside an opening in the roof at the tip of an instrument laid out to scale with gnomon, base, upright and hypotenuse. You see the calculated bright part and elevation of the horn of the cool-rayed Moon. Here is how. Inside a house you have laid out properly, stretch a string as before to the north or south of the east-west line, as many fingerbreadths long as you have allowed for the Sine of the Sun’s amplitude. Make a dot. That is the Sun’s point.}
\Pr{\AtKey{eL05.139-142}}{\hyperlink{oL05.139-142}{\color{Ochre}}}{From that same east-west line to the south or north stretch a string in the direction you found, as many fingerbreadths long as the Sine you get by adding or subtracting the Moon’s amplitude and the base of its gnomon. Make a dot. That is the Moon’s point. The base is as many fingerbreadths as there are between the points of the Sun and the Moon. The upright is a plumb line as long as the Sine of the Moon’s altitude at that time.}
\Pr{\AtKey{eL05.143-145}\Mk{mL05.143-145}{414}{414}{0}{0}}{\hyperlink{oL05.143-145}{\color{Ochre}}}{Cut through the roof accordingly, at the position of the plumb line, to fit the Moon’s disk. Looking along the hypotenuse from the Sun’s point, you see the hare-marked Moon touching the top of the plumb line raised the stated number of fingerbreadths. At the head of the staff extended to the tip of the gnomon you see the bright part and the horn’s elevation just as drawn in the figure. You can show the planets too from inside the house in just this way.}
\Pr{\AtKey{eL05.146-147}}{\hyperlink{oL05.146-147}{\color{Ochre}}}{When the horizon runs over half the Moon’s disk there is no upright, so you can’t draw it. In that case work out the elevation of the horn from the rising or setting Sine and the Sine of the Moon’s amplitude. Here is how. If the Sine of the Moon’s amplitude goes south and the rising Sine north, you see the northern horn of the Moon first, because the Moon on the circle of the stars lies to the south. The Sun’s rays follow the Moon on the circle of the stars and enter the Moon’s disk along the hypotenuse. When the Sine of the Moon’s amplitude goes north and the rising Sine south, you see the Moon’s southern horn first. For the circle of the stars lies south of the Moon. And the Sun’s rays follow the circle of the stars into the Moon’s disk.}
\Pr{\AtKey{eL05.153-155}}{\hyperlink{oL05.153-155}{\color{Ochre}}}{When both go the same way to the south, take their difference. If the Sine of the Moon’s amplitude is greater you see the Moon’s northern horn first, otherwise the southern one. To the north, when the Sine of the Moon’s amplitude is greater you see the southern horn first, otherwise the northern one. When subtraction leaves no distance at all, you see both horns at once. And when you have no rising Sine and Sine of the Moon’s amplitude, then at moonset use the Sine for the point of the ecliptic that is setting and the Sine of the Moon’s amplitude to work out whether a horn sets earlier or later.}
\HeadD{Where the moonlight comes from}
\par\needspace{98pt}
\Pr{\AtKey{eL05.157-158}\Mk{mL05.157-158}{415}{415}{0}{0}}{\hyperlink{oL05.157-158}{\color{Ochre}}}{\Leaf{257}So the bright and dark parts of the Moon, the elevation of its horn, its time of visibility and so on all depend on the Sun itself. Here too is what we read in the Nirukta:}
\VerseQe{\AtKey{eL05.159}\Mk{mL05.159}{416}{416}{0}{0}}{One ray of his shines toward the Moon.}
\par\needspace{98pt}
\Pr{\AtKey{eL05.160-161}}{\hyperlink{oL05.160-161}{\color{Ochre}}}{For this must not be overlooked. It gets its light from Āditya. And there is this too:}
\VerseQe{\AtKey{eL05.162}\Mk{mL05.162}{417}{417}{0}{0}}{Suṣumṇa, a ray of the Sun, is the Moon, the gandharva.}
\Pr{\AtKey{eL05.163}}{\hyperlink{oL05.163}{\color{Ochre}}}{That too is a passage from the Veda. So this very sign tells us that the Sun’s path lies above the Moon’s path, since it won’t work out any other way. The star-planets that are left lie a long way above the Sun’s path. So the halves of their globes nearest us always shine in full. You see, the Sun’s rays going upward always light up the part nearest us. Mercury and Venus, on the other hand, are close by. The Sun’s rays get into their disks from every side, just as with a globe near a lamp. That is why neither of them shows a partial disk either.}
\Pr{\AtKey{eL05.169-172}\Mk{mL05.169-172}{418}{418}{0}{0}}{\hyperlink{oL05.169-172}{\color{Ochre}}}{If that is so, how do these planets and the rest shine when the Sun has set and there is no sunlight? There is nothing wrong with that. The Sun’s path is a long way from the Earth. So the Earth doesn’t get in the way of the rays of the Sun that go upward. Take a lamp a long way below a pot. The pot doesn’t get in the way of the light above it. From the first lunar day of the dark half on, the east side of the Moon’s disk is nearest the Sun. That is why we see it bright. And it is the Sun’s own rays that make jewels gleam. So they too give no light at night. And it is said in the Ratnaparīkṣā:}
\VerseQe{\AtKey{eL05.177}}{Once the sunlight strikes through them, crystals and the like that have the right qualities tint everything all around them far and wide with a spray of rays.}
\Pr{\AtKey{eL05.178}}{\hyperlink{oL05.178}{\color{Ochre}}}{When you hear in stories and the like that jewels themselves drive out the darkness, that story is only a way of praising them.}
\par\needspace{98pt}
\Pr{\AtKey{eL05.179}}{\hyperlink{oL05.179}{\color{Ochre}}}{\Leaf{258}Others have another view:}
\VerseQe{\AtKey{eL05.180}\Mk{mL05.180}{419}{419}{0}{0}}{We see only part of the Moon because of its own shade and the nearness of the Sun.}
\Pr{\AtKey{eL05.181-182}}{\hyperlink{oL05.181-182}{\color{Ochre}}}{The Moon looks white by its own glow, they say, and that white Moon loses its color when it comes close to the Sun.}
\Pr{\AtKey{eL05.183-185}}{\hyperlink{oL05.183-185}{\color{Ochre}}}{How could that be? If the Moon were white by nature and lost its color from being close to the Sun, then from the first lunar day of the bright half on it would be the west side of the Moon that lost its color through nearness to the Sun, not the east side. And we see the disk of the Moon facing downward. So what the followers of the Buddha say here is simply a misunderstanding.}
\par\needspace{238pt}
\HeadC{s74}{The globe of the Earth}{Verse 6}{The globe of the Earth}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eL06.1}}{\hyperlink{oL06.1}{\color{Ochre}}}{To show how the stars and the rest, the orbits and the Earth are arranged he says:}
\VerseAr{\AtKey{eL06.2}}{वृत्तभपञ्जरमध्ये कक्ष्यापरिवेष्टितः खमध्यगतः\Dn{}\\\relax मृज्जलशिखिवायुमयो भूगोलः सर्वतो वृत्तः\DDn\,६\DDn{}}{vṛttabhapañjaramadhye kakṣyāpariveṣṭitaḥ khamadhyagataḥ\\\relax mṛjjalaśikhivāyumayo bhūgolaḥ sarvato vṛttaḥ}{In the middle of the round cage of the stars, surrounded by the orbits, in the middle of space, is the globe of the Earth, made of earth, water, fire, and air, round on every side.}
\Pr{\AtKey{eL06.3-5}}{\hyperlink{oL06.3-5}{\color{Ochre}}}{\emph{Bhāni}, “the stars,” are the lights, the stars in the sky. The cage, \emph{pañjara}, of those stars, \emph{bhāni}, is \emph{bhapañjara}, “the cage of the stars.” All around in the sky the stars look as though they were in a cage. He speaks of it this way because that is how it looks. It is round, \emph{vṛtta}, and it is the cage of the stars, \emph{bhapañjara}. That makes \emph{vṛttabhapañjara}. \emph{Vṛttabhapañjaramadhyam} is “the middle of the round cage of the stars.” “Middle” means the inside, the inside of that round cage of the stars. There, “in the middle of the round cage of the stars.”}
\Pr{\AtKey{eL06.9-10}}{\hyperlink{oL06.9-10}{\color{Ochre}}}{\emph{Kakṣyāpariveṣṭitaḥ}, “surrounded by the orbits.” Surrounded, \emph{pariveṣṭitaḥ}, by the orbits, \emph{kakṣyābhiḥ}, of the planets makes \emph{kakṣyāpariveṣṭitaḥ}. \emph{Khamadhyagataḥ}, “in the middle of space.” \emph{Kham} is space, \emph{ākāśa}. Its middle is \emph{khamadhyam}. What has gone to the middle of space, \emph{khamadhyaṃ gataḥ}, is \emph{khamadhyagataḥ}. All it means is “standing in the middle of space.”}
\Pr{\AtKey{eL06.11}}{\hyperlink{oL06.11}{\color{Ochre}}}{How can the Earth stay in the middle of space with nothing to hold it up? Here is the answer. What counts above all is a thing’s own nature. It is the nature of water to wet, of fire to burn, of air to drive things along. There is nobody else to make them wet, burn or drive things along. Just so it is the nature of this very Earth to hold things up, and no part of its nature to need holding up.}
\Pr{\AtKey{eL06.12-14}\Mk{mL06.12-14}{420}{420}{0}{0}}{\hyperlink{oL06.12-14}{\color{Ochre}}}{Or take the Earth to be falling. “Let it fall down,” he says. Now what is this thing called “down”? Just as for us the Earth is down, what is down for the Earth? “Down” is a word for a direction, and directions depend on how things stand in relation to one another. For instance, where Vivasvat rises is east, where he sets is west, the way he goes when he is out of sight is north, and what is left is south. The intermediate directions lie right in between these. In the same way up and down depend on the Earth. So for the Earth itself there is nothing above and nothing below. That is why the Earth doesn’t fall. And in the same way the ocean that lies wrapped around half the Earth doesn’t fall.}
\Pr{\AtKey{eL06.20-21}}{\hyperlink{oL06.20-21}{\color{Ochre}}}{\Leaf{259}And if the Earth were falling, clods, arrows and the like thrown up into the air would never reach the Earth. Suppose you say, “The Earth falls slowly,” and people who know how to work magic can even show you this. A peg driven into the sky would have nothing to rest on.}
\Pr{\AtKey{eL06.22-25}\Mk{mL06.22-25}{421}{421}{0}{0}}{\hyperlink{oL06.22-25}{\color{Ochre}}}{Others think the Earth is held up by Śeṣa or somebody else. That makes no sense. You would have to imagine some particular support for Śeṣa and the others too. That would have another support and that one yet another. You would have a regress without end. Now if you say they stay where they are by their own power, why not suppose the Earth itself has that power?}
\Remark{The manuscripts of Bhāskara’s commentary break off here, in the middle of a line. From this sentence to the end the text is that of Someśvara, who says in his last verse that he has taken out the substance of Bhāskara’s commentary.}
\Pr{\AtKey{eL06.26}}{\hyperlink{oL06.26}{\color{Ochre}}}{So the Earth, who nurses all living things, stands still in space in keeping with the right and wrong done in the world. “The globe of the Earth, made of earth, water, fire, and air,” since we can see that for ourselves. “Round on every side.” Think of it as an evenly rounded ball of clay or the like, or of wood or the like, in the middle of an iron rod. Show the orbits of the Moon and the others outside it.}
\par\needspace{220pt}
\HeadC{s75}{Living things all around}{Verse 7}{Living things all around}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eL07.1}}{\hyperlink{oL07.1}{\color{Ochre}}}{To show the globe of the Earth he says:}
\VerseAr{\AtKey{eL07.2}\Mk{mL07.2}{422}{422}{0}{0}}{यद्वत्कदम्बपुष्पग्रन्थिः प्रचितः समन्ततः कुसुमैः\Dn{}\\\relax तद्वद्धि सर्वसत्त्वैर्जलजैः स्थलजैश्च भूगोलः\DDn\,७\DDn{}}{yadvat kadambapuṣpagranthiḥ pracitaḥ samantataḥ kusumaiḥ\\\relax tadvad dhi sarvasattvair jalajaiḥ sthalajaiś ca bhūgolaḥ}{As the head of a kadamba flower is covered with blossoms all around, so the globe of the Earth is covered with all living things, those of the water and those of the land.}
\Pr{\AtKey{eL07.3-4}}{\hyperlink{oL07.3-4}{\color{Ochre}}}{As the head of a kadamba flower is “covered,” that is, spread all over with stamens, so this globe of the Earth is clothed on every side with living things, those born in water and those born on dry land. But the living things, mountains and so on that stand on the Earth, how do they stand there? Here is the answer. Wherever living things go, there the Earth itself seems to them to be down below and the sky up above, just as to us.}
\par\needspace{220pt}
\HeadC{s76}{How the Earth grows and shrinks}{Verse 8}{How the Earth grows and shrinks}{}{}
\Pr{\AtKey{eL08.1}}{\hyperlink{oL08.1}{\color{Ochre}}}{He now explains how the Earth grows and shrinks.}
\VerseAr{\AtKey{eL08.2}}{ब्रह्मदिवसेन भूमेरुपरिष्टाद्योजनं भवति वृद्धिः\Dn{}\\\relax दिनतुल्ययैकरात्र्या मृदुपचिताया भवति हानिः\DDn\,८\DDn{}}{brahmadivasena bhūmer upariṣṭād yojanaṃ bhavati vṛddhiḥ\\\relax dinatulyayaikarātryā mṛdupacitāyā bhavati hāniḥ}{In a day of Brahmā the surface of the Earth builds up by one yojana. In a single night as long as that day the Earth loses the soil that has built up.}
\Pr{\AtKey{eL08.3-4}}{\hyperlink{oL08.3-4}{\color{Ochre}}}{\Leaf{260}The Earth gains a yojana in the form of grass, wood, ashes and so on. That is just why, when we dig for houses, trees, ponds and the like, we find fragments of pots, baskets and so on one above another.}
\Pr{\AtKey{eL08.5-7}}{\hyperlink{oL08.5-7}{\color{Ochre}}}{“In a single night as long as that day,” that is, in a night as long as Brahmā’s day. “The Earth loses the soil that has built up.” \emph{Mṛdupacitā} means built up with earth. What was built up with earth diminishes.}
\Pr{\AtKey{eL08.8}}{\hyperlink{oL08.8}{\color{Ochre}}}{But what wears away all that has built up on the Earth? At the end of Brahmā’s day, so the account goes, the clouds called Saṃvartaka release water in unbroken streams. That water wears away what has built up on the Earth.}
\par\needspace{237pt}
\HeadC{s77}{The boat}{Verse 9}{The boat}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eL09.1}}{\hyperlink{oL09.1}{\color{Ochre}}}{To put the two sides of the argument about the Earth’s turning, the first case and the answer to it, he says:}
\VerseAr{\AtKey{eL09.2}\Mk{mL09.2}{423}{423}{0}{0}}{अनुलोमगतिर्नौस्थः पश्यत्यचलं विलोमगं यद्वत्\Dn{}\\\relax अचलानि भानि तद्वत् समपश्चिमगानि लङ्कायाम्\DDn\,९\DDn{}}{anulomagatir nausthaḥ paśyaty acalaṃ vilomagaṃ yadvat\\\relax acalāni bhāni tadvat samapaścimagāni laṅkāyām}{Somebody in a boat that goes forward sees what does not move going backward. In the same way, at Laṅkā, the stars that do not move are seen going due west.}
\Pr{\AtKey{eL09.3-6}}{\hyperlink{oL09.3-6}{\color{Ochre}}}{“Somebody in a boat that goes forward,” some person going forward in a boat, “sees what does not move,” what is in fact quite still, “going backward.” Just as he sees the trees and the like on both banks of a river or on either shore of the sea going backward, just so, as the Earth turns eastward, the people on it see the motionless stars in the sky going the other way, going west. People at Laṅkā, for instance, see the stars going due west. Laṅkā is just an example. Others see it this way too.}
\Pr{\AtKey{eL09.7-10}}{\hyperlink{oL09.7-10}{\color{Ochre}}}{So it is this Earth itself that turns eastward. The circle of the lights stands still. As the Earth moves, the stretch of the circle of the stars overhead that is out in front looks as though it were rising. The one in the middle looks as though it stood in the middle of the sky, and the one a long way off looks as though it were setting. Otherwise there could be no rising and setting of a circle of the stars that stands still.}
\Pr{\AtKey{eL09.11-15}}{\hyperlink{oL09.11-15}{\color{Ochre}}}{Here is what he has failed to see. If the Earth were turning, the ocean would flood the world. The gale raised by the speed of the globe of the Earth would sweep up treetops, palaces and the rest and tear them to pieces. Even the birds flying up into the sky couldn’t get back to their own nests. So there is no sign whatever that the Earth turns. So we have to explain the rule another way. Just as a man in a boat going forward sees moving things going backward, so the stars, themselves in motion, swept along by the wind Pravaha, in their headlong rush see the things at Laṅkā going the other way. They see the motionless Earth below them as though it were turning. And we see with our own eyes the stars that rose in the east get to the west.}
\par\needspace{220pt}
\HeadC{s78}{The wind that turns the stars}{Verse 10}{The wind that turns the stars}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eL10.1}}{\hyperlink{oL10.1}{\color{Ochre}}}{He tells us what makes it turn:}
\VerseAr{\AtKey{eL10.2}}{उदयास्तमयनिमित्तं नित्यं प्रवहेण वायुना क्षिप्तः\Dn{}\\\relax लङ्कासमपश्चिमगो भपञ्जरः सग्रहो भ्रमति\DDn\,१०\DDn{}}{udayāstamayanimittaṃ nityaṃ pravaheṇa vāyunā kṣiptaḥ\\\relax laṅkāsamapaścimago bhapañjaraḥ sagraho bhramati}{To make things rise and set, the cage of the stars with the planets, driven on all the time by the wind Pravaha, turns, due west at Laṅkā.}
\Pr{\AtKey{eL10.3}}{\hyperlink{oL10.3}{\color{Ochre}}}{\Leaf{261}Rising, \emph{udaya}, and setting, \emph{astamaya}, make \emph{udayāstamayau}, the two together. “To make things rise and set” means to bring about these two, rising and setting. “Driven on all the time by the wind Pravaha,” by the wind called Pravaha, is the cage of the stars. The cage of the stars too is always in motion. The stretch of sky that is due west at Laṅkā is \emph{Laṅkāsamapaścima}. What goes there is \emph{Laṅkāsamapaścimaga}, going due west at Laṅkā. \emph{Sagraha}, “with the planets,” means the planets go with it. It “turns,” never stopping even for an instant.}
\Pr{\AtKey{eL10.4}}{\hyperlink{oL10.4}{\color{Ochre}}}{Though the planets travel eastward, still, with the cage of the stars as our reference, they pass over toward the west. We see them carried along by the great sweep of the cage of the stars, like insects on a potter’s wheel.}
\par\needspace{220pt}
\HeadC{s79}{Meru}{Verse 11}{Meru}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eL11.1}}{\hyperlink{oL11.1}{\color{Ochre}}}{He gives the measure of Meru:}
\VerseAr{\AtKey{eL11.2}}{मेरुर्योजनमात्रः प्रभाकरो हिमवता परिक्षिप्तः\Dn{}\\\relax नन्दनवनस्य मध्ये रत्नमयः सर्वतो वृत्तः\DDn\,११\DDn{}}{merur yojanamātraḥ prabhākaro himavatā parikṣiptaḥ\\\relax nandanavanasya madhye ratnamayaḥ sarvato vṛttaḥ}{Meru measures only 1 yojana. It gives light, the Himavat lies around it, it stands in the middle of the Nandana grove, it is made of jewels, and it is round on every side.}
\Pr{\AtKey{eL11.3-6}\Mk{mL11.3-6}{424}{424}{0}{0}}{\hyperlink{oL11.3-6}{\color{Ochre}}}{\emph{Yojanamātraḥ}, “measures only 1 yojana,” means a yojana is its measure. The ending \emph{mātran} is used for a measure. \emph{Prabhākaraḥ}, “it gives light.” It makes light, \emph{prabhāṃ karoti}, so it is \emph{prabhākaraḥ}. “The Himavat lies around it.” Mount Himavat surrounds it on all sides. “In the middle of the Nandana grove.” The Nandana grove is where the gods go to play. In the middle of that grove. “Made of jewels.” Jewels are gold, silver, pearls, coral, rubies, emeralds and the like. Built out of them, it is “made of jewels.” “On every side” means all around. “Round” means shaped like a ball.}
\Pr{\AtKey{eL11.11-12}\Mk{mL11.11-12}{425}{425}{0}{0}}{\hyperlink{oL11.11-12}{\color{Ochre}}}{Now those who tell the Purāṇas recite that Meru measures 100,000 yojanas. They give no reason for that. [\ldots{}] There is sound reasoning behind the diameter of the Earth we worked out from the elevation of the pole, 1,050 yojanas. Give up what is established by the rising and setting of the planets, the midday shadow, parallax in latitude and in longitude and the like, and what else have you got to go on?}
\Pr{\AtKey{eL11.14-16}}{\hyperlink{oL11.14-16}{\color{Ochre}}}{Besides, we read in the Purāṇas that Vivasvat makes it noon when he has gone over Puṣkaradvīpa. They say Jambūdvīpa measures 100,000 yojanas. From there the seven oceans and islands each measure twice as much as the one before. The seventh island is Puṣkaradvīpa. It lies many thousands of yojanas away. \Leaf{262}If Vivasvat had his noon there, then since we are in the northern half of the sphere the shadow of a gnomon here would never disappear. And we do see that shadow disappear. So it is established that at the equinox the Sun goes through the middle of Laṅkā. [\ldots{}] So it is the measure of the Earth found from the elevation of the pole that stands proved. On that Earth there is simply no room for a Meru of such enormous size.}
\Pr{\AtKey{eL11.22}}{\hyperlink{oL11.22}{\color{Ochre}}}{[\ldots{}] “Meru is too far away for us to see it.” Or do we not see it because it gives no light? Then it isn’t made of jewels.}
\Pr{\AtKey{eL11.23-24}}{\hyperlink{oL11.23-24}{\color{Ochre}}}{Besides, if Meru were of such a size, we couldn’t see the stars north of the pole. The top of Meru would hide them. So it is only the very top of that mountain of gold, made entirely of jewels of every kind, that goes by the name Meru.}
\par\needspace{238pt}
\HeadC{s80}{The two poles}{Verse 12}{The two poles}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eL12.1}}{\hyperlink{oL12.1}{\color{Ochre}}}{Where on the Earth is Meru, and where is the Mare’s Mouth? He tells us:}
\VerseAr{\AtKey{eL12.2}}{स्वर्मेरू स्थलमध्ये नरको बडवामुखं च जलमध्ये\Dn{}\\\relax अमरमरा मन्यन्ते परस्परमधःस्थिता नियतम्\DDn\,१२\DDn{}}{svarmerū sthalamadhye narako baḍavāmukhaṃ ca jalamadhye\\\relax amaramarā manyante parasparam adhaḥsthitā niyatam}{The world of the gods and Meru are in the middle of the land, the world below and the Mare’s Mouth are in the middle of the water. Those who do not die and those who do each think, always, that the others are below them.}
\Pr{\AtKey{eL12.3-6}}{\hyperlink{oL12.3-6}{\color{Ochre}}}{“The world of the gods,” \emph{svar}, stands for \emph{svarga}, the world of the gods. That and Meru are in the middle of the land. The world below and the Mare’s Mouth are in the middle of the water. \emph{Amaramarāḥ}, “those who do not die and those who do.” The ones who don’t die are the gods. The ones who die are those in the world below. They each think the others are below them. Since the Earth is down for all of them, each group thinks the others are down below them.}
\Pr{\AtKey{eL12.7}\Mk{mL12.7}{426}{426}{0}{0}}{\hyperlink{oL12.7}{\color{Ochre}}}{Wherever the iron rod goes through the Earth and comes out on the north side, that is where the world of the gods and Meru are. Where it comes out on the south side are the world below and the Mare’s Mouth.}
\par\needspace{220pt}
\HeadC{s81}{Sunrise in four cities}{Verse 13}{Sunrise in four cities}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eL13.1}}{\hyperlink{oL13.1}{\color{Ochre}}}{He names places lying a long way apart in longitude:}
\VerseAr{\AtKey{eL13.2}\Mk{mL13.2}{427}{427}{0}{0}}{उदयो यो लङ्कायां सोऽस्तमयः सवितुरेव सिद्धपुरे\Dn{}\\\relax मध्याह्नो यमकोट्यां रोमकविषयेऽर्धरात्रः स्यात्\DDn\,१३\DDn{}}{udayo yo laṅkāyāṃ so ‘stamayaḥ savitur eva siddhapure\\\relax madhyāhno yamakoṭyāṃ romakaviṣaye ‘rdharātraḥ syāt}{When the Sun rises at Laṅkā, it sets at Siddhapura. It is noon then at Yamakoṭi, and midnight in the land of Romaka.}
\Pr{\AtKey{eL13.3}}{\hyperlink{oL13.3}{\color{Ochre}}}{What is sunrise for the people of Laṅkā is sunset for the people of Siddhapura. “Noon then at Yamakoṭi.” What is sunrise for the people of the city of Laṅkā is noon for the people of Yamakoṭi, since Yamakoṭi lies a quarter of the Earth’s circumference east of Laṅkā.}
\Pr{\AtKey{eL13.5}}{\hyperlink{oL13.5}{\color{Ochre}}}{What is sunrise for the people of Laṅkā is midnight for the people of Romaka, since Romaka lies a quarter of the Earth’s circumference west of Laṅkā. Show these places in this way, each a quarter of the Earth’s circuit from the next, right where the land and water meet, the difference in longitude from one to the next measured by a quarter of a day and night.}
\par\needspace{220pt}
\HeadC{s82}{La\9036\105k\81\001 and Ujjayin\81\053}{Verse 14}{Laṅkā and Ujjayinī}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eL14.1}}{\hyperlink{oL14.1}{\color{Ochre}}}{\Leaf{263}To show how far apart places are, he says:}
\VerseAr{\AtKey{eL14.2}}{स्थलजलमध्याल्लङ्का भूकक्ष्याया भवेच्चतुर्भागे\Dn{}\\\relax उज्जयिनी लङ्कायाः तच्चतुरंशे समोत्तरतः\DDn\,१४\DDn{}}{sthalajalamadhyāl laṅkā bhūkakṣyāyā bhavec caturbhāge\\\relax ujjayinī laṅkāyāḥ taccaturaṃśe samottarataḥ}{Laṅkā lies a quarter of the Earth’s circumference away from the middle of the land and from the middle of the water. Ujjayinī lies due north of Laṅkā, at a fourth of that.}
\Pr{\AtKey{eL14.3-5}\Mk{mL14.3-5}{428}{428}{0}{0}}{\hyperlink{oL14.3-5}{\color{Ochre}}}{From the middle of the land, Meru, and from the middle of the water, the Mare’s Mouth, Laṅkā is a quarter of the way around the Earth. The Earth’s circumference is 3,298\,\Fr{17}{25}, a quarter of it 824\,\Fr{67}{100}. That is how far away it lies. Ujjayinī lies due north of Laṅkā, where land and water meet. “At a fourth of that” means at a fourth of that quarter of the Earth, a sixteenth of the Earth’s circumference, 206\,\Fr{67}{400}. That is how far Ujjayinī lies from Laṅkā.}
\Pr{\AtKey{eL14.10-11}\Mk{mL14.10-11}{429}{429}{0}{0}}{\hyperlink{oL14.10-11}{\color{Ochre}}}{On the line that runs due south and north through Laṅkā and Ujjayinī lie places like Vātsyagulma and Cakorapura. North of Ujjayinī are Daśapura, Mālavanagara, Caṭṭa, Śiva, Sthāneśvara, and so on, all the way to Meru.}
\Pr{\AtKey{eL14.12-14}}{\hyperlink{oL14.12-14}{\color{Ochre}}}{The places you get for all the planets from a handbook are for the line running due south and north through the middle of the Earth. People to the east see the Sun earlier, so subtract the correction for the difference in longitude. People to the west see it later, so there add the correction.}
\Pr{\AtKey{eL14.15-18}\Mk{mL14.15-18}{430}{430}{0}{0}}{\hyperlink{oL14.15-18}{\color{Ochre}}}{With the difference in degrees between the latitude of your own place and that of the place on the line, use the rule of three. If the degrees of the whole circle give 3,298\,\Fr{17}{25} yojanas, the circumference of the Earth, what do the degrees of the difference in latitude give? You get the distance along the north-south line in yojanas. That is the upright. A place like Ujjayinī lies off to one side of your own place. People can tell you how many yojanas away it is. That is the hypotenuse. The square root of the difference between the squares of the hypotenuse and the upright gives the base in yojanas.}
\Pr{\AtKey{eL14.19-20}\Mk{mL14.19-20}{431}{431}{0}{0}}{\hyperlink{oL14.19-20}{\color{Ochre}}}{Now if, with a colatitude equal to the Radius, [\ldots{}] if the true circumference of the Earth gives the daily motion of the planet, how much motion do the yojanas of the difference in longitude give? You get the correction for the difference in longitude. Add or subtract it as before.}
\par\needspace{220pt}
\HeadC{s83}{How much of the sky is seen}{Verse 15}{How much of the sky is seen}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eL15.1}}{\hyperlink{oL15.1}{\color{Ochre}}}{To tell us how much of the sphere of the stars we can see and how much we cannot, he says:}
\VerseAr{\AtKey{eL15.2}}{भूव्यासार्धेनोनं दृश्यं देशात् समाद् भगोलार्धम्\Dn{}\\\relax अर्धं भूमिच्छन्नं भूव्यासार्धाधिकं चैव\DDn\,१५\DDn{}}{bhūvyāsārdhenonaṃ dṛśyaṃ deśāt samād bhagolārdham\\\relax ardhaṃ bhūmicchannaṃ bhūvyāsārdhādhikaṃ caiva}{From level ground, half of the sphere of the stars is seen, less the radius of the Earth. The other half is hidden by the Earth, and it is larger by the radius of the Earth.}
\Pr{\AtKey{eL15.3-7}}{\hyperlink{oL15.3-7}{\color{Ochre}}}{\Leaf{264}\emph{Bhūvyāsa} is the diameter of the Earth. Half of that is “the radius of the Earth,” 525. Half the sphere of the stars less that much “is seen,” is visible. From where? “From level ground.” “Level” means clear, a place free of tall objects like great mountains and trees. The half hidden by the Earth cannot be seen. The unseen part is greater by the radius of the Earth.}
\Pr{\AtKey{eL15.8-12}}{\hyperlink{oL15.8-12}{\color{Ochre}}}{If you want to see this for yourself, stretch a string so that it grazes the surface of the globe of the Earth and tie it to the eastern and western horizons. For an observer on the surface of the Earth the eye follows the taut string. In the east he sees the lights half risen, in the west half set. So the part you see, between the sphere and the string, is half the sphere less the radius of the Earth. The unseen half of the sphere, between the sphere and the string, is greater by the radius of the Earth.}
\Pr{\AtKey{eL15.13-16}\Mk{mL15.13-16}{432}{432}{0}{0}}{\hyperlink{oL15.13-16}{\color{Ochre}}}{This holds on level ground. For an observer on the summit of a high mountain the portion in view increases by the height of that mountain. The Vidyādharas and others far away in the sky see a great stretch of the circle of lights, since the sight of someone far above extends without hindrance. Brahmā, at a very great distance, sees the Sun at all times.}
\Pr{\AtKey{eL15.17-18}\Mk{mL15.17-18}{433}{433}{0}{0}}{\hyperlink{oL15.17-18}{\color{Ochre}}}{Use the rule of three. If the Sun’s orbit gives 60 nāḍikās, how many do the 525 yojanas of the Earth’s radius give? The day is always shorter by twice what you get, the night longer by as much.}
\par\needspace{238pt}
\HeadC{s84}{The sky at the poles}{Verse 16}{The sky at the poles}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eL16.1}}{\hyperlink{oL16.1}{\color{Ochre}}}{To tell us what those who live on Meru and at the Mare’s Mouth see, he says:}
\VerseAr{\AtKey{eL16.2}}{देवाः पश्यन्ति भगोलार्धमुदङ्मेरुसंस्थिताः सव्यम्\Dn{}\\\relax अर्धं त्वपसव्यगतं दक्षिणबडवामुखे प्रेताः\DDn\,१६\DDn{}}{devāḥ paśyanti bhagolārdham udaṅ merusaṃsthitāḥ savyam\\\relax ardhaṃ tv apasavyagataṃ dakṣiṇabaḍavāmukhe pretāḥ}{The gods, who live on Meru, see the northern half of the sphere of the stars going around from left to right. The departed, at the southern Mare’s Mouth, see the other half going around from right to left.}
\Pr{\AtKey{eL16.3-4}\Mk{mL16.3-4}{434}{434}{0}{0}}{\hyperlink{oL16.3-4}{\color{Ochre}}}{The gods on Meru in the north see the northern half of the sphere of the stars go “from left to right,” keeping the right side toward the center. The departed at the Mare’s Mouth see the other half of the circle of the lights, the southern one, go “from right to left,” the other way around. We speak of east and the rest by the way the Sun goes. Where the Sun rises is east, where it sets is west.}
\Pr{\AtKey{eL16.8-10}}{\hyperlink{oL16.8-10}{\color{Ochre}}}{The half of the circle of the stars you see differs with the distance between places. Say a man goes north to another place. He sees the pole higher up, and as he goes on and comes to Meru the pole is overhead. Once he has gone on past Meru, the pole sinks to the south. \Leaf{265}Show this by putting the cross at the tip of the northern iron rod on top and turning the cross at the tip of the southern iron rod downward. Again, the stretch of the equator that seems to run east and west to someone at Laṅkā lies right on the horizon for those on Meru. So too at the Mare’s Mouth the Sun seems to go around like a wheel.}
\par\needspace{220pt}
\HeadC{s85}{Day and night at the poles and on the Moon}{Verse 17}{Day and night at the poles and on the Moon}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eL17.1}}{\hyperlink{oL17.1}{\color{Ochre}}}{How long do those on Meru and at the Mare’s Mouth see the Sun? He says:}
\VerseAr{\AtKey{eL17.2}}{रविवर्षार्धं देवाः पश्यन्त्युदितं रविं तथा प्रेताः\Dn{}\\\relax शशिमासार्धं पितरः शशिगाः, कुदिनार्धमिह मनुजाः\DDn\,१७\DDn{}}{ravivarṣārdhaṃ devāḥ paśyanty uditaṃ raviṃ tathā pretāḥ\\\relax śaśimāsārdhaṃ pitaraḥ śaśigāḥ, kudinārdham iha manujāḥ}{The gods see the Sun up for half a solar year, and so do the departed. The ancestors, who live on the Moon, see it for half a lunar month, and people here for half a civil day.}
\Pr{\AtKey{eL17.3-4}}{\hyperlink{oL17.3-4}{\color{Ochre}}}{The gods who live on Meru see the Sun up for “half a solar year,” that is, for six months, while it is in the six signs beginning with Aries. They see it go around like a wheel from left to right, at first just touching the horizon, then gradually leaving it behind until it reaches 24 degrees of declination. So too the departed see the Sun, once risen, for exactly half a solar year, while it is in the six signs in the southern hemisphere.}
\Pr{\AtKey{eL17.5-7}\Mk{mL17.5-7}{435}{435}{0}{0}}{\hyperlink{oL17.5-7}{\color{Ochre}}}{“The ancestors, who live on the Moon, see it for half a lunar month.” \emph{Śaśigāḥ} means those who go to the Moon. The ancestors who live in the world of the Moon see the Sun for half a lunar month, that is, for 15 lunar days. At new moon the Sun is overhead for the ancestors. That is their noon. Then, on the first lunar day and the days that follow, as the Sun sinks farther and farther, more and more of their afternoon goes by. When it is three signs away it sets. A fortnight after it sets, six signs farther on, it rises in the east. So for them a fortnight is day and a fortnight night.}
\Pr{\AtKey{eL17.10-12}}{\hyperlink{oL17.10-12}{\color{Ochre}}}{“And people here for half a civil day.” A \emph{kudina} is an Earth day, from sunrise to sunrise. People here see the Sun for half of that. Show all this on the sphere just as it is.}
\par\needspace{220pt}
\HeadC{s86}{The circles of the observer}{Verse 18}{The circles of the observer}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eL18.1}}{\hyperlink{oL18.1}{\color{Ochre}}}{To show the circle of the horizon on the sphere of the sky, he says:}
\VerseAr{\AtKey{eL18.2}\Mk{mL18.2}{436}{436}{0}{0}}{पूर्वापरमधऊर्ध्वं मण्डलमथ दक्षिणोत्तरं चैव\Dn{}\\\relax क्षितिजं समपार्श्वस्थं भानां यत्रोदयास्तमयौ\DDn\,१८\DDn{}}{pūrvāparam adhaūrdhvaṃ maṇḍalam atha dakṣiṇottaraṃ caiva\\\relax kṣitijaṃ samapārśvasthaṃ bhānāṃ yatrodayāstamayau}{One circle runs east and west, down and up, and one runs south and north. The horizon lies level at the sides, where the stars rise and set.}
\Pr{\AtKey{eL18.3-5}}{\hyperlink{oL18.3-5}{\color{Ochre}}}{The east-west circle here is as large as the sphere of the sky. That very circle goes “up,” passing above and below all the cages of the stars. So too there is another circle just as large running south and north. It passes through the south and the north and makes a cross above and one below. This is the meridian. “The horizon lies level at the sides.” Here again there is another circle just as large. It goes around the sides on the level, like a belt, and makes a cross in each of the four directions. It is called the horizon. “Where the stars rise and set.” It is on this circle that you see the stars rise and set.}
\Pr{\AtKey{eL18.10-11}\Mk{mL18.10-11}{437}{437}{0}{0}}{\hyperlink{oL18.10-11}{\color{Ochre}}}{\Leaf{266}Some call it \emph{harija}. This sphere of the sky stands outside all the cages of the stars.}
\par\needspace{238pt}
\HeadC{s87}{The six o\9040\031clock circle}{Verse 19}{The six o’clock circle}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eL19.1}}{\hyperlink{oL19.1}{\color{Ochre}}}{To show the six o’clock circle, he says:}
\VerseAr{\AtKey{eL19.2}}{पूर्वापरदिग्लग्नं क्षितिजादक्षाग्रयोश्च लग्नं यत्\Dn{}\\\relax उन्मण्डलं भवेत् तत् क्षयवृद्धी यत्र दिवसनिशोः\DDn\,१९\DDn{}}{pūrvāparadiglagnaṃ kṣitijād akṣāgrayoś ca lagnaṃ yat\\\relax unmaṇḍalaṃ bhavet tat kṣayavṛddhī yatra divasaniśoḥ}{The circle that is fixed to the horizon in the east and in the west, and fixed at the two tips of the latitude, is the six o’clock circle, by which day and night shrink and grow.}
\Pr{\AtKey{eL19.3-5}}{\hyperlink{oL19.3-5}{\color{Ochre}}}{On the meridian, at a distance in degrees equal to the latitude of your own place from the north and south crosses on the horizon, bore two holes. Fit the ends of the iron rod into them and set the sphere in place. Show the six o’clock circle on it. “Fixed to the horizon in the east and in the west” means fixed in both directions, east and west. “And fixed at the two tips of the latitude.” Fix it above the north cross on the horizon and below the south cross, at a distance from each equal to the degrees of latitude of your place. That is the six o’clock circle. \emph{Unmaṇḍala} means the circle of rising. On that circle you can see how day and night shrink and grow.}
\Pr{\AtKey{eL19.11-15}\Mk{mL19.11-15}{438}{438}{0}{0}}{\hyperlink{oL19.11-15}{\color{Ochre}}}{At the equator the six o’clock circle and the horizon are one, so day and night neither shrink nor grow. North of the equator the six o’clock circle lies above, the horizon below. So when the Sun is in the northern hemisphere it rises before it reaches the six o’clock circle, by as many ghaṭikās as there are in the ascensional difference. In the west it sets after crossing that circle. That is how the day grows when the Sun is in the northern hemisphere.}
\Pr{\AtKey{eL19.16-19}}{\hyperlink{oL19.16-19}{\color{Ochre}}}{In the southern hemisphere it rises above the horizon after crossing the six o’clock circle. It sets before it even reaches the circle. So in the southern hemisphere the night grows longer. Day and night shrink and grow by equal amounts. For this use the rule of three. If 60 give the daily motion of the planet, how much do the ghaṭikās of the ascensional difference give? When the Sun is in the northern hemisphere, subtract what you get at sunrise. In the south do the reverse. And so for people farther and farther north the shortening and lengthening of day and night become very great.}
\Pr{\AtKey{eL19.24-26}}{\hyperlink{oL19.24-26}{\color{Ochre}}}{Take a place where the Sun at the end of Gemini does not set and the day is 60 nāḍikās long. There the ascensional difference is 30 ghaṭikās and half of it 15 ghaṭikās. The Sine of that arc is the Sine of the ascensional difference. From it work backward to get the Earth Sine. If for the Radius we have this Sine of the ascensional difference, equal to the Radius, what do we have for the day radius at the end of Gemini? The Earth Sine comes out equal to the day radius at the end of Gemini.}
\Pr{\AtKey{eL19.27-29}}{\hyperlink{oL19.27-29}{\color{Ochre}}}{The square root of the sum of the squares of this Earth Sine and the Sine of the declination at the end of Gemini is the Sine of the amplitude of the Sun, equal to the Radius. So there the Sun starts from the horizon on the meridian, climbs little by little, crosses the prime vertical and passes the meridian 42 degrees south of the zenith. Then it reaches the horizon again where it first rose. There you see a day of 60 nāḍikās.}
\Pr{\AtKey{eL19.30-31}}{\hyperlink{oL19.30-31}{\color{Ochre}}}{From the Sun’s own Sine of the amplitude: if the given Sine of the amplitude gives the Earth Sine, what does the Radius give? Since the multiplier and the divisor are equal, they cancel, and the Sine of the geographical latitude is equal to the Earth Sine.}
\Pr{\AtKey{eL19.32-34}\Mk{mL19.32-34}{439}{439}{0}{0}}{\hyperlink{oL19.32-34}{\color{Ochre}}}{How is that? The latitude is 66 degrees. There the planet’s motion departs from the rule. Farther north this arrangement no longer holds.}
\par\needspace{220pt}
\HeadC{s88}{Where the observer stands}{Verse 20}{Where the observer stands}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eL20.1}}{\hyperlink{oL20.1}{\color{Ochre}}}{\Leaf{267}To explain what fixes east and the other directions, he says:}
\VerseAr{\AtKey{eL20.2}}{पूर्वापरदिग्रेखाधश्चोर्ध्वा दक्षिणोत्तरस्था च\Dn{}\\\relax एतासां सम्पातो द्रष्टा यस्मिन् भवेद् देशे\DDn\,२०\DDn{}}{pūrvāparadigrekhādhaś cordhvā dakṣiṇottarasthā ca\\\relax etāsāṃ sampāto draṣṭā yasmin bhaved deśe}{One line runs from east to west, one from below to above, and one from south to north. They cross at the place where the observer stands.}
\Pr{\AtKey{eL20.3-5}}{\hyperlink{oL20.3-5}{\color{Ochre}}}{The east-west line, the line from below to above, “and” the one that runs south and north. \emph{Ca}, “and,” brings them all together. “They cross” means that the lines meet at one point. Wherever the observer is, that is where the lines cross.}
\Pr{\AtKey{eL20.6-8}}{\hyperlink{oL20.6-8}{\color{Ochre}}}{So it is the observer who fixes the directions. Where he sees the Sun rise is east, where the Sun makes noon is south, where it sets is west, and where it makes midnight is north. Meru is north for everyone. When the Sun is at noon for the people of Laṅkā, it rises for the people of Romaka. For them east is over there at Laṅkā. With east fixed that way they see Meru to the north of their own place. When it is noon at Romaka it is sunrise for the people of Siddhapura. Their east is over there at Romaka. With respect to that, Meru lies north of their own place. So too at Yamakoṭi.}
\Pr{\AtKey{eL20.15-19}\Mk{mL20.15-19}{440}{440}{0}{0}}{\hyperlink{oL20.15-19}{\color{Ochre}}}{Draw a circle of any size on the ground and watch the shadow in the morning and in the afternoon. Where the gnomon’s shadow enters the circle is west. Where it comes out is east. Make a fish from the two tips and stretch a string through its mouth and tail. That gives the south-north direction. Or make two fish from three tips of the shadow. Where the two strings through their mouths and tails cross you can find north and south. Or work out the directions from Citrā and Svāti.}
\par\needspace{220pt}
\HeadC{s89}{The circles through the zenith}{Verse 21}{The circles through the zenith}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eL21.1}}{\hyperlink{oL21.1}{\color{Ochre}}}{He tells us what the vertical circle and the ecliptic zenith circle are:}
\VerseAr{\AtKey{eL21.2}}{ऊर्ध्वमधस्ताद् द्रष्टुर्ज्ञेयं दृङ्मण्डलं ग्रहाभिमुखम्\Dn{}\\\relax दृक्क्षेपमण्डलमपि प्राग्लग्नं स्यात् त्रिराश्यूनम्\DDn\,२१\DDn{}}{ūrdhvam adhastād draṣṭur jñeyaṃ dṛṅmaṇḍalaṃ grahābhimukham\\\relax dṛkkṣepamaṇḍalam api prāglagnaṃ syāt trirāśyūnam}{The vertical circle runs above and below the observer and faces the planet. So does the ecliptic zenith circle. Its place is the eastern ascendant less three signs.}
\Pr{\AtKey{eL21.3-5}}{\hyperlink{oL21.3-5}{\color{Ochre}}}{The vertical circle, above and below the observer, “faces the planet.” Where the observer is, there is its center. Where the planet is, there is its circumference. Show the vertical circle with a radius as great as the distance between the eye and the planet. When the planet is at noon, that very circle becomes the ecliptic zenith circle. “So does the ecliptic zenith circle.” Where the sight is thrown toward a planet south or north of the middle of the prime vertical, the planet with the larger orbit is displaced less, the one with the smaller orbit more. At noon fasten this circle at the middle of the prime vertical, with the Sine of the zenith distance for its radius.}
\Pr{\AtKey{eL21.9-12}\Mk{mL21.9-12}{441}{441}{0}{0}}{\hyperlink{oL21.9-12}{\color{Ochre}}}{How do we find it? “Its place is the eastern ascendant less three signs.” In the morning subtract the ghaṭikās of new or full moon from half the day. Turn the rest into breaths. By the rule of three find the rising time at Laṅkā in breaths for the part of its sign the Sun has crossed and subtract it. From the breaths left subtract as many rising times at Laṅkā as you can.}
\Pr{\AtKey{eL21.13-16}}{\hyperlink{oL21.13-16}{\color{Ochre}}}{\Leaf{268}Subtract just as many signs. Multiply the breaths left by 30 and divide by the rising time at Laṅkā that you could not subtract. Subtract the degrees and so on that you get, along with what you subtracted before. That gives the point of the ecliptic on the meridian in the morning. In the afternoon, since it is ahead of the Sun, for every rising time at Laṅkā that you can subtract add a sign, and so find the point that is on the meridian.}
\Pr{\AtKey{eL21.17-18}\Mk{mL21.17-18}{442}{442}{0}{0}}{\hyperlink{oL21.17-18}{\color{Ochre}}}{The master makes a rough calculation. For the ghaṭikās you want he finds the eastern ascendant by the rule for the ascendant and takes three signs off it. That gives the point of the ecliptic on the meridian. The signs cross the meridian in their rising times at Laṅkā, so the point on the meridian found with the rising times at Laṅkā is exact. Take its arc of declination and the degrees of latitude of your place. Add them when they lie in the same direction and subtract when in different directions. That gives the distance between the zenith and the Sun’s orbit. Its Sine is called the middle Sine.}
\Pr{\AtKey{eL21.21-23}}{\hyperlink{oL21.21-23}{\color{Ochre}}}{For the Moon add or subtract its latitude from its arc of declination. Since the Moon is on the inclined circle, the Sine of this with the degrees of geographical latitude added or subtracted is the Moon’s middle Sine. This also explains the middle Sine here.}
\par\needspace{220pt}
\HeadC{s90}{A sphere that turns by itself}{Verse 22}{A sphere that turns by itself}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eL22.1}}{\hyperlink{oL22.1}{\color{Ochre}}}{To explain how to make an instrument, a sphere that goes by itself, he says:}
\VerseAr{\AtKey{eL22.2}}{काष्ठमयं समवृत्तं समन्ततः समगुरुं लघुं गोलम्\Dn{}\\\relax पारततैलजलैस्तं भ्रमयेत् स्वधिया च कालसमम्\DDn\,२२\DDn{}}{kāṣṭhamayaṃ samavṛttaṃ samantataḥ samaguruṃ laghuṃ golam\\\relax pāratatailajalais taṃ bhramayet svadhiyā ca kālasamam}{Make a sphere of wood, evenly round, equally heavy on all sides, and light. With mercury, oil, and water, and with your own wits, make it turn in step with time.}
\Pr{\AtKey{eL22.3-7}\Mk{mL22.3-7}{443}{443}{0}{0}}{\hyperlink{oL22.3-7}{\color{Ochre}}}{“Of wood” means made of pieces of wood, śrīparṇī and the like, as before. “Evenly round.” The same everywhere, nowhere less or more. “Equally heavy.” Make the weight the same on every side. If it were much too heavy it would sit still like a stone. That is why he says “evenly round, equally heavy.” With “light” too, supply the word “equally.”}
\Pr{\AtKey{eL22.10-13}}{\hyperlink{oL22.10-13}{\color{Ochre}}}{How are you to make a sphere with these qualities turn? “With mercury, oil, and water.” “And with your own wits.” Use your own good sense to make it turn. \emph{Kālasamam}, “in step with time,” means keeping pace with time. Make it turn in step with time, so that one turn takes a day and a night. Like this. On the day circle marked off in 60 ghaṭikās, put in a peg that sticks out a little where Virgo and Libra meet. Put a vessel of water where you have established east, west, south, and north. Make the vessel even, round and tall, with a tiny hole in the middle of the bottom. Use your own wits to arrange it so that it takes 60 ghaṭikās for the full vessel to empty. Then go to work.}
\Pr{\AtKey{eL22.17-19}\Mk{mL22.17-19}{444}{444}{0}{0}}{\hyperlink{oL22.17-19}{\color{Ochre}}}{As long as the water runs out of the vessel, the gourd sinks under its own weight with the water and pulls the sphere along. Once set going this way, the sphere turns in a day and a night just as the real sphere of the stars does. Here is how to go about it. First tie one end of the loop of string to the copper peg. Wind the string around the instrument, starting from underneath, and bring it back to the very same spot.}
\par\needspace{238pt}
\HeadC{s91}{The half shell of the sphere}{Verse 23}{The half shell of the sphere}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eL23.1}}{\hyperlink{oL23.1}{\color{Ochre}}}{To explain where the equinoctial Sine lies, he says:}
\VerseAr{\AtKey{eL23.2}}{दृग्गोलार्धकपाले ज्यार्धेन विकल्पयेद् भगोलार्धम्\Dn{}\\\relax विषुवज्जीवाक्षभुजा तस्यास्त्ववलम्बकः कोटिः\DDn\,२३\DDn{}}{dṛggolārdhakapāle jyārdhena vikalpayed bhagolārdham\\\relax viṣuvajjīvākṣabhujā tasyās tv avalambakaḥ koṭiḥ}{In the half shell of the sphere of the observer, measure off the half of the sphere of the stars by Sines. The equinoctial Sine is the base that comes from the latitude, and the colatitude is its upright.}
\Pr{\AtKey{eL23.3-6}\Mk{mL23.3-6}{445}{445}{0}{0}}{\hyperlink{oL23.3-6}{\color{Ochre}}}{\Leaf{269}Half the sphere of the observer looks like half an earthen pot. That is why he calls it “the half shell of the sphere of the observer.” Only half the sphere of the stars can be seen. That is the half on which the calculation can be shown. “The half of the sphere of the stars” is a singular that stands for the whole kind. “Measure off \ldots{} by Sines.” Draw a circle on the ground, mark east, west, south, and north, and in each quarter mark off three signs. Divide each sign again into eight parts. Stretch strings across there. These are the bowstrings, the chords. Their halves are the Sines.}
\Pr{\AtKey{eL23.13-16}}{\hyperlink{oL23.13-16}{\color{Ochre}}}{Or here is another way of measuring it off. “The equinoctial Sine is the base that comes from the latitude.” Since the prime vertical stands north of the equator at a distance equal to the latitude, we speak of the latitude. The base of this arc of latitude, the Sine of the geographical latitude and the equinoctial Sine are so many names for the same thing. The radius is the hypotenuse. The square root of the difference of the squares of the base and the hypotenuse is the colatitude. That is the upright. Show this on the sphere.}
\Pr{\AtKey{eL23.21-24}}{\hyperlink{oL23.21-24}{\color{Ochre}}}{South of the middle of the prime vertical, at a distance equal to the Sine of the geographical latitude, tie one end of a string and carry it to the planet. That is the colatitude. The square root of the sum of the squares of the base and the upright is the hypotenuse, the Radius. Set out base, upright, and hypotenuse this way elsewhere too, wherever you lay out Sines on the half sphere of the observer.}
\par\needspace{220pt}
\HeadC{s92}{The day circle}{Verse 24}{The day circle}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eL24.1}}{\hyperlink{oL24.1}{\color{Ochre}}}{He tells us how to lay out the base and the rest from the declination and the like:}
\VerseAr{\AtKey{eL24.2}}{इष्टापक्रमवर्गं व्यासार्धकृतेर्विशोध्य यन्मूलम्\Dn{}\\\relax विषुवदुदग्दक्षिणतस्तदहोरात्रार्धविष्कम्भः\DDn\,२४\DDn{}}{iṣṭāpakramavargaṃ vyāsārdhakṛter viśodhya yan mūlam\\\relax viṣuvadudagdakṣiṇatas tad ahorātrārdhaviṣkambhaḥ}{Subtract the square of the declination you want from the square of the Radius and take the root. That is the radius of its day circle, north or south of the equator.}
\Pr{\AtKey{eL24.3-4}}{\hyperlink{oL24.3-4}{\color{Ochre}}}{“The square of the declination you want” is the square of the Sine of the declination you want for the Sun or for the Moon. Subtract it from the square of the Radius. The root of what is left is the radius of the day circle, north or south of the equator. The Sine of the declination is the base. The radius is the hypotenuse. The square root of the difference between their squares is the radius of the body’s own day circle. Show it as before, to the north in the northern hemisphere and to the south in the southern hemisphere.}
\par\needspace{238pt}
\HeadC{s93}{The rising of the signs at La\9036\105k\81\001}{Verse 25}{The rising of the signs at Laṅkā}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eL25.1}}{\hyperlink{oL25.1}{\color{Ochre}}}{He tells us how to find the rising times at Laṅkā in breaths:}
\VerseAr{\AtKey{eL25.2}\Mk{mL25.2}{446}{446}{0}{0}}{इष्टज्यागुणितमहोरात्रव्यासार्धमेव काष्ठान्त्यम्\Dn{}\\\relax स्वाहोरात्रार्धहृतं फलमजाल्लङ्कोदयप्राग्ज्याः\DDn\,२५\DDn{}}{iṣṭajyāguṇitam ahorātravyāsārdham eva kāṣṭhāntyam\\\relax svāhorātrārdhahṛtaṃ phalam ajāl laṅkodayaprāgjyāḥ}{Multiply the day radius at the end of the arc by the Sine you want and divide by the radius of its own day circle. What comes out are the eastward Sines of the risings at Laṅkā, from Aries on.}
\Pr{\AtKey{eL25.3-5}}{\hyperlink{oL25.3-5}{\color{Ochre}}}{By “the Sine you want” he means the Sines at the ends of Aries, Taurus, and Gemini. Multiply “the day radius,” that is, the radius of the body’s own day circle, by these. \emph{Kāṣṭhānta} is the end of an arc. \emph{Kāṣṭhāntya} means what is there at its end. Take the day radius there at the end of the arc of 90 degrees. Multiply it by each of the Sines you want. “Divide by the radius of its own day circle,” that is, in each case by the corresponding day radius. The results are the eastward Sines you want for the risings at Laṅkā. “From Aries on.” \emph{Ajāt}, from the Ram, means from Aries on. We want an arc, so turn the Sine into its arc.}
\Pr{\AtKey{eL25.8-11}\Mk{mL25.8-11}{447}{447}{0}{0}}{\hyperlink{oL25.8-11}{\color{Ochre}}}{\Leaf{270}From the arc of the eastward Sine at the end of Gemini subtract the arc of the eastward Sine at the end of Taurus. The remainder is the rising time of Gemini at Laṅkā in breaths. In the same way, from the arc at the end of Taurus subtract the arc at the end of Aries. What is left is the rising time of Taurus at Laṅkā in breaths. The arc for Aries itself gives the rising time of Aries at Laṅkā in breaths.}
\par\needspace{238pt}
\HeadC{s94}{The Earth Sine}{Verse 26}{The Earth Sine}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eL26.1}}{\hyperlink{oL26.1}{\color{Ochre}}}{To explain how day and night shrink and grow, he says:}
\VerseAr{\AtKey{eL26.2}\Mk{mL26.2}{448}{448}{0}{0}}{इष्टापक्रमगुणितामक्षज्यां लम्बकेन हृत्वा या\Dn{}\\\relax स्वाहोरात्रे क्षितिजा क्षयवृद्धिज्या दिननिशोः सा\DDn\,२६\DDn{}}{iṣṭāpakramaguṇitām akṣajyāṃ lambakena hṛtvā yā\\\relax svāhorātre kṣitijā kṣayavṛddhijyā dinaniśoḥ sā}{Multiply the Sine of the latitude by the declination you want and divide by the colatitude. That is the Earth Sine on its own day circle, the Sine by which day and night shrink and grow.}
\Pr{\AtKey{eL26.3-5}}{\hyperlink{oL26.3-5}{\color{Ochre}}}{“Multiplied by the declination you want” means multiplied by whatever declination you choose. Divide the Sine of the geographical latitude so multiplied by the colatitude. The result is the Earth Sine on the body’s own day circle. Here the Sine of the declination you want is the upright and the Earth Sine the base. The square root of the sum of their squares is the hypotenuse, the Sine of the amplitude of the Sun.}
\Pr{\AtKey{eL26.6-9}}{\hyperlink{oL26.6-9}{\color{Ochre}}}{Tie strings between the east and west crosses and the tips of the Sines of the Sun’s amplitude and show how the base and the upright come about. The distance between the horizon and the six o’clock circle is the Earth Sine. By it day and night shrink and grow. At the eastern horizon it is shown as a Sine between the horizon and the six o’clock circle, which lies above or below it.}
\par\needspace{238pt}
\HeadC{s95}{The rising of the signs elsewhere}{Verse 27}{The rising of the signs elsewhere}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eL27.1}}{\hyperlink{oL27.1}{\color{Ochre}}}{To explain the rising times of the signs, he says:}
\VerseAr{\AtKey{eL27.2}}{उदयति हि चक्रपादश्चरदलहीनेन दिवसपादेन\Dn{}\\\relax प्रथमोऽन्त्यश्चाथान्यौ तत्सहितेन क्रमोत्क्रमशः\DDn\,२७\DDn{}}{udayati hi cakrapādaś caradalahīnena divasapādena\\\relax prathamo ‘ntyaś cāthānyau tatsahitena kramotkramaśaḥ}{The first and the last quarter of the circle rise in a quarter of a day less the ascensional difference, the other two in a quarter of a day plus as much, in order and in reverse order.}
\Pr{\AtKey{eL27.3-6}}{\hyperlink{oL27.3-6}{\color{Ochre}}}{“Rise” means come into view. Half is above. “A quarter of the circle” is three signs. “In a quarter of a day less the ascensional difference” takes in three rising times at Laṅkā. The rising times at Laṅkā of the three beginning with Aries give 15 ghaṭikās, a quarter of a day and night. So set down in order the rising times at Laṅkā in breaths. For Aries and the rest find the ascensional difference in breaths from the latitude of your own place and subtract each from its own rising time. You have the rising times of Aries and the rest at your place.}
\Pr{\AtKey{eL27.7-11}}{\hyperlink{oL27.7-11}{\color{Ochre}}}{The last quarter of the circle is Pisces, Aquarius, and Capricorn. These too rise in a quarter of a day less the ascensional difference. “In a quarter of a day plus as much.” Here again “a quarter of a day” gives us the rising times at Laṅkā for Cancer, Leo, and Virgo, in reverse order. So they rise with the breaths of the ascensional difference for Cancer, Leo, and Virgo added in reverse order. “In order and in reverse order.” Take them forward and backward like this. Aries, Taurus, and Gemini in order, less the ascensional difference. Cancer, Leo, and Virgo in reverse order, with it added. These same ones in reverse order give Libra, Scorpio, and Sagittarius. Then Capricorn, Aquarius, and Pisces in reverse order, less the ascensional difference.}
\Pr{\AtKey{eL27.16-21}}{\hyperlink{oL27.16-21}{\color{Ochre}}}{\Leaf{271}Aries, Taurus, and Gemini lie one after the other at a slant on the ecliptic. That is why Aries rises quickly, so we take off the breaths of the ascensional difference. So too for Taurus and Gemini. This explains Capricorn and the rest as well. Cancer, Leo, and Virgo lie differently and take a long time to rise. So we add the breaths of the ascensional difference. This explains Libra and the rest as well.}
\Pr{\AtKey{eL27.22-23}}{\hyperlink{oL27.22-23}{\color{Ochre}}}{Multiply the Earth Sine by the Radius and divide by the day radius. That gives the Sine of the ascensional difference. Its arc gives the ascensional difference in breaths. Work them out separately for Aries and the other signs as you did for the rising times at Laṅkā.}
\Pr{\AtKey{eL27.24-28}}{\hyperlink{oL27.24-28}{\color{Ochre}}}{To get the ascendant at the time you want from the rising times of the signs at your place, turn the ghaṭikās from sunrise on into breaths. Subtract the rising time in breaths of what the Sun has yet to go through in its sign. Add the degrees it still has to go to the place of the Sun. Again subtract as many more rising times of whole signs as you can, and add that many signs to the Sun. Multiply what is left by 30 and divide by the rising time you could not subtract. Add the degrees and so on that you get to the Sun already increased. That gives the ascendant.}
\Pr{\AtKey{eL27.29-31}}{\hyperlink{oL27.29-31}{\color{Ochre}}}{At night too, add the ghaṭikās of the night that have passed to the length of the day in ghaṭikās, and get the ascendant by this same rule. With the ghaṭikās of the night still to come, work backward. Beginning with the degrees and so on that the Sun has gone through, subtract as many rising times in breaths as you can in reverse order. Multiply what is left by 30 and divide by the rising time of the sign you have come to. Subtract the degrees and so on that you get. That gives the ascendant at the eastern horizon.}
\Pr{\AtKey{eL27.32-34}}{\hyperlink{oL27.32-34}{\color{Ochre}}}{Now to find the time between the Sun and the ascendant. Multiply the rising time of the Sun’s sign by the degrees it still has to go through and divide by 30. You get the breaths for what the Sun still has to go through. In the same way multiply the rising time of the ascendant’s sign by the degrees of that sign already risen and divide by 30. You get the breaths for the part of the ascendant already risen. Add in the breaths in between. Divide by 6 for vighaṭikās and by 60 for ghaṭikās. That gives the time from sunrise.}
\par\needspace{238pt}
\HeadC{s96}{The height of the Sun from the time of day}{Verse 28}{The height of the Sun from the time of day}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eL28.1}}{\hyperlink{oL28.1}{\color{Ochre}}}{To find the gnomon at the time you want, he says:}
\VerseAr{\AtKey{eL28.2}}{स्वाहोरात्रेष्टज्यां क्षितिजादवलम्बकाहतां कृत्वा\Dn{}\\\relax विष्कम्भार्धविभक्ते दिनस्य गतशेषयोः शङ्कुः\DDn\,२८\DDn{}}{svāhorātreṣṭajyāṃ kṣitijād avalambakāhatāṃ kṛtvā\\\relax viṣkambhārdhavibhakte dinasya gataśeṣayoḥ śaṅkuḥ}{Multiply the Sine you want on its own day circle, taken from the horizon, by the colatitude and divide by half the diameter. That is the gnomon for what has passed of the day, or for what is left of it.}
\Pr{\AtKey{eL28.3-6}}{\hyperlink{oL28.3-6}{\color{Ochre}}}{To find the Sine you want on the day circle, start with the ghaṭikās of the day gone by or still to come. In the northern hemisphere the horizon lies below the six o’clock circle. So subtract the ghaṭikās of the ascensional difference from the ghaṭikās gone by or still to come, and the times you get are reckoned from the six o’clock circle. Turn them into breaths and take the Sine. Add the Sine of the ascensional difference in the northern hemisphere and subtract it in the other. You now have the Sine reckoned from the horizon.}
\Pr{\AtKey{eL28.7-9}\Mk{mL28.7-9}{449}{449}{0}{0}}{\hyperlink{oL28.7-9}{\color{Ochre}}}{Now use the rule of three. If we have this Sine on the circle whose radius is the radius of the sphere, how much is it on the circle whose radius is the day radius? That is called “the Sine you want on its own day circle, taken from the horizon.” Multiply the Sine you want by the colatitude and divide by half the diameter, the Radius. You get the gnomon for the time gone by in the morning or the time still to come in the afternoon.}
\Pr{\AtKey{eL28.10-13}}{\hyperlink{oL28.10-13}{\color{Ochre}}}{To find the Moon’s gnomon, watch the shadow by moonlight at night. If the Moon is in the eastern half, take the ghaṭikās for the time you want. If in the western half, find the ghaṭikās left for the Moon, those between the ascendant and the Moon’s setting. Then do the calculation you want. Find the Moon’s day radius, the Earth Sine and the Sine of the ascensional difference. With the breaths you get by reversing the correction for the ascensional difference, work as for the Sun.}
\Pr{\AtKey{eL28.14-17}}{\hyperlink{oL28.14-17}{\color{Ochre}}}{\Leaf{272}Or multiply the Sine you want on the day circle by 12 and divide by the equinoctial hypotenuse. That gives the gnomon you want. Or take the Sine for the ghaṭikās increased or decreased by the ascensional difference and correct it the other way with the Sine of the ascensional difference. Multiply it by the colatitude and by the day radius and divide by the square of the Radius. You get the gnomon. Or multiply it by 12 times the day radius and divide by the product of the equinoctial hypotenuse and the Radius. The result is the gnomon.}
\Pr{\AtKey{eL28.18-19}\Mk{mL28.18-19}{450}{450}{0}{0}}{\hyperlink{oL28.18-19}{\color{Ochre}}}{To find how many ghaṭikās of the day have passed, multiply the gnomon by the Radius and divide by the square root of the sum of the squares of the gnomon and the shadow. That gives the great gnomon. Multiply it by the Radius and divide by the colatitude to get the Sine you want on the day circle. In the north subtract the Earth Sine from this, in the south add it. Then multiply by the Radius and divide by the day radius. Turn what you get into its arc. In the north add the ascensional difference, in the south subtract it. Those are the breaths of the day gone by or still to come. Get the ghaṭikās from them as before.}
\par\needspace{220pt}
\HeadC{s97}{The base of the gnomon}{Verse 29}{The base of the gnomon}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eL29.1}}{\hyperlink{oL29.1}{\color{Ochre}}}{To show the base of the gnomon, he says:}
\VerseAr{\AtKey{eL29.2}}{विषुवज्जीवागुणितः स्वेष्टः शङ्कुः स्वलम्बकेन हृतः\Dn{}\\\relax अस्तमयोदयसूत्राद् दक्षिणतः सूर्यशङ्क्वग्रम्\DDn\,२९\DDn{}}{viṣuvajjīvāguṇitaḥ sveṣṭaḥ śaṅkuḥ svalambakena hṛtaḥ\\\relax astamayodayasūtrād dakṣiṇataḥ sūryaśaṅkvagram}{Multiply the gnomon you want by the equinoctial Sine and divide by its colatitude. That is the base of the Sun’s gnomon, to the south of the line of setting and rising.}
\Pr{\AtKey{eL29.3-4}}{\hyperlink{oL29.3-4}{\color{Ochre}}}{“The gnomon you want” is the gnomon found for the time you want. Multiply it by the equinoctial Sine, the Sine of the geographical latitude, and divide by the colatitude. That gives the base of the Sun’s gnomon south of the line of setting and rising. The base of the gnomon is the distance from the foot of the gnomon along the string running due north as far as the line of setting and rising.}
\Pr{\AtKey{eL29.5-7}}{\hyperlink{oL29.5-7}{\color{Ochre}}}{On the horizon circle tie one end of a string north or south of the eastern cross at a distance equal to the arc of the Sun’s amplitude. Tie the other end in the west just as far away, by the same arc of the Sun’s amplitude. Running east and west, this is the line of rising and setting. The space between that string and the foot of the gnomon is the base of the gnomon. The string from the foot of the gnomon to the center of the Earth is the Sine of the zenith distance. The string that reaches up from the center of the Earth to the head of the gnomon is the hypotenuse, the Radius.}
\par\needspace{238pt}
\HeadC{s98}{Where the Sun rises and sets}{Verse 30}{Where the Sun rises and sets}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eL30.1}}{\hyperlink{oL30.1}{\color{Ochre}}}{To find the Sine of the Sun’s amplitude, he says:}
\VerseAr{\AtKey{eL30.2}}{परमापक्रमजीवामिष्टज्यार्धाहतां ततो विभजेत्\Dn{}\\\relax ज्या लम्बकेन लब्धार्काग्रा पूर्वापरे क्षितिजे\DDn\,३०\DDn{}}{paramāpakramajīvām iṣṭajyārdhāhatāṃ tato vibhajet\\\relax jyā lambakena labdhārkāgrā pūrvāpare kṣitije}{Multiply the Sine of the greatest declination by the Sine you want, and divide by the Sine of the colatitude. What comes out is the Sine of the Sun’s amplitude on the horizon, in the east and in the west.}
\Pr{\AtKey{eL30.3-5}\Mk{mL30.3-5}{451}{451}{0}{0}}{\hyperlink{oL30.3-5}{\color{Ochre}}}{The Sine of the greatest declination is the Sine of 24 degrees, 1,397. Multiply it by the Sine of the base for the Sun at the point you want and divide by the colatitude. The Sine you get is the Sine of the Sun’s amplitude. That is how far north or south of the equator the Sun rises, on the circle of the horizon in the east and in the west.}
\par\needspace{238pt}
\HeadC{s99}{The Sun due east or due west}{Verse 31}{The Sun due east or due west}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eL31.1}}{\hyperlink{oL31.1}{\color{Ochre}}}{\Leaf{273}To find the gnomon on the prime vertical, he says:}
\VerseAr{\AtKey{eL31.2}}{सा विषुवज्ज्योना चेद् विषुवदुदग्लम्बकेन सङ्गुणिता\Dn{}\\\relax विषुवज्ज्यया विभक्ता लब्धः पूर्वापरे शङ्कुः\DDn\,३१\DDn{}}{sā viṣuvajjyonā ced viṣuvadudaglambakena saṅguṇitā\\\relax viṣuvajjyayā vibhaktā labdhaḥ pūrvāpare śaṅkuḥ}{If it is less than the equinoctial Sine and lies north of the equator, multiply by the colatitude and divide by the equinoctial Sine. What comes out is the gnomon on the prime vertical.}
\Pr{\AtKey{eL31.3-6}\Mk{mL31.3-6}{452}{452}{0}{0}}{\hyperlink{oL31.3-6}{\color{Ochre}}}{By “it” he means the Sine of the declination. In the northern hemisphere, when the Sine of the declination equals the equinoctial Sine, the Sun enters the prime vertical at noon itself. When the equinoctial Sine is less than the Sine of the arc of declination, the Sun passes north of the prime vertical. When the Sine of the arc of declination is less than the equinoctial Sine, it enters the prime vertical. When the Sine of the declination is less than the equinoctial Sine, multiply the Sine of the Sun’s amplitude found earlier by the colatitude and divide by the equinoctial Sine. That gives the gnomon on the prime vertical.}
\Pr{\AtKey{eL31.8-10}}{\hyperlink{oL31.8-10}{\color{Ochre}}}{At the horizon on the eastern and western sides of the prime vertical, at the distance of the Sun’s amplitude, tie the string of setting and rising. Mark where the point given by the signs and degrees the Sun has traveled meets the circle running due east and west, counting from the east point. Turn that arc of the prime vertical on the sphere until it meets the prime vertical just as far below the horizon. Tie a string between the two points on the prime vertical. Half of it is the gnomon and touches the east-west line just as before. North of the gnomon the distance to the line of setting and rising is the base of the gnomon, equal to the Sine of the Sun’s amplitude.}
\Pr{\AtKey{eL31.11-12}}{\hyperlink{oL31.11-12}{\color{Ochre}}}{Multiply the gnomon on the prime vertical by the Sine of the geographical latitude and divide by the Sine of the greatest declination. You get the Sine of the Sun’s base. For the quarter from Aries on, its arc gives the Sun. From Cancer on subtract it from 6 signs, from Libra on add 6 signs, from Capricorn on subtract the arc from the whole circle. That gives the Sun.}
\Pr{\AtKey{eL31.13-14}\Mk{mL31.13-14}{453}{453}{0}{0}}{\hyperlink{oL31.13-14}{\color{Ochre}}}{You can do it in a drawing too. Draw a circle on level ground and mark the directions. Mark two points in the east and the west at the rising and setting of the Sun’s disk. Mark a third point south of the east-west line at a distance equal to the Sine of the zenith distance at noon. With two fish draw a circle through all three points. That is the circle the Sun goes around.}
\Pr{\AtKey{eL31.15-17}}{\hyperlink{oL31.15-17}{\color{Ochre}}}{The Sun rises at the tip of the Sine of the amplitude. Following this circle it enters the prime vertical and comes to noon at a distance to the south equal to the Sine of the zenith distance. Then in due course it leaves the prime vertical in the west and sets at the tip of the western Sine of the amplitude. Where the Sun’s circle meets the east-west line, there it enters the prime vertical. On the prime vertical the distance from there to the center is the shadow of the gnomon on the prime vertical. In the southern hemisphere the Sun goes south of the prime vertical. Then it never enters the prime vertical.}
\par\needspace{238pt}
\HeadC{s100}{The Sun at noon}{Verse 32}{The Sun at noon}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eL32.1}}{\hyperlink{oL32.1}{\color{Ochre}}}{To find the gnomon and shadow at noon, he says:}
\VerseAr{\AtKey{eL32.2}}{क्षितिजादुन्नतभागानां या ज्या सा परो भवेच्छङ्कुः\Dn{}\\\relax मध्यान्नतभागज्या छाया शङ्कोस्तु तस्यैव\DDn\,३२\DDn{}}{kṣitijād unnatabhāgānāṃ yā jyā sā paro bhavec chaṅkuḥ\\\relax madhyān natabhāgajyā chāyā śaṅkos tu tasyaiva}{The Sine of the degrees by which it has risen above the horizon is the greatest gnomon. The Sine of the degrees by which it has come down from the middle is the shadow of that same gnomon.}
\Pr{\AtKey{eL32.3-4}}{\hyperlink{oL32.3-4}{\color{Ochre}}}{\Leaf{274}“Above the horizon” means above the cross due south or due north. Observe how many degrees the Sun has risen when it is in the middle of the sphere. The Sine of those degrees is the greatest gnomon. The Sine of the degrees down from the middle is the shadow of the greatest gnomon. For the noon you want, add the Sun’s degrees of declination to the degrees of geographical latitude when it is in the southern hemisphere. In the northern hemisphere subtract them. Those are the degrees down from the zenith. For the Moon add or subtract its latitude to get the degrees down from the zenith, since the Moon is on the inclined circle.}
\Pr{\AtKey{eL32.9-12}}{\hyperlink{oL32.9-12}{\color{Ochre}}}{Subtract these from 90. The remainder is the degrees of altitude. Their Sine is the Sine of the altitude. Or take the day radius for that day. In the north add its Earth Sine, in the south subtract it. Multiply by 12 and divide by the equinoctial hypotenuse. The great gnomon is the Sine of the altitude.}
\par\needspace{238pt}
\HeadC{s101}{The ecliptic zenith distance}{Verse 33}{The ecliptic zenith distance}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eL33.1}}{\hyperlink{oL33.1}{\color{Ochre}}}{To explain the ecliptic zenith distance, he says:}
\VerseAr{\AtKey{eL33.2}}{मध्यज्योदयजीवासंवर्गे व्यासदलहृते यत् स्यात्\Dn{}\\\relax तन्मध्यज्याकृत्योर्विशेषमूलं स्वदृक्क्षेपः\DDn\,३३\DDn{}}{madhyajyodayajīvāsaṃvarge vyāsadalahṛte yat syāt\\\relax tan madhyajyākṛtyor viśeṣamūlaṃ svadṛkkṣepaḥ}{Multiply the middle Sine by the rising Sine and divide by half the diameter. The root of the difference between the square of this and the square of the middle Sine is its own ecliptic zenith distance.}
\Pr{\AtKey{eL33.3-5}\Mk{mL33.3-5}{454}{454}{0}{0}}{\hyperlink{oL33.3-5}{\color{Ochre}}}{\emph{Madhyodayajīve} are the two, the middle Sine and the rising Sine. Take “the product,” what you get by multiplying them together, and divide by half the diameter. The square root of the difference between the squares of the result and the middle Sine is the body’s own ecliptic zenith distance. By “its own” he tells us that the ecliptic zenith distance differs for the orbits of the Sun and the Moon.}
\par\needspace{256pt}
\HeadC{s102}{The zenith distance in longitude, and the shift of sight}{Verse 34}{The zenith distance in longitude, and the shift of sight}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eL34.1}}{\hyperlink{oL34.1}{\color{Ochre}}}{To find the Sine of the zenith distance in longitude, he says:}
\VerseAr{\AtKey{eL34.2}}{दृग्दृक्क्षेपकृतिविशेषितस्य मूलं स्वदृग्गतिः कुवशात्\Dn{}\\\relax क्षितिजे स्वा दृक्छाया भूव्यासार्धं नभोमध्यात्\DDn\,३४\DDn{}}{dṛgdṛkkṣepakṛtiviśeṣitasya mūlaṃ svadṛggatiḥ kuvaśāt\\\relax kṣitije svā dṛkchāyā bhūvyāsārdhaṃ nabhomadhyāt}{The root of the difference between the squares of the Sine of the zenith distance and of the ecliptic zenith distance is its own zenith distance in longitude, because of the Earth. At the horizon its own shift of sight is as much as the Earth’s radius, counted from the middle of the sky.}
\Pr{\AtKey{eL34.3-5}}{\hyperlink{oL34.3-5}{\color{Ochre}}}{The square root of the difference between the squares of the Sine of the zenith distance and of the ecliptic zenith distance gives the body’s own zenith distance in longitude. “Because of the Earth.” It comes about on account of the Earth. For multiply the middle Sine by the rising Sine and divide by half the diameter. The root of the difference between the squares of this and the middle Sine gives the ecliptic zenith distance.}
\Pr{\AtKey{eL34.6-7}}{\hyperlink{oL34.6-7}{\color{Ochre}}}{Likewise take the difference between the squares of the Radius and the gnomon due to the Earth. Its root is the Sine of the zenith distance. Both this Sine and the ecliptic zenith distance come from the Earth. Since they give the result, he says “because of the Earth.”}
\Pr{\AtKey{eL34.8-12}}{\hyperlink{oL34.8-12}{\color{Ochre}}}{In “at the horizon its own shift of sight,” “its own” refers to the body’s own ecliptic zenith distance and zenith distance in longitude. “The Earth’s radius,” 525. Where does its own shift of sight at the horizon begin? “From the middle of the sky.” It comes to as much as the Radius. Because we look from the Earth, east or west of the middle of the prime vertical the zenith distance in longitude gives a parallax in longitude to be subtracted or added. In just the same way, south or north of the middle of the sphere of the stars, taking the ecliptic zenith distance gives the parallax in latitude.}
\Pr{\AtKey{eL34.13-14}}{\hyperlink{oL34.13-14}{\color{Ochre}}}{He shows how the Sines come to differ. The displacement at the horizon is as great as the radius of the Earth, both on the Sun’s orbit and on the Moon’s. Multiply the middle Sine found for the Sun’s orbit by the rising Sine for the Sun’s orbit and divide by the Radius. Subtract the square of the quotient from the square of the middle Sine. The square root is the ecliptic zenith distance on the Sun’s orbit. Likewise multiply the middle Sine found for the Moon’s orbit by its own rising Sine and divide by the Radius. Subtract the square of the quotient from the square of its own middle Sine. The square root is the ecliptic zenith distance on the Moon’s orbit.}
\Pr{\AtKey{eL34.16-17}}{\hyperlink{oL34.16-17}{\color{Ochre}}}{\Leaf{275}From the square of the Sine of the zenith distance found from the Sun’s own day circle and the rest subtract the square of the Sun’s ecliptic zenith distance. The root is the Sine of the zenith distance in longitude on the Sun’s orbit. From the square of the Sine of the zenith distance found from the Moon’s own day circle and the rest subtract the square of the Moon’s ecliptic zenith distance. The root is the Sine of the zenith distance in longitude on the Moon’s orbit. In just this way the other planets too have their zenith distance in longitude from the middle of the prime vertical.}
\Pr{\AtKey{eL34.19-22}\Mk{mL34.19-22}{455}{455}{0}{0}}{\hyperlink{oL34.19-22}{\color{Ochre}}}{In an eclipse of the Sun at sunrise the Moon is so much lower that on its orbit you see the Moon’s disk shifted east of the line to the center of the Sun’s disk. At sunset it is just the same to the west. For an observer on level ground, when the Sine of the zenith distance in longitude equals the Radius, the shift in longitude equals the radius of the Earth. So too for the shift across the ecliptic in the southern and northern halves.}
\Pr{\AtKey{eL34.23-24}}{\hyperlink{oL34.23-24}{\color{Ochre}}}{Use the rule of three here. If a Sine of the zenith distance in longitude equal to the Radius gives a shift in longitude as great as the radius of the Earth in yojanas, how much does the Sine of the zenith distance in longitude at the time you want give? Again use the rule of three. If the true hypotenuse in yojanas gives as many minutes as the Radius, how many do the yojanas of the shift in longitude give?}
\Pr{\AtKey{eL34.25-27}\Mk{mL34.25-27}{456}{456}{0}{0}}{\hyperlink{oL34.25-27}{\color{Ochre}}}{In the first rule of three the Radius is the divisor, in the second the multiplier. They are the same, so cancel them. For the zenith distances in longitude of the Sun and the Moon, the multiplier is the radius of the Earth, the divisor the true hypotenuse in yojanas. The results are minutes. Subtract the Sun’s minutes from the Moon’s and use the rule of three. If the difference between their true daily motions gives 60 nāḍikās, how many do these minutes give? The nāḍikās you get are the ghaṭikās of the parallax in longitude.}
\Pr{\AtKey{eL34.28-31}}{\hyperlink{oL34.28-31}{\color{Ochre}}}{In the eastern half the planet is shifted east on its orbit. So the meeting is earlier, and you take these ghaṭikās off the time of the eclipse. In the western half it is shifted west, so the meeting is still to come, after as much time as the ghaṭikās of the parallax in longitude, and you add them. Repeat the work until nothing changes.}
\Pr{\AtKey{eL34.32-34}\Mk{mL34.32-34}{457}{457}{0}{0}}{\hyperlink{oL34.32-34}{\color{Ochre}}}{In the same way we have found the minutes of parallax of the Sun and the Moon across the ecliptic by the rule of three, as before. If the middle Sines of the Sun and the Moon lie in the same direction, take the difference between their minutes of parallax in latitude. Otherwise take the sum. That gives the parallax in latitude. Next subtract the node from the Moon at the middle of the eclipse. Take the Sine of the base of what is left, south or north, multiply by 4\,\Fr{1}{2} and divide by the Radius. That gives the latitude. Add the parallax in latitude and the latitude if they lie in the same direction, subtract if in different directions. That gives the true latitude. “True latitude” and “parallax in latitude” are used as names for the same thing.}
\Pr{\AtKey{eL34.38-41}}{\hyperlink{oL34.38-41}{\color{Ochre}}}{From this parallax in latitude find half the duration. Subtract it from the time of the lunar day at the middle of the eclipse. What is left is the time of the touch. With it work out the parallax in longitude as before. Increase half the duration by the difference in ghaṭikās between the parallaxes in longitude at the touch and at the middle. Subtract it again from the time of the middle. Keep finding half the duration until it stays the same.}
\Pr{\AtKey{eL34.42-44}}{\hyperlink{oL34.42-44}{\color{Ochre}}}{For the release, add the half duration you first found to the time of the lunar day at the middle. As before, increase half the duration by the difference in ghaṭikās between the parallaxes in longitude at the release and at the middle. Add it again to the time of the lunar day at the middle, find the ghaṭikās of the parallax in longitude as before, and increase half the duration by the difference between this parallax and the one at the middle. Keep doing the same thing until the result stays the same.}
\Pr{\AtKey{eL34.45-47}}{\hyperlink{oL34.45-47}{\color{Ochre}}}{\Leaf{276}Find the distances in minutes that the Sun and Moon travel in the half duration you have thus made steady. For the touch subtract them from the Sun and Moon at the middle of the eclipse. For the release add them. You have the two at the times of the touch and the release. When the two parallaxes in longitude fall one in the east and one in the west, add their sum to half the duration to get the true half duration.}
\Pr{\AtKey{eL34.48-50}}{\hyperlink{oL34.48-50}{\color{Ochre}}}{On level ground, with a string as long as the Radius, draw a circle and mark the directions. In the eastern part of the circle set two points north or south of the east-west line, at a distance equal to the arc of the rising Sine. Stretch a string through the two points and draw a line. That is the rising Sine. Again, with the middle for the center of the circle and a string as long as the middle Sine, swing a circle. That is the circle of the middle Sine.}
\Pr{\AtKey{eL34.51-53}}{\hyperlink{oL34.51-53}{\color{Ochre}}}{Draw two lines by carrying two strings from the two points on the circumference of the circle of the Radius to the center. Set out half the chord between them on the circle of the middle Sine, just as before, to the north or south of the east-west line. The square root of the difference between its square and the square of the middle Sine gives the upright on the circle of the middle Sine, the Sine of the ecliptic zenith distance.}
\Pr{\AtKey{eL34.54}}{\hyperlink{oL34.54}{\color{Ochre}}}{Mark two points to the east and west on the circle of the Radius at a distance equal to the arc of the rising Sine. Take the Sine of the zenith distance at noon. Mark the point of the ecliptic zenith distance that far south of the center of the circle. Make fish from the three points. From the crossing of the strings through their mouths and tails swing a circle through the three points. That is the circle the Sun goes around.}
\Pr{\AtKey{eL34.56-57}}{\hyperlink{oL34.56-57}{\color{Ochre}}}{Wherever the Sun stands on it above the horizon, the string between it and the center is the Sine of the zenith distance, the hypotenuse. The Sine of the ecliptic zenith distance, fixed in place, is the upright. From its tip to the tip of the Sine of the zenith distance, marked by the point for the Sun, the space between is the Sine of the zenith distance in longitude. It runs east and west. In this way we get a triangle of just this kind.}
\par\needspace{255pt}
\HeadC{s103}{The correction for the latitude of the place}{Verse 35}{The correction for the latitude of the place}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eL35.1}}{\hyperlink{oL35.1}{\color{Ochre}}}{To explain what to subtract and what to add at rising and setting on account of the latitude, he says:}
\VerseAr{\AtKey{eL35.2}}{विक्षेपगुणाक्षज्या लम्बकभक्ता भवेदृणमुदक्स्थे\Dn{}\\\relax उदये धनमस्तमये दक्षिणगे धनमृणं चन्द्रे\DDn\,३५\DDn{}}{vikṣepaguṇākṣajyā lambakabhaktā bhaved ṛṇam udaksthe\\\relax udaye dhanam astamaye dakṣiṇage dhanam ṛṇaṃ candre}{Multiply the Sine of the geographical latitude by the latitude and divide by the colatitude. When the Moon stands in the north, this is subtracted at rising and added at setting. When it stands in the south, it is added at rising and subtracted at setting.}
\Pr{\AtKey{eL35.3-6}\Mk{mL35.3-6}{458}{458}{0}{0}}{\hyperlink{oL35.3-6}{\color{Ochre}}}{Multiply the Sine of the geographical latitude by the latitude and divide by the colatitude. The result is in minutes. When the Moon has northern latitude subtract it at rising and add it at setting. When the Moon has southern latitude add it at rising and subtract it at setting. The reason for subtracting and adding is the same as the proof of the result for the Sun’s ascensional difference.}
\par\needspace{272pt}
\HeadC{s104}{The correction for the northward and the southward course}{Verse 36}{The correction for the northward and the southward course}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eL36.1}}{\hyperlink{oL36.1}{\color{Ochre}}}{To explain what to subtract and what to add according to the northward or southward course, he says:}
\VerseAr{\AtKey{eL36.2}}{विक्षेपापक्रमगुणमुत्क्रमणं विस्तरार्धकृतिभक्तम्\Dn{}\\\relax उदगृणधनमुदगयने दक्षिणगे धनमृणं याम्ये\DDn\,३६\DDn{}}{vikṣepāpakramaguṇam utkramaṇaṃ vistarārdhakṛtibhaktam\\\relax udagṛṇadhanam udagayane dakṣiṇage dhanam ṛṇaṃ yāmye}{Multiply the reversed Sine by the latitude and by the declination and divide by the square of half the diameter. When the Moon stands in the north, this is subtracted on its northward course and added on its southward course. When it stands in the south, it is added on the first and subtracted on the second.}
\Pr{\AtKey{eL36.3-4}}{\hyperlink{oL36.3-4}{\color{Ochre}}}{\Leaf{277}\emph{Vikṣepāpakramau} are the two, latitude and declination. What he means is the Versed Sine for the Moon with three signs added, multiplied by the latitude and the greatest declination.}
\Pr{\AtKey{eL36.5-7}}{\hyperlink{oL36.5-7}{\color{Ochre}}}{How do we know it is the reversed Sine for the Moon with three signs added? The very word “reversed” tells us to add three signs. Multiply the Versed Sine for the Moon with three signs added. Divide by the square of the Radius. The result is in minutes. On the northward course subtract it for northern latitude, add it for southern. On the southward course add the very same result for northern latitude and subtract it in the south, that is, subtract it for southern latitude.}
\Pr{\AtKey{eL36.10-13}}{\hyperlink{oL36.10-13}{\color{Ochre}}}{There is a reason for subtracting and adding too. When the latitude and the course agree in direction, we find the planet that much farther on, so we subtract that much at the rising and setting horizons. When they differ in direction the planet falls that much short, so we add it. This calculation holds for all the planets at their own rising and setting. It does not hold at noon or midnight.}
\par\needspace{220pt}
\HeadC{s105}{What covers what}{Verse 37}{What covers what}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eL37.1}}{\hyperlink{oL37.1}{\color{Ochre}}}{To describe what the Moon and the others are made of, he says:}
\VerseAr{\AtKey{eL37.2}}{चन्द्रो जलमर्कोऽग्निर्मृद्भूच्छायापि या तमस्तद्धि\Dn{}\\\relax छादयति शशी सूर्यं, शशिनं महती च भूच्छाया\DDn\,३७\DDn{}}{candro jalam arko ‘gnir mṛd bhūcchāyāpi yā tamas tad dhi\\\relax chādayati śaśī sūryaṃ, śaśinaṃ mahatī ca bhūcchāyā}{The Moon is water, the Sun is fire, the Earth is soil, and its shadow is that darkness. The Moon covers the Sun, and the great shadow of the Earth covers the Moon.}
\Pr{\AtKey{eL37.3}}{\hyperlink{oL37.3}{\color{Ochre}}}{This disk of the Moon that we see is plainly water. The Sun is fire since it is hot by nature. The Earth, the ground, is made of soil. The Earth’s shadow is darkness by nature. “The Moon covers the Sun.” The Sun is above and the Moon below it covers it. “And the great shadow of the Earth covers the Moon.” There is a difference between the two things that seize. The Earth’s shadow is large and the Moon small, the Moon small and the maker of day large.}
\par\needspace{238pt}
\HeadC{s106}{The middle of an eclipse}{Verse 38}{The middle of an eclipse}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eL38.1}}{\hyperlink{oL38.1}{\color{Ochre}}}{When do the two eclipses take place? To explain this, he says:}
\VerseAr{\AtKey{eL38.2}}{स्फुटशशिमासान्तेऽर्कं पातासन्नो यदा प्रविशतीन्दुः\Dn{}\\\relax भूच्छायां पक्षान्ते तदाधिकोनं ग्रहणमध्यम्\DDn\,३८\DDn{}}{sphuṭaśaśimāsānte ‘rkaṃ pātāsanno yadā praviśatīnduḥ\\\relax bhūcchāyāṃ pakṣānte tadādhikonaṃ grahaṇamadhyam}{When the Moon, close to a node, enters the Sun at the end of a true lunar month, or the shadow of the Earth at the end of the half month, the middle of the eclipse comes later or earlier.}
\Pr{\AtKey{eL38.3-5}}{\hyperlink{oL38.3-5}{\color{Ochre}}}{A “true lunar month” is a lunar month reckoned by the true motions. “At the end” is when it is over, at new moon. “The Sun” is the Sun himself. “Close to a node” means near a node in its motion along the path of latitude. “When the Moon enters” is when there is an eclipse of the Sun. Or when, “at the end of the half month,” at the end of the full-moon day, the Moon close to a node enters the shadow of the Earth. Then the middle of the eclipse comes later or earlier.}
\Pr{\AtKey{eL38.6-7}}{\hyperlink{oL38.6-7}{\color{Ochre}}}{In the eastern half, the time the true lunar day ends gives too late a time for the middle of the eclipse. So subtract the ghaṭikās of the parallax in longitude there, since the middle of the eclipse is already that far past. In the western half the time the true lunar day ends gives too early a time for the middle of the eclipse. So add the ghaṭikās of the parallax in longitude there, since the middle of the eclipse is still to come.}
\par\needspace{238pt}
\HeadC{s107}{How long the shadow of the Earth is}{Verse 39}{How long the shadow of the Earth is}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eL39.1}}{\hyperlink{oL39.1}{\color{Ochre}}}{\Leaf{278}He tells us the size of the Earth’s shadow:}
\VerseAr{\AtKey{eL39.2}}{भूरविविवरं विभजेद् भूगुणितं तु रविभूविशेषेण\Dn{}\\\relax भूच्छायादीर्घत्वं लब्धं भूगोलविष्कम्भात्\DDn\,३९\DDn{}}{bhūravivivaraṃ vibhajed bhūguṇitaṃ tu ravibhūviśeṣeṇa\\\relax bhūcchāyādīrghatvaṃ labdhaṃ bhūgolaviṣkambhāt}{Multiply the distance between the Earth and the Sun by the Earth and divide by the difference between the Sun and the Earth. What comes out is the length of the shadow, from the diameter of the Earth’s globe on.}
\Pr{\AtKey{eL39.3-4}\Mk{mL39.3-4}{459}{459}{0}{0}}{\hyperlink{oL39.3-4}{\color{Ochre}}}{“The distance between the Earth and the Sun” is the space between the Earth and the Sun, the Sun’s hypotenuse in yojanas, 459,585. “By the Earth” means multiply by the diameter of the Earth, 1,050. Divide “by the difference between the Sun and the Earth,” the difference between the two diameters, 4,410 and 1,050, which is 3,360. That gives the length of the shadow of the globe of the Earth, 143,620, reckoned from the diameter of the globe of the Earth.}
\Pr{\AtKey{eL39.5-6}}{\hyperlink{oL39.5-6}{\color{Ochre}}}{Here again we calculate the shadow cast by a lamp. The Sun’s diameter is the lamp, the base. The Earth’s diameter is the gnomon. The difference between the Sun and the Earth is the difference between their diameters. The Sun’s hypotenuse in yojanas is the distance between the gnomon and the lamp. That gives the connection with the rule for a lamp’s shadow.}
\Pr{\AtKey{eL39.7-9}}{\hyperlink{oL39.7-9}{\color{Ochre}}}{The very calculation of a lamp’s shadow proves it. Tie together the two strings along the sides of the circles of the Sun and the globe of the Earth and the two strings for the diameters of the Sun and the Earth. You see the Earth’s shadow tapering steadily from the diameter of the Earth on.}
\par\needspace{238pt}
\HeadC{s108}{The darkness where the Moon passes}{Verse 40}{The darkness where the Moon passes}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eL40.1}}{\hyperlink{oL40.1}{\color{Ochre}}}{To find the shadow of the Earth on the Moon’s orbit, he says:}
\VerseAr{\AtKey{eL40.2}}{छायाग्रचन्द्रविवरं भूविष्कम्भेण तत् समभ्यस्तम्\Dn{}\\\relax भूच्छायया विभक्तं विद्यात् तमसः स्वविष्कम्भम्\DDn\,४०\DDn{}}{chāyāgracandravivaraṃ bhūviṣkambheṇa tat samabhyastam\\\relax bhūcchāyayā vibhaktaṃ vidyāt tamasaḥ svaviṣkambham}{Multiply the distance between the tip of the shadow and the Moon by the diameter of the Earth and divide by the shadow of the Earth. That is to be known as the diameter of the darkness.}
\Pr{\AtKey{eL40.3-4}}{\hyperlink{oL40.3-4}{\color{Ochre}}}{“The distance between the tip of the shadow and the Moon” goes from the very tip of the Earth’s shadow to the Moon. From the length of the Earth’s shadow, 143,620, subtract the Moon’s hypotenuse, 34,377. That gives 109,243 for the distance between the tip of the shadow and the Moon. Multiply by the diameter of the Earth, 1,050, and divide by the length of the Earth’s shadow, 143,620. The quotient, the diameter of the darkness, is 799. This is the diameter of the Earth’s shadow on the Moon’s orbit at its eclipse.}
\Pr{\AtKey{eL40.5-6}}{\hyperlink{oL40.5-6}{\color{Ochre}}}{If the Moon’s hypotenuse in yojanas gives the Radius, 3,438, what does half the diameter of the darkness give? You get the measure of half the diameter of the darkness in minutes, 39, and 56 seconds. \Leaf{279}In the same way find the diameters of the Sun and the Moon in minutes from their own true hypotenuses in yojanas. Multiply the Sun’s diameter, 4,410, by the Radius, 3,438, and divide by the Sun’s hypotenuse in yojanas, 459,585. The Sun’s disk measures 33 minutes, 00 seconds. Multiply the Moon’s diameter, 315, by the Radius, 3,438, and divide by the Moon’s hypotenuse in yojanas, 34,377. The Moon’s disk measures 31 minutes, 30 seconds.}
\par\needspace{238pt}
\HeadC{s109}{Half the duration}{Verse 41}{Half the duration}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eL41.1}}{\hyperlink{oL41.1}{\color{Ochre}}}{To explain half the duration, he says:}
\VerseAr{\AtKey{eL41.2}}{तच्छशिसम्पर्कार्धकृतेः शशिविक्षेपवर्गितं शोध्यम्\Dn{}\\\relax स्थित्यर्धमस्य मूलं ज्ञेयं चन्द्रार्कदिनभोगात्\DDn\,४१\DDn{}}{tacchaśisamparkārdhakṛteḥ śaśivikṣepavargitaṃ śodhyam\\\relax sthityardham asya mūlaṃ jñeyaṃ candrārkadinabhogāt}{From the square of half the sum of this and the Moon subtract the square of the Moon’s latitude. The root of that is half the duration, to be known by the daily motions of the Moon and the Sun.}
\Pr{\AtKey{eL41.3-5}}{\hyperlink{oL41.3-5}{\color{Ochre}}}{“Half the sum” for the one that is covered and the one that covers means half the sum of their diameters. The square of that is “the square of half the sum of this and the Moon.” From it subtract the square of the Moon’s latitude. In both eclipses the latitude comes from the Moon. In an eclipse of the Sun take the true latitude, that is, the latitude with the parallax in latitude added or subtracted. The root of the difference is half the duration.}
\Pr{\AtKey{eL41.9-11}\Mk{mL41.9-11}{460}{460}{0}{0}}{\hyperlink{oL41.9-11}{\color{Ochre}}}{How? “By the daily motions of the Moon and the Sun.” By \emph{candrārkadinabhoga} he means how far the Moon and Sun go in a day. Since both move the same way, use the rule of three with the difference in their daily motions. If the difference between the motions of Sun and Moon gives 60 nāḍikās, how much do the minutes of half the duration give? You get half the duration in ghaṭikās.}
\par\needspace{220pt}
\HeadC{s110}{Half the totality}{Verse 42}{Half the totality}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eL42.1-2}}{\hyperlink{oL42.1-2}{\color{Ochre}}}{Find half the totality in the same way. How? He gives this rule:}
\VerseAr{\AtKey{eL42.3}}{चन्द्रव्यासार्धोनस्य वर्गितं यत्तमोमयार्धस्य\Dn{}\\\relax विक्षेपकृतिविहीनं तस्मान्मूलं विमर्दार्धम्\DDn\,४२\DDn{}}{candravyāsārdhonasya vargitaṃ yat tamomayārdhasya\\\relax vikṣepakṛtivihīnaṃ tasmān mūlaṃ vimardārdham}{Take half of the darkness less the radius of the Moon, square it, subtract the square of the latitude, and take the root. That is half the totality.}
\Pr{\AtKey{eL42.4-5}}{\hyperlink{oL42.4-5}{\color{Ochre}}}{That is the rule. For the touch subtract half the duration from the time of the lunar day, for the release add it. With the ghaṭikās of half the duration work out the Sun, the Moon, and the node for the touch and the release, then the latitudes again for the touch and the release. From them find the two half durations. Keep on until nothing changes.}
\Pr{\AtKey{eL42.6-10}}{\hyperlink{oL42.6-10}{\color{Ochre}}}{You can see the proof in a geometrical construction. Draw a circle with half the diameter of the disk that is to be seized. That is the disk that is to be seized. Now open the compasses to half the sum of the diameters and with the very same center draw another circle. That is the circle of half the sum for the one that is seized and the one that seizes.}
\Pr{\AtKey{eL42.11-12}\Mk{mL42.11-12}{461}{461}{0}{0}}{\hyperlink{oL42.11-12}{\color{Ochre}}}{Stretch a string equal to the latitude along the south-north line from the center, north or south according to its direction, and mark a point. By the fish construction draw an east-west line through it. [Sūryadeva:] Now from the tip of the latitude stretch a string toward the west as far as the circumference of the circle of contact. Where it meets the circumference drawn with half the sum, there the center of the disk must be at the time of the touch. The string that reaches both centers, the radius of the circle of half the sum, is the hypotenuse. The latitude is the base. The square root of the difference of their squares is the upright. At the time when the whole of the one to be seized is covered, the distance between the centers is half the difference between the two disks. That is the hypotenuse. The latitude is the base. From its tip to the center of the one to be seized is the upright, as in the figure for half the duration.}
\par\needspace{220pt}
\HeadC{s111}{What stays bright}{Verse 43}{What stays bright}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eL43.1}}{\hyperlink{oL43.1}{\color{Ochre}}}{\Leaf{280}To find how much the bite leaves over, he says:}
\VerseAr{\AtKey{eL43.2}}{तमसो विष्कम्भार्धं शशिविष्कम्भार्धवर्जितमपोह्य\Dn{}\\\relax विक्षेपाद्यच्छेषं न गृह्यते तच्छशाङ्कस्य\DDn\,४३\DDn{}}{tamaso viṣkambhārdhaṃ śaśiviṣkambhārdhavarjitam apohya\\\relax vikṣepād yac cheṣaṃ na gṛhyate tac chaśāṅkasya}{Subtract the radius of the Moon from the radius of the darkness, and this from the latitude. What is left is the part of the Moon that is not seized.}
\Pr{\AtKey{eL43.3-4}}{\hyperlink{oL43.3-4}{\color{Ochre}}}{Subtract the radius of the darkness less the radius of the Moon from the Moon’s latitude. What is left is the part of the Moon that is not covered. At the middle of the eclipse, as great as the latitude is, north or south, just so great is the distance between their centers.}
\Pr{\AtKey{eL43.5-7}}{\hyperlink{oL43.5-7}{\color{Ochre}}}{But when the latitude is greater than the difference between the radii of the Moon and the darkness, you see the Moon’s disk jutting just that much farther out of the darkness on the far side of the line between the centers of the disks. Subtract the part of the Moon that is not seized from the Moon’s disk. What is left is the measure of the bite. The same holds for the Sun as for the Moon.}
\par\needspace{220pt}
\HeadC{s112}{The bite at a given moment}{Verse 44}{The bite at a given moment}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eL44.1}}{\hyperlink{oL44.1}{\color{Ochre}}}{To explain the bite at the time you want, he says:}
\VerseAr{\AtKey{eL44.2}\Mk{mL44.2}{462}{462}{0}{0}}{विक्षेपवर्गसहितात् स्थितिमध्यादिष्टवर्जितान्मूलम्\Dn{}\\\relax सम्पर्कार्धाच्छोध्यं शेषस्तात्कालिको ग्रासः\DDn\,४४\DDn{}}{vikṣepavargasahitāt sthitimadhyād iṣṭavarjitān mūlam\\\relax samparkārdhāc chodhyaṃ śeṣas tātkāliko grāsaḥ}{Take the middle of the duration less what you want, add the square of the latitude and take the root. Subtract this from half the sum. What is left is the bite at that moment.}
\Pr{\AtKey{eL44.3-5}}{\hyperlink{oL44.3-5}{\color{Ochre}}}{“The square of the latitude.” “Add” means take it together with that square. The duration goes from the touch to the release. “The middle of the duration” is half the duration. “Less what you want” means with the time you want taken off. From that sum take the root. Subtract it “from half the sum,” that is, from half the sum of the diameters. What is left is the bite at that moment.}
\Pr{\AtKey{eL44.6-8}}{\hyperlink{oL44.6-8}{\color{Ochre}}}{Take half the duration less the time you want, multiply by the difference in daily motions and divide by 60. That gives minutes. Add the square of that many minutes to the square of the latitude, also in minutes, and take the square root. The root is the hypotenuse. The one that seizes has come in as far as this hypotenuse.}
\par\needspace{256pt}
\HeadC{s113}{The deflection}{Verse 45}{The deflection}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eL45.1}}{\hyperlink{oL45.1}{\color{Ochre}}}{To explain the Sine of the deflection, he says:}
\VerseAr{\AtKey{eL45.2}}{मध्याह्नोत्क्रमगुणितोऽक्षो दक्षिणतोऽर्धविस्तरहृतो दिक्\Dn{}\\\relax स्थित्यर्धाच्चार्केन्द्वोस्त्रिराशिसहितायनात् स्पर्शे\DDn\,४५\DDn{}}{madhyāhnotkramaguṇito ‘kṣo dakṣiṇato ‘rdhavistarahṛto dik\\\relax sthityardhāc cārkendvos trirāśisahitāyanāt sparśe}{The geographical latitude, multiplied by the reversed Sine counted from noon and divided by half the diameter, gives the direction, from the south. At the touch there is also the direction that comes from half the duration, and that of the Sun and the Moon, from the solstice with three signs added.}
\Pr{\AtKey{eL45.3-7}}{\hyperlink{oL45.3-7}{\color{Ochre}}}{\Leaf{281}“The reversed Sine counted from noon” is the one you reckon from noon on. “Noon” stands for the ghaṭikās between noon and the end of the lunar day. In the eastern half subtract the ghaṭikās of the lunar day from half the day, in the western half subtract half the day from them. “Noon” stands for other times of its kind as well. Thus in an eclipse of the Moon take the ghaṭikās between midnight and the end of the lunar day.}
\Pr{\AtKey{eL45.8-10}\Mk{mL45.8-10}{463}{463}{0}{0}}{\hyperlink{oL45.8-10}{\color{Ochre}}}{Multiply these by 6 to get degrees. Take their Versed Sine. Multiply the Sine of the geographical latitude, which lies to the south, by this and divide by half the diameter, the Radius. That gives the direction. The master says “from the south” with the western half in mind. In the western half the eastern side turns south, the western side north. In the eastern half the eastern side turns north, the western side south. So the eastern and western sides of the disk turn north or south. By “direction” he means the deflection.}
\Pr{\AtKey{eL45.11-12}}{\hyperlink{oL45.11-12}{\color{Ochre}}}{When the Moon enters the shadow of the Earth and a piece is cut out of its disk, in the eastern half the deflection lies north on the eastern side of the Moon’s disk and south on the western side. In the western half it is the other way around.}
\Pr{\AtKey{eL45.13-14}}{\hyperlink{oL45.13-14}{\color{Ochre}}}{In an eclipse of the Sun the latitude keeps its own direction. When it is the shadow of the Earth that we take as the one that seizes, the direction of the latitude is reversed.}
\Pr{\AtKey{eL45.15-17}}{\hyperlink{oL45.15-17}{\color{Ochre}}}{\emph{Sthityardha}, “half the duration,” is half of the duration. It stands for the latitude. Since half the duration depends on the latitude, by the words “half the duration” he means the latitude. So it is from that, from the latitude, that we find the second deflection. He says “of the Sun and the Moon.” \emph{Arkendū} are the two, the Sun and the Moon. \emph{Arkendvoḥ} means “of the Sun and the Moon.” Take the solstice of those two with three signs added. By “solstice,” \emph{ayana}, he means declination. “Three signs” tells us to take the Sine in reverse order.}
\Pr{\AtKey{eL45.20-24}}{\hyperlink{oL45.20-24}{\color{Ochre}}}{When the Sun and Moon with three signs added fall short of half the circle, the deflection in the eastern half is north. When they go beyond half the circle, the deflection in the eastern half is south. Multiply the Versed Sine by the greatest declination and divide by the Radius. You get the Sine of the deflection from the declination. On the eastern side of the disk take it north if north, south if south. In the western half find the direction the other way around.}
\Pr{\AtKey{eL45.25-27}}{\hyperlink{oL45.25-27}{\color{Ochre}}}{The circle that runs east and west, the equator, passes south of the middle of the prime vertical at a distance equal to the geographical latitude. The separation of the two circles is the deflection from the geographical latitude. From the middle it grows in reverse order. To find it use the Versed Sine of the distance down from the middle of the prime vertical. In the eastern half, as the disk goes slantwise, its eastern side appears to the north, its western side to the south. In the western half its eastern side appears to the south, its western side to the north. Show this on the sphere.}
\Pr{\AtKey{eL45.31-32}}{\hyperlink{oL45.31-32}{\color{Ochre}}}{The deflection from the solstices looks different at the beginnings of the northward and southward halves of the year. At the beginning of Aries it is north, at the beginning of Libra south. With the three deflections from the geographical latitude we make the drawing as follows.}
\Pr{\AtKey{eL45.33-36}\Mk{mL45.33-36}{464}{464}{0}{0}}{\hyperlink{oL45.33-36}{\color{Ochre}}}{First, on level ground draw the circle of the one that is to be seized. From the very same center draw the circle of half the sum and the circle of the Radius. Divide the Radius by any divisor you like. Mark east, west, south, and north on the circle of the Radius. Turn the deflections from the geographical latitude and from the solstices into arcs. Add for like directions, take the difference for unlike directions. On the western side of the circle of the Radius lay off the deflection south or north along the course of the ecliptic and mark a point. From there run a string to the center.}
\Pr{\AtKey{eL45.40-43}}{\hyperlink{oL45.40-43}{\color{Ochre}}}{\Leaf{282}Where the string crosses the circumference drawn with half the sum of the diameters, lay off the latitude north or south along that circumference as an arc and mark its tip. From that point run a string to the center. Where it touches the disk that is to be seized, there is the touch, on the western side of the Sun, on the eastern side of the Moon’s disk. The center of the disk that seizes lies on the circle of half the sum.}
\Pr{\AtKey{eL45.44-47}}{\hyperlink{oL45.44-47}{\color{Ochre}}}{In an eclipse of the Sun lay off the deflection for the touch in its own direction on the circumference of half the sum of the diameters, as before. From its tip lay off the latitude in its own direction, in an eclipse of the Moon in the opposite direction. From the tip of that run a string to the center. Where it touches the rim of the one to be seized, there is the touch.}
\Pr{\AtKey{eL45.48-51}}{\hyperlink{oL45.48-51}{\color{Ochre}}}{Lay off the deflection for the release the other way around, on the eastern side for an eclipse of the Sun, on the western side for one of the Moon. From there lay off the latitude at the release in its own direction for the Sun, in the opposite direction for the Moon, and mark a point. From its tip run a string to the center. Where it touches the rim of the one seized, there is the release.}
\Pr{\AtKey{eL45.52-54}\Mk{mL45.52-54}{465}{465}{0}{0}}{\hyperlink{oL45.52-54}{\color{Ochre}}}{At the middle of the eclipse the deflection for the middle depends on the latitude. On the circle of half the sum, for southern latitude lay off a northward deflection to the east, a southward one to the west. For northern latitude lay off a northward deflection to the west, a southward one to the east. From the tip of the deflection draw a south-north line.}
\Pr{\AtKey{eL45.55-58}}{\hyperlink{oL45.55-58}{\color{Ochre}}}{From where it crosses the circle of half the sum of the diameters carry a string to the center and draw a line. Along the line, starting at the very center, lay off the latitude in its own direction for the Sun, in the reverse direction for the Moon. Mark a point at its tip. From there, with the radius of the disk that seizes, cut into the disk that is seized. You see that much of the disk swallowed up.}
\Pr{\AtKey{eL45.59-60}}{\hyperlink{oL45.59-60}{\color{Ochre}}}{To draw the eclipse at the time you want, make two fish from the three points for the latitude at the beginning, middle, and release. Where the strings from their mouths and tails cross, swing a circle with a string that reaches all three points. That is the path of the center of the disk that seizes. Now stretch a string as long as the hypotenuse for the bite you want from the center in the proper direction toward the path of the one that seizes. Where it touches that path, draw from there with half the diameter of the one that seizes. You can see the partial eclipse at that moment.}
\Pr{\AtKey{eL45.62}}{\hyperlink{oL45.62}{\color{Ochre}}}{For the closing and opening of the eye, find the hypotenuse from the minutes of half the totality just as for the bite you want. Show the closing and opening by that same rule for the bite.}
\par\needspace{238pt}
\HeadC{s114}{The colors of the eclipsed Moon}{Verse 46}{The colors of the eclipsed Moon}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eL46.1}}{\hyperlink{oL46.1}{\color{Ochre}}}{To tell us the color of the disk that is seized, he says:}
\VerseAr{\AtKey{eL46.2}}{प्रग्रहणान्ते धूम्रः खण्डग्रहणे शशी भवति कृष्णः\Dn{}\\\relax सर्वग्रासे कपिलः सकृष्णताम्रस्तमोमध्ये\DDn\,४६\DDn{}}{pragrahaṇānte dhūmraḥ khaṇḍagrahaṇe śaśī bhavati kṛṣṇaḥ\\\relax sarvagrāse kapilaḥ sakṛṣṇatāmras tamomadhye}{At the beginning and at the end of an eclipse the Moon is smoky. In a partial eclipse it is black. When it is swallowed whole it is tawny, and in the middle of the darkness it is a dark copper red.}
\Pr{\AtKey{eL46.3-5}}{\hyperlink{oL46.3-5}{\color{Ochre}}}{“At the beginning,” at the touch, and “at the end,” at the release, the Moon is smoky. In a partial eclipse it is black. Everyone takes “a partial eclipse” to mean from the beginning of the eclipse to close to half. “When it is swallowed whole it is tawny, and in the middle of the darkness it is a dark copper red.” When the whole disk is covered it is swallowed whole. Then it is tawny. From then on, from the time of totality up to the middle, it is a dark copper red. In an eclipse of the Sun the color is black all the time.}
\par\needspace{220pt}
\HeadC{s115}{The eclipse that is not announced}{Verse 47}{The eclipse that is not announced}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eL47.1}}{\hyperlink{oL47.1}{\color{Ochre}}}{\Leaf{283}To show when we can see an eclipse, he says:}
\VerseAr{\AtKey{eL47.2}}{सूर्येन्दुपरिधियोगेऽर्काष्टमभागो भवत्यनादेश्यः\Dn{}\\\relax भानोर्भास्वरभावात् स्वच्छतनुत्वाच्च शशिपरिधेः\DDn\,४७\DDn{}}{sūryenduparidhiyoge ‘rkāṣṭamabhāgo bhavaty anādeśyaḥ\\\relax bhānor bhāsvarabhāvāt svacchatanutvāc ca śaśiparidheḥ}{When the rims of the Sun and the Moon meet, an eighth of the Sun is not to be announced, because the Sun is so bright and the rim of the Moon so clear.}
\Pr{\AtKey{eL47.3-7}}{\hyperlink{oL47.3-7}{\color{Ochre}}}{“When the rims of the Sun and the Moon meet” there is an eclipse of the Sun. Here even if an eighth of the Sun’s disk is covered, do not announce it. “Because the Sun is so bright.” Because the one with the piercing rays is bright by nature. And because the Moon’s body too is so clear, even if an eighth of the disk is covered, do not announce it. Subtract an eighth of the disk to be seized from half the sum of the diameters. What is left is the hypotenuse for the bite you want. Square it and subtract the square of the true latitude. The root gives the minutes of half the duration less the time you want. Multiply these by 60 and divide by the difference in daily motions to get ghaṭikās.}
\Pr{\AtKey{eL47.11-13}}{\hyperlink{oL47.11-13}{\color{Ochre}}}{For the touch subtract them from the time the lunar day ends. For the release add them to the time the lunar day ends. Those are the times of the touch and the release.}
\par\needspace{238pt}
\HeadC{s116}{How the planets were established}{Verse 48}{How the planets were established}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eL48.1}}{\hyperlink{oL48.1}{\color{Ochre}}}{To show us how to work out the places of the planets, he says:}
\VerseAr{\AtKey{eL48.2}}{क्षितिरवियोगाद् दिनकृद् रवीन्दुयोगात् प्रसाधयेच्चेन्दुम्\Dn{}\\\relax शशिताराग्रहयोगात्तथैव ताराग्रहाः सर्वे\DDn\,४८\DDn{}}{kṣitiraviyogād dinakṛd ravīnduyogāt prasādhayec cendum\\\relax śaśitārāgrahayogāt tathaiva tārāgrahāḥ sarve}{From the meetings of the Earth and the Sun find the Sun, from the meetings of the Sun and the Moon find the Moon, and in the same way from the meetings of the Moon and the star-planets find all the star-planets.}
\Pr{\AtKey{eL48.3-6}}{\hyperlink{oL48.3-6}{\color{Ochre}}}{The Earth and the Sun, the meeting of those two is “the meeting of the Earth and the Sun.” From it find the Sun. From the meeting of the Sun and the Moon find the Moon. And from the meeting of the Moon and the star-planets find all the star-planets.}
\Pr{\AtKey{eL48.7-10}}{\hyperlink{oL48.7-10}{\color{Ochre}}}{On a piece of ground leveled with water have a little round platform made as high as the eye. Mark off the circumference of the circle in degrees of the whole circle and mark the four directions. The astronomer, standing on the western side of it, watches for the rising Sun just touching the rim in the east. Mark that spot and wait till the next sunrise. There again mark the spot on the rim where you see the Sun rise.}
\Pr{\AtKey{eL48.11-14}}{\hyperlink{oL48.11-14}{\color{Ochre}}}{With three or four sunrises like this, observe the intervals in ghaṭikās with an instrument or the like. They are the Sun’s motions from sunrise to sunrise. Those very numbers are the minutes of the Sun’s true motion. Or observe the two noon shadows and by the rule for their Sines and the rest find the Sun in each case. The difference between the two is the Sun’s true motion.}
\Pr{\AtKey{eL48.15-19}\Mk{mL48.15-19}{466}{466}{0}{0}}{\hyperlink{oL48.15-19}{\color{Ochre}}}{Now once the Sun has entered the beginning of Aries, count the sunrises until it enters the beginning of Aries again. These are the meetings of the Sun and the Earth. With careful observation like this, while the Sun goes around once there are 365 days, 15 ghaṭikās, 31 vighaṭikās, and \Fr{3}{2} of a breath. Bring these in turn to one kind. The parts on top are 210,389, the denominator 576. That many parts with 576 for denominator make up one revolution of the Sun. With these you get the measure of a cycle and the like.}
\Pr{\AtKey{eL48.23-24}}{\hyperlink{oL48.23-24}{\color{Ochre}}}{\Leaf{284}To find the meetings of the Sun and the Moon, watch for the Moon passing the Sun. Watch for a second meeting in the same way. Keeping watch like this for a year, you get 12 meetings of the Sun and the Moon, 4 signs, 12 degrees, 46 minutes, 40 seconds, and 48 thirds. Add one revolution of the Sun and bring these to one kind. You have 1,039,560,048/77,760,000. Find the Moon’s revolutions in a cycle by the rule of three. If while the Sun goes around once we get 1,039,560,048/77,760,000 revolutions of the Moon, how many do we get while the Sun goes around these 4,320,000 times in a cycle? What you get for the Moon’s revolutions in a cycle is 57,753,336.}
\Pr{\AtKey{eL48.27-29}\Mk{mL48.27-29}{467}{467}{0}{0}}{\hyperlink{oL48.27-29}{\color{Ochre}}}{Or begin on whichever first day of the bright half of the month you like. Watch for the Moon to rise each day and put down a dot until the Sun has gone around once. In this way the number of moonrises while the Sun goes around once comes to \Stk{352\\53\\23\\28\\12}. Brought to one kind: 352\GBar{}\Stk{11532492\\216000}.}
\Pr{\AtKey{eL48.30-32}}{\hyperlink{oL48.30-32}{\color{Ochre}}}{With these use the rule of three. If there are this many moonrises while the Sun goes around once, how many are there while the Sun goes around in a cycle? As before you get 1,524,484,164 moonrises in a cycle. Subtract them from the Earth’s 1,582,237,500 revolutions and you get 57,753,336 revolutions of the Moon in a cycle.}
\Pr{\AtKey{eL48.33-35}}{\hyperlink{oL48.33-35}{\color{Ochre}}}{Subtract the meetings of the Moon and a star-planet from the Moon’s revolutions. The remainder gives the revolutions of the planet you want. For the meetings of the Moon and Jupiter a year’s watch gives 13 revolutions, 3 signs, 12 degrees, 25 minutes, 33 seconds, and 36 thirds. Bring these in turn to one kind. You get 1,033,004,016/77,760,000.}
\Pr{\AtKey{eL48.36-37}}{\hyperlink{oL48.36-37}{\color{Ochre}}}{If one revolution of the Sun gives this many meetings of Jupiter and the Moon, 1,033,004,016/77,760,000, how many do the 4,320,000 revolutions of the Sun in a cycle give? You get 57,389,112 meetings of Jupiter and the Moon in the years of a cycle. Subtract from the Moon’s 57,753,336 revolutions and the remainder gives Jupiter’s revolutions in a cycle, 364,224. \Leaf{285}So too for Mars and the rest, find how many meetings they have with the Moon while the Sun goes around once, and work out the revolutions of the planet. This merely shows the way. It is beyond the reach of people like us.}
\HeadD{Mercury, Venus, and the apogees}
\Pr{\AtKey{eL48.40-43}}{\hyperlink{oL48.40-43}{\color{Ochre}}}{To find the fast apogees of Mercury and Venus. Count how many days go by from the planet’s disappearance in the east to its reappearance in the west. Subtract half as many days from the day of reappearance and add them to the day of disappearance. Again, when it disappears in the east and reappears in the west, find the day of zero degrees by this very rule. From the first of the two zeroes to the last the fast anomaly goes around once.}
\Pr{\AtKey{eL48.44-45}\Mk{mL48.44-45}{468}{468}{0}{0}}{\hyperlink{oL48.44-45}{\color{Ochre}}}{One turn of the fast anomaly takes close to 116 days for Mercury, 584 for Venus. Divide the 1,577,917,500 civil days by these numbers. The quotients are the revolutions of the fast anomalies of Mercury and Venus.}
\Pr{\AtKey{eL48.46-49}\Mk{mL48.46-49}{469}{469}{0}{0}}{\hyperlink{oL48.46-49}{\color{Ochre}}}{To find the Sun’s apogee and epicycle. Find the Sun by the noon shadow and take the difference from the mean Sun for that day. When the mean is greater, subtract. When smaller, add. Observe day after day like this until the growing correction for the Sun comes to a standstill. That correction is the greatest correction. After that it will fall off. On the day of the greatest correction, if the correction to the mean Sun is subtractive, subtract three signs from the mean Sun. What is left is the Sun’s slow apogee. If the correction is additive, add three signs. You get the slow apogee. Multiply the Sine of the greatest correction by the degrees of the whole circle and divide by the Radius. That gives the Sun’s epicycle.}
\Pr{\AtKey{eL48.53-56}\Mk{mL48.53-56}{470}{470}{0}{0}}{\hyperlink{oL48.53-56}{\color{Ochre}}}{To find the Moon’s apogee and epicycle. In the dark half of the month measure with a water clock how many ghaṭikās it takes from sunset to moonrise. With those ghaṭikās, starting from the Sun with six signs added, find the ascendant by the rising times at your own place as explained in the Three Questions. That is the true Moon. The difference between this and the mean Moon at that moment is the slow correction, additive or subtractive.}
\Pr{\AtKey{eL48.57-60}}{\hyperlink{oL48.57-60}{\color{Ochre}}}{Watch every day as before until the growing correction comes to a standstill. Then find the apogee and the epicycle as for the Sun. Keep at it day after day until there is no difference at all between the mean and the true Moon. That very Moon is its apogee. Take the difference between the apogees on that day and on the day of the greatest correction. Take the difference too between the places of the Sun on those two days. Then use the rule of three. If this difference in motion gives this difference in the apogee, what do the revolutions of the Sun give? That gives the revolutions of the Moon’s apogee.}
\Pr{\AtKey{eL48.63-65}}{\hyperlink{oL48.63-65}{\color{Ochre}}}{To find the revolutions of the Moon’s node. At an eclipse of the Moon, take the ghaṭikās of half the duration you get at the eclipse, from the time of the touch to the middle of the eclipse. Multiply by the difference between the true daily motions of the Sun and Moon and divide by 60. You have half the duration in minutes. Subtract its square from the square of half the sum and take the square root of what is left. That gives the Moon’s latitude.}
\Pr{\AtKey{eL48.66-68}\Mk{mL48.66-68}{471}{471}{0}{0}}{\hyperlink{oL48.66-68}{\color{Ochre}}}{Multiply it by the Radius, divide by 270 and turn the result into its arc. That is the arc of the base. In the same way find half the duration from the middle of the eclipse to the release. If the first half of the duration is the longer, the planet is in an odd quadrant. Otherwise it must be in an even quadrant. If the latitude is north, in an odd quadrant the arc of the base itself is the true arc, in an even one subtract it from half the circle. For southern latitude add half the circle in an odd quadrant, in an even one subtract the arc from the whole circle. That gives the base. Work out the rest in the same way with your own wits.}
\Pr{\AtKey{eL48.73-76}}{\hyperlink{oL48.73-76}{\color{Ochre}}}{Find the base for the time of another eclipse just like this. Find the difference between the two. The motion of the node comes from the time between the two eclipses. From that you get the revolutions of the Moon’s node.}
\Pr{\AtKey{eL48.77-79}}{\hyperlink{oL48.77-79}{\color{Ochre}}}{\Leaf{286}Or use the Moon’s shadow at the middle of its day to find its declination as explained. The difference between this and the Moon’s declination for that day is its latitude. The rest is as before.}
\Pr{\AtKey{eL48.80-82}}{\hyperlink{oL48.80-82}{\color{Ochre}}}{For Mercury and Venus see how much of the night has gone by when the planet sets. The ascendant at that time plus six signs is the true Mercury or Venus. For the rest do the calculation as for the Moon, with the time gone by at night. The difference between the mean and the true place, with the slow correction added or subtracted, is the fast correction. Work out the correction again after five days. Find its difference from the earlier correction. Go on testing like this until the growing fast correction comes to a standstill. Reason it out this way for yourself and find the fast apogee and its epicycle.}
\Pr{\AtKey{eL48.87-88}}{\hyperlink{oL48.87-88}{\color{Ochre}}}{Find the latitude of a planet from the separation at a meeting of a star and the planet. Work out the fast revolutions from rising, setting, turning back, and turning forward again.}
\Pr{\AtKey{eL48.89-91}}{\hyperlink{oL48.89-91}{\color{Ochre}}}{Or take the place of the planet with an instrument like a staff. Sight it at the very same time on the next day. The difference is the true daily motion. When it is less than the mean daily motion the planet is above the orbit circle, when greater it is below. Its distance from the center of the Earth is the hypotenuse. With this to guide you, watch for the least and greatest daily motions, all the way through one revolution. A revolution takes just the time given by the mean motion. When you have noted in this way how great the slow correction gets, the difference between the greatest slow hypotenuse and the Radius is the greatest slow correction.}
\par\needspace{255pt}
\HeadC{s117}{The jewel of true knowledge}{Verse 49}{The jewel of true knowledge}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eL49.1}}{\hyperlink{oL49.1}{\color{Ochre}}}{How did the master come to know the numbers of revolutions and the other measures? To explain this, he says:}
\VerseAr{\AtKey{eL49.2}}{सदसज्ज्ञानसमुद्रात् समुद्धृतं ब्रह्मणः प्रसादेन\Dn{}\\\relax सज्ज्ञानोत्तमरत्नं मया निमग्नं स्वमतिनावा\DDn\,४९\DDn{}}{sadasajjñānasamudrāt samuddhṛtaṃ brahmaṇaḥ prasādena\\\relax sajjñānottamaratnaṃ mayā nimagnaṃ svamatināvā}{From the ocean of knowledge of what is good and what is ill I have raised the sunken jewel, the finest of all, good knowledge. I did so through Brahmā’s kindness, with my own understanding for a boat.}
\Pr{\AtKey{eL49.3-5}}{\hyperlink{oL49.3-5}{\color{Ochre}}}{\emph{Sad-asat} divides into \emph{sat} and \emph{asat}. \emph{Sat} means good, \emph{asat} ill. Knowledge is that by which one knows. “The finest jewel of good knowledge.” Good knowledge is itself the finest jewel, the most precious gem, the science of the heavenly bodies. “Sunken,” hidden away. “With my own understanding for a boat.” \emph{Svamati} is one’s own understanding. That very understanding is the boat. With it, he says, he has raised the jewel out of the ocean of knowledge of good and ill.}
\par\needspace{238pt}
\HeadC{s118}{The name of the book, and the end of the commentary}{Verse 50}{The name of the book, and the end of the commentary}{}{}
\par\needspace{98pt}
\Pr{\AtKey{eL50.1}}{\hyperlink{oL50.1}{\color{Ochre}}}{\Leaf{287}To pronounce a curse, he says:}
\VerseAr{\AtKey{eL50.2}}{आर्यभटीयं नाम्ना पूर्वं स्वायम्भुवं सदा नित्यम्\Dn{}\\\relax सुकृतायुषोः प्रणाशं कुरुते प्रतिकञ्चुकं योऽस्य\DDn\,५०\DDn{}}{āryabhaṭīyaṃ nāmnā pūrvaṃ svāyambhuvaṃ sadā nityam\\\relax sukṛtāyuṣoḥ praṇāśaṃ kurute pratikañcukaṃ yo ‘sya}{This work, Āryabhaṭīya by name, was once the teaching of the Self-existent, and it endures for ever. Whoever makes a counterfeit of it destroys the good he has done and his own span of life.}
\Pr{\AtKey{eL50.3-6}}{\hyperlink{oL50.3-6}{\color{Ochre}}}{The Āryabhaṭīya is what belongs to Āryabhaṭa. What is it? That very teaching whose transmission had disappeared altogether, or which, by Brahmā’s kindness, bears his own name. Formerly it belonged to the Self-existent. Now that Āryabhaṭa has made it known, it is called the Āryabhaṭīya. What comes from the Self-existent endures for all time. Teachers take the substance set forth by the Self-existent and compose their treatises. Since the teaching has been handed on without a break, that substance is known. How else could mere human beings devise this reasoning about matters beyond the reach of the senses?}
\Pr{\AtKey{eL50.10}}{\hyperlink{oL50.10}{\color{Ochre}}}{Whoever makes a \emph{pratikañcuka}, a likeness of this work, loses the good he has done and his span of life.}
\VerseQe{\AtKey{eL50.11}}{Someśvara, his mind made clear by reasoning, grammar, and the rest, has now drawn out the very heart of Bhāskara’s explanation of the rules the master Āryabhaṭa gave. From it he has composed this excellent short commentary, well put, which sets out the sense plainly and brings understanding to those who are slow to learn.}
\Pr{\AtKey{eL50.12}}{\hyperlink{oL50.12}{\color{Ochre}}}{Here ends Someśvara’s commentary on the Āryabhaṭīya.}
\VerseQe{\AtKey{eL50.13}}{\Leaf{288}These rules that Āryabhaṭa gave tell us of things beyond the senses. Not even a hundredth part of their meaning can be put into words. How could the likes of us tell it all?}
\Colo{\AtKey{eL50.14}}{Here ends the chapter on the sphere in the Commentary on Āryabhaṭa’s Treatise, a work of Bhāskara.}

\WideText
\Ptitle{notes}{Notes}{AFTER THE TEXT}{Notes}{}{टिप्पण्यः}
\Full{The words in bold are those of the English text to which the note belongs; the page at the end leads back to them. All examples were calculated again. The formulas in today’s notation are ours.}
\NtHead{s0}{Verse 1}{Bowing to Ka, and the three subjects}
\Nt{1}{eA01.18}{like the moon in water}{The verse also stands in the Brahmabindu Upaniṣad (verse 12). The one moon is reflected in many bowls of water.}
\Nt{2}{eA01.19-23}{he himself became man in one half and woman in the other}{Manu tells it this way at the beginning of his book of laws (1.32).}
\Nt{3}{eA01.34-35}{“This Brahmin woman is the cause,”}{The examples are from Patañjali’s Mahābhāṣya, the great commentary on Pāṇini’s grammar. In Sanskrit “cause,” “being” and “receptacle” are neuter, while the woman and the jar are feminine.}
\Nt{4}{eA01.39-41}{instruction in sounds, ritual procedure, grammar}{From here on he names the six limbs of the Veda, the sciences that help to recite, understand and carry it out. The last of them, the study of the heavenly bodies, is his own subject.}
\Nt{5}{eA01.53}{There are two kinds of brahman to be known}{A much quoted verse. It stands in the Brahmabindu Upaniṣad (verse 17), in the Maitrī Upaniṣad (6.22), and in the Viṣṇu Purāṇa (6.5.64).}
\Nt{6}{eA01.58}{the thirteen organs}{The Sāṃkhya philosophers count thirteen instruments of a living being: five faculties of perception, five of action, and mind, understanding and the sense of “I.”}
\Nt{7}{eA01.81}{Kauṭilya put this treatise together}{The verse closes the first chapter of the Arthaśāstra, Kauṭilya’s book on government. Kauṭilya too speaks of himself by name.}
\Nt{8}{eA01.86-89}{the grinding and so on}{The grinding, \emph{kuṭṭākāra}, is Āryabhaṭa’s method for finding a whole number that leaves given remainders. It comes at the end of the chapter on mathematics.}
\Nt{9}{eA01.100-102}{eight kinds of practical calculation}{Brahmagupta, who wrote one year before him, also counts eight of them, ending with the shadows (\emph{Brāhmasphuṭasiddhānta} 12.1). Later books on mathematics are arranged in the same way.}
\Nt{10}{eA01.111-114}{has four seeds}{The seeds are four kinds of equation. \emph{Yāvattāvat}, “so much,” later became the name of the unknown number, and \emph{bījagaṇita}, “calculation with seeds,” the name of algebra. What exactly the other three are he does not say. They are usually taken for equations with a square, with a cube, and with more than one unknown.}
\NtHead{s1}{Verse 2}{Numbers written with letters}
\Nt{11}{eA02.2}{Use the nine vowels}{In today’s figures: \emph{k} to \emph{m} are 1 to 25, and \emph{y, r, l, v, ś, ṣ, s, h} are 30, 40, 50, 60, 70, 80, 90, 100. The vowel tells by what to multiply: \emph{a} by 1, \emph{i} by 100, \emph{u} by 10,000, and so on, each time by 100 more. So \emph{khyughṛ} is (2 + 30) × 10,000 + 4 × 1,000,000 = 4,320,000.}
\Nt{12}{eA02.4-8}{“They go in groups of five each.”}{A rule from the Kātantra, a short Sanskrit grammar that many used in place of Pāṇini’s.}
\Nt{13}{eA02.9-14}{“A word joined with \emph{nañ}, ‘not,’ or \emph{iva}, ‘like,’}{A principle of the grammarians. The example of the non-Brahmin is theirs too. Both stand in Patañjali’s Mahābhāṣya.}
\Nt{14}{eA02.25-27}{“A word stands for its own form unless it is a technical name for a word.”}{Pāṇini 1.1.68. In grammar a rule about the word “fire” is about this word and not about burning coals.}
\Nt{15}{eA02.46-48}{Take \emph{kṅiti ca}, for instance.}{Pāṇini 1.1.5. The rule names only \emph{k} and \emph{ṅ}, but the commentators hear a \emph{g} before the \emph{k}, which has merged with it.}
\Nt{16}{eA02.70-72}{the series from which the short names are made}{Pāṇini’s grammar begins with the sounds arranged in fourteen short lines. From them he makes short names for groups of sounds: ac, for instance, means all the vowels.}
\Nt{17}{eA02.80-82}{the 12 varieties each}{A vowel is short, long or drawn out, has one of three accents, and is nasal or not: 3 × 3 × 2 = 18. The vowel \emph{ḷ} has no long form and the compound vowels \emph{e, o, ai, au} have no short one, so 2 × 3 × 2 = 12 remain.}
\Nt{18}{eA02.109-110}{in the Bṛhadāraṇyaka of the Śatapatha}{Bṛhadāraṇyaka Upaniṣad 4.4.4, the last part of the Śatapatha Brāhmaṇa. There the image is for the self, which leaves one body and makes itself another.}
\Nt{19}{eA02.126-129}{Laṅkā has no latitude}{Laṅkā is for the astronomers a place on the equator, on the meridian of Ujjayinī. It is not the island of Sri Lanka, which lies north of the equator and is meant here by Siṃhala.}
\Nt{20}{eA02.126-129}{one ghaṭī of longitude farther west}{A ghaṭī is a sixtieth of a day, 24 minutes. A place one ghaṭī farther west lies 6 degrees farther west, and there the Sun sets 24 minutes later.}
\Nt{21}{eA02.130-134}{The longest-lived man lives 100 years.}{From the opening of Patañjali’s Mahābhāṣya. There the shortness of life shows that nobody can learn a language by listing every single word.}
\Nt{22}{eA02.136}{I drew up the finest jewel}{Āryabhaṭa’s own words, near the end of his book.}
\Nt{23}{eA02.137-141}{Of the six limbs the course of the lights comes first.}{He turns Patañjali’s words around. Just after the sentence quoted here, the Mahābhāṣya says that grammar is the chief of the six limbs.}
\Nt{24}{eA02.143}{The sounds have eight places}{The verse stands in the Pāṇinīyaśikṣā, a little work on pronunciation (verse 13).}
\Nt{25}{eA02.149-151}{Grammar, we are told, protects the Vedas.}{This too is from the opening of the Mahābhāṣya. The protection of the Veda is the first use of grammar that Patañjali names.}
\Nt{26}{eA02.156-160}{the language of the Veda follows the usage we find in it}{The grammarians’ own words, from the Mahābhāṣya. He uses them against grammar.}
\Nt{27}{eA02.170}{avoid Maghā and Mūla}{Almost word for word in Yājñavalkya’s book of laws (1.80). Maghā and Mūla are asterisms: the Moon should not stand in them.}
\Nt{28}{eA02.171-172}{the white-flowered siṃhī}{A prickly nightshade. The sentence is from Pāraskara’s Gṛhyasūtra (1.13), the household rites of the White Yajurveda.}
\Nt{29}{eA02.171-172}{the rite for a son}{Puṃsavana, performed during pregnancy. The words are from Pāraskara’s Gṛhyasūtra (1.14).}
\Nt{30}{eA02.178}{Have him named on the tenth or the 12th day}{Manu 2.30, with one word changed.}
\Nt{31}{eA02.181-182}{let him take the girl’s hand}{He marries her. The three sentences are from Pāraskara’s Gṛhyasūtra (1.4). The three sets are Uttaraphalgunī, Hasta, Citrā; Uttarāṣāḍhā, Śravaṇa, Śraviṣṭhā; and Uttarabhadrapadā, Revatī, Aśvinī.}
\Nt{32}{eA02.183-185}{“Now for the opening of study.}{Pāraskara’s Gṛhyasūtra again (2.10), and for the close of study 2.12. The study of the Veda opened in the rains, in July or August, and closed in winter.}
\Nt{33}{eA02.186}{“Let him set them up at that new moon of Vaiśākha.}{From the Śatapatha Brāhmaṇa (11.1.1.7).}
\Nt{34}{eA02.187}{“The animal offering every year}{From Kātyāyana’s Śrautasūtra (6.1). The two turns are the solstices, when the Sun turns north or south.}
\Nt{35}{eA02.189}{May someone be born in our family}{The ancestors are speaking. Manu has the verse in nearly the same form (3.274).}
\Nt{36}{eA02.200}{Prajāpati himself named the asterism for elephants.}{A play on words. Hasta, the name of the asterism, means hand, and it is also the word for the trunk. An elephant is hastin, “the one with a hand.”}
\Nt{37}{eA02.203}{the asterism of Varuṇa}{Śatabhiṣaj. Each asterism has its deity.}
\Nt{38}{eA02.206}{the Snake’s asterism}{Āśleṣā, whose deities are the snakes.}
\NtHead{s2}{Verse 3}{The revolutions of the planets}
\Nt{39}{eA03.33-36}{We get 57,753,336}{In the Sanskrit this number stands first in words, from the units upward: tastes 6, fires 3, Rāmas 3, fires 3, arrows 5, mountains 7, mountains 7, arrows 5. That is why he goes on, “in figures too.” The numbers below are given in the same two ways.}
\Nt{40}{eA03.42-43}{as if the stars saw the Earth turning eastward}{Āryabhaṭa taught that the Earth turns once a day and that the stars stand still. Bhāskara takes the turning of the Earth as a mere appearance. 1,582,237,500 is the number of turns of the Earth in a cycle, that is, of sidereal days.}
\Nt{41}{eA03.51-54}{“The meetings of the Sun and the Earth are civil days.”}{From Āryabhaṭa’s chapter on the reckoning of time. The turns of the Earth less the revolutions of the Sun give the civil days of a cycle: 1,582,237,500 − 4,320,000 = 1,577,917,500.}
\Nt{42}{eA03.72-77}{“From the meeting of the Earth and the Sun the maker of day.”}{Verse 48 of the last chapter, where Āryabhaṭa says from which observations he found the Sun, the Moon and the planets.}
\NtHead{s3}{Verse 4}{Apogees, nodes, and the beginning of the count}
\Nt{43}{eA04.33}{What we take up only to put aside again}{From Bhartṛhari’s Vākyapadīya (2.38), the great work on the philosophy of language.}
\Nt{44}{eA04.53-54}{“Add \emph{ṭac} after \emph{rājan}, \emph{ahan} and \emph{sakhi}”}{Pāṇini 5.4.91. The suffix \emph{ṭac} is a bare \emph{a}, so the compound would end in \emph{-aha}.}
\Nt{45}{eA04.55-59}{the count of days from the beginning of the Kṛta age is reckoned from a Wednesday}{From then to the beginning of the Kali age, three quarters of the cycle, are 1,183,438,125 days. That is a whole number of weeks and 2 days, so Kali began on a Friday.}
\NtHead{s4}{Verse 5}{A day of Ka}
\Nt{46}{eA05.11-12}{Multiply that by 71}{\emph{Manusmṛti} 1.79. “That” is the age of the gods, equal to one cycle of the four ages.}
\Nt{47}{eA05.11-12}{Those who know that Brahmā’s day lasts a thousand cycles}{\emph{Bhagavadgītā} 8.17.}
\Nt{48}{eA05.20-23}{71 multiplied by 14 does not give a thousand cycles}{It gives 994. Other books, the \emph{Sūryasiddhānta} for one, make up the missing 6 cycles with fifteen twilights between the Manus, each as long as a Kṛta age, \Fr{4}{10} of a cycle.}
\Nt{49}{eA05.24-27}{the Thursday of the Bhāratas}{The Bhāratas are the two families of the great war told in the \emph{Mahābhārata}. The age of Kali began on a Friday, 18 February 3102 BCE in our calendar, so this Thursday is the last day before it.}
\Nt{50}{eA05.38}{They say the age called Kṛta lasts 4,000 years.}{\emph{Manusmṛti} 1.69. The next verse quoted is 1.70. The four ages together come to 12,000 years there, in the ratio 4 : 3 : 2 : 1.}
\Nt{51}{eA05.40-43}{all the quarters of a cycle are of equal length}{Each is 4,320,000/4 = 1,080,000 years, the age of Kali too. In the usual reckoning Kali has only 432,000.}
\Nt{52}{eA05.47-49}{the number of years expressed by \emph{khyughṛ}}{In Āryabhaṭa’s letters for numbers: \emph{khyu} is 32 × 10,000 and \emph{ghṛ} 4 × 1,000,000, together 4,320,000.}
\Nt{53}{eA05.47-49}{“Vasus, eight, Aśvins, Vasus, openings, one”}{Numbers in words, read from the units upward. There are 8 Vasus, 2 Aśvins, 9 openings of the body, 4 for Kṛta, 3 fires, 12 Suns, and 6 seasons. So this is 8, 8, 2, 8, 9, 1, that is, 198,288.}
\NtHead{s5}{Verse 6}{Signs, minutes, and yojanas}
\Nt{54}{eA06.25-27}{Swept along by Pravaha}{Pravaha is the wind that carries the stars around the Earth once a day. He comes back to it at verse 11.}
\Nt{55}{eA06.25-27}{goes one minute in the time it takes to breathe out once}{The day has 21,600 breaths, so one breath is 4 of our seconds.}
\Nt{56}{eA06.47-48}{“In 60 solar years”}{The chapter on the reckoning of time, verse 12.}
\Nt{57}{eA06.60}{Four more than 100, times 8, and 62,000 as well.}{From Āryabhaṭa’s mathematics chapter, verse 10. A circle with diameter 20,000 has a circumference of 62,832, which makes π 3.1416.}
\Nt{58}{eA06.61-63}{the Radius in minutes}{The Radius is 3,438 minutes, the radius of a circle whose circumference is 21,600 minutes.}
\NtHead{s6}{Verse 7}{How large the Earth, the Sun, and the Moon are}
\Nt{59}{eA07.6-9}{the diameter of the Earth is 1,050}{The mean diameter of the Earth is 12,742 km. If that is 1,050 yojanas, a yojana is about 12 km.}
\Nt{60}{eA07.13-15}{a series of 14 terms}{Seven islands and seven seas, ring around ring. The Purāṇas make Jambūdvīpa 100,000 yojanas wide, so the sum is $100{,}000 \times (2^{14}-1) = 1{,}638{,}300{,}000$ yojanas.}
\Nt{61}{eA07.13-15}{the distance between Gaṅgādvāra and Kumārī}{Gaṅgādvāra, “the gate of the Ganges,” is Haridwar, where the river leaves the mountains. Kumārī is Kanyakumari, the southern tip of India.}
\Nt{62}{eA07.13-15}{the distance between Laṅkā and Ujjayinī}{For the astronomers Laṅkā is a place on the equator, due south of Ujjayinī, today’s Ujjain. The prime meridian runs through both.}
\Nt{63}{eA07.37-39}{“Meru measures only 1 yojana.”}{The chapter on the sphere, verse 11.}
\Nt{64}{eA07.53}{Never look at the Sun as it rises or as it sets.}{\emph{Manusmṛti} 4.37, from the rules for a man who has finished his studies.}
\Nt{65}{eA07.62-65}{the son of the Earth}{Mars. Its Sanskrit name \emph{bhauma} means just that.}
\NtHead{s7}{Verse 8}{Declination and latitudes}
\Nt{66}{eA08.28-30}{there are two calculations}{For Saturn, Jupiter, and Mars the distance from the node is measured to the planet, for Venus and Mercury to the fast apogee.}
\NtHead{s8}{Verse 9}{Where the nodes and the slow apogees stand}
\Nt{67}{eA09.23-24}{“we can tell what the masters have in mind from a hint, a gesture, a blink of the eye, or a long string of rules.”}{A saying of the grammarians. It stands in Patañjali’s \emph{Mahābhāṣya}, on Pāṇini 6.1.37.}
\Nt{68}{eA09.30-32}{1,986,123,730}{1,986,120,000 years had passed when the age of Kali began. The other 3,730 bring us to 629 CE, the year in which he is writing.}
\Nt{69}{eA09.36-38}{“what stands in a place goes by the name of the place.”}{Patañjali’s \emph{Mahābhāṣya}, on Pāṇini 4.1.48, gives this as one of the ways a word can be used for something else, with the example “the stands are laughing.”}
\Nt{70}{eA09.42-44}{3 minutes for Saturn’s node}{In a Kali age of 1,080,000 years Saturn’s node moves 1,080,000 × 5 × 21,600/35,750,224,800 minutes, about 3\,\Fr{1}{4}.}
\Nt{71}{eA09.51-53}{“Preservation, change, what has been handed down, ease, and freedom from doubt are the purpose, \emph{prayojanam}.”}{From the introduction to Patañjali’s \emph{Mahābhāṣya}, on why we should study grammar. Five purposes, and yet the word “purpose” is singular.}
\Nt{72}{eA09.54-56}{“Devadatta is fast.”}{Devadatta and Yajñadatta are the grammarians’ names for just anybody, like our John and Jane.}
\Nt{73}{eA09.75-76}{gains only 7 minutes}{In a Kali age of 1,080,000 years it is 1,080,000 × 59 × 21,600/178,751,124,000 minutes, a little over 7\,\Fr{1}{2}.}
\NtHead{s9}{Verse 10}{The circles in the odd quadrants}
\Nt{74}{eA10.2}{the slow circle of the Moon}{These circles are what we call epicycles. The circumference is measured in degrees of which the orbit itself has 360.}
\Nt{75}{eA10.4-7}{“the sentence is complete for each one separately,”}{A principle of the grammarians, discussed in Patañjali’s \emph{Mahābhāṣya} at the very first rule of Pāṇini.}
\Nt{76}{eA10.22-25}{the divisor for the Sine we want is 80}{360 divided by 4\,\Fr{1}{2} is 80. So the result is the Sine times the number of the verse, divided by 80; for the Sun, the Sine times \Fr{3}{80}.}
\NtHead{s10}{Verse 11}{The circles in the even quadrants}
\Nt{77}{eA11.24-27}{Forward from the slow apogee and backward from the fast apogee.}{Āryabhaṭa himself, in the chapter on the reckoning of time, verse 17.}
\Nt{78}{eA11.52-54}{Here is the calculation for the planets by the orbit of the Earth’s wind.}{For an angle of $\theta$ degrees and the greatest result $R$ the rule gives $\dfrac{4R\,\theta(180-\theta)}{40{,}500-\theta(180-\theta)}$, where 40,500 = 12 × 3,375. It stands for $R\sin\theta$ and is never off by more than about $0.0017\,R$.}
\Nt{79}{eA11.52-54}{my work on calculation}{The \emph{Mahābhāskarīya}. The verses that follow are 7.17–19.}
\NtHead{s11}{Verse 12}{The differences of the Sines}
\Nt{80}{eA12.2}{225, 224, 222}{Each step is an arc of 3\,\Fr{3}{4} degrees. Adding the numbers up gives the 24 Sines 225, 449, 671, and so on up to 3,438, the Radius.}
\NtHead{s13}{Verse 1}{Bowing to Brahmā, and what mathematics is}
\Nt{81}{eG01.32}{the hypotenuse and the sides equal}{The square on the hypotenuse is as large as the squares on the two sides together. In the old books on laying out altars, the \emph{śulbasūtras}, the diagonal of a square is called \emph{dvikaraṇī}, “making two,” because the square drawn on it is twice as large.}
\Nt{82}{eG01.33-35}{series, shadows and the like under the mathematics of figures}{Series stand among the figures because they are thought of as piles. Under verses 21 and 22 the sums are piles of units, of squares, and of cubes, and each example has its drawing.}
\Nt{83}{eG01.44-45}{the venerable Vedhas}{Vedhas, the one who arranges, is a name of Brahmā, who is also the Self-existent, Svayambhū. The Svāyambhuva system is named after him.}
\Nt{84}{eG01.52-53}{“Kauṭilya wrote this treatise.”}{From the verse at the end of the first chapter of the Arthaśāstra, the book on government that bears Kauṭilya’s name.}
\Nt{85}{eG01.61-64}{the systems of Pauliśa, Romaka, Vasiṣṭha and the Sun}{Varāhamihira summed up these four in the sixth century in his Pañcasiddhāntikā, together with a fifth, the system of Brahmā. Pāṭaliputra is today’s Patna.}
\NtHead{s14}{Verse 2}{The places of the numbers}
\Nt{86}{eG02.41-44}{They stand for those numbers}{Vyāsa’s commentary on the Yogasūtra (3.13) has the same thought: one and the same stroke is a hundred in the place of hundreds, ten in the place of tens and one in the place of ones.}
\Nt{87}{eG02.41-44}{\Ring{} \Ring{} \Ring{}}{The rings are the empty places on the board, the first for the ones, the tenth for the vṛndas.}
\NtHead{s15}{Verse 3}{Square and cube}
\Nt{88}{eG03.3-7}{are all words for a square}{\emph{Karaṇī} is here the square itself. Put with a number it points to the side: a length of “10 \emph{karaṇī}” is the length whose square is 10. This book says “the root of 10” for it.}
\Nt{89}{eG03.3-7}{“that lump of flesh is Devadatta.”}{Devadatta is the name that Sanskrit grammarians and philosophers use in examples for any man. His body is called by his name, though the name and the body are two things.}
\Nt{90}{eG03.19-21}{divide it into eight parts}{The side of the large square is 3 + 4 = 7. Four rectangles of 3 by 4 lie around a small square with side 1, and their diagonals cut them into eight triangles. The diagonals enclose a square made of four triangles and the small square: $4 \times 6 + 1 = 25 = 3^2 + 4^2$. This is the theorem of Pythagoras, made visible.}
\Nt{91}{eG03.46}{square the last digit}{The last digit is the one in the highest place, since the places are counted from the ones upward. For 125: $1^2 = 1$ in the place of ten thousands; 2 × 1 × 2 = 4 and 2 × 1 × 5 = 10 in the next two places; then the same with 25. The sum is 15,625.}
\Nt{92}{eG03.55}{\Stk{2\\1\\9\Less{}}}{The ring behind a number is his sign for what is subtracted: 2 less \Fr{1}{9}. In a mixed number the whole stands on top, the numerator below it, and the denominator at the bottom.}
\NtHead{s16}{Verse 4}{The square root}
\Nt{93}{eG04.2}{When the square has been subtracted from the square place}{In the Sanskrit the verse begins with the division that follows. It gives only the round of steps that is repeated from place to place. The work itself begins with taking the largest square out of the last square place on the left. The rule for the cube root is built in the same way.}
\Nt{94}{eG04.2}{always divide the non-square place by twice the square root}{For 625: 6 stands in a square place; the largest square in it is 4, its root 2, and 2 is left. With the next digit that makes 22; divided by 2 × 2 it gives 5, and 2 is left. With the last digit that makes 25; subtract $5^2$ and nothing is left. The root is 25.}
\Nt{95}{eG04.12-14}{It is in that other place that what you got is called the root.}{He does not say which place he means. Sūryadeva, who explained the same verse in the thirteenth century, says that it is the next square place.}
\Nt{96}{eG04.19}{the square 625}{The verse gives the number in words: arrows (Kāma has five), Yama (the twins, two) and flavors (six), read from the ones upward.}
\NtHead{s17}{Verse 5}{The cube root}
\Nt{97}{eG05.2}{Divide the second non-cube place}{For 1,728: from the cube place 1 take the cube 1, root 1. The next digit, 7, is the second non-cube place: divided by $3 \times 1^2$ it gives 2, and 1 is left. With the next digit that makes 12; subtract $3 \times 1 \times 2^2 = 12$. With the last digit that makes 8; subtract $2^3 = 8$. The root is 12.}
\NtHead{s18}{Verse 6}{The area of a triangle and the volume of a pyramid}
\Nt{98}{eG06.20-22}{“\emph{bhujā} and \emph{nyubja}}{Pāṇini 7.3.61. The suffixes beginning with \emph{uṇ} (Pāṇini 3.3.1) serve for words whose derivation the ordinary rules do not give.}
\Nt{99}{eG06.48-49}{“Add the difference, subtract it, and halve.”}{From verse 24 of this chapter. If the sum of two numbers is s and their difference d, the numbers are (s + d)/2 and (s − d)/2.}
\Nt{100}{eG06.66}{Half the product of this and the upright that rises from it}{The volume of a pyramid is a third of the area of the base times the height, not half. Bhāskara explains the rule as it stands and does not notice the error.}
\Nt{101}{eG06.71-74}{the slanting edge of the pyramid}{His word for the pyramid is \emph{śṛṅgāṭaka}, the water chestnut, whose fruit has pointed horns. All six edges are equal here.}
\Nt{102}{eG06.76-78}{The passages are}{Verses 17 and 26 of this chapter.}
\Nt{103}{eG06.83-84}{to show the proof of the rule of three}{“Proof” is here \emph{upapatti}. He does not write the proof out; the drawing has to bring it home.}
\Nt{104}{eG06.86-89}{the root of 48}{A \emph{karaṇī} is named by its square: the \emph{karaṇī} 48 is $\sqrt{48}$. So 108, 144 and 36 stand for $\sqrt{108}$, 12 and 6.}
\NtHead{s19}{Verse 7}{The area of a circle and the volume of a sphere}
\Nt{105}{eG07.25}{Multiplied by its own root}{With the area $A$ the rule gives $A\sqrt{A}$. The volume of the sphere is \Fr{4}{3} of $A$ times half the diameter; for the diameter 2 that is about 4.19, while the rule gives about 5.57. So it is far from exact, in spite of what is said here.}
\Nt{106}{eG07.38}{Halve the cube of half the diameter and multiply by 9.}{Today: $\tfrac92\,r^3$. The true value is $\tfrac43\pi r^3$, about $4.19\,r^3$, so this practical rule comes nearer than the one called exact.}
\NtHead{s20}{Verse 8}{The figure with two parallel sides}
\Nt{107}{eG08.2}{Multiply the two sides by the length and divide by their sum}{The figure has two parallel sides, a and b; the length h is the distance between them. The diagonals cross at the distances ah/(a + b) and bh/(a + b) from the two sides, and the area is h(a + b)/2.}
\Nt{108}{eG08.15-18}{by adding the suffix \emph{ghañ}}{Pāṇini 3.3.33. By this rule \emph{vistāra} is the breadth of a thing and \emph{vistara} the fullness of words.}
\Nt{109}{eG08.24-25}{On a figure drawn by someone who has been properly instructed}{No drawing stands at this place. What it would show is that the two triangles which the diagonals cut off at the ground and at the face have the same shape, so that the length is divided in the ratio of the ground to the face.}
\Nt{110}{eG08.52}{The two slant sides measure 13 multiplied by 4 and 3 respectively.}{So the sides are 25, 52, 60 and 39. The Līlāvatī of the later Bhāskara (1150) has the same figure, calls it an example of earlier writers with unequal perpendiculars, and gives the diagonals 56 and 63. The area is then 1,764.}
\NtHead{s21}{Verse 9}{The area of any figure, and the chord of a sixth}
\Nt{111}{eG09.19}{“People dig channels for the rice.}{A favorite comparison of Patañjali in the Mahābhāṣya, the great commentary on Pāṇini’s grammar (on 1.1.23 and elsewhere).}
\Nt{112}{eG09.39}{Take this very figure apart}{Cut the triangle along its perpendicular, turn one half over, and lay it against the other. The two halves make a rectangle as long as the perpendicular and as wide as half the ground.}
\Nt{113}{eG09.57}{11 across the face}{The figure lies on its side. That is why he speaks of a face and an opposite face, and not of a ground.}
\Nt{114}{eG09.63}{The two mouths of a drum}{The drum is the \emph{paṇava}, which is narrow in the middle like an hourglass. The diameter of 2 is measured there, at the waist.}
\NtHead{s22}{Verse 10}{The circumference of a circle}
\Nt{115}{eG10.2}{that is close to the circumference of a circle}{62,832/20,000 = 3.1416. Today’s value of π is 3.14159\ldots{}}
\Nt{116}{eG10.16-18}{“What exactly is meant becomes clear from the explanation.}{From the introduction to Patañjali’s Mahābhāṣya, where it answers the same kind of doubt about Pāṇini’s rules.}
\Nt{117}{eG10.25}{The square root of 10 times the square of the diameter}{The verse is in Prakrit, not in Sanskrit. The value $\sqrt{10}$, about 3.162, was the usual one in the books of the Jainas.}
\Nt{118}{eG10.39}{Here is how to set out the bow-shaped figures.}{In his drawings east is above; the Sanskrit word for east also means “in front.” The letters for the four directions stand in the edition of 1976. The palm-leaf manuscript that Agathe Keller photographed in Kerala draws the figure without them.}
\Nt{119}{eG10.42}{Multiply the chord by a quarter of the arrow.}{The arrow is the depth of the bow. With the chord $c$ and the arrow $a$ the rule gives $\sqrt{10} \times ca/4$ for the area. On the east: $\sqrt{10} \times 6 \times \tfrac14 = \sqrt{90/4}$.}
\Nt{120}{eG10.46-49}{The two quantities will not reduce.}{The four bows make $\sqrt{1210}$, about 34.8, and the rectangle $\sqrt{2304} = 48$, together about 82.8. With $\sqrt{10}$ the area of the whole circle would be only $25\sqrt{10}$, about 79.1.}
\Nt{121}{eG10.54}{Take the diameter 52 and the depth 2.}{The manuscripts do not have the sentence that gave the example. The two numbers follow from the calculation.}
\Nt{122}{eG10.55-56}{out comes an arc shorter than its chord}{The chord is 20, and $\sqrt{360}$ is about 18.97. The true arc is about 20.53.}
\Nt{123}{eG10.65-66}{there simply is no such way}{What he has shown is that the root of 10 is not the exact value. That no exact value can be found at all does not follow from this, and he gives no further reason.}
\Nt{124}{eG10.71}{the numbers beginning with 225}{The twenty-four differences of the Sines in the last verse of rules of the first chapter. The first of them is makhi, which in Āryabhaṭa’s letters for numbers is 225.}
\Nt{125}{eG10.84}{21,600}{He writes this number as “sky, sky, the cube of six”: 216 with two zeros behind it. It is the number of minutes in a circle.}
\NtHead{s23}{Verse 11}{The Sines from triangles and quadrilaterals}
\Nt{126}{eG11.2}{the Sines of even arcs}{\emph{Sama} means “equal” and also “even.” Most translators have “equal arcs.” Bhāskara explains the word by “even, not odd”: when the chord of 2, 4, 6, 8, and so on of the small arcs is halved, one gets the Sine of a whole number of them; with an odd number one does not. So Agathe Keller has read him (2000).}
\Nt{127}{eG11.3}{the teacher Prabhākara}{Prabhākara explained the \emph{Āryabhaṭīya} before Bhāskara. No work of his is known to survive; we know his explanations from what is said about them here.}
\Nt{128}{eG11.8-11}{a ninety-sixth of the circumference}{A ninety-sixth of the circle is 3\,\Fr{3}{4} degrees, or 225 minutes. For this arc Āryabhaṭa’s table gives the Sine 225, the same number as the arc.}
\Nt{129}{eG11.25-28}{The chord of a sixth of the circumference is equal to half the diameter.}{This is the second half of verse 9 of this chapter.}
\Nt{130}{eG11.37-38}{arcs of half a sign}{A sign is 30 degrees, so each arc is 15 degrees here. Further on the arcs are a quarter of a sign, 7\,\Fr{1}{2} degrees, and an eighth of a sign, 3\,\Fr{3}{4} degrees.}
\Nt{131}{eG11.49-51}{The square root of the sum of the squares of the arrow and the Sine of two arcs}{All the steps that follow are of this kind. The arrow of an arc $a$ is $R - R\cos a$. With the Sine of $a$ it makes a right triangle whose hypotenuse is the chord of $a$, and half that chord is the Sine of $a/2$.}
\Nt{132}{eG11.58-62}{five Sines from the triangle}{They are the Sines of one, two, four, and five arcs, and the radius itself, which is the Sine of six.}
\Nt{133}{eG11.96-98}{2,630}{The root is a little more than 2,631. Here and in a few places below he gives exactly twice the Sine that stands in Āryabhaṭa’s table.}
\NtHead{s24}{Verse 12}{The Sines from their differences}
\Nt{134}{eG12.1}{the half-chords}{The half-chords are the Sines of the verse before. This verse gives the differences between one Sine and the next.}
\Nt{135}{eG12.2}{The others fall short by that many parts}{As it is worked out below: the first difference is 225. To find any later one, divide each Sine found so far by 225, take the nearest whole numbers, and subtract their sum from 225.}
\Nt{136}{eG12.18-21}{These examples explain the rest.}{Continued in this way the rule agrees with the table for the first six differences. The seventh would be 204, where the table has 205.}
\Nt{137}{eG12.44}{taken in reverse order starting with the last}{Added up from this end, 7, 29, 66, 117, and so on, they give the Versed Sines, $R - R\cos a$, the arrows of verse 11.}
\NtHead{s25}{Verse 13}{Circle, triangle, quadrilateral, level, and plumb line}
\Nt{138}{eG13.3-5}{he means the compasses}{His word is \emph{karkaṭaka}, “crab.” Parameśvara, who explained the \emph{Āryabhaṭīya} in the fifteenth century, tells how to make one. Take a straight stick, bind it firmly near the top, split it from below up to the binding, sharpen both ends, and put a small stick between the legs. By moving this up and down one opens and closes it.}
\Nt{139}{eG13.11-12}{make a fish}{Two arcs drawn with the same opening from the two ends cross above and below the line. The almond shape between them is the fish, and its two points are the mouth and the tail.}
\NtHead{s26}{Verse 14}{The circle of the shadow}
\Nt{140}{eG14.3-5}{shaped like a cow’s tail}{Round and tapering, thick at one end and thin at the other.}
\Nt{141}{eG14.31-35}{Half a cubit}{A cubit is 24 fingerbreadths, so half a cubit is 12.}
\Nt{142}{eG14.44-46}{the gnomon and shadow for the sphere}{On the sphere the two words have another meaning: the “gnomon” is the Sine of the Sun’s altitude, and the “shadow” the Sine of its distance from the zenith. They stand to the radius of the sphere as the real gnomon and its shadow stand to the line that joins their tips.}
\Nt{143}{eG14.44-46}{At the equinox these very two}{At noon on that day the Sun stands as far from the zenith as the place lies from the equator. So the gnomon divided by the hypotenuse is the cosine of the geographical latitude, and the shadow divided by the hypotenuse is its sine.}
\Nt{144}{eG14.84-86}{the Sine of that geographical latitude}{The verse asks how far the Sun is from the middle of the sky. That is what 1,618 measures, about 28 degrees. It is the geographical latitude only if the shadow was taken at noon on the day of the equinox, as in the two examples before.}
\NtHead{s27}{Verse 15}{The shadow in lamplight}
\Nt{145}{eG15.2}{What comes out is to be known as the gnomon’s shadow}{In this verse and the next the height of the lamp is called the base, and the ground is called the upright. With height \emph{h}, gnomon \emph{g}, and distance \emph{d}, the shadow is \emph{dg}/(\emph{h} − \emph{g}).}
\Nt{146}{eG15.3-5}{By “base” he means the height of the lamp.}{Base and upright are here only the names of the two sides at the right angle. The “base” is the lamp, which stands up, and under the next verse the “upright” is the ground, which lies flat.}
\Nt{147}{eG15.15-17}{This operation is the rule of three.}{The triangle above the tip of the gnomon and the triangle made by the gnomon and its shadow have the same shape, so their sides are in proportion.}
\Nt{148}{eG15.22-23}{“divisors become multipliers,”}{This is from verse 28 of this chapter, the rule for working backward.}
\NtHead{s28}{Verse 16}{Two shadows}
\Nt{149}{eG16.2}{Multiply the distance between the tips of the shadows by the shadow}{With shadows \emph{s} and \emph{t}, the distance \emph{D} between their tips, and the gnomon \emph{g}: the upright is \emph{sD}/(\emph{t} − \emph{s}), and the base, the height of the lamp, is the upright times \emph{g}/\emph{s}.}
\Nt{150}{eG16.27-28}{from the Earth’s surface at the equinox, with Savitṛ in midheaven}{Vivasvat, the one who shines out, and Savitṛ, the one who sets things moving, are names of the Sun.}
\Nt{151}{eG16.29-30}{“Divide the distance between the Earth and the Sun.”}{These words begin verse 39 of the last chapter, on the length of the Earth’s shadow. There the Sun is the lamp and the Earth the gnomon.}
\Nt{152}{eG16.29-30}{the honored Bhāskara himself}{\emph{Bhāskara}, the maker of light, is one more name of the Sun. It is also the author’s own name.}
\Nt{153}{eG16.35-36}{207 yojanas}{Āryabhaṭa makes the Earth 1,050 yojanas across, so it is about 3,299 yojanas around. 22 degrees 37 minutes of that are 207 yojanas. Laṅkā is a place on the equator, due south of Ujjayinī, now Ujjain.}
\Nt{154}{eG16.40-42}{at Sthāneśvara}{Now Thanesar, north of Delhi. It was the city from which King Harṣa’s family came, and Harṣa ruled in Bhāskara’s day.}
\Nt{155}{eG16.40-42}{275 yojanas}{By calculation it is 277. The 68 and the 70 that follow rest on his 275.}
\Nt{156}{eG16.46-47}{So the arithmetic too fails us here.}{By the rule of verse 16 the second shadow gives 70 times 7 divided by 2, which is 245 yojanas. It ought to be 275.}
\NtHead{s29}{Verse 17}{The square of the hypotenuse, and the arrows of a circle}
\Nt{157}{eG17.14}{the product of the arrows of the two arcs}{A chord cuts the circle into two arcs, and the diameter at right angles to it into two arrows. If the arrows are \emph{p} and \emph{q}, then \emph{pq} is the square of half the chord.}
\Nt{158}{eG17.26-28}{Take the half-chord as the base}{By giving the lines in the circle the names base, upright, and hypotenuse he brings the rule of the right triangle into play. He often works in this way: a new name for a line shows which rule comes next.}
\Nt{159}{eG17.31-32}{“add the difference, subtract the difference.”}{This is from verse 24 of this chapter. Two numbers are found from their sum and their difference: add or subtract the difference, and halve.}
\Nt{160}{eG17.35-37}{just the seed}{\emph{Bīja}, seed, is also the word for algebra.}
\Nt{161}{eG17.45-46}{The hawk’s flight and the distance to the mouse’s home}{The rule takes it for granted that hawk and mouse are equally fast. So the mouse too has run 15 cubits when it is caught, and 9 are left of its 24.}
\Nt{162}{eG17.54}{The wind brought down a bamboo}{The broken bamboo also stands in the \emph{Nine Chapters}, the Chinese book of mathematics from Han times, and so does a water plant drawn aside until it sinks, as in the lotus examples below.}
\Nt{163}{eG17.59}{Marutvat}{Indra, who has the Maruts, the winds of the storm, at his side.}
\Nt{164}{eG17.67}{at one cubit it sinks}{A cubit is 24 fingerbreadths.}
\Nt{165}{eG17.75}{the flower born in the mud}{\emph{Paṅkaja}, born in the mud, is a common word for the lotus.}
\Nt{166}{eG17.94-97}{the heron went 3\,\Fr{3}{11} from the southwest corner}{The heron first walks the whole south side, 10. So it goes 13\,\Fr{3}{11} in all, and the fish swims just as far.}
\NtHead{s30}{Verse 18}{Two circles that overlap}
\Nt{167}{eG18.2}{each belonging to the other circle}{With diameters D and d and a bite g, the arrow inside the circle D is g(d − g)/(D + d − 2g) and the arrow inside the circle d is g(D − g)/(D + d − 2g). The two together make up the bite.}
\Nt{168}{eG18.15}{the one made of darkness}{This is Rāhu, who seizes the Moon in an eclipse. In the calculation he is the shadow of the Earth. The two diameters are in minutes of arc.}
\NtHead{s31}{Verse 19}{The sum of a series}
\Nt{169}{eG19.2}{add the number of terms that come before}{If $p$ terms come before, the sum of the next $n$ terms of a series with first term $a$ and common difference $d$ is $n\left[a + \left(\tfrac{n-1}{2} + p\right)d\right]$. With $p = 0$ it is the sum of the first $n$ terms.}
\Nt{170}{eG19.12-14}{is the rule for finding the middle amount}{With all its words the verse gives the average of any run of terms inside the series. Where nothing comes before, “add the number of terms that come before” falls away. By leaving words out in this way he reads several rules in one verse.}
\Nt{171}{eG19.31}{It takes just one term to complete the 25}{He treats the last term as a series of its own with only one term, before which 24 others stand. The number wanted is then 1, and the sum of that one term is the term itself.}
\Nt{172}{eG19.37}{the month of Kārttika}{A lunar month in October and November. A month has 30 days, so the series has 30 terms.}
\Nt{173}{eG19.39}{For the other man it is 415.}{He gets what comes in on the next five days, from the 26th to the 30th. The number wanted is 5 and 25 terms come before.}
\NtHead{s32}{Verse 20}{The number of terms}
\Nt{174}{eG20.2}{That is the number of terms.}{If $S$ is the sum, $a$ the first term, and $d$ the common difference, the number of terms is $n = \dfrac12\left[\dfrac{\sqrt{8dS + (2a-d)^2} - 2a}{d} + 1\right]$.}
\Nt{175}{eG20.14}{the sum is given as 583}{He writes the number in words: Rāmas (3), eight, arrows (5). There are three Rāmas, and the god of love has five arrows. Such numbers are read from the right, so this is 583.}
\NtHead{s33}{Verse 21}{The pile}
\Nt{176}{eG21.2}{A sixth of the product is the solid pile.}{For $n$ terms this is $\dfrac{n(n+1)(n+2)}{6}$, the sum of 1, 1 + 2, 1 + 2 + 3, and so on. The second way, $\dfrac{(n+1)^3-(n+1)}{6}$, gives the same.}
\Nt{177}{eG21.3-7}{that we call a sum}{Āryabhaṭa speaks of a pile of things: one on top, three in the next layer, six in the next. Bhāskara puts sums in the place of the layers: 1, then 1 + 2, then 1 + 2 + 3. In his examples he still draws the piles.}
\Nt{178}{eG21.14}{the triangular piles}{Think of balls piled up in layers, each layer a triangle. The layers hold 1, 3, 6, 10, 15 and so on, so a pile of five layers has 35.}
\NtHead{s34}{Verse 22}{The piles of squares and of cubes}
\Nt{179}{eG22.2}{And the square of the pile is the solid pile of cubes.}{In today’s signs: $1^2 + 2^2 + \dots + n^2 = \dfrac{n(n+1)(2n+1)}{6}$, and $1^3 + 2^3 + \dots + n^3 = (1 + 2 + \dots + n)^2$.}
\NtHead{s35}{Verse 23}{A product from squares}
\Nt{180}{eG23.2}{Half of what is left is the product of the two factors.}{In today’s signs: $ab = \dfrac{(a+b)^2 - (a^2+b^2)}{2}$.}
\NtHead{s36}{Verse 24}{Two factors from their product and their difference}
\Nt{181}{eG24.2}{Those are the two factors.}{If the product is $P$ and the difference is $d$, the two factors are $\dfrac{\sqrt{4P+d^2}+d}{2}$ and $\dfrac{\sqrt{4P+d^2}-d}{2}$.}
\Nt{182}{eG24.13}{the difference is 7}{He writes 7 as “sages,” after the Seven Sages, who are also the seven stars of the Great Bear.}
\NtHead{s37}{Verse 25}{Interest on interest}
\Nt{183}{eG25.2}{the interest on this interest}{A capital $P$ earns an unknown interest $x$ in one month. That $x$ is then lent out at the same rate for $t$ months, and with its own interest it comes to $A$. So $x + tx^2/P = A$, which gives $x = \dfrac{\sqrt{APt + (P/2)^2} - P/2}{t}$.}
\Nt{184}{eG25.3-5}{Half of a square is a fourth part.}{He keeps to the order of the words in the verse and takes half of a square. In his reckoning with squares that means to divide by 4, just as he halves the ground of a triangle under verse 9. So all the manuscripts; the edition of 1976 has the more common explanation here, the square of half the capital. The number is the same.}
\Nt{185}{eG25.13}{Months 4, interest 6.}{The ring stands for a number that is not yet known. The interest that 100 earns in 1 month is unknown. That same interest is the capital that is lent out for 4 months.}
\NtHead{s38}{Verses 26 and 27}{The rule of three}
\Nt{186}{eG26.4-7}{The convention. It varies}{He means the tables of weights, measures, and coins, such as “a pala is 4 karṣas.” Other textbooks give them at the beginning. Here Āryabhaṭa leaves them to everyday usage.}
\Nt{187}{eG26.47}{A bhāra of fresh ginger}{A bhāra is a load of 2,000 palas.}
\Nt{188}{eG26.50-53}{10 viṃśopakas}{A viṃśopaka is a twentieth of a coin. The price is 10,251/20,000 of a coin, a little more than half a coin.}
\Nt{189}{eG26.56-58}{13 māṣakas, 4 guñjās}{A pala is 4 karṣas, a karṣa 16 māṣakas, and a māṣaka 5 guñjās. The guñjā is a small red seed that was used as a weight.}
\Nt{190}{eG26.60}{How many days does it take}{A cubit has 24 fingerbreadths, and a day has 30 muhūrtas.}
\Nt{191}{eG26.83-86}{“multiply by the denominator, denominator and all.”}{These are words from Āryabhaṭa’s next rule, on bringing fractions to one kind, which is explained a little further on.}
\Nt{192}{eG26.88}{Bhaṭa’s mathematics}{Bhaṭa is short for Āryabhaṭa.}
\Nt{193}{eG26.93-97}{go across to the other side}{What is known stands in one column, and what is asked in the other. The denominators change columns before anything is multiplied.}
\Nt{194}{eG26.113}{flattened śāli rice}{Rice that is soaked or parched and then beaten flat. It is still eaten all over India, under names such as poha.}
\Nt{195}{eG26.115-116}{2 setikās}{A kuḍuva has 4 setikās, and a setikā has 4 mānakas, which come in the next example.}
\Nt{196}{eG26.126}{when the pala is 5 suvarṇas}{Two sizes of the pala were in use. The law book of Yājñavalkya says that a pala is four or five suvarṇas (1.364).}
\Nt{197}{eG26.131}{the Radius is the multiplier and the hypotenuse the divisor}{The hypotenuse is the distance of the planet from the Earth. The same length looks smaller from farther away, so the base result is multiplied by the Radius and divided by the hypotenuse.}
\Nt{198}{eG26.133}{14 prasṛtis}{A prasṛti is as much as the open hand holds when it is hollowed.}
\Nt{199}{eG26.159-160}{We get, in order,}{The small ring behind a number is his minus sign. It marks what is to be subtracted.}
\NtHead{s39}{Verse 28}{Working backward}
\Nt{200}{eG28.16}{The quotient on dividing by 7}{On the board he puts one syllable behind each number: \emph{gu} for \emph{guṇa}, multiply; \emph{kṣe} for \emph{kṣepa}, add; \emph{hā} for \emph{hāra}, divide; \emph{ū} for \emph{ūna}, subtract.}
\NtHead{s40}{Verse 29}{Sums with one part missing}
\Nt{201}{eG29.2}{Divide by the number of terms less 1.}{With $n$ quantities, each one is missing from just one of the $n$ sums. So it is counted $n-1$ times when the sums are added up.}
\Nt{202}{eG29.8-12}{are to be kept as they are}{In Sanskrit “not destroyed.” On the board, figures were rubbed out as the calculation went on, so he has to say when some are to be left standing.}
\Nt{203}{eG29.13-17}{“Where a word names a class, the plural may also be used of a single thing.”}{A rule of Pāṇini’s grammar, 1.2.58.}
\NtHead{s41}{Verse 30}{Beads and coins}
\Nt{204}{eG30.2}{What comes out is the price of a bead}{If one person has $a$ beads and $b$ coins, the other $c$ beads and $d$ coins, and both are equally rich, then $ax + b = cx + d$, and the price of a bead is $x = \dfrac{d-b}{a-c}$.}
\Nt{205}{eG30.3-6}{a dīnāra}{A gold coin. The name comes from the Latin denarius.}
\Nt{206}{eG30.23-26}{are called “so much,” \emph{yāvattāvat}}{The word means “as much as, so much.” In later Indian algebra it is the name of the first unknown, shortened to \emph{yā}, much as we write $x$.}
\Nt{207}{eG30.41-43}{\Stk{24\Less{}\\18}}{The ring marks the 24 coins as a debt.}
\Nt{208}{eG30.44}{A debt from a debt}{This verse is in Prakrit, and its text is damaged. The use he makes of it is clear: when a debt has to be subtracted, it is added instead. So 18 less a debt of 24 gives 42.}
\NtHead{s42}{Verse 31}{When two bodies meet}
\Nt{209}{eG31.27-30}{In my treatise on calculation}{This is his own larger work on astronomy, now known as the \emph{Mahābhāskarīya}.}
\Nt{210}{eG31.37}{Know that the two are then equal}{The verse stands in his \emph{Mahābhāskarīya} (4.64). At the end of the lunar day of new moon the two stand at the same place. At full moon they stand opposite each other, at the same degree and minute of opposite signs. This is what is needed for an eclipse.}
\Nt{211}{eG31.39}{from Valabhī}{Valabhī was a royal city in Surāṣṭra, today Vallabhipur in Gujarat. Harukaccha is Bharukaccha, today Bharuch, the old port on the Narmadā.}
\NtHead{s43}{Verses 32 and 33}{The grinding}
\Nt{212}{eG32.1-2}{the calculation called the grinding}{\emph{Kuṭṭākāra}, “grinding” or “what grinds,” is his one word for the kind of problem, for the method, and for the number that the method finds. This book says “the grinding” for the first two and “the grinder” for the number. H. T. Colebrooke called it the pulverizer in 1817, and that name is still common.}
\Nt{213}{eG32.4}{That is the number for the two divisors.}{In today’s terms: a number $N$ leaves the remainder $r$ when divided by $a$ and $s$ when divided by $b$, with $r$ greater than $s$. Then $N = ax + r$, and $x$ has to be found so that $ax + (r - s)$ is divisible by $b$. Euclid’s division of $a$ and $b$ by each other makes the numbers small, $x$ is guessed for the small numbers, and the column of quotients is then worked upward again.}
\Nt{214}{eG32.15-18}{When there are an even number of terms, add the difference. When there are an odd number, subtract it.}{The terms are the quotients of the divisions made so far. With every further division the two numbers change places and the difference of the remainders changes its sign, so after an even number of divisions it is added as at the start. The quotient of the very first division does not count; it is not used and not written down.}
\Nt{215}{eG32.62-65}{we find the value of the number, 301}{This is the smallest such number; the others are found by adding 420 again and again. The same problem, with the same answer, stands in Ibn al-Haytham (about 1000) and in Leonardo of Pisa’s Liber abaci (1202).}
\Nt{216}{eG32.66}{\emph{Agra} means a number.}{Under these two verses \emph{agra} first meant a remainder. By taking it as a number he gets a second rule, for a different problem, out of the same words.}
\Nt{217}{eG32.88-93}{when we subtract the remainder for revolutions}{If $x$ is the number of days elapsed and $y$ the number of full revolutions, then $576x = 210{,}389y + r$, where $r$ is the remainder for revolutions. It shows how far the Sun has gone in the revolution it has not yet finished. From $r$ alone the grinding finds both $x$ and $y$.}
\Nt{218}{eG32.95}{halfway through the ninth part that belongs to Sagittarius}{A sign is divided into nine equal parts of 3°20′, and each part belongs to a sign. In Leo the count begins with Aries, so the last part, from 26°40′ to 30°, belongs to Sagittarius. Its middle is 28°20′.}
\Nt{219}{eG32.99-102}{use “Multipliers become divisors.”}{The beginning of Āryabhaṭa’s rule of inversion, verse 28 of the chapter on mathematics: from $r \times 21{,}600 / 210{,}389 = 8{,}900$ minutes one calculates backward to $r$. The fraction that comes out with it (here 0.06) is dropped.}
\Nt{220}{eG32.107-110}{do the grinding with 1 subtracted}{Once this is worked out for a planet, the rule of three gives the answer for every remainder. Bhāskara has the same rule in his \emph{Mahābhāskarīya} (1.45 and 1.46). Later books call it the fixed grinder.}
\Nt{221}{eG32.115}{an eighth sign}{Counted from the end of the revolution: before the Sun lie seven whole signs and 100 minutes of an eighth. So it stands at 4 signs 28°20′, as in the example before.}
\Nt{222}{eG32.115}{the man from Aśmaka}{Āryabhaṭa. Aśmaka is a country on the Godāvarī in the south.}
\Nt{223}{eG32.121-123}{So we subtract 1 revolution.}{The grinding gives 289, because with the part still to go added the revolution now running counts as finished. Finished are 288.}
\Nt{224}{eG32.133-136}{Or go as far as the person who asks wants you to.}{Every number of days that is greater by 210,389, or by a multiple of it, fits the question as well. So he says himself in the \emph{Mahābhāskarīya} (1.50).}
\Nt{225}{eG32.170-172}{add the quotient from the grinding}{Because 12,441,600 = 59 × 210,389 + 28,649, the grinding is done with the small number 28,649 alone. The 59 whole parts are put back afterward: 59 times the grinder is added to the small quotient.}
\Nt{226}{eG32.183-184}{Divide the civil days in lowest terms by 7}{The Sun comes back to the same place only after a whole number of periods of 210,389 days. The grinder tells after how many of them the day of the week is the one that is asked for. The rule stands also in the \emph{Mahābhāskarīya} (1.48).}
\Nt{227}{eG32.187}{the son of the guardian of the night}{The guardian of the night is the Moon, and his son is Mercury. His day is Wednesday; the days of Jupiter and Venus are Thursday and Friday.}
\Nt{228}{eG32.188-192}{This count of days}{The count begins with a Friday, the first day of Kali. 1,000 leaves 6 when divided by 7, and the sixth day of a week that begins with Friday is Wednesday.}
\Nt{229}{eG32.188-192}{For Jupiter’s day, subtract 1.}{210,389 days are 30,055 weeks and 4 days. Jupiter’s day is one day after Mercury’s, so $4x$ must leave 1 when divided by 7: $x = 2$. The time that comes out is again counted from the beginning of Kali.}
\Nt{230}{eG32.202}{They come to 36.}{In the original: “the square of the objects of the senses, together with the Śivas,” that is, 25 + 11. There are five objects of the senses and eleven Śivas (Rudras).}
\Nt{231}{eG32.214-219}{Reduce the Moon’s by the same factor and we get 625.}{The Moon makes 78,898 revolutions in 2,155,625 days. 210,389 = 61 × 3,449 and 2,155,625 = 625 × 3,449, so the smallest number of days that contains both is 61 × 625 × 3,449 = 131,493,125.}
\Nt{232}{eG32.223}{the man holding the scales}{The sign Libra.}
\Nt{233}{eG32.227-229}{common to the Sun and Moon by the number of planets}{The planets are seven, the Sun and the Moon among them, and each has its day of the week.}
\Nt{234}{eG32.232-234}{Add the revolutions of the planets specified}{What is given is the sum of the two mean longitudes. The sum moves like a single planet whose revolutions are the sum of theirs.}
\Nt{235}{eG32.250}{the son of the Earth’s heart}{Mars, whom the Indians call the son of the Earth.}
\Nt{236}{eG32.250}{just as the Sun finished a revolution}{So the time is a whole number of solar years, and the Sun’s revolutions take the place of the days: in 180,000 years Mars makes 95,701 revolutions. After 68,142 years it has made 36,229 and stands at 2 signs, 15 degrees, 5 minutes.}
\Nt{237}{eG32.263}{great Indra’s teacher has climbed halfway through his degree of exaltation}{The teacher of the gods is Jupiter. His degree of exaltation is the fifth of Cancer; its middle is 3 signs, 4 degrees, 30 minutes.}
\Nt{238}{eG32.272-275}{Multiply the civil days in lowest terms by the denominator of the time you want}{The grinder then counts parts of a day and not days: quarters for midnight and noon, halves for sunset. So also \emph{Mahābhāskarīya} 1.49.}
\Nt{239}{eG32.277-281}{The number of days elapsed is short by a quarter}{The day begins at sunrise, so at midnight three quarters of it are over. The grinder counts quarters of days: 7,003 quarters are 1,750 days and three quarters.}
\Nt{240}{eG32.284-286}{the number of days elapsed as before, 99,275}{At sunset half of the day is over, so the calculation is done in half days: 576 is halved to 288, and the grinder is 198,551 half days, that is, 99,275 days and a half.}
\Nt{241}{eG32.291-294}{A quarter of the grinder is the number of days elapsed, 999.}{3,997 quarters of a day are 999 days and a quarter: noon comes a quarter of a day after sunrise.}
\Nt{242}{eG32.304-307}{720 for the number of days elapsed and 3 nāḍikās}{A day has 60 nāḍikās, and the grinder counts these: 43,203 = 60 × 720 + 3.}
\Nt{243}{eG32.310-312}{Then there is no such number at all}{For the Sun, 7,500 divides both the revolutions and the civil days, so it also divides every remainder that can come from them. A remainder that it does not divide cannot occur.}
\Nt{244}{eG32.334-336}{we have 1,875}{He multiplies by 625, the divisor of Mars after the reduction. The smallest number that fits is 640,000 itself, since 640,000 leaves 8,833 when divided by 210,389. The number he gives is greater by 1,875 × 131,493,125 and fits as well.}
\Nt{245}{eG32.334-336}{We have the number for the two divisors}{He names the digits one after another, beginning with the units, by words such as “arrows” for 5 and “mountains” for 7, and then writes the number in figures.}
\Nt{246}{eG32.340}{counting the days from the orbits}{All planets are taken to travel the same number of yojanas a day. In a cycle each covers the orbit of the sky, 12,474,720,576,000 yojanas, and this divided by its revolutions is its own orbit. The Moon’s is 216,000 yojanas.}
\Nt{247}{eG32.342-345}{49797813966}{How he finds the divisors he says further on: each is the planet’s orbit multiplied by 17,245, the reduced number of civil days.}
\Nt{248}{eG32.369-372}{a remainder for minutes left over}{He takes the calculation of a longitude back step by step. From the remainder for minutes he finds the one for degrees (with 60), from this the one for signs (with 30), and from this the one for revolutions (with 12).}
\Nt{249}{eG32.395-397}{“The Moon’s is 243,864 times 10,000”}{This is the Moon’s remainder for minutes, from verse 25. What he needs here is the one for revolutions, 1,269,000,000, from verse 24.}
\Nt{250}{eG32.405}{the revolutions, if you have grasped}{The days come out below as 1,376,185. The revolutions are not given: 3,767 for the Sun, 50,369 for the Moon, and 317 for Jupiter.}
\Nt{251}{eG32.406-409}{for Jupiter}{Jupiter’s orbit, 34,250,133 yojanas and a fraction, does not come out whole even when multiplied by 17,245. So all the divisors, and the orbit of the sky with them, are taken 9,485 times as great as in the last two examples.}
\Nt{252}{eG32.416-418}{the product of the two divisors we have finished with}{The product is 16,\NumBreak{}687,\NumBreak{}908,\NumBreak{}073,\NumBreak{}175,\NumBreak{}476,\NumBreak{}257,\NumBreak{}162,\NumBreak{}000,\NumBreak{}000; the six zeros at the end are left out. Nothing depends on it, since the number already found also leaves Jupiter’s remainder.}
\Nt{253}{eG32.422-423}{I will put these grinders for the planets into verses too.}{The 91 verses that follow are a table in verse. They stand in all the manuscripts of this part. Neither K. S. Shukla, who edited them, nor Agathe Keller, who translated them in 2014, knew of another collection of this kind in Sanskrit.}
\Nt{254}{eG32.424}{whose body is the Sun and the rest}{Śambhu is Śiva. His eight forms are the Sun, the Moon, earth, water, fire, wind, space, and the performer of the offering.}
\Nt{255}{eG32.425}{the grinder and the quotient in pairs}{Each pair belongs to the grinding with 1 subtracted. For the Sun in revolutions it is 576 × 94,602 − 1 = 210,389 × 259; for signs 576 is multiplied by 12, for degrees by 360, and so on. The rule of three then gives the answer for any remainder.}
\Nt{256}{eG32.426}{the grinder is 94,602}{In the verses the numbers stand in words, beginning with the units. This one reads: eyes (2), sky (0), tastes (6), oceans (4), Nandas (9).}
\Nt{257}{eG32.431}{just one divisor, 7,500}{The number by which the revolutions, counted in signs, degrees, or whatever the unit is, and the civil days are both divided before the grinding begins.}
\Nt{258}{eG32.437}{6,518 as the value of the multiplier}{It is right, but it is not the smallest, as all the others are. The smallest is 3,069, with the quotient 8,734,658,359; adding 3,449 to it gives 6,518.}
\Nt{259}{eG32.439}{Form the divisors in order from 732.}{For revolutions and signs the divisor is 732, for degrees 3,660, for minutes 18,300, for seconds 91,500, for thirds and fourths 457,500.}
\Nt{260}{eG32.447}{From signs on, in order}{The end of this line is lost in the manuscripts.}
\Nt{261}{eG32.459}{Those who know multipliers}{A play on words: \emph{guṇa} means both “multiplier” and “good quality,” and a \emph{guṇajña} is somebody who knows how to value what is good.}
\Nt{262}{eG32.464}{the Moon’s son}{Mercury. The revolutions are those of its fast apogee, 17,937,020 in a cycle. Of the number to multiply by, the manuscripts have only the last four digits, 7276; the rest follows from the calculation.}
\Nt{263}{eG32.469}{the multiplier for thirds as 184,890}{For 48 the verse has the word \emph{saṃskāra}. The law book of Gautama counts forty rites that make a man fit and eight good qualities of the self, together 48.}
\Nt{264}{eG32.471}{For degrees and so on the wise give 5 at each step.}{For Mercury this holds for degrees, minutes, and seconds. With them the days have come down to 210,389, which 5 does not divide, so for thirds and fourths there is no divisor.}
\Nt{265}{eG32.487}{the teacher of the enemies of Indra}{Venus: Śukra is the teacher of the asuras, as Jupiter is the teacher of the gods.}
\Nt{266}{eG32.488}{the son of the hot-rayed Sun}{Saturn.}
\Nt{267}{eG32.489}{the multiplier is 61,139,584}{Each of these pairs answers one question: after how many days is a planet just past a whole number of signs, degrees, and so on, with a remainder of 1? Saturn makes 146,564 revolutions in 1,577,917,500 days. After reduction, 61,139,584 × 146,564 = 68,147 × 131,493,125 + 1.}
\Nt{268}{eG32.495}{the divisor is given plainly as 5 at each step}{Each step to a smaller unit multiplies by 30 or 60, and a 5 cancels against the number of days. This happens for degrees, minutes, seconds, and thirds. For fourths nothing is left to cancel, and the divisor stays 210,389.}
\Nt{269}{eG32.496}{the cool-rayed Moon’s anomaly}{The revolutions of the anomaly are those of the Moon less those of its apogee: 57,753,336 − 488,219 = 57,265,117 in a cycle.}
\Nt{270}{eG32.504}{For the extra months}{Here the count runs over solar months: 1,593,336 extra months in 51,840,000 solar months, reduced by 24 to 66,389 in 2,160,000.}
\Nt{271}{eG32.505}{For the omitted lunar days}{Here the count runs over lunar days: 25,082,580 omitted days in 1,603,000,080 lunar days, reduced by 60 to 418,043 in 26,716,668.}
\Nt{272}{eG32.506}{the multiplier in turn is 347}{Here the two numbers are 1,397, the Sine of the greatest declination of 24 degrees, and 3,438, the Radius: 347 × 1,397 = 141 × 3,438 + 1.}
\Nt{273}{eG32.507}{the intercalary months in a cycle}{From here on the 1,593,336 intercalary months of a cycle are treated like the revolutions of a planet in 1,577,917,500 days, and divided into signs, degrees, and so on.}
\NtHead{s44}{Verse 1}{The parts of time}
\Nt{274}{eK01.1}{he took eight forms}{The eight forms of Śiva: the five elements, the Sun, the Moon, and the man who has been prepared for an offering. Kālidāsa opens his play Śakuntalā with the same eight.}
\Nt{275}{eK01.2-5}{“Activity itself is time.”}{The question comes from the title of the chapter, \emph{kālakriyā}. \emph{Kriyā} means both an activity and a calculation, and he plays on the two.}
\NtHead{s45}{Verse 2}{Sixty heavy syllables, six breaths}
\Nt{276}{eK02.4}{60 palas of water}{The pala is a weight. The bowl either drains through a small hole, or floats empty on water and fills through the hole until it sinks.}
\Nt{277}{eK02.19-22}{“In one breath the circle of the stars moves one minute.”}{From Āryabhaṭa’s first chapter. Brahmagupta, a contemporary of Bhāskara, quotes the line with “the Earth” in place of “the stars”: in one breath the Earth turns one minute. That fits Āryabhaṭa’s teaching that the Earth rotates.}
\Nt{278}{eK02.19-22}{as many breaths for the circle of the lights as there are minutes}{A turn of the stars takes 60 × 60 × 6 = 21,600 breaths, and a circle has 360 × 60 = 21,600 minutes. A breath is therefore about 4 seconds.}
\Nt{279}{eK02.19-22}{“22 and 7, the Sines in minutes”}{The end of Āryabhaṭa’s table of Sines in the first chapter. 22 and 7 are the last two of the 24 differences.}
\Nt{280}{eK02.35-36}{These 60 heavy syllables}{The verse is a clock. Every one of its syllables is heavy and there are exactly 60 of them, so whoever recites it once at the middle rate has measured a vināḍikā, 24 seconds. Its words are garbled in the copies; the English gives the sense that those of them show that can still be made out.}
\Nt{281}{eK02.54-56}{five years are a cycle}{The small cycle of the Vedāṅgajyotiṣa, the old calendar of the Veda, after which the Sun and the Moon were taken to start together again.}
\Nt{282}{eK02.66}{Revolution, sign, degree, minute, second, and third.}{Śaṅkara, who explained the \emph{Līlāvatī} in the sixteenth century, gives this verse as Āryabhaṭa’s (K. S. Shukla).}
\NtHead{s46}{Verse 3}{Meetings and vyatīpātas}
\Nt{283}{eK03.6-9}{60 bow lengths}{A bow length and a staff are the same measure, 4 cubits. The horses run equally fast, and the big circle is twice as long as the little one.}
\Nt{284}{eK03.15}{He will show that the planets go equally fast.}{In verse 12 of this chapter: every planet covers the same number of yojanas in a day, and those on smaller orbits come around sooner.}
\Nt{285}{eK03.55-57}{have equal declinations}{Vyatīpāta is a time of ill omen. The Sun and the Moon then stand equally far from the equator. Leaving the Moon’s latitude aside, this happens when their longitudes add up to 6 or 12 signs.}
\NtHead{s47}{Verse 4}{High and low, and the years of Jupiter}
\Nt{286}{eK04.8-11}{from one zero of the degrees to the next}{At a “zero” no degrees lie between the planet and its fast apogee. For Mars, Jupiter, and Saturn the fast apogee is the mean Sun, so a turn runs from one conjunction with the Sun to the next.}
\Nt{287}{eK04.21-24}{That gives the place of the apogee.}{There are two rules because either of the two can be ahead. The Moon outruns its apogee, so the turn is Moon less apogee. A fast apogee outruns its planet, so the turn is apogee less planet.}
\Nt{288}{eK04.42-43}{the teacher of the king of the immortals}{Bṛhaspati, the planet Jupiter, is the teacher of the gods and of their king Indra.}
\Nt{289}{eK04.45}{after his stay away from home}{Aṅgiras stands here for his son Bṛhaspati, Jupiter. He is “away from home” while he is too near the Sun to be seen. The year takes its name from the asterism in which he appears again at dawn. Varāhamihira has the same rule (\emph{Bṛhatsaṃhitā} 8.1).}
\Nt{290}{eK04.52-54}{A year of Jupiter is the time it takes Jupiter to travel through one sign.}{That is about 361 days: 1,577,917,500 days divided by 4,370,688.}
\NtHead{s48}{Verse 5}{Years, months, and days}
\Nt{291}{eK05.8}{the beginning of Dhaniṣṭhā and halfway through Āśleṣā}{Dhaniṣṭhā, also called Śraviṣṭhā, begins 23\,\Fr{1}{3} degrees after the beginning of Capricorn, and the middle of Āśleṣā lies as far after the beginning of Cancer. The old calendar of the Veda places the turning points there. Varāhamihira, a century before Bhāskara, reports both and says that the turning points are now at Capricorn and Cancer.}
\Nt{292}{eK05.10-12}{one rite made known by all the branches}{A principle of Mīmāṃsā, the school that interprets the Veda: what the different branches of the Veda say about a rite is taken together as one rite.}
\Nt{293}{eK05.18-20}{the beginning of the fourth quarter of Punarvasu}{That is the beginning of Cancer. A sign has two asterisms and a quarter, so three signs end with the third quarter of the seventh asterism, Punarvasu.}
\Nt{294}{eK05.21-23}{the one that comes as an omen}{Varāhamihira has the same idea: if the Sun turns before he reaches Capricorn or Cancer, harm follows.}
\Nt{295}{eK05.24}{the Romans}{Romaka, “Roman,” is the Indian name for astronomers who followed a system that had come from the Greek and Roman world. They write in Sanskrit verse.}
\Nt{296}{eK05.25}{the asterism of the Vasus and halfway through the Serpents’ asterism}{Dhaniṣṭhā and Āśleṣā, named here by their deities.}
\Nt{297}{eK05.25}{We see him turn at the beginning of Capricorn and Cancer.}{Nīlakaṇṭha also quotes this verse. He gives it to Prabhākara, whom Bhāskara calls his teacher.}
\Nt{298}{eK05.28}{the revolutions 137}{These are the revolutions claimed for the turning points of the Sun. Aditi’s asterism is Punarvasu.}
\Nt{299}{eK05.29-31}{“Madhu and Mādhava}{Madhu and Mādhava are the old names in the Yajurveda for Caitra and Vaiśākha, and Iṣa and Ūrja for Aśvayuk and Kārttika. If the seasons slid through the year, the offerings would come at the wrong time.}
\Nt{300}{eK05.34-37}{this course of the lights}{“Course of the lights,” \emph{jyotiṣām ayanam}, is an old name for astronomy as a limb of the Veda. The word for course, \emph{ayana}, is also the word for the Sun’s half year and its turning point.}
\Nt{301}{eK05.34-37}{So the turning points do not move.}{On this point the opponents were right. The turning points move backward through the stars by about one degree in 72 years. This is the precession of the equinoxes.}
\Nt{302}{eK05.34-37}{The teacher Lāṭadeva}{A pupil of Āryabhaṭa. Varāhamihira says that he explained the systems called Pauliśa and Romaka.}
\Nt{303}{eK05.38}{the Moon’s house}{Cancer. In astrology each sign belongs to a planet, and Cancer belongs to the Moon.}
\Nt{304}{eK05.53}{the cities of the Gandharvas and of Indra’s bows}{Cities of the Gandharvas are towns seen in the sky, mirages. Indra’s bows are rainbows.}
\Nt{305}{eK05.61-64}{“People dig channels for the rice.}{Patañjali uses this comparison in the Mahābhāṣya, his great commentary on Pāṇini (on 1.1.23): what is done for one purpose can serve another.}
\Nt{306}{eK05.61-64}{the authors of the collections}{The collections, \emph{saṃhitās}, are the books on omens, weather, and worldly matters, such as Varāhamihira’s \emph{Bṛhatsaṃhitā}.}
\Nt{307}{eK05.101-104}{as though it were turning to the east}{Āryabhaṭa himself has the Earth turn eastward, once in a sidereal day of 23 hours, 56 minutes, 4.1 seconds. Bhāskara explains this away: the Earth only seems to turn when it is seen from the stars.}
\Nt{308}{eK05.105-106}{“and the turns of the Earth are sidereal days.”}{The two readings differ by one sound: \emph{bhāvartāḥ}, turns of the stars (\emph{bha}), and \emph{kvāvartāḥ}, turns of the Earth (\emph{ku}).}
\Nt{309}{eK05.113-117}{this definition is a different one}{Different from Āryabhaṭa’s, for whom a sidereal day is one turn of the stars.}
\Nt{310}{eK05.120-122}{this rule of leaving just one}{Pāṇini’s rule 1.2.64: when words of the same form stand together, only one is left. So “fathers” is short for “father and father.” The plural can then stand for two different meanings of the word.}
\Nt{311}{eK05.140-143}{the Moon meets the Kṛttikās}{What counts is the full moon. The month whose full moon stands in the Kṛttikās, the Pleiades, is Kārttika, and the other months are named in the same way.}
\Nt{312}{eK05.164-167}{Subtract 3 signs}{At the beginning of Kali the mean Moon stood at the beginning of Aries and its apogee 3 signs farther on.}
\Nt{313}{eK05.171-173}{Divide the correction by 12}{A lunar day is the time in which the Moon gains 12 degrees, 720 minutes, on the Sun. A nāḍikā, a 60th of it, therefore corresponds to 12 minutes.}
\Nt{314}{eK05.171-173}{132,778 excess years}{The lunar years in a cycle less the solar years: 4,452,778 − 4,320,000.}
\Nt{315}{eK05.171-173}{Take away 2 months and 18 days}{The Sun’s apogee stands at 2 signs 18 degrees, 78 degrees. A solar month corresponds to a sign, a solar day to a degree.}
\Nt{316}{eK05.184-185}{cancel between the two rules of three}{Both contain the number 60, which drops out. True time = remainder × mean difference / true difference.}
\NtHead{s49}{Verse 6}{Intercalary months and omitted days}
\Nt{317}{eK06.2}{are the omitted lunar days.}{In a cycle of 4,320,000 years there are 53,433,336 lunar and 51,840,000 solar months, so 1,593,336 intercalary months; and 1,603,000,080 lunar and 1,577,917,500 civil days, so 25,082,580 omitted lunar days.}
\Nt{318}{eK06.19-21}{That is the principle of calculation.}{To multiply x by m and divide by d, one may take x + x(m − d)/d, or, if d is greater, x − x(d − m)/d.}
\Nt{319}{eK06.22-24}{“One should put in an intercalary month on the authority of a handbook,”}{Both sentences come from the Arthaśāstra, the old book on government that goes under the name of Kauṭilya (2.7.6 and 2.7.8, on the accounts office). There \emph{karaṇa} probably means not a handbook but the office itself.}
\Nt{320}{eK06.67-68}{divide by the product of the intercalary months and the lunar days.}{The lunar days are right here although the remainder was found with solar days, because the lunar days of a cycle are its solar days and 30 times its intercalary months.}
\Nt{321}{eK06.96-98}{Find the Moon from the remainder for omitted days set in the example.}{The answer, which he does not give, is 7 signs, 28 degrees, 27 minutes.}
\NtHead{s50}{Verse 7}{The years of people, of the ancestors, and of the gods}
\Nt{322}{eK07.3-6}{And he has said,}{In verse 17 of the last chapter. The ancestors live on the Moon, where the Sun shines for half a lunar month and is away for the other half.}
\NtHead{s51}{Verse 8}{The cycle of the planets and the day of Brahmā}
\Nt{323}{eK08.11}{They say the Kṛta age lasts 4,000 years.}{The verses stand in the laws of Manu (1.69 and 1.70). The years are years of the gods: 4,000 with 400 and 400 are 4,800, and 360 times that is 1,728,000.}
\Nt{324}{eK08.24-25}{the three quarters together come to 3,240,000 years.}{In this time every planet completes whole revolutions, because Āryabhaṭa’s numbers for the planets can all be divided by 4. In the 3,888,000 years of the Purāṇas they do not.}
\Nt{325}{eK08.31}{Those who know that Brahmā’s day lasts a thousand cycles}{Bhagavadgītā 8.17.}
\Nt{326}{eK08.32-33}{But 71 times 14 falls short of a thousand.}{It is 994. Other books, such as the Sūryasiddhānta, close the gap with fifteen twilights, each as long as a Kṛta age, which make up the missing 6 cycles.}
\Nt{327}{eK08.40}{“A day of Ka, fourteen Manus.}{From the first chapter, where Āryabhaṭa writes numbers with letters: \emph{ḍha} is 14, \emph{śa} 70, and \emph{kha} 2. Ka is Brahmā.}
\NtHead{s52}{Verse 9}{The rise and the decline of a cycle}
\Nt{328}{eK09.2}{The first half of a cycle is the rise,}{\emph{Utsarpiṇī} and \emph{apasarpiṇī}, \emph{suṣamā} and \emph{duṣṣamā} are words we know from the Jains, who divide time into a rising and a declining half, each with good and bad periods.}
\Nt{329}{eK09.38}{We get 3,240,000 for the remainder in years}{This is just the beginning of the Kali age: in three quarters of a cycle the Moon’s apogee makes 366,164\,\Fr{1}{4} revolutions, and the quarter is three signs.}
\Nt{330}{eK09.53-55}{When its anomaly is 3 signs, 2 degrees, and 28 minutes,}{Here the Moon’s distance equals the Radius. With Āryabhaṭa’s epicycle of 31\,\Fr{1}{2} degrees one gets about 3 signs, 2 degrees, 30 minutes.}
\Nt{331}{eK09.59-60}{3 signs and 54 minutes}{With his own epicycle for the Sun, 13\,\Fr{1}{2} degrees, it would be 3 signs, 1 degree, and 4 minutes, and at the other place 8 signs, 28 degrees, and 56 minutes. The two numbers that he gives agree with each other.}
\NtHead{s53}{Verse 10}{When Āryabhaṭa was twenty-three}
\Nt{332}{eK10.2}{When 60 times 60 years had passed,}{That is 3,600 years of the Kali age, which began in 3102 BC. So the date is AD 499, and Āryabhaṭa was born in 476.}
\Nt{333}{eK10.14-15}{Lāṭadeva,}{Varāhamihira, in the sixth century, names Lāṭadeva as the man who explained two of the systems of astronomy he sums up, the Romaka and the Pauliśa.}
\Nt{334}{eK10.34-37}{The Romans}{The astronomers who follow the Romaka system. It bears the name of Rome and draws on Greek astronomy, but was written in Sanskrit.}
\Nt{335}{eK10.41-44}{in my work on procedures.}{The \emph{Karmanibandha} is the book we know as Bhāskara’s \emph{Mahābhāskarīya}. The verses that follow are from its first chapter (1.22 to 1.31).}
\Nt{336}{eK10.48}{divide by 1,125}{\Fr{29}{36} and 43/72,000 together are exactly what the omitted lunar days of a year have beyond five. A division by 1,125 has no place in this. The second half of the verse is probably damaged.}
\Nt{337}{eK10.50}{What is left is to be subtracted for the year.}{For each year this is 10\,\Fr{149}{576} days and \Fr{29}{36} + 43/72,000 of a day, together exactly 11 389/6,000. Take away the full months of 30 days, and what remains is the time between the beginning of Caitra and the end of the Sun’s year.}
\Nt{338}{eK10.54}{The body of the planet less both of these gives}{In degrees the mean Sun is D − D/70 − D/9,000 for D days, that is 0.98560 of a degree a day. A vighaṭikā is 1/3,600, so two fifths of one are 1/9,000. The mean Mercury and Venus go with the Sun.}
\Nt{339}{eK10.63-65}{The Moon, 22 minutes}{The Moon goes more than 802 minutes in a solar day. He writes down only what it goes beyond 13 times the Sun’s 60 minutes, and likewise beyond 4 times for Mercury and once for Venus; he adds these back below.}
\NtHead{s54}{Verse 11}{The beginning of time}
\Nt{340}{eK11.10}{In the first quarter of the asterism of the Vasus,}{The gods stand for their asterisms: the Vasus Dhaniṣṭhā, Aja Pūrvabhādrapadā, Yama Bharaṇī, Soma Mṛgaśiras, the Serpents Āśleṣā, Bhaga Pūrvaphalgunī, Tvaṣṭṛ Citrā, Indra Jyeṣṭhā, the Waters Pūrvāṣāḍhā. The twelve places lie 30 degrees apart, about as far as Jupiter goes in a year.}
\Nt{341}{eK11.14-16}{The men who compiled the collections}{A \emph{saṃhitā}, “collection,” is a book on omens and on what the heavens foretell for a country, like Varāhamihira’s \emph{Bṛhatsaṃhitā}.}
\Nt{342}{eK11.20-22}{And Siṃharāja put this}{Varāhamihira names a Siṃhācārya who counted the days from sunrise at Laṅkā. He is probably the same man.}
\Nt{343}{eK11.25}{when 44 years have passed since the time of the Śaka king.}{That is in the year AD 122.}
\Nt{344}{eK11.37-41}{we are to tell the person asking which month it is.}{This is a rule of the astrologers for somebody who does not know the month of his birth. A ninth part is 3 degrees 20 minutes, a ninth of a sign.}
\Nt{345}{eK11.42}{the planets could never be at the join of Pisces and Aries at the end of a month or a year.}{Among the planets are the Sun and the Moon, and when these two are together it is new moon, never full moon.}
\Nt{346}{eK11.43}{Yavaneśvara}{“Lord of the Greeks.” He is connected with the Yavanajātaka, an old book in Sanskrit on Greek astrology.}
\Nt{347}{eK11.48}{The very first night of the year is this one,}{Śatapatha Brāhmaṇa 6.2.2.18. The words for “that comes later” can also be taken of the asterism Uttaraphalgunī.}
\Nt{348}{eK11.56}{He should set up the fire at the new moon of Vaiśākha.}{Śatapatha Brāhmaṇa 11.1.1.7, on setting up the sacred fires.}
\Nt{349}{eK11.57-60}{The new moon meets Bharaṇī, not Rohiṇī.}{The Moon passes through about one asterism a day. From Svāti, the 15th of the 27, the 15th day brings it to Bharaṇī, the 2nd; from Anurādhā, the 17th, to Rohiṇī, the 4th.}
\Nt{350}{eK11.66}{he enters the waters and the plants.}{“He” is the Moon, who cannot be seen on the night of new moon. The place is Śatapatha Brāhmaṇa 11.1.5.3.}
\Nt{351}{eK11.71}{Give the meal for the ancestors in the latter half of the month,}{The opening words of the rules on this meal, the \emph{Śrāddhasūtra}, that go under the name of Kātyāyana.}
\Nt{352}{eK11.82-84}{We measure heaps of rice and the like by prasthas}{A prastha is a measure of capacity, a pala a weight. The play is on \emph{anumīyate}, “is inferred,” which contains the root \emph{mā}, “to measure.”}
\Nt{353}{eK11.96}{When Aṅgiras rises after his stay away from home,}{Aṅgiras stands here for his son Bṛhaspati, the planet Jupiter. He is “away from home” while he is too near the Sun to be seen. Utpala quotes nearly the same verse from Ṛṣiputra.}
\NtHead{s55}{Verse 12}{All the planets go equally fast}
\Nt{354}{eK12.3-4}{173,260,008.}{The orbit of the sky is 12,474,720,576,000 yojanas. In 4,320,000 years there are 72,000 times 60 years, and the 72,000th part of it is this number.}
\Nt{355}{eK12.3-4}{“The Sun goes around at a 60th of the circumference of the stars.”}{From the first chapter, verse 6.}
\NtHead{s56}{Verse 13}{Small circles and great ones}
\Nt{356}{eK13.16}{the followers of the Sugata,}{The Buddhists; Sugata is a name of the Buddha. The verse that follows is from Vasubandhu’s Abhidharmakośa (3.60).}
\Nt{357}{eK13.17}{Midnight and setting, noon and rising come at one and the same time.}{The four continents lie around Meru. When it is midnight on one of them, the Sun is setting, at noon, and rising on the other three.}
\NtHead{s58}{Verse 15}{The order of the orbits}
\Nt{358}{eK15.2}{like the stake on a threshing floor.}{The oxen that tread out the grain go around this stake.}
\Nt{359}{eK15.13-14}{those of love, enemies, children, home, brothers, and wealth,}{The seventh to the second of the astrologers’ twelve houses. They lie below the horizon.}
\Nt{360}{eK15.18}{Just as the head of a kadamba flower}{Verse 7 of the last chapter. The kadamba tree has round flower heads like balls, with blossoms sticking out all around.}
\Nt{361}{eK15.19}{to lie one above the other in that order}{Counted from below: for these people the stars are lowest, on the smallest circle, and the Moon is highest, on the greatest.}
\NtHead{s59}{Verse 16}{The rulers of the hours and of the days}
\Nt{362}{eK16.2}{every fourth of them is the ruler of a day}{The count includes the one you start from: Saturn, Jupiter, Mars, Sun. After Saturn’s day comes the Sun’s day, then the Moon’s, then that of Mars. This is the order of our week from Saturday on.}
\Nt{363}{eK16.3-5}{move equally fast}{In yojanas every planet covers the same distance each day. The nearer ones have smaller circles, finish them sooner, and so look faster.}
\Nt{364}{eK16.3-5}{the time it takes half of the sign on the ascendant to rise}{The 12 signs all rise in the course of a day and night, so there are 24 half signs and 24 hours. The word \emph{horā}, Greek \emph{hōra}, means both the half sign and the hour. Hours reckoned in this way are not all of the same length.}
\Nt{365}{eK16.3-5}{Sphujidhvaja Yavaneśvara}{The author of the \emph{Yavanajātaka}, a Sanskrit work in verse on Greek astrology. Yavana was the name for the Greeks.}
\Nt{366}{eK16.13-14}{the fourth in the order of speed is the ruler of that next day}{A day has 24 hours, that is, 3 rounds of 7 rulers and 3 hours over. So the first hour of the next day belongs to the fourth ruler, counting the ruler of today as the first.}
\Nt{367}{eK16.25}{All this was darkness}{\emph{Laws of Manu} 1.5, from the account of how the world came forth.}
\NtHead{s60}{Verse 17}{Orbit and eccentric circle}
\Nt{368}{eK17.22-25}{Jupiter’s hypotenuse for the slow apogee equals the Radius}{The hypotenuse equals the Radius where the Sine of the part beyond 3 signs is half the distance between the two centers. With Jupiter’s circles for the even quadrants, 8 and 15 in 80, this gives 2°52′ and 5°23′. He has 2°50′ and 5°20′, in round numbers.}
\Nt{369}{eK17.35}{At 4, 6, and 8 in turn}{That is, when the difference is 4, 6, and 8 signs, or 120, 180, and 240 degrees.}
\Nt{370}{eK17.43}{The planets depend on the Sun}{For Mars, Jupiter, and Saturn the fast apogee is the mean Sun itself. That is why their retrograde motion can be read off from it.}
\Nt{371}{eK17.47-50}{Through what is untrue one comes to what is true}{The grammarian Bhartṛhari says the same in the second book of his \emph{Vākyapadīya}: one takes one’s stand on an untrue path and from there reaches the true (2.238), and there need be no fixed rule for the means (2.38).}
\Nt{372}{eK17.47-50}{practice puncturing}{The physician Suśruta has his pupils practice opening veins on dead animals and on the stalks of water lilies.}
\Nt{373}{eK17.60}{the source of the 12 limbs}{The 12 limbs are the 12 signs. Astrologers share them out over a body, from Aries at the head to Pisces at the feet.}
\Nt{374}{eK17.62-64}{With the rule “\emph{pathaḥ ṣkan},”}{Pāṇini 5.1.75 and 5.1.76. In his grammar a word of one rule stays in force in the rules that follow.}
\NtHead{s62}{Verse 19}{The circle of high and low}
\Nt{375}{eK19.6}{the rule beginning “Four more than 100, times 8”}{Verse 10 of the chapter on mathematics: a circle with diameter 20,000 has a circumference of 62,832.}
\Nt{376}{eK19.14}{“the distance between the Earth and a star-planet.”}{Verse 25 of this chapter.}
\NtHead{s63}{Verse 20}{Forward and backward}
\Nt{377}{eK20.3-4}{its own fast apogee}{He joins “fast” with the apogee and not with the planet. By the words alone the verse could also mean a planet that is faster than its apogee, but only his way of taking it fits the calculation that follows.}
\Nt{378}{eK20.10-12}{divide by 18,000}{18,000 is 225 times 80. The “Sine at the end of the slow anomaly” is here the difference between two neighboring Sines of the table, which stand 225 minutes apart. Multiplied by the daily motion and divided by 225 it gives the change of the Sine in one day. The circumference divided by 80 turns this into the change of the result.}
\Nt{379}{eK20.17-19}{Multiply the Sine at the end of the slow anomaly, taken in order or in reverse order, by the circumference at the time}{Here too the daily motion has to be a multiplier, as in the first operation. He leaves it unsaid, and again in the fourth operation, where it is the remainder just found.}
\NtHead{s64}{Verse 21}{Which way the circles go}
\Nt{380}{eK21.15}{There are three ways wealth can go.}{A well-known saying in verse. It stands among the verses that go under the name of Bhartṛhari, in his hundred on wise conduct, and in the \emph{Pañcatantra}.}
\Nt{381}{eK21.17-20}{“It is from the explanation that we learn which sense is meant.}{A principle of the grammarians, quoted from Patañjali’s \emph{Mahābhāṣya}.}
\Nt{382}{eK21.24-28}{“On a great circle the signs are great, and so are the degrees and the minutes.”}{From verse 14 of this chapter.}
\Nt{383}{eK21.37-39}{That is the hypotenuse.}{In today’s notation, with the anomaly $\kappa$, the Radius $R$, and the distance $e$ between the two centers: the hypotenuse is $H = \sqrt{(R\cos\kappa + e)^2 + (R\sin\kappa)^2}$. The sign of $\cos\kappa$ takes care of adding and subtracting in the four quadrants.}
\Nt{384}{eK21.40-44}{what does this hypotenuse of the eccentric circle give?}{Each round replaces the distance $e$ by $e \times H/R$, with the last hypotenuse $H$, and works out $H$ afresh.}
\Nt{385}{eK21.70-73}{my account of the operations}{His \emph{Karmanibandha}, the work now called the \emph{Mahābhāskarīya}. The verses are from its fourth chapter (4.45 to 4.51), on the true places of the planets.}
\NtHead{s65}{Verse 22}{What is added and what is subtracted}
\Nt{386}{eK22.17-20}{80 is the divisor}{Āryabhaṭa gives the circumferences in units of 4\,\Fr{1}{2} degrees, and 360 degrees are 80 such units. So the result is the Sine times the number given, divided by 80.}
\Nt{387}{eK22.50-54}{multiply the Sine taken in order by the difference between the circumferences and divide by the Radius}{So the circumference does not jump at the end of the quadrant. For Venus it goes smoothly from 4 at the beginning of the first quadrant to 2 at its end, and is 4 − 2 × Sine/Radius in between.}
\Nt{388}{eK22.63-66}{you have the very result we found before}{Repeating makes the distance between the centers larger in the ratio of the hypotenuse to the Radius. Multiplying by the Radius and dividing by the hypotenuse takes this away again.}
\Nt{389}{eK22.99-102}{“A thing altered in one part counts as the same thing.”}{A principle of the grammarians. The \emph{Mahābhāṣya} explains it by a dog that has lost an ear or its tail: it is still a dog, not a horse or a donkey. Devadatta is the name for anybody at all, like our John Doe.}
\Nt{390}{eK22.107-108}{“By the slow apogee they are to be known as true mean planets.”}{From the next verse of Āryabhaṭa, verse 23 of this chapter. The words “And by the fast apogee as true planets,” quoted further on, follow there.}
\Nt{391}{eK22.116-119}{Draw the mother and father lines.}{The two diameters at right angles to each other, one from east to west and one from north to south.}
\NtHead{s66}{Verse 23}{Mars, Jupiter, and Saturn made true}
\Nt{392}{eK23.10-11}{Nobody says there “your own mother” or “your own father.”}{The example comes from the \emph{Mahābhāṣya}, Patañjali’s great commentary on Pāṇini’s grammar (on 1.1.9 and 1.1.71). There too it shows that a word like “mother” already tells whose mother is meant.}
\Nt{393}{eK23.28-31}{They are true because the true already lies in them}{He explains both halves of the word, \emph{sphuṭa}, true, and \emph{madhya}, mean. So all the manuscripts; the edition of 1976 changes the sentence.}
\NtHead{s68}{Verse 25}{The distance between the Earth and a planet}
\Nt{394}{eK25.2}{divided by half the diameter}{In today’s notation: the distance is $H_1H_2/R$, where $H_1$ is the hypotenuse for the slow apogee, $H_2$ the one for the fast apogee, and $R$ the Radius, all in minutes.}
\Nt{395}{eK25.16-18}{One covers the other, their rays press against one another}{These are names from the doctrine of the “battle of planets.” Varāhamihira lists four kinds of meeting: one planet covers the other (\emph{bheda}), they graze (\emph{ullekha}), their rays press against one another (\emph{aṃśumardana}), or one passes to the side (\emph{apasavya}).}
\Nt{396}{eK25.35-37}{the numbers beginning with \emph{ṅa}}{In Āryabhaṭa’s way of writing numbers with letters, \emph{ṅa} is 5, \emph{ña} 10, \emph{ṇa} 15, \emph{na} 20 and \emph{ma} 25. The line quoted is from his first chapter.}
\Nt{397}{eK25.48-49}{Multiply the daily motions of the Sun and the others by the Sun’s base result and divide by 21,600.}{This is one part of what is now called the equation of time. The mean places are reckoned for the rising of the mean Sun. The true Sun rises a little earlier or later, and in that time every planet has moved on a little.}
\Nt{398}{eK25.50-52}{the Sun that sits on the peak of Sunrise}{In Sanskrit poetry the Sun comes up over a mountain in the east called Udaya, “Sunrise.”}
\Nt{399}{eK25.79-80}{Divide the minutes between the Sun and Moon by 720.}{720 minutes are 12 degrees. A lunar day is the time in which the Moon gains 12 degrees on the Sun, a 30th of the circle.}
\Nt{400}{eK25.87}{“by the difference of their motions in reverse order.”}{Verse 31 of the second chapter, on the time when two bodies meet.}
\NtHead{s69}{Verse 1}{The ecliptic}
\Nt{401}{eL01.5-6}{start with something unreal and so get at what is real}{The grammarian Bhartṛhari says the same in his \emph{Vākyapadīya} (2.238): the learner stands on an unreal path and from there reaches for the real.}
\Nt{402}{eL01.5-6}{practicing on the stalks of water lilies}{The medical work of Suśruta gives this exercise (Sūtrasthāna 9): students learn to open a vein on the veins of dead animals and on the stalks of water lilies.}
\Nt{403}{eL01.9-12}{śrīparṇī}{Śrīparṇī is the tree \emph{Gmelina arborea}. Its wood is light and keeps its shape.}
\NtHead{s70}{Verse 2}{What moves on the ecliptic}
\Nt{404}{eL02.10-13}{its node goes around on the ecliptic half a circle away from the Sun}{This holds only at an eclipse of the Moon. The Moon’s node has a motion of its own and goes once around the ecliptic, backward, in about 18.6 years.}
\Nt{405}{eL02.14}{“The first nodes have gone 20, 60, 40, 80, and 100 degrees,”}{From Āryabhaṭa’s first chapter. The numbers belong, in this order, to Mercury, Venus, Mars, Jupiter, and Saturn.}
\NtHead{s71}{Verse 3}{The latitudes of the Moon and the planets}
\Nt{406}{eL03.3-8}{The genitive has 101 meanings.}{A saying from the \emph{Mahābhāṣya}, on Pāṇini’s rule 1.1.49 about the genitive.}
\Nt{407}{eL03.17}{You get the Sine of the degrees of declination.}{In today’s notation: $\sin\delta = \sin\lambda \cdot \sin 24^\circ$, where $\lambda$ is the longitude of the Moon and $\delta$ the declination.}
\Nt{408}{eL03.18-19}{You get the Sine of the latitude you want.}{In today’s notation: $\sin\beta = \sin(\lambda - \Omega) \cdot \sin 4\tfrac12^\circ$, where $\Omega$ is the longitude of the node and $\beta$ the latitude.}
\NtHead{s72}{Verse 4}{When a planet can be seen}
\Nt{409}{eL04.36-39}{“The reading comes out the same when you run the words together.}{In Sanskrit an \emph{a} at the beginning of a word drops out after \emph{o}. So \emph{sthito dṛśyaḥ}, “standing \ldots{} visible,” and \emph{sthito ’dṛśyaḥ}, “standing \ldots{} invisible,” sound exactly the same.}
\NtHead{s73}{Verse 5}{Light and shadow on the globes}
\Nt{410}{eL05.40-42}{clear away the darkness inside a house}{Varāhamihira, in the sixth century, has the same picture in nearly the same words: the Sun’s rays, thrown back by the watery Moon, drive off the darkness of the night as rays falling on a mirror drive it from the inside of a house.}
\Nt{411}{eL05.45-48}{You get the measure of the bright part at that moment.}{In today’s notation the bright part is $\tfrac{d}{2}(1 - \cos\varepsilon)$ wide, where $d$ is the diameter of the Moon’s disk and $\varepsilon$ the distance of the Moon from the Sun in degrees.}
\Nt{412}{eL05.84-86}{the time you first found for the daylight left}{What he says here and in the next two passages is right for the time that has gone by since sunrise. For the daylight left the signs have to be exchanged: when the Moon rises earlier, more of the day is left.}
\Nt{413}{eL05.95-96}{the rising of the Moon, before sunrise}{In the dark half of the month the Moon rises during the night. The daylight has been taken off, so this time is counted from sunset.}
\Nt{414}{eL05.143-145}{hare-marked Moon}{In India people see a hare in the dark spots on the Moon.}
\Nt{415}{eL05.157-158}{Nirukta}{The \emph{Nirukta} is Yāska’s old work explaining difficult words of the Veda.}
\Nt{416}{eL05.159}{One ray of his shines toward the Moon.}{These words and the next sentences come from Yāska’s \emph{Nirukta} (2.6), the old book on the words of the Veda.}
\Nt{417}{eL05.162}{Suṣumṇa, a ray of the Sun, is the Moon, the gandharva.}{Vājasaneyi Saṃhitā 18.40, quoted by Yāska in the same passage. The gandharvas are beings of the air.}
\Nt{418}{eL05.169-172}{the Ratnaparīkṣā}{“The Examination of Jewels,” a work on how to judge precious stones. There were several with this name.}
\Nt{419}{eL05.180}{because of its own shade and the nearness of the Sun}{Half a verse from the \emph{Abhidharmakośa} of the Buddhist Vasubandhu (3.62). The word \emph{chāyā} means both shade and glow. Vasubandhu means the Moon’s own shadow; the commentary takes the word as its glow.}
\NtHead{s74}{Verse 6}{The globe of the Earth}
\Nt{420}{eL06.12-14}{where Vivasvat rises}{Vivasvat is a name of the Sun, and so is Āditya.}
\Nt{421}{eL06.22-25}{held up by Śeṣa}{Śeṣa is the great serpent who, in the Purāṇas, carries the Earth on his head.}
\NtHead{s75}{Verse 7}{Living things all around}
\Nt{422}{eL07.2}{the head of a kadamba flower}{The kadamba is a tree of India whose small flowers sit close together all around a ball, a few centimeters across.}
\NtHead{s77}{Verse 9}{The boat}
\Nt{423}{eL09.2}{Somebody in a boat that goes forward}{In his first chapter Āryabhaṭa counts 1,582,237,500 eastward turns of the Earth in a cycle of 4,320,000 years. That makes one turn in 23 hours, 56 minutes, and 4.1 seconds. Two readings of the verse follow: first the Earth turns, then the stars.}
\NtHead{s79}{Verse 11}{Meru}
\Nt{424}{eL11.3-6}{The ending \emph{mātran} is used for a measure.}{Pāṇini 5.2.37 teaches this ending. In his grammar it is called \emph{mātrac}.}
\Nt{425}{eL11.11-12}{They give no reason for that.}{At three places in this passage the edition of 1976 has sentences of its editor. They are left out here and marked by dots. The argument is whole without them: on an Earth with a diameter of 1,050 yojanas there is no room for a mountain of 100,000.}
\NtHead{s80}{Verse 12}{The two poles}
\Nt{426}{eL12.7}{Wherever the iron rod goes through the Earth}{The rod is the axis of the armillary sphere. Meru is the north pole of the Earth, the Mare’s Mouth the south pole.}
\NtHead{s81}{Verse 13}{Sunrise in four cities}
\Nt{427}{eL13.2}{it sets at Siddhapura}{The four cities lie on the equator, each 90 degrees from the next. They are points of the theory, not places people had measured. Laṅkā here is where the meridian of Ujjayinī meets the equator, not today’s Sri Lanka; the name Romaka comes from Rome.}
\NtHead{s82}{Verse 14}{Laṅkā and Ujjayinī}
\Nt{428}{eL14.3-5}{a sixteenth of the Earth’s circumference}{This puts Ujjayinī at a latitude of 22\,\Fr{1}{2} degrees. Today’s Ujjain lies at about 23 degrees 11 minutes.}
\Nt{429}{eL14.10-11}{places like Vātsyagulma and Cakorapura}{Vātsyagulma is today’s Washim in Maharashtra. Of the places farther north, Daśapura is Mandsaur and Sthāneśvara is Thanesar, north of Delhi.}
\Nt{430}{eL14.15-18}{That is the hypotenuse.}{He treats this piece of the Earth’s surface as flat, so that the three distances form a right triangle.}
\Nt{431}{eL14.19-20}{with a colatitude equal to the Radius}{Some words are lost here. They were a rule of three for the circle of latitude on which one stands, the “true circumference”: as the Radius is to the Sine of the colatitude, so is the circumference of the Earth to it. The \emph{Sūryasiddhānta} has this rule too (1.60). In today’s terms it is the Earth’s circumference times the cosine of the latitude.}
\NtHead{s83}{Verse 15}{How much of the sky is seen}
\Nt{432}{eL15.13-16}{The Vidyādharas}{Beings with magic powers who fly through the air.}
\Nt{433}{eL15.17-18}{The day is always shorter by twice what you get}{With Āryabhaṭa’s orbit of the Sun, about 2,887,667 yojanas, this makes only about half a minute.}
\NtHead{s84}{Verse 16}{The sky at the poles}
\Nt{434}{eL16.3-4}{where it sets is west}{For those on Meru and at the Mare’s Mouth this gives no direction, since the Sun goes around them along the horizon. More on the directions stands under verse 20.}
\NtHead{s85}{Verse 17}{Day and night at the poles and on the Moon}
\Nt{435}{eL17.5-7}{At new moon the Sun is overhead for the ancestors.}{They live on the side of the Moon that is turned away from us. At new moon the Sun stands beyond the Moon and shines straight down on that side.}
\NtHead{s86}{Verse 18}{The circles of the observer}
\Nt{436}{eL18.2}{One circle runs east and west, down and up}{This is the prime vertical, which passes through the east point, the zenith, and the west point. The second circle is the meridian.}
\Nt{437}{eL18.10-11}{Some call it \emph{harija}.}{The word comes from the Greek \emph{horízōn}, our “horizon.”}
\NtHead{s87}{Verse 19}{The six o’clock circle}
\Nt{438}{eL19.11-15}{the ascensional difference}{His word is \emph{caradala}, “half of \emph{cara}.” It is the time between sunrise and the moment when the Sun crosses the six o’clock circle.}
\Nt{439}{eL19.32-34}{The latitude is 66 degrees.}{With his 24 degrees for the greatest declination of the Sun this is the Arctic Circle, 90 less 24. There the Sun does not set on the longest day.}
\NtHead{s88}{Verse 20}{Where the observer stands}
\Nt{440}{eL20.15-19}{from Citrā and Svāti}{Citrā is the star Spica, Svāti the star Arcturus.}
\NtHead{s89}{Verse 21}{The circles through the zenith}
\Nt{441}{eL21.9-12}{In the morning subtract the ghaṭikās of new or full moon from half the day.}{In the morning the Sun has not yet reached the meridian. The point of the ecliptic that stands there is behind the Sun in longitude, so everything is subtracted from the Sun’s place.}
\Nt{442}{eL21.17-18}{takes three signs off it}{The ascendant less three signs is the highest point of the ecliptic. In general it is not the point on the meridian, only near it; that is why he calls the calculation rough.}
\NtHead{s90}{Verse 22}{A sphere that turns by itself}
\Nt{443}{eL22.3-7}{śrīparṇī and the like}{A tree with light wood, Gmelina arborea.}
\Nt{444}{eL22.17-19}{the gourd sinks under its own weight with the water}{The gourd floats on the water in the vessel and hangs on the other end of the string. It is made heavier with mercury, and that is why the verse speaks of mercury.}
\NtHead{s91}{Verse 23}{The half shell of the sphere}
\Nt{445}{eL23.3-6}{Divide each sign again into eight parts.}{This gives 24 parts in a quarter of the circle, each 3 degrees 45 minutes, the steps of Āryabhaṭa’s table of Sines.}
\NtHead{s93}{Verse 25}{The rising of the signs at Laṅkā}
\Nt{446}{eL25.2}{the eastward Sines of the risings at Laṅkā}{In today’s terms: $\sin\alpha = \sin\lambda \cdot \cos\varepsilon / \cos\delta$. Here $\lambda$ is the longitude, $\delta$ the declination there, $\varepsilon$ the greatest declination, 24 degrees, and $\alpha$ the arc of the equator that rises with $\lambda$.}
\Nt{447}{eL25.8-11}{The arc for Aries itself gives the rising time of Aries at Laṅkā in breaths.}{Calculated today with 24 degrees, the rising times are about 1,669 breaths for Aries, 1,794 for Taurus, and 1,938 for Gemini. Before rounding they add up to 5,400 breaths, a quarter of a day.}
\NtHead{s94}{Verse 26}{The Earth Sine}
\Nt{448}{eL26.2}{Multiply the Sine of the latitude by the declination you want}{In today’s terms the Earth Sine is $R \sin\varphi \sin\delta / \cos\varphi$, with latitude $\varphi$ and declination $\delta$.}
\NtHead{s96}{Verse 28}{The height of the Sun from the time of day}
\Nt{449}{eL28.7-9}{divide by half the diameter, the Radius}{In today’s terms, with latitude $\varphi$, declination $\delta$, altitude $h$, time since sunrise $t$, and ascensional difference $c$: $\sin h = \cos\varphi \cos\delta\,(\sin(t - c) + \sin c)$, when the Sun is in the north. The time is counted as an angle, 6 degrees for each ghaṭikā. In the south the sign of $c$ changes.}
\Nt{450}{eL28.18-19}{That gives the great gnomon.}{The great gnomon is the Sine of the Sun’s altitude in a circle of radius 3,438. The gnomon at the start of the rule is the real one, a rod of 12 fingerbreadths, whose shadow is measured.}
\NtHead{s98}{Verse 30}{Where the Sun rises and sets}
\Nt{451}{eL30.3-5}{the Sine of 24 degrees, 1,397}{The value comes from Āryabhaṭa’s own table: 1,315 for 22\,\Fr{1}{2} degrees and 1,520 for 26\,\Fr{1}{4} degrees, with an even share of the difference for the last 1\,\Fr{1}{2} degrees. Exactly it would be 1,398.4.}
\NtHead{s99}{Verse 31}{The Sun due east or due west}
\Nt{452}{eL31.3-6}{By “it” he means the Sine of the declination.}{Taken with the verse before, “it” is the Sine of the Sun’s amplitude, and that is what has to be multiplied. For the condition the commentary puts the declination in its place, and rightly: the Sun crosses the prime vertical above the horizon only when its northern declination is smaller than the latitude of the place.}
\Nt{453}{eL31.13-14}{With two fish draw a circle through all three points.}{A fish is the figure of two equal arcs that cut each other. The line through its mouth and tail stands at right angles to the line joining two points and halves it. Two such lines cross at the center of the circle through three points. Seen from straight above, the Sun’s path is really part of an ellipse, so the circle is an approximation.}
\NtHead{s101}{Verse 33}{The ecliptic zenith distance}
\Nt{454}{eL33.3-5}{the middle Sine and the rising Sine}{The middle Sine is the Sine of the zenith distance of the point where the ecliptic crosses the meridian. The rising Sine is the Sine of the amplitude of the point of the ecliptic that is rising. With $M$ and $U$ for the two and $R$ for the Radius, the rule is $\sqrt{M^2 - (MU/R)^2}$.}
\NtHead{s102}{Verse 34}{The zenith distance in longitude, and the shift of sight}
\Nt{455}{eL34.19-22}{the shift in longitude equals the radius of the Earth}{This shift is the parallax in longitude, which he calls \emph{lambana} a little further on. The shift across the ecliptic is the parallax in latitude, \emph{nati}.}
\Nt{456}{eL34.25-27}{The results are minutes.}{So the parallax in longitude is 525 × (Sine of the zenith distance in longitude) / (true distance in yojanas), in minutes of arc. The parallax in latitude is found in the same way from the ecliptic zenith distance.}
\Nt{457}{eL34.32-34}{multiply by 4\,\Fr{1}{2} and divide by the Radius}{The greatest latitude of the Moon is 4\,\Fr{1}{2} degrees, so the result is in degrees.}
\NtHead{s103}{Verse 35}{The correction for the latitude of the place}
\Nt{458}{eL35.3-6}{The result is in minutes.}{In today’s terms the correction is the latitude times $\tan\varphi$, where $\varphi$ is the latitude of the place. A planet north of the ecliptic comes up earlier than the point of the ecliptic it belongs to, and goes down later.}
\NtHead{s107}{Verse 39}{How long the shadow of the Earth is}
\Nt{459}{eL39.3-4}{That gives the length of the shadow of the globe of the Earth, 143,620}{The shadow is a cone. By similar triangles its length is to the Earth’s diameter as the distance of the Sun is to the difference of the two diameters: 459,585 × 1,050 / 3,360.}
\NtHead{s109}{Verse 41}{Half the duration}
\Nt{460}{eL41.9-11}{You get half the duration in ghaṭikās.}{With $d$ for the diameter of the disk that is covered, $D$ for that of the one that covers, and $\beta$ for the latitude, half the duration in minutes of arc is $\sqrt{\left(\frac{d+D}{2}\right)^2 - \beta^2}$. Half the totality has $(D-d)/2$ in place of $(d+D)/2$.}
\NtHead{s110}{Verse 42}{Half the totality}
\Nt{461}{eL42.11-12}{draw an east-west line through it}{The manuscript breaks off here in the middle of a word and goes on in the explanation of the next verse. The editor of 1976 filled the gap with words of his own. What stands here in their place was written by Sūryadeva Yajvan, who was born in 1191, on the same two verses.}
\NtHead{s112}{Verse 44}{The bite at a given moment}
\Nt{462}{eL44.2}{add the square of the latitude and take the root}{The first quantity has to be squared too, as the commentary says below. The bite is half the sum of the diameters less $\sqrt{m^2 + \beta^2}$. Here $\beta$ is the latitude, and $m$ is the time still missing to the middle of the eclipse, turned into minutes of arc.}
\NtHead{s113}{Verse 45}{The deflection}
\Nt{463}{eL45.8-10}{Take their Versed Sine.}{The deflection should be found with the Sine and not with the Versed Sine. Bhāskara II argued this at length in the twelfth century. The two agree at the horizon and at the meridian, and differ in between.}
\Nt{464}{eL45.33-36}{Divide the Radius by any divisor you like.}{This sets the scale. A radius of 3,438 minutes is too large to draw, so it is brought down to a handy length.}
\Nt{465}{eL45.52-54}{a southward one to the east}{The line that comes out runs through the center at right angles to the path of the Sun. It is the same for an eclipse of the Sun and for one of the Moon; to which side the latitude is laid off on it, the next sentences say. The edition of 1976 adds here that for an eclipse of the Sun the reverse is to be done. That is a sentence of its editor, and the drawing does not need it.}
\NtHead{s116}{Verse 48}{How the planets were established}
\Nt{466}{eL48.15-19}{365 days, 15 ghaṭikās, 31 vighaṭikās, and \Fr{3}{2} of a breath}{A day has 60 ghaṭikās, a ghaṭikā 60 vighaṭikās, a vighaṭikā 6 breaths. The year is therefore 365.25868 days. Today’s value for the return of the Sun to the same star is 365.25636 days, between three and four minutes less.}
\Nt{467}{eL48.27-29}{Brought to one kind}{The fraction counts sixtieths of a moonrise: 11,532,492/216,000 is 53.39, and the whole number is 352 and 53.39 sixtieths, about 352.89.}
\Nt{468}{eL48.44-45}{Divide the 1,577,917,500 civil days by these numbers.}{These are the days from sunrise to sunrise in a cycle of 4,320,000 years: the 1,582,237,500 turns of the Earth less the 4,320,000 revolutions of the Sun.}
\Nt{469}{eL48.46-49}{the degrees of the whole circle}{The size of an epicycle is given by its circumference, measured in degrees of which the orbit has 360.}
\Nt{470}{eL48.53-56}{as explained in the Three Questions}{The Three Questions are those of direction, place, and time. The name stands for the part of astronomy that deals with the shadow, the latitude, and the ascendant.}
\Nt{471}{eL48.66-68}{divide by 270}{270 minutes are 4\,\Fr{1}{2} degrees, the greatest latitude of the Moon. This is the rule for the latitude turned around.}

\Ptitle{words}{Glossary}{AFTER THE TEXT}{Glossary}{}{शब्दसङ्ग्रहः}
\Full{The words that carry his explanations, with the English of this book. What stands in quotation marks he says himself. The words of Brahmagupta, Nīlakaṇṭha, and others can be compared in our dictionary at \url{https://github.com/KokunoYumeto/modern-latex-manuscripts/tree/main/glossaries}.}
\GGroup{How he explains}
\GRow{\SA{उद्देशक}}{uddeśaka}{example}{Mostly a verse with numbers. “I will show you how they work, in order, in the examples themselves” (\PgR{eG19.15-18}). Literally a pointing out: it shows a use of the rule that the verse leaves unsaid.}
\GRow{\SA{न्यास, स्थापना}}{nyāsa, sthāpanā}{setting out}{The numbers and the figure as they stood on the board. \emph{Nyāsa} is putting down, \emph{sthāpanā} putting in place.}
\GRow{\SA{करण}}{karaṇa}{working}{The calculation, step by step. Elsewhere the word also means doing, a handbook, and half of a lunar day.}
\GRow{\SA{प्रत्ययकरण}}{pratyayakaraṇa}{check}{The same result found in a second way (\PgR{eG09.34-35}). It is not a proof. Literally making one sure.}
\GRow{\SA{उपपत्ति}}{upapatti}{proof, reason why it is so}{“There is no proof at all that for a diameter of 1 the circumference is the root of 10” (\PgR{eG10.26-28}). He sets it against what is only handed down, \emph{āgama}.}
\GRow{\SA{आगम}}{āgama}{what has been handed down}{The teaching that is passed on, against what is proved (\PgR{eG10.26-28}).}
\GRow{\SA{लक्षण}}{lakṣaṇa}{rule}{Literally a mark: the rule marks out a whole class of cases, the example shows one.}
\GRow{\SA{न्याय}}{nyāya}{principle}{}
\GRow{\SA{परिभाषा}}{paribhāṣā}{convention}{What everybody knows and no rule has to teach, such as weights and prices (\PgR{eG26.11-13}).}
\GRow{\SA{सम्प्रदायाविच्छेद}}{sampradāyāviccheda}{the teaching has come down without a break}{On this he rests what stands in no verse (\PgR{eG32.15-18}).}
\GRow{\SA{आचार्य}}{ācārya}{the master; teacher}{The master is Āryabhaṭa; Prabhākara and others are teachers.}
\GRow{\SA{ननु; नैष दोषः}}{nanu; naiṣa doṣaḥ}{But surely \ldots{}; There is nothing wrong with that.}{An objection, and the beginning of the answer.}
\GGroup{Numbers}
\GRow{\SA{गणित}}{gaṇita}{mathematics; area, volume, sum}{“Of two kinds”: increase and decrease (\PgR{eG01.3-7}); the mathematics of quantities and that of figures (\PgR{eG01.33-35}). Also what a calculation gives.}
\GRow{\SA{स्थान}}{sthāna}{place}{From place to place a number is ten times as much (\PgR{eG02.2}).}
\GRow{\SA{शून्य, ख}}{śūnya, kha}{zero; empty place}{Drawn as a ring. \emph{Kha} is the sky, what is empty.}
\GRow{\SA{वर्ग, कृति}}{varga, kṛti}{square}{Words for a square: \PgR{eG03.3-7}.}
\GRow{\SA{घन}}{ghana}{cube; solid}{One word for a solid body, for its volume, and for the third power.}
\GRow{\SA{मूल}}{mūla}{root; capital}{}
\GRow{\SA{करणी}}{karaṇī}{\emph{karaṇī}; with a number: the root of}{A number that is named by its square: the \emph{karaṇī} 144 is 12 long. “Because it makes, \emph{karoti}, the hypotenuse and the sides equal” (\PgR{eG01.32}). An English surd is a root that does not come out; his word does not ask whether it does. It is first of all a way of working with figures (Keller 2000, pp. 204–212).}
\GRow{\SA{व्यवहार}}{vyavahāra}{kind of practical calculation}{There are eight (\PgR{eA01.100-102}); the later books keep their names and their order.}
\GRow{\SA{बीज}}{bīja}{seed}{The kernel from which other rules grow; the four seeds are four kinds of equation (\PgR{eA01.111-114}).}
\GRow{\SA{ऋण; धन}}{ṛṇa; dhana}{debt; credit}{They say whether a number is to be taken away or added (\PgR{eG30.40}).}
\GRow{\SA{भूतसङ्ख्या}}{bhūtasaṅkhyā}{words that stand for numbers}{Things that come in fixed counts: arrows 5, mountains 7, oceans 4; the units come first (\PgR{eA03.33-36}).}
\GRow{\SA{अंश; छेद}}{aṃśa; cheda}{numerator; denominator}{The numerator stands above the denominator, the whole number above both. \emph{Cheda} is a cut; in the grinding it is also a divisor.}
\GRow{\SA{सवर्ण}}{savarṇa}{of one kind}{Fractions with one denominator (\PgR{eG26.137}).}
\GRow{\SA{गुणकार; भागहार}}{guṇakāra; bhāgahāra}{multiplier; divisor}{}
\GRow{\SA{क्षेप}}{kṣepa}{what is added}{}
\GRow{\SA{विपरीतकर्मन्}}{viparītakarman}{working backward}{\PgR{eG28.2}}
\GRow{\SA{सूक्ष्म; व्यावहारिक; आसन्न}}{sūkṣma; vyāvahārika; āsanna}{exact; practical; close}{He weighs these three words where he speaks of the circle (\PgR{eG10.3-8}).}
\GRow{\SA{निरवशेष}}{niravaśeṣa}{with nothing left over}{Āryabhaṭa’s word for the volume of the sphere (\PgR{eG07.34-36}).}
\GGroup{Figures}
\GRow{\SA{क्षेत्र}}{kṣetra}{figure; space}{Literally a field.}
\GRow{\SA{भुजा, बाहु, पार्श्व}}{bhujā, bāhu, pārśva}{side; base}{“All words for a side” (\PgR{eG06.3-7}). In the right triangle \emph{bhujā} is the base. \emph{Bhujā} and \emph{bāhu} are the arm, \emph{pārśva} the flank.}
\GRow{\SA{कोटि}}{koṭi}{upright}{The other short side of the right triangle. It may lie flat: with the lamp and the two gnomons it runs along the ground (\PgR{eG16.8-11}).}
\GRow{\SA{कर्ण}}{karṇa}{hypotenuse; diagonal; slanting line}{Literally the ear.}
\GRow{\SA{पृष्ठ}}{pṛṣṭha}{arc}{The back of a figure in the form of a bow (\PgR{eG10.52}).}
\GRow{\SA{ऊर्ध्वभुजा}}{ūrdhvabhujā}{the upright that rises from it}{The height of a solid, thought of as one more side (\PgR{eG06.71-74}).}
\GRow{\SA{समदलकोटी, अवलम्बक}}{samadalakoṭī, avalambaka}{perpendicular}{\PgR{eG06.3-7} Āryabhaṭa’s word means upright with equal halves; Bhāskara makes it any perpendicular, so that the rule holds for every triangle (\PgR{eG06.12-14}). \emph{Avalambaka} is also the plumb line.}
\GRow{\SA{आबाधा}}{ābādhā}{segment}{One of the two parts into which the perpendicular divides the ground.}
\GRow{\SA{भू; मुख}}{bhū; mukha}{ground; face}{The two parallel sides of a four-sided figure, below and above.}
\GRow{\SA{समचतुरश्र; आयतचतुरश्र}}{samacaturaśra; āyatacaturaśra}{figure with four equal sides; rectangle}{On the question whether every figure with four equal sides is a square: \PgR{eG03.12-13}. The rectangle is literally the drawn-out figure with four sides.}
\GRow{\SA{समत्र्यश्र; द्विसमत्र्यश्र; विषमत्र्यश्र}}{samatryaśra; dvisamatryaśra; viṣamatryaśra}{triangle with all sides equal; with two sides equal; with unequal sides}{\PgR{eG06.3-7}}
\GRow{\SA{परिधि, परिणाह}}{paridhi, pariṇāha}{circumference}{Of the planets also: the small circle.}
\GRow{\SA{विष्कम्भ, व्यास}}{viṣkambha, vyāsa}{diameter}{}
\GRow{\SA{विष्कम्भार्ध, व्यासार्ध}}{viṣkambhārdha, vyāsārdha}{half the diameter, radius; Radius}{With a capital: the 3,438 minutes that the radius measures in a circle of 21,600.}
\GRow{\SA{ज्या; ज्यार्ध, अर्धज्या}}{jyā; jyārdha, ardhajyā}{chord; Sine}{The Sine is a length, half the chord of twice the arc. He says \emph{jyā} for both. He often says \emph{jyā}, string, for the half as well: the word is on its way to be the name of the Sine.}
\GRow{\SA{उत्क्रमज्या; शर}}{utkramajyā; śara}{Versed Sine, reversed Sine; arrow}{The distance from the middle of the chord to the arc.}
\GRow{\SA{काष्ठ, चाप}}{kāṣṭha, cāpa}{arc}{Also one of the equal small arcs into which he divides the quadrant (\PgR{eG11.49-51}).}
\GRow{\SA{समचाप}}{samacāpa}{even arcs}{An even number of small arcs (\PgR{eG11.14-16}).}
\GRow{\SA{धनुःक्षेत्र}}{dhanuḥkṣetra}{bow-shaped figure}{\PgR{eG10.42}}
\GRow{\SA{सम्पातशर}}{sampātaśara}{arrows of the crossing}{The arrows of the two bows where two circles overlap (\PgR{eG18.2}).}
\GRow{\SA{छेद्यक}}{chedyaka}{drawing}{The construction from which the Sines are read (\PgR{eG11.29-30}). Literally what is to be cut: in the drawing the Sines are cut off (\PgR{eG12.3-5}).}
\GRow{\SA{कर्कटक}}{karkaṭaka}{compasses}{“Crab” (\PgR{eG13.3-5}).}
\GRow{\SA{शङ्कु; छाया}}{śaṅku; chāyā}{gnomon; shadow}{Of the Sun in the sky: the Sine of its altitude; the Sine of its distance from the zenith (\PgR{eG14.44-46}).}
\GGroup{Series, the rule of three, the grinding}
\GRow{\SA{श्रेढी}}{śreḍhī}{series}{It “builds up from a first term by a common difference” (\PgR{eA01.103-107}).}
\GRow{\SA{आदि, मुख}}{ādi, mukha}{first term}{}
\GRow{\SA{उत्तर}}{uttara}{common difference}{}
\GRow{\SA{गच्छ, पद}}{gaccha, pada}{number of terms}{\PgR{eG29.3-7}}
\GRow{\SA{मध्यधन; अन्त्यधन}}{madhyadhana; antyadhana}{middle amount; last term}{The middle amount may lie between two terms. \emph{Dhana}, money, is his word for a sum as well as for capital.}
\GRow{\SA{चिति, उपचिति}}{citi, upaciti}{pile}{The sum 1 + 2 + 3 and so on, thought of as a heap laid in layers (\PgR{eG21.3-7}).}
\GRow{\SA{चितिघन}}{citighana}{solid pile}{The sum of these sums, a heap of all the layers (\PgR{eG21.8-10}). \emph{Vargacitighana} is the solid pile of squares, \emph{ghanacitighana} that of cubes (\PgR{eG22.2}).}
\GRow{\SA{त्रैराशिक}}{trairāśika}{rule of three}{\PgR{eG26.4-7} “This is a rule of three” gives the reason of a calculation: two pairs of lines stand in the same proportion (\PgR{eG08.24-25}).}
\GRow{\SA{प्रमाण; फल; इच्छा}}{pramāṇa; phala; icchā}{measure; fruit; wish}{The three numbers of the rule of three. \emph{Phala}, fruit, is also the area of a figure, and interest.}
\GRow{\SA{गुलिका; रूपक}}{gulikā; rūpaka}{bead; coin}{“By the word ‘bead’ he means a thing whose price we do not know” (\PgR{eG30.3-6}).}
\GRow{\SA{यावत्तावत्}}{yāvattāvat}{so much}{The unknown amount (\PgR{eG30.23-26}). Literally as much as \ldots{} so much.}
\GRow{\SA{कुट्टाकार}}{kuṭṭākāra}{the grinding; the grinder}{The method that finds a number from its remainders, and the number by which one multiplies (\PgR{eG32.1-2}). Division after division breaks two large numbers down, as a pestle does with grain.}
\GRow{\SA{मति}}{mati}{the number found by thinking}{\emph{Mati} is insight. “Multiply by a number that you find by your own wits,” so that the division comes out (\PgR{eG32.15-18}).}
\GRow{\SA{अग्र}}{agra}{remainder; number}{In the first explanation what is left over (\PgR{eG32.5-9}), in the second a number (\PgR{eG32.66}).}
\GRow{\SA{अपवर्तित; निरपवर्तित}}{apavartita; nirapavartita}{reduced; in lowest terms}{}
\GGroup{Time}
\GRow{\SA{युग}}{yuga}{cycle}{Of the planets: 4,320,000 years. \emph{Caturyuga}: the cycle of the four ages, Kṛta, Tretā, Dvāpara, Kali.}
\GRow{\SA{मनु}}{manu}{Manu}{The time of one Manu is 72 cycles (\PgR{eA05.4-8}).}
\GRow{\SA{काह, कल्प, ब्राह्मो दिवसः}}{kāha, kalpa, brāhmo divasaḥ}{day of Brahmā, day of Ka}{1,008 cycles (\PgR{eA05.20-23}).}
\GRow{\SA{भगण, परिवर्त}}{bhagaṇa, parivarta}{revolution; turn}{}
\GRow{\SA{अहर्गण}}{ahargaṇa}{number of days elapsed}{Mostly since the beginning of the Kali age.}
\GRow{\SA{सौर; चान्द्र; सावन; नाक्षत्र}}{saura; cāndra; sāvana; nākṣatra}{solar; lunar; civil; sidereal}{The four measures of time (\PgR{eK05.109-112}). A civil day goes from sunrise to sunrise.}
\GRow{\SA{तिथि}}{tithi}{lunar day}{A 30th of a lunar month.}
\GRow{\SA{अधिमास}}{adhimāsa}{intercalary month; extra month}{The lunar months that a cycle has beyond its solar months (\PgR{eK06.2}).}
\GRow{\SA{अवमरात्र, तिथिप्रलय}}{avamarātra, tithipralaya}{omitted lunar day}{The lunar days that a cycle has beyond its civil days (\PgR{eK06.2}).}
\GRow{\SA{नाडिका, घटिका; विनाडिका}}{nāḍikā, ghaṭikā; vināḍikā}{nāḍikā, ghaṭikā; vināḍikā}{A 60th of a day, 24 minutes; a 60th of that, 24 seconds.}
\GRow{\SA{प्राण}}{prāṇa}{breath}{A sixth of a vināḍikā, 4 seconds. In one breath the circle of the stars turns by one minute.}
\GRow{\SA{व्यतीपात}}{vyatīpāta}{vyatīpāta}{The Sun and the Moon stand equally far from the equator, on different courses (\PgR{eK03.54}). A time of bad promise.}
\GRow{\SA{उत्सर्पिणी; अपसर्पिणी}}{utsarpiṇī; apasarpiṇī}{rise; decline}{Of a cycle (\PgR{eK09.2}).}
\GRow{\SA{अयन}}{ayana}{half of the year; northward and southward course}{}
\GRow{\SA{विषुवत्}}{viṣuvat}{equinox; equator}{}
\GGroup{The planets and their circles}
\GRow{\SA{ग्रह; ताराग्रह}}{graha; tārāgraha}{planet; star-planet}{The Sun and the Moon are planets too. The star-planets are Mercury, Venus, Mars, Jupiter, and Saturn.}
\GRow{\SA{योजन}}{yojana}{yojana}{8,000 times the height of a man (\PgR{eA07.6-9}).}
\GRow{\SA{कक्ष्या}}{kakṣyā}{orbit}{}
\GRow{\SA{प्रतिमण्डल}}{pratimaṇḍala}{eccentric circle}{As large as the orbit circle, with its center away from the Earth (\PgR{eK18.2}).}
\GRow{\SA{उच्चनीचवृत्त}}{uccanīcavṛtta}{circle of high and low}{The small circle whose center goes around on the orbit (\PgR{eK19.2}).}
\GRow{\SA{उच्च; नीच}}{ucca; nīca}{apogee, high; perigee, low}{High is where a planet looks small because the hypotenuse is long; low is where it looks large (\PgR{eK04.17-18}).}
\GRow{\SA{मन्दोच्च; शीघ्रोच्च}}{mandocca; śīghrocca}{slow apogee; fast apogee}{The two points from which the two corrections of a planet are reckoned. For Mars, Jupiter, and Saturn the fast apogee is the mean Sun.}
\GRow{\SA{केन्द्र}}{kendra}{anomaly; center}{The distance of a planet from its apogee. In figures the center.}
\GRow{\SA{मध्यम; स्फुट}}{madhyama; sphuṭa}{mean; true}{\emph{Sphuṭa} is literally clear.}
\GRow{\SA{भुक्ति}}{bhukti}{daily motion}{}
\GRow{\SA{वक्र; अनुवक्र}}{vakra; anuvakra}{retrograde, turning back; going forward again}{\PgR{eK17.31-34}}
\GRow{\SA{अविशेष}}{aviśeṣa}{repeating until nothing changes}{\PgR{eK21.40-44}}
\GRow{\SA{भूताराग्रहविवर}}{bhūtārāgrahavivara}{distance between the Earth and a star-planet}{\PgR{eK25.2}}
\GRow{\SA{पात}}{pāta}{node}{Literally a fall; also the point where two lines of a figure cross (\PgR{eG08.3-7}).}
\GRow{\SA{विक्षेप}}{vikṣepa}{latitude}{The distance from the ecliptic (\PgR{eA08.12-13}).}
\GRow{\SA{अपक्रम}}{apakrama}{declination}{The distance from the equator (\PgR{eA08.5-9}).}
\GGroup{The sphere and the observer}
\GRow{\SA{भूगोल; भगोल; खगोल}}{bhūgola; bhagola; khagola}{globe of the Earth; sphere of the stars; sphere of the sky}{The sphere of the stars turns inside that of the sky (\PgR{eL01.54-56}).}
\GRow{\SA{अपमण्डल}}{apamaṇḍala}{ecliptic}{}
\GRow{\SA{स्वाहोरात्र}}{svāhorātra}{day circle}{The circle on which a point of the sky turns in a day.}
\GRow{\SA{क्षितिज}}{kṣitija}{horizon}{}
\GRow{\SA{उन्मण्डल}}{unmaṇḍala}{six o’clock circle}{“The circle of rising” (\PgR{eL19.3-5}). It goes through the poles and the east and west points.}
\GRow{\SA{सममण्डल}}{samamaṇḍala}{prime vertical}{\PgR{eL01.49-53}}
\GRow{\SA{अक्ष; अवलम्बक}}{akṣa; avalambaka}{geographical latitude; colatitude}{Mostly their Sines are meant. \emph{Avalambaka} is the perpendicular of a triangle too: the triangle of the gnomon lends its names to the sky.}
\GRow{\SA{क्षितिज्या}}{kṣitijyā}{Earth Sine}{The piece of the day circle’s radius between the horizon and the six o’clock circle (\PgR{eL26.2}).}
\GRow{\SA{चरदल}}{caradala}{ascensional difference}{The time between sunrise and the moment when the Sun crosses the six o’clock circle (\PgR{eL19.11-15}).}
\GRow{\SA{लग्न}}{lagna}{ascendant}{The point of the ecliptic that is rising.}
\GRow{\SA{अर्काग्रा; शङ्क्वग्र}}{arkāgrā; śaṅkvagra}{Sine of the amplitude, Sine of the Sun’s amplitude; base of the gnomon}{How far from due east the Sun rises; how far the foot of the Sun’s gnomon lies from the line of rising and setting.}
\GRow{\SA{दृक्क्षेप; दृग्गति}}{dṛkkṣepa; dṛggati}{ecliptic zenith distance; zenith distance in longitude}{\PgR{eL33.2}, \PgR{eL34.2}}
\GRow{\SA{लम्बन; नति}}{lambana; nati}{parallax in longitude; parallax in latitude}{\PgR{eL34.8-12}}
\GRow{\SA{प्रवह}}{pravaha}{Pravaha}{The wind that carries the stars and the planets around once a day (\PgR{eL10.2}).}
\GGroup{Eclipses}
\GRow{\SA{ग्राह्य; ग्राहक}}{grāhya; grāhaka}{the one that is seized; the one that seizes}{}
\GRow{\SA{स्पर्श; मोक्ष}}{sparśa; mokṣa}{the touch; the release}{The beginning and the end of an eclipse.}
\GRow{\SA{तमस्, भूच्छाया}}{tamas, bhūcchāyā}{darkness; shadow of the Earth}{}
\GRow{\SA{ग्रास}}{grāsa}{bite}{How far the one has come into the other. Literally a mouthful. Āryabhaṭa has the word for any two circles that overlap (\PgR{eG18.2}).}
\GRow{\SA{स्थित्यर्ध; विमर्दार्ध}}{sthityardha; vimardārdha}{half the duration; half the totality}{}
\GRow{\SA{वलन}}{valana}{deflection}{How far the direction of the ecliptic is turned at the disk (\PgR{eL45.2}).}
\GGroup{Gods, worlds, and rites}
\GRow{\SA{क; प्रजापति}}{ka; prajāpati}{Ka; Prajāpati}{“Ka is a name of Prajāpati” (\PgR{eA01.6-9}). “A day of Ka” is a day of Brahmā.}
\GRow{\SA{ब्रह्मन्}}{brahman}{brahman}{“Both kinds of brahman, brahman as word and the highest brahman” (\PgR{eA01.39-41}). As a person: Brahmā, the Self-existent.}
\GRow{\SA{देवता}}{devatā}{deity}{}
\GRow{\SA{अन्तर्यामिन्}}{antaryāmin}{the ruler who guides from within}{\PgR{eA01.59-63}}
\GRow{\SA{पितृ; प्रेत}}{pitṛ; preta}{ancestors; the departed}{The ancestors live on the Moon, the departed at the southern pole (\PgR{eL17.2}).}
\GRow{\SA{स्वर्, नरक}}{svar, naraka}{the world of the gods; the world below}{\PgR{eL12.2}}
\GRow{\SA{मेरु; बडवामुख}}{meru; baḍavāmukha}{Meru; the Mare’s Mouth}{The Earth’s north pole and south pole.}
\GRow{\SA{ज्योतिषामयन}}{jyotiṣām ayana}{the course of the lights}{The limb of the Veda that deals with the stars (\PgR{eA02.137-141}).}
\GRow{\SA{यज्ञ}}{yajña}{offering}{}
\GRow{\SA{संस्कार}}{saṃskāra}{rite of passage}{From conception on (\PgR{eA02.164-168}). In number words 48.}
\GRow{\SA{श्राद्ध}}{śrāddha}{the meal for the ancestors}{\PgR{eA02.187}}
\GRow{\SA{दैवज्ञ}}{daivajña}{astrologer}{The one who knows fate: people ask what will happen to them and which day is right (\PgR{eA02.192-193}).}
\GRow{\SA{सांवत्सर}}{sāṃvatsara}{maker of calendars}{From \emph{saṃvatsara}, year: the one who reckons the year (\PgR{eG12.35-38}).}
\GRow{\SA{रोमक}}{romaka}{Roman; Romaka}{\PgR{eK05.24}}

\Ptitle{original}{The Sanskrit text}{THE ORIGINAL}{The Sanskrit text}{}{आर्यभटीयभाष्यम्}\Full{The whole text, with Āryabhaṭa’s verses at their places. The small numbers at the left are the pages of the edition of 1976; a click on one leads to the same place in the English. The titles of the passages are ours. Square brackets hold what the editor supplied where the manuscripts have a gap or a mistake: a number, a part of a word, or the few words that the sentence or the verse demands. Where he had written more than that, dots in brackets stand here. Under verse 42 of the last chapter a long gap is filled with the words of another old commentator, Sūryadeva Yajvan, whose name stands before them.}\OrPartOne{o-gitika}{The Ten G\81\053tis (Sanskrit)}{गीतिकापादः}
\OrVerse{o-s0}{श्लोकः १}{मङ्गलं पदार्थत्रयं च}
\VerseQs{\AtKey{oA01.1}}{\LeafS{1}यस्मादशेषजगतां प्रभवं स्थितिञ्च\\\relax संहारमप्युपदिशन्ति समग्रधीकाः\Dn{}\\\relax भृग्वङ्गिरःप्रभृतयो विदितान्तराया-\\\relax स्तस्मै नमः कमलजाय चतुर्मुखाय\DDn{}}
\Or{\AtKey{oA01.2-3}}{\hyperlink{eA01.2-3}{\color{Ochre}}}{अथाशेषजगदनुग्रहाय आचार्यार्यभटमुखारविन्दविनिस्सृत-दशगीतिकासूत्रव्याख्यानमारभ्यते\Dn{} तस्य एव अशेषविघ्ननिराकरणाय सर्वविद्याप्रभवस्य भगवतः कमलयोनेः प्रणामप्रक्रान्तशास्त्रवस्तुपरिग्रहाय आर्यामादौ प्रयुक्तवान्—}
\VerseAs{\AtKey{oA01.4}}{प्रणिपत्यैकमनेकं कं सत्यां देवतां परं ब्रह्म\Dn{}\\\relax आर्यभटस्त्रीणि गदति गणितं कालक्रियां गोलम्\DDn\,१\DDn{}}
\Or{\AtKey{oA01.5}}{\hyperlink{eA01.5}{\color{Ochre}}}{\LeafS{2}अस्याः पदविभागः—प्रणिपत्य, एकम्, अनेकं, कं, सत्यां, देवतां, परं, ब्रह्म, आर्यभटः, त्रीणि, गदति, गणितं, कालक्रियां, गोलम्\Dn{}}
\Or{\AtKey{oA01.6-9}}{\hyperlink{eA01.6-9}{\color{Ochre}}}{अत्र प्रणिपत्य इति ‘प्र’-शब्दः प्रकर्षवाची, प्रकर्षेण निपत्य प्रणिपत्य, प्रणामं कृत्वेत्यर्थः\Dn{} क्त्वाप्रत्ययेन पूर्वकालक्रियाऽभिधीयते, यथा स्नात्वा भुङ्क्त इति\Dn{} स्नानक्रियाऽनन्तरं भोजनक्रिया\Dn{} एवम् अत्रापि प्रणिपतनानन्तरं गणितं, कालक्रियां, गोलं च गदति\Dn{} एकम्, अभेदरूपेण व्यवस्थितं, निर्विकारम्\Dn{} अनेकम्, न एकम् अनेकम्, भेदरूपेण व्यवस्थितम्\Dn{} कं, क इति प्रजापतेराख्यानम्\Dn{} कं प्रणिपत्य एवंगुणविशिष्टम्\Dn{}}
\Or{\AtKey{oA01.14}}{\hyperlink{eA01.14}{\color{Ochre}}}{अथ यद्यसौ प्रजापतिरेकः कथमसावनेकः? यद्यसौ अनेकः कथमेकः ? एकानेकयोः परस्परविरुद्धयोः युगपदेकत्रावस्थानं न सम्भवति, यथाऽत्यन्तविरुद्धयोः छायाऽऽतपयोः उष्णशीतयोर्वेति\Dn{} अत्रोच्यते—यथा वृक्ष एकवस्तुरूपेण [ तिष्ठति ], असौ एव यदा मूल-स्कन्ध-शाखा-प्ररोहादिप्रपञ्चेन विकल्प्यते तदाऽनेकः\Dn{} एवमसौ अपि परमात्मा निर्विकारो निरञ्जन एक एव, असौ एव [यदा] अनेकप्राणिशरीरे व्यवस्थितो विकल्प्यते [तदा] अनेकः\Dn{} आह च—}
\VerseQs{\AtKey{oA01.18}}{एक एव हि भूतात्मा भूते भूते व्यवस्थितः\Dn{}\\\relax एकधा बहुधा चैव दृश्यते जलचन्द्रवत्\DDn{}}
\Or{\AtKey{oA01.19-23}}{\hyperlink{eA01.19-23}{\color{Ochre}}}{इति\Dn{} अथवा असौ एक एवासीत्, ततः स्वयम् अर्धेन पुरुषोऽभवदर्धेन नारीति\Dn{} ततः सर्वान् प्राणिनोऽसृजदिति\Dn{} अथवा असौ भगवान् प्रजापतिर्विश्वरूपः\Dn{} तस्मात्तस्य विश्वरूपत्वाद् एकानेकत्वमेकस्मिन् युगपत् सम्भवतीत्ययमदोषः\Dn{}}
\Or{\AtKey{oA01.24-27}}{\hyperlink{eA01.24-27}{\color{Ochre}}}{सत्यां देवताम्\Dn{} देव एव देवता, सत्या च देवता च\Dn{} स एव कः सत्यत्वेन देवतात्वेन च विशिष्यते\Dn{} कं सत्यां देवतां प्रणिपत्य\Dn{}}
\Or{\AtKey{oA01.28-33}}{\hyperlink{eA01.28-33}{\color{Ochre}}}{न केवलं सत्यत्वेन देवतात्वेन च विशेषितः\Dn{} \LeafS{3}केन च तर्हीत्याह—परं ब्रह्म\Dn{} परं च तद् ब्रह्म परं ब्रह्म\Dn{} परं श्रूयते पुलस्त्य-पुलह-क्रत्वादिकम्\Dn{} एवमसौ भगवान् कः, सत्या देवता, परं ब्रह्म च\Dn{} कं, सत्यां देवतां, परं ब्रह्म च प्रणिपत्य\Dn{}}
\Or{\AtKey{oA01.34-35}}{\hyperlink{eA01.34-35}{\color{Ochre}}}{अथ कथं कः शब्दः पुल्लिङ्गः, सत्या देवता स्त्रीलिङ्गः, परं ब्रह्म नपुंसकलिङ्गः ? तैर्भिन्नलिङ्गैरेकं वस्त्वभिधीयते\Dn{} ननु चात्र सर्वैरेव शब्दैरेकलिङ्गैर्भवितव्यम् ? नेत्याह\Dn{} एते शब्दा आविष्टलिङ्गाः\Dn{} तैराविष्टलिङ्गैः शब्दैरेकमेव वस्त्वभिधीयते\Dn{} यथा—“कारणमियं ब्राह्मणी, भूतमियं ब्राह्मणी, आवपनमियमुष्ट्रिका” इति}
\Or{\AtKey{oA01.39-41}}{\hyperlink{eA01.39-41}{\color{Ochre}}}{अथवा ब्रह्मणोर्द्वयोरप्याचार्येण प्रणिपातः कृतः, शब्दब्रह्मणः परब्रह्मणश्च\Dn{} तयोरुपवर्णनेयं क्रियते—प्रणिपत्येति\Dn{} निगदव्याख्यानमेवम्— एकं, परिज्ञानतस्तु तत्त्वस्याभेदरूपत्वात्, यस्मात् सर्वेष्वेव ज्ञेयेषु परिज्ञानमात्रसामान्यमेकम् ; अनेकम् ऋग्-यजुः-सामा-थर्वे-तिहास-पुराण-शिक्षा-कल्पव्याकरण-निरुक्त-च्छन्दोविचिति-ज्योतिषमित्यादिशब्दरूपेण व्यवस्थितत्वादनेकम्\Dn{}}
\Or{\AtKey{oA01.42-45}}{\hyperlink{eA01.42-45}{\color{Ochre}}}{क इति शब्दब्रह्मण आख्यानम्\Dn{} कम् एकमनेकं प्रणिपत्य\Dn{} सत्यां देवताम् इत्येतद् द्वयोर्ब्रह्मणोः शेषः, सत्या देवता शब्दब्रह्म\Dn{} उक्तं च—}
\VerseQs{\AtKey{oA01.46}}{ज्ञानानन्तरभावि यच्च हि फलं ज्ञात्वा क्रियातश्च यत्\\\relax सर्वस्याव्यभिचारिकारणमिति ज्ञानस्थितौ निश्चयः\Dn{}\\\relax ज्ञेयं चापरिमाणमल्पविषयश्रौतादिशास्त्रं पुन-\\\relax र्दिव्यं चक्षुरतीन्द्रियेऽपि विषये व्याहन्यते न क्वचित्\DDn{}}
\Or{\AtKey{oA01.47-50}}{\hyperlink{eA01.47-50}{\color{Ochre}}}{\LeafS{4}परं ब्रह्म\Dn{} ‘परं’-शब्दः प्रकर्षवाची\Dn{} प्रकृष्टं ब्रह्म परं ब्रह्म, यत्सर्वैरपि मुक्तिवादिभिः प्रार्थ्यते, मोक्षदः परमात्मेत्यर्थः\Dn{} एवञ्च द्वयोर्ब्रह्मणोः प्रणामः कृतः\Dn{} अन्यत्रापि ‘ब्रह्म’-शब्देन शब्दब्रह्म-परब्रह्मणोरेव ग्रहणम्\Dn{} तद्यथा—}
\VerseQs{\AtKey{oA01.53}}{द्वे ब्रह्मणी वेदितव्ये शब्दब्रह्म परं च यत्\Dn{}\\\relax शब्दब्रह्मणि निष्णातः परं ब्रह्माधिगच्छति\DDn{}}
\Or{\AtKey{oA01.54-57}}{\hyperlink{eA01.54-57}{\color{Ochre}}}{इति\Dn{}}
\Or{}{}{अथवा, प्रणिपत्य कं हिरण्यगर्भम्, एकानेकस्वरूपं, सर्वप्राणिनां महन्नाम\Dn{} तत्र विशेषः एकम्, तस्य तस्य यतोऽधिष्ठातृदेवता हिरण्यगर्भ एक एव\Dn{} यदा कारणानामधिष्ठातृदेवताविशेषभेदेन विवक्ष्यते तदा अनेकम्\Dn{}}
\Or{\AtKey{oA01.58}}{\hyperlink{eA01.58}{\color{Ochre}}}{तद्यथा—त्रयोदश कारणानि, त्वचो वायुः, चक्षुषः सूर्यः, श्रोत्रस्याऽऽकाशः, रसनस्याऽऽपः, घ्राणस्य पृथिवी, एवं पञ्चानां बुद्धीन्द्रियाणामधिष्ठात्र्यो देवताः ; वाचोऽग्निः, पाणेरिन्द्रः, पादस्य विष्णुः, पायुनो मित्रः, उपस्थस्य प्रजापतिः, एवं कर्मेन्द्रियाधिष्ठात्र्यो देवताः, मनसश्चन्द्रः, बुद्धेस्सविता, अहङ्कारस्य रुद्र इति\Dn{}}
\Or{\AtKey{oA01.59-63}}{\hyperlink{eA01.59-63}{\color{Ochre}}}{सत्यां देवताम् अन्तर्यामिन ईश्वरस्य भगवतः परमात्मनः कारणशक्त्या अधिष्ठितास्सर्व एव पदार्थाः स्वार्थे प्रवर्तन्ते\Dn{} अतस्तां परमात्मनः कारणशक्तिं सत्यां देवताम्\Dn{} अत एव स्त्रीलिङ्गेन निर्देशः कृतः\Dn{} परं ब्रह्म यत् तदधिकारी ब्रह्म परमात्मा तम्\Dn{} एवं ब्रह्मत्रयं प्रणिपत्य\Dn{}}
\Or{\AtKey{oA01.64-67}}{\hyperlink{eA01.64-67}{\color{Ochre}}}{यद्येवं, चकारस्तर्हि कर्तव्यम्\Dn{} न कर्तव्यम्\Dn{} अन्तरेणापि चकारं चार्थो गम्यत एव\Dn{} तद्यथा—}
\VerseQs{\AtKey{oA01.68}}{बाले वृद्धे क्षते क्षीणे क्षीरं युक्त्या प्रयोजयेत्\Dn{}}
\Or{\AtKey{oA01.69-71}}{\hyperlink{eA01.69-71}{\color{Ochre}}}{\LeafS{5}इति\Dn{} बाले च वृद्धे च क्षते च क्षीणे चेति गम्यते\Dn{} एवमत्रापि चार्थः, कं च सत्यां देवतां च परं ब्रह्म चेति\Dn{}}
\Or{\AtKey{oA01.72-74}}{\hyperlink{eA01.72-74}{\color{Ochre}}}{आर्यभटः आचार्यस्य समाख्यानः\Dn{} त्रीणि गदति\Dn{} त्रीणि वस्तूनि गदतीति\Dn{}}
\Or{\AtKey{oA01.75-78}}{\hyperlink{eA01.75-78}{\color{Ochre}}}{नन्वत्रैवं युक्तं वक्तुम्—‘आर्यभटोऽहं त्रीणि गदामी’ति, अन्यथा अन्यस्य कस्यचिदेतद्वाक्यमाभाति\Dn{} यथा कञ्चित् कश्चित्पृच्छति—‘राजकुले केन किमुक्तमिति आह—एवमुक्ते राजनि एवं देवदत्तो ब्रवीति\Dn{} यज्ञदत्तोऽप्येवमेव निगदती’ति\Dn{} तस्मात्तत्राप्यार्यभटस्त्रीणि गदतीति, न तदाचार्यस्य वचनमिति\Dn{}}
\Or{\AtKey{oA01.79-80}}{\hyperlink{eA01.79-80}{\color{Ochre}}}{अत्रोच्यते\Dn{} अयमाचार्यो महानुभावः स्वयमेव ब्रुवन् परत्वमापाद्य कथयति, यथाऽऽह कौटिल्यः—}
\VerseQs{\AtKey{oA01.81}}{सुखग्रहणविज्ञेयं तत्त्वार्थपदनिश्चितम्\Dn{}\\\relax कौटिल्येन कृतं शास्त्रं विमुच्य ग्रन्थविस्तरम्\DDn{}}
\Or{\AtKey{oA01.82-84}}{\hyperlink{eA01.82-84}{\color{Ochre}}}{इति\Dn{} अथवा यस्तेजस्वी पुरुषः समरेषु निकृष्टासितेजोवितानच्छुरितबाहुश्शत्रुसङ्घातं प्रकाशं प्रविश्य प्रहरन्नेवमाह—‘अयमसावुदितोऽदितिकुलप्रसूतः समरेष्वनिवारितवीर्यो यज्ञदत्तः प्रहरति\Dn{} यदि कस्यचिच्छक्तिः प्रतिप्रहरत्वि’ति\Dn{} एवमसावप्याचार्यो गणितकालक्रियागोलातिशयज्ञानोदधिपारगो वित्सभामवगाह्य ‘आर्यभटस्त्रीणि गदति गणितं कालक्रियां गोलम्’ इत्युक्तवान्\Dn{}}
\Or{\AtKey{oA01.86-89}}{\hyperlink{eA01.86-89}{\color{Ochre}}}{गणितं कालक्रियां गोलम्\Dn{} गणितं, क्षेत्रच्छायाश्रेढीसमकरणकुट्टाकारादिकम्\Dn{} कालः, प्राणविनाडीनाड्यहोरात्रपक्षमाससंवत्सरयुगादिकम्\Dn{} तत्परिज्ञानार्थं क्रिया कालक्रिया\Dn{}}
\Or{\AtKey{oA01.90-93}}{\hyperlink{eA01.90-93}{\color{Ochre}}}{अन्ये पुनः क्रियाऽव्यतिरिक्तं कालमेतेनाभ्युपगच्छन्ति\Dn{} तेषामयं विग्रहः—कालश्चासौ क्रिया च कालक्रिया\Dn{} एवमेतौ द्वौ पक्षौ—केचित् कालं क्रियाव्यतिरिक्तं मन्यन्ते, अन्ये क्रियैव काल इति\Dn{} \LeafS{6}उभयथाऽस्माकमदोष इति, येनास्मदीये सिद्धान्ते सूर्योदयात्प्रभृति यावदपरः सूर्योदयस्तावदहोरात्रं, यश्च सूर्याचन्द्रमसोः परो विप्रकर्षः सोऽर्धमासः, यश्च तयोः परः सन्निकर्षः स मासः; एवं द्वादशमासास्संवत्सर इत्ययं कालः, क्रियाव्यतिरिक्तो वाऽस्तु क्रिया वेति\Dn{}}
\Or{\AtKey{oA01.94-97}}{\hyperlink{eA01.94-97}{\color{Ochre}}}{गोलं, ग्रहभ्रमणधरित्रीसंस्थानदर्शनोपायम्\Dn{} गदति इति कर्तृवाचकः शब्दः, वाक्यत्वात्\Dn{} गणितकालक्रियागोलानां द्वितीयैकवचने निर्देशः  गणितं कालक्रियां गोलमिति गणितशब्दो नपुंसकलिङ्गं, कालक्रिया स्त्रीलिङ्गं, गोलः पुल्लिङ्गम्\Dn{} एतेषां सामान्योपक्रमेण नपुंसकलिङ्गेनैवाचार्येणाभिधानं [कृतं] ‘त्रीणि गदती’ति\Dn{}}
\Or{\AtKey{oA01.98-99}}{\hyperlink{eA01.98-99}{\color{Ochre}}}{अत्रायं गणितशब्दोऽशेषगणिताभिधायी, तस्मादशेषगणिताभिधायित्वात् यथा क्षेत्रगणितं ब्रवीति, एवं ग्रहगणितमपि ; ग्रहगणितस्य च क्षेत्राद्यव्यतिरिक्तत्वात् कालक्रियागोलयोश्च गणिताव्यतिरिक्तत्वाद् गणितं निगदतीत्येतावदेव सिद्धे कालक्रियागोलग्रहणं कुर्वन्नाचार्यो ज्ञापयति—क्षेत्रच्छायाश्रेढीसमकरणकुट्टाकारादिकं सामान्यगणितं किञ्चिद् वक्ष्ये, विशेषगणिते पुनः कालक्रियया गोलेन तात्पर्यमिति\Dn{} अन्यथा अशेषगणिताभिधायिगणितशब्देनैव सिद्धत्वात् कालक्रियागोलयोः पृथग्ग्रहणमनावश्यकं स्यात्\Dn{}}
\Or{\AtKey{oA01.100-102}}{\hyperlink{eA01.100-102}{\color{Ochre}}}{तथा च, आचार्येण गणितपादे गणितवस्तु दिङ्मात्रमेवाभिहितम्, कालक्रियागोलयोः कालक्रियागोल[वस्तु]विशेषेण\Dn{} अवश्यमयमर्थोऽभ्युपगन्तव्यः—किञ्चिद् गणितमिति\Dn{} अन्यथा हि महद् गणितवस्तु, अष्टौ व्यवहारा मिश्रक-श्रेढी-क्षेत्र-खात-चितिक्राकचिक-राशि-च्छायाभिधायिनः\Dn{}}
\Or{\AtKey{oA01.103-107}}{\hyperlink{eA01.103-107}{\color{Ochre}}}{मिश्रक इति सकलगणितवस्तुसंमिश्रकः संस्पर्शक इत्यर्थः\Dn{} श्रेढी इति आद्युत्तरप्रचित इत्यर्थः\Dn{} क्षेत्रमिति अनेकाश्रिक्षेत्रफलान्यानयतीत्यर्थः\Dn{} \LeafS{7}खात इति खन्यप्रमाणं निर्दिशतीत्यर्थः\Dn{} चितिरिति इष्टकाप्रमाणेन उपरिनिचितवस्तुप्रमाणमावेदयतीत्यर्थः\Dn{} क्राकचिकमिति, क्रकचो नाम दारुच्छेदकं, तस्मिन् क्रकचे भवः क्राकचिकः, तद्वस्तुप्रमाणमवगमयतीत्यर्थः\Dn{} राशिरिति धान्यादिरूपवस्तुनिचितं तद्वस्तुप्रमाणं जनयतीत्यर्थः\Dn{} छाया इति शङ्क्वादिच्छायाप्रमाणेन कालं कथयतीत्यर्थः\Dn{}}
\Or{\AtKey{oA01.111-114}}{\hyperlink{eA01.111-114}{\color{Ochre}}}{इति व्यवहारगणितस्याष्टाभिधायिनश्चत्वारि बीजानि प्रथमद्वितीयतृतीयचतुर्थानि यावत्तावद्वर्गावर्गघनाघनविषमाणि\Dn{} एतदेकैकस्य ग्रन्थलक्षणलक्ष्यं मस्करि-पूरणमुद्गल-प्रभृतिभिराचार्यैर्निबद्धं कृतं, स कथमनेनाचार्येणाल्पेन ग्रन्थेन शक्यते वक्तुम्\Dn{} तत्सुष्ठूक्तमस्माभिः किञ्चिद् गणितम् विशेषतः कालगोलाविति\Dn{} एवमियमार्या व्याख्याता\DDn\,१\DDn{}}
\OrVerse{o-s1}{श्लोकः २}{अक्षरसंख्या}
\Or{\AtKey{oA02.1}}{\hyperlink{eA02.1}{\color{Ochre}}}{युगभगणादिसङ्ख्यासंक्षेपं विवक्षुराचार्यः [परि]भाषासूत्रप्रदर्शनाय गीतिकासूत्रमाह—}
\VerseAs{\AtKey{oA02.2}}{वर्गाक्षराणि वर्गेऽवर्गेऽवर्गाक्षराणि कात् ङ्मौ यः\Dn{}\\\relax खद्विनवके स्वरा नव वर्गेऽवर्गे नवान्त्यवर्गे वा\DDn\,२\DDn{}}
\Or{\AtKey{oA02.3}}{\hyperlink{eA02.3}{\color{Ochre}}}{अस्य गीतिसूत्रस्य पदानि—वर्गाक्षराणि, वर्गे, अवर्गे, अवर्गाक्षराणि, कात्, ङ्मौ, यः, खद्विनवके, स्वराः, नव, वर्गे, अवर्गे, नव, अन्त्यवर्गे, वा\Dn{}}
\Or{\AtKey{oA02.4-8}}{\hyperlink{eA02.4-8}{\color{Ochre}}}{वर्गाक्षराणि, वर्गाक्षराणि ककारादीनि मकारपर्यन्तानि\Dn{} ‘ते वर्गाः पञ्च पञ्चे’ति\Dn{} वर्गाक्षरोच्चारणक्रमेण या सङ्ख्याऽभिधीयते सा सङ्ख्या वर्गशब्देनोच्यते, अभेदोपचारात्\Dn{} अतो वर्गाक्षरसङ्ख्येत्यर्थः\Dn{} सा वर्गे, वर्ग इति गणितशास्त्रे विषमस्थानस्याऽऽख्या, तस्मिन् विषमस्थाने वर्गाक्षरसङ्ख्या उपचीयते\Dn{}}
\Or{\AtKey{oA02.9-14}}{\hyperlink{eA02.9-14}{\color{Ochre}}}{अवर्गे, न वर्गः अवर्गः समस्थानः, तस्मिन्नवर्गसंज्ञिते समस्थाने\Dn{} अवर्गाक्षराणि, तानि यकारादीनि हकारपर्यवसानानि\Dn{} \LeafS{8}कुत एतत् ? “नञिव युक्तमन्यसदृशाधिकरणे तथा ह्यर्थगतिः” इति\Dn{} वर्गाक्षराणि ककारादीनि\Dn{}}
\Or{}{}{यादीनां [ तु ] यथा अब्राह्मणमानयेत्युक्ते ब्राह्मणाकृतितुल्यमेव क्षत्रियमानयति नान्त्यजादि, एवमत्रापि केवलं व्यञ्जनानामेव ग्रहणम्\Dn{} तेषां यकारादीनामवर्गाक्षराणां या सङ्ख्या सा अवर्गस्थाने उपचीयते\Dn{}}
\Or{\AtKey{oA02.15-19}}{\hyperlink{eA02.15-19}{\color{Ochre}}}{सा [वर्गाक्षराणां सङ्ख्या] वर्गस्थाने उपचीयमाना अवर्गस्थानमपि यदा प्राप्नोति, तदा प्राप्नुवाना या तेषां स्ववर्गाक्षराणामुपचितिः सा वर्गस्थान एव, तस्या अन्त्योपचितित्वात्\Dn{} वर्गाक्षरसङ्ख्याया वर्गस्थाने उपचीयमानात् अवकाशो नास्ति चेत् सङ्ख्यायाः सर्गो न विद्यत इति वर्गावर्गयोः स्थानयोः स्थाप्यते\Dn{} अथवा, या दशादिका सङ्ख्या सा द्विस्थानावगाहिनी, तस्या द्विस्थानावगाहनशीलत्वाद् द्वयोरपि स्थानयोः स्थाप्यते\Dn{} अन्यथा दशादिसङ्ख्याया अभाव एव स्यात्\Dn{} तदेकादिनवान्तसङ्ख्ययैव व्यवहारः स्यात्\Dn{}}
\Or{\AtKey{oA02.20-24}}{\hyperlink{eA02.20-24}{\color{Ochre}}}{अथवा ‘ङ्मौ’ इत्यत्र मकारग्रहणं कुर्वन्नाचार्यो ज्ञापयति—या दशोत्तरवर्गाक्षरसङ्ख्या सा वर्गे वाऽवर्गे च भवति\Dn{} अन्यथा ‘गो यः’ इत्येवं ब्रूयात्\Dn{} एवमवर्गाक्षरसङ्ख्या अपि वर्गस्थाने योज्या\Dn{} वर्गाक्षराणां सङ्ख्या वर्गस्थाने ककारादुपचीयते\Dn{} एतदुक्तं भवति—यानि वर्गाक्षराणि श्रूयन्ते तानि ककारात् प्रभृति पठितानि भवन्तीति\Dn{}}
\Or{\AtKey{oA02.25-27}}{\hyperlink{eA02.25-27}{\color{Ochre}}}{अन्यथा हि “स्वं रूपं शब्दस्याशब्दसंज्ञा” इति\Dn{} यद्यदक्षरमुच्चारितं तत्तस्यैव रूपस्य प्रतिपादकं स्यात्, न कादिसङ्ख्यायाः\Dn{} अत उक्तं ‘कात्’ इति\Dn{}}
\Or{\AtKey{oA02.28-31}}{\hyperlink{eA02.28-31}{\color{Ochre}}}{ङ्मौ, ङश्च मश्च ङ्मौ\Dn{} अनच्कावेव ङकारमकारौ, तयोर्द्वि[वच]ननिर्देशः ङ्मौ\Dn{} ङकारमकारयोर्या सङ्ख्या सा एकत्र संवृत्ता यकारसङ्ख्या भवति\Dn{} ङकारः पञ्च, मकारः पञ्चविंशतिः, एते सङ्ख्ये एकत्र त्रिंशत्, तेन त्रिंशत्सङ्ख्यो यकारः\Dn{}}
\Or{\AtKey{oA02.32-36}}{\hyperlink{eA02.32-36}{\color{Ochre}}}{रेफादीनामवर्गाक्षरत्वात् यकारसङ्ख्यैव केवलं प्राप्नोति, अनिर्देशादन्यत्सङ्ख्यायाः\Dn{} न रेफादीनां यकारसङ्ख्या\Dn{} कुतः ? यदि रेफादीनामपि यकारसङ्ख्यैव स्यात् तदा यकारमेव सर्वत्र ब्रूयात्, न रेफादीनि\Dn{} ‘नवराषह गत्वांशकान् प्रथमपाताः’ इत्यत्र [रा]षहेष्वेकमेवावर्गाक्षरं ब्रूयात्\Dn{} \LeafS{9}तस्मान्न रेफादीनां यकारसङ्ख्या\Dn{}}
\Or{\AtKey{oA02.37-40}}{\hyperlink{eA02.37-40}{\color{Ochre}}}{का तर्हि ? केचिदाहुः—एकैकवृद्ध्या रेफादीनां सङ्ख्या, यकारत्रिंशत्, रकार एकत्रिंशत्, लकारो द्वात्रिंशदित्यादि\Dn{} एतन्न\Dn{} कुतः ? एकत्रिंशदादिसङ्ख्याया अन्येनैव प्रकारेण सिद्धत्वात्\Dn{} यकारस्त्रिंशत्, स एव यदा यकारः ककारसंयुक्तस्तदा ह्येकत्रिंशत्, खकारादिभिर्द्वात्रिंशत्, त्रयस्त्रिंशदादिरिति सङ्ख्या\Dn{}}
\Or{\AtKey{oA02.41-43}}{\hyperlink{eA02.41-43}{\color{Ochre}}}{अन्य आहुः—रेफादयो दशोत्तरवृद्ध्या वर्धन्त इति, रेफश्चत्वारिंशत्, लकारः पञ्चाशत्\Dn{} एवमवर्गाक्षराभावान्न शक्यते प्रतिपत्तुम्\Dn{} यथा कात् इति आचार्येणाभिहितत्वात् एकाद्येकोत्तरिता सङ्ख्या वर्गाक्षराणां प्रतिपद्यते, एवमवर्गाक्षराणामपि यात् इति यदोच्यते तदा दशोत्तरिता सङ्ख्या प्रतिपत्तुं शक्यते\Dn{}}
\Or{\AtKey{oA02.44-45}}{\hyperlink{eA02.44-45}{\color{Ochre}}}{अन्यथा ‘यात्’ इत्यप्युच्यमाने कथं दशोत्तरिता सङ्ख्या, ननु च एकोत्तरिता स्यात्\Dn{} नेत्याह—यस्मात् कादिति [वर्गाक्षराणि] वर्गस्थाने उपचीयन्ते तस्मात्तेषामेकोत्तरिता सङ्ख्या, यानि पुनरवर्गाक्षराणि यादीनि एकोत्तरोपचयानि अवर्गस्थाने तस्माद्दशोत्तरितैव वृद्धिर्भवति, अवर्गस्थानस्य दशकसङ्ख्याधारत्वात्\Dn{}}
\Or{\AtKey{oA02.46-48}}{\hyperlink{eA02.46-48}{\color{Ochre}}}{एवं तर्हि याद्ग्रहणं कर्तव्यम्\Dn{} न कर्तव्यम्\Dn{} कथम् ? अक्रियमाणेऽयमर्थोऽवगम्यते\Dn{} अकृतमेव यदि कृतमेव, किमिति न पठ्यते ? पठ्यत एव ‘ङ्मौ यः’\Dn{} अत्रायं यकारः अनच्कः ङ्मौ यः, अपरो यकारोऽप्यनच्क एवं पञ्चमीविभक्त्यन्त ङ्मौ यः\Dn{} अत्रैको यकारो लुप्तनिर्दिष्टः प्रतिपत्तव्यः\Dn{} यथा “क्ङिति च” इत्यत्र लुप्तनिर्दिष्टो गकारः, किति गिति ङितीति, एवमत्रापि\Dn{}}
\Or{\AtKey{oA02.53-56}}{\hyperlink{eA02.53-56}{\color{Ochre}}}{अथवा द्वियकारोच्चारणेऽपि विशेषो नास्त्येव\Dn{} एवं यादित्यस्यायमर्थः सिद्धः\Dn{} यद्येकोत्तराण्यवर्गस्थानस्थितत्वाद्दशोत्तराण्येव भवन्ति तदा किमित्याचार्येण ‘ङ्मौ यः’ इति महाप्रयासः कृतः\Dn{} कथं तर्हि वक्तव्यः ? ‘गो यः’ इति गकारस्त्रिसङ्ख्यः, अवर्गस्थानस्थितत्वादेवायं त्रिंशत्को भविष्यति\Dn{}}
\Or{\AtKey{oA02.57}}{\hyperlink{eA02.57}{\color{Ochre}}}{न, ङकारमकारसङ्ख्यावदेव शेषाण्यपि रेफादीनि चत्वारिंशदादिसङ्ख्यानि भवन्ति इत्यवर्गस्थानाश्रयादेव सिद्धे सति ङ्मकारग्रहणं कुर्वन्नाचार्यो ज्ञापयतीत्युक्तम्—यावन्ति वर्गस्थानानि तेषु सर्वेष्वेव सा सङ्ख्या युगपत्प्राप्ता, अवर्गाक्षराणां च या सङ्ख्या यावन्त्यवर्गस्थानानि तेषु सर्वेष्वेव\Dn{}}
\Or{\AtKey{oA02.58-62}}{\hyperlink{eA02.58-62}{\color{Ochre}}}{\LeafS{10}अतस्तत्सङ्ख्यानिरूपणार्थमाह—खद्विनवके स्वरा नव वर्गेऽवर्गे\Dn{} खानि शून्यानि, खानां द्विनवकं खद्विनवकं, तस्मिन् खद्विनवके, अष्टादशसु शून्योपलक्षितेषु [स्थानेषु]\Dn{} स्वरा नव वर्गेऽवर्गे\Dn{} वर्गे वर्गस्थाने नव स्वराः\Dn{} अष्टादशसु च स्थानेषु नव वर्गस्थानानि, तत्र नवसु वर्गस्थानेषु नव स्वराः\Dn{}}
\Or{\AtKey{oA02.63-65}}{\hyperlink{eA02.63-65}{\color{Ochre}}}{के पुनस्ते नव स्वराः ग्राह्याः ? यदि ह्रस्वा एव केवलं परिगृह्यन्ते तदा न पूर्यन्ते\Dn{} अथ दीर्घा एव केवलं परिगृह्यन्ते तदापि अष्टौ स्वरा भवन्ति, ननु लृवर्णस्य दीर्घाभावात्\Dn{} अथ ह्रस्वा दीर्घाश्च परिगृह्यन्ते तदातिरिच्यन्ते, अनिष्टं प्राप्नोति\Dn{} ‘झा ग्ड ग्ला र्ध द्ड’ इत्यत्र आकारस्य द्वितीये च प्रतिपादितत्वाद् द्वितीयवर्गस्थाने झकारसङ्ख्या स्थाप्यमाना नवशतानि स्युः, न नव\Dn{} अभीष्यते च नवसङ्ख्या, नवसङ्ख्याको झकारः\Dn{} तत्र ह्रस्व एव झकारः पठ्यत इति चेत् ‘नृषि योजनं ञिला भूव्यासः’ इत्यत्र लकारे पञ्चसहस्राणि स्युः, न पञ्चाशत्\Dn{} तत्र चावश्यं दीर्घो लकारः पठितव्यः, अन्यथा गीतिरेव भिद्येत\Dn{}}
\Or{\AtKey{oA02.70-72}}{\hyperlink{eA02.70-72}{\color{Ochre}}}{अतो न केवलं ह्रस्वा न केवलं दीर्घाः, नापि ह्रस्वदीर्घाः, न स्वरा मातृकापठितात्परिगृह्यन्ते\Dn{} कस्मात्तर्हि स्वराः परिगृहीतव्याः ? उच्यते—यत्र नवैव केवलाः स्वराः पठ्यन्ते, तस्मात् परिगृहीतव्याः\Dn{} कस्मिन्नव एव केवलाः पठ्यन्ते ? आह—पाणिनीये व्याकरणे प्रत्याहारे अ इ उ ऋ लृ ए ओ ऐ औ इत्येते नव स्वराः\Dn{} तत्र प्रथमे वर्गस्थाने अकारः, द्वितीये इकारः, तृतीये उकारः, इत्यादि\Dn{} एवं स्वरोपलक्षितेषु वर्गस्थानेषु वर्गाक्षरसङ्ख्या\Dn{} अवर्गाक्षरसङ्ख्या च स्वरोपलक्षितवर्गस्थानोत्तरे अवर्गस्थाने\Dn{}}
\Or{\AtKey{oA02.76-79}}{\hyperlink{eA02.76-79}{\color{Ochre}}}{अथवा वर्गेऽवर्गे इत्ययं वीप्सा, वर्गे अवर्गे च, वर्गस्थाने अवर्गस्थाने च त एव नव स्वराः\Dn{} तद्यथा—अकारः प्रथमे वर्गस्थाने तदनन्तरावर्गस्थाने च\Dn{} तद्यदि वर्गाक्षरसंयुक्त अकारः प्रथमवर्गस्थाने ‘भृगुबुध’ इत्यादिषु, स एव यदा अवर्गाक्षरसंयुक्तस्तदा तत्प्रथमवर्गस्थानानन्तरावर्गस्थाने ‘नवराषह’ इत्यादिषु\Dn{} एवमिकारादिष्वपि स्वेषु वर्गावर्गस्थानेषु योज्यम्\Dn{}}
\Or{\AtKey{oA02.80-82}}{\hyperlink{eA02.80-82}{\color{Ochre}}}{अथ दीर्घेष्वकारादिषु कथं करणीयम् ? उच्यते—यथा ते व्याकरणे अकारादयः स्वरा अष्टादशप्रभेदाः, द्वादश भेदाश्च लृवर्णसन्धिस्वराः परिगृह्यन्ते, एवमत्रापि\Dn{} तेन ‘ञिला भूव्यास’ इत्यादिषु आकारः प्रथम एव वर्गस्थानेषु\Dn{} अष्टादशस्थानेषु यानि वर्गस्थानानि अवर्गस्थानानि च तेषु वर्गाक्षरावर्गाक्षरसङ्ख्या निरूपिता\Dn{}}
\Or{\AtKey{oA02.83-87}}{\hyperlink{eA02.83-87}{\color{Ochre}}}{\LeafS{11}यदा पुनरष्टादशव्यतिरिक्तेषु स्थानेषु सङ्ख्या कस्यचिद्विवक्षिता भवति तदा कथं करणीयमिति ? अत्राह—नवान्त्यवर्गे वा\Dn{} नवानामन्तः नवान्तः\Dn{} नवान्ते भवं नवान्त्यम्\Dn{} नवान्त्यश्चासौ वर्गश्च नवान्त्यवर्गः\Dn{} तस्मिन् नवान्त्यवर्गे वा स्वरा भवन्ति, विकल्पिता स्वरा भवन्ति\Dn{}}
\Or{\AtKey{oA02.88-89}}{\hyperlink{eA02.88-89}{\color{Ochre}}}{विकल्पश्च कस्मिंश्चित् कथमुपलक्ष्यते ? यथा ‘पुत्रच्छेद्यविकल्पा अपत्यच्छेद्यप्रकाराः,’ एवमत्रापि केनचित्प्रकारेण विकल्पिता नवान्त्यवर्गे दशमे वर्गस्थाने स्वरा भवन्ति\Dn{} यदि प्रथमे वर्गस्थाने अकारः शुद्धो विकल्पितः स एव तस्माद्वर्गस्थानाद् दशमे वर्गस्थाने अनुस्वारादिना विकल्प्यते, एवमिकारादयः स्वस्माद्वर्गस्थानाद् दशमे वर्गस्थाने, पुनरपि च यावदभीष्टं भवति तावत्तेनाप्यनुबन्धेन स्वरान् विकल्प्य सङ्ख्योपदेष्टव्या\Dn{} एतत्परिभाषाबीजमाचार्येण सङ्ख्याविवक्षूणामनुग्रहायोपदिष्टम्\Dn{} स्वशास्त्रव्यवहारस्तु लृवर्णवर्गस्थानान्नातिरिच्यते\Dn{}}
\Or{\AtKey{oA02.92-94}}{\hyperlink{eA02.92-94}{\color{Ochre}}}{वर्गाक्षराणामवर्गाक्षराणाञ्च [या] सङ्ख्या सा अक्षराभिहितत्वाद्यावन्ति वक्ष्यमाणानि गीतिकासूत्रेष्वक्षराणि तेषां सर्वेषामेव प्राप्नोति तच्चानिष्टं प्रसज्येत, तेनात्रार्थवन्ति यान्यक्षराणि तेषां सङ्ख्या न भवेदित्येतद् वक्तव्यम्\Dn{} यथा—‘युगरविभगणाः ख्युघृ’ इत्यत्र ख्युघृ-शब्दस्य सङ्ख्या इष्यते न युगरविभगणशब्दस्य\Dn{} यदि प्रतिषेधो नोच्यते तदा ख्युघृ-शब्दस्य यथा सङ्ख्या एवं युगरविभगणशब्दस्यापि प्राप्नोति\Dn{}}
\Or{\AtKey{oA02.95-97}}{\hyperlink{eA02.95-97}{\color{Ochre}}}{स तर्हि प्रतिषेधोऽवश्यं वक्तव्यः\Dn{} न वक्तव्यः\Dn{} यदि सर्वेषामेवाक्षराणां गीतिकासूत्रप्रतिबद्धानां सङ्ख्या स्यात् तदा सर्वमेवैतच्छास्त्रमनर्थकं स्यात्\Dn{}}
\Or{\AtKey{oA02.98-101}}{\hyperlink{eA02.98-101}{\color{Ochre}}}{अथ कथमस्यातीन्द्रियाणां स्फुटग्रहगत्यर्थानां प्रादुर्भावः ? ब्रह्मणः प्रसादेनेति\Dn{} एवमनुश्रूयते—अनेनाचार्येण महद्भिस्तपोभिर्ब्रह्माऽऽराधितः\Dn{} अतोऽस्य तत्प्रसादेन स्फुटग्रहगत्यर्थानां प्रादुर्भाव इति\Dn{} आह च—}
\VerseQs{\AtKey{oA02.102}}{अतीन्द्रियार्थावगतेस्तपोभिः परोपकारक्षमकाव्यदृष्टेः\Dn{}\\\relax योऽलङ्कृतेरव्ययमन्वयस्य पराशरस्यानुकृतिं चकार\DDn{}}
\Or{\AtKey{oA02.103-106}}{\hyperlink{eA02.103-106}{\color{Ochre}}}{इति\Dn{} ब्रह्मणः कुतः ? ब्रह्मा स्वयंभूः ज्ञानराशिः\Dn{} ततः सर्वासां विद्यानां प्रादुर्भावः\Dn{} अतोऽनेन लोकानुग्रहाय स्फुटग्रहगत्यर्थवाचकानि दश गीतिकासूत्राणि गणितकालक्रियागोलार्थवाचकमार्याष्टशतञ्च विनिबद्धम्\Dn{}}
\Or{\AtKey{oA02.107-108}}{\hyperlink{eA02.107-108}{\color{Ochre}}}{\LeafS{12}स्फुटग्रहगत्यर्थहेतवोऽर्थाः, तस्मात् सर्वदैव नित्याः, तेषां शब्देभ्योऽवगतिरिति शब्दबद्धाः, यथा सुवर्णकारः सुवर्णमादाय कटककेयूरकुण्डलाद्यलङ्कारं निष्पाद्य निष्पन्नमप्यलङ्कारं भङ्क्त्वाऽन्यत्वमापादयति\Dn{} अथ च सुवर्णस्य तापच्छेदनिकषादिपरीक्षणेनान्यत्वं मनागपि न भवतीत्यर्थानामपि साधुशब्दालङ्कारनानावृत्तबन्धैर्विरच्यमानानामनन्यत्वमिति\Dn{}}
\Or{\AtKey{oA02.109-110}}{\hyperlink{eA02.109-110}{\color{Ochre}}}{श्रुतावपि शतपथे बृहदारण्यके पठ्यते; तद्यथा—“पेशस्कारी पेशसो मात्रामपादायान्यन्नवतरं कल्याणतरं रूपं तनुते” इति\Dn{} एवमयमागमार्थो ब्रह्मणः सकाशादाचार्येणाधिगतः\Dn{}}
\Or{\AtKey{oA02.111-113}}{\hyperlink{eA02.111-113}{\color{Ochre}}}{अथान्ये मन्यन्ते—‘ज्योतिषामुदयमध्यास्तमयप्राप्तीन् दृष्ट्वा प्रत्यक्षानुमानाभ्यां परिच्छिद्य स्वधीविरचित’मिति\Dn{} एतच्च न\Dn{} ज्योतींषि क्षितितलं भित्वा पूर्वस्यां दिश्युद्गतानि क्रमेणाम्बरमध्यमतीत्य परस्यां दिशि क्षितितलं भित्वैव प्रविशन्तो लक्ष्यन्ते\Dn{}}
\Or{\AtKey{oA02.114-115}}{\hyperlink{eA02.114-115}{\color{Ochre}}}{एतावत्युदयास्तमयान्तरे वियत्युपलक्षणाभावात् ज्योतिषां गतिप्रमाणपरिच्छेदो दुःसम्पाद्यः, गतेश्चेयत्तापरिज्ञानाभावात् ‘एतावता कालेन इयती गतिरेतावता कालेन कियती’ति गणितकर्म न प्रवर्तते\Dn{} प्रमाणफलराश्योरपरिज्ञानादप्रवृत्तेश्च गणितकर्मणो ग्रहाणां युगभगणापरिज्ञानम्, युगभगणापरिज्ञानाद् ग्रहगतिपरिज्ञानाभावः\Dn{}}
\Or{\AtKey{oA02.116}}{\hyperlink{eA02.116}{\color{Ochre}}}{यथात्राश्वादीनां गतिः प्रत्यक्षेण देशकालाभ्यां सहोपपद्यत इत्यतो गणितकर्म प्रवर्तते, अतीन्द्रियत्वाद् ग्रहगतेर्वियत्युपलक्षणाभावात् न प्रत्यक्षेण परिच्छिद्यते, कथं तर्हि आगमादुपगतग्रहयुतिग्रहनक्षत्रयोगग्रहणादयः प्रत्यक्षीक्रियन्ते ?}
\Or{\AtKey{oA02.117-119}}{\hyperlink{eA02.117-119}{\color{Ochre}}}{अन्यच्च—ग्रहादीनि ज्योतींषि क्षितितलं भित्त्वैव पूर्वस्यां दिश्युद्गतानि क्रमेणाम्बरमध्यमतीत्य क्षितितलं भित्वैवास्तं गच्छन्तो लक्ष्यन्ते\Dn{} ज्योतिश्चक्रस्य प्रवहाक्षेपात् ज्योतिश्चक्रप्रतिबद्धाः ग्रहाः प्राङ्मुखाः स्वगत्या भ्रमन्तोऽपि लघ्व्या ज्योतिश्चक्रगत्याऽपरां दिशमासादयन्तो लक्ष्यन्ते, कुलालचक्रारूढकीटवत्\Dn{} तस्मादन्या ज्योतिश्चक्रगतिः, अन्या ग्रहगतिः प्राङ्मुखी\Dn{}}
\Or{\AtKey{oA02.120-122}}{\hyperlink{eA02.120-122}{\color{Ochre}}}{कुतः ? यस्मात् ग्रहोऽश्विन्यां दृष्टो भरण्यादिषु परस्परं प्राग्व्यवस्थितेषु नक्षत्रेषूपलक्ष्यते भचक्रे, न रेवत्यादिषु परस्परापरस्थितेषु\Dn{} तस्माज्ज्योतिश्चक्रग्रहगत्योर्भिन्नत्वादुदयास्तमयदेशान्तरप्राप्त्यनुमानमुपपद्यते\Dn{} \LeafS{13}तस्मादयमागमो ब्रह्मणः प्रसादादाचार्येणाधिगत इति\Dn{}}
\Or{\AtKey{oA02.123-125}}{\hyperlink{eA02.123-125}{\color{Ochre}}}{ग्रहस्य नक्षत्राणां च नित्यसम्बन्धात् नक्षत्राणां निश्चलत्वाद् ग्रहगत्यनुमानमित्येतच्च न\Dn{} बहूनि नक्षत्राणि तेषु ग्रहस्य पारम्पर्येण भुक्तेरनेकरूपत्वात् विक्षेपापक्रमचक्रवशाद् दक्षिणोत्तरमध्यासन्नदूरचारित्वात् ग्रहस्यैकस्मिन्नेव नक्षत्रे गतिपर्ययेणोदयास्तमयवक्रानुवक्रसम्भवाद् ग्रहगतिवैचित्र्यं, गणितेन चैकरूपा गतिरनुमीयते\Dn{} तस्मादयमागमो ब्रह्मणः प्रसादादाचार्येणाधिगत इति\Dn{}}
\Or{\AtKey{oA02.126-129}}{\hyperlink{eA02.126-129}{\color{Ochre}}}{अन्यच्च—देशान्तराक्षविशेषात् ग्रहगतिवैचित्र्यम्\Dn{} तद्यथा—लङ्कायामक्षाभावात्सर्वदैव तुल्ये रात्र्यहनी लङ्कासमीपवर्तिनां रोहणसिंहलानां च ; तत उत्तरतो दिवसस्य वृद्धिः निशाया हानिः, दक्षिणतो निशाया वृद्धिर्दिवसस्य हानिरिति\Dn{} सूर्यग्रहणमप्यक्षदेशान्तरवशात् क्वचित खण्डं, क्वचित् सकलं, क्वचिन्नैव\Dn{} चन्द्रग्रहणं चेह घटीव्यतीतायां रात्र्यां, घटिकादेशान्तरापरदेशस्थिता ग्रहीतारो दिनान्ते कथयन्ति, पूर्वतश्च याता दूरोद्गतस्य चन्द्रमसो ग्रहणं कथयन्ति\Dn{}}
\Or{\AtKey{oA02.130-134}}{\hyperlink{eA02.130-134}{\color{Ochre}}}{तस्मादुदयमध्यास्तप्राप्तिनक्षत्रयोगपर्ययादिभिर्विचित्रेयं ग्रहगतिर्देशान्तराक्षविशेषैश्चातिविचित्रत्वमापद्यमाना न शक्यतेऽनेकरूपत्वाद् गणितन्यायेनानेतुम्\Dn{} न च कश्चिदेवं प्रकाराणां देशकालपर्ययेणोपपद्यमानानां प्रतिजागरिता\Dn{} यश्च सर्वश्चिरं जीवति स वर्षशतं जीवति\Dn{} तस्यापि युगपदनेकदेशान्तराक्षविशेषान्नक्षत्रयोगपर्ययादिभिः उत्पद्यमानग्रहगतयो युगपन्न प्रत्यक्षीभवन्ति\Dn{} तस्मादयमागमो ब्रह्मणः प्रसादादाचार्येणाधिगत इति\Dn{} वक्ष्यति च—}
\VerseQs{\AtKey{oA02.136}}{सदसज्ज्ञानसमुद्रात् समुद्धृतं ब्रह्मणः प्रसादेन\Dn{}\\\relax सज्ज्ञानोत्तमरत्नं मया निमग्नं स्वमतिनावा\DDn{}}
\Or{\AtKey{oA02.137-141}}{\hyperlink{eA02.137-141}{\color{Ochre}}}{इति\Dn{}}
\Or{}{}{न केवलं ज्योतिषामयमागमो, वेदाङ्गं च\Dn{} “तस्माद् ब्राह्मणेन निष्कारणं षडङ्गो वेदोऽध्येयः” षडङ्गेषु प्रधानं ज्योतिषामयनम्\Dn{} कुतोऽस्य प्राधान्यम् ? यस्मादनधीतशिक्षादयोऽपि प्राग्गुरूपदेशाद् वेदानधीयते, न च तेषां दुरधीतं भवति\Dn{} \LeafS{14}नानधिगतज्योतिषामयना वेदोक्तान् यज्ञकालान् जानते\Dn{} अथ शिक्षया वर्णानां स्थानकरणप्रयत्नानि निरूप्यन्ते—}
\VerseQs{\AtKey{oA02.143}}{अष्टौ स्थानानि वर्णानामुरः कण्ठः शिरस्तथा\Dn{}\\\relax जिह्वामूलं च दन्ताश्च नासिकोष्ठौ च तालु च\DDn{}}
\Or{\AtKey{oA02.144-148}}{\hyperlink{eA02.144-148}{\color{Ochre}}}{इत्यादि\Dn{} वर्णा उच्चार्यमाणाः स्वैः स्वैः स्थानकरणप्रयत्नैः स्वभावत एव आस्यान्निष्क्रामन्ति, नान्यतः\Dn{} “अकुहविसर्जनीयाः कण्ठ्याः, ऋटुरषा मूर्धन्याः\Dn{}” अकुहविसर्जनीया उच्चार्यमाणा कण्ठप्रदेशादेवास्यान्निष्क्रामन्ति न मूर्ध्नः, ऋटुरषा उच्चार्यमाणा मूर्ध्न एव नान्यस्मात्प्रदेशान्तरादिति\Dn{} यस्मात्तेषां स्थानकरणप्रयत्नाः स्वभावत एव सिद्धास्तस्मात्तेषां स्थानकरणप्रयत्नो निरर्थकः\Dn{}}
\Or{\AtKey{oA02.149-151}}{\hyperlink{eA02.149-151}{\color{Ochre}}}{तथा चानधीतव्याकरणा अपि ब्राह्मणा वेदानधीयते\Dn{} न च तेषां दुरधीतं भवति\Dn{} न चानधीतज्योतिषामयना वेदोक्तान् यज्ञकालान् जानते\Dn{} व्याकरणेन किल वेदानां रक्षा क्रियते\Dn{} रक्षापि प्रजानां पार्थिवैर्दुष्टनिग्रहेण शिष्टानुग्रहेण च क्रियते\Dn{} एवं वेदानां शब्दराशित्वादसाधूनामुद्धारो निग्रहः, साधूनां शब्दानां सम्यक्कृतोऽनुग्रह इति\Dn{} एतच्च न\Dn{}}
\Or{\AtKey{oA02.156-160}}{\hyperlink{eA02.156-160}{\color{Ochre}}}{नित्या वेदाः\Dn{} तेषु शब्दराशिप्रक्षेपाणां [स्वतः सिद्धिः], दृष्टानुविधित्वात् छन्दसः\Dn{} यो यः शब्दो वेदेषु पठ्यते तस्य तस्याप्रसिद्धलक्षणस्यापि स्वयं लक्षणं साध्यं प्रत्ययप्रकृतिलोपागमवर्णविकारादिभिः\Dn{} न च ज्योतिषामयनस्यापि\Dn{} ये ये वेदे यज्ञकाला दृष्टास्ते सर्व एव ज्योतिषामयने गणितलक्षणसिद्धा एव\Dn{}}
\Or{\AtKey{oA02.161-163}}{\hyperlink{eA02.161-163}{\color{Ochre}}}{अन्यच्च—“दृष्टानुविधित्वाच्छन्दसः” इति यदि वेदेषु दृष्ट एवानुविधीयते तदा नहि किञ्चित्प्रयोजनं व्याकरणेन\Dn{} अथ ऋग्यजुःसाम्नां सर्वेषामेव प्रतिपदानिरुक्तेर्निरुक्तस्याव्यापिता\Dn{} अथ छन्दोविचितैर्ऋग्यजुःसाम्नां नित्य एव छन्दो निबद्धः\Dn{}}
\Or{\AtKey{oA02.164-168}}{\hyperlink{eA02.164-168}{\color{Ochre}}}{न च तेषामिदानीं काव्यपदपूर्वो निबद्धः क्रियते\Dn{} न चान्यूनाधिकलक्षणानां ऋग्यजुःसाम्नामिदानीमन्यथाकरणं करणम्\Dn{} एवं च बाह्वृचे श्रुतौ श्रूयते, न ह्येकेनाक्षरेण द्वाभ्यां वा ऊनानि छन्दांसि क्रियन्त इति\Dn{} न ह्येवं वेदोक्तानां यज्ञकालानामिति क्रमः श्रूयते\Dn{} \LeafS{15}न ह्याधानादिषु संस्कारेषु कालविशेषाः ज्योतिषामयनाद्विनावगम्यन्ते\Dn{} तद्यथा संस्कारेषु—}
\VerseQs{\AtKey{oA02.170}}{एवं गच्छन् स्त्रियं क्षामां मघां मूलं च वर्जयेत्\Dn{}\\\relax सुस्थ इन्दौ सुलक्षण्यां विद्वांसं पुत्रमश्नुयात्\DDn{}}
\Or{\AtKey{oA02.171-172}}{\hyperlink{eA02.171-172}{\color{Ochre}}}{इति\Dn{} तत्र मघामूलयोः प्रतिपत्तिच्छेदौ इन्दोश्च सुस्थदुःस्थतां च नानधीतज्योतिषामयना जानते\Dn{} “सा यदि गर्भं न दधीत सिंह्या श्वेतपुष्प्या उपोष्य पुष्येण मूलमुत्थाप्ये”ति. तत्र पुष्यस्य प्रतिपत्तिच्छेदौ नानधीतज्योतिषामयना जानते\Dn{} तथा च पुंसवने—“यदहः पुंसा नक्षत्रेण चन्द्रमा [युज्येत] तदहरुपवास्ये”ति\Dn{} तत्र पुंनक्षत्राणि पुनर्वसुपुष्यहस्तस्वातिश्रवणाः\Dn{} एतेषां निरुपहतानामनुकूलहतानाञ्च प्रतिपत्तिच्छेदौ नानधीतज्योतिषामयना जानते\Dn{}}
\LabS{\AtKey{oA02.177}}{अन्यच्च—}
\VerseQs{\AtKey{oA02.178}}{नामधेयं दशम्यां तद्द्वादश्यां वाऽस्य कारयेत्\Dn{}\\\relax पुण्येऽहनि मुहूर्त्ते वा नक्षत्रे वा गुणान्विते\DDn{}}
\Or{\AtKey{oA02.179-180}}{\hyperlink{eA02.179-180}{\color{Ochre}}}{इति\Dn{} अत्र पुण्यस्याह्नो, नक्षत्रस्य गुणान्वितस्य, मुहूर्तस्य वा प्रतिपत्तिच्छेदौ नानधीतज्योतिषामयना जानते\Dn{}}
\Or{\AtKey{oA02.181-182}}{\hyperlink{eA02.181-182}{\color{Ochre}}}{अन्यच्च—“उदगयन आपूर्यमाणपक्षे पुण्याहे कुमार्याः पाणिं गृह्णीयात्”, “त्रिषु त्रिषूत्तरादिषु”, “स्वातौ मृगशिरसि रोहिण्यां च” इत्यत्र उदगयनादीनामुत्तरादीनां नक्षत्राणां वधूवरयोरनुकूलानां च प्रतिपत्तिच्छेदौ नानधीतज्योतिषामयना जानते, एवमादि प्रतिशाखं संस्काराणां पुण्याहनक्षत्रमुहूर्तचोदना ज्योतिषामयनाङ्गविषयास्तद्विद्भ्य एवावगन्तव्याः, न गुरूपदेशात् सम्प्रदायाविच्छेदाद्वाऽवगन्तव्याः\Dn{} इत्यध्येयं ज्योतिषामयनम्\Dn{}}
\Or{\AtKey{oA02.183-185}}{\hyperlink{eA02.183-185}{\color{Ochre}}}{\LeafS{16}अन्यच्च—छन्दस उपाकर्मणि “अथातोऽध्यायोपाकर्म\Dn{} ओषधीनां प्रादुर्भावे श्रवणेन श्रावण्यां पौर्णमास्यां श्रावणस्य पञ्चमी हस्तेन वा” इत्यत्र श्रावणपौर्णमासीं श्रवणेन युक्तां, श्रावणस्य पञ्चमीं हस्तेन युक्तां नानधीतज्योतिषामयना जानते\Dn{} अन्यच्च— [छन्दस उत्सर्गे] “पौषस्य रोहिण्यां मध्यमायां वाष्टकायामध्यायानुत्सृजेरन्” इत्येतच्च\Dn{}}
\Or{\AtKey{oA02.186}}{\hyperlink{eA02.186}{\color{Ochre}}}{अथ नक्षत्राधानेषु “याऽसौ वैशाखस्यामावास्या तस्यामादधीत सा रोहिण्या सम्पद्यते” इत्यत्र प्रागेव रोहिण्या वैशाखस्यामावास्यायाः परिज्ञानयोग्यस्याधानद्रव्यस्यार्जनमृत्विजां च वरणम् इत्येतच्च ज्योतिषामयनाङ्गविषयं, तद्विद्भ्य एवावगन्तव्यम्, न गुरूपदेशात् सम्प्रदायाविच्छेदाद्वावगन्तव्यमित्यध्येयं ज्योतिषामयनम्\Dn{}}
\Or{\AtKey{oA02.187}}{\hyperlink{eA02.187}{\color{Ochre}}}{तथा च “कृत्तिकास्वग्निमादधीत” एवमादि नक्षत्राधानचोदनाश्च “पश्विज्या संवत्सरे [संवत्सरे], प्रावृषि आवृत्तिमुखयोर्वा” इति आवृत्तिमुखयोः प्रतिपत्तिच्छेदौ वेदिनामनधीतज्योतिषामयना [न] जानते\Dn{} अन्यच्च—“दर्शपौर्णमासाभ्यां यजेत” इत्येवमादि चोदनाश्च [श्रौत]स्मार्तेषु च कर्मसु “अपरपक्षे श्राद्धं कुर्वीतोर्ध्वं वा चतुर्थ्याम्”\Dn{}}
\VerseQs{\AtKey{oA02.189}}{अपि नः स कुले जायाद्यो नो दद्यात् त्रयोदशीम्\Dn{}\\\relax पायसं मधुसंयुक्तं वर्षासु च मघासु च\DDn{}*}
\Or{\AtKey{oA02.190-191}}{\hyperlink{eA02.190-191}{\color{Ochre}}}{इति\Dn{}}
\Or{}{}{किं बहुना, श्रौतस्मार्तविषयाणां तिथिनक्षत्रविषयाणां कर्मणां नित्यानां काम्यानां च न ज्योतिषामयनाद्विना समारम्भः, इत्यध्येयं ज्योतिषामयनम्\Dn{}}
\Or{\AtKey{oA02.192-193}}{\hyperlink{eA02.192-193}{\color{Ochre}}}{लोकश्च तिथिनक्षत्रमुहूर्तविषयाणां [सम्बन्धेनैव] शुभेषु कार्येषु प्रवर्तते\Dn{} तथा च पुष्पफलपाणिः सर्व एव दैवज्ञमुपेत्य पृच्छति—‘कदा मे किं भविष्यति ? कदाऽहं कृष्यादिकर्मणि प्रवर्ते ? कदाहं दैवज्ञकेनोपतिष्ठे ? कदाऽहमध्वानं प्रपद्ये ? कदा राजानं पश्यामि ? इहस्थस्य शुभं मे भविष्यति आहोस्विदन्यस्थानगतस्य ? केन कर्मणा प्रवृत्तस्य मे फलं भविष्यति ?’ इत्येतद् दैवज्ञादवगतार्थः सर्व एव शुभेषु कार्येषु प्रवर्तते\Dn{}}
\Or{\AtKey{oA02.194}}{\hyperlink{eA02.194}{\color{Ochre}}}{\LeafS{17}अशुभेष्वपि—‘कदा परदेशं दिधक्षुरहं प्रवर्ते ? कदा वैरिणो विनाशाय प्रतिष्ठे ? कदा गजाश्वहरणं [विदधे] ? कदा पुरं ग्रामं वा घातयामि ?’ एतच्च दैवज्ञादवगत्य सर्वः प्रवर्तते\Dn{} म्लेच्छादयोऽपि च शकुननिमित्तस्वप्नबलादेव कार्येषु प्रवर्तन्ते\Dn{} यस्य च यत् किञ्चिच्छुभं भवति स ब्रवीति ‘शुभनक्षत्रमुहूर्तेष्वहमागतो’, यस्य वा यत्किञ्चित् स्खलितं भवति स ब्रवीति—‘मम नक्षत्रपीडा वर्तते, नानुकूला ग्रहाः’ इति\Dn{}}
\Or{\AtKey{oA02.197}}{\hyperlink{eA02.197}{\color{Ochre}}}{तथा च हस्तिशिक्षाविदः स्वशास्त्रोक्ततिथिनक्षत्रेष्वेव पारिबन्धादिहस्तिकर्मसु प्रवर्तन्ते\Dn{}}
\VerseQs{\AtKey{oA02.198}}{पक्षच्छिद्रेषु तिथयो ये यस्य -रवो मता\Dn{}}
\Or{\AtKey{oA02.199}}{\hyperlink{eA02.199}{\color{Ochre}}}{तेषु तेषु पारिप्रवेशबन्धं च परिवर्जयन्ति\Dn{}}
\VerseQs{\AtKey{oA02.200}}{नक्षत्रं हस्तिनां प्राह स्वयमेव प्रजापतिः\Dn{}\\\relax हस्तहस्तविशुद्धो हि हस्तिनां कर्म कीर्त्यते\DDn{}}
\Or{\AtKey{oA02.201-202}}{\hyperlink{eA02.201-202}{\color{Ochre}}}{इत्यादि\Dn{} तथा च अश्वशिक्षायाम्—}
\VerseQs{\AtKey{oA02.203}}{अश्विन्यां रेवतौ पुष्ये पुनर्वस्वोश्च कारयेत्\Dn{}\\\relax वाजिनां सर्वकर्माणि स्वातौ वारुणहस्तयोः\DDn{}}
\Or{\AtKey{oA02.204-205}}{\hyperlink{eA02.204-205}{\color{Ochre}}}{इति\Dn{} तथा च विषतन्त्रे—}
\VerseQs{\AtKey{oA02.206}}{कृत्तिकासु विशाखासु मघासु भरणीषु च\Dn{}\\\relax सार्पे मूले तथार्द्रायां सर्पदष्टो न जीवति\DDn{}}
\Or{\AtKey{oA02.207-209}}{\hyperlink{eA02.207-209}{\color{Ochre}}}{\LeafS{18}आविद्धम्लेच्छादयोऽपि च न शुभतिथिनक्षत्रमुहूर्तानुल्लङ्घ्य प्रवर्तन्ते\Dn{} तथा क्षुतरुदिताक्रुष्टप्रत्यस्खलितश्रवणं परिहरन्ति\Dn{} तृणकाष्ठभारलवणास्थिमत्तोन्मत्तक्लीबाहिदर्शनं परिहरन्ति\Dn{} सितकुसुमस्वादुफलेक्षुवंशा[म्बर]स[म]लङ्कृतस्त्रीपूर्णकुम्भादिदर्शनमभिनन्दन्ति\Dn{} इत्यध्येयं ज्योतिषामयनं लोकानुग्रहाय\Dn{} इत्येवमिदं प्रथमं गीतिकासूत्रम्\DDn\,२\DDn{}}
\OrVerse{o-s2}{श्लोकः ३}{ग्रहभगणाः}
\Or{\AtKey{oA03.1}}{\hyperlink{eA03.1}{\color{Ochre}}}{ग्रहाणां युगभगणप्रदर्शनायार्यामाह—}
\VerseAs{\AtKey{oA03.2}}{युगरविभगणाः ख्युघृ शशि\\\relax चयगियिङुशुछ्लृ कु ङिशिबुण्लृष्खृ प्राक्\Dn{}\\\relax शनि ढुङ्विघ्व गुरु ख्रि-\\\relax च्युभ कुज भद्लिझ्नुखृ भृगुबुधसौराः\DDn\,३\DDn{}}
\Or{\AtKey{oA03.3-5}}{\hyperlink{eA03.3-5}{\color{Ochre}}}{अस्याः पदानि—युगरविभगणाः, ख्युघृ अविभक्तिको निर्देशः, शशि अविभक्तिक एव, चयगियिङुशुछ्लृ अविभक्तिकः, कु अविभक्तिक एव, ङिशिबुण्लृष्खृ अविभक्तिकः, प्राक्, शनि, ढुङ्विघ्व, गुरु, ख्रिच्युभ, कुज, भद्लिझ्नुखृ, एतानि शन्यादीन्यपि च पदानि अविभक्तिकनिर्दिष्टान्येव\Dn{} अविभक्तिकनिर्देशा अन्यत्रापि दृश्यन्ते ‘अइउण् ऋलृक्’, ‘सर्वविश्वे’त्यादिषु च\Dn{} भृगुबुधसौराः\Dn{}}
\Or{\AtKey{oA03.6-8}}{\hyperlink{eA03.6-8}{\color{Ochre}}}{[युगरविभगणाः]\Dn{} युगे रविभगणाः युगरविभगणाः, युगस्य वा रविभगणाः युगरविभगणाः\Dn{} युगं कालक्रियापादे वक्ष्यते\Dn{} अथात्र द्वन्द्वनिर्देशः कस्मान्न भवति ?—युगं च रविभगणाश्च युगरविभगणाः, युगं ख्युघृ रविभगणाः ख्युघृ इति\Dn{} एवं च सति द्वन्द्वनिर्देशे यत्तत् कालक्रियापादे वक्ष्यते, तदेव न वक्तव्यं भवति\Dn{}}
\Or{\AtKey{oA03.11-15}}{\hyperlink{eA03.11-15}{\color{Ochre}}}{सत्यम्, किन्तु त्रैराशिकं न सिद्ध्यति\Dn{} सप्तमीसमासे षष्ठीसमासे वा क्रियमाणे त्रैराशिकं सिद्धम्\Dn{} यदि दिवससङ्ख्ये वर्षसङ्ख्ये वा युगे यथानिर्दिष्टा ग्रहभगणा लभ्यन्ते तदा अस्मिन्निर्दिष्टे कियन्त इति तत्कालमध्यमग्रहभगणादयो लभ्यन्ते\Dn{} षष्ठीसमासे च यद्यस्य दिवससङ्ख्यस्य वर्षसङ्ख्यस्य युगस्य यथानिर्दिष्टा ग्रहभगणा लभ्यन्ते, अस्येष्टस्य कियन्त इति मध्यमग्रहभगणादिसिद्धिः\Dn{} \LeafS{19}द्वन्द्वे पुनर्नैतत् सिद्ध्यति\Dn{}}
\Or{\AtKey{oA03.16-20}}{\hyperlink{eA03.16-20}{\color{Ochre}}}{असौ चात्र युगभगणशब्दः सर्वत्र अधिकारार्थे प्रयुज्यते\Dn{} अधिकारे च यथा युगरविभगणा एवं युगे शशिभगणा इत्यादि\Dn{} अन्यथा कस्मिन् काले कस्य वा कालस्य एते ग्रहभगणा इत्येतन्न निर्दिष्टं भवति\Dn{} तस्मात् षष्ठीसप्तमीसमासाभ्यामन्यतरेण व्याख्येयम्, अर्केणैव ग्रहाणां युगप्रसिद्धेः\Dn{} उक्तं च—}
\VerseQs{\AtKey{oA03.21}}{विशिष्टदेशकालार्कभादिपर्याययोगजः\Dn{}\\\relax कालो ग्रहाच्च सदसद्वर्गः स्याद् व्यावहारिकम्\DDn{}}
\Or{\AtKey{oA03.22-23}}{\hyperlink{eA03.22-23}{\color{Ochre}}}{इति\Dn{} उत्तरत्राप्यधिकारार्थं रवियुगभगणशब्दः सम्बन्धनीयः, रवियुगे शशिभगणाः रवियुगस्य वा इति\Dn{}}
\Or{\AtKey{oA03.24-27}}{\hyperlink{eA03.24-27}{\color{Ochre}}}{कथमिदम् ? [रवियुगभगणा इति] पाठान्तरेऽपि द्वन्द्वनिर्देशात् षष्ठीसप्तम्यर्थो दुर्लभो भवेदधिकारश्च\Dn{} एवं तर्हि एकशेषनिर्देशोऽत्र प्रतिपत्तव्यः, रवियुगभगणाश्च रवियुगभगणाश्च रवियुगभगणा इति\Dn{} एकेन रवियुगभगणशब्देन रवियुगभगणाश्च रवियुगभगणप्रमाणसंसिद्धिर्द्वितीयेन षष्ठीसप्तमीसमासाभ्यां त्रैराशिकसिद्धिरिति\Dn{} यद्येवं युगरविभगणशब्देनाप्ययमर्थः शक्यते ज्ञातुं, न किञ्चित् पाठान्तरे प्रयोजनम्\Dn{}}
\Or{\AtKey{oA03.28-32}}{\hyperlink{eA03.28-32}{\color{Ochre}}}{युगरविभगणाः कियन्तः ? उच्यन्ते—ख्युघृ\Dn{} उकारवर्गस्थाने अयं खकारः यकारश्च, तेन उकारवर्गस्थाने द्वात्रिंशत्\Dn{} घृ ऋकारवर्गस्थाने घकारः, तेन तस्मिन् स्थाने चत्वारि\Dn{} एवमेकत्र त्रिचत्वारिंशल्लक्षा विंशतिसहस्राणि\Dn{} अङ्कैरपि ४३२००००\Dn{}}
\Or{\AtKey{oA03.33-36}}{\hyperlink{eA03.33-36}{\color{Ochre}}}{शशि चयगियिङुशुछ्लृ\Dn{} प्रकृताधिकारयुगभगणसंयोगेन शशिशब्दो व्याख्येयः—युगशशिभगणाः\Dn{} अत्रापि तावेव समासौ\Dn{} युगशशिभगणाः चयगियिङुशुछ्लृ\Dn{} पूर्ववदेव वर्गावर्गस्थानेषु सङ्ख्या स्थापनीया\Dn{} रसाग्निरामदहनेष्वद्रिशैलशिलीमुखाः\Dn{} अङ्कैरपि ५७७५३३३६\Dn{}}
\Or{\AtKey{oA03.40-41}}{\hyperlink{eA03.40-41}{\color{Ochre}}}{कु ङिशिबुण्लृष्खृ\Dn{} तथैव युगकुभगणाः तथैव स्वस्थानेऽपि विनिवेशिताः, खाम्बरेष्वद्रिरामाश्वियमाष्टतिथयः, १५८२२३७५००\Dn{}}
\Or{\AtKey{oA03.42-43}}{\hyperlink{eA03.42-43}{\color{Ochre}}}{\LeafS{20}भचक्रप्रतिबद्धानि नक्षत्राणि तस्य भचक्रस्य प्रवहाक्षेपवशादपरां दिशमासादयन्ति\Dn{} नक्षत्राणि [भुवं] ग्रहवत् स्वगत्या प्राङ्मुखीं भ्रमन्तीमिव पश्यन्तीत्यनया युक्त्या भुवो भगणनिर्देशः\Dn{}}
\Or{\AtKey{oA03.44-47}}{\hyperlink{eA03.44-47}{\color{Ochre}}}{प्राक्\Dn{} य एते ग्रहाः विवस्वदादयः प्राङ्मुखा भ्रमन्ति\Dn{} यद्यपि भपञ्जरप्रवहाक्षेपादपगच्छन्ति दिशं, तथाप्येते स्वगत्या प्राङ्मुखमेव गच्छन्ति\Dn{} अल्पत्वाद् गतेः कालान्तरेण प्राचीं दिशमासादयन्तो लक्ष्यन्ते, कुलालचक्रस्थकीटवत्\Dn{} यद्येते प्राग्गतयो न स्युः, तदा अश्विन्यां दृष्टो [ग्रहः] भरण्यां नोपलक्ष्येत\Dn{} यद्येते अपराभिमुखाः स्युः, तदा अश्विन्यां दृष्टा रेवत्यामुपलक्ष्येरन्\Dn{} तस्मादेते प्राङ्मुखा एव भ्रमन्तीत्यतः ‘प्रागि’ति\Dn{}}
\Or{\AtKey{oA03.51-54}}{\hyperlink{eA03.51-54}{\color{Ochre}}}{किं पुनर्भभगणोपदेशे प्रयोजनमित्याह—‘रविभूयोगाः [भूदिवसाः]’, इति भूदिवसानयनम्\Dn{} नैतदस्ति, प्रकारान्तरनिष्पन्नत्वात् कुदिवसानाम्\Dn{} यद्यप्ययमेव कुदिवसप्रतिपत्तेरुपायः स्यात् तथाप्युपदेशगौरवान्न युज्यते\Dn{} का उपदेशगुरुता ? उच्यते—‘कु ङिशिबुण्लृष्खृ’ इति कुभगणोपदेशः, ‘रविभूयोगा भूदिवसा’ इति भूदिवसोपदेशः\Dn{}}
\Or{\AtKey{oA03.55-58}}{\hyperlink{eA03.55-58}{\color{Ochre}}}{कथं तर्ह्यभिधीयते ? उच्यते—भूदिवसप्रमाणनिर्देशः\Dn{} एवं लघुतरप्रकारः\Dn{} तस्मान्नैकं प्रयोजनं उपदेशस्यैतावतः कारणं भवितुमर्हति\Dn{} अन्यदपि प्रयोजनान्तरमस्तीत्याह\Dn{}}
\Or{\AtKey{oA03.59-61}}{\hyperlink{eA03.59-61}{\color{Ochre}}}{तद्यथा—कलियातभूभगणैः सर्व एव ग्रहाः मीनमेषसन्ध्युदयकालावधयः आनीयन्ते\Dn{} कलि[यात]रविमण्डलाहर्गणसमास [एव] कलियातभूभगणाः\Dn{} तैस्त्रैराशिकम्—यदि युगप्रसिद्धभूभगणैः इष्टग्रहभगणाः मीनमेषसन्धिप्रारब्धाः प्राप्यन्ते, तदा कलियातभूभगणैः कियन्त इति इष्टग्रहभगणादयः\Dn{}}
\Or{\AtKey{oA03.62-63}}{\hyperlink{eA03.62-63}{\color{Ochre}}}{अथवा सूर्योदयकालावधेरेव ग्रहा आनीयन्ते\Dn{} कथम् ? रविभगणा याताहर्गणे क्षिप्त्वा तद्दिवससूर्यराश्यादींश्चाधो विन्यस्य इष्टग्रहभगणैः क्रमेण संगुणय्य स्वच्छेदैः षष्ट्यादिभिर्भक्त्वा उपर्युपर्यारोप्य तथैव भूभगणैर्विभजेत्, लब्धमिष्टग्रहमण्डलानि\Dn{} शेषं द्वादशादिगुणितं कृत्वा तदवशिष्टम् [अधोऽधः] प्रक्षिप्य तथैव चापहृते राश्यादयः\Dn{}}
\Or{\AtKey{oA03.65}}{\hyperlink{eA03.65}{\color{Ochre}}}{अथवा, रविमण्डलाहर्गणयोगं द्वादशभिः संगुणय्य रवियातराशयः प्रक्षिप्यन्ते, त्रिंशता भागानित्यादि कर्म कृत्वा खखषड्घनच्छेदराशिं निधाय त्रैराशिकं—यदि युगभूभगणैः अभीष्टग्रहभगणा लभ्यन्ते, तदा खखषड्घनभागहारभूभगणैः कियन्तः ? तेन खखषड्घनगुणितयुगभूभगणैर्भागे हृते भगणादिलब्धिः\Dn{}}
\Or{\AtKey{oA03.66}}{\hyperlink{eA03.66}{\color{Ochre}}}{\LeafS{21}अथवा, राश्यादिगुणकारसंवर्ग[१२×३०×६०]-खखषड्घन[२१६००]योर्गुणकारभागहारयोस्तुल्यत्वात् नष्टयोरभीष्टग्रहभगणगुणितभूभगणलिप्तानां युगभूभगणा एव भागहारः, फलमभीष्टग्रहलिप्ताः\Dn{}}
\Or{\AtKey{oA03.67-68}}{\hyperlink{eA03.67-68}{\color{Ochre}}}{शनि ढुङ्विघ्व\Dn{} पूर्ववच्छनियुगभगणा ढुङ्विघ्व, कृतरसेष्वङ्गमनवः, अङ्कैरपि १४६५६४\Dn{} गुरु ख्रिच्युभ\Dn{} पूर्ववदेव, कृताश्वियमाब्धिरसाग्नयः, अङ्कैरपि ३६४२२४\Dn{} तथैव कुज भद्लिझ्नुखृ, वेदाश्विवसुरसरन्ध्रयमाश्विनः, अङ्कैरपि २२९६८२४\Dn{}}
\Or{\AtKey{oA03.72-77}}{\hyperlink{eA03.72-77}{\color{Ochre}}}{भृगुबुधसौराः\Dn{} भृगुश्च बुधश्च भृगुबुधौ, तयोः सौराः\Dn{} सूर्यस्य इमे सौराः\Dn{} के ? भगणाः\Dn{} भृगुबुधयोः सौराः, भृगुबुधसौराः\Dn{} सूर्यस्य ये भगणाः त एव शुक्रबुधयोरपि ख्युघृ-सङ्ख्या इति\Dn{} एतेषां युगभगणानामुत्पत्तिप्रत्याख्यानं ‘क्षितिरवियोगाद्दिनकृद्’ इत्यस्यां कारिकायां व्याख्यास्यामः\Dn{} एवं द्वितीया गीतिः\DDn\,३\DDn{}}
\OrVerse{o-s3}{श्लोकः ४}{उच्चपातभगणाः कालारम्भश्च}
\Or{\AtKey{oA04.1}}{\hyperlink{eA04.1}{\color{Ochre}}}{ग्रहोच्चयुगभगणप्रतिपादनायाह—}
\VerseAs{\AtKey{oA04.2}}{चन्द्रोच्च र्जुष्खिध बुध\\\relax सुगुशिथृन भृगु जषबिखुछृ शेषार्काः\Dn{}}
\Or{\AtKey{oA04.3}}{\hyperlink{eA04.3}{\color{Ochre}}}{चन्द्रोच्च, र्जुष्खिध, बुध, सुगुशिथृन, भृगु, जषबिखुछृ, एतेषाम् अविभक्तिको निर्देशः, शेषार्काः\Dn{}}
\Or{\AtKey{oA04.4-7}}{\hyperlink{eA04.4-7}{\color{Ochre}}}{अत्राप्यधिकृतयुगभगणसंयोगेनैव व्याख्येयम्\Dn{} चन्द्रोच्चस्य युगभगणाः चन्द्रोच्चयुगभगणाः, र्जुष्खिध नवेन्दुयमाष्टवस्वब्धयः, अङ्कैरपि ४८८२१९\Dn{} बुध एवं बुधोच्चयुगभगणाः सुगुशिथृन खाश्व्यम्बरमुनिरामरन्ध्राद्रिशशिनः, अङ्कैरपि १७९३७०२०\Dn{} भृगु तथैव भृगूच्चयुगभगणाः जषबिखुछृ वस्वष्टाग्नियमाश्विशून्याद्रयः, अङ्कैरपि ७०२२३८८\Dn{}}
\Or{\AtKey{oA04.8-9}}{\hyperlink{eA04.8-9}{\color{Ochre}}}{\LeafS{22}अत्रायं भृगुशब्दः, आहोस्विद् भृगुजशब्दः ? भृगुर्नाम भगवान् महर्षिस्तस्य पुत्रः शुक्रस्तस्य ये भगणा निर्दिश्यन्ते; तेन भृगुज इति, अथवा भार्गव इति निर्देश्यः\Dn{} यद्ययं भृगुजशब्दः, तदा षबिखुछृ इत्येते भगणाः प्राप्नुवन्ति, जषबिखुछृ इत्येते चेष्यन्ते\Dn{}}
\Or{\AtKey{oA04.10-12}}{\hyperlink{eA04.10-12}{\color{Ochre}}}{कथं तर्ह्यत्र भृगुशब्द एव विज्ञेयः, यदुत भृगुजशब्दः ? भृगुशब्द एव विज्ञायते\Dn{} कुतः ? अन्यत्र भृगुजशब्दस्याश्रवणात्\Dn{} अत्र शास्त्रे भृगुजशब्देन न क्वचिच्छुक्र आचार्येण निर्दिष्टः\Dn{}}
\Or{\AtKey{oA04.13-16}}{\hyperlink{eA04.13-16}{\color{Ochre}}}{तेन तर्हि भृगुशब्देन भृगुगुरुबुधशनि इत्यादि यद्यप्युच्यते, भार्गवशब्देन निर्देशः कर्तव्यो, न भृगुशब्देन, भृगोरपत्यं भार्गव इति\Dn{} नैष दोषः; भृगोरपत्यं भृगुरित्यपि भवति, ‘यथा बभ्रुः, मण्डुः, लमकः’ इति\Dn{} बभ्रोरपत्यं बाभ्रव्य इत्यादि वक्तव्ये बभ्रुरित्युच्यते, एवं माण्डव्यो मण्डुः\Dn{} तथैव भार्गवो भृगुः\Dn{}}
\Or{\AtKey{oA04.17-23}}{\hyperlink{eA04.17-23}{\color{Ochre}}}{शेषार्काः\Dn{} निर्दिष्टेभ्यो येऽन्ये ते शेषाः, ते च शनिगुरुभौमाः\Dn{} तेषां शेषाणाम्\Dn{} अर्कस्य इमे आर्काः\Dn{} के ? भगणाः\Dn{} शेषाणामार्काः, शेषार्काः\Dn{} ‘ख्युघृ’तुल्या एवोच्चभगणाः शनिगुरुभौमानाम्\Dn{}}
\Or{\AtKey{oA04.24-25}}{\hyperlink{eA04.24-25}{\color{Ochre}}}{यतः सूर्यादयो विग्रहवन्तः परिभ्रमन्तो राशिषु उपलक्ष्यन्ते, तेन तेषां भगणाः कीर्त्यन्ते\Dn{} एते पुनः शश्युच्चादयो नैव लक्ष्यन्ते; तेषां कथं भगणा भवन्ति, अलक्ष्यमाणत्वादिति ? अत्रोच्यते—अत्र चन्द्रादीनामेव [स्वोच्चस्थितानाम् भगणाः]\Dn{}}
\Or{\AtKey{oA04.26-31}}{\hyperlink{eA04.26-31}{\color{Ochre}}}{अथवा स्फुटग्रहगतिरत्र साध्यते\Dn{} तस्याः साधनोपायाः मध्यमः, शीघ्रो, मन्दः, परिधयो, ज्या इत्यादयः\Dn{} सा च स्फुटा ग्रहगतिरेतैः उपायैः साधयितुं शक्यते, नान्यथा\Dn{} यथा प्रकृतिप्रत्ययलोपागमवर्णविकारादिभिः उपायैः साधुशब्दः साध्यते, एवमत्रापि\Dn{} तस्मादुपाया उपेयसाधकाः\Dn{} तेषां न नियमः\Dn{} उक्तञ्च—}
\VerseQs{\AtKey{oA04.33}}{उपादायाऽपि ये हेयास्तानुपायान् प्रचक्षते\Dn{}\\\relax उपायानां च नियमो नावश्यमवतिष्ठते\DDn{}}
\Or{\AtKey{oA04.34-35}}{\hyperlink{eA04.34-35}{\color{Ochre}}}{इति\Dn{} तस्मादुपायमात्रत्वान्न दोषः\Dn{}}
\Or{\AtKey{oA04.36}}{\hyperlink{eA04.36}{\color{Ochre}}}{\LeafS{23}अथ पातभगणप्रदर्शनार्थमाह—}
\VerseAs{\AtKey{oA04.37}}{बुफिनच पातविलोमा}
\Or{\AtKey{oA04.38-39}}{\hyperlink{eA04.38-39}{\color{Ochre}}}{अधिकृतयुगभगणसंयोगाद्युगपातविलोमभगणाः\Dn{} बुफिनच रसाश्वियमदस्राग्नियमाः, अङ्कैरपि २३२२२६; एते भगणाः\Dn{} पातस्य विलोमा विपरीतगतिः प्रसिद्धा, तेनात्रानुलोमगतिजिज्ञासुभिर्मण्डलाद्विशोध्यते, तस्य पातस्यानुलोमगतिर्भवति\Dn{} सा चन्द्राद्विशोध्यते\Dn{} तस्मात् पातविशुद्धशेषाच्चन्द्रमसः क्षेपः साध्यते\Dn{}}
\Or{\AtKey{oA04.43-45}}{\hyperlink{eA04.43-45}{\color{Ochre}}}{यद्येतावता प्रयोजनेन पातो मण्डलाच्छोध्यानुलोमः क्रियते अत्र, तर्हि महाप्रयासः—पातो मण्डलाच्छोध्यः, स चन्द्रादिति\Dn{} कथं तर्हि ? य एव करणागतपातश्चन्द्रमसि क्षिप्यते, विलोमत्वादपचयः क्षेप इति\Dn{} तस्मादुत्तरो दक्षिणो वा विक्षेपः साध्यते\Dn{}}
\Or{\AtKey{oA04.46-48}}{\hyperlink{eA04.46-48}{\color{Ochre}}}{किमयं चन्द्रमसः पात उच्यते, ननु च सर्वेषामेवायमिति ? नहि, पारिशेष्याच्चन्द्रस्यैवायं पातः, ग्रहाणां पाता वक्ष्यन्ते ‘नवराषह’ इति\Dn{} तस्मात्परिशिष्टश्चन्द्रस्यैवायम्\Dn{} ननु सूर्योऽप्यन्योऽस्ति ? तस्य विक्षेपाभावात् पाताभावः\Dn{}}
\Or{\AtKey{oA04.49-50}}{\hyperlink{eA04.49-50}{\color{Ochre}}}{एते ग्रहोच्चपातभगणाः कस्मिन् काले, कस्मिन् देशे, कस्माज्ज्योतिश्चक्रप्रदेशात् प्रवृत्ता इत्येतन्न ज्ञायते\Dn{} अतस्तत्प्रदर्शनार्थमाह—}
\VerseAs{\AtKey{oA04.51}}{बुधाह्न्यजार्कोदयाच्च लङ्कायाम्\DDn\,४\DDn{}}
\Or{\AtKey{oA04.52}}{\hyperlink{eA04.52}{\color{Ochre}}}{बुधाह्नि, अजार्कोदयात्, च, लङ्कायाम्\Dn{}}
\Or{\AtKey{oA04.53-54}}{\hyperlink{eA04.53-54}{\color{Ochre}}}{बुधस्याहः बुधाहः, तस्मिन् बुधाह्नि\Dn{} ननु च ‘राजाहस्सखिभ्यष्टच्’ इति समासान्ते कृते बुधाहे इति भवितव्यम्\Dn{}}
\Or{\AtKey{oA04.55-59}}{\hyperlink{eA04.55-59}{\color{Ochre}}}{नैष दोषः, समासान्तविधेरनित्यत्वात्\Dn{} अनित्यः समासान्तविधिः, कस्मिंश्चिद् भवति कस्मिंश्चिन्न भवतीति\Dn{} तेन बुधाह्नीत्यपि भवति\Dn{} बुधदिवसे बुधादिवारोऽनन्तरकृतयुगप्रवृत्तौ\Dn{} तेन बुधादिवारात् कृतयुगाद्यहर्गणो गण्यते\Dn{}}
\Or{\AtKey{oA04.60-64}}{\hyperlink{eA04.60-64}{\color{Ochre}}}{अजार्कोदयात् अजो मेषः\Dn{} अर्कस्य उदयः अर्कोदयः\Dn{} अजश्च अर्कोदयश्च अजार्कोदयः\Dn{} ‘सर्वो द्वन्द्वो विभाषायाम् एकवद् भवति’ इत्येकवद्भावः\Dn{} तस्मादजार्कोदयात्, मेषादेरर्कोदयाच्च\Dn{}}
\Or{\AtKey{oA04.65-67}}{\hyperlink{eA04.65-67}{\color{Ochre}}}{मेषादेः भगणप्रदेशात् सूर्योदयाच्च लङ्कायामेते ग्रहाः स्वान् स्वान् भगणान् भोक्तुमारब्धाः\Dn{} मेषादेर्यस्मादेते प्रवृत्तास्तस्मादेषु ग्रहेषु न क्षेपो नापचयः\Dn{} यस्मात् सूर्योदयात् तस्मादर्धरात्र्यादिषु कालविशेषेषु यथेष्टं स्वभोगैः सञ्चालनम्, यतो लङ्कायां ततोऽन्येषु देशेषु देशान्तररेखायाः पूर्वतोऽपरतो व्यवस्थितेषु देशान्तरफलापचयः क्षेपश्च\Dn{} \LeafS{24}चकार एतानेवार्थान् समुच्चिनोति\Dn{} बुधाह्नि अर्कोदयात् लङ्कायामिति\Dn{} एवं तृतीया गीतिः\DDn\,४\DDn{}}
\OrVerse{o-s4}{श्लोकः ५}{काहः}
\Or{\AtKey{oA05.1}}{\hyperlink{eA05.1}{\color{Ochre}}}{कल्पयुगमन्वन्तराणां गतागतप्रतिपादनायाह—}
\VerseAs{\AtKey{oA05.2}}{काहो मनवो ढ मनुयु-\\\relax गाः श्ख गतास्ते च मनुयुगाः छ्ना च\Dn{}\\\relax कल्पादेर्युगपादा\\\relax ग च गुरुदिवसाच्च भारतात्पूर्वम्\DDn\,५\DDn{}}
\Or{\AtKey{oA05.3}}{\hyperlink{eA05.3}{\color{Ochre}}}{काहः, मनवः, ढ इत्यविभक्तिको निर्देशः, मनुयुगाः, श्ख अयमप्यविभक्तिक एव, गताः, ते, च अविभक्तिकः, मनुयुगाः, छ्ना [अविभक्तिकः], च, कल्पादेः, युगपादाः, ग अविभक्तिक एव, च, गुरुदिवसात्, च, भारतात्, पूर्वम्\Dn{}}
\Or{\AtKey{oA05.4-8}}{\hyperlink{eA05.4-8}{\color{Ochre}}}{क इति प्रजापतेराख्यानम्\Dn{} कस्य अहः काहः, ब्रह्मदिवस इत्यर्थः\Dn{} तस्य काहस्य कियत् प्रमाणमिति आह—मनवो ढ\Dn{} चतुर्दश मनवः काहस्य प्रमाणम्\Dn{} ब्रह्मणो दिवसे चतुर्दश मनवः परिवर्तन्ते\Dn{}}
\Or{\AtKey{oA05.9-10}}{\hyperlink{eA05.9-10}{\color{Ochre}}}{एकैकस्य मनोः कियत् कियदन्तरमिति आह—मनुयुगाः श्ख\Dn{} द्वासप्ततियुगानि मनोः मनोरन्तरम्\Dn{}}
\Or{\AtKey{oA05.11-12}}{\hyperlink{eA05.11-12}{\color{Ochre}}}{अत्र कथमुच्यते तद्द्वासप्ततियुगानि मनोरन्तरमिति\Dn{} अन्ये पुनरन्यथा मन्यन्ते— तदेकसप्ततिगुणं मन्वन्तरमिहोच्यते\Dn{}}
\Or{}{}{इति\Dn{} एकसप्ततिश्चतुर्युगानि मनोरन्तरम्\Dn{} अत्र कथम् ? उच्यते—य एवं मन्यन्ते तेषां पूर्वापरविरोधः\Dn{} एकसप्ततिश्चतुर्युगानि मनोरन्तरमित्युक्त्वा त एवं पुनरप्याह— सहस्रयुगपर्यन्तमहर्यद् ब्रह्मणो विदुः\Dn{}}
\Or{}{}{रात्रिं युगसहस्रान्तां तेऽहोरात्रविदो जनाः\DDn{}}
\Or{}{}{\LeafS{25}इति\Dn{}}
\Or{\AtKey{oA05.20-23}}{\hyperlink{eA05.20-23}{\color{Ochre}}}{तत्र एकसप्ततिश्चतुर्दशभिर्गुणितानि नैव युगसहस्रं भवति\Dn{} तस्मादुच्यते पूर्वापरविरोधः\Dn{} यद्येकसप्ततिर्मनोरन्तरं, कथं चतुर्दशमन्वन्तराणि युगसहस्रं भवति ? अस्माकं तु द्वासप्ततिश्चतुर्युगानि मनोरन्तरम्\Dn{} अष्टोत्तरं सहस्रं ब्राह्मो दिवस इति एतदुपपन्नम्\Dn{}}
\Or{\AtKey{oA05.24-27}}{\hyperlink{eA05.24-27}{\color{Ochre}}}{तेषु मनुषु चतुर्दशसु कियन्तो मनवो व्यतिक्रान्ता इत्याह—गतास्ते च\Dn{} गता च-सङ्ख्या, षडित्यर्थः\Dn{} सप्तमस्य मनोः कियन्ति युगानीत्याह—मनुयुगाः छ्ना\Dn{} मनोः सप्तमस्य व्यतीतानि सप्तविंशतिर्युगानि\Dn{} अष्टाविंशतितमस्य युगस्य पादा व्यतीता ग त्रिसङ्ख्याः कृतत्रेताद्वापरसंज्ञिताः\Dn{} च पादपूरणे\Dn{} गुरुदिवसाच्च भारतात् पूर्वम्\Dn{}}
\Or{\AtKey{oA05.31-35}}{\hyperlink{eA05.31-35}{\color{Ochre}}}{गुरोर्दिवसः गुरुदिवसः, तस्मात् गुरुदिवसात्, भारताच्च पूर्वम्\Dn{} गुरुदिवसेनोपलक्षितात् भारतात् पूर्वमिति सामान्येनाभिहितत्वात् कलियुगादेः पूर्वमिति व्याख्येयम्\Dn{} अन्यथा पूर्वशब्दादतिरिच्यते\Dn{} एते मनवः, एतानि च युगानि, एते च युगपादाः व्यतिक्रान्ताः\Dn{} चकार एतानेवार्थान् समुच्चिनोति\Dn{}}
\Or{\AtKey{oA05.36-37}}{\hyperlink{eA05.36-37}{\color{Ochre}}}{अत्रैतत् प्रष्टव्यम्—किमेतानि युगानि युगपादाश्च तुल्यप्रमाणा आहोस्विद्भिन्नप्रमाणा इति ? केचिदाहुः भिन्नप्रमाणा इति\Dn{} तद्यथा—}
\VerseQs{\AtKey{oA05.38}}{चत्वार्याहुः सहस्राणि [वर्षाणां यत्कृतं युगम्]\Dn{}\\\relax तस्य तावच्छती सन्ध्या सन्ध्यांशश्च तथाविधः\DDn{}}
\VerseQs{\AtKey{oA05.39}}{इतरेषु ससन्ध्येषु ससन्ध्यांशेषु च त्रिषु\Dn{}\\\relax एकापायेन वर्तन्ते सहस्राणि शतानि च\DDn{}}
\Or{\AtKey{oA05.40-43}}{\hyperlink{eA05.40-43}{\color{Ochre}}}{अस्माकं पुनः तत्र युगपादास्सर्व एव तुल्यप्रमाणाः\Dn{} अन्यथा अतीतानागतग्रहगतिपरिज्ञानमेव न घटते\Dn{} अयं च युगादिगतनिर्देशो ग्रहगतिपरिज्ञानायैव\Dn{} तद्यथा—षण्मनवो व्यतिक्रान्ता इति\Dn{} षण्णां च मनूनां व्यतीतानि युगानि द्व्यग्न्यब्धयः, ४३२\Dn{} एतानि च सप्तमस्य मनोः सप्तविंशतिर्युगानि, तत्सहितानि नवेष्वब्धयः, ४५९\Dn{} एतानि व्यतीतयुगानि वर्षाणि क्रियन्ते\Dn{}}
\Or{\AtKey{oA05.47-49}}{\hyperlink{eA05.47-49}{\color{Ochre}}}{कथम् ? ख्युघृ-सङ्ख्यानि वर्षाणि युगप्रमाणम्\Dn{} तेन ख्युघृ-गुणानि वर्षाणि, वस्वष्टाश्विवसुरन्ध्ररूपाण्ययुतगुणानि, १९८२८८००००\Dn{} एतानि च अष्टाविंशतितमयुगस्य पादत्रयस्य वर्षाणि कृताश्व्यग्नयोऽयुतगुणाः ३२४००००, एतैः सहितानि अर्कर्तुवसुरन्ध्ररूपाण्ययुतगुणानि १९८६१२०००० एतावान् कालः कलियुगादौ ब्रह्मदिवसस्यातीतः\Dn{}}
\Or{\AtKey{oA05.50-53}}{\hyperlink{eA05.50-53}{\color{Ochre}}}{\LeafS{26}यावन्ति वर्षाण्यतीतानि कलियुगस्य तावन्त्यत्र प्रक्षिप्याहर्गणः क्रियते\Dn{} अस्मिन्नहर्गणे गुरोः प्रभृति दिनवारः, कृतयुगाद्यहर्गणे बुधात्, कलियुगादेः शुक्रात्\Dn{} ‘बुधाह्न्यजार्कोदयाच्च लङ्कायामि’ति कृतयुगादौ बुधवासरोपदेशात् कल्पादेर्गुरुरभ्यूहितः, कलियुगादेश्च भृगुः\Dn{} एवं कल्पाद्यहर्गणे, कृतयुगाद्यहर्गणे वा क्रियमाणे न कस्यचित् क्षेपः\Dn{}}
\Or{\AtKey{oA05.54-55}}{\hyperlink{eA05.54-55}{\color{Ochre}}}{यदा पुनः कलियुगव्यतीतादेवाहर्गणः क्रियते, तदा शश्युच्चस्य राशित्रयं क्षेपः, पातस्य षड्राशयः\Dn{} कथम् ? [द्वाप]रान्ताहर्गणं पातभगणैः शश्युच्चस्य भगणैश्च पृथक् पृथक् संगुणय्य भूदिवसैर्भागलब्धानि मण्डलानि, शेषे द्वादशगुणिते भूदिवसैरपहृते षड्राशयः पातस्य, शश्युच्चस्य च त्रयो राशयो लभ्यन्ते\Dn{}}
\Or{\AtKey{oA05.56-58}}{\hyperlink{eA05.56-58}{\color{Ochre}}}{अथवा चतुर्भिस्समैः युगपादैः पातभगणाः शश्युच्चभगणाश्च लभ्यन्ते, तदैतैस्समैस्त्रिभिः युगपादैः कियन्त इति भगणा लभ्यन्ते\Dn{} शेषे द्वादशगुणे [चतुर्विभक्ते राशय] इति\Dn{} एवमिदं चतुर्थं गीतिकासूत्रम्\DDn\,५\DDn{}}
\OrVerse{o-s5}{श्लोकः ६}{राश्यादयः कक्ष्याश्च}
\Or{\AtKey{oA06.1}}{\hyperlink{eA06.1}{\color{Ochre}}}{एते ग्रहा भ्रमन्तः कियत्प्रमाणासु कक्ष्यासु भ्रमन्तीत्येतन्न ज्ञायते, तज्ज्ञानार्थमाह—}
\VerseAs{\AtKey{oA06.2}}{शशिराशयष्ठ चक्रं,\\\relax तेंऽशकलायोजनानि य-व-ञ-गुणाः\Dn{}\\\relax प्राणेनैति कलां भं,\\\relax खयुगांशे ग्रहजवो, भवांशेऽर्कः\DDn\,६\DDn{}}
\Or{\AtKey{oA06.3}}{\hyperlink{eA06.3}{\color{Ochre}}}{[शशिराशयः, ठ अविभक्तिकः, चक्रं, ते, अंशकलायोजनानि, य-व-ञगुणाः, प्राणेन, एति, कलां, भं, खयुगांशे, ग्रहजवः, भवांशे, अर्कः\Dn{}]}
\Or{\AtKey{oA06.4-7}}{\hyperlink{eA06.4-7}{\color{Ochre}}}{शशिग्रहणादभिहिताः शशिभगणाः परिगृह्यन्ते\Dn{} ते शशिभगणा राशयः कर्तव्याः\Dn{} कथमित्याह—ठ चक्रं, द्वादशराशयश्चक्रं भवति इति\Dn{} शशिभगणाः चक्रसंज्ञिताः द्वादशभिर्गुण्यन्ते, ततस्ते राशयो भवन्ति\Dn{} ते राशयोंऽशकलायोजनानि कर्तव्याः\Dn{} कथमित्याह—तेंऽशकलायोजनानि य-व-ञ-गुणाः\Dn{} ‘य’गुणाः राशयोंऽशाः, ‘व’गुणाः कलाः, ‘ञ’गुणाः योजनानि\Dn{} एवमिमान्याकाशकक्ष्यायोजनानि भवन्ति\Dn{}}
\Or{\AtKey{oA06.12-14}}{\hyperlink{eA06.12-14}{\color{Ochre}}}{व्योमाम्बरखरसाद्रीषुखयमाद्रिसागराद्रिवेदरवयः, अङ्कैरपि १२४७४७२०५७६०००, आकाशकक्ष्या\Dn{} यावन्तमाकाशप्रदेशं रवेर्मयूखाः समन्तात् द्योतयन्ति तावान् प्रदेशः खगोलस्य परिधिः, खकक्ष्या\Dn{} \LeafS{27}अन्यथा ह्यपरिमितत्वात् आकाशस्य परिमाणाख्यानं नोपपद्यते\Dn{}}
\Or{\AtKey{oA06.15-16}}{\hyperlink{eA06.15-16}{\color{Ochre}}}{चन्द्रमसो लिप्ता दशयोजनानीत्यतः अणुत्वाच्चन्द्रभगणैरेवोपदिष्टा खकक्ष्या\Dn{} अन्येषां भगणैरप्येषा शक्यत एव\Dn{} ननु तद्यथा—रवेर्युगभगणा लिप्तीकृता द्व्येकाग्निरामनवका दशलक्षाभ्यस्ताः, ते चाङ्कैरपि ९३३१२००००००\Dn{} रवेर्लिप्तायोजनानि रामाग्नीन्दवः, योजनाष्टादशसहस्रभागाश्च रन्ध्रवस्वग्निरवयः, अङ्कैरपि लिख्यन्ते \Stk{१३३\\१२३८९\\१८०००}\Dn{} एतैर्योजनैर्योजनभागैश्च गुणिताः युगरविलिप्ताः खकक्ष्यायोजनानि भवन्ति\Dn{}}
\Or{\AtKey{oA06.20-22}}{\hyperlink{eA06.20-22}{\color{Ochre}}}{शनैश्चरस्यापि लिप्तायोजनानि खवेदरन्ध्राग्नयः, रूपाब्धिरसाङ्गरामांशाः खाकाशाष्टाद्रीन्दवः, अङ्कैरपि \Stk{३९४०\\१७८००\\३६६४१}\Dn{} एतैर्युगशनैश्चरलिप्ता गुणितास्तान्येव खकक्ष्यायोजनानि भवन्ति\Dn{} एवमन्यभगणेभ्योऽपि खकक्ष्यायोजनानि भवन्ति\Dn{}}
\Or{\AtKey{oA06.23-24}}{\hyperlink{eA06.23-24}{\color{Ochre}}}{प्राणेनैति कलां भम्\Dn{} ननु चात्र कक्ष्याः प्रक्रान्ताः; तासु प्रक्रान्तासु ‘प्राणेनैति कलां भं’ इत्येतदप्राकरणिकम्\Dn{}}
\Or{\AtKey{oA06.25-27}}{\hyperlink{eA06.25-27}{\color{Ochre}}}{नैतदस्ति\Dn{} एतानि सूत्राणि\Dn{} सूत्रेषु च केचिदर्थाः प्राकरणिकाः केचिदप्राकरणिकाः, विचित्रत्वात् सूत्राणाम्\Dn{} प्राणेनोच्छ्वासेन, एति गच्छति, कलां लिप्ताम्, भं ज्योतिश्चक्रम्\Dn{} प्रवहेणाऽऽक्षिप्यमाणं ज्योतिश्चक्रं कलामेति उच्छ्वासतुल्येन कालेन\Dn{}}
\Or{\AtKey{oA06.30-34}}{\hyperlink{eA06.30-34}{\color{Ochre}}}{ज्योतिश्चक्रं लिप्तानां खखषड्घनम्, तदहोरात्रेण पर्येति\Dn{} अहोरात्रस्य प्राणाः खखषड्घनतुल्याः\Dn{} तेन कलाश्च ज्योतिश्चक्रसम्बन्धाः प्राणाश्च तुल्याः\Dn{} तस्मात् छायाकरणादिषु प्राणेष्वेव ज्यादिकं कर्म प्रवर्तते\Dn{} ज्योतिश्चक्राहोरात्रयोरादिः रव्युदयादिति कालक्रियापादे विस्तरेण व्याख्यास्यामः\Dn{}}
\Or{\AtKey{oA06.35-38}}{\hyperlink{eA06.35-38}{\color{Ochre}}}{ग्रहकक्ष्याप्रदर्शनार्थमाह—खयुगांशे ग्रहजवः\Dn{} ख इत्यनेन पूर्वनिर्दिष्टा खकक्ष्या परिगृह्यते\Dn{} युगग्रहणेन युगसम्बन्धिनो ग्रहाणां भगणाः परिगृह्यन्ते\Dn{} यदि खयुगांशे ग्रहजव इति युगं परिगृह्यते, एकत्वाद्युगस्य एकैव सर्वेषां ग्रहाणां कक्ष्या स्यात्\Dn{}}
\Or{\AtKey{oA06.39-44}}{\hyperlink{eA06.39-44}{\color{Ochre}}}{खस्य युगांशः खयुगांशः\Dn{} खकक्ष्यायाः स्वैः स्वैर्युगभगणैः भागे हृते यल्लब्धं तद्युगांशः\Dn{} तस्मिन् युगांशे\Dn{} ग्रहाणां जवः ग्रहजवः\Dn{} जवो वेगः गतिरित्यर्थान्तरम्\Dn{} तावति परिधिप्रदेशे ग्रहाः परिभ्रमन्ति, स्वैः स्वैर्गतिविशेषैः\Dn{} खकक्ष्यायां स्वैःस्वैर्युगभगणैर्भागे हृते यथास्वं ग्रहकक्ष्या भवन्ति\Dn{} [कथम् ?] उच्यते—त्रैराशिकगणितविशेषेण\Dn{}}
\Or{\AtKey{oA06.47-48}}{\hyperlink{eA06.47-48}{\color{Ochre}}}{‘षष्ट्या सूर्याब्दानाम्’ इत्यत्र ख्युघृ-तुल्यैरर्कवर्षैः खकक्ष्यातुल्यानि योजनानि सर्व एव ग्रहाः पूरयन्तीति वक्ष्यति\Dn{} तेन यद्येतावद्भिः युगभगणैरिष्टग्रहस्य खकक्ष्या [लभ्यते], तत एकेन भगणेन केति स्वकक्ष्या लभ्यते\Dn{}}
\Or{\AtKey{oA06.49-50}}{\hyperlink{eA06.49-50}{\color{Ochre}}}{\LeafS{28}भवांशेऽर्कः\Dn{} भस्य वांशः भवांशः, नक्षत्रपरिधेः षष्ट्यंशः सूर्यकक्ष्या भवति\Dn{}}
\Or{\AtKey{oA06.51-54}}{\hyperlink{eA06.51-54}{\color{Ochre}}}{कथमुच्यते नक्षत्रकक्ष्यायाः षष्टिभागः सूर्यकक्ष्येति, नक्षत्रकक्ष्याया असिद्धत्वात् ? नात्र सूर्यकक्ष्याऽभिधीयते\Dn{} किं तर्हि ? नक्षत्रकक्ष्या\Dn{} कथम्? याऽत्र सूर्यकक्ष्या सा नक्षत्रकक्ष्यायाः षष्टिभागः\Dn{} सूर्यकक्ष्या च ‘खयुगांशे ग्रहजव’ इत्यनेन सिद्धा यदि नक्षत्रकक्ष्यायाः षष्टिभागस्तदा सर्वा नक्षत्रकक्ष्या कियती भवतीति षष्ट्या गुण्यते, तदा तस्या नक्षत्रकक्ष्यायाः प्रमाणं भवति\Dn{}}
\Or{\AtKey{oA06.55-57}}{\hyperlink{eA06.55-57}{\color{Ochre}}}{सा च वसुगगनाम्बरशून्यरसाश्विरामाद्रिशशिनः, अङ्कैरपि १७३२६०००८\Dn{} विचित्रत्वाद् गणितनिर्देशस्य क्वचिद्राशिः सकलोऽभिधीयते, क्वचिद्राशेरेकदेशः\Dn{} अत्र पुनः राशेरेकदेशेन षष्ट्यंशेन सकल एव राशिरभ्यूह्यते\Dn{}}
\Or{\AtKey{oA06.58-59}}{\hyperlink{eA06.58-59}{\color{Ochre}}}{इष्टग्रहकक्ष्याभिरिष्टग्रहयोजनकर्णा आनीयन्ते\Dn{} यदि—}
\VerseQs{\AtKey{oA06.60}}{चतुरधिकं शतमष्टगुणं द्वाषष्टिस्तथा सहस्राणाम्\Dn{}}
\Or{\AtKey{oA06.61-63}}{\hyperlink{eA06.61-63}{\color{Ochre}}}{इत्येतावता परिधिना अयुतप्रमाणविष्कम्भार्धं लभ्यते, तदेष्टकक्ष्यापरिधिना किमिति तत्कक्ष्यायोजनविष्कम्भार्धं लभ्यते\Dn{} तदेव योजनकर्णः स्वस्फुटजिज्ञासुभिः स्फुटीक्रियते\Dn{} यदि व्यासार्धलिप्ताभिरियानिष्टयोजनकर्णो लभ्यते, तदा तेनाविशेषकर्णेन भूताराग्रहविवरेण कियान् योजनकर्ण इति स्फुटयोजनकर्णो लभ्यते\Dn{} एवमिदं पञ्चमं गीतिकासूत्रम्\DDn\,६\DDn{}}
\OrVerse{o-s6}{श्लोकः ७}{भूम्यादीनां प्रमाणानि}
\Or{\AtKey{oA07.1-3}}{\hyperlink{eA07.1-3}{\color{Ochre}}}{योजनानीत्युक्तम्\Dn{} तेषां योजनानां प्रमाणं न ज्ञायते\Dn{} तत्परिज्ञानार्थं भूग्रहाणां व्यासप्रमाणप्रतिपादनार्थं चाह—}
\VerseAs{\AtKey{oA07.4}}{नृषि योजनं, ञिला भू-\\\relax व्यासोऽर्केन्द्वोर्घ्रिञा गिण, क मेरोः\Dn{}\\\relax भृगु-गुरु-बुध-शनि-भौमाः\\\relax शशि-ङ-ञ-ण-न-मांशकाः, समार्कसमाः\DDn\,७\DDn{}}
\Or{\AtKey{oA07.5}}{\hyperlink{eA07.5}{\color{Ochre}}}{\LeafS{29}नृषि अविभक्तिकः, योजनम्, ञिला अविभक्तिकः, भूव्यासः, अर्केन्द्वोः, घ्रिञा गिण क इत्येते अविभक्तिकाः निर्देशाः, मेरोः, भृगु-गुरु-बुध-शनि-भौमाः, शशि-ङ-ञ-ण-न-मांशकाः, समाः, अर्कसमाः\Dn{}}
\Or{\AtKey{oA07.6-9}}{\hyperlink{eA07.6-9}{\color{Ochre}}}{नृणां षि नृषि, अष्टौ पुरुषसहस्राणि\Dn{} नृषिरेव योजनं नृषि योजनम्\Dn{} ‘पुरुषो धनुर्दण्डो नरः’ इति पर्यायाः\Dn{} एतदुक्तं भवति—अष्टौ धनुस्सहस्राणि योजनम्\Dn{} अनेन योजनप्रमाणेन ञिला भूव्यासः\Dn{} ‘ञिले’ति पञ्चाशदुत्तरं सहस्रम्\Dn{} ञिला एव भूव्यासः ञिला भूव्यासः, ‘व्यासो विष्कम्भो विस्तरः’ इति पर्यायाः\Dn{}}
\Or{\AtKey{oA07.13-15}}{\hyperlink{eA07.13-15}{\color{Ochre}}}{अन्ये पुनरन्यथा मन्यन्ते—जम्बूद्वीपविष्कम्भः, ततो द्विगुणोत्तराः समुद्रा द्वीपाश्चेत्यनया प्रक्रियया द्विगुणश्रेढ्याश्चतुर्दशगच्छाया यत् सर्वधनं तावत्प्रमाणं तस्येति\Dn{} एतदपि च गोलपादे विस्तारेण विचार्य प्रत्याख्यास्यामः\Dn{} अन्यच्च तत्रैवाक्षोन्नत्या भूपरिधियोजनानयनमुपदेक्ष्यामः\Dn{} अथ तु पुराणे गङ्गाद्वारकुमार्यन्तरालं योजनसहस्रमुच्यते\Dn{} तच्च [न] प्रत्यक्षेणोपलभ्यते\Dn{} तद्यथा—लङ्कोज्जयिन्योरन्तरालं योजनानां शतद्वयम्\Dn{}}
\Or{\AtKey{oA07.19-22}}{\hyperlink{eA07.19-22}{\color{Ochre}}}{लङ्कातो दूरादुत्तरेण कुमारी\Dn{} तथा च कुमार्युज्जयिन्योरन्तरालं न योजनशतद्वयमपि पूर्यते\Dn{} उज्जयिन्या गङ्गाद्वारं न योजनशतमात्रमपि\Dn{} एवं गङ्गाद्वारकुमार्यन्तरालं योजनशतत्रयमपि न पूर्यते, किमुच्यते योजनसहस्रमिति\Dn{}}
\Or{\AtKey{oA07.23-24}}{\hyperlink{eA07.23-24}{\color{Ochre}}}{अथान्ये मन्यन्ते विषयान्तरबहुत्वाद् भुवो महत्त्वमिति\Dn{} यथा पारशव-कुलपर्वत-[कु]रुप्रभृतयो देशा योजनशतसङ्ख्यया श्रूयन्ते, तेन भुवो महत्त्वमिति\Dn{}}
\Or{\AtKey{oA07.25-28}}{\hyperlink{eA07.25-28}{\color{Ochre}}}{तच्च न, गोलाकारत्वाद् भुवः\Dn{} तत्पृष्ठपरिध्युपरिचक्रव्यवस्थिता एते देशा इत्येतत् सर्वमेव सम्भवति\Dn{} अथवा तत्राल्पप्रमाणानि योजनानि श्रूयन्ते, येनैकेन दिवसेन विंशतिमात्राणि योजनानि गच्छन्तीति\Dn{} तस्मादेतावानेव भूव्यासः\Dn{}}
\Or{\AtKey{oA07.29-31}}{\hyperlink{eA07.29-31}{\color{Ochre}}}{भूव्यासो गणितेनाप्यानेतुं शक्यते\Dn{} तद्यथा—स्फुटतिथिस्तावत् सूर्यग्रहणे पूर्वापरयोः कपालयोः परे विज्ञायत एव\Dn{} तत्र परायां तिथौ उदयास्तमययोश्चतस्रो नाडिका अपचीयन्ते उपचीयन्ते वा\Dn{} तत्र काले दृग्ज्या व्यासार्धम्, आदित्यस्य [लम्बनं] मध्यमगत्या तिस्रो लिप्ताः षट्पञ्चाशद्विलिप्ताश्च [३′ ५६″]\Dn{} चन्द्रमसोऽपि द्वापञ्चाशल्लिप्तिकास्सार्धाः [५२′ ३०″]\Dn{}}
\Or{\AtKey{oA07.34-36}}{\hyperlink{eA07.34-36}{\color{Ochre}}}{उभयोरपि सूर्याचन्द्रमसोः विपरीतकर्मणा स्वाभिः स्वाभिः लम्बनलिप्ताभिः स्वयोजनकर्णावभ्यस्य, दृग्गतिज्यया व्यासार्धतुल्यया विभज्य, सूर्याचन्द्रमसोः भूव्यासार्धं पृथक् पृथक् लभ्यते\Dn{} \LeafS{30}तद्द्विगुणं भूव्यासः\Dn{} अतः सुष्ठूक्तमाचार्येण ‘ञिला भूव्यासः’ इति\Dn{}}
\Or{\AtKey{oA07.37-39}}{\hyperlink{eA07.37-39}{\color{Ochre}}}{अर्कश्च इन्दुश्च अर्केन्दू, तयोः अर्केन्द्वोः, व्यासः इत्यनुवर्तमानाद्, घ्रिञा चतुश्चत्वारिंशच्छतानि दशोत्तराणि [४४१०] अर्कस्य व्यासः\Dn{} इन्दोः गिण शतत्रयं पञ्चदशोत्तरं [३१५]\Dn{} सूर्याचन्द्रमसोर्योजनव्यासावेतौ\Dn{} लिप्ताभिर्व्यवहार इति लिप्ताव्यासः क्रियते—यदि स्वयोजनकर्णेन व्यासार्धलिप्ता लभ्यन्ते तदा योजनव्यासैः कियन्त इति लिप्ताव्यासलब्धिः, मध्यमयोजनकर्णेन मध्यमः, स्फुटेन स्फुटः\Dn{} क मेरोः\Dn{} मेरोरेकयोजनं व्यासः\Dn{} एतदपि च ‘मेरुर्योजनमात्रः’ इत्यस्यां कारिकायां वक्ष्यामः\Dn{}}
\Or{\AtKey{oA07.44-46}}{\hyperlink{eA07.44-46}{\color{Ochre}}}{भृगु-गुरु-बुध-शनि-भौमाः\Dn{} भृगुश्च गुरुश्च बुधश्च शनिश्च भौमश्च भृगुगुरुबुधशनिभौमाः\Dn{} अत्रापि षष्ठ्या निर्देशो युक्तः, भृगुगुरुबुधशनिभौमानां व्यास इति\Dn{}}
\Or{\AtKey{oA07.47-49}}{\hyperlink{eA07.47-49}{\color{Ochre}}}{नैतदस्ति\Dn{} यदा व्यतिरेको विवक्षितः तदा व्यतिरेकलक्षणा षष्ठी भवति\Dn{} यदा पुनर्व्यतिरेक एव न विवक्षितः तदा षष्ठी नोत्पद्यते\Dn{} तद्यथा कश्चित् कञ्चन ब्रवीति ‘आदित्यस्य बिम्बं पश्ये’ति\Dn{} तदा बिम्बव्यतिरेकेण आदित्यः, आदित्यव्यतिरेकेण वा बिम्बं निर्दिष्टं भवति\Dn{} यदा पुनरव्यतिरेकविवक्षा तदा यदेव बिम्बं स एव आदित्यः\Dn{}}
\VerseQs{\AtKey{oA07.53}}{नेक्षेतोद्यन्तमादित्यं नास्तं यान्तं कदाचन\Dn{}}
\Or{\AtKey{oA07.54-56}}{\hyperlink{eA07.54-56}{\color{Ochre}}}{इत्यादि\Dn{} अत्राप्ययमेव\Dn{} बिम्बाव्यतिरिक्ता ग्रहा निर्दिश्यन्ते\Dn{} शशि-ङ-ञ-णन-मांशकाः\Dn{} शशिव्यासस्य अनन्तरोक्तस्य ङ-ञ-ण-न-मांशकाः, एते भृगु-गुरु-बुधशनि-भौमाः\Dn{} शशिव्यासस्य ङांशो भृगुः पञ्चभागः, ञांशो गुरुः दशभागः, णांशो बुधः पञ्चदशभागः, नांशः शनिः विंशतिभागः, मांशो भौमः पञ्चविंशतिभागः\Dn{}}
\Or{\AtKey{oA07.60-61}}{\hyperlink{eA07.60-61}{\color{Ochre}}}{एतानि चन्द्रकक्ष्याप्रमाणपरिमाणानि ग्रहाणां व्यासयोजनानि\Dn{}}
\Or{}{}{अथ किमिति स्वकक्ष्याप्रमाणसम्भवान्येव च योजनानि नोच्यन्ते ? अयमाचार्यस्याभिप्रायः—यदि ग्रहाणां स्वकक्ष्यानिष्पन्नानि व्यासयोजनान्यभिधीयन्ते तदा व्यासलिप्तानयने स्वकक्ष्योत्पन्नाः स्फुटयोजनकर्णाः भागहाराः स्युः, लम्बनदृक्क्षेपलिप्तानयने च\Dn{}}
\Or{\AtKey{oA07.62-65}}{\hyperlink{eA07.62-65}{\color{Ochre}}}{\LeafS{31}तथा ग्रहाणां मनागपि लम्बनदृक्क्षेपलिप्ता न स्युः\Dn{} दृश्यन्ते च तेषां लम्बननतिविशेषाः\Dn{} तदर्थमत्र भागहाराः प्रदर्श्यन्ते\Dn{} कथम् ? शशि-ङ-ञ-ण-न-मांशका इति\Dn{} शशिव्यासस्य योजनप्रमाणस्य लिप्तानयने शशियोजनकर्णो भागहारः\Dn{} तेन स भागहारः पञ्चादिभिर्गुण्यते\Dn{} स तावच्छेदः शशिव्यासः शुक्रादिव्यासो भवति\Dn{} शुक्रस्य \Stk{३१५\\१७१८८५} ; गुरोः \Stk{३१५\\३४३७७०} ; बुधस्य \Stk{३१५\\५१५६५५} ; शनेः \Stk{३१५\\६८७५४०} ; भूतनयस्य \Stk{३१५\\८५९४२५}\Dn{}}
\Or{\AtKey{oA07.70-72}}{\hyperlink{eA07.70-72}{\color{Ochre}}}{उपरिमांशः व्यासार्धेन गुणितः छेदेन विभक्तो लिप्तागतो ग्रहव्यासो भवति मध्यमः\Dn{} स्फुटार्थं पुनर्यथा— स्वभूताराग्रहविवरेण छेदान् संगुणय्य व्यासार्धेन विभजेत्, स्फुटा भवन्ति\Dn{} त एव ग्रहयोगेषु भूव्यासार्धगुणितस्य स्वदृग्गतेः स्वदृक्क्षेपस्य च भागहाराः, फलं लम्बनावनतिलिप्ता इति\Dn{}}
\Or{\AtKey{oA07.73-76}}{\hyperlink{eA07.73-76}{\color{Ochre}}}{चत्वारि मानानि वक्ष्यन्ते सौर-सावन-नाक्षत्र-चान्द्राणि\Dn{} तत्र न ज्ञायते केन मानेन शास्त्रेऽस्मिन् व्यवहारः कर्तव्य इत्यत आह—समार्कसमाः\Dn{} समा वर्षं, समाऽस्मिन् शास्त्रे अर्कसमाः\Dn{} अर्केण वर्षेण व्यवहर्तव्यमस्मिन्\Dn{} अस्यैव निश्चयावगमनार्थं वक्ष्यति ‘षष्ट्या सूर्याब्दानाम्’ इत्यादि\Dn{} एवमिदं षष्ठं गीतिकासूत्रम्\DDn\,७\DDn{}}
\OrVerse{o-s7}{श्लोकः ८}{अपक्रमविक्षेपौ}
\Or{\AtKey{oA08.1-2}}{\hyperlink{eA08.1-2}{\color{Ochre}}}{एते ग्रहाः स्वकक्ष्यासु भ्रमन्तो विषुवत उत्तरेण दक्षिणेन च व्यावर्तमाना लक्ष्यन्ते\Dn{} तस्मात् तत्परिज्ञानार्थमाह—}
\VerseAs{\AtKey{oA08.3}}{भापक्रमो ग्रहांशाः,\\\relax शशिविक्षेपोऽपमण्डलात् झार्धम्\Dn{}\\\relax शनि-गुरु-कुज ख-क-गार्धं,\\\relax भृगु-बुध ख, स्चाङ्गुलो घहस्तो ना\DDn\,८\DDn{}}
\Or{\AtKey{oA08.4}}{\hyperlink{eA08.4}{\color{Ochre}}}{भापक्रमः, ग्रहांशाः, शशिविक्षेपः, अपमण्डलात्, झार्धं, शनि-गुरुकुज, ख-क-गार्धं, भृगु-बुध, ख स्चाङ्गुलः, घहस्तः, ना\Dn{}}
\Or{\AtKey{oA08.5-9}}{\hyperlink{eA08.5-9}{\color{Ochre}}}{\LeafS{32}भ चतुर्विंशतिः\Dn{} भ एव अपक्रमः भापक्रमः\Dn{} प्राङ्मुख[गमनेन] यद्दक्षिणेनोत्तरेण वा समरेखातोऽपगमनम् अपक्रमः\Dn{} केषामयमपक्रमः किमात्मको वा चतुर्विंशतिरिति आह—ग्रहांशाः\Dn{} ग्रहाणामादित्यादीनां एते अंशका राशेस्त्रिंशद्भागाः\Dn{} समरेखात उत्तरेण चतुर्विंशतिभागान् ग्रहोऽपक्रामति मेषवृषमिथुनेषु क्रमेण, तानेवापक्रमभागान् उत्क्रमेण कर्कटकसिंहकन्यासु निवर्तते ; दक्षिणेन तुलावृश्चिकधनुःषु [क्रमेण] तानेवोत्क्रमेण मकरकुम्भमीनेष्विति\Dn{}}
\Or{\AtKey{oA08.11}}{\hyperlink{eA08.11}{\color{Ochre}}}{अत्र ग्रहग्रहणं किमर्थं क्रियते ? ग्रहाणां सर्वेषामेवैतेऽपक्रमांशकाः यथा स्युरिति, अन्यथा हि केषामेव स्युः\Dn{}}
\Or{\AtKey{oA08.12-13}}{\hyperlink{eA08.12-13}{\color{Ochre}}}{नैतदस्ति\Dn{} अत्र ग्रहाः प्रक्रान्तास्तेषां प्रकृतत्वात् ग्रहाणामेवैतेंऽशकाः नान्येषाम्\Dn{} अवश्यं ग्रहग्रहणं कर्तव्यम्\Dn{} अपक्रममण्डलाद्विक्षेपांशा उच्यन्ते\Dn{} अपक्रममण्डलाज्झार्धं चन्द्रो विक्षिपति तथा शनिगुरुकुजभृगुबुधाः स्वान् भागान् विक्षिपन्ति\Dn{} यस्माच्चन्द्रादीनामपक्रममण्डलाद् विक्षेपभागा अभिधीयन्ते अतश्चन्द्रादीनामेव केवलानां अपक्रमभागा अपि स्युः नादित्यस्य\Dn{} ग्रहग्रहणे पुनः क्रियमाणे सर्वेषामेवापक्रमभागाः सिद्ध्यन्तीति\Dn{}}
\Or{\AtKey{oA08.19-22}}{\hyperlink{eA08.19-22}{\color{Ochre}}}{शशिविक्षेपोऽपमण्डलात् झार्धम्\Dn{} शशिनो विक्षेपः शशिविक्षेपः\Dn{} सः अपमण्डलात्\Dn{} अप-मण्डलम् अपक्रममण्डलम्, तस्मादपक्रममण्डलात्, उत्तरेण दक्षिणेन वा चन्द्रस्य विक्षेपः\Dn{} विषुवन्मण्डलादपक्रम उत्तरेण दक्षिणेन वा, अपक्रममण्डलं [च], तस्माद्विक्षेप उत्तरेण दक्षिणेन वा\Dn{} झार्धं, झकारेण नव, झस्यार्धं झार्धं, अर्धोनपञ्चभागाः चन्द्रमसो विक्षेपः\Dn{} तथैवापक्रममण्डलादेव शेषाणामपि ग्रहाणां विक्षेपाः\Dn{}}
\Or{\AtKey{oA08.26-27}}{\hyperlink{eA08.26-27}{\color{Ochre}}}{शनि-गुरु-कुज ख-क-गार्धं\Dn{} शनिगुरुकुजानां यथासङ्ख्येन, शनेः ख, द्वौ [भागौ] विक्षेपः ; गुरोः क, एको भागः ; कुजस्य गार्धं, गकारेण त्रयो भागाः, गस्यार्धं गार्धं, सार्धोंऽशः\Dn{}}
\Or{\AtKey{oA08.28-30}}{\hyperlink{eA08.28-30}{\color{Ochre}}}{भृगु-बुध ख\Dn{} भृगुबुधयोः ख-सङ्ख्या विक्षेपः द्वौ भागौ\Dn{} अत्र ‘भृगुबुधशनीनां ख’ इत्युच्यमाने खकारग्रहणमेकं न कर्तव्यं भवति, तत् किमिति आचार्येण पृथक् पाठेन द्विः खकारग्रहणं कृतम् ? उच्यते—पृथक् पृथक् कर्मप्रदर्शनार्थं ; शनिगुरुकुजानामेकं विक्षेपकर्म भृगुबुधयोरन्यत्, तस्मादेतत् कर्मद्वयमिति पृथक् पृथक् पाठादेव सिद्ध्यति\Dn{}}
\Or{\AtKey{oA08.31-34}}{\hyperlink{eA08.31-34}{\color{Ochre}}}{‘नृषि योजनमि’त्यत्र पुरुष एव केवलोऽभिहितः\Dn{} स पुरुषः कत्यङ्गुलः, कतिहस्तो वेति एतत् नोपदिष्टम्\Dn{} तदर्थमाह—स्चाङ्गुलः\Dn{} सकारेण नवतिः, चकारेण षट्, स्चाङ्गुलः षण्णवत्यङ्गुलः\Dn{} अङ्गुलस्य प्रमाणं गणितपरिभाषातः प्रतिपत्तव्यम्—अष्टौ यवमध्यान्यङ्गुलप्रमाणमित्यादि\Dn{} घहस्तः चतुर्हस्तः\Dn{} ना पुरुषः\Dn{}}
\Or{\AtKey{oA08.38-41}}{\hyperlink{eA08.38-41}{\color{Ochre}}}{ननु च ‘नृषियोजनमि’त्यत्रैवैतद् वक्तुं युक्तम्\Dn{} \LeafS{33}एवं मन्यन्ते\Dn{} यथेष्टग्रहयोगेषु अन्तरं विक्षेपलिप्ता लभ्यन्ते\Dn{} अङ्गुलानि हस्तांश्च कृत्वा ग्रहयोरन्तरमवधार्यमिति\Dn{} एवमपि विज्ञायत एव कियतीभिर्लिप्ताभिरङ्गुलं भवतीति\Dn{} अत्र स्वधिया प्रतिदिनग्रहचारगणितनिपुणतयाऽभ्यूह्यम्\Dn{} उद्देशतस्तु स्वधियोपलक्षितमुच्यते— योगे पादाङ्गुलं लिप्ता यथा वा लक्ष्यते दृशा\Dn{}}
\Or{}{}{इति\Dn{} एवमिदं सप्तमं गीतिकासूत्रम्\DDn\,८\DDn{}}
\OrVerse{o-s8}{श्लोकः ९}{पातमन्दोच्चानि}
\Or{\AtKey{oA09.1-3}}{\hyperlink{eA09.1-3}{\color{Ochre}}}{चन्द्रपातात्प्रवृत्तस्य चन्द्रमसो विक्षेपः साध्यते\Dn{} अनिर्दिष्टत्वात् पातस्य, ग्रहाणां पुनः कस्मात्प्रभृति विक्षेपाः साध्यन्त एव इत्येतन्न ज्ञायते\Dn{} अतस्तेषां पातभागानां मन्दोच्चभागानां च प्रतिपादनायाह—}
\VerseAs{\AtKey{oA09.4}}{बुध-भृगु-कुज-गुरु-शनि न-व-\\\relax रा-ष-ह गत्वांशकान् प्रथमपाताः\Dn{}\\\relax सवितुरमीषां च तथा\\\relax द्वा-ञखि-सा-ह्दा-ह्ल्य-खिच्य मन्दोच्चम्\DDn\,९\DDn{}}
\Or{\AtKey{oA09.5}}{\hyperlink{eA09.5}{\color{Ochre}}}{बुध-भृगु-कुज-गुरु-शनि अविभक्तिको निर्देशः, न-व-रा-ष-ह अयमप्यविभक्तिकः, गत्वा, अंशकान्, प्रथमपाताः, सवितुः, अमीषां, च, तथा, द्वा ञखि सा ह्दा ह्ल्य खिच्य एतान्यपि द्वादीन्यविभक्तिकानि, मन्दोच्चम्\Dn{}}
\Or{\AtKey{oA09.6-8}}{\hyperlink{eA09.6-8}{\color{Ochre}}}{बुध-भृगु-कुज-गुरु[-शनि] अविभक्तिकमेतद् ग्रहणकवाक्यम्\Dn{} सूत्राणां सोपसंस्कारत्वात् संस्कारमपेक्षते\Dn{} कोऽस्य संस्कारः ? प्रक्रान्तद्योतिकया विभक्त्या संयोगः, बुध-भृगु-कुज-गुरु-शनीनामिति\Dn{} एतेषां बुधादीनां ‘ना’दयोंऽशाः\Dn{} यथासङ्ख्येन बुधस्य न विंशतिः, भृगोः व षष्टिः, कुजस्य रा चत्वारिंशत्, गुरोः ष अशीतिः, शनेः ह शतम्\Dn{} एतानंशकान् गत्वा, एतेषां बुध-भृगु-कुज-गुरु-शनीनां प्रथमपाताः व्यवस्थिता इति\Dn{}}
\Or{\AtKey{oA09.12-15}}{\hyperlink{eA09.12-15}{\color{Ochre}}}{\LeafS{34}प्रथमपातग्रहणं द्वितीयपातनिराकरणार्थम्\Dn{} यदि प्रथमपातग्रहणं न क्रियते तदा सामान्येन द्वयोरपि पातयोर्ग्रहणं स्यात्\Dn{} तथा च विक्षेपादिग्रहणे निश्चयो न स्यात्, यस्मात् प्रथमपातादुत्तरेण ग्रहाणां विक्षेपो भवति, द्वितीयात्पाताद्दक्षिणेन\Dn{} उक्तं च— प्रथमात् पाताच्छशिनोऽपमण्डलस्योत्तरेण विक्षेपः\Dn{}}
\Or{}{}{विक्षेपो दक्षिणतः पुनरपि पाताद् द्वितीयाच्च\DDn{}}
\Or{}{}{इति\Dn{}}
\Or{\AtKey{oA09.18-20}}{\hyperlink{eA09.18-20}{\color{Ochre}}}{एत एव पाताः षड्राशियुता द्वितीयपाताः भवन्ति\Dn{} अत्र ‘गत्वांशकान् प्रथमपाताः’ इत्युच्यते\Dn{} यदि ग्रहपाताश्चलन्ति तदैवं युक्तं वक्तुम्— एतानंशकान् गत्वा प्रथमपाता व्यवस्थिता इति\Dn{} बाढं चलन्ति एते ग्रहपाताः, अन्यथा हि अयं निर्देश एव न घटते ‘गत्वांशकान्’ इति\Dn{} यद्येतेषां ग्रहपातानां [ गतिस्तर्हि ] चन्द्रपातवत् युगभगणनिर्देशः किमित्याचार्येण न क्रियते ? अन्यच्च, यद्येतेषां गतिः स्याद् ग्रहविक्षेपाः न स्फुटा भवेयुः\Dn{}}
\Or{\AtKey{oA09.23-24}}{\hyperlink{eA09.23-24}{\color{Ochre}}}{अत्यन्तसूक्ष्मैषां गतिः, महता कालेन कियत्युपचीयते, ततः स्तोकत्वादन्तरस्य विक्षेपाः स्फुटा एव लक्ष्यन्ते\Dn{} आचार्येण गतिमत्वं पातानान्निर्दिशता तेषां गतिरपि निर्दिष्टैव ‘यस्मादिङ्गितेन, चेष्टितेन, निमिषितेन, महता वा सूत्रप्रबन्धेन च, आचार्याणामभिप्रायो गम्यते’\Dn{} तस्मादनेनैव सूत्रबन्धेन ग्रहपातानां गतिमत्वमुपदिशता तेषां युगभगणान् मुक्तकादेव निर्दिष्टवान्, अन्यथा हि तेषां गतिमत्वनिर्देशोऽनर्थकः स्यात्\Dn{} सम्प्रदायाऽविच्छेदात् स्मरन्ति वृद्धास्तद्युगभगणम्\Dn{} तद्यथा—}
\VerseQs{\AtKey{oA09.28}}{वस्वब्धियमाश्विखबाणाद्रीषुहुताशनो युगाब्दगणः\Dn{}\\\relax पातानां शतगुणितो मुक्तककथितं किलार्येण\DDn{}}
\VerseQs{\AtKey{oA09.29}}{एकत्रिद्विचतुरिषून् क्रमशो भगणान् प्रयान्ति सर्वेषाम्\Dn{}\\\relax कल्पादेर्गतकालाद् गणनीयमतो गतिस्तेषाम्\DDn{}}
\Or{\AtKey{oA09.30-32}}{\hyperlink{eA09.30-32}{\color{Ochre}}}{तदानयनमिदानीम्—कल्पादेरब्दनिरोधादयम् अब्दराशिरितीरितः खाग्न्यद्रिरामार्करसवसुरन्ध्रेन्दवः\Dn{} ते चाङ्कैरपि १९८६१२३७३०\Dn{} अस्मिन् बुधादिपातभगणगुणिते स्वयुगविभक्ते भगणादयः पातभोगा लभ्यन्ते\Dn{}}
\Or{\AtKey{oA09.33-35}}{\hyperlink{eA09.33-35}{\color{Ochre}}}{\LeafS{35}पातयुगप्रमाणं सर्वेषामेव “खाकाशाष्टकृतद्विद्विव्योमेष्वद्रीषुवह्नयः” अङ्कैरपि ३५७५०२२४८००\Dn{} एतैर्युगवर्षैर्बुधस्य पातो भगणमेकं भुङ्क्ते, शुक्रस्य त्रीणि, कुजस्य द्वौ, गुरोश्चत्वारः, शनिपातः पञ्च\Dn{} एतेषां यथास्वं लब्धाः पातभागा यथापठिताः, एतदेव गुरुशनैश्चरयोः एका तत्परा [च] लभ्यते\Dn{}}
\Or{\AtKey{oA09.36-38}}{\hyperlink{eA09.36-38}{\color{Ochre}}}{अयमपरः प्रकारः—बुध-भृगु-कुज-गुरु-शनि\Dn{} प्रथमाबहुवचनसंस्कृतमिदं ग्रहणकवाक्यं व्याख्यायते बुध-भृगु-कुज-गुरु-शनयः\Dn{} न-व-रा-ष-ह इत्येतानंशकान् मेषादिपरमाणोः प्रभृति गत्वा प्रथमपातेषु व्यवस्थिता इत्यर्थः\Dn{} अत्र ‘तात्स्थ्यात्ताच्छाब्द्यं’, यथा ‘मञ्चाः क्रोशन्ति’, मञ्चस्थेषु क्रोशत्सु मञ्चाः क्रोशन्तीत्युच्यते\Dn{} एवमत्रापि प्रथमपातव्यवस्थितानेव ग्रहान् प्रथमपात इत्युक्तवान्\Dn{} तदा तावन्त एव भागा, नैते चलन्ति\Dn{}}
\Or{\AtKey{oA09.42-44}}{\hyperlink{eA09.42-44}{\color{Ochre}}}{यद्यपि कैश्चिदेषां गतिरुच्यते तथाप्यस्माकं नादरः, येनातिमहताऽपि कालेन मनागप्यन्तरं न भवति, यतः कलियुगान्ते शनैश्चरपातस्य तिस्रो लिप्ताः, न किञ्चिदन्तरम्\Dn{} कलियुगे च परिसमाप्ते सर्वमेव जगत् प्रलीयते, प्रलीने च जगति पुनरन्या सृष्टिर्जायते, तत्र न जानीमः किं भविष्यतीति\Dn{} अथ चान्तरे न किञ्चिदन्तरं, न कश्चिद्विशेषः\Dn{}}
\Or{\AtKey{oA09.45-47}}{\hyperlink{eA09.45-47}{\color{Ochre}}}{यदप्युक्तमाचार्येण तच्छास्त्रभावप्रक्रियासम्प्रदायाविच्छेदप्रदर्शनार्थम्\Dn{} अन्यथा ह्यनन्तत्वात् कालस्य गतिरेषामल्पाप्युपचीयमाना महती सञ्जायते\Dn{} सा चान्यथा न प्रतिपत्तुं शक्यत इति पातयुगभगणनिर्देशः\Dn{}}
\Or{\AtKey{oA09.48-50}}{\hyperlink{eA09.48-50}{\color{Ochre}}}{सवितुरमीषां च\Dn{} सवितुरादित्यस्य, अमीषां च ग्रहाणां बुधभृगुकुजगुरुशनीनां मन्दोच्चभागाः, केनैव प्रकारेण सवितुः द्वा अष्टसप्ततिभागाः, बुधस्य ञखि शतद्वयं दशोत्तरम्, भृगोः सा नवतिः, कुजस्य ह्दा शतमष्टादशोत्तरम्, गुरोः ह्ल्य साशीतिकं शतम्, शनेः खिच्य शतद्वयं षट्त्रिंशदुत्तरं मन्दोच्चम्\Dn{} एते भागाः एषां ग्रहाणां पृथक् पृथक् मन्दोच्चम्\Dn{}}
\Or{\AtKey{oA09.51-53}}{\hyperlink{eA09.51-53}{\color{Ochre}}}{\LeafS{36}मन्दोच्चानां बहुत्वात् मन्दोच्चानीति भवितव्यम्\Dn{} नैतदस्ति\Dn{} सामान्योपक्रमोऽत्र कृतः, यथा—“रक्षोहागमलघ्वसन्देहाः प्रयोजनम्” इति, एवमत्रापि ‘द्वा ञखि सा ह्दा ह्ल्य खिच्य मन्दोच्चम्’\Dn{}}
\Or{\AtKey{oA09.54-56}}{\hyperlink{eA09.54-56}{\color{Ochre}}}{अत्र शीघ्रोच्चं मन्दोच्चमिति\Dn{} यस्य शीघ्रा गतिः तच्छीघ्रोच्चं, यस्य पुनर्गतिरेव नास्ति तन्मन्दोच्चमिति\Dn{} कथम् ? उच्यते\Dn{} लोके—‘शीघ्रो देवदत्तः’ यो हि क्षिप्रतरं गच्छति स शीघ्रः, ‘मन्दो यज्ञदत्तः’ इति यो हि मन्दतरं गच्छति स मन्दः\Dn{} एवमत्रापि यस्यातिशीघ्रगतिः ग्रहगतेस्तच्छीघ्रोच्चम्\Dn{} यस्य पुनर्ग्रहगतेरल्पीयसी गतिः [ तन्मन्दोच्चम् ]\Dn{} एवं ग्रहाणामपि युक्तमेवैतत्\Dn{}}
\Or{\AtKey{oA09.61-62}}{\hyperlink{eA09.61-62}{\color{Ochre}}}{अथ किमिति मन्दोच्चगतिर्नाभिहिता ? उच्यते—सूक्ष्मत्वादाचार्यस्य नात्रादरः, महताऽपि कालेन न किञ्चिदेवान्तरं भवति\Dn{} अपि च मुक्तकेनैवाचार्येणाभिहितमिति सम्प्रदायाविच्छेदादवधार्यते\Dn{} अथवा गत्वांशकान् सवित्रादीनां मन्दोच्चानि व्यवस्थितानीति व्याख्यायते\Dn{} अन्यथा हि ‘तथा’शब्दः सार्थको न स्यात्\Dn{} यथा बुधादीनां प्रथमपाता ‘ना’दीनंशकान् गत्वा व्यवस्थिताः, एवमेतेषां सवित्रादीनां मन्दोच्चानि ‘द्वा’दीनंशकान् गत्वा व्यवस्थितानीति\Dn{}}
\Or{\AtKey{oA09.66-67}}{\hyperlink{eA09.66-67}{\color{Ochre}}}{तेषां च मन्दोच्चानाम् अत्यन्तसूक्ष्मत्वात् वर्षगणेनैवाचार्येण यदाख्यातं तदेवाव्यवच्छिन्नसम्प्रदायप्रतिपत्त्याऽभिधीयते\Dn{} तद्यथा—}
\VerseQs{\AtKey{oA09.68}}{अष्टिकृताद्र्यष्टिनवाजैरुच्चयुगं तिग्मदीधितेरुक्तम्\Dn{}\\\relax दशघनगुणितैरब्दैर्विश्वान् भुङ्क्ते क्रमाद् भगणान्\DDn{}}
\VerseQs{\AtKey{oA09.69}}{दन्ताष्टाब्ध्यग्निगुणाष्टरामयमला युगं भवत्यब्दाः\Dn{}\\\relax शतगुणिताः शशिजस्य प्राहुर्भगणांश्च सप्तैव\DDn{}}
\VerseQs{\AtKey{oA09.70}}{व्योमाम्बरवेदकृतच्छिद्राब्धिकृताब्धिनन्दशैलाब्दाः\Dn{}\\\relax शुक्रस्यार्धं सूरेर्भगणो भोगस्तयोरेकः\DDn{}}
\VerseQs{\AtKey{oA09.71}}{व्योमाम्बरशून्यकृताश्विरुद्रशरशैलवसुमुनीन्दुसमाः\Dn{}\\\relax असितोच्चयुगं कौजं द्विगुणं भग[णा] नवेषवस्तु तयोः\DDn{}}
\VerseQs{\AtKey{oA09.72}}{\LeafS{37}कल्पादिकालगणिता मन्दोच्चानां भवन्ति या गतयः\Dn{}\\\relax ‘गत्वा’शब्दादेतत् व्याख्याता भास्करेणात्र\DDn{}}
\Or{\AtKey{oA09.73-74}}{\hyperlink{eA09.73-74}{\color{Ochre}}}{तद्यथा— मन्दोच्चानयनं प्रत्येतेषां कल्पादेरब्दनिरोधात् गतकालः खाग्न्यद्रिरामार्करसवसुरन्ध्रेन्दवः, ते च १९८६१२३७३०\Dn{} एतेषु वर्षेषु यथास्वं मन्दोच्चभगणगुणितेषु स्वयुगाब्दविभक्तेषु रव्यादीनां मन्दोच्चानां राशिभागादयो लभ्यन्ते\Dn{}}
\Or{\AtKey{oA09.75-76}}{\hyperlink{eA09.75-76}{\color{Ochre}}}{एतेषामपि कलियुगान्तेऽप्यल्पमन्तरं, यतश्च शनैश्चरस्यापि सप्तमात्रा लिप्ता मन्दोच्चस्योपचयो, न कश्चित् फलविशेषः\Dn{} यथाऽपि तु शास्त्रसम्प्रदायाविच्छित्तिकथने ग्रहपातेषूक्तं तदत्राप्यवधारणीयमिति\Dn{} एवमिदमष्टमं गीतिकासूत्रम्\DDn\,९\DDn{}}
\OrVerse{o-s9}{श्लोकः १०}{ओजपदे वृत्तानि}
\Or{\AtKey{oA10.1}}{\hyperlink{eA10.1}{\color{Ochre}}}{मन्दशीघ्रोच्चपरिधिप्रमाणप्रतिपादनायाह—}
\VerseAs{\AtKey{oA10.2}}{झार्धानि मन्दवृत्तं\\\relax शशिनश्छ, ग-छ-घ-ढ-छ-झ यथोक्तेभ्यः\Dn{}\\\relax झा-ग्ड-ग्ला-र्ध-द्ड तथा\\\relax शनि-गुरु-कुज-भृगु-बुधोच्चशीघ्रेभ्यः\DDn\,१०\DDn{}}
\Or{\AtKey{oA10.3}}{\hyperlink{eA10.3}{\color{Ochre}}}{झार्धानि, मन्दवृत्तं, शशिनः, छ ग छ घ ढ छ झ एते छादयोऽविभक्तिकनिर्देशाः, यथोक्तेभ्यः, झा-ग्ड-ग्ला-र्ध-द्ड अविभक्तिको निर्देशः, तथा शनि-गुरु-कुज-भृगु-बुधोच्चशीघ्रेभ्यः\Dn{}}
\Or{\AtKey{oA10.4-7}}{\hyperlink{eA10.4-7}{\color{Ochre}}}{झार्धानि\Dn{} झस्यार्धानि झार्धानि\Dn{} वक्ष्यमाणानि मन्दशीघ्रोच्चवृत्तानि झार्धप्रमाणानि प्रतिपत्तव्यानि\Dn{} मन्दवृत्तमित्येकवचननिर्देशः\Dn{} ‘प्रत्येकं वाक्यपरिसमाप्तिः’ इत्यनेन न्यायेन मन्दवृत्तं शशिनः छ, सप्त झार्धानि, सार्धैकत्रिंशद् भागाः ; यथोक्तेभ्यो मन्दोच्चभागविधानक्रमेण सवितृ-बुध-भृगु-कुज-गुरु-शनयः परिगृह्यन्ते\Dn{} सवितुः ग, त्रीणि झार्धानि, सार्धत्रयोदशभागाः\Dn{} बुधस्य छ, सप्त झार्धानि, सार्धैकत्रिंशद्भागाः\Dn{} भृगोः घ, चत्वारि झार्धानि, अष्टादशभागाः\Dn{}}
\Or{\AtKey{oA10.12-14}}{\hyperlink{eA10.12-14}{\color{Ochre}}}{कुजस्य ढ, चतुर्दश झार्धानि, त्रिषष्टिभागाः\Dn{} गुरोः छ, सप्त झार्धानि, सार्धैकत्रिंशद्भागाः\Dn{} शनेः झ, नव झार्धानि, सार्धचत्वारिंशद्भागाः\Dn{} यथोक्तेभ्यः यथा उक्तं यथोक्तं, तेभ्यो यथोक्तेभ्यः\Dn{} \LeafS{38}सवित्रादीनां च मन्दोच्चेभ्यः\Dn{} ननु चात्र सम्बन्धलक्षणया षष्ठ्या भवितव्यं, यथोक्तानामिति\Dn{} नैतदस्ति\Dn{}}
\Or{\AtKey{oA10.19-21}}{\hyperlink{eA10.19-21}{\color{Ochre}}}{यथोक्तेभ्य इति अनया पञ्चम्या मन्दोच्चविशुद्धेभ्यो राशिभ्यः मन्दोच्चादधिकेभ्यो राशिभ्यो वा राश्यादिभ्यो ज्याविभागेन एते परिधयो गुणकाराः\Dn{} यथोक्तेभ्य इत्यनेनैव वचनेन मन्दोच्चं ग्रहमध्यात्पात्यते, परिशिष्टस्य ज्यासङ्कलनाय त्रैराशिकं क्रियते\Dn{} परिधिसंस्कारकरणं च त्रैराशिकप्रसिद्ध्यर्थम्\Dn{}}
\Or{\AtKey{oA10.22-25}}{\hyperlink{eA10.22-25}{\color{Ochre}}}{यद्यस्य षष्टिशतत्रयपरिधेरियं ज्या ततोऽभीष्टग्रहपरिधेः का ज्या लभ्यते\Dn{} सैव ज्या भुजाफलं कोटिफलं चेत्यभिधीयते\Dn{} तत्र झार्धेनापवर्त्य षष्टिशतत्रयपरिधिं यथोक्ताश्च ग्रहपरिधयः झार्धापवर्तिताः\Dn{} तेन गुणकारभागहारयोः झार्धापवर्तितयोः कर्मणि क्रियमाणे इष्टज्याया अशीतिर्भागहारः यथोक्ताक्षरसङ्ख्यापरिधयो गुणकाराः\Dn{}}
\Or{\AtKey{oA10.26-28}}{\hyperlink{eA10.26-28}{\color{Ochre}}}{शीघ्रोच्चपरिधयः—झा, नव झार्धानि, चत्वारिंशत् सार्धा भागाः शनेः\Dn{} ग्ड, षोडश झार्धानि, द्वासप्ततिभागा गुरोः\Dn{} ग्ला, त्रिपञ्चाशत् झार्धानि, शतद्वयमष्टत्रिंशदुत्तरं सार्धं भागानां कुजस्य\Dn{} र्ध, एकोनषष्टिः झार्धानि, पञ्चषष्ट्यधिकशतद्वयं सार्धं भागानां भृगोः\Dn{} द्ड एकत्रिंशत् झार्धानि, एकोनचत्वारिंशदुत्तरं शतं सार्धं भागानां बुधस्य\Dn{} शनि-गुरु-कुज-भृगु-बुधोच्चशीघ्रेभ्यः\Dn{} शनि-गुरु-कुज-भृगु-बुधानामुच्चशीघ्राः तेभ्यः शनि-गुरु-कुज-भृगुबुधोच्चशीघ्रेभ्यः\Dn{}}
\Or{\AtKey{oA10.33-35}}{\hyperlink{eA10.33-35}{\color{Ochre}}}{शीघ्रोच्चेभ्य इति वक्तव्ये उच्चशीघ्रेभ्य इति विपरीतनिर्देशं कुर्वन्नाचार्यो ज्ञापयति— शीघ्रोच्चाद् ग्रहः शोध्यत इति\Dn{} तस्माच्छुद्धशेषाज्ज्या उत्पाद्यन्ते\Dn{} ताभिस्त्रैराशिकं पूर्ववत्\Dn{} पूर्वमाचार्येण मन्दक्रमेण ग्रहाः निर्दिष्टाः\Dn{} शशी सर्वेभ्यः शीघ्रो लक्ष्यते, तस्मान्मन्दः सविता, ततो मन्दः बुधः, तथोत्तरं भृगु-कुज-गुरु-शनयः\Dn{}}
\Or{\AtKey{oA10.38-40}}{\hyperlink{eA10.38-40}{\color{Ochre}}}{अयं पुनः शीघ्रक्रमः, शनि-गुरु-कुज-भृगु-बुधा इति\Dn{} एते शन्यादयः यथोत्तरं शीघ्राः\Dn{} एवमिदं नवमं गीतिकासूत्रम्\DDn\,१०\DDn{}}
\OrVerse{o-s10}{श्लोकः ११}{युग्मपदे वृत्तानि}
\Or{\AtKey{oA11.1}}{\hyperlink{eA11.1}{\color{Ochre}}}{एतेभ्य एव मन्दशीघ्रेभ्यो द्वितीयचतुर्थपदपरिधिप्रमाणपरिज्ञानायाह—}
\VerseAs{\AtKey{oA11.2}}{मन्दात् ङ-ख-द-ज-डा\\\relax वक्रिणां द्वितीये पदे चतुर्थे च\Dn{}\\\relax जा-ण-क्ल-छ्ल-झ्नोच्चा-\\\relax च्छीघ्रात् , गियिङश कुवायुकक्ष्यान्त्या\DDn\,११\DDn{}}
\Or{\AtKey{oA11.3}}{\hyperlink{eA11.3}{\color{Ochre}}}{\LeafS{39}मन्दात् , ङ ख द ज डा इत्येतान्यविभक्तिकानि, वक्रिणां, द्वितीये, पदे, चतुर्थे, च, जा ण क्ल छ्ल झ्न एतान्यविभक्तिकानि, उच्चात्, शीघ्रात्, गियिङश अविभक्तिकः, कुवायुकक्ष्या, अन्त्या\Dn{}}
\Or{\AtKey{oA11.4-6}}{\hyperlink{eA11.4-6}{\color{Ochre}}}{मन्दात्\Dn{} तथैव मन्दोच्चविशुद्धात् राश्यादिकादुत्पन्नाया ज्यायाः एते परिधिसंज्ञिता गुणकाराः\Dn{} तथैव झार्धप्रमाणपरिमिताः—बुधस्य ङ, पञ्च झार्धानि, द्वाविंशतिस्सार्धभागाः, भृगोः ख, द्वे झार्धे, नव भागाः\Dn{} कुजस्य द, अष्टादश झार्धानि, एकाशीतिभागाः\Dn{} गुरोः ज, अष्टौ झार्धानि, षट्त्रिंशद्भागाः\Dn{} शनेः डा, त्रयोदश झार्धानि, अष्टपञ्चाशत् सार्धभागाः\Dn{}}
\Or{\AtKey{oA11.10-14}}{\hyperlink{eA11.10-14}{\color{Ochre}}}{वक्रिणां द्वितीये पदे चतुर्थे च\Dn{} वक्रं येषां ते वक्रिणः\Dn{} वक्रिण इत्यनेन शशिसवित्रोः अग्रहणम् , येन तयोर्वक्रा गतिर्नास्ति\Dn{} वक्रिणश्च बुध-भृगुकुज-गुरु-शनयः\Dn{} तेषामेते परिधयः\Dn{} द्वितीये पदे चतुर्थे च\Dn{} ये पूर्वाभिहिताः परिधयः ते उत्सर्गेण चतुर्षु पदेषु प्राप्ताः\Dn{} तेषां द्वितीयचतुर्थयोः पदयोरेते परिधयोऽपवादेनाभिधीयन्ते\Dn{} द्वितीयचतुर्थपादव्यतिरेकेण पूर्वोक्त-परिधीनां विषयः\Dn{} चकारः द्वितीयेषु च चतुर्थेषु चेत्येतदर्थं समुच्चिनोति\Dn{}}
\Or{\AtKey{oA11.20-22}}{\hyperlink{eA11.20-22}{\color{Ochre}}}{अथवा— वक्रिणां द्वितीये पदे\Dn{} एते बुधादयो ग्रहाः द्वितीये पदे वक्रिणो भवन्ति\Dn{} वक्रां गतिं चरन्तीत्यर्थः\Dn{}}
\Or{\AtKey{oA11.23}}{\hyperlink{eA11.23}{\color{Ochre}}}{ननु च मन्दग्रहणानन्तरं द्वितीये पदे वक्रिण इत्युच्यन्ते, तेन मन्दोच्चस्य द्वितीयपदे वक्रपरिज्ञानं प्राप्नोति, तच्च नेष्यते\Dn{}}
\Or{\AtKey{oA11.24-27}}{\hyperlink{eA11.24-27}{\color{Ochre}}}{नैतदस्ति\Dn{} वक्रिणो द्वितीये पदे बुधादय इति सामान्येनोच्यते\Dn{} “सामान्यचोदनाश्च विशेषेऽवतिष्ठन्त” इति विशेषेऽवस्थाप्यते\Dn{} कश्च विशेषः ? शीघ्रोच्चद्वितीयपदे एतेषां बुधादीनां वक्रपरिज्ञानमित्ययं विशेषः\Dn{} उक्तं च— मन्दोच्चादनुलोमं प्रतिलोमं चैव शीघ्रोच्चात्\Dn{}}
\Or{}{}{\LeafS{40}इति\Dn{} चतुर्थे च\Dn{} एते परिधयः द्वितीये चतुर्थे च पदे गुणकाराः\Dn{} द्वितीय एव पदे वक्रपरिज्ञानमन्यत्रापि—}
\VerseQs{\AtKey{oA11.34}}{प्रथमे दृश्यविधानं द्वितीयपदगास्तु वक्रगास्सर्वे\Dn{}\\\relax अनुवक्रगास्तृतीये पदे चतुर्थेऽस्तमुपयान्ति\DDn{} इति\Dn{}}
\Or{\AtKey{oA11.35-36}}{\hyperlink{eA11.35-36}{\color{Ochre}}}{जा ण क्ल छ्ल झ्न\Dn{} शीघ्रोच्चात् द्वितीयचतुर्थयोः पदयोः परिधयः\Dn{} शनेः जा, अष्टौ झार्धानि, षट्त्रिंशद्भागाः\Dn{} गुरोः ण, पञ्चदश झार्धानि, सप्तषष्टिः सार्धभागाः\Dn{} कुजस्य क्ल, एकपञ्चाशत् झार्धानि, अर्धोनकं त्रिंशदुत्तरं शतद्वयं भागानाम्\Dn{} भृगोः छ्ल, सप्तपञ्चाशज्झार्धानि, सार्धं षट्पञ्चाशदुत्तरं शतद्वयं भागानाम्\Dn{} बुधस्य झ्न, एकोनविंशज्झार्धानि त्रिंशदुत्तरं शतं सार्धं भागानाम्\Dn{}}
\Or{\AtKey{oA11.42-43}}{\hyperlink{eA11.42-43}{\color{Ochre}}}{उच्चाच्छीघ्रात्\Dn{} अत्रापि शीघ्रोच्चादिति वक्तव्ये उच्चाच्छीघ्रादिति विपरीतग्रहणं कुर्वन्नाच्चार्यो ज्ञापयति— शीघ्रोच्चाद् ग्रहः शोध्यत इति\Dn{} पदचतुष्टयग्रहणाच्च कर्मचतुष्टयम्— प्रथमं मन्दोच्चकर्म, तदनन्तरं शीघ्रकर्म, पुनर्मन्दकर्म, तदनन्तरं शीघ्रकर्म\Dn{} ततो ग्रहस्फुटो लभ्यते\Dn{} रविचन्द्रयोरेकपरिधिनिर्देशात् एकमेव कर्म\Dn{}}
\Or{\AtKey{oA11.47-49}}{\hyperlink{eA11.47-49}{\color{Ochre}}}{अथ कश्चिज्ज्यारहितं कर्म कर्तुमिच्छति, तदर्थमाह—गियिङश कुवायुकक्ष्यान्त्या\Dn{} त्रयस्त्रिंशच्छतानि पञ्चसप्तत्यधिकानि [ ३३७५ ] कुवायुकक्ष्याप्रमाणम्\Dn{} कुः भूः, कुवायुः भूसम्बन्धी वायुः, तस्येयमन्त्या कक्ष्या\Dn{} एतावतो वायुकक्ष्यापरिच्छिन्नाकाशप्रदेशात् परतो नियतो वायुर्येन नियतगतिना प्रवहेण ज्योतिश्चक्रमिदं भ्राम्यते\Dn{} कुवायुकक्ष्याप्रमाणपरिच्छिन्नादाकाशप्रदेशादारादनियता वायव इतस्ततः परिभ्रमन्ति\Dn{}}
\Or{\AtKey{oA11.52-54}}{\hyperlink{eA11.52-54}{\color{Ochre}}}{कुवायुकक्ष्यायाः ग्रहकर्म—येऽभीष्टा भागास्तांश्चक्रार्धभागेभ्यो विशोध्य शेषं तैरेवाभीष्टभागैः गुणितं प्रतिराश्य एकं कुवायुकक्ष्याया द्वादशगुणितायाः शोध्यते, ततः शेषस्य यश्चतुर्थोंशः स भागहारः\Dn{} यत् प्रतिराशितं तदन्त्यफलेन गुणितं भागहारेण विभजेत्\Dn{} लब्धमभीष्टफलम्\Dn{} उक्तं चास्माभिः कर्मनिबन्धे—}
\VerseQs{\AtKey{oA11.56}}{मख्यादिरहितं कर्म कथ्यते तत्समासतः\Dn{}\\\relax चक्रार्धांशकसमूहाद् विशोध्या ये भुजांशकाः\DDn{}}
\VerseQs{\AtKey{oA11.57}}{तच्छेषगुणिता द्विष्ठाः शोध्याः खखेषुखाब्धितः\Dn{}\\\relax शेषस्य चतुर्थांशेन द्विष्ठमन्त्यफलाहतम्\DDn{}}
\VerseQs{\AtKey{oA11.58}}{\LeafS{41}बाहुकोट्योः फलं कृत्स्नं क्रमोत्क्रमगुणस्य वा\Dn{}}
\Or{\AtKey{oA11.59}}{\hyperlink{eA11.59}{\color{Ochre}}}{इति दशमं गीतिकासूत्रम्\DDn\,११\DDn{}}
\OrVerse{o-s11}{श्लोकः १२}{खण्डज्याः}
\Or{\AtKey{oA12.1}}{\hyperlink{eA12.1}{\color{Ochre}}}{अत्राशेषग्रहकर्म, तच्च ज्याप्रतिबन्धमित्यतो ज्यादर्शनार्थमाह—}
\VerseAs{\AtKey{oA12.2}}{मखि भखि फखि धखि णखि ञखि\\\relax ङखि हस्झ स्ककि किष्ग श्घकि किघ्व\Dn{}\\\relax घ्लकि किग्र हक्य धकि किच\\\relax स्ग झश ङ्व क्ल प्त फ छ कलार्धज्याः\DDn\,१२\DDn{}}
\Or{\AtKey{oA12.3-7}}{\hyperlink{eA12.3-7}{\color{Ochre}}}{‘मख्या’दयो निगदेनैव व्याख्याताः\Dn{} कलार्धज्याः\Dn{} कलाश्च ताः अर्धज्याश्च कलार्धज्याः\Dn{} एता ज्या लिप्ताप्रमाणपरिमिताः\Dn{} अर्धज्याभिर्यतः शास्त्रव्यवहारः तेनार्धज्यैवोक्ता\DDn\,१२\DDn{}}
\OrVerse{o-s12}{श्लोकः १३}{दशगीतिकाफलम्}
\Or{\AtKey{oA13.1}}{\hyperlink{eA13.1}{\color{Ochre}}}{दशगीतिकासूत्रपरिज्ञानफलप्रदर्शनायाह—}
\VerseAs{\AtKey{oA13.2}}{दशगीतिकसूत्रमिदं\\\relax भूग्रहचरितं भपञ्जरे ज्ञात्वा\Dn{}\\\relax ग्रहभगणपरिभ्रमणं\\\relax स याति भित्त्वा परं ब्रह्म\DDn\,१३\DDn{}}
\Or{\AtKey{oA13.3-4}}{\hyperlink{eA13.3-4}{\color{Ochre}}}{अत्र परिभाषागीतिका दशगीतिका गृह्यन्ते\Dn{} एतद् दशगीतिकसूत्रं भूग्रहचरितम्\Dn{} भुवि लोके\Dn{} ग्रहाणां चरितनिबन्धनत्वादेतदेव दशगीतिकसूत्रं ग्रहचरितं, ग्रहचरितहेतुत्वाद् वा यथासुखं कृतमिति\Dn{} \LeafS{42}भुवि ग्रहचरितं भूग्रहचरितम्\Dn{} नान्यलोके ग्रहचरितनिबन्धनमस्ति यतो दशगीतिकसूत्रं तेनोच्यते भूग्रहचरितम्\Dn{}}
\Or{\AtKey{oA13.9-10}}{\hyperlink{eA13.9-10}{\color{Ochre}}}{भपञ्जरे ज्ञात्वा\Dn{} भपञ्जरो गोलः, तस्मिन् गोले तद् ग्रहचरितं ज्ञात्वा, अवगम्य, ग्रहाणां स्फुटगतेः प्रतिपत्तिहेतुर्यतो गोलः, एतद् ग्रहाणां भानां च परिभ्रमणमार्गं भित्त्वा परं ब्रह्म याति\Dn{} यो गोले समग्रं दशगीतिकसूत्रप्रतिबद्धं ग्रहचरितं जानाति स परं ब्रह्म यातीति\DDn\,१३\DDn{}}
\VerseQs{\AtKey{oA13.12}}{दशगीतिकसूत्रार्था व्याख्याता भास्करेण मन्दधियाम्\Dn{}\\\relax प्रतिपत्तये प्रकामं सर्वो हि समानभूतये यतते\DDn{}}
\ColoS{\AtKey{oA13.13}}{इति भास्करस्य कृतौ
दशगीतिकासूत्रव्याख्या परिसमाप्ता\DDn{}}
\OrPart{o-ganita}{Mathematics (Sanskrit)}{गणितपादः}
\OrVerse{o-s13}{श्लोकः १}{मङ्गलं गणितस्वरूपं च}
\VerseQs{\AtKey{oG01.1}}{\LeafS{43}यन्नामसंस्मरणमात्रभवाभवानि\\\relax श्रेयोऽशुभानि विबुधासुरमानवानाम्\Dn{}\\\relax तस्मै सकृष्णकमलोद्भवमौलिघृष्ट-\\\relax पादारविन्दयुगलाय नमः शिवाय\DDn\,१\DDn{}}
\VerseQs{\AtKey{oG01.2}}{आचार्यार्यभटस्तपोभिरमलैराराध्य पद्मोद्भवं\\\relax यल्लेभे ग्रहचारसारविषयं बीजं महार्थं स्फुटम्\Dn{}\\\relax तस्यातीन्द्रियगोचरार्थनिपुणस्पष्टोरुसद्वस्तुनो\\\relax व्याख्यानं गुरुपादलब्धमधुना किञ्चिन्मया लिख्यते\DDn\,२\DDn{}}
\Or{\AtKey{oG01.3-7}}{\hyperlink{eG01.3-7}{\color{Ochre}}}{अथ आचार्यार्यभटमुखारविन्दविनिस्सृतं पदार्थत्रयं— गणितं, कालक्रिया, गोल इति यदेतद्गणितं तद् द्विविधं चतुर्षु सन्निविष्टम्\Dn{} वृद्धिर्ह्यपचयश्चेति द्विविधम्\Dn{} वृद्धिः संयोगः, अपचयो ह्रासः\Dn{} एताभ्यां भेदाभ्यामशेषगणितं व्याप्तम्\Dn{} आह च—}
\VerseQs{\AtKey{oG01.8}}{संयोगभेदा गुणनागतानि शुद्धेश्च भागो गतमूलमुक्तम्\Dn{}\\\relax व्याप्तं समीक्ष्योपचयक्षयाभ्यां विद्यादिदं द्व्यात्मकमेव शास्त्रम्\DDn{}}
\Or{\AtKey{oG01.9-13}}{\hyperlink{eG01.9-13}{\color{Ochre}}}{संयोगस्य वृद्धेः, भेदाः गुणनागतानि\Dn{} तानि च— असदृशयो राश्योरभ्यासो गुणना, यथा चतुर्णां पञ्चानां च विंशतिः\Dn{} गतं सदृशाभ्यासो वर्गो घनश्च\Dn{} \LeafS{44}द्विगतं वर्गः, यथा चतुर्णां चतुर्णां च षोडश\Dn{} एवं त्रिगतं घनः, यथा चतुर्णां चतुर्णां चतुर्णाञ्च चतुष्षष्टिः\Dn{} ‘शुद्धेश्च’ इत्यत्र योगार्थं चकारः पठ्यते\Dn{} तेन श्रेढीकुट्टाकारादिषु लोके चानियतस्वरूपवृद्धिः सा च परिगृहीता भवति\Dn{}}
\Or{\AtKey{oG01.16-19}}{\hyperlink{eG01.16-19}{\color{Ochre}}}{शुद्धेश्च भागो गतमूलमुक्तम्\Dn{} शुद्धेरपचयस्य भेदो भागो, गतानां मूलानि च\Dn{} अत्रापि श्रेढीकुट्टाकारादि[षु] लोके चानियतस्वरूपोऽपचयः चकारादेव परिगृह्यते\Dn{} एवं शास्त्रे, लोके च न सोऽस्ति गणितप्रकारः योऽयं वृद्ध्यात्मकोऽपचयात्मको वा न भवति\Dn{}}
\Or{\AtKey{oG01.20-22}}{\hyperlink{eG01.20-22}{\color{Ochre}}}{यद्येवम् अत्र कथं प्रक्रिया परिकल्पनीया ? यत्र चतुर्भागः पञ्चभागेन गुणितो जातो विंशतिभागः\Dn{} इयं च गुणना संयोगस्य भेद उच्यते\Dn{} स चायं शुद्धेर्भेद आपतितः\Dn{} यत्र चतुर्भागेन विंशतिभागस्य भागः, तत्र दृष्टः पञ्चभागः\Dn{} एवमयं शुद्धेर्भेदः संयोगभेद आपतितः\Dn{}}
\Or{\AtKey{oG01.25-29}}{\hyperlink{eG01.25-29}{\color{Ochre}}}{उभयत्र परिहार उच्यते— आयतचतुरश्रक्षेत्रे चतुःपञ्चके विंशति चतुरश्रक्षेत्राणि\Dn{} तत्रैकस्यायामः पञ्चभागः, विस्तारश्चतुर्भागः\Dn{} तयोरभ्यासः फलं क्षेत्रस्य विंशतिभागः\Dn{} विंशतिभागस्य चतुर्भागः पञ्चभाग इति न दोषः\Dn{} एवं क्षेत्रगणिते परिहारः\Dn{} राशिगणिते परिहारार्थं यत्नः करणीयः\Dn{} अपर आह— “गणितं कालक्षेत्रं द्विधा”\Dn{} एवं करणीपरिकर्म—}
\VerseQs{\AtKey{oG01.32}}{कर्णभुजयोः समत्वं करोति यस्मात्ततः करणी\Dn{}}
\Or{\AtKey{oG01.33-35}}{\hyperlink{eG01.33-35}{\color{Ochre}}}{गणितं द्विप्रकारम्— राशिगणितं क्षेत्रगणितम्\Dn{} अनुपातकुट्टाकारादयो गणितविशेषाः राशिगणितेऽभिहिताः, श्रेढीच्छायादयः क्षेत्रगणिते\Dn{} तदेवं राश्याश्रितं क्षेत्राश्रितं वा अशेषं गणितम्\Dn{} यदेतत्करणीपरिकर्म तत् क्षेत्रगणित एव\Dn{} यद्यप्यन्यत्र करणीपरिकर्म, तथापि तस्य न कर्णभुजाकोटिप्रतिपादकत्वमिति न दोषः\Dn{} \LeafS{45}एतच्च करणीपरिकर्मत्वं यत्कर्णादिप्रतिपादकत्वम्\Dn{}}
\Or{\AtKey{oG01.39-41}}{\hyperlink{eG01.39-41}{\color{Ochre}}}{चतुर्षु सन्निविष्टं, चत्वारि बीजानि, तेषु सन्निविष्टम्\Dn{} उक्तं गणितम्\Dn{} कालक्रियागोलौ तत्र तत्रैवोपदेक्ष्यामः\Dn{}}
\Or{\AtKey{oG01.42}}{\hyperlink{eG01.42}{\color{Ochre}}}{अत्राचार्यार्यभटः शास्त्रमारभमाणः चेतसि इष्टदेवताप्रणामो हि भक्त्या प्रयुक्तः—}
\VerseAs{\AtKey{oG01.43}}{ब्रह्म-कु-शशि-बुध-भृगु-रवि-\\\relax कुज-गुरु-कोण-भगणान् नमस्कृत्य\Dn{}\\\relax आर्यभटस्त्विह निगदति\\\relax कुसुमपुरेऽभ्यर्चितं ज्ञानम्\DDn\,१\DDn{}}
\Or{\AtKey{oG01.44-45}}{\hyperlink{eG01.44-45}{\color{Ochre}}}{ब्रह्मा अस्येष्टदेवता\Dn{} इष्टदेवताप्रणामो हि भक्त्या प्रयुक्तः स्वाभिलषितेष्टकार्यविघातिनो विघ्नान् विनिहन्ति\Dn{} अथवा देवासुरमुकुटमणिमयूखमालालङ्कृतचरणत्वात् सर्वासां देवतानां प्रधानतमो ब्रह्मा, अतस्तस्यादौ नमस्क्रियां कृतवानाचार्यः\Dn{} अथवा आचार्येण स्वायंभुवसिद्धान्तसंक्षेपवस्तुरचना प्रस्तुता, स्वायंभुवसिद्धान्तस्य च विधाता भगवान् वेधाः, ततोऽस्य युज्यते प्रथमं प्रणामस्तं कर्तुम्\Dn{}}
\Or{\AtKey{oG01.48-49}}{\hyperlink{eG01.48-49}{\color{Ochre}}}{अक्षदेशान्तरायत्ता ग्रहगतिः, तौ चाक्षदेशान्तरविशेषौ भूवशादिति तदनन्तरं नमस्कृतवान् भुवम्\Dn{} शश्यादीनुपर्युपर्यवस्थितांस्तद्गतिनिबन्धनत्वात् शास्त्रस्येति नमस्कृतवान्\Dn{} ब्रह्मा च कुश्च शशी च बुधश्च भृगुश्च रविश्च कुजश्च गुरुश्च कोणश्च भगणाश्च ब्रह्मकु-शशि-बुध-भृगु-रवि-कुज-गुरु-कोण-भगणाः\Dn{} अतस्तान् ब्रह्म-कु-शशि-बुध-भृगु-रविकुज-गुरु-कोण-भगणान्, नमस्कृत्य प्रणम्येत्यर्थः\Dn{}}
\Or{\AtKey{oG01.52-53}}{\hyperlink{eG01.52-53}{\color{Ochre}}}{भानि ज्योतींषि अश्विन्यादीनि, तेषां गणो भगणः\Dn{} यदत्र शश्यादीनामुपर्युपर्यवस्थाने वक्तव्यं तत् कालक्रियापादे वक्ष्यामः\Dn{} आर्यभट इति स्वसंज्ञाभिधानेनान्याः स्वायंभुवसिद्धान्तानुसारिण्यः कृतयः सन्तीत्येतत्प्रदर्शयति\Dn{} तेन बहुत्वात्स्वायंभुवसिद्धान्तानुसारिणीनां कृतीनां केनेयं कृतिः कृतेति न ज्ञायते\Dn{} अतः स्वसंज्ञाभिधानम्\Dn{} यथा “कौटिल्येन कृतं शास्त्रम्” इति\Dn{} ‘तु’-शब्दःपादपूरणे\Dn{} [‘इह’-शब्दः] अस्य पुरं प्रदर्शयति\Dn{} निगदति ब्रवीति\Dn{}}
\Or{\AtKey{oG01.61-64}}{\hyperlink{eG01.61-64}{\color{Ochre}}}{कुसुमपुरेऽभ्यर्चितं ज्ञानम्\Dn{} कुसुमपुरं पाटलिपुत्रं, तत्राभ्यर्चितं ज्ञानं निगदति\Dn{} \LeafS{46}एवमनुश्रूयते— अयं किल स्वायंभुवसिद्धान्तः कुसुमपुरनिवासिभिः कृतिभिः पूजितः, सत्स्वपि पौलिश-रोमक-वासिष्ठ-सौर्येषु\Dn{} तेनाह— ‘कुसुमपुरेऽभ्यर्चितं ज्ञानमि’ति\DDn\,१\DDn{}}
\OrVerse{o-s14}{श्लोकः २}{संख्यास्थानानि}
\Or{\AtKey{oG02.1}}{\hyperlink{eG02.1}{\color{Ochre}}}{सङ्ख्यास्थाननिरूपणार्थमाह—}
\VerseAs{\AtKey{oG02.2}}{एकं च दश च शतं च\\\relax सहस्रं त्वयुतनियुते तथा प्रयुतम्\Dn{}\\\relax कोट्यर्बुदं च वृन्दं\\\relax स्थानात् स्थानं दशगुणं स्यात्\DDn\,२\DDn{}}
\Or{\AtKey{oG02.3-6}}{\hyperlink{eG02.3-6}{\color{Ochre}}}{लघ्वर्थं सङ्ख्यास्थानानि प्रक्रम्यन्ते\Dn{} अन्यथा हि सङ्ख्यास्थान निरूपणाभावात् गुरुर्गणितविधिः स्यात्\Dn{} कथम् ? रूपबहुत्वस्थापनायां रूपाणि बहूनि स्थापयितव्यानि भवन्ति\Dn{} सत्यां पुनः स्थानकल्पनायां यद्रूपैर्बहुभिर्निर्वर्त्यं कर्म तदेकेनैव निर्वर्तयितुं शक्यते\Dn{}}
\Or{\AtKey{oG02.7-10}}{\hyperlink{eG02.7-10}{\color{Ochre}}}{एकं च दश च शतं च सहस्रम्\Dn{} एतेषां एकदशशतसहस्राणां प्रथमद्वितीयतृतीयचतुर्थानि स्थानानि\Dn{} तु पादपूरणे\Dn{} अयुतनियुते अयुतं च नियुतं च अयुतनियुते\Dn{} अयुतस्य पञ्चमं स्थानम्\Dn{} दशसहस्राणि अयुतम्\Dn{} नियुतस्य षष्ठं स्थानम्\Dn{} नियुतं लक्षः\Dn{} तथा तेनैव प्रकारेण प्रयुतस्य सप्तमं स्थानम्\Dn{} दशलक्षाः प्रयुतम्\Dn{}}
\Or{\AtKey{oG02.17-22}}{\hyperlink{eG02.17-22}{\color{Ochre}}}{कोटिः, कोट्याः अष्टमं स्थानम्\Dn{} लक्षाः शतं, कोटिः\Dn{} अर्बुदम्, अर्बुदस्य नवमं स्थानम्\Dn{} दशकोट्योऽर्बुदम्\Dn{} वृन्दम्, वृन्दस्य दशमं स्थानम्\Dn{} कोटिशतं वृन्दम्\Dn{}}
\Or{\AtKey{oG02.23-24}}{\hyperlink{eG02.23-24}{\color{Ochre}}}{स्थानात्स्थानं दशगुणं स्यात्\Dn{} स्थानात्स्थानमन्यत् दशगुणं स्वपरिकल्पितस्थानात् उत्तरं स्थानं दशगुणं भवतीति यावत्\Dn{}}
\Or{\AtKey{oG02.25-28}}{\hyperlink{eG02.25-28}{\color{Ochre}}}{किमर्थमिदमुच्यते\Dn{} ननु च एतानि स्थानानि अनन्तरापेक्षया दशगुणान्येव\Dn{} यद्येभ्योऽन्यस्थानपरिग्रहार्थं वचनं तथा सति स्थानाभिधानमनर्थकम्\Dn{} \LeafS{47}कुतः ? स्थानात् स्थानं दशगुणं स्यादित्यनेनैवाभिहिता, अभिहितस्थानपरिग्रहस्य सिद्धत्वात्\Dn{}}
\Or{\AtKey{oG02.29-31}}{\hyperlink{eG02.29-31}{\color{Ochre}}}{नैष दोषः\Dn{} स्थानात्स्थानं दशगुणं स्यादित्येतल्लक्षणम्\Dn{} एकादीनि स्थानान्यस्य लक्षणस्योदाहृतानि\Dn{}}
\Or{\AtKey{oG02.32-33}}{\hyperlink{eG02.32-33}{\color{Ochre}}}{नैतदस्ति\Dn{} न हि सूत्रकाराः संक्षेपविवक्षवो लक्षणमुदाहरणं ब्रूयुः\Dn{}}
\Or{\AtKey{oG02.34-36}}{\hyperlink{eG02.34-36}{\color{Ochre}}}{नैवं विज्ञायते\Dn{} यदा लक्षणमुदाहरणं च निरर्थकं तर्हि एकादिवृन्दान्तायाः सङ्ख्यायास्संज्ञा निरूप्यन्ते\Dn{} स्थानात्स्थानं दशगुणमिति एकादिसङ्ख्यायाः स्थाननिरूपणमात्रमेवोपदिश्यते, उपयोगाभावान्न सङ्ख्यासंज्ञा\Dn{}}
\Or{\AtKey{oG02.37-40}}{\hyperlink{eG02.37-40}{\color{Ochre}}}{अत्रैतत्प्रष्टव्यम्— कैषां स्थानानां शक्तिः, यदेकं रूपं दश शतं सहस्रं च भवति\Dn{} सत्यां चैतस्यां स्थानशक्तौ क्रायका विशेषेष्टक्रय्यभाजनाः स्युः\Dn{} क्रय्यं च विवक्षातोऽल्पं बहु च स्यात्\Dn{} एवं च सति लोकव्यवहारान्यथाभावप्रसङ्गः\Dn{}}
\Or{\AtKey{oG02.41-44}}{\hyperlink{eG02.41-44}{\color{Ochre}}}{नैष दोषः\Dn{} स्थाने व्यवस्थितानि रूपाणि दशादीनि कृतानि\Dn{} किं तर्हि तैः ? तानि प्रतिपाद्यन्ते लेखागमन्यायेन\Dn{} अथवा लघ्वर्थं स्थानानि प्रक्रम्यन्त इत्युक्तमस्माभिः\Dn{} न्यासश्च स्थानानाम्— ० ० ० ० ० ० ० ० ० ०\DDn\,२\DDn{}}
\OrVerse{o-s15}{श्लोकः ३}{वर्गघनौ}
\Or{\AtKey{oG03.1}}{\hyperlink{eG03.1}{\color{Ochre}}}{वर्गपरिकर्मप्रदर्शनायार्यापूर्वार्धमाह—}
\VerseAs{\AtKey{oG03.2}}{वर्गः समचतुरश्रः फलं च सदृशद्वयस्य संवर्गः\Dn{}}
\Or{\AtKey{oG03.3-7}}{\hyperlink{eG03.3-7}{\color{Ochre}}}{वर्गः करणी कृतिः वर्गणा यावकरणमिति पर्यायाः\Dn{} समाश्चतस्रः अश्रयो यस्य सोऽयं [सम]चतुरश्रः क्षेत्रविशेषः, स वर्गः\Dn{} समचतुरश्रक्षेत्रविशेषः संज्ञी, वर्गः संज्ञा\Dn{} अत्र संज्ञिसंज्ञयोरभेदेन उपचारेण उच्यते ‘वर्गः समचतुरश्रः’ इति\Dn{} यथा ‘मांसपिण्डो देवदत्तः’ इति\Dn{}}
\Or{\AtKey{oG03.8-9}}{\hyperlink{eG03.8-9}{\color{Ochre}}}{अन्यथात्र यावान् समचतुरश्रक्षेत्रविशेषः तस्य सर्वस्यानिष्टस्यापि वर्गसंज्ञाप्रसङ्गः\Dn{} क्वान्यत्रानिष्टस्य समचतुरश्रक्षेत्रविशेषस्य वर्गसंज्ञाप्रसङ्गः ? उच्यते— असमकर्णस्य}
\FigPair{55}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (-21,0) -- (0,7.2) -- (21,0) -- (0,-7.2) -- cycle;
\node[inner sep=0pt] at (-11.38,6.15) {\FZ{४}};
\node[inner sep=0pt] at (11.38,6.15) {\FZ{४}};
\node[inner sep=0pt] at (11.38,-6.15) {\FZ{४}};
\node[inner sep=0pt] at (-11.38,-6.15) {\FZ{४}};
\end{tikzpicture}}{}{56.0mm}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (-9.5,0) -- (0,16.45) -- (9.5,0) -- (0,-16.45) -- cycle;
\draw[line width=0.5pt] (-9.5,0) -- (9.5,0);
\node[inner sep=0pt] at (-7.09,9.58) {\FZ{४}};
\node[inner sep=0pt] at (7.09,9.58) {\FZ{४}};
\node[inner sep=0pt] at (7.09,-9.58) {\FZ{४}};
\node[inner sep=0pt] at (-7.09,-9.58) {\FZ{४}};
\node[inner sep=0pt] at (0,2.4) {\FZ{४}};
\end{tikzpicture}}{}{56.0mm}
\Or{\AtKey{oG03.12-13}}{\hyperlink{eG03.12-13}{\color{Ochre}}}{\LeafS{48}समचतुरश्रक्षेत्रविशेषस्यास्य (परिलेखः १)\Dn{} द्विसमत्र्यश्रक्षेत्रस्य समुन्नतवदवस्थितस्यास्य (परिलेखः २)\Dn{}}
\Or{\AtKey{oG03.14}}{\hyperlink{eG03.14}{\color{Ochre}}}{वर्गसंज्ञाप्रसङ्गे को दोषः ? उच्यते— ‘फलं च सदृशद्वयस्य संवर्गः’ इति सदृशद्वयस्य संवर्गः फलं प्राप्नोति, न चेष्यते एवम्\Dn{} क्व तर्हि ? कर्णग्रहणं कर्तव्यम्; वर्गः समकर्णसमचतुरश्रक्षेत्रविशेष इति\Dn{} अथवा तुल्यसङ्ख्याभ्यां कर्णाभ्यामुपलक्षितस्यैव समचतुरश्रक्षेत्रविशेषस्य वर्गसंज्ञा जिज्ञास्यते\Dn{} कुतः ? नानिष्टार्थत्वाच्छास्त्रप्रवृत्तेः\Dn{} अथवा नैव लोके एवमाकारविशिष्टस्य समचतुरश्रक्षेत्रस्य समचतुरश्रसंज्ञा सुसिद्धा\Dn{}}
\Or{\AtKey{oG03.19-21}}{\hyperlink{eG03.19-21}{\color{Ochre}}}{आयतचतुरश्रक्षेत्रादिषु वर्गकर्मणोऽस्तित्वातेषामसमचतुरश्राणामपि वर्गसंज्ञाप्रसङ्गः\Dn{} नैष दोषः\Dn{} तेष्वपि यो वर्गः स समचतुरश्रक्षेत्रफलम्\Dn{} तद्यथा— समचतुरश्रक्षेत्रमालिख्य अष्टधा विभज्य त्रिकचतुष्कविस्तारायामानि चत्वारि आयतचतुरश्रक्षेत्राणि पञ्चकर्णानि परिकल्पयेत्\Dn{} तत्रैवं परिकल्पितचतुरश्रायतचतुरश्रक्षेत्रकर्णबाहुकं समचतुरश्रं क्षेत्रं मध्येऽवतिष्ठते\Dn{} यस्तत्रायतचतुरश्रक्षेत्रकर्णायतवर्गः, स चान्तःसमचतुरश्रक्षेत्रे फलम्\Dn{} त्रिभुजेऽप्येतदेव दर्शनम् , अर्धायतचतुरश्रत्वात् त्रिभुजस्य\Dn{} दुर्विदग्धप्रत्यायनाय च क्षेत्रमालिख्यते—}
\FigWith{\SAset}{\AtKey{oG03.28-30}}{\hyperlink{eG03.28-30}{\color{Ochre}}}{\LeafS{49}अस्माद् यो यो वर्गः समचतुरश्रक्षेत्रविशेषः\Dn{} एवं फलं च सदृशद्वयस्य संवर्गः\Dn{} संवर्ग इति अस्य समचतुरश्रस्य क्षेत्रफलं निरुच्यते\Dn{} सदृशस्य द्वयं सदृशद्वयम्\Dn{} अथवा सदृशद्वयं च तद्द्वयं च समसदृशद्वयम्\Dn{} सदृशद्वयस्य संवर्गः\Dn{} संवर्गो घातो गुणना हतिरुद्वर्तना इति पर्यायाः\Dn{} सदृशद्वयसंवर्गः फलं तस्य समचतुरश्रस्य\Dn{} सदृशद्वयसंवर्ग इत्यत्र इष्टबाहुवचनं कर्तव्यम्\Dn{} अन्यथा हि ययोः कयोश्चित्सदृशयोः संवर्गः फलं प्राप्नोति\Dn{}}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.6pt] (0,0) -- (44.8,0) -- (44.8,-44.8) -- (0,-44.8) -- cycle;
\draw[line width=0.6pt] (0,0) -- (39.2,0) -- (39.2,-39.2) -- (0,-39.2) -- cycle;
\draw[line width=0.6pt] (16.8,0) -- (39.2,-16.8) -- (22.4,-39.2) -- (0,-22.4) -- cycle;
\draw[line width=0.5pt] (16.8,0) -- (16.8,-22.4);
\draw[line width=0.5pt] (16.8,-16.8) -- (39.2,-16.8);
\draw[line width=0.5pt] (22.4,-16.8) -- (22.4,-39.2);
\draw[line width=0.5pt] (0,-22.4) -- (22.4,-22.4);
\node[inner sep=0pt] at (8.4,2.8) {\FZ{३}};
\node[inner sep=0pt] at (29.12,2.8) {\FZ{४}};
\node[inner sep=0pt] at (-2.8,-11.2) {\FZ{४}};
\node[inner sep=0pt] at (-2.8,-30.8) {\FZ{३}};
\node[inner sep=0pt] at (42,-8.4) {\FZ{३}};
\node[inner sep=0pt] at (42,-28) {\FZ{४}};
\node[inner sep=0pt] at (11.2,-42) {\FZ{४}};
\node[inner sep=0pt] at (30.8,-42) {\FZ{३}};
\node[inner sep=0pt] at (47.6,-22.4) {\FZ{८}};
\node[inner sep=0pt] at (22.4,-47.88) {\FZ{८}};
\node[inner sep=0pt] at (6.44,-8.96) {\FZ{५}};
\node[inner sep=0pt] at (30.52,-6.44) {\FZ{५}};
\node[inner sep=0pt] at (33.04,-30.8) {\FZ{५}};
\node[inner sep=0pt] at (8.96,-32.76) {\FZ{५}};
\end{tikzpicture}}{}{70}
\Or{\AtKey{oG03.38-40}}{\hyperlink{eG03.38-40}{\color{Ochre}}}{नैतदस्ति\Dn{} नहि फलार्थी अन्यक्षेत्रमुद्दिश्यान्ययोरभ्यासं करोति\Dn{} न ह्योदनार्थी पांसूनादत्ते\Dn{}}
\LabS{\AtKey{oG03.41}}{उद्देशकः—}
\VerseQs{\AtKey{oG03.42}}{एकादिनवान्तानां वर्गा ये तान् पृथक् पृथग् ब्रूहि\Dn{}\\\relax शतपादस्य च वर्गं शतस्य तेनैव युक्तस्य\DDn\,१\DDn{}}
\Or{\AtKey{oG03.43}}{\hyperlink{eG03.43}{\color{Ochre}}}{न्यासः— १, २, ३, ४, ५, ६, ७, ८, ९ ; शतपादः २५, शतमनेन युक्तम् १२५\Dn{}}
\Or{\AtKey{oG03.44}}{\hyperlink{eG03.44}{\color{Ochre}}}{यथासङ्ख्येनैकादिनवान्तानां फलं च ‘सदृशद्वयस्य संवर्गः’ इति लब्धाः वर्गाः, न्यासः— १, ४, ९, १६, २५, ३६, ४९, ६४, ८१\Dn{}}
\Or{\AtKey{oG03.45}}{\hyperlink{eG03.45}{\color{Ochre}}}{एवमेषां लक्षणानि सूत्राणि—}
\VerseQs{\AtKey{oG03.46}}{अन्त्यपदस्य च वर्गं कृत्वा द्विगुणं तदेव चान्त्यपदम्\Dn{}\\\relax शेषपदैराहन्यादुत्सार्योत्सार्य वर्गविधौ\DDn{}}
\Or{\AtKey{oG03.47-49}}{\hyperlink{eG03.47-49}{\color{Ochre}}}{इति, तैरेकादिनवान्तानां रूपाणां वर्गसङ्ख्या वक्तव्या\Dn{} कुतः ? अज्ञातायां वर्गसङ्ख्यायां यतोऽन्त्यपदस्य वर्गसङ्ख्या न शक्यते न्यस्तुम्\Dn{} अस्माकं पुनः सर्वं लक्षणेनैव संगृहीतम्\Dn{}}
\Or{\AtKey{oG03.50}}{\hyperlink{eG03.50}{\color{Ochre}}}{\LeafS{50}शतपादस्य वर्गः ६२५ ; शतस्य तेनैव युक्तस्य १५६२५\Dn{}}
\Or{\AtKey{oG03.51-52}}{\hyperlink{eG03.51-52}{\color{Ochre}}}{भिन्नवर्गोऽप्येवमेव\Dn{} किन्तु सदृशीकृतयोश्छेदांशराश्योः पृथक् पृथग् वर्गं कृत्वा छेदराशिवर्गेणांशराशिवर्गस्य भागलब्धं भिन्नवर्गः\Dn{}}
\LabS{\AtKey{oG03.53}}{उद्देशकः—}
\VerseQs{\AtKey{oG03.54}}{षण्णां सचतुर्थानां रूपस्य च पञ्चभागसहितस्य\Dn{}\\\relax रूपद्वितयस्य च मे ब्रूहि कृतिं नवमहीनस्य\DDn\,२\DDn{}}
\Or{\AtKey{oG03.55}}{\hyperlink{eG03.55}{\color{Ochre}}}{न्यासः— \Stk{६\\१\\४} \Stk{१\\१\\५} \Stk{२\\१\\९\Less{}}}
\Or{\AtKey{oG03.56-58}}{\hyperlink{eG03.56-58}{\color{Ochre}}}{करणम्— ‘छेदगुणं सांशम्’ इति \Stk{२५\\४}\Dn{} एतयोः छेदांशयो राश्योः पृथक् पृथग्वर्गराशी १६, ६२५. छेदराशिवर्गेणांशराशिवर्गं हृत्वा लब्धं \Stk{३९\\१\\१६}\Dn{} एवं शेषयोरपि यथासङ्ख्येन \Stk{१\\११\\२५} \Stk{३\\४६\\८१}\DDn\,२\DDn{}}
\Or{\AtKey{oG03.59}}{\hyperlink{eG03.59}{\color{Ochre}}}{घनपरिकर्मप्रदर्शनायार्यापरार्धमाह—}
\VerseAs{\AtKey{oG03.60}}{सदृशत्रयसंवर्गो घनस्तथा द्वादशाश्रिः स्यात्\DDn\,३\DDn{}}
\Or{\AtKey{oG03.61-63}}{\hyperlink{eG03.61-63}{\color{Ochre}}}{[सदृशत्रयस्य संवर्गः] सदृशत्रयसंवर्गः\Dn{} सदृशत्रयसंवर्गो घनो भवति\Dn{} घनो वृन्दं सदृशत्रयाभ्यास इति पर्यायाः\Dn{} स च द्वादशाश्रिः\Dn{} द्वादश अश्रयो यस्य सोऽयं द्वादशाश्रिः, स्यात् भवेत्\Dn{} ‘तथा’शब्देन समचतुरश्रतां घनस्य प्रतिपादयति\Dn{}}
\Or{\AtKey{oG03.67-69}}{\hyperlink{eG03.67-69}{\color{Ochre}}}{नैतदस्ति\Dn{} अन्तरेणापि ‘तथा’शब्दं अस्य घनस्य समचतुरश्रता शक्यत एव प्रतिपत्तुम्\Dn{} \LeafS{51}कुतः ? सदृशत्रयसंवर्ग इत्यनेन समचतुरश्रक्षेत्रफलस्य तत्क्षेत्रबाहुसदृशमेवोच्छ्रायमाचष्टे, यस्मात् क्षेत्रफलमुच्छ्रायगुणितं घनफलम्\Dn{}}
\Or{\AtKey{oG03.70}}{\hyperlink{eG03.70}{\color{Ochre}}}{अथवा ‘वर्गः समचतुरश्रः’ इत्यत्राधिकृतं समचतुरश्रग्रहणमनुवर्तते, अश्रयो यस्य मृदान्येन वा प्रदर्शयितव्याः\Dn{}}
\LabS{\AtKey{oG03.71}}{उद्देशकः—}
\VerseQs{\AtKey{oG03.72}}{एकादिनवान्तानां रूपाणां मे घनं पृथग् ब्रूहि\Dn{}\\\relax अष्टाष्टकवर्गघनं शतपादकृतेः कृतेश्चापि\DDn\,३\DDn{}}
\Or{\AtKey{oG03.73}}{\hyperlink{eG03.73}{\color{Ochre}}}{न्यासः— १, २, ३, ४, ५, ६, ७, ८, ९ ; अष्टाष्टकवर्गः ४०९६ ; शतपादकृतेः कृतिः ३९०६२५\Dn{}}
\Or{\AtKey{oG03.74}}{\hyperlink{eG03.74}{\color{Ochre}}}{एकादिनवान्तानां ‘सदृशत्रयसंवर्गो घनः’ इति यथासङ्ख्येन लब्धा घनाः १, ८, २७, ६४, १२५, २१६, ३४३, ५१२, ७२९\Dn{}}
\Or{\AtKey{oG03.75-76}}{\hyperlink{eG03.75-76}{\color{Ochre}}}{अत्रापि येषां “अन्त्यपदस्य घनं स्यात्” इत्यादि लक्षणसूत्रम्, तेषामेकादीनां घनसङ्ख्या वक्तव्या\Dn{} कुतः ? अनिर्ज्ञातायां घनसङ्ख्यायां यतो ह्यन्त्यपदस्य घनसङ्ख्या न्यस्तुं न शक्यते\Dn{} अष्टाष्टकवर्गस्य [घनः] ६८७१९४७६७३६, शतपादस्य कृतेः कृतेरपि ५९६०४६४४७७५३९०६२५\Dn{}}
\Or{\AtKey{oG03.78-79}}{\hyperlink{eG03.78-79}{\color{Ochre}}}{भिन्नघनोऽप्येवमेव\Dn{} उद्देशकः—}
\VerseQs{\AtKey{oG03.80}}{षट्पञ्चदशाष्टानां तावद्भागैर्विहीनगणितानाम्\Dn{}\\\relax घनसङ्ख्यां वद विशदं यदि घनगणिते मतिर्विशदा\DDn\,४\DDn{}}
\Or{\AtKey{oG03.81}}{\hyperlink{eG03.81}{\color{Ochre}}}{न्यासः— \Stk{५\\५\\६} \Stk{४\\४\\५} \Stk{९\\९\\१०} \Stk{७\\७\\८}}
\Or{\AtKey{oG03.82}}{\hyperlink{eG03.82}{\color{Ochre}}}{लब्धाः यथासङ्ख्येन घनाः— \Stk{१९८\\१०७\\२१६} \Stk{११०\\७४\\१२५} \Stk{९७०\\२९९\\१०००} \Stk{४८८\\१९१\\५१२}}
\OrVerse{o-s16}{श्लोकः ४}{वर्गमूलम्}
\Or{\AtKey{oG04.1}}{\hyperlink{eG04.1}{\color{Ochre}}}{\LeafS{52}वर्गमूलानयनायाह -}
\VerseAs{\AtKey{oG04.2}}{भागं हरेदवर्गान्नित्यं द्विगुणेन वर्गमूलेन\Dn{}\\\relax वर्गाद् वर्गे शुद्धे लब्धं स्थानान्तरे मूलम्\DDn\,४\DDn{}}
\Or{\AtKey{oG04.3-5}}{\hyperlink{eG04.3-5}{\color{Ochre}}}{भागो हृतिर्भजनमपवर्तनमिति पर्यायाः\Dn{} तं भागं, हरेत् गृह्णीयात्\Dn{} कस्मात् स्थानात् प्रभृतीत्याह— अवर्गात् , न वर्गः अवर्गः, तस्मादवर्गात्\Dn{} अत्र गणिते विषमं स्थानं वर्गः\Dn{} तस्यैव नञा विषमत्वे प्रतिषिद्धे अवर्ग इति समं स्थानम्, यतो हि विषमं समं च स्थानम्\Dn{} केन भागं हरेदित्याह— नित्यं द्विगुणेन वर्गमूलेन\Dn{} द्वौ गुणो यस्य तद् द्विगुणम्\Dn{} किम् तत् ? वर्गमूलम्\Dn{} तेन द्विगुणेन वर्गमूलेन\Dn{}}
\Or{\AtKey{oG04.12-14}}{\hyperlink{eG04.12-14}{\color{Ochre}}}{कथं पुनस्तद्वर्गमूलं लभ्यते इत्याह— वर्गाद्वर्गे शुद्धे लब्धं स्थानान्तरे मूलम्\Dn{} वर्गाद्विषमस्थानात् , शुद्धे वर्गे वर्गगणित इत्यर्थः, यदत्र लब्धं तत् स्थानान्तरे मूलसंज्ञं भवति\Dn{} स्थानादन्यस्थानं स्थानान्तरं, तस्मिन् स्थानान्तरे तस्य लब्धस्य मूलसंज्ञा\Dn{} यत्र पुनः स्थानान्तरमेव न विद्यते, तत्र तस्य तत्रैव मूलसंज्ञा\Dn{} कुतः ? स्थानान्तरस्यासम्भवात्\Dn{} एतदेव सूत्रं पुनः पुनरावर्तते यावत्परिसमाप्तं गणितकर्मेति\Dn{}}
\LabS{\AtKey{oG04.18}}{उद्देशकः—}
\VerseQs{\AtKey{oG04.19}}{एकादीनां मूलं वर्गाणां पूर्वदृष्टसङ्ख्यानाम्\Dn{}\\\relax इच्छामि सखे ज्ञातुं शरयमरसवर्गराशेश्च\DDn\,१\DDn{}}
\Or{\AtKey{oG04.20}}{\hyperlink{eG04.20}{\color{Ochre}}}{न्यासः— १, ४, ९, १६, २५, ३६, ४९, ६४, ८१, ६२५\Dn{}}
\Or{\AtKey{oG04.21}}{\hyperlink{eG04.21}{\color{Ochre}}}{पृथक् पृथग् यथासङ्ख्येन वर्गमूलानि लब्धानि— १, २, ३, ४, ५ ६, ७, ८, ९, २५\Dn{}}
\Or{\AtKey{oG04.22}}{\hyperlink{eG04.22}{\color{Ochre}}}{भिन्नमूलानयने उद्देशकः—}
\VerseQs{\AtKey{oG04.23}}{षण्णां सचतुर्थानां त्रयोदशानां [स]चतुर्नवांशानाम्\Dn{}\\\relax विगणय्य वर्गमूले वद भटसङ्ख्यानुसारेण\DDn\,२\DDn{}}
\Or{\AtKey{oG04.24}}{\hyperlink{eG04.24}{\color{Ochre}}}{\LeafS{53}न्यासः— \Stk{६\\१\\४} \Stk{१३\\४\\९}}
\Or{\AtKey{oG04.25-26}}{\hyperlink{eG04.25-26}{\color{Ochre}}}{करणम्— छेदोपरिराश्योरभ्यासं कृत्वा अंशं प्रक्षिपेत्\Dn{} जातम् \Stk{२५\\४}\GBar{}\Stk{१२१\\९}\Dn{} एतयोरंशच्छेदराश्योः पृथक् पृथङ्मूले \Stk{५\\२}\GBar{}\Stk{११\\३}\Dn{} छेदराशिमूलेनांशराशिमूलस्य भागलब्धं भिन्नवर्गमूलम् \Stk{२\\१\\२}, त्रयोदशानां सचतुर्नवांशानां च भिन्नवर्गमूलम् \Stk{३\\२\\३}\DDn\,४\DDn{}}
\OrVerse{o-s17}{श्लोकः ५}{घनमूलम्}
\Or{\AtKey{oG05.1}}{\hyperlink{eG05.1}{\color{Ochre}}}{घनमूलानयनायाह—}
\VerseAs{\AtKey{oG05.2}}{अघनाद् भजेद् द्वितीयात्\\\relax त्रिगुणेन घनस्य मूलवर्गेण\Dn{}\\\relax वर्गस्त्रिपूर्वगुणितः\\\relax शोध्यः प्रथमाद् घनश्च घनात्\DDn\,५\DDn{}}
\Or{\AtKey{oG05.3-6}}{\hyperlink{eG05.3-6}{\color{Ochre}}}{न घनः अघनः, तस्माद् अघनात्\Dn{} [भजेद्] भागं हरेत्, भागं गृह्णीयादित्यर्थः\Dn{} अघनस्थानस्यानेकत्वादाह—द्वितीयात्\Dn{} अत्र गणिते घन एकः, द्वावघनौ\Dn{} कुत एतत् घन एकः द्वावघनावित्युच्यते— ‘वर्गस्त्रिपूर्वगुणितः शोध्यः प्रथमादघनादि’ति प्रथमाघनसिद्धिः, ‘अघनाद् भजेद् द्वितीयादि’ति द्वितीयाघनसिद्धिः\Dn{} घनः पुनरेक एव, द्वितीयस्याश्रवणात्\Dn{}}
\Or{\AtKey{oG05.9-12}}{\hyperlink{eG05.9-12}{\color{Ochre}}}{अघनाद् द्वितीयात्प्रभृति केन भागं हरेदित्याह— त्रिगुणेन घनस्य मूलवर्गेण\Dn{} त्रयो गुणा अस्य त्रिगुणः\Dn{} कः ? घनस्य मूलवर्गः\Dn{} तेन त्रिगुणेन घनस्य मूलवर्गेण\Dn{} वर्गस्त्रिपूर्वगुणितश्शोध्यः प्रथमात्\Dn{} वर्गस्त्रिभिः पूर्वेण च राशिना गुणितः त्रिपूर्वगुणितः\Dn{} कस्य वर्गः ? लब्धस्येति वाक्यशेषः\Dn{} शोध्यः\Dn{} शोधयितव्यः\Dn{} प्रथमादघनादिति सम्बन्धनीयम्\Dn{} घनश्च घनात्\Dn{} घनश्च शोधयितव्यः\Dn{} कुतः ? घनात्\Dn{} घनस्थानात्\Dn{} ततो घनमूलं भवतीत्यध्याहार्यम्\Dn{}}
\Or{\AtKey{oG05.24-25}}{\hyperlink{eG05.24-25}{\color{Ochre}}}{\LeafS{54}अत्रेदमेव घनराशिं दृष्ट्वा घन एको द्वावघनाविति विगणय्य यत्र घनस्तस्माद् घनमूलं पूर्वमेव कुर्यात् , घनश्च घनाच्छोध्य इत्यनेन\Dn{} ततः सर्वमिदमार्यासूत्रमुपस्थितं भवति, ‘अघनाद् भजेद्द्वितीया’दित्यादि\Dn{}}
\LabS{\AtKey{oG05.26}}{उद्देशकः—}
\VerseQs{\AtKey{oG05.27}}{एकादीनां मूलं घनराशीनां पृथक्तु मे ब्रूहि\Dn{}\\\relax वस्वश्विमुनीन्दूनां घनमूलं गण्यतामाशु\DDn\,१\DDn{}}
\Or{\AtKey{oG05.28}}{\hyperlink{eG05.28}{\color{Ochre}}}{न्यासः—१, ८, २७, ६४, १२५, २१६, ३४३, ५१२, ७२९, १७२८. लब्धं घनमूलं यथासङ्ख्येन १, २, ३, ४, ५, ६, ७, ८, ९, १२.}
\LabS{\AtKey{oG05.29}}{उद्देशकः—}
\VerseQs{\AtKey{oG05.30}}{कृतयमवसुरन्ध्ररसाब्धिरूपरन्ध्राश्विनागसङ्ख्यस्य\Dn{}\\\relax मूलं घनस्य सम्यक् वद भटशास्त्रानुसारेण\DDn\,२\DDn{}}
\Or{\AtKey{oG05.31-32}}{\hyperlink{eG05.31-32}{\color{Ochre}}}{न्यासः— ८२९१४६९८२४\Dn{} लब्धं घनमूलम् २०२४\Dn{}}
\Or{\AtKey{oG05.33}}{\hyperlink{eG05.33}{\color{Ochre}}}{एवमेव भिन्नघनमूलानयनेऽप्युद्देशकः—}
\VerseQs{\AtKey{oG05.34}}{मूलं त्रयोदशानां पञ्चघनांशैस्त्रिशून्यरूपाख्यैः\Dn{}\\\relax अधिकानां भिन्नाख्यं विगण्यतां सङ्ख्यया सम्यक्\DDn\,३\DDn{}}
\Or{\AtKey{oG05.35-36}}{\hyperlink{eG05.35-36}{\color{Ochre}}}{न्यासः— \Stk{१३\\१०३\\१२५}\Dn{} लब्धं घनमूलम् \Stk{२\\२\\५}\DDn\,५\DDn{}}
\OrVerse{o-s18}{श्लोकः ६}{त्र्यश्रफलं षडश्रिघनफलं च}
\Or{\AtKey{oG06.1}}{\hyperlink{eG06.1}{\color{Ochre}}}{अथ त्रिभुजक्षेत्रफलानयनार्थमाह—}
\VerseAs{\AtKey{oG06.2}}{त्रिभुजस्य फलशरीरं समदलकोटीभुजार्धसंवर्गः\Dn{}}
\Or{\AtKey{oG06.3-7}}{\hyperlink{eG06.3-7}{\color{Ochre}}}{\LeafS{55}तिस्रो भुजा यस्य क्षेत्रस्य तदिदं क्षेत्रं त्रिभुजम्\Dn{} भुजा बाहुः पार्श्वमिति पर्यायाः\Dn{} तत्र त्रीणि क्षेत्राणि सम-द्विसम-विषमाणि\Dn{} ‘त्रिभुजस्ये’ति त्रिभुजक्षेत्रजातिमङ्गीकृत्यैकवचननिर्देशः\Dn{} तस्य त्रिभुजस्य\Dn{} फलशरीरम्\Dn{} फलस्य शरीरं फलशरीरं, फलप्रमाणमित्यर्थः\Dn{} समदलकोटीभुजार्धसंवर्गः\Dn{} समदलकोटी, अवलम्बकः\Dn{}}
\Or{\AtKey{oG06.12-14}}{\hyperlink{eG06.12-14}{\color{Ochre}}}{अत्र केचित्— समे दले यस्याः सेयं समदला, समदला चासौ कोटी च समदलकोटीति वर्णयन्ति\Dn{} तेषां सम-द्विसमत्र्यश्रक्षेत्रयोरेव फलसिद्धिः, न विषमत्र्यश्रक्षेत्रस्य\Dn{} अस्माकं पुनः समदलकोटीत्यनेनावलम्बकव्युत्पत्त्या ब्रुवतां त्रयाणामपि फलानयनं सिद्धम्\Dn{}}
\Or{\AtKey{oG06.15-16}}{\hyperlink{eG06.15-16}{\color{Ochre}}}{अथवा ये व्युत्पत्तिं कुर्वन्ति तेषामपि त्रयाणां त्र्यश्रक्षेत्राणां फलानयनं सिद्धमेव\Dn{} कुतः ? “रूढेषु क्रिया व्युत्पत्तिकर्मार्था नार्थक्रिया” इति\Dn{} भुजाया अर्धं भुजार्धम्\Dn{} अथात्र भुजाशब्देन भुजा बाहुः पार्श्वमिति सामान्येन त्रयाणां पार्श्वानां प्रतिपत्तौ प्रसक्तायां विशिष्टा एव भुजा परिगृह्यते, भुजासंज्ञिता\Dn{} “सामान्यचोदनाश्च विशेषेऽवतिष्ठन्त” इति\Dn{}}
\Or{\AtKey{oG06.20-22}}{\hyperlink{eG06.20-22}{\color{Ochre}}}{अत्र गणिते भुजाशब्दः औणादिकः प्रतिपत्तव्यः, अन्यथा हि “भुजान्युब्जौ पाण्युपतापयोः” इति भुजाशब्दस्य पाणावर्थे निपातितत्त्वात् क्षेत्रपार्श्वे न लभ्यते\Dn{} तस्या भुजाया अर्धं भुजार्धम्\Dn{} समदलकोट्या भुजार्धस्य च संवर्गः समदलकोटीभुजार्धसंवर्गः, त्रिभुजस्य फलशरीरं भवति\Dn{}}
\LabS{\AtKey{oG06.23}}{उद्देशकः—}
\VerseQs{\AtKey{oG06.24}}{सप्ताष्टनवभुजानां क्षेत्राणां यत्फलं समानां तु\Dn{}\\\relax पञ्चश्रवणस्य सखे षड्भूसङ्ख्यद्वितुल्यस्य\DDn\,१\DDn{}}
\LabS{\AtKey{oG06.25}}{न्यासः—}
\FigWith{\SAset}{\AtKey{oG06.29-30}}{\hyperlink{eG06.29-30}{\color{Ochre}}}{\LeafS{56}एतानि त्रीणि समानि\Dn{}}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (9.1,15.76) -- (0,0) -- (18.2,0) -- cycle;
\draw[line width=0.5pt] (37.6,18.01) -- (27.2,0) -- (48,0) -- cycle;
\draw[line width=0.5pt] (68.7,20.26) -- (57,0) -- (80.4,0) -- cycle;
\node[inner sep=0pt] at (2.21,9.23) {\FZ{७}};
\node[inner sep=0pt] at (15.99,9.23) {\FZ{७}};
\node[inner sep=0pt] at (9.1,-2.7) {\FZ{७}};
\node[inner sep=0pt] at (30.06,10.36) {\FZ{८}};
\node[inner sep=0pt] at (45.14,10.36) {\FZ{८}};
\node[inner sep=0pt] at (37.6,-2.7) {\FZ{८}};
\node[inner sep=0pt] at (60.51,11.48) {\FZ{९}};
\node[inner sep=0pt] at (76.89,11.48) {\FZ{९}};
\node[inner sep=0pt] at (68.7,-2.7) {\FZ{९}};
\end{tikzpicture}}{}{40}
\Or{}{}{द्विसमस्यापि न्यासः—}
\FigWith{\SAset}{\AtKey{oG06.32-33}}{\hyperlink{eG06.32-33}{\color{Ochre}}}{करणम्— “समत्र्यश्रिक्षेत्रे समैवावलम्बकस्थितिः” इति भूम्यर्धमाबाधा \Stk{३\\१\\२}\Dn{} ‘यश्चैव भुजावर्गः कोटीवर्गश्च कर्णवर्गः सः’ इति भुजाकोट्योर्वर्गौ कर्णवर्गः\Dn{}}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (10.8,14.4) -- (0,0) -- (21.6,0) -- cycle;
\node[inner sep=0pt] at (3.24,8.82) {\FZ{५}};
\node[inner sep=0pt] at (18.36,8.82) {\FZ{५}};
\node[inner sep=0pt] at (10.8,-2.7) {\FZ{६}};
\end{tikzpicture}}{}{35}
\Or{\AtKey{oG06.34-37}}{\hyperlink{eG06.34-37}{\color{Ochre}}}{तेन, भुजावर्गे कर्णवर्गाच्छुद्धे शेषं समदलकोटीवर्गः \Stk{३६\\३\\४}, समदलकोटी करण्यः \Stk{३६\\३\\४} इति\Dn{} भुजार्धमपि करण्यः \Stk{१२\\१\\४}\Dn{} तेन, करण्योः संवर्गोऽस्तीति लब्धं क्षेत्रफलं ‘समदलकोटीभुजार्धसंवर्गः’ इति करण्यः \Stk{४५०\\३\\१६}\Dn{} शेषयोरपि समयोरेवमेव यथासङ्ख्येन फलं [करण्यः ७६८], करण्यः \Stk{१२३०\\३\\१६}\Dn{}}
\Or{\AtKey{oG06.38}}{\hyperlink{eG06.38}{\color{Ochre}}}{द्विसमत्र्यश्रिक्षेत्रस्यापि “समैवावलम्बकस्थितिः” इति आबाधा ३, समदलकोटी पूर्वकरणेनैव ४, फलमपि तेनैव करणेन १२\Dn{}}
\LabS{\AtKey{oG06.39}}{उद्देशकः—}
\VerseQs{\AtKey{oG06.40}}{कर्णौ द्वौ दश निर्दिष्टौ धात्री [च] यस्य षोडश प्रोक्ता\Dn{}\\\relax द्विसमस्य तस्य वाच्यं फलसङ्ख्यानं प्रयत्नेन\DDn\,२\DDn{}}
\LabS{\AtKey{oG06.41}}{न्यासः—}
\FigWith{\SAset}{\AtKey{oG06.43}}{\hyperlink{eG06.43}{\color{Ochre}}}{लब्धं पूर्वकरणेन फलम् ४८\Dn{}}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (20,15) -- (0,0) -- (40,0) -- cycle;
\node[inner sep=0pt] at (8.18,9.92) {\FZ{१०}};
\node[inner sep=0pt] at (31.82,9.92) {\FZ{१०}};
\node[inner sep=0pt] at (20,-2.7) {\FZ{१६}};
\end{tikzpicture}}{}{35}
\Or{\AtKey{oG06.44}}{\hyperlink{eG06.44}{\color{Ochre}}}{विषमत्रिभुजक्षेत्रेषूद्देशकः—}
\VerseQs{\AtKey{oG06.45}}{कर्णस्त्रयोदश स्यात् पञ्चदशान्यो मही द्विसप्तैव\Dn{}\\\relax विषमत्रिभुजस्य सखे फलसङ्ख्या का भवेदस्य\DDn\,३\DDn{}}
\LabS{\AtKey{oG06.46}}{\LeafS{57}न्यासः—}
\FigWith{\SAset}{\AtKey{oG06.48-49}}{\hyperlink{eG06.48-49}{\color{Ochre}}}{करणम्— भुजयोर्वर्गविशेषः तयोर्वा समासविशेषाभ्यासः त्रिभुजक्षेत्रे आबाधान्तरसमासविशेषाभ्यासो भवति\Dn{} भूम्या आबाधान्तरसमासप्रमाणया विभज्य लब्धं भूमावेव संक्रमणम्\Dn{} ‘अन्तरयुक्तं हीनं दलित’मिति\Dn{} अनेन क्रमेण आबाधान्तरप्रमाणे लभ्येते\Dn{} ताभ्यां आबाधान्तरप्रमाणाभ्यां विषमत्रिभुजस्य समदलकोट्यानयनम्\Dn{}}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (17.1,22.8) -- (0,0) -- (26.6,0) -- cycle;
\node[inner sep=0pt] at (6.04,13.28) {\FZ{१५}};
\node[inner sep=0pt] at (24.81,12.63) {\FZ{१३}};
\node[inner sep=0pt] at (13.3,-2.7) {\FZ{१४}};
\end{tikzpicture}}{}{43}
\Or{\AtKey{oG06.53-57}}{\hyperlink{eG06.53-57}{\color{Ochre}}}{तद्यथा— भुजयोर्वर्गराशी १६९, २२५\Dn{} एतयोर्विशेषः ५६\Dn{} भुजयोरेकीभावः २८, तयोर्विशेषः २\Dn{} तयोरभ्यास इति [भुजयोर्वर्गविशेषः] आबाधान्तरसमासप्रमाणया भूम्या १४, अनया हृते लब्धं ४, अनेन भुवा सह संक्रमणम् ‘अन्तरयुक्तं हीन’मिति १८, १०\Dn{} दलमिति यथाक्रमेण आबाधान्तरे ९, ५\Dn{}}
\Or{\AtKey{oG06.58-59}}{\hyperlink{eG06.58-59}{\color{Ochre}}}{एताभ्यां त्रिभुजक्षेत्रस्यावलम्बकानयनम्— पञ्चदशकेन कर्णेन नवप्रमाणेन चाऽऽबाधान्तरेण लब्धा समदलकोटी १२; त्रयोदशप्रमाणेन कर्णेन पञ्चप्रमाणेन चाऽऽबाधान्तरेण लब्धा सैव समदलकोटी १२\Dn{} फलं ‘समदलकोटीभुजार्धसंवर्गः’ इति भुजा भूमिः, तस्या अर्धं ७, समदलकोटीभुजार्धसंवर्ग इति फलमागतम् ८४\Dn{}}
\LabS{\AtKey{oG06.60}}{उद्देशकः—}
\VerseQs{\AtKey{oG06.61}}{पञ्चाशत् सैका भूस्त्रिंशत् सप्ताधिका भवेत् कर्णः\Dn{}\\\relax विंशतिरन्यः प्रोक्तो विषमत्रिभुजस्य किं फलं वाच्यम्\DDn\,४\DDn{}}
\LabS{\AtKey{oG06.62}}{न्यासः—}
\FigWith{\SAset}{\AtKey{oG06.64}}{\hyperlink{eG06.64}{\color{Ochre}}}{लब्धं पूर्वकरणेन चाबाधान्तरे १६, ३५, समदलकोटी १२, फलं ३०६\Dn{}}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (16,12) -- (0,0) -- (51,0) -- cycle;
\draw[line width=0.4pt,dash pattern=on 1.6pt off 1.4pt] (16,12) -- (16,0);
\node[inner sep=0pt] at (6.18,8.42) {\FZ{२०}};
\node[inner sep=0pt] at (34.43,8.72) {\FZ{३७}};
\node[inner sep=0pt] at (25.5,-2.7) {\FZ{५१}};
\end{tikzpicture}}{}{32}
\Or{\AtKey{oG06.65}}{\hyperlink{eG06.65}{\color{Ochre}}}{\LeafS{58}घनफलानयनार्थमस्यैव त्रिभुजक्षेत्रस्यार्यापश्चार्धमाह—}
\VerseAs{\AtKey{oG06.66}}{ऊर्ध्वभुजातत्संवर्गार्धं स घनः षडश्रिरिति\DDn\,६\DDn{}}
\Or{\AtKey{oG06.67-69}}{\hyperlink{eG06.67-69}{\color{Ochre}}}{ऊर्ध्वभुजा क्षेत्रमध्य उच्छ्रायः, तत् इति क्षेत्रफलम् , ऊर्ध्वभुजायास्तस्य च संवर्गः ऊर्ध्वभुजातत्संवर्गः, तस्यार्धं ऊर्ध्वभुजातत्संवर्गार्धम्\Dn{} स घनः घनफलमिति यावत्, स च षडश्रिः\Dn{} षडश्रयो यस्य सः षडश्रिः घनः\Dn{}}
\Or{\AtKey{oG06.70}}{\hyperlink{eG06.70}{\color{Ochre}}}{अथ निर्ज्ञाते ऊर्ध्वभुजाप्रमाणे घनफलमूर्ध्वभुजातत्संवर्गार्धमिति शक्यते वक्तुम्, न चानिर्ज्ञाते\Dn{}}
\Or{\AtKey{oG06.71-74}}{\hyperlink{eG06.71-74}{\color{Ochre}}}{सत्यमेवैतत्\Dn{} किन्त्वत्र निर्ज्ञातमेवोर्ध्वभुजाप्रमाणम्\Dn{} कुतः ? शास्त्रे तदानयनोपायप्रदर्शनात्\Dn{} तद्यथा— ऊर्ध्वभुजा हि नाम क्षेत्रमध्य उच्छ्राय इति प्रत्यक्षम्\Dn{} स च तिर्यगवस्थितस्य शृङ्गाटकक्षेत्रबाहोः कर्णवदवस्थितस्य कोटिः, भुजाकर्णमूलक्षेत्रकेन्द्रान्तरालम्\Dn{}}
\Or{\AtKey{oG06.76-78}}{\hyperlink{eG06.76-78}{\color{Ochre}}}{तदानयने त्रैराशिकम्— यदि त्रिभुजक्षेत्रावलम्बकेन त्रिभुजक्षेत्रबाहुर्लभ्यते तदा तस्यैव त्रिभुजक्षेत्रबाहुदलसङ्ख्यकस्यावलम्बकस्य कियान् बाहुरिति\Dn{} एतत्कर्णभुजाकोटित्रैराशिकविधानं प्रदेशान्तरप्रसिद्धमेवेति नात्राभिहितम्\Dn{} स च प्रदेशः ‘यश्चैव भुजावर्गः कोटीवर्गश्च कर्णवर्गः सः’ इति, ‘त्रैराशिकफलराशिं तमथेच्छाराशिना हतम्’ इति च\Dn{}}
\LabS{\AtKey{oG06.79}}{उद्देशकः—}
\VerseQs{\AtKey{oG06.80}}{शृङ्गाटकघनगणितं द्वादशगणिताश्रितस्य यच्चास्य\Dn{}\\\relax ऊर्ध्वभुजापरिमाणं स्फुटतरमाचक्ष्व मे शीघ्रम्\DDn\,१\DDn{}}
\LabS{\AtKey{oG06.81}}{न्यासः—}
\FigWith{\SAset}{\AtKey{oG06.83-84}}{\hyperlink{eG06.83-84}{\color{Ochre}}}{\LeafS{59}करणम्— यदि अष्टोत्तरशतकरणिकेन [अवलम्बकेन] चतुश्चत्वारिंशदुत्तरशतकरणिकः कर्णो लभ्यते, तदा षट्त्रिंशत्करणिकेनावलम्बकेन कियान् कर्ण इति\Dn{} त्रैराशिकोपपत्तिप्रदर्शनार्थं क्षेत्रन्यासः—}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (14.4,24.94) -- (0,0) -- (28.8,0) -- cycle;
\node[inner sep=0pt] at (4.45,14.06) {\FZ{१२}};
\node[inner sep=0pt] at (24.35,14.06) {\FZ{१२}};
\node[inner sep=0pt] at (14.4,-2.7) {\FZ{१२}};
\end{tikzpicture}}{}{45}
\FigWith{\SAset}{\AtKey{oG06.86-89}}{\hyperlink{eG06.86-89}{\color{Ochre}}}{त्रैराशिकन्यासश्च १०८, १४४, ३६\Dn{} [ एताः करण्यः ]}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (19.2,33.26) -- (0,0) -- (38.4,0) -- cycle;
\draw[line width=0.5pt] (19.2,33.26) -- (19.2,0);
\draw[line width=0.5pt] (19.2,11.09) -- (38.4,0);
\draw[->,line width=0.4pt,dash pattern=on 1.6pt off 1.4pt] (24.7,-3.4) -- (19.2,-3.4);
\draw[->,line width=0.4pt,dash pattern=on 1.6pt off 1.4pt] (32.9,-3.4) -- (38.4,-3.4);
\node[inner sep=0pt] at (35.54,20.52) {\FZ{क १४४}};
\node[inner sep=0pt] at (14,13.97) {\FZ{क १०८}};
\node[inner sep=0pt] at (24.8,2.9) {\FZ{क ४८}};
\node[inner sep=0pt] at (28.8,-3.4) {\FZ{क ३६}};
\end{tikzpicture}}{}{54}
\Or{}{}{लब्धोऽन्तःकर्णः [करण्यः] ४८\Dn{} अयमेव कर्णः ऊर्ध्वमवस्थितत्रिभुज[क्षेत्रस्य भुजा]\Dn{} कर्णकृतेः भुजावर्गविशेषः ऊर्ध्वभुजावर्गः\Dn{} स च ९६\Dn{} तत्र ऊर्ध्वभुजा सूत्रकैः शलाकादिभिर्वा प्रदर्शयितव्या\Dn{}}
\Or{\AtKey{oG06.93-95}}{\hyperlink{eG06.93-95}{\color{Ochre}}}{क्षेत्रफलम् [करण्यः] ३८८८. एतासां क्षेत्रफलकरणीनामूर्ध्वभुजाकरणीनां च संवर्गार्धं घनो भवति\Dn{} अर्धमित्यत्र करणित्वाद् द्वयोः करणीभिश्चतुर्भिर्भागो ह्रियते\Dn{} लब्धं घनफलं करण्यः ९३३१२\Dn{}}
\LabS{\AtKey{oG06.96}}{उद्देशकः—}
\VerseQs{\AtKey{oG06.97}}{अष्टादश कर्णानां सङ्ख्या शृङ्गाटकस्य निर्दिष्टा\Dn{}\\\relax उर्ध्वभुजागणिताग्रं जिज्ञासुरहं सखे तस्य\DDn\,२\DDn{}}
\LabS{\AtKey{oG06.98}}{न्यासः—}
\FigWith{\SAset}{\AtKey{oG06.100-101}}{\hyperlink{eG06.100-101}{\color{Ochre}}}{\LeafS{60}ऊर्ध्वभुजा पूर्वकरणेनैव करण्यः २१६\Dn{} फलमपि पूर्ववदेव लब्धं करण्यः १०६२८८२\DDn\,६\DDn{}}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (15.75,27.28) -- (0,0) -- (31.5,0) -- cycle;
\node[inner sep=0pt] at (5.12,15.23) {\FZ{१८}};
\node[inner sep=0pt] at (26.38,15.23) {\FZ{१८}};
\node[inner sep=0pt] at (15.75,-2.7) {\FZ{१८}};
\end{tikzpicture}}{}{47}
\OrVerse{o-s19}{श्लोकः ७}{वृत्तफलं गोलघनफलं च}
\Or{\AtKey{oG07.1}}{\hyperlink{eG07.1}{\color{Ochre}}}{अथ वृत्तक्षेत्रफलानयनार्थमाह—}
\VerseAs{\AtKey{oG07.2}}{समपरिणाहस्यार्धं विष्कम्भार्धहतमेव वृत्तफलम्\Dn{}}
\Or{\AtKey{oG07.3-4}}{\hyperlink{eG07.3-4}{\color{Ochre}}}{परिणाहः परिधिः\Dn{} समश्चासौ परिणाहश्च समपरिणाहः, तस्यार्धम्\Dn{}}
\Or{\AtKey{oG07.5-6}}{\hyperlink{eG07.5-6}{\color{Ochre}}}{अन्ये पुनरन्यथा विग्रहं कुर्वन्ति— समः परिणाहो यस्य क्षेत्रस्य तत् समपरिणाहं, तस्यार्धमिति\Dn{} तेषां क्षेत्रफलार्धस्य ग्रहणं प्राप्नोति, अन्य-पादार्थेन समपरिणाहशब्देन क्षेत्राभिधानात्\Dn{} विष्कम्भो व्यासः, तस्यार्धं विष्कम्भार्धं, तेन हतं विष्कम्भार्धहतम् , विष्कम्भार्धगुणितमिति यावत्\Dn{} एवकारकरणमार्यापूरणार्थं प्रतिपत्तव्यम्\Dn{}}
\Or{\AtKey{oG07.9-10}}{\hyperlink{eG07.9-10}{\color{Ochre}}}{अथवा एवकारकरणेनोपायनियमः क्रियते\Dn{} समपरिणाहस्यार्धं विष्कम्भार्धहतमेव वृत्तफलम्, नान्यदुपायान्तरमिति\Dn{}}
\Or{\AtKey{oG07.11}}{\hyperlink{eG07.11}{\color{Ochre}}}{न, एतदस्ति, उपायान्तरश्रवणादन्यत्र ‘व्यासार्धकृतिस्त्रिसङ्गुणा गणितम्’ इति\Dn{} नैतदुपायान्तरं सूक्ष्मं, किन्तु व्यावहारिकमिति\Dn{} तस्मादेकमेवोपायान्तरं, सूक्ष्मगणितानयनस्य नान्यदिति\Dn{}}
\LabS{\AtKey{oG07.14}}{उद्देशकः—}
\VerseQs{\AtKey{oG07.15}}{अष्टद्वादशषट्काः विष्कम्भास्तत्त्वतो मया दृष्टाः\Dn{}\\\relax तेषां समवृत्तानां परिधिफलं मे पृथग् ब्रूहि\DDn\,१\DDn{}}
\Or{\AtKey{oG07.16}}{\hyperlink{eG07.16}{\color{Ochre}}}{न्यासः—८, १२, ६}
\FigWith{\SAset}{\AtKey{oG07.20}}{\hyperlink{eG07.20}{\color{Ochre}}}{\LeafS{61}एतेषां त्रैराशिकेन वक्ष्यमाणविष्कम्भपरिधिप्रमाणफलाभ्यां लब्धाः परिधयो यथाक्रमेण— \Stk{२५\\८३\\६२५} \Stk{३७\\४३७\\६२५} \Stk{१८\\५३१\\६२५}}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (10.8,0) circle[radius=10.8];
\draw[line width=0.5pt] (0,0) -- (21.6,0);
\draw[line width=0.5pt] (45.8,0) circle[radius=16.2];
\draw[line width=0.5pt] (29.6,0) -- (62,0);
\draw[line width=0.5pt] (78.1,0) circle[radius=8.1];
\draw[line width=0.5pt] (70,0) -- (86.2,0);
\node[inner sep=0pt] at (10.8,2.3) {\FZ{८}};
\node[inner sep=0pt] at (45.8,2.3) {\FZ{१२}};
\node[inner sep=0pt] at (78.1,2.3) {\FZ{६}};
\end{tikzpicture}}{}{48}
\Or{\AtKey{oG07.21-22}}{\hyperlink{eG07.21-22}{\color{Ochre}}}{फलानयने करणम्— समपरिणाहस्यार्धमिति विष्कम्भार्धं जातम् ४\Dn{} अनेनैव तत्समपरिणाहस्यार्धं \Stk{१२\\३५४\\६२५} गुणितं वृत्तफलं जातम् \Stk{५०\\१६६\\६२५}}
\Or{\AtKey{oG07.23}}{\hyperlink{eG07.23}{\color{Ochre}}}{अनेनैव करणेन शेषयोः परिध्योर्यथासङ्ख्येन फले— \Stk{११३\\६१\\६२५} \Stk{२८\\३४३\\१२५०}}
\Or{\AtKey{oG07.24}}{\hyperlink{eG07.24}{\color{Ochre}}}{घनफलप्रदर्शनार्थमाह—}
\VerseAs{\AtKey{oG07.25}}{तन्निजमूलेन हतं घनगोलफलं निरवशेषम्\DDn\,७\DDn{}}
\Or{\AtKey{oG07.26-28}}{\hyperlink{eG07.26-28}{\color{Ochre}}}{तदित्यनेन पूर्वार्धगणितनिष्पन्नं वृत्तक्षेत्रस्य तत्फलं परिगृह्यते\Dn{} निजमूलम् आत्मनो मूलम्\Dn{} यत् क्षेत्रफलं तत् स्वकीयेन मूलेन गुणितमिति यावत्\Dn{}}
\Or{\AtKey{oG07.29-30}}{\hyperlink{eG07.29-30}{\color{Ochre}}}{अथवा तत् क्षेत्रफलं, निजम् अवितथमाम्नायाविरुद्धमित्यर्थः, मूलेन हतम्, अन्यस्याश्रुतत्वात् स्वेन मूलेन तत्क्षेत्रफलं गुणितम्\Dn{} निजमूलेन हतं निजमूलहतमिति विग्रहः\Dn{} तत्पुनः क्षेत्रफलं मूलक्रियमाणं करणित्वं प्रतिपद्यते, यस्मात्करणीनां मूल[मपेक्षितम्]\Dn{} ततः पुनरपि करणीनामकरणीभिः संवर्गो नास्तीति क्षेत्रफलं करण्यते\Dn{} एवमयमर्थोऽर्थादवसीयते क्षेत्रफलवर्गः क्षेत्रफलेन गुणित इति\Dn{}}
\Or{\AtKey{oG07.34-36}}{\hyperlink{eG07.34-36}{\color{Ochre}}}{घनश्चासौ गोलश्च घनगोलः, गोलो वृत्तं, घनगोलस्य फलं घनगोलफलम्\Dn{} निरवशेषम्\Dn{} न किञ्चिदनेन कर्मणा शिष्यते\Dn{} येनान्येन कर्मणा घनगोलफलमानयन्ति न तेन घनगोलफलं निरवशेषं भवति, व्यावहारिकत्वात् तस्य कर्मणः—}
\VerseQs{\AtKey{oG07.38}}{व्यासार्धघनं भित्वा नवगुणितमयोगुडस्य घनगणितम्\Dn{}}
\LabS{\AtKey{oG07.39-40}}{इति\Dn{}
\LeafS{62}उद्देशकः—}
\VerseQs{\AtKey{oG07.41}}{द्वौ पञ्च तथा पङ्क्तिर्व्यासा ज्ञेयाः क्रमेण वृत्तानाम्\Dn{}\\\relax घनगोलफलान्येषां जिज्ञासुरहं समासेन\DDn\,१\DDn{}}
\LabS{\AtKey{oG07.42}}{न्यासः—}
\FigWith{\SAset}{\AtKey{oG07.46}}{\hyperlink{eG07.46}{\color{Ochre}}}{एषां परिधयः त्रैराशिकेनैव लब्धा यथासङ्ख्येन— \Stk{६\\१७७\\६२५} \Stk{१५\\१७७\\२५०} \Stk{३१\\५२\\१२५}}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (3.8,0) circle[radius=3.8];
\draw[<->,line width=0.4pt] (0,0) -- (7.6,0);
\draw[line width=0.5pt] (25.1,0) circle[radius=9.5];
\draw[<->,line width=0.4pt] (15.6,0) -- (34.6,0);
\draw[line width=0.5pt] (61.6,0) circle[radius=19];
\draw[<->,line width=0.4pt] (42.6,0) -- (80.6,0);
\node[inner sep=0pt] at (3.8,1.6) {\FZ{२}};
\node[inner sep=0pt] at (25.1,2.3) {\FZ{५}};
\node[inner sep=0pt] at (61.6,2.3) {\FZ{१०}};
\end{tikzpicture}}{}{54}
\Or{\AtKey{oG07.47}}{\hyperlink{eG07.47}{\color{Ochre}}}{करणम्—पूर्वाभिहितगणितकर्मणा [द्वि]विष्कम्भक्षेत्रस्य यत्फलमायातं \Stk{३\\१७७\\१२५०} तस्य मूलमेतदेव करणीगतमशुद्धकृतित्वात् प्रतिपत्तव्यम्\Dn{} तच्च सवर्णितं जातम् \Stk{३९२७\\१२५०}. एतत्क्षेत्रफलवर्गेण गुणितं जातं घनफलं करण्यः ३१, करणीभागाश्च \Stk{१२६८३९८३\\१९५३१२५०००}\Dn{}}
\Or{\AtKey{oG07.49}}{\hyperlink{eG07.49}{\color{Ochre}}}{एवं शेषयोरपि यथासङ्ख्येन घनफलकरण्यः करणीभागाश्च— \Stk{७५६९\\७५५८९८३\\८००००००} \Stk{४८४४७६\\५८९८३\\१२५०००}}
\OrVerse{o-s20}{श्लोकः ८}{विषमचतुरश्रफलम्}
\Or{\AtKey{oG08.1}}{\hyperlink{eG08.1}{\color{Ochre}}}{\LeafS{63}द्वि[ सम-विषम ]चतुरश्रादीनामन्तःकर्णयोश्चात्र सम्पातप्रमाणफलपरिज्ञानायार्यामाह—}
\VerseAs{\AtKey{oG08.2}}{आयामगुणे पार्श्वे तद्योगहृते स्वपातेलेखे ते\Dn{}\\\relax विस्तरयोगार्धगुणे ज्ञेयं क्षेत्रफलमायामे\DDn\,८\DDn{}}
\Or{\AtKey{oG08.3-7}}{\hyperlink{eG08.3-7}{\color{Ochre}}}{आयामो विस्तारो दैर्घ्यमिति पर्यायाः\Dn{} आयामः गुणो ययोस्ते आयामगुणे\Dn{} के ते ? पार्श्वे\Dn{} भूरेकं पार्श्वं मुखमितरम्\Dn{} आयामगुणे भूवदने इत्यर्थः\Dn{} तयोर्योगस्तद्योगः\Dn{} कयोः ? पार्श्वयोः\Dn{} तद्योगहृते\Dn{} के ? आयामघ्ने पार्श्वे\Dn{} स्वस्य पातः स्वपातः, स्वपातयोः लेखे स्वपातलेखे\Dn{} द्वे अपि पृथक् पृथक् लब्धे इति वाक्यशेषः\Dn{} स्वपातलेखा नाम अन्तःकर्णयोः संपातस्य भूमुखमध्यस्य चान्तरालम्\Dn{}}
\Or{\AtKey{oG08.15-18}}{\hyperlink{eG08.15-18}{\color{Ochre}}}{विस्तरः क्षेत्रस्य पृथुत्वम्\Dn{} यद्येवं विस्तार इति प्राप्नोति “प्रथने वावशब्दे” इति घञि कृते\Dn{} नैष दोषः\Dn{} अयं अवस्त्रे स्तरशब्दः, तेन विशब्देन समासान्तोऽसौ ‘विविधस्तरो विस्तरः’ इति\Dn{}}
\Or{\AtKey{oG08.19-23}}{\hyperlink{eG08.19-23}{\color{Ochre}}}{विस्तरयोर्योगः विस्तरयोगः, भूवदनयोग इत्यर्थः\Dn{} विस्तरयोगस्यार्धं विस्तरयोगार्धं, विस्तरयोगार्धं गुणो यस्य स विस्तरयोगार्धगुणः\Dn{} कः ? आयामः\Dn{} तस्मिन् विस्तरयोगार्धगुणे आयामे क्षेत्रफलं ज्ञेयम्\Dn{} विस्तरयोगार्धगुणः आयामः क्षेत्रफलमिति यावत्\Dn{}}
\Or{\AtKey{oG08.24-25}}{\hyperlink{eG08.24-25}{\color{Ochre}}}{सम्यगनादिष्टेनालिखिते क्षेत्रे स्वपातलेखाप्रमाणं त्रैराशिकगणितेन प्रतिपादयितव्यम्\Dn{} तथा त्रैराशिकेनैवोभयपार्श्वे कर्णावलम्बकसम्पातानयनम्\Dn{} पूर्वसूत्रेणात्र द्विसमविषमत्र्यश्रक्षेत्रफलं दर्शयितव्यम्\Dn{} वक्ष्यमाणसूत्रेणान्तरायतचतुरश्रक्षेत्रफलानयनमनेन वा अन्येष्वपि क्षेत्रेषु यानि तेषामन्तर्वर्तीनि क्षेत्राणि तेषां कर्णावलम्बकादिसाधनं तदुपदिष्टलक्षणेनैव\Dn{} न च तेषामन्यत्रावस्थानमात्रादेवान्यत्करणं स्यात्\Dn{}}
\LabS{\AtKey{oG08.29}}{उद्देशकः—}
\VerseQs{\AtKey{oG08.30}}{भूमिश्चतुर्दश स्यात् वदनं चत्वारि चैव रूपाणि\Dn{}\\\relax कर्णौ त्रयोदशाग्रौ संपाताग्रं फलं च वद\DDn\,१\DDn{}}
\LabS{\AtKey{oG08.31}}{\LeafS{64}न्यासः—}
\FigWith{\SAset}{\AtKey{oG08.33-35}}{\hyperlink{eG08.33-35}{\color{Ochre}}}{करणम्— मुखभूमिविशेषार्धं भुजा [५]\Dn{} तया भुजया पृथगुक्तगणितेनैवावलम्बकसिद्धिः, स च १२\Dn{} अयमेवावलम्बक आयामः\Dn{} पृथक् पृथक् पार्श्वे अनेन गुणिते जाते ४८, १६८. पार्श्वयोर्योगः १८. अनेन भागलब्धे स्वपातलेखे \Stk{२\\२\\३} \Stk{९\\१\\३} विस्तरयोगार्धः ९. अनेनायामो गुणितः क्षेत्रफलम् १०८\Dn{}}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.6pt] (0,0) -- (12.5,30) -- (22.5,30) -- (35,0) -- cycle;
\draw[line width=0.35pt] (0,0) -- (22.5,30);
\draw[line width=0.35pt] (12.5,30) -- (35,0);
\draw[line width=0.35pt] (17.5,0) -- (17.5,30);
\node[inner sep=0pt] at (17.5,32.7) {\FZ{४}};
\node[inner sep=0pt] at (3.29,16.23) {\FZ{१३}};
\node[inner sep=0pt] at (31.71,16.23) {\FZ{१३}};
\node[inner sep=0pt] at (17.5,-2.7) {\FZ{१४}};
\end{tikzpicture}}{}{54}
\LabS{\AtKey{oG08.37}}{उद्देशकः—}
\VerseQs{\AtKey{oG08.38}}{विंशतिरेकाभ्यधिका पङ्क्तिर्नव चैव कीर्तिता सङ्ख्या\Dn{}\\\relax धात्रीकर्णमुखानां गणितं सम्पातलेखमाचक्ष्व\DDn\,२\DDn{}}
\LabS{\AtKey{oG08.39}}{न्यासः—}
\FigWith{\SAset}{\AtKey{oG08.41-42}}{\hyperlink{eG08.41-42}{\color{Ochre}}}{स्वपातलेखे पूर्वकरणेन \Stk{२\\२\\५} \Stk{५\\३\\५}\Dn{} क्षेत्रफलम् १२०\Dn{}}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.6pt] (0,0) -- (13.8,18.4) -- (34.5,18.4) -- (48.3,0) -- cycle;
\draw[line width=0.35pt] (0,0) -- (34.5,18.4);
\draw[line width=0.35pt] (13.8,18.4) -- (48.3,0);
\draw[line width=0.35pt] (24.15,0) -- (24.15,18.4);
\draw[line width=0.35pt] (13.8,0) -- (13.8,18.4);
\draw[line width=0.35pt] (34.5,0) -- (34.5,18.4);
\node[inner sep=0pt] at (24.15,21.1) {\FZ{९}};
\node[inner sep=0pt] at (4.39,11.08) {\FZ{१०}};
\node[inner sep=0pt] at (43.91,11.08) {\FZ{१०}};
\node[inner sep=0pt] at (24.15,-2.7) {\FZ{२१}};
\end{tikzpicture}}{}{43}
\LabS{\AtKey{oG08.43}}{उद्देशकः—}
\VerseQs{\AtKey{oG08.44}}{त्रिंशत् त्र्यधिका भूमिः सप्तदशान्यानि कीर्तितान्यत्र\Dn{}\\\relax गणितं तत्र कियत् स्यात् स्वपातलेखे च के स्याताम्\DDn\,३\DDn{}}
\LabS{\AtKey{oG08.45}}{\LeafS{65}न्यासः—}
\FigWith{\SAset}{\AtKey{oG08.47-48}}{\hyperlink{eG08.47-48}{\color{Ochre}}}{अस्य त्रिसमचतुरश्रस्य क्षेत्रस्य लब्धे स्वपातलेखे \Stk{५\\१\\१०} \Stk{९\\९\\१०}\Dn{} क्षेत्रफलम् ३७५\Dn{}}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.6pt] (0,0) -- (12.8,24) -- (40,24) -- (52.8,0) -- cycle;
\draw[line width=0.35pt] (0,0) -- (40,24);
\draw[line width=0.35pt] (12.8,24) -- (52.8,0);
\draw[line width=0.35pt] (26.4,0) -- (26.4,24);
\draw[line width=0.35pt] (12.8,0) -- (12.8,24);
\draw[line width=0.35pt] (40,0) -- (40,24);
\node[inner sep=0pt] at (26.4,26.7) {\FZ{१७}};
\node[inner sep=0pt] at (3.59,13.5) {\FZ{१७}};
\node[inner sep=0pt] at (49.21,13.5) {\FZ{१७}};
\node[inner sep=0pt] at (26.4,-2.7) {\FZ{३३}};
\end{tikzpicture}}{}{48}
\Or{\AtKey{oG08.49-51}}{\hyperlink{eG08.49-51}{\color{Ochre}}}{विषमचतुरश्रक्षेत्रेषु फलमात्रमेवोद्दिश्यते, न सम्पातलेखे, दुर्ज्ञातत्वादवलम्बकस्य\Dn{} अन्यदपि च— यदत्र विषमचतुरश्रं क्षेत्रं न तदन्यगणितक्षेत्रैः समानम्\Dn{} तच्च—}
\VerseQs{\AtKey{oG08.52}}{पञ्चकृतिमुखेन युतं षष्टिर्वसुधाप्रमाणमाख्यातम्\Dn{}\\\relax कर्णौ त्रयोदशमितौ चतुस्त्रिभिस्ताडितौ क्रमशः\DDn\,४\DDn{}}
\Or{\AtKey{oG08.53-55}}{\hyperlink{eG08.53-55}{\color{Ochre}}}{अस्य याववलम्बकौ तौ न सदृशौ\Dn{} अत्र च यदुपदिश्यते तस्य याववलम्बकौ तौ तुल्यसङ्ख्यौ\Dn{} तेन गणितशास्त्रान्तरोपदिष्टविषमचतुरश्रक्षेत्रस्यास्य चासादृश्यं, सत्यपि च विषमत्वे\Dn{}}
\Or{\AtKey{oG08.56-57}}{\hyperlink{eG08.56-57}{\color{Ochre}}}{अथ यद्गणितशास्त्रान्तरोपदिष्टविषमचतुरश्रक्षेत्रं यच्चेहोपदिश्यते तयोर्द्वयोरपि फलनिर्देशोऽप्यनेनोपदेशेन शक्यते [कर्तुम्]\Dn{} दुर्ज्ञातावलम्बकस्य किम् ? उच्यते— विषमक्षेत्रेषु फलमात्रमेवोद्दिश्य[ते], न सम्पातलेखे च इति\Dn{} अथ चेत्परिज्ञातोऽवलम्बको भवति तदा फलं च सम्पातलेखे च शक्यते विज्ञातुम्\Dn{} कथम् ? पूर्वोपदिष्टगणितकर्मणैव\Dn{}}
\LabS{\AtKey{oG08.60}}{\LeafS{66}उद्देशकः—}
\VerseQs{\AtKey{oG08.61}}{आयामो द्वादश प्रोक्तो भूमिरेकोनविंशतिः\Dn{}\\\relax मुखं पञ्च समाख्यातं कर्णौ तस्याथ कीर्तितौ\DDn{}}
\VerseQs{\AtKey{oG08.62}}{दश पञ्च-त्रिभिश्चैव संयुक्तानि पृथक् पृथक्\Dn{}\\\relax फलं सम्पातलेखे च ज्ञातुमिच्छामि तत्त्वतः\DDn\,५\DDn{}}
\LabS{\AtKey{oG08.63}}{न्यासः—}
\FigWith{\SAset}{\AtKey{oG08.65-67}}{\hyperlink{eG08.65-67}{\color{Ochre}}}{लब्धे सम्पातलेखे \Stk{२\\१\\२} \Stk{९\\१\\२}\Dn{} क्षेत्रफलम् १४४\Dn{} एवमन्येष्वप्येवंविधेषु क्षेत्रेषु फलानयनं सम्पातलेखानयनं च\DDn\,८\DDn{}}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.6pt] (0,0) -- (13,31.2) -- (26,31.2) -- (49.4,0) -- cycle;
\draw[line width=0.35pt] (0,0) -- (26,31.2);
\draw[line width=0.35pt] (13,31.2) -- (49.4,0);
\draw[line width=0.35pt] (20.58,0) -- (20.58,31.2);
\draw[line width=0.35pt] (13,0) -- (13,31.2);
\draw[line width=0.35pt] (26,0) -- (26,31.2);
\node[inner sep=0pt] at (19.5,33.9) {\FZ{५}};
\node[inner sep=0pt] at (3.54,16.83) {\FZ{१३}};
\node[inner sep=0pt] at (40.21,17.48) {\FZ{१५}};
\node[inner sep=0pt] at (24.7,-2.7) {\FZ{१९}};
\node[inner sep=0pt] at (23.18,15.6) {\FZ{१२}};
\end{tikzpicture}}{}{56}
\OrVerse{o-s21}{श्लोकः ९}{सर्वक्षेत्रफलं षड्भागज्या च}
\Or{\AtKey{oG09.1}}{\hyperlink{eG09.1}{\color{Ochre}}}{सर्वक्षेत्राणां फलप्रत्ययकरणार्थमाह—}
\VerseAs{\AtKey{oG09.2}}{सर्वेषां क्षेत्राणां प्रसाध्य पार्श्वे फलं तदभ्यासः\Dn{}}
\Or{\AtKey{oG09.3-6}}{\hyperlink{eG09.3-6}{\color{Ochre}}}{सर्वेषां क्षेत्राणां फलं निर्देष्टव्यम्\Dn{} कथम् ? प्रसाध्य पार्श्वे\Dn{} ‘प्र’-शब्दः प्रकृष्टवाची, प्रकर्षेण पार्श्वे साधयित्वेति\Dn{} कश्च तयोः प्रसाध्यमानयोः पार्श्वयोः प्रकर्षः ? उच्यते— पार्श्वता\Dn{}}
\Or{\AtKey{oG09.7-8}}{\hyperlink{eG09.7-8}{\color{Ochre}}}{कः पुनरर्थः पार्श्वताशब्दस्येति\Dn{} उच्यते— यदि सर्वक्षेत्रं प्रसाध्यमानं, [तदा ‘पार्श्वता’-शब्दास्यार्थः] पार्श्व एव भवति, आयतचतुरश्रमेवेति यावत्\Dn{} फलं तदभ्यासः\Dn{} तेषां सर्वक्षेत्राणां प्रत्याकलितपार्श्वायतचतुरश्राणां फलं तयोः पार्श्वयोरभ्यासः, विस्तारायामाभ्यास इति यावत्\Dn{} ‘अभ्यासो गुणना संवर्गः’ इति पर्यायाः\Dn{}}
\Or{\AtKey{oG09.12}}{\hyperlink{eG09.12}{\color{Ochre}}}{\LeafS{67}अथ सर्वशब्दस्य निरवशेषवाचित्वान्निरवशेषाण्येव क्षेत्राण्याक्षिप्यन्ते, तस्मात् सर्वक्षेत्राणां फलस्यानेनैव सूत्रेण सिद्धत्वात् पूर्वाभिहितसूत्राभिधानमनर्थकम्\Dn{} नानर्थकम्\Dn{} प्रत्ययकरणं फलं चानेनोच्यते\Dn{} अभिहितानां क्षेत्राणां फलस्य प्रत्ययकरणम् , यस्माद् गणितविदो मस्करि-पूरण-पूतनादयः सर्वेषां क्षेत्राणां फलमायतचतुरश्रक्षेत्रे प्रत्याययन्ति\Dn{} उक्तं च—}
\VerseQs{\AtKey{oG09.17}}{करणैरुक्तैर्नित्यं फलमनुगम्यायते तु विज्ञेयम्\Dn{}\\\relax प्रत्ययकरणं क्षेत्रे व्यक्तं फलमायते यस्मात्\DDn{}}
\Or{\AtKey{oG09.18}}{\hyperlink{eG09.18}{\color{Ochre}}}{अनभिहितानां क्षेत्राणां फलानयनमभीष्टक्षेत्रायतचतुरश्रीकरणेनैव\Dn{}}
\Or{\AtKey{oG09.19}}{\hyperlink{eG09.19}{\color{Ochre}}}{अथ कथमेकेनैव यत्नेन फलानयनं प्रत्ययकरणं च प्रसाध्यते ? अथेदं प्रत्ययकरणार्थं प्रकृतम् , स कथं फलानयनाय भवति ? अथ फलानयनार्थं, कथं प्रत्ययकरणाय ? नैष दोषः\Dn{} अन्यार्थं प्रकृतमन्यार्थं साधकं दृष्टम्\Dn{} तद्यथा— “शाल्यर्थं कुल्याः प्रणीयन्ते\Dn{} ताभ्यश्च पानीयं पीयते, उपस्पृश्यते च\Dn{}” एवमिहापि\Dn{} तद्यथा—}
\Or{\AtKey{oG09.25}}{\hyperlink{eG09.25}{\color{Ochre}}}{आयतचतुरश्रक्षेत्रफलानयन उद्देशकः—}
\VerseQs{\AtKey{oG09.26}}{अष्टौ पञ्च च पङ्क्तिर्विस्तारो दैर्घ्यमप्यमीषां यत्\Dn{}\\\relax अष्टिर्द्वादश मनवो गणितं कियदायतानां तु\DDn\,१\DDn{}}
\LabS{\AtKey{oG09.27}}{न्यासः—}
\FigWith{\SAset}{\AtKey{oG09.31-33}}{\hyperlink{eG09.31-33}{\color{Ochre}}}{अष्टावेकं पार्श्वम् ; षोडशान्यत्\Dn{} तयोः पार्श्वयोरभ्यासः, फलमागतम् १२८\Dn{} शेषयोरप्येवमेव ६०, १४०\Dn{}}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (0,0) -- (28,0) -- (28,14) -- (0,14) -- cycle;
\draw[line width=0.5pt] (37,0) -- (58,0) -- (58,8.75) -- (37,8.75) -- cycle;
\draw[line width=0.5pt] (67,0) -- (91.5,0) -- (91.5,17.5) -- (67,17.5) -- cycle;
\node[inner sep=0pt] at (2.6,7) {\FZ{८}};
\node[inner sep=0pt] at (14,-2.8) {\FZ{१६}};
\node[inner sep=0pt] at (39.6,4.38) {\FZ{५}};
\node[inner sep=0pt] at (47.5,-2.8) {\FZ{१२}};
\node[inner sep=0pt] at (69.6,8.75) {\FZ{१०}};
\node[inner sep=0pt] at (79.25,-2.8) {\FZ{१४}};
\end{tikzpicture}}{}{38}
\Or{\AtKey{oG09.34-35}}{\hyperlink{eG09.34-35}{\color{Ochre}}}{\LeafS{68}पूर्वसूत्रनिष्पन्नक्षेत्रफलानां प्रत्ययकरणं प्रदर्श्यते\Dn{} तद्यथा—}
\VerseQs{\AtKey{oG09.36}}{त्रिचतुर्भुजवृत्तानां दृष्टानि फलानि यानि गणितेन\Dn{}\\\relax तेषां प्रत्ययकरणं कथय कथं भवति सर्वेषाम्\DDn\,२\DDn{}}
\Or{\AtKey{oG09.37}}{\hyperlink{eG09.37}{\color{Ochre}}}{अस्य समत्र्यश्रिक्षेत्रस्य पूर्वदृष्टस्यैव कथं फलप्रत्ययकरणम् [इति] न्यासः—}
\FigWith{\SAset}{\AtKey{oG09.39}}{\hyperlink{eG09.39}{\color{Ochre}}}{एतदेव व्यस्तमायतचतुरश्रक्षेत्रं जातम्—}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (10.5,18.19) -- (0,0) -- (21,0) -- cycle;
\node[inner sep=0pt] at (2.91,10.44) {\FZ{७}};
\node[inner sep=0pt] at (18.09,10.44) {\FZ{७}};
\node[inner sep=0pt] at (10.5,-2.7) {\FZ{७}};
\end{tikzpicture}}{}{38}
\FigWith{\SAset}{\AtKey{oG09.41}}{\hyperlink{eG09.41}{\color{Ochre}}}{[ त्रिभुजस्यावलम्बकः आयामः ] करण्यः \Stk{३६\\३\\४} [भूम्यर्धं विस्तारः करण्यः \Stk{१२\\१\\४} ] फलं पार्श्वयोरभ्यासः इति करण्यः \Stk{४५०\\३\\१६} पूर्वलिखिता [एव]\Dn{}}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (0,0) -- (18.19,0) -- (18.19,10.5) -- (0,10.5) -- cycle;

\end{tikzpicture}}{}{26}
\Or{\AtKey{oG09.42-43}}{\hyperlink{eG09.42-43}{\color{Ochre}}}{एवमेव [द्वि]समेषु, विषमेषु च\Dn{} विषमाख्यस्य न्यासः—}
\FigWith{\SAset}{\AtKey{oG09.45}}{\hyperlink{eG09.45}{\color{Ochre}}}{अस्याप्यवलम्बक आयामः १२, भूम्यर्धं विस्तारः ७\Dn{}}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (9.5,22.8) -- (0,0) -- (26.6,0) -- cycle;
\node[inner sep=0pt] at (1.79,12.63) {\FZ{१३}};
\node[inner sep=0pt] at (20.56,13.28) {\FZ{१५}};
\node[inner sep=0pt] at (13.3,-2.7) {\FZ{१४}};
\end{tikzpicture}}{}{43}
\FigWith{\SAset}{\AtKey{oG09.47}}{\hyperlink{eG09.47}{\color{Ochre}}}{\LeafS{69}अस्यापि पूर्ववदेव विस्तारायामयोः संवर्गः फलम् ८४\Dn{}}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (0,0) -- (27.6,0) -- (27.6,16.1) -- (0,16.1) -- cycle;
\node[inner sep=0pt] at (30,8.05) {\FZ{७}};
\node[inner sep=0pt] at (13.8,-2.8) {\FZ{१२}};
\end{tikzpicture}}{}{36}
\Or{\AtKey{oG09.48-50}}{\hyperlink{eG09.48-50}{\color{Ochre}}}{अथवा आयतचतुरश्रक्षेत्रयोरर्धक्षेत्रफलसंयोगोऽस्य फलम्\Dn{} तयोर्द्वयोः पञ्चविस्तारस्य द्वादशायामस्यैकस्य, द्वितीयस्यापि नवविस्तारस्य द्वादशायामस्यार्धक्षेत्रफलसंयोगोऽस्य फलम्\Dn{} तयोर्द्वयोः पञ्चविस्तारस्य द्वादशायामस्यैकस्य द्वितीयस्यापि नवविस्तारस्य द्वादशायामस्य न्यासः—}
\FigWith{\SAset}{\AtKey{oG09.52}}{\hyperlink{eG09.52}{\color{Ochre}}}{द्वादशपञ्चकस्य फलं विस्तारायामाभ्यासक्रमेण ६०, अस्यार्धमेवास्मिन् विषमत्र्यश्रिक्षेत्र इति ३०, नव[विस्तार]द्वादशायामस्य फलं १०८, अस्याप्यर्धमेवास्मिन्ननुप्रविष्टमिति ५४ ; एतयोरर्धफलयोर्योगः सैव चतुरशीतिः ८४\Dn{}}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (0,0) -- (29.4,0) -- (29.4,25.2) -- (0,25.2) -- cycle;
\draw[line width=0.7pt] (0,0) -- (10.5,25.2) -- (29.4,0);
\draw[line width=0.5pt] (10.5,0) -- (10.5,25.2);
\node[inner sep=0pt] at (-2.6,12.6) {\FZ{१२}};
\node[inner sep=0pt] at (32.2,12.6) {\FZ{१२}};
\node[inner sep=0pt] at (5.25,-2.8) {\FZ{५}};
\node[inner sep=0pt] at (19.95,-2.8) {\FZ{९}};
\end{tikzpicture}}{}{46}
\Or{\AtKey{oG09.53-56}}{\hyperlink{eG09.53-56}{\color{Ochre}}}{एवं द्विसमत्रिसमविषमचतुरश्रेष्वपि फलं प्रत्यायनीयम्\Dn{} वृत्तक्षेत्रे विष्कम्भार्धं विस्तारः, परिध्यर्धमायामः, तदेवायतचतुरश्रक्षेत्रम्\Dn{} अनया दिशा प्रकीर्णक्षेत्रे फलं स्वधियाऽभ्यूह्यम्\Dn{} तद्यथा—}
\VerseQs{\AtKey{oG09.57}}{मुखमेकादश दृष्टं प्रतिमुखमप्युच्यते तथा च नव\Dn{}\\\relax आयामो विंशतिकः फलमस्य कियद् भवेद् गणक\DDn\,३\DDn{}}
\LabS{\AtKey{oG09.58}}{न्यासः—}
\FigWith{\SAset}{\AtKey{oG09.60-61}}{\hyperlink{eG09.60-61}{\color{Ochre}}}{\LeafS{70}करणम्— ‘प्रसाध्य पार्श्वे फलं तदभ्यासः’ इति विषमयोः पार्श्वयोर्योगः २०, अस्यार्धं १०. [ आयामः २० ]. एते दशकविंशतिके पार्श्वे\Dn{} एतयोरभ्यासः क्षेत्रफलम् [२००]\Dn{}}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.6pt] (0,0) -- (0,23.1) -- (42,21) -- (42,2.1) -- cycle;
\draw[line width=0.4pt,dash pattern=on 1.6pt off 1.4pt] (0,2.1) -- (42,2.1);
\draw[line width=0.4pt,dash pattern=on 1.6pt off 1.4pt] (0,21) -- (42,21);
\node[inner sep=0pt] at (2.8,11.55) {\FZ{११}};
\node[inner sep=0pt] at (39.8,11.55) {\FZ{९}};
\node[inner sep=0pt] at (21,18.4) {\FZ{२०}};
\node[inner sep=0pt] at (21,4.7) {\FZ{२०}};
\end{tikzpicture}}{}{39}
\LabS{\AtKey{oG09.62}}{उद्देशकः—}
\VerseQs{\AtKey{oG09.63}}{अष्टाष्टौ पणवमुखे व्यासो द्वौ षोडशोच्यते दैर्घ्यम्\Dn{}\\\relax कियदस्य फलं वाच्यं पणवाकृतिसंस्थितस्यास्य\DDn\,४\DDn{}}
\LabS{\AtKey{oG09.64}}{न्यासः—}
\FigWith{\SAset}{\AtKey{oG09.66}}{\hyperlink{eG09.66}{\color{Ochre}}}{करणम्— मुखयोः समासः १६, अर्धम् ८. एतद्विस्तारेण २ युक्तम् १० अस्यार्धम् ५. एवं ‘प्रसाध्य पार्श्वे फलं तदभ्यासः’ इति आगतं फलम् ८०\Dn{}}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (0,0) -- (0,20);
\draw[line width=0.5pt] (40,0) -- (40,20);
\draw[line width=0.4pt,dash pattern=on 1.6pt off 1.4pt] (0,0) -- (40,0);
\draw[line width=0.4pt,dash pattern=on 1.6pt off 1.4pt] (0,20) -- (40,20);
\draw[line width=0.5pt] (0,0) arc[start angle=131.11,end angle=48.89,radius=30.42];
\draw[line width=0.5pt] (0,20) arc[start angle=228.89,end angle=311.11,radius=30.42];
\draw[line width=0.35pt] (20,7.5) -- (20,12.5);
\node[inner sep=0pt] at (20,22.6) {\FZ{१६}};
\node[inner sep=0pt] at (20,-2.8) {\FZ{१६}};
\node[inner sep=0pt] at (-2.4,10) {\FZ{८}};
\node[inner sep=0pt] at (42.4,10) {\FZ{८}};
\node[inner sep=0pt] at (22.2,10) {\FZ{२}};
\end{tikzpicture}}{}{44}
\LabS{\AtKey{oG09.67}}{उद्देशकः—}
\VerseQs{\AtKey{oG09.68}}{विस्तारः पञ्चोक्तो नवोदरं पृष्ठमस्य पञ्चदश\Dn{}\\\relax करिदन्तक्षेत्रफलं कियत्प्रमाणं विनिर्देश्यम्\DDn\,५\DDn{}}
\LabS{\AtKey{oG09.69}}{न्यासः—}
\FigWith{\SAset}{\AtKey{oG09.71}}{\hyperlink{eG09.71}{\color{Ochre}}}{\LeafS{71}करणम्— पृष्ठोदरसमासः २४. अर्धम् १२. एतद्विस्तारार्धगुणं फलं त्रिंशत् ३०\Dn{}}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (0,0) -- (0,12.5);
\draw[line width=.5pt] (0,12.5) .. controls (8.5,13) and (16,16.5) .. (20.5,26);
\draw[line width=.5pt] (0,0) .. controls (16.5,0.75) and (19,13.5) .. (20.5,26);
\node[inner sep=0pt] at (-2.4,6.25) {\FZ{५}};
\node[inner sep=0pt] at (9,18) {\FZ{९}};
\node[inner sep=0pt] at (19.75,10.5) {\FZ{१५}};
\end{tikzpicture}}{}{42}
\Or{\AtKey{oG09.72}}{\hyperlink{eG09.72}{\color{Ochre}}}{एवं सर्वक्षेत्रेषु पार्श्वद्वयपरिकल्पनया फलं निर्देष्टव्यम्\Dn{}}
\Or{\AtKey{oG09.73}}{\hyperlink{eG09.73}{\color{Ochre}}}{समवृत्तविष्कम्भार्धतुल्यज्याप्रदर्शनार्थमाह—}
\VerseAs{\AtKey{oG09.74}}{परिधेः षड्भागज्या विष्कम्भार्धेन सा तुल्या\DDn\,९\DDn{}}
\Or{\AtKey{oG09.75-78}}{\hyperlink{eG09.75-78}{\color{Ochre}}}{परिधिः परिणाहो वृत्तमिति पर्यायाः\Dn{} तस्य परिधेः षड्भागस्य या ज्या सा विष्कम्भार्धेन तुल्या\Dn{} परिधेः षड्भागो राशिद्वयम्\Dn{} राशिद्वयक्षेत्रावगाहिनी या ज्या सा परिधेः षड्भागस्य ज्या\Dn{} तस्या अर्धं राशेरेकस्यार्धज्या\Dn{} एतच्च सर्वं छेद्यके प्रतिपादनीयमिति\Dn{} अस्मिंश्च विरचितमुखदेशसितवर्त्यङ्कुरकर्कटेनालिखिते छेद्यके यत् षड्भागज्याया अर्धं तद्राशेरर्धज्या\Dn{} तयाऽर्धज्यया निर्ज्ञाताया अर्धज्यकोत्पत्तिं वक्ष्यति\Dn{}}
\Or{\AtKey{oG09.83-86}}{\hyperlink{eG09.83-86}{\color{Ochre}}}{एतामेव षड्भागज्यां प्रतिपादयिषता वृतक्षेत्रे षट् समत्र्यश्रिक्षेत्राणि प्रसङ्गेन प्रदर्शितानि\Dn{} अत्र विष्कम्भार्धबाहूनि\Dn{} षड् वा धनुःक्षेत्राणि विष्कम्भार्धज्याकानि\Dn{} एवं च षडश्रिक्षेत्रम्\Dn{}}
\Or{\AtKey{oG09.87}}{\hyperlink{eG09.87}{\color{Ochre}}}{प्रयोजनं चास्य षड्भागज्याप्रदर्शनस्य ‘समवृत्तपरिधिपादं छिन्द्याद्’ इत्यस्यां कारिकायां वक्ष्यति\DDn\,९\DDn{}}
\OrVerse{o-s22}{श्लोकः १०}{वृत्तपरिणाहः}
\Or{\AtKey{oG10.1}}{\hyperlink{eG10.1}{\color{Ochre}}}{त्रैराशिकेन समवृत्तानयनार्थमाह—}
\VerseAs{\AtKey{oG10.2}}{चतुरधिकं शतमष्टगुणं द्वाषष्टिस्तथा सहस्राणाम्\Dn{}\\\relax अयुतद्वयविष्कम्भस्यासन्नो वृत्तपरिणाहः\DDn\,१०\DDn{}}
\Or{\AtKey{oG10.3-8}}{\hyperlink{eG10.3-8}{\color{Ochre}}}{चतुर्भिरधिकं चतुरधिकम्\Dn{} किं तत् ? शतम्\Dn{} अष्टाभिर्गुणितम् अष्टगुणम्\Dn{} एतदुक्तं भवति— अष्टौ शतानि द्वात्रिंशदुत्तराणीति\Dn{} सहस्राणि च द्वाषष्टिः\Dn{} एतदुभयमेकत्र ६२८३२\Dn{} अयुतद्वयं च विष्कम्भश्च अयुतद्वयविष्कम्भः\Dn{} अथवा अयुतद्वयसङ्ख्यो विष्कम्भोऽयुतद्वयप्रमाणो वा अयुतद्वयविष्कम्भः\Dn{} \LeafS{72}तस्य अयुतद्वयविष्कम्भस्य\Dn{} स च २००००\Dn{} आसन्नः निकटः\Dn{} कस्यासन्नः ? सूक्ष्मस्य परिणाहस्य\Dn{}}
\Or{\AtKey{oG10.15}}{\hyperlink{eG10.15}{\color{Ochre}}}{कथं विज्ञायते सूक्ष्मस्यासन्न इति, न पुनर्व्यावहारिकस्यासन्नः; यावता श्रुतपरिकल्पना सूक्ष्मव्यावहारिकयोस्तुल्या\Dn{}}
\Or{\AtKey{oG10.16-18}}{\hyperlink{eG10.16-18}{\color{Ochre}}}{नैष दोषः, सन्देहमात्रमिदम्\Dn{} सर्वसन्देहेषु वेदमवतिष्ठते “व्याख्यानतो विशेषप्रतिपत्तिः [ नहि सन्देहादलक्षणम् ]” इति\Dn{} तस्मात्सूक्ष्मस्यासन्न इति व्याख्यास्यामः\Dn{}}
\Or{\AtKey{oG10.19-20}}{\hyperlink{eG10.19-20}{\color{Ochre}}}{अथवा आसन्नशब्देन तत्समीपवर्तिनाभिधीयते\Dn{} तेन च तदेवासन्नशब्देनोच्यते\Dn{}}
\Or{\AtKey{oG10.21}}{\hyperlink{eG10.21}{\color{Ochre}}}{तर्हि किञ्चिद्भिन्नम्\Dn{} यदि व्यावहारिकासन्नः व्यावहारिकादपि पापीयान् परिधिः, न कश्चित् पापतरं प्रयासं करोति, तेन सूक्ष्मासन्न इति न्यायसिद्धम्\Dn{}}
\Or{\AtKey{oG10.23}}{\hyperlink{eG10.23}{\color{Ochre}}}{अथासन्नपरिधिः कस्मादुच्यते, न पुनः स्फुटपरिधिरेवोच्यते ? एवं मन्यन्ते— स उपाय एव नास्ति येन सूक्ष्मपरिधिरानीयते\Dn{}}
\Or{\AtKey{oG10.24}}{\hyperlink{eG10.24}{\color{Ochre}}}{ननु चायमस्ति—}
\VerseQs{\AtKey{oG10.25}}{विक्खंभवग्गदसगुणकरणी वट्टस्स परिरओ होदि\Dn{}}
\Or{\AtKey{oG10.26-28}}{\hyperlink{eG10.26-28}{\color{Ochre}}}{इति\Dn{} अत्रापि केवल एवागमः नैवोपपत्तिः\Dn{} रूपविष्कम्भस्य दशकरण्यः परिधिरिति\Dn{} अथ मन्यते प्रत्यक्षेणैव प्रमीयमाणो रूपविष्कम्भक्षेत्रस्य परिधिर्दश करण्य इति\Dn{}}
\Or{\AtKey{oG10.30}}{\hyperlink{eG10.30}{\color{Ochre}}}{नैतत् , अपरिभाषितप्रमाणत्वात् करणीनाम्\Dn{} एकत्रिविस्तारायामायतचतुरश्रक्षेत्रकर्णेन दशकरणिकेनैव तद्विष्कम्भपरिधिर्वेष्ट्यमाणः स तत्प्रमाणो भवतीति चेत्तदपि साध्यमेव\Dn{}}
\Or{\AtKey{oG10.32-34}}{\hyperlink{eG10.32-34}{\color{Ochre}}}{अन्यच्च— वृत्तक्षेत्रे चत्वारि धनुःक्षेत्राणि, एकमायतचतुरश्रक्षेत्रम्\Dn{} तेषां फलसमासेन वृत्तक्षेत्रफलेन भवितव्यम्\Dn{} तानि फलानि संयोज्यमानानि न वृत्तक्षेत्रफलतुल्यानि भवन्ति\Dn{}}
\Or{\AtKey{oG10.35}}{\hyperlink{eG10.35}{\color{Ochre}}}{तत्प्रतिपादनार्थमुद्देशकः—}
\VerseQs{\AtKey{oG10.36}}{दशविष्कम्भक्षेत्रे पूर्वापरभागे एकरूपमवगाह्य\Dn{}\\\relax जीवा षड्, दक्षिणोत्तरयोरपि द्वे रूपेऽवगाह्याष्टौ\DDn{}}
\Or{\AtKey{oG10.37}}{\hyperlink{eG10.37}{\color{Ochre}}}{\LeafS{73}तासां जीवानामानयनोपायसूत्रं गाथा—}
\VerseQs{\AtKey{oG10.38}}{ओगाहूणं विक्खम्भं एगाहेण संगुणं कुर्यात्\Dn{}\\\relax चउगुणिअस्स तु मूळं जीवा सव्वखत्ताणम्\DDn{}}
\Or{\AtKey{oG10.39}}{\hyperlink{eG10.39}{\color{Ochre}}}{धनुःक्षेत्रन्यासश्च—}
\FigWith{\SAset}{\AtKey{oG10.41}}{\hyperlink{eG10.41}{\color{Ochre}}}{धनुःक्षेत्रफलानयने सूत्रं गाथा~—}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (0,0) circle[radius=17];
\draw[line width=0.5pt] (-17,0) -- (17,0);
\draw[line width=0.5pt] (0,-17) -- (0,17);
\draw[line width=0.5pt] (-10.2,-13.6) -- (10.2,-13.6) -- (10.2,13.6) -- (-10.2,13.6) -- cycle;
\draw[<->,line width=0.4pt,dash pattern=on 1.6pt off 1.4pt] (-9.6,10.88) -- (9.6,10.88);
\draw[<->,line width=0.4pt,dash pattern=on 1.6pt off 1.4pt] (-7.82,-13) -- (-7.82,13);
\node[inner sep=0pt] at (0,20) {\FZ{पू}};
\node[inner sep=0pt] at (19.8,0) {\FZ{द}};
\node[inner sep=0pt] at (0,-20) {\FZ{प}};
\node[inner sep=0pt] at (-19.8,0) {\FZ{उ}};
\node[inner sep=0pt] at (1.7,15.3) {\FZ{१}};
\node[inner sep=0pt] at (1.7,-15.3) {\FZ{१}};
\node[inner sep=0pt] at (-13.6,-2.2) {\FZ{२}};
\node[inner sep=0pt] at (13.6,-2.2) {\FZ{२}};
\node[inner sep=0pt] at (-4.76,8.58) {\FZ{६}};
\node[inner sep=0pt] at (-5.95,-4.76) {\FZ{८}};
\end{tikzpicture}}{}{59}
\VerseQs{\AtKey{oG10.42}}{इसुपायगुणा जीवा दसिकरणि भवेद् विगणिय पदम्\Dn{}\\\relax धनुपट्ट अम्मिखत्ते एदं करणं तु णाअव्वम्\DDn{}}
\Or{\AtKey{oG10.43}}{\hyperlink{eG10.43}{\color{Ochre}}}{अनया गाथया पूर्वापरधनुःक्षेत्रफले क० \Stk{९०\\४}, क० \Stk{९०\\४}. एते क्षेत्रफले करणिप्रक्षेपविधानेन प्रक्षेप्तव्ये\Dn{} करणीप्रक्षेपसूत्रं गाथा—}
\VerseQs{\AtKey{oG10.45}}{\LeafS{74}औवट्टि अ दस्सकेण इ मूलसमासस्समोत्थवत्\Dn{}\\\relax ओवट्टणायगुणियं करणिसमासं तु णाअव्वम्\DDn{}}
\Or{\AtKey{oG10.46-49}}{\hyperlink{eG10.46-49}{\color{Ochre}}}{तथाकृत्वा लब्धं क० ९०\Dn{} दक्षिणोत्तरधनुषोरपि तथैव फले क० १६०, क० १६०\Dn{} [समासश्च क०] ६४०\Dn{} समस्तयोः पुनः समासः क० १२१०\Dn{} मध्यस्थायतचतुरश्रक्षेत्रफलं करण्यः २३०४\Dn{} धनुःक्षेत्रफलसमासराशेरस्य च करणीसमासक्रियया समस्यमाने राश्योरसंक्षेपता\Dn{}}
\Or{\AtKey{oG10.52}}{\hyperlink{eG10.52}{\color{Ochre}}}{पृष्ठानयनमपि च दशकरणीपरिधिप्रक्रियापरिकल्पनया सदा न [भवति\Dn{} यतः] पृष्ठानयने सूत्रमार्यार्धम्—}
\VerseQs{\AtKey{oG10.53}}{ज्यापादशरार्धयुतिः स्वगुणा [दशसङ्गुणा करण्यस्ताः]\Dn{}}
\Or{\AtKey{oG10.54}}{\hyperlink{eG10.54}{\color{Ochre}}}{[विष्कम्भः ५२, अवगाहः २\Dn{}]}
\Or{\AtKey{oG10.55-56}}{\hyperlink{eG10.55-56}{\color{Ochre}}}{“ओगाहूणं विक्खंभम्” इत्यनेन ज्या लब्धा विंशतिः [२०]\Dn{} [अनया ज्यया] पृष्ठानयनम्—ज्यापादः [ \Stk{२०\\४}=] ५, शरार्ध[१] युतिः ६, स्वगुणा ३६, दशसङ्गुणाः ३६०, एता करण्यः पृष्ठम्\Dn{} सकलज्यावर्गश्चत्वारि शतानि, पृष्ठं करणीनां षष्टिशतत्रयमिति, कथमेतत् संघटते\Dn{} \LeafS{75}ज्यायसा ज्यातः पृष्ठेन भवितव्यम्\Dn{} तदेतद्विचार्यमाणमत्यन्तसूक्ष्मवादिनां ज्यातः पृष्ठमल्पीयमानमापतितमतोऽस्यै अविचारितमनोहरायै नमोऽस्तु दशकरण्यै\Dn{}}
\Or{\AtKey{oG10.60-61}}{\hyperlink{eG10.60-61}{\color{Ochre}}}{अथापरोऽप्युद्देशकः—}
\Or{}{}{षड्विंशतिविष्कम्भक्षेत्रे एकमवगाह्य\Dn{}}
\Or{\AtKey{oG10.62-64}}{\hyperlink{eG10.62-64}{\color{Ochre}}}{पूर्वकरणेनैव ज्या दश १०\Dn{} पूर्ववदेव पृष्ठमस्या नवतिः करणीनां ९०\Dn{} ज्यावर्गः शतं १००\Dn{}}
\Or{\AtKey{oG10.65-66}}{\hyperlink{eG10.65-66}{\color{Ochre}}}{एवमिदमालोच्यमानमत्यन्तस्थूलतामापन्नमिति\Dn{} तस्मात् स उपाय एव नास्तीति सूक्तम्\Dn{}}
\Or{\AtKey{oG10.67}}{\hyperlink{eG10.67}{\color{Ochre}}}{अथैतौ महान्तौ राशी कस्मादुच्येते, न पुनरपवर्तितावेवोच्येते; आचार्यश्च लाघविकः, न तस्य लाघविकस्य महाराश्यभिधानं युज्यते\Dn{} इदमेकमाचार्यस्य मृश्यताम्\Dn{}}
\Or{\AtKey{oG10.69-70}}{\hyperlink{eG10.69-70}{\color{Ochre}}}{अथवा अयुतद्वयविष्कम्भमित्यल्पैरक्षरैरुच्यते\Dn{} न तथापवर्तितविष्कम्भाभिधाने अल्पाक्षरता\Dn{}}
\Or{\AtKey{oG10.71}}{\hyperlink{eG10.71}{\color{Ochre}}}{अथवा मन्यते— महापरिधिविष्कम्भाभिधाने महाविष्कम्भासु ज्यासु अल्पपरिग्रहापचयेषु न फलविशेषः अल्पान्तरत्वादिति, तथा च ‘मखि’ आदिषु क्वचिदसत उपादानं कृतं, क्वचिच्च सतः परित्यागः\Dn{}}
\Or{\AtKey{oG10.72-74}}{\hyperlink{eG10.72-74}{\color{Ochre}}}{परिणाहः परिधिः, वृत्तं क्षेत्रं, वृत्तस्य परिणाहः वृत्तपरिणाहः, वृत्तपरिधिरित्यर्थः\Dn{} अनेन विष्कम्भे निर्ज्ञाते परिधिरानीयते, परिधौ च निर्ज्ञाते विष्कम्भ इति\Dn{} कथम् ? यद्यस्य विष्कम्भस्यायं परिधिरिच्छाविष्कम्भस्य कियान्, यद्यस्य परिधेरयं विष्कम्भ इच्छापरिधेः कियानिति\Dn{}}
\LabS{\AtKey{oG10.75}}{उद्देशकः—}
\VerseQs{\AtKey{oG10.76}}{द्विचतुःसप्ताष्टानां व्यासानां यानि वृत्तगणितानि\Dn{}\\\relax सूक्ष्मासन्नानि सखे विगणय गणितानुसारेण\DDn\,१\DDn{}}
\Or{\AtKey{oG10.77}}{\hyperlink{eG10.77}{\color{Ochre}}}{\LeafS{76}क्षेत्रस्य न्यासः—}
\FigWith{\SAset}{\AtKey{oG10.82}}{\hyperlink{eG10.82}{\color{Ochre}}}{लब्धानि वृत्तानि यथाक्रमेण— \Stk{६\\१७७\\६२५} \Stk{१२\\३५४\\६२५} \Stk{२१\\१२३९\\१२५०} \Stk{२५\\८३\\६२५}}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (3.4,0) circle[radius=3.4];
\draw[line width=0.5pt] (0,0) -- (6.8,0);
\fill (3.4,0) circle[radius=.35];
\draw[line width=0.5pt] (20.6,0) circle[radius=6.8];
\draw[line width=0.5pt] (13.8,0) -- (27.4,0);
\fill (20.6,0) circle[radius=.35];
\draw[line width=0.5pt] (46.3,0) circle[radius=11.9];
\draw[line width=0.5pt] (34.4,0) -- (58.2,0);
\fill (46.3,0) circle[radius=.35];
\draw[line width=0.5pt] (78.8,0) circle[radius=13.6];
\draw[line width=0.5pt] (65.2,0) -- (92.4,0);
\fill (78.8,0) circle[radius=.35];
\node[inner sep=0pt] at (3.4,-1.8) {\FZ{२}};
\node[inner sep=0pt] at (20.6,-2.3) {\FZ{४}};
\node[inner sep=0pt] at (46.3,-2.3) {\FZ{७}};
\node[inner sep=0pt] at (78.8,-2.3) {\FZ{८}};
\end{tikzpicture}}{}{43}
\Or{\AtKey{oG10.83}}{\hyperlink{eG10.83}{\color{Ochre}}}{परिधौ निर्ज्ञाते विष्कम्भानयन उद्देशकः—}
\VerseQs{\AtKey{oG10.84}}{नवनवयमरामाणामष्टाभिः शरयमांशहीनानाम्\Dn{}\\\relax खखरसवृन्दस्य च मे व्यासावाचक्ष्व विगणय्य\DDn\,२\DDn{}}
\Or{\AtKey{oG10.85}}{\hyperlink{eG10.85}{\color{Ochre}}}{न्यासः— \Stk{३२९९\\८\Less{}\\२५}\GBar{}२१६००}
\Or{\AtKey{oG10.86-87}}{\hyperlink{eG10.86-87}{\color{Ochre}}}{लब्धौ यथाक्रमेण व्यासौ १०५०\Dn{} \Stk{६८७५\\६२५\\१३०९}}
\OrVerse{o-s23}{श्लोकः ११}{ज्यार्धानि}
\Or{\AtKey{oG11.1}}{\hyperlink{eG11.1}{\color{Ochre}}}{\LeafS{77}अथ ज्यानयनार्थमाह—}
\VerseAs{\AtKey{oG11.2}}{समवृत्तपरिधिपादं छिन्द्यात् त्रिभुजाच्चतुर्भुजाच्चैव\Dn{}\\\relax समचापज्यार्धानि तु विष्कम्भार्धे यथेष्टानि\DDn\,११\DDn{}}
\Or{\AtKey{oG11.3}}{\hyperlink{eG11.3}{\color{Ochre}}}{समवृत्तं परिधिर्यस्य क्षेत्रस्य तत्क्षेत्रं समवृत्तपरिधिः, तस्य पादः समवृत्तपरिधिपादः\Dn{} सत्येतस्मिन् व्याख्याने क्षेत्रफलस्य ग्रहणं प्राप्नोति\Dn{} आचार्यप्रभाकरेण अयमेव विग्रहः प्रदर्शितः\Dn{} स गुरुरिति कृत्वाऽस्माभिर्नोपालभ्यते\Dn{}}
\Or{\AtKey{oG11.7}}{\hyperlink{eG11.7}{\color{Ochre}}}{अन्यच्च—काष्ठतुल्यज्याभिधानं युक्तमिति अशास्त्रज्ञोऽपि जानातीति तेनैव काष्ठतुल्यज्या प्रत्याख्याता\Dn{}}
\Or{\AtKey{oG11.8-11}}{\hyperlink{eG11.8-11}{\color{Ochre}}}{वयं तु ब्रूमः— अस्ति काष्ठतुल्यज्येति\Dn{} यदि काष्ठतुल्यज्या न स्यात्तदा समायामवनौ व्यवस्थानमेवायोगुडस्य न स्यात्\Dn{} तेनानुमीमहे कश्चित् प्रदेशः सोऽस्तीति येनासावयोगुडः समायामवनाववतिष्ठते\Dn{} स च प्रदेशः परिधेः षण्णवत्यंशः\Dn{} काष्ठतुल्यज्याऽन्यैरप्याचार्यैरभ्यवगता—}
\VerseQs{\AtKey{oG11.13}}{तत्परिधेः शतभागं स्पृशति धरां गोलकशरीरात्\Dn{}}
\Or{\AtKey{oG11.14-16}}{\hyperlink{eG11.14-16}{\color{Ochre}}}{इति\Dn{} समवृत्तोऽयं परिधिः समवृत्तपरिधिः, समवृत्तपरिधेः पादः समवृत्तपरिधिपादः, तं समवृत्तपरिधिपादं छिन्द्यात्\Dn{} ज्याविभागेनेति वाक्यशेषः\Dn{} ज्याविभागेन समवृत्तपरिधौ खण्ड्यमाने त्रिभुजाच्चतुर्भुजाच्च क्षेत्रात् समचापज्यार्धानि निष्पद्यन्ते, न विषमचापज्यार्धानि\Dn{} तानि विशिष्टान्येव परिगृह्यन्ते, द्विचतुरष्टषोडशद्वात्रिंशदित्यादीनि द्विगुणोत्तराणि\Dn{} ‘तु’-शब्दात् द्विचतुष्षडष्टदशद्वादशचतुर्दशादीनि च\Dn{}}
\Or{\AtKey{oG11.20-21}}{\hyperlink{eG11.20-21}{\color{Ochre}}}{विष्कम्भार्धे त्रिभुजक्षेत्रमुत्पद्यते\Dn{} तस्मात् त्रिभुजाच्चतुर्भुजाच्च क्षेत्रज्यार्धानि निष्पद्यन्ते\Dn{}}
\Or{\AtKey{oG11.22}}{\hyperlink{eG11.22}{\color{Ochre}}}{\LeafS{78}कथं पुनर्विष्कम्भार्धे त्रिभुजं च चतुर्भुजक्षेत्रमुत्पद्यत इति उच्यते— यस्य व्यासार्धं भुजा कर्णो वा भवति तद्व्यासार्धे निष्पन्नम्\Dn{}}
\Or{\AtKey{oG11.23-24}}{\hyperlink{eG11.23-24}{\color{Ochre}}}{अथवा विष्कम्भार्ध एव ज्यार्धानि निष्पद्यन्ते\Dn{} विष्कम्भार्धावयवत्वान्न विष्कम्भार्धमतिरिच्य वर्तन्त इत्यर्थः\Dn{}}
\Or{\AtKey{oG11.25-28}}{\hyperlink{eG11.25-28}{\color{Ochre}}}{अथवा विष्कम्भार्धे सति ज्यार्धानि निष्पद्यन्ते\Dn{} निर्ज्ञाते हि विष्कम्भार्धे शक्यते ज्या कल्पयितुं, नान्यथा\Dn{} कथम् ? यस्मादुक्तं ‘परिधेः षड्भागज्या विष्कम्भार्धेन सा तुल्या’ इति\Dn{} यथेष्टानि यथेप्सितानि, समचापज्यार्धानि\Dn{}}
\Or{\AtKey{oG11.29-30}}{\hyperlink{eG11.29-30}{\color{Ochre}}}{अस्यां कारिकायां ज्योत्पत्तिवस्तुमात्रमेव प्रतिपादितमाचार्येण, [ करणं ] तु न प्रतिपादितम् , प्रदेशान्तरप्रसिद्धत्वात् करणस्य\Dn{} अथवा ज्योत्पत्तौ यत्करणं तत्सर्वं छेद्यकविषयं, छेद्यकं च व्याख्यानगम्यमिति [ न ] प्रतिपादितम्\Dn{}}
\Or{\AtKey{oG11.31}}{\hyperlink{eG11.31}{\color{Ochre}}}{अथ किमर्थं समवृत्तपरिधिपाद एव ज्याविभागेन छिद्यते, न पुनः समवृत्तपरिधिश्छेद्यते ? नैष दोषः\Dn{}}
\Or{\AtKey{oG11.32-34}}{\hyperlink{eG11.32-34}{\color{Ochre}}}{समवृत्तपरिधिपादप्रमाणमात्रं त्रयो राशयः\Dn{} एवं चतुर्षु चतुर्भागेषु\Dn{} यस्मात्परिधिपादप्रमाणस्य तुल्यत्वात् सर्वेषां परिधिपादानां ज्यार्धानि तुल्यानि भवन्तीति परिधिपादज्यार्ध इत्येव प्रतिपादितानि व्यवहारप्रसिद्ध्यर्थम्\Dn{}}
\LabS{\AtKey{oG11.35}}{उद्देशकः~—}
\VerseQs{\AtKey{oG11.36}}{वसुदहनकृतहुताशनसङ्ख्ये विष्कम्भार्धे कियत्प्रमाणानि ज्यार्धानि\Dn{}}
\Or{\AtKey{oG11.37-38}}{\hyperlink{eG11.37-38}{\color{Ochre}}}{राश्यर्धकाष्ठानि निष्पाद्यन्ते\Dn{} विष्कम्भार्धम् ३४३८\Dn{}}
\Or{\AtKey{oG11.39-40}}{\hyperlink{eG11.39-40}{\color{Ochre}}}{करणम्— यावत्तावत्प्रमाणपरिच्छिन्नविष्कम्भार्धतुल्येन कर्कटकेन मण्डलमालिख्य तद् द्वादशधा विभजेत्\Dn{} ते च द्वादशभागा राशय इति परिकल्प्याः\Dn{} अथ द्वादशधा विभक्ते मण्डले पूर्वेण राशिद्वयाग्रावगाहिनीं दक्षिणोत्तरां ज्याकारां लेखां कुर्यात्\Dn{} एवं पश्चिमभागेऽपि\Dn{} एवमेव दक्षिणोत्तरभागयोरपि च पूर्वापरायतां ज्यां कुर्यात्\Dn{} \LeafS{79}पुनरपि च पूर्वापरदक्षिणोत्तरदिक्षु तथैव च राशिचतुष्टयाग्रावगाहिन्यो लेखाः कुर्यात्\Dn{} तथा त्र्यश्री[णि] कर्तव्यानि\Dn{}}
\Or{\AtKey{oG11.46-47}}{\hyperlink{eG11.46-47}{\color{Ochre}}}{तथा च परिधिनिष्पन्नं क्षेत्रं कर्कटकेन विरचितवर्तिकामुखेन लिख्यते\Dn{} एवमालिखिते क्षेत्रे सर्वं प्रदर्शयितव्यम्\Dn{}}
\FigWith{\SAset}{\AtKey{oG11.49-51}}{\hyperlink{eG11.49-51}{\color{Ochre}}}{अत्रालेख्ये व्यासार्धतुल्या चतुर्णां काष्ठानां [पूर्ण]ज्या\Dn{} तदर्धं द्विकाष्ठज्या\Dn{} सा च १७१९\Dn{} एषा भुजा, व्यासार्धं कर्णः इति, भुजाकर्णवर्गविशेषस्य मूलमवलम्बकः\Dn{} सैव चतुर्णां काष्ठानां ज्या\Dn{} सा च २९७८\Dn{} एतां व्यासार्धाद्विशोध्य शेषं द्विकाष्ठशरः, शरद्विकाष्ठज्यावर्गयोगमूलं कर्णः\Dn{} सैव द्विकाष्ठ[पूर्ण]ज्या च १७८०\Dn{} अर्धमस्याः काष्ठस्यैकस्य ज्या, ८९०\Dn{}}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (0,0) circle[radius=25];
\draw[line width=0.4pt] (-25,0) -- (25,0);
\draw[line width=0.4pt] (0,-25) -- (0,25);
\draw[line width=0.4pt] (12.5,21.65) -- (-12.5,21.65) -- (-12.5,-21.65) -- (12.5,-21.65) -- cycle;
\draw[line width=0.4pt] (21.65,12.5) -- (-21.65,12.5) -- (-21.65,-12.5) -- (21.65,-12.5) -- cycle;
\draw[line width=0.4pt] (21.65,12.5) -- (-21.65,-12.5);
\draw[line width=0.4pt] (12.5,21.65) -- (-12.5,-21.65);
\draw[line width=0.4pt] (-12.5,21.65) -- (12.5,-21.65);
\draw[line width=0.4pt] (-21.65,12.5) -- (21.65,-12.5);
\draw[line width=0.4pt] (0,25) -- (25,0);
\draw[line width=0.4pt] (0,0) -- (17.68,17.68);
\node[inner sep=0pt] at (0,28) {\FZ{पू}};
\node[inner sep=0pt] at (27.8,0) {\FZ{द}};
\node[inner sep=0pt] at (0,-28) {\FZ{प}};
\node[inner sep=0pt] at (-27.8,0) {\FZ{उ}};
\end{tikzpicture}}{}{75}
\Or{\AtKey{oG11.58-62}}{\hyperlink{eG11.58-62}{\color{Ochre}}}{एषा भुजा, व्यासार्धं कर्णः\Dn{} भुजाकर्णवर्गविशेषस्य मूलमवलम्बकः\Dn{} स च पञ्चानां काष्ठानां ज्या\Dn{} सा च ३३२१, विषमत्वादतो ज्या नोत्पद्यन्ते\Dn{} एवं त्रिभुजात् पञ्च ज्यार्धानि व्याख्यातानि\Dn{}}
\Or{\AtKey{oG11.63-68}}{\hyperlink{eG11.63-68}{\color{Ochre}}}{अन्तःसमचतुरश्रक्षेत्रे व्यासार्धतुल्या बाहवः\Dn{} तस्य कर्णो व्यासार्धयोर्वर्गयोगमूलम्\Dn{} तच्च ४८६२\Dn{} अस्यार्धं त्रयाणां काष्ठानां ज्या\Dn{} सा च २४३१\Dn{} एवमेका ज्या चतुर्भुजान्निष्पन्ना, विषमत्वादुत्पत्तिर्नास्ति\Dn{}}
\Or{\AtKey{oG11.69-70}}{\hyperlink{eG11.69-70}{\color{Ochre}}}{\LeafS{80}विष्कम्भार्धे षड् राश्यर्धकाष्ठज्यार्धानि प्रतिपादितानि\Dn{} तस्मिन्नेव विष्कम्भार्धे राशिचतुर्भागकाष्ठज्या व्याख्यास्यामः\Dn{} तद्यथा— पूर्ववदालिखिते क्षेत्रे व्यासार्धमेवाष्टानां काष्ठानां [पूर्ण]ज्या\Dn{} तदर्धं चतुर्णां काष्ठानां ज्या, सा च १७१९\Dn{} इयं भुजा, व्यासार्धं कर्णः, भुजाकर्णवर्गविशेषमूलं कोटिः\Dn{} सा अष्टानां काष्ठानां ज्या, सा च २९७८\Dn{}}
\Or{\AtKey{oG11.75-78}}{\hyperlink{eG11.75-78}{\color{Ochre}}}{एतां व्यासार्धाद्विशोध्य शेषं चतुःकाष्ठज्याशरः\Dn{} शरचतुष्काष्ठज्यावर्गयोगमूलं कर्णः\Dn{} सा चतुर्णां काष्ठानां [पूर्ण]ज्या, सा च १७८०\Dn{} तद्दलं द्विकाष्ठज्या, [सा] च ८९०\Dn{} एषा भुजा, व्यासार्धं कर्णः, भुजाकर्णवर्गविशेषमूलं कोटिः\Dn{} सा दशानां काष्ठानां ज्या, सा च ३३२१\Dn{}}
\Or{\AtKey{oG11.81-84}}{\hyperlink{eG11.81-84}{\color{Ochre}}}{एतां व्यासार्धाद्विशोध्य शेषं द्विकाष्ठशरः\Dn{} शरद्विकाष्ठज्यावर्गयोगमूलं कर्णः\Dn{} सैव द्विकाष्ठ[पूर्ण]ज्या, सा च ८९८\Dn{} अर्धमस्याः काष्ठस्यैकस्य ज्या, सा च ४४९\Dn{} एषा भुजा, व्यासार्धं कर्णः, भुजाकर्णवर्गविशेषस्य मूलं कोटिः\Dn{} सैकादशानां काष्ठानां ज्या, सा च ३४०९\Dn{} विषमत्वादतो ज्या नोत्पद्यते\Dn{}}
\Or{\AtKey{oG11.88-91}}{\hyperlink{eG11.88-91}{\color{Ochre}}}{अथ द्विकाष्ठज्यां व्यासार्धाद् विशोध्य शेषं दशकाष्ठशरः\Dn{} शरदशकाष्ठज्यावर्गयोगमूलं कर्णः\Dn{} स [एव] काष्ठानां दशानां [पूर्ण]ज्या, सा च ४१८६\Dn{} अर्धमस्याः पञ्चानां काष्ठानां ज्या, सा च २०९३\Dn{} एषा भुजा, व्यासार्धं कर्णः, भुजाकर्णवर्गविशेषस्य मूलं कोटिः\Dn{} सा सप्तानां काष्ठानां ज्या, सा च २७२८\Dn{} विषमत्वादतो ज्या नोत्पद्यते\Dn{} एवं त्रिभुजान्नव ज्यार्धानि\Dn{}}
\Or{\AtKey{oG11.96-98}}{\hyperlink{eG11.96-98}{\color{Ochre}}}{पूर्ववदुक्तसमचतुरश्रक्षेत्रस्य व्यासार्धबाहुकस्य व्यासार्धयोर्वर्गयोगमूलं कर्णः\Dn{} स च द्वादशानां काष्ठानां [पूर्ण]ज्या, सा च ४८६२\Dn{} अर्धमस्याः षण्णां काष्ठानां ज्या, सा च २४३१\Dn{} एतां व्यासार्धाद्विशोध्य शेषं षट्काष्ठशरः, शरषट्काष्ठज्यावर्गयोगमूलं कर्णः\Dn{} स एव षण्णां काष्ठानां [पूर्ण]ज्या, सा च २६३०\Dn{} अर्धमस्यास्त्रयाणां काष्ठानां ज्या, सा च १३१५\Dn{}}
\Or{\AtKey{oG11.102-107}}{\hyperlink{eG11.102-107}{\color{Ochre}}}{\LeafS{81}एषा भुजा, व्यासार्धं कर्णः, भुजाकर्णवर्गविशेषस्य मूलं कोटिः\Dn{} सा नवानां काष्ठानां ज्या\Dn{} सा च ३१७७\Dn{} विषमत्वादतो ज्या नोत्पद्यते\Dn{} एवं चतुर्भुजात्तिस्रो ज्याः\Dn{} विष्कम्भार्धे द्वादश\Dn{}}
\Or{\AtKey{oG11.108-109}}{\hyperlink{eG11.108-109}{\color{Ochre}}}{द्वादश राशिचतुर्भागकाष्ठज्यार्धानि व्याख्यातानि\Dn{} तस्मिन्नेव विष्कम्भार्धे राश्यष्टभागज्या वक्ष्यामः\Dn{} तद्यथा~— पूर्ववदालिखिते क्षेत्रे व्यासार्धमेव षोडशानां काष्ठानां [ पूर्ण ]ज्या\Dn{} तदर्धमष्टानां काष्ठानां ज्या, सा च १७१९\Dn{} एषा भुजा, व्यासार्धं कर्णः, भुजाकर्णवर्गविशेषस्य मूलं कोटिः\Dn{} सा षोडशानां काष्ठानां ज्या, सा च २९७८\Dn{}}
\Or{\AtKey{oG11.114-118}}{\hyperlink{eG11.114-118}{\color{Ochre}}}{एतां व्यासार्धाद्विशोधयेत्\Dn{} शेषमष्टकाष्ठशरः\Dn{} शराष्टकाष्ठज्यावर्गयोगमूलं कर्णः\Dn{} स एव अष्टानां काष्ठानां [पूर्ण]ज्या, सा च १७८०\Dn{} अर्धमस्याः चतुर्णां काष्ठानां ज्या, सा च ८९०\Dn{} एषा भुजा, व्यासार्धं कर्णः, भुजाकर्णवर्गविशेषस्य मूलं कोटिः\Dn{} सैव विंशतेः काष्ठानां ज्या, सा च ३३२१\Dn{} एतां व्यासार्धाद्विशोध्य शेषं चतुःकाष्ठशरः\Dn{} शरचतुष्काष्ठज्यावर्गयोगमूलं कर्णः\Dn{} स एव चतुर्णां काष्ठानां [पूर्ण]ज्या, सा च ८९८\Dn{} अर्धमस्याः काष्ठयोर्ज्या, सा च ४४९\Dn{}}
\Or{\AtKey{oG11.125-126}}{\hyperlink{eG11.125-126}{\color{Ochre}}}{एषा भुजा, व्यासार्धं कर्णः, भुजाकर्णवर्गविशेषस्य मूलं कोटिः\Dn{} सैव द्वाविंशतेः काष्ठानां ज्या, सा च ३४०९\Dn{} एतां व्यासार्धाद्विशोधयेत्\Dn{} शेषं द्विकाष्ठशरः\Dn{} शरद्विकाष्ठज्यावर्गयोगमूलं कर्णः\Dn{} स एव काष्ठयोः [पूर्ण]ज्या, सा च ४५०\Dn{} अर्धमस्याः काष्ठस्य ज्या, सा च २२५\Dn{} एषा भुजा, व्यासार्धं कर्णः, भुजाकर्णवर्गविशेषस्य मूलं कोटिः\Dn{} सैव त्रयोविंशतेः काष्ठानां ज्या, सा च ३४३१\Dn{} विषमत्वादतो ज्या नोत्पद्यते\Dn{}}
\Or{\AtKey{oG11.135-139}}{\hyperlink{eG11.135-139}{\color{Ochre}}}{अथ चतुर्णां काष्ठानां ज्यां व्यासार्धाद्विशोधयेत्\Dn{} शेषं विंशतेः काष्ठानां शरः\Dn{} शरविंशतिकाष्ठज्यावर्गयोगमूलं कर्णः\Dn{} स विंशतेः काष्ठानां [पूर्ण]ज्या, सा च ४१८६\Dn{} अर्धमस्या दशानां काष्ठानां ज्या, सा च २०९३\Dn{} एषा भुजा, व्यासार्धं कर्णः, भुजाकर्णवर्गविशेषस्य मूलं कोटिः, सैव चतुर्दशानां काष्ठानां ज्या, सा च २७२८\Dn{}}
\Or{\AtKey{oG11.141-145}}{\hyperlink{eG11.141-145}{\color{Ochre}}}{एतां व्यासार्धाद्विशोधयेत्\Dn{} शेषं दशकाष्ठानां शरः\Dn{} शरदशकाष्ठज्यावर्गयोगमूलं कर्णः\Dn{} स एव दशानां काष्ठानां [पूर्ण]ज्या, सा च २२१०\Dn{} \LeafS{82}अर्धमस्याः पञ्चानां काष्ठानां ज्या, सा च ११०५\Dn{} एषा भुजा, व्यासार्धं कर्णः, भुजाकर्णवर्गविशेषमूलं कोटिः\Dn{} सैव एकोनविंशतेः काष्ठानां ज्या, सा च ३२५६\Dn{} विषमत्वादतो ज्या नोत्पद्यते\Dn{}}
\Or{\AtKey{oG11.149-154}}{\hyperlink{eG11.149-154}{\color{Ochre}}}{अथ द्विकाष्ठज्यां व्यासार्धाद्विशोधयेत्\Dn{} शेषं द्वाविंशतेः काष्ठानां शरः\Dn{} शरद्वाविंशतिकाष्ठज्यावर्गयोगमूलं कर्णः\Dn{} स एव द्वाविंशतेः काष्ठानां [पूर्ण]ज्या\Dn{} सा च ४५३४\Dn{} अर्धमस्या एकादशानां काष्ठानां ज्या, सा च २२६७\Dn{} एषा भुजा, व्यासार्धं कर्णः, भुजाकर्णवर्गविशेषस्य मूलं कोटिः\Dn{} सैव त्रयोदशानां काष्ठानां ज्या, सा च २५८५\Dn{} विषमत्वादतो ज्या नोत्पद्यते\Dn{}}
\Or{\AtKey{oG11.158-162}}{\hyperlink{eG11.158-162}{\color{Ochre}}}{अथ दशानां काष्ठानां ज्यां व्यासार्धाद्विशोधयेत्\Dn{} शेषं चतुर्दशानां काष्ठानां शरः\Dn{} शरचतुर्दशकाष्ठज्यावर्गयोगमूलं कर्णः\Dn{} स एव चतुर्दशानां काष्ठानां [पूर्ण]ज्या, सा च ३०४०\Dn{} अर्धमस्याः सप्तानां काष्ठानां ज्या, सा च १५२०\Dn{} एषा भुजा, व्यासार्धं कर्णः, भुजाकर्णवर्गविशेषमूलं कोटिः\Dn{} सैव सप्तदशानां काष्ठानां ज्या, सा च ३०८४\Dn{} विषमत्वादतो ज्या नोत्पद्यते\Dn{}}
\Or{\AtKey{oG11.166-167}}{\hyperlink{eG11.166-167}{\color{Ochre}}}{एवं त्रिभुजाद्राश्यष्टभागकाष्ठज्या व्याख्याताः\Dn{} अथ चतुर्भुजाद् व्याख्यास्यामः\Dn{} अन्तःसमचतुरश्रक्षेत्रस्य व्यासार्धतुल्या बाहवः\Dn{} तयोर्वर्गयोगमूलं कर्णः\Dn{} स एव चतुर्विंशतेः काष्ठानां [पूर्ण]ज्या, सा च ४८६२\Dn{} अर्धमस्या द्वादशानां काष्ठानां ज्या, सा च २४३१\Dn{} एतां व्यासार्धाद्विशोधयेत्\Dn{} शेषं द्वादशानां काष्ठानां शरः\Dn{} शरद्वादशकाष्ठज्यावर्गयोगमूलं कर्णः\Dn{} स एव द्वादशानां काष्ठानां [पूर्ण]ज्या, सा च २६३०\Dn{} अर्धमस्याः षण्णां काष्ठानां ज्या, सा च १३१५\Dn{}}
\Or{\AtKey{oG11.177-178}}{\hyperlink{eG11.177-178}{\color{Ochre}}}{एषा भुजा, व्यासार्धं कर्णः, भुजाकर्णवर्गविशेषस्य मूलं कोटिः\Dn{} सा अष्टादशानां काष्ठानां ज्या, सा च ३१७७\Dn{} एतां व्यासार्धाद्विशोधयेत्\Dn{} शेषं षण्णां काष्ठानां शरः\Dn{} शरषट्काष्ठज्यावर्गयोगमूलं कर्णः\Dn{} स एव षण्णां काष्ठानां [पूर्ण]ज्या, सा च १३४२\Dn{} अर्धमस्यास्त्रयाणां काष्ठानां ज्या, सा च ६७१\Dn{} एषा भुजा, व्यासार्धं कर्णः, भुजाकर्णवर्गविशेषस्य मूलं कोटिः, सैव एकविंशतेः काष्ठानां ज्या, सा च ३३७२\Dn{} \LeafS{83}विषमत्वादतो ज्या नोत्पद्यते\Dn{}}
\Or{\AtKey{oG11.186-190}}{\hyperlink{eG11.186-190}{\color{Ochre}}}{अथ षण्णां काष्ठानां ज्यां व्यासार्धाद्विशोधयेत्\Dn{} शेषमष्टादशकाष्ठानां शरः\Dn{} शराष्टादशकाष्ठज्यावर्गयोगमूलं कर्णः\Dn{} स एवाष्टादशानां काष्ठानां [पूर्ण]ज्या, सा च ३८२०\Dn{} अर्धमस्या नवानां काष्ठानां ज्या, सा च १९१०\Dn{} एषा भुजा, व्यासार्धं कर्णः, भुजाकर्णवर्गविशेषमूलं कोटिः\Dn{} सैव पञ्चदशानां काष्ठानां ज्या, सा च २८५९\Dn{} विषमत्वादतो ज्या नोत्पद्यते\Dn{}}
\Or{\AtKey{oG11.194-195}}{\hyperlink{eG11.194-195}{\color{Ochre}}}{एवं राश्यष्टभागकाष्ठज्याश्चतुर्विंशतिः\Dn{} अनेनैव विधानेन विष्कम्भार्धे यथेष्टानि ज्यार्धानि निष्पादयितव्यानि इति\DDn\,११\DDn{}}
\OrVerse{o-s24}{श्लोकः १२}{खण्डज्याः}
\Or{\AtKey{oG12.1}}{\hyperlink{eG12.1}{\color{Ochre}}}{ज्याविभागप्रदर्शनार्थमाह—}
\VerseAs{\AtKey{oG12.2}}{प्रथमाच्चापज्यार्धाद् यैरूनं खण्डितं द्वितीयार्धम्\Dn{}\\\relax तत्प्रथमज्यार्धांशैस्तैस्तैरूनानि शेषाणि\DDn\,१२\DDn{}}
\Or{\AtKey{oG12.3-5}}{\hyperlink{eG12.3-5}{\color{Ochre}}}{प्रथमाद् आद्यात् चापज्यार्धात्\Dn{} यैरूनं यावद्भिरंशैरूनमप्राप्तसदृशम्\Dn{} किम् तत् ? खण्डितं द्वितीयार्धं, खण्डितं पूर्वार्याभिहितछेद्यकविधिना छिन्नं द्वितीयचापज्यार्धम्\Dn{}}
\Or{\AtKey{oG12.6-7}}{\hyperlink{eG12.6-7}{\color{Ochre}}}{तत्प्रथमज्यार्धांशैः\Dn{} तद् इति यावद्भिः प्रथमचापज्यार्धाद् द्वितीयचापज्यार्धमूनं तावन्तस्तैः परिगृह्यन्ते, ज्याया अर्धं ज्यार्धं, प्रथमं च तज्ज्यार्धं च प्रथमज्यार्धम् ; अथवा प्रथमा चासौ ज्या च प्रथमज्या, प्रथमज्या चासावर्धं च प्रथमज्यार्धं ; प्रथमज्यार्धस्यांशः प्रथमज्यार्धांशः, प्रथमज्यार्धांशश्च प्रथमज्यार्धेन भागं हृत्वा लब्धा यथा पञ्चांशः षडंशः, ते च प्रथमज्यार्धांशाश्च तत्प्रथमज्यार्धांशास्तैस्तत्प्रथमज्यार्धांशैः\Dn{}}
\Or{\AtKey{oG12.8-10}}{\hyperlink{eG12.8-10}{\color{Ochre}}}{\LeafS{84}तैस्तैरंशैरिति वीप्साग्रहणं चार्थवद् भवति\Dn{} ऊनानि शेषाणि\Dn{} ऊनानि रहितानि, शेषाणि तृतीयादिज्यार्धानि भवन्ति\Dn{}}
\Or{\AtKey{oG12.11-13}}{\hyperlink{eG12.11-13}{\color{Ochre}}}{तद्यथा— प्रथमं चापज्यार्धमिदं छेद्यकेन निष्पन्नम् २२५\Dn{} द्वितीयं चापज्यार्धच्छेदम् २२४\Dn{} एतत्प्रथमचापज्यार्धादेकेनोनम्\Dn{} द्वितीयचापज्यार्धांशं प्रथमचापज्यार्धं चैकत्र ४४९\Dn{} अस्य प्रथमचापज्यार्धेन भागे [हृते] लब्धमर्धाधिकेन द्वे रूपे\Dn{} ताभ्यां पूर्वेण च [एकेनोनं] प्रथमचापज्यार्धं [तृतीयज्यार्धं] भवति\Dn{} तच्च २२२\Dn{}}
\Or{\AtKey{oG12.18-21}}{\hyperlink{eG12.18-21}{\color{Ochre}}}{त्रयाणां संयोगः ६७१\Dn{} अस्य प्रथमचापज्यार्धेन भागलब्धमर्धाधिकेन त्रीणि रूपाणि\Dn{} तैः पूर्वलब्धैश्च त्रिभिरूनं प्रथमचापज्यार्धं चतुर्थज्यार्धं भवति\Dn{} तच्च २१९\Dn{} चतुर्णां ज्यार्धानां संयोगः ८९०\Dn{} अस्य प्रथमज्यार्धेन भागलब्धं चत्वारि रूपाणि अर्धाधिकेन\Dn{} तैः पूर्वैश्च षड्भिरूनं प्रथमं चापज्यार्धं पञ्चमज्यार्धं भवति\Dn{} तच्च २१५\Dn{} एतैः शेषाणि व्याख्यातानीति\Dn{}}
\Or{\AtKey{oG12.27-28}}{\hyperlink{eG12.27-28}{\color{Ochre}}}{इदं च व्याख्यानमाचार्यप्रभाकरेण व्याख्यातम्\Dn{} तच्चायुक्तमनर्थकमप्रत्याख्याय व्याख्यानं कर्तुम्\Dn{}}
\Or{\AtKey{oG12.29}}{\hyperlink{eG12.29}{\color{Ochre}}}{कथमनर्थकम् ? अत्र गणितशास्त्रे लघूपायप्रदर्शनार्थमुपायान्तरप्रदर्शनार्थं वा सूत्रान्तरमारभ्यते\Dn{} अत्रान्यतरगन्धोऽपि नास्ति\Dn{} कथम् ? पूर्वार्याभिहितछेद्यकविधिना निर्ज्ञाताभ्यां प्रथमद्वितीयचापज्यार्धाभ्यामिदं कर्म क्रियते\Dn{} तस्मिन् द्विसूत्रायतत्वात् कर्मणो लाघवं नास्ति\Dn{} उपायान्तरता च [न] पूर्वसूत्राश्रयत्वात\Dn{}}
\Or{\AtKey{oG12.34}}{\hyperlink{eG12.34}{\color{Ochre}}}{\LeafS{85}एतस्मात् नार्थोऽनेन सूत्रेण\Dn{}}
\Or{\AtKey{oG12.35-38}}{\hyperlink{eG12.35-38}{\color{Ochre}}}{कथं पुनरिमा ज्याः पृथक् पृथक् विज्ञायन्ते ? अतिबालिशवाक्यमेतत्\Dn{} तज्ज्योत्पत्तेः\Dn{} काष्ठद्विकाष्ठत्रिकाष्ठादिज्यार्धानि प्रतिपादितानि\Dn{} तेषामन्योन्यविशेषेण पृथक् पृथक् ज्या भवन्तीति अगणितज्ञोऽपि च जानाति, किं पुनः सांवत्सरः\Dn{} तथा च मन्दबुद्धिप्रतिपत्त्यर्थं प्रस्तीर्यते\Dn{} तद्यथा—}
\Or{\AtKey{oG12.41}}{\hyperlink{eG12.41}{\color{Ochre}}}{२२५, ४४९, ६७१, ८९०, ११०५, १३१५, १५२०, १७१९, १९१०, २०९३, २२६७, २४३१, २५८५, २७२८, २८५९, २९७८, ३०८४, ३१७७, ३२५६, ३३२१, ३३७२, ३४०९, ३४३१, ३४३८\Dn{}}
\Or{\AtKey{oG12.42}}{\hyperlink{eG12.42}{\color{Ochre}}}{अनन्तरानन्तररहिताः क्रमेण पृथक् पृथक् ज्याः—}
\Or{\AtKey{oG12.43}}{\hyperlink{eG12.43}{\color{Ochre}}}{२२५, २२४, २२२, २१९, २१५, २१०, २०५, १९९, १९१, १८३, १७४, १६४, १५४, १४३, १३१, ११९, १०६, ९३, ७९, ६५, ५१, ३७, २२, ७\Dn{}}
\Or{\AtKey{oG12.44}}{\hyperlink{eG12.44}{\color{Ochre}}}{एता एवोत्क्रमेणान्त्यादारभ्योत्क्रमज्याः\DDn\,१२\DDn{}}
\OrVerse{o-s25}{श्लोकः १३}{वृत्तत्रिभुजचतुर्भुजसाधनम्}
\Or{\AtKey{oG13.1}}{\hyperlink{eG13.1}{\color{Ochre}}}{वृत्तादिसिद्धिं दिङ्मात्रप्रदर्शनार्थमाह—}
\VerseAs{\AtKey{oG13.2}}{वृत्तं भ्रमेण साध्यं त्रिभुजं च चतुर्भुजं च कर्णाभ्याम्\Dn{}\\\relax साध्या जलेन समभूरध ऊर्ध्वं लम्बकेनैव\DDn\,१३\DDn{}}
\Or{\AtKey{oG13.3-5}}{\hyperlink{eG13.3-5}{\color{Ochre}}}{वृत्तं क्षेत्रं भ्रमेण साध्यते\Dn{} भ्रमशब्देन कर्कटकः परिगृह्यते\Dn{} तेन कर्कटकेन समवृत्तं क्षेत्रं परिलेखप्रमाणेन परिमीयते\Dn{} त्रिभुजं च चतुर्भुजं च कर्णाभ्याम्\Dn{} त्रिभुजं क्षेत्रं चतुर्भुजं च क्षेत्रं कर्णाभ्यां प्रसाध्यते\Dn{} त्रिभुजं तावत् समायामवनौ सूत्रं प्रसार्य रेखां कुर्यात्\Dn{} सा च—}
\FigWith{\SAset}{\AtKey{oG13.11-12}}{\hyperlink{eG13.11-12}{\color{Ochre}}}{अत्रोभयाग्रव्यवस्थितेन कर्कटकेन मत्स्यमुत्पादयेत्\Dn{} एतद्वक्त्रपुच्छनिष्क्रान्तापरसूत्रमवलम्बकः\Dn{}}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.8pt] (0,0) -- (32,0);

\end{tikzpicture}}{}{18}
\FigWith{\SAset}{\AtKey{oG13.14-17}}{\hyperlink{eG13.14-17}{\color{Ochre}}}{\LeafS{86}अस्याग्रे सूत्रस्यैकमग्रं निधाय द्वितीयाग्रं भूम्यग्रे निश्चलं निधाय रेखां कुर्यात्\Dn{} द्वितीयाग्रेऽपि तथैव\Dn{} एवं ते कर्णसूत्रे\Dn{} ताभ्यां कर्णसूत्राभ्यां प्रसाधितं त्रिभुजम्—}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (-0.93,-13.47) arc[start angle=-68.25,end angle=68.25,radius=14.5];
\draw[line width=0.5pt] (0.93,13.47) arc[start angle=111.75,end angle=248.25,radius=14.5];
\draw[line width=0.5pt] (-17,0) -- (17,0);
\draw[line width=0.5pt] (0,-14.56) -- (0,14.56);

\end{tikzpicture}}{}{45}
\FigWith{\SAset}{\AtKey{oG13.19-20}}{\hyperlink{eG13.19-20}{\color{Ochre}}}{चतुर्भुजे इष्टचतुर्भुज[कर्ण]तुल्यं सूत्रं तिर्यक् प्रसारयेत्\Dn{} तच्च सूत्रम्—}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (-0.93,-13.47) arc[start angle=-68.25,end angle=68.25,radius=14.5];
\draw[line width=0.5pt] (0.93,13.47) arc[start angle=111.75,end angle=248.25,radius=14.5];
\draw[line width=0.5pt] (-17,0) -- (17,0);
\draw[line width=0.5pt] (0,-14.56) -- (0,14.56);
\draw[line width=0.7pt] (-17,0) -- (0,13.06) -- (17,0);

\end{tikzpicture}}{}{45}
\FigWith{\SAset}{\AtKey{oG13.22-23}}{\hyperlink{eG13.22-23}{\color{Ochre}}}{द्वितीयं चैतन्मध्यजनितस्वस्तिकं तिर्यगेव प्रसार्यते\Dn{} तथा च कर्णसूत्रे\Dn{}}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.8pt] (0,17) -- (20,0);

\end{tikzpicture}}{}{33}
\FigWith{\SAset}{\AtKey{oG13.25}}{\hyperlink{eG13.25}{\color{Ochre}}}{एतयोः पार्श्वानि पूरितानि, चतुरश्रक्षेत्रं निष्पन्नम्\Dn{}}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.8pt] (0,15) -- (22,0);
\draw[line width=0.8pt] (0,0) -- (22,15);

\end{tikzpicture}}{}{31}
\FigWith{\SAset}{\AtKey{oG13.27-28}}{\hyperlink{eG13.27-28}{\color{Ochre}}}{\LeafS{87}साध्या जलेन समभूः\Dn{} समभूः जलेन साध्यते\Dn{} तद्यथा~—चक्षुःसूत्रसमीकृतायामवनौ त्रिकाष्ठोपरि निर्वाते जलकुम्भं निधाय अधः सुषिरं कुर्यात्, यथा तदुदकमेकरूपया धारया स्रवति\Dn{} तत्प्रस्रुतमम्भः समन्तात् परिवर्तुलं यत्र प्रयाति सा भूः समा, यत्र तदम्भो वृत्तं भङ्क्त्वा प्रतिष्ठते तन्निम्नं, यत्र नावगाहते तदुन्नतमिति\Dn{}}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (0,0) -- (24,0) -- (24,16) -- (0,16) -- cycle;
\draw[line width=0.5pt] (0,0) -- (24,16);
\draw[line width=0.5pt] (0,16) -- (24,0);

\end{tikzpicture}}{}{32}
\Or{\AtKey{oG13.31-34}}{\hyperlink{eG13.31-34}{\color{Ochre}}}{अध ऊर्ध्वं लम्बकेनैव\Dn{} अध उपलक्षितस्य य ऊर्ध्वप्रदेशः सोऽवलम्बकेनैव साध्यते\Dn{} ऊर्ध्वप्रदेशस्य वा योऽधःप्रदेशः असावप्यवलम्बकेनैव\Dn{} अवलम्बकश्च गुरुद्रव्यैकाग्रासक्तं सूत्रमिति\DDn\,१३\DDn{}}
\OrVerse{o-s26}{श्लोकः १४}{स्ववृत्तविष्कम्भार्धम्}
\Or{\AtKey{oG14.1}}{\hyperlink{eG14.1}{\color{Ochre}}}{स्ववृत्तविष्कम्भार्धानयनार्थमाह—}
\VerseAs{\AtKey{oG14.2}}{शङ्कोः प्रमाणवर्गं छायावर्गेण संयुतं कृत्वा\Dn{}\\\relax यत्तस्य वर्गमूलं विष्कम्भार्धं स्ववृत्तस्य\DDn\,१४\DDn{}}
\Or{\AtKey{oG14.3-5}}{\hyperlink{eG14.3-5}{\color{Ochre}}}{अत्र शङ्कोराकारप्रमाणयोर्विप्रवदन्ते सांवत्सराः\Dn{} केचित् तावदाहुः— द्वादशाङ्गुलशङ्कुर्मूलत्रिभागे चतुरश्रो, मध्यत्रिभागे त्र्यश्रिः, उपरित्रिभागे शूलाकार इति\Dn{} सूक्ष्मत्वाद्विग्रहस्य सूक्ष्मयैकया कोट्या छायाग्रस्य सुलक्ष्यत्वाच्छेषैश्च दुःसम्पादत्वादिति तच्च न\Dn{} शूलाग्रस्यावलम्बकस्य विन्यासाभावात् ऋजुतैव दुःसम्पाद्या\Dn{} तदभावात्सर्वगुणाभावः\Dn{} गोपुच्छाकृतिवृत्तोदरस्तु भ्रष्टावलम्बकत्वेनैव प्रत्याख्याता\Dn{}}
\Or{\AtKey{oG14.9}}{\hyperlink{eG14.9}{\color{Ochre}}}{अपर आहुः~— चतुरश्रश्चतुर्दिशमवलम्बकसाधनसम्भवात्कोटिद्वयेन छायाग्रहणादभीष्टकोट्यां दिग्ग्रहणसिद्धिरिति\Dn{} एतदपि युज्यते, किन्तु तादृशस्य सम्प्रति शिल्पिनस्समचतुरश्रक्षेत्रसम्पादिनो दुर्लभत्वाद्यद्यपि स्वभ्यस्तविद्यः कश्चित् कदाचित् सम्भवेत् , तथापि प्रतिक्षणं सूर्यस्याभिमुखस्थापनात् पुनः पुनः शङ्कोर्मुखचालनं कर्तव्यम्\Dn{} \LeafS{88}तथा चातिसूक्ष्मदृशस्तावताभीष्टच्छायातिक्रान्ता स्यादिति दोषः, एतस्मात्परित्याज्योऽयमपि शङ्कुः\Dn{} अनेनैव सर्वत्र शङ्कवः प्रयुक्ताः\Dn{}}
\Or{\AtKey{oG14.13-15}}{\hyperlink{eG14.13-15}{\color{Ochre}}}{आर्यभटीयाः स्वमतमभिनिनिष्ठापयिषवो व्यावर्णयन्ति\Dn{} तद्यथा— प्रशस्तदारुमयो ह्यसुषिरो राजिग्रन्थिव्रणवर्जितो भ्रमसिद्धो मूलमध्याग्रान्तरालतुल्यवृत्तो नाल्पव्यासो नाल्पायामश्च प्रशस्तः\Dn{} त्रिभिश्चतुर्भिर्वा अवलम्बकैरस्य ऋजुस्थितिः साधयितव्या\Dn{}}
\Or{\AtKey{oG14.16-18}}{\hyperlink{eG14.16-18}{\color{Ochre}}}{शङ्कोर्मध्यसूत्रस्यासिद्धत्वादवलम्बकस्थितिरपि दुःसम्पाद्येत्यतः शङ्कुमध्यसूत्रसाधनं प्रदर्श्यते\Dn{} तद्यथा—शङ्कुमुच्चे प्रदेशे निश्चलं निधाय अवलम्बकेन शङ्कुमूलमस्तकयोर्मध्ये विज्ञाय तदग्रसक्तं सूत्रं प्रसार्योभयपार्श्वे च लेखे कुर्याद्\Dn{} एतदुभयपार्श्वमध्यलेखे, ततः पुनरपि कर्कटकेन लोहेन मूलाग्रमध्यसूत्राभ्यां मत्स्यमुत्पाद्य शेषमध्यलेखासाधनम्\Dn{}}
\Or{\AtKey{oG14.19-20}}{\hyperlink{eG14.19-20}{\color{Ochre}}}{ननु चात्रापि दोषोऽस्त्येव, सर्वदिक्षु तन्मस्तकस्य छायाग्रस्य विपुलवृत्तत्वाच्छायामध्यं दुर्लक्ष्यम्\Dn{} तेन च विनाऽऽदिग्रहणाभाव इति\Dn{} नैष दोषः\Dn{} शङ्कोरुपरि केन्द्रे विष्कम्भार्धाधिकान्या समवृत्ता शलाका मध्यप्रसाधिनी लोही दार्वी वा क्रियते\Dn{} तदाऽऽदिग्रहणमध्यपरिज्ञानं च भविष्यतीति\Dn{}}
\Or{\AtKey{oG14.24-26}}{\hyperlink{eG14.24-26}{\color{Ochre}}}{अथवा प्राज्ञस्यावलम्बकसूत्रेण पूर्वविन्यस्तेनैव किञ्चिदुत्क्षिप्तेन मध्यपरिज्ञानम्\Dn{} अथाङ्गुलविभागात्तीक्ष्णेन शस्त्रेण मनाक् शकलितं कृतम्\Dn{} अन्यथा हि प्रमाणग्रहणमनर्थकं स्यात्\Dn{} तस्माद्यथेष्टप्रमाणः शङ्कुर्द्वादशाङ्गुल इति सुप्रसिद्धमङ्गीकृत्योच्यते\Dn{} उद्देशकेष्वेतत्प्रतिपादयिष्यामः\Dn{} यावद्यावदयं पृथुः गुरुश्च भवति तावत्तावद् वायुना नैव चाल्यते, यावद्यावच्च दीर्घो भवति तावत्तावच्चाङ्गुलावयवाः सूक्ष्माः सुपरिज्ञाता भवन्ति\Dn{} तस्मात् पृथुगुरुदीर्घेष्वादरः कार्य इत्यभिहितः शङ्कोराकारः\Dn{}}
\Or{\AtKey{oG14.31-35}}{\hyperlink{eG14.31-35}{\color{Ochre}}}{इदानीं प्रमाणमुपदेक्ष्यामः\Dn{} केचिदाहुः—अर्धहस्तो द्वादशधा विभक्तशरीर इति\Dn{} नैष नियमः\Dn{} किन्त्वभीष्टसङ्ख्याप्रविभक्तशरीरः अभीष्टसङ्ख्याप्रविभक्त इत्यर्थः\Dn{} \LeafS{89}यत्र प्रमाणग्रहणं कृतम्, तत्रापि समाङ्गुलविभागे केन्द्रविभागे च कौशलमभ्यसनीयम्\Dn{}}
\Or{\AtKey{oG14.36-37}}{\hyperlink{eG14.36-37}{\color{Ochre}}}{शङ्कोः प्रमाणवर्गं, शङ्कोरित्थं प्रपञ्चितप्रमाणस्य प्रमाणग्रहणमनियतप्रमाणप्रतिपादनार्थमित्युक्तम्\Dn{} यदि शङ्कोर्नियतमेव प्रमाणं स्यात्तदा शङ्कोर्वर्गमितीयताप्युच्यमाने तन्नियतप्रमाण एव प्रतिपत्तिः\Dn{} प्रमाणस्य वर्गः प्रमाणवर्गः, तम् प्रमाणवर्गम्\Dn{} छायावर्गेण, छायाया वर्गः छायावर्गः, तेन छायावर्गेण\Dn{} संयुतं कृत्वा, एकीकृत्येत्यर्थः\Dn{}}
\Or{\AtKey{oG14.41-42}}{\hyperlink{eG14.41-42}{\color{Ochre}}}{यत्तस्य वर्गमूलं, तस्य संयुक्तस्य राशेर्वर्गमूलं यत्, तत् स्ववृत्तविष्कम्भार्धं भवति\Dn{} किं तद्वृत्तं यस्येदं विष्कम्भार्धमित्युच्यते ? तन्मूलतुल्येन कर्कटकेनालिखितस्य वृत्तस्य तद्विष्कम्भार्धम्\Dn{}}
\Or{\AtKey{oG14.43}}{\hyperlink{eG14.43}{\color{Ochre}}}{यद्येवं सर्व एव संख्याविशेषः स्ववृत्तविष्कम्भार्धं भवति\Dn{}}
\Or{\AtKey{oG14.44-46}}{\hyperlink{eG14.44-46}{\color{Ochre}}}{नैष दोषः\Dn{} यदि सर्वसङ्ख्याविशेषः स्ववृत्तविष्कम्भार्धं भवत्येव, किं नश्छिन्नम् ? अत्र पुनः शङ्कुप्रमाणच्छायावर्गयोगमूलं स्वविष्कम्भार्धं विशिष्टमेव परिगृह्यते, तेनान्यस्य स्ववृत्तविष्कम्भार्धस्य ग्रहणम् नैवात्र प्रसज्यते\Dn{} प्रसक्ते च दोषपरिहारो वा विधीयते\Dn{} अत्र च स्ववृत्तविष्कम्भार्धग्रहणं त्रैराशिकप्रसिद्ध्यर्थम्— यद्यस्य स्ववृत्तविष्कम्भार्धस्य एते शङ्कुच्छाये तदा गोलविष्कम्भार्धस्य के इति शङ्कुच्छाये लभ्येते\Dn{} तावेव विषुवति अवलम्बकाक्षज्ये इत्युच्येते\Dn{}}
\LabS{\AtKey{oG14.49}}{उद्देशकः—}
\VerseQs{\AtKey{oG14.50}}{पञ्चनवार्धचतुर्था छाया दृष्टा क्षितौ समायां तु\Dn{}\\\relax विषुवन्मध्ये सूर्ये शङ्कोर्द्वादशविभक्तस्य\DDn\,१\DDn{}}
\Or{\AtKey{oG14.51}}{\hyperlink{eG14.51}{\color{Ochre}}}{न्यासः— शङ्कुः १२, छाया ५; शङ्कुः १२, छाया ९; शङ्कुः १२, छाया \Stk{३\\१\\२}}
\Or{\AtKey{oG14.52-55}}{\hyperlink{eG14.52-55}{\color{Ochre}}}{करणम्—शङ्कुच्छाययोर्वर्गौ १४४, २५, एकत्र १६९\Dn{} अस्य मूलं स्ववृत्तविष्कम्भार्धम्\Dn{} तच्चेदं १३\Dn{} एतस्य क्षेत्रस्य न्यासः—}
\FigWith{\SAset}{\AtKey{oG14.57-58}}{\hyperlink{eG14.57-58}{\color{Ochre}}}{\LeafS{90}स्ववृत्तविष्कम्भार्धं नाम छायाग्रादारभ्य शङ्कुमस्तकप्रापि सूत्रम्\Dn{} तत्सूत्रानुसारेण भूमौ दृष्टिं निधाय शङ्कुमस्तकासक्तं विवस्वन्तं पश्यति\Dn{} अक्षज्याऽऽनयने त्रैराशिकस्थापना—१३\Dn{} ५\Dn{} ३४३८\Dn{} लब्धमक्षज्या १३२२\Dn{} एषा भुजा, व्यासार्धं कर्णः, भुजाकर्णवर्गविशेषमूलमवलम्बकः ३१७४\Dn{} त्रैराशिकेनापि १३\Dn{} १२\Dn{} ३४३८\Dn{} लब्धमवलम्बकः ३१७४\Dn{}}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (0,0) -- (0,25.2) -- (10.5,0) -- cycle;
\node[inner sep=0pt] at (-3.25,12.6) {\FZ{१२}};
\node[inner sep=0pt] at (8.21,13.83) {\FZ{१३}};
\node[inner sep=0pt] at (5.25,-2.8) {\FZ{५}};
\end{tikzpicture}}{}{46}
\Or{\AtKey{oG14.68-69}}{\hyperlink{eG14.68-69}{\color{Ochre}}}{अपरेऽप्यत्र क्षेत्रविशेषाः\Dn{} त्रैराशिके वाचो युक्तिः—यद्यस्य स्ववृत्तविष्कम्भार्धस्य छायातुल्या भुजा शङ्कुतुल्योऽवलम्बकस्तदाऽस्य गोलव्यासार्धस्य कौ भुजावलम्बाविति\Dn{}}
\Or{\AtKey{oG14.70-73}}{\hyperlink{eG14.70-73}{\color{Ochre}}}{छायया घटिकानयने, मध्याह्ने छायया च सूर्यानयने स्ववृत्तविष्कम्भार्धस्यायमेव विधिः\Dn{} किन्तु छायया घटिकानयने शङ्कुना कार्यमिति शङ्कुरेवानीयते\Dn{} सममण्डलच्छायया सूर्यानयने स एव\Dn{} मध्याह्नच्छायया सूर्यानयने नतज्यया प्रयोजनमिति छायैवानीयते\Dn{}}
\Or{\AtKey{oG14.74-76}}{\hyperlink{eG14.74-76}{\color{Ochre}}}{शेषयोरपि स्ववृत्तविष्कम्भार्धे १५\Dn{} \Stk{१२\\१\\२}\Dn{} त्रैराशिकेनैवाक्षज्यावलम्बकौ २०६३, २७५०; ९६३, ३३००\Dn{}}
\LabS{\AtKey{oG14.77}}{उद्देशकः—}
\VerseQs{\AtKey{oG14.78}}{पञ्चदशाङ्गुलशङ्कोः पादेन युता षडङ्गुला छाया\Dn{}\\\relax विषुवद्दिनमध्याह्ने वाच्याऽक्षज्याऽवलम्बकौ चात्र\DDn\,२\DDn{}}
\Or{\AtKey{oG14.79-81}}{\hyperlink{eG14.79-81}{\color{Ochre}}}{न्यासः— शङ्कुः १५, छाया \Stk{६\\१\\४}\Dn{} आगतं स्ववृत्तविष्कम्भार्धम् \Stk{१६\\१\\४}\Dn{} अनेन स्ववृत्तविष्कम्भार्धेनागतावक्षज्यावलम्बकौ १३२२, ३१७४\Dn{}}
\LabS{\AtKey{oG14.82}}{उद्देशकः—}
\VerseQs{\AtKey{oG14.83}}{त्रिंशत्प्रमाणशङ्कोः षोडश दृष्टा यदाऽङ्गुलच्छाया\Dn{}\\\relax मध्यात्कियद्गतोऽर्को विततमयूखस्ततो वाच्यः\DDn\,३\DDn{}}
\Or{\AtKey{oG14.84-86}}{\hyperlink{eG14.84-86}{\color{Ochre}}}{न्यासः— शङ्कुः ३०, छाया १६\Dn{} आगतं स्ववृत्तविष्कम्भार्धं ३४\Dn{} लब्धं तदक्षज्या १६१८\DDn\,१४\DDn{}}
\OrVerse{o-s27}{श्लोकः १५}{प्रदीपच्छाया}
\Or{\AtKey{oG15.1}}{\hyperlink{eG15.1}{\color{Ochre}}}{प्रदीपच्छायाकर्माह—}
\VerseAs{\AtKey{oG15.2}}{शङ्कुगुणं शङ्कुभुजाविवरं शङ्कुभुजयोर्विशेषहृतम्\Dn{}\\\relax यल्लब्धं सा छाया ज्ञेया शङ्कोः स्वमूलाद्धि\DDn\,१५\DDn{}}
\Or{\AtKey{oG15.3-5}}{\hyperlink{eG15.3-5}{\color{Ochre}}}{\LeafS{91}शङ्कुर्गुणो यस्य तत् शङ्कुगुणम्\Dn{} किं तदित्याह~— शङ्कुभुजाविवरम्\Dn{} भुजाशब्देन प्रदीपोच्छ्राय उच्यते, प्रदीपोच्छ्रायस्य शङ्कोश्च यदन्तरालं तत् शङ्कुभुजाविवरं, तच्छङ्कुगुणम्\Dn{} शङ्कुभुजयोर्विशेषहृतं शङ्कोः प्रदीपोच्छ्रायस्य यो विशेषः स शङ्कुभुजयोर्विशेषः, तेन हृतं भक्तम्\Dn{} यल्लब्धं सा छाया शङ्कोस्तस्यैव स्वमूलात् तस्यैव शङ्कोर्मूलात् सा छाया लभ्यते\Dn{}}
\LabS{\AtKey{oG15.8}}{उद्देशक;—}
\VerseQs{\AtKey{oG15.9}}{यष्टिप्रदीपमूलाद् द्वासप्तत्युच्छ्रितादशीत्यां च\Dn{}\\\relax त्रिंशत्काद्विंशत्यां स्थितस्य शङ्कोर्वद च्छाये\DDn\,१\DDn{}}
\LabS{\AtKey{oG15.10}}{न्यासः—}
\FigWith{\SAset}{\AtKey{oG15.12}}{\hyperlink{eG15.12}{\color{Ochre}}}{शङ्कुभुजाविवरं ८०, एतच्छङ्कुगुणं ९६० ; भुजा ७२, शङ्कुः १२, एतयोर्विशेषः ६०, अनेन हृतं शङ्कुगुणं शङ्कुभुजाविवरं, लब्धा छाया १६\Dn{}}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (0,0) -- (0,39.6) -- (52.8,0) -- cycle;
\draw[line width=0.5pt] (44,0) -- (44,6.6);
\draw[->,line width=0.4pt,dash pattern=on 1.6pt off 1.4pt] (19.4,-3.6) -- (0,-3.6);
\draw[->,line width=0.4pt,dash pattern=on 1.6pt off 1.4pt] (24.6,-3.6) -- (44,-3.6);
\node[inner sep=0pt] at (41.4,3.3) {\FZ{१२}};
\node[inner sep=0pt] at (-3.25,19.8) {\FZ{७२}};
\node[inner sep=0pt] at (22,-3.6) {\FZ{८०}};
\end{tikzpicture}}{}{61}
\Or{\AtKey{oG15.13}}{\hyperlink{eG15.13}{\color{Ochre}}}{द्वितीयोद्देशकन्यासः—}
\FigWith{\SAset}{\AtKey{oG15.15-17}}{\hyperlink{eG15.15-17}{\color{Ochre}}}{\LeafS{92}पूर्वकरणेनैव लब्धा छाया \Stk{१३\\१\\३}\Dn{} एतत्कर्म त्रैराशिकम्\Dn{} कथम् ? शङ्कुतोऽधिकाया उपरिभुजाया यदि शङ्कुभुजान्तरालप्रमाणं छाया लभ्यते तदा शङ्कुना केति छाया लभ्यते\Dn{}}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (0,0) -- (0,33) -- (36.67,0) -- cycle;
\draw[line width=0.5pt] (22,0) -- (22,13.2);
\draw[->,line width=0.4pt,dash pattern=on 1.6pt off 1.4pt] (8.4,-3.6) -- (0,-3.6);
\draw[->,line width=0.4pt,dash pattern=on 1.6pt off 1.4pt] (13.6,-3.6) -- (22,-3.6);
\node[inner sep=0pt] at (19.4,6.6) {\FZ{१२}};
\node[inner sep=0pt] at (-3.25,16.5) {\FZ{३०}};
\node[inner sep=0pt] at (11,-3.6) {\FZ{२०}};
\end{tikzpicture}}{}{54}
\Or{\AtKey{oG15.18}}{\hyperlink{eG15.18}{\color{Ochre}}}{विपरीतकर्मणा उद्देशकः—}
\VerseQs{\AtKey{oG15.19}}{छाया षोडश दृष्टा द्वासप्तत्युच्छ्रितस्य दीपस्य\Dn{}\\\relax मूलं कियता शङ्कोर्द्वादशकस्य त्वया वाच्यम्\DDn\,२\DDn{}}
\LabS{\AtKey{oG15.20}}{न्यासः—}
\FigWith{\SAset}{\AtKey{oG15.22-23}}{\hyperlink{eG15.22-23}{\color{Ochre}}}{करणम्— शङ्कुभुजान्तरेणानेन ६० छाया लब्धा, तेन ‘भागहरास्ते भवन्ति गुणकाराः’ इति छाया १६ गुणिता जाता ९६० ; एतदेव ‘शङ्कुगुणं शङ्कुभुजाविवरम्’ अत्रापि शङ्कुर्गुणकार आसीदिति ‘गुणकारा भागहरा’ इति शङ्कुना १२ हृतं शङ्कुभुजाविवरं लब्धम्\Dn{} तच्च ८०\Dn{}}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (0,0) -- (0,39.6) -- (52.8,0) -- cycle;
\draw[line width=0.5pt] (44,0) -- (44,6.6);
\node[inner sep=0pt] at (41.4,3.3) {\FZ{१२}};
\node[inner sep=0pt] at (-3.25,19.8) {\FZ{७२}};
\node[inner sep=0pt] at (48.4,-2.8) {\FZ{१६}};
\end{tikzpicture}}{}{60}
\LabS{\AtKey{oG15.24}}{उद्देशकः—}
\VerseQs{\AtKey{oG15.25}}{यष्टिप्रदीपमूलात् पञ्चाशद्विवरसंस्थितः शङ्कुः\Dn{}\\\relax तस्य च्छाया पङ्क्तिर्वाच्यस्तस्मिन्कियान् दीपः\DDn\,३\DDn{}}
\LabS{\AtKey{oG15.26}}{\LeafS{93}न्यासः—}
\FigWith{\SAset}{\AtKey{oG15.28-29}}{\hyperlink{eG15.28-29}{\color{Ochre}}}{करणम्— ‘शङ्कुगुणा कोटी सा छायाभक्ता भुजा भवति’ इति वक्ष्यमाणकरणेन शङ्कुभुजाविवरयुक्तच्छाया कोटिर्भवतीति\Dn{} शङ्कुभुजाविवरं ५०, छाया १०, एकत्र ६०, एतच्छङ्कुगुणं ७२०, छायाभक्तं भुजाप्रमाणम् ७२\DDn\,१५\DDn{}}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (0,0) -- (0,44.64) -- (37.2,0) -- cycle;
\draw[line width=0.5pt] (31,0) -- (31,7.44);
\draw[->,line width=0.4pt,dash pattern=on 1.6pt off 1.4pt] (12.9,-3.6) -- (0,-3.6);
\draw[->,line width=0.4pt,dash pattern=on 1.6pt off 1.4pt] (18.1,-3.6) -- (31,-3.6);
\node[inner sep=0pt] at (28.4,3.72) {\FZ{१२}};
\node[inner sep=0pt] at (15.5,-3.6) {\FZ{५०}};
\node[inner sep=0pt] at (34.1,-3.6) {\FZ{१०}};
\end{tikzpicture}}{}{66}
\OrVerse{o-s28}{श्लोकः १६}{छायाद्वयम्}
\Or{\AtKey{oG16.1}}{\hyperlink{eG16.1}{\color{Ochre}}}{अनिर्ज्ञातदीपोच्छ्रायावसानयोः शङ्कुच्छायाद्वयेनानयनमाह—}
\VerseAs{\AtKey{oG16.2}}{छायागुणितं छायाग्रविवरमूनेन भाजितं कोटी\Dn{}\\\relax शङ्कुगुणा कोटी सा छायाभक्ता भुजा भवति\DDn\,१६\DDn{}}
\Or{\AtKey{oG16.3-4}}{\hyperlink{eG16.3-4}{\color{Ochre}}}{छायागुणितं छायया गुणितम्\Dn{} किं छायागुणितम् ? छायाग्रविवरं, छायाग्रयोर्विवरं छायाग्रविवरं, छायाग्रान्तरालभूमिरित्यर्थः\Dn{} तद्यथा~— अनिर्ज्ञातोच्छ्राययष्टिप्रदीपात्कियदप्यपसृत्य शङ्कुः स्थापितः\Dn{} तस्य छाया ज्ञायत एव\Dn{} तच्छायाग्रात्परिगणितेऽन्तरे द्वितीयशङ्कुः, तच्छायाग्रात्पूर्वशङ्कुच्छायाग्रमित्यन्तरं छायाग्रविवरम्\Dn{}}
\Or{\AtKey{oG16.8-11}}{\hyperlink{eG16.8-11}{\color{Ochre}}}{तदिष्टया प्रथमच्छायया द्वितीयच्छायया वा गुणितम्\Dn{} ऊनेन भाजितम् , ऊनं छाययोर्विशेषः, तेन ऊनेन भाजितम्\Dn{} कोटी अवसानभूमिः\Dn{} तद्यदि प्रथमच्छायया गुणितं तदा प्रथमच्छायाग्रयष्टिप्रदीपान्तरालं भवति, द्वितीयया छायया यदि तदग्रयष्टिप्रदीपान्तरालम्\Dn{}}
\Or{\AtKey{oG16.12-14}}{\hyperlink{eG16.12-14}{\color{Ochre}}}{शङ्कुगुणा कोटी, शङ्कुर्गुणो यस्याः सेयं शङ्कुगुणा कोटी\Dn{} छायाभक्ता भुजा भवति, भुजा यष्टिप्रदीपोच्छ्रायः\Dn{} छायाद्वयमपि तत्कोटिभ्यां प्रसाध्यते\Dn{}}
\LabS{\AtKey{oG16.15}}{\LeafS{94}उद्देशकः—}
\VerseQs{\AtKey{oG16.16}}{शङ्कोस्समयोर्दृष्टे क्रमशो दशषोडशाङ्गुले छाये\Dn{}\\\relax अग्रान्तरं च दृष्टं त्रिंशत् कोटीभुजे वाच्ये\DDn\,१\DDn{}}
\LabS{\AtKey{oG16.17}}{न्यासः—}
\FigWith{\SAset}{\AtKey{oG16.19-20}}{\hyperlink{eG16.19-20}{\color{Ochre}}}{करणम्— छायाग्रविवरं ३०, एतत्प्रथमच्छायागुणितं ३०० ; छाययोर्विशेषः ६, अनेन लब्धं कोटी ५०; इयमेव कोटी शङ्कुगुणा जाता ६००, छायाभक्ता भुजा ६०\Dn{} द्वितीयच्छायातोऽपि कोटी ८०, भुजा सैव ६०\Dn{}}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (0,0) -- (0,48) -- (64,0) -- cycle;
\draw[line width=0.5pt] (0,48) -- (40,0);
\draw[line width=0.5pt] (32,0) -- (32,9.6);
\draw[line width=0.5pt] (51.2,0) -- (51.2,9.6);
\draw[->,line width=0.4pt,dash pattern=on 1.6pt off 1.4pt] (49.4,-3.8) -- (40,-3.8);
\draw[->,line width=0.4pt,dash pattern=on 1.6pt off 1.4pt] (54.6,-3.8) -- (64,-3.8);
\node[inner sep=0pt] at (52,-3.8) {\FZ{३०}};
\node[inner sep=0pt] at (29.5,4.8) {\FZ{१२}};
\node[inner sep=0pt] at (48.7,4.8) {\FZ{१२}};
\node[inner sep=0pt] at (35.4,2.2) {\FZ{१०}};
\node[inner sep=0pt] at (56.8,2.2) {\FZ{१६}};
\end{tikzpicture}}{}{69}
\LabS{\AtKey{oG16.21}}{उद्देशकः—}
\VerseQs{\AtKey{oG16.22}}{पञ्च सप्त क्रमाच्छाये नरयोस्तुल्ययोः स्मृते\Dn{}\\\relax अष्टावग्रान्तरं दृष्टं भुजकोटी तदोच्यताम्\DDn\,२\DDn{}}
\LabS{\AtKey{oG16.23}}{न्यासः—}
\FigWith{\SAset}{\AtKey{oG16.25-26}}{\hyperlink{eG16.25-26}{\color{Ochre}}}{\LeafS{95}पूर्ववल्लब्धा कोटी २०, भुजा ४८\Dn{} द्वितीयच्छायातोऽपि कोटी २८, भुजा सैव ४८\Dn{}}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (0,0) -- (0,64.8) -- (37.8,0) -- cycle;
\draw[line width=0.5pt] (0,64.8) -- (27,0);
\draw[line width=0.5pt] (20.25,0) -- (20.25,16.2);
\draw[line width=0.5pt] (28.35,0) -- (28.35,16.2);
\draw[->,line width=0.4pt,dash pattern=on 1.6pt off 1.4pt] (30.3,-3.8) -- (27,-3.8);
\draw[->,line width=0.4pt,dash pattern=on 1.6pt off 1.4pt] (34.5,-3.8) -- (37.8,-3.8);
\node[inner sep=0pt] at (32.4,-3.8) {\FZ{८}};
\node[inner sep=0pt] at (17.75,9.45) {\FZ{१२}};
\node[inner sep=0pt] at (25.92,8.37) {\FZ{१२}};
\node[inner sep=0pt] at (22.82,1.9) {\FZ{५}};
\node[inner sep=0pt] at (31.86,1.9) {\FZ{७}};
\end{tikzpicture}}{}{86}
\Or{\AtKey{oG16.27-28}}{\hyperlink{eG16.27-28}{\color{Ochre}}}{विषुवदहनि गगनतल[मध्य]वर्तिनि सवितरि समदक्षिणोत्तरदेशच्छायाग्रान्तरालयोजनैः छायाविशेषेण शङ्कुना [च] केचित् विवस्वदवनितलान्तरालयोजनान्यानयन्ति, तदयुक्तम्\Dn{} अत्र प्रदीपच्छायाद्वयकर्मालापावतारोऽपि नोपपद्यते\Dn{}}
\Or{\AtKey{oG16.29-30}}{\hyperlink{eG16.29-30}{\color{Ochre}}}{कुतः ? यस्मादाह ‘भूरविविवरं विभजेद्’ इति\Dn{} भूः शङ्कुः, रवियोजनकर्णः शङ्कुभुजाविवरं, सकलजगदेकप्रदीपो भगवान् भास्करः स्वयमेव प्रदीपोच्छ्राय इत्यतो विवस्वदवनितलान्तरालयोजनानयनं न घटते, ‘भूरविविवरमि’ति सिद्धानामेव योजनानामुपदेशात्\Dn{}}
\Or{\AtKey{oG16.31}}{\hyperlink{eG16.31}{\color{Ochre}}}{अथ सवितैव प्रदीपोच्छ्राय इति सवितृविष्कम्भप्रमाणमानीयत इति चेत् , तच्च न\Dn{}}
\Or{\AtKey{oG16.32}}{\hyperlink{eG16.32}{\color{Ochre}}}{यस्मात् स्वकक्ष्याकर्णभूविवरयोजनो गगनतलमध्यासीनो लोकान् द्योतयँल्लक्ष्यते, तस्मात्प्रदीपोच्छ्रायः स्वयं सविता [न] भवितुमर्हति\Dn{}}
\Or{\AtKey{oG16.33-34}}{\hyperlink{eG16.33-34}{\color{Ochre}}}{अथ विवस्वान् प्रदीपोच्छ्रायः, सवितृधरित्रीमध्यान्तरालयोजनान्यशेषावनितलमण्डलव्यासप्रमाणस्य शङ्कोर्विवरं, तथा च द्वितीयस्य तावच्छङ्कोरवस्थानाभावाच्च न युज्यते\Dn{} तस्मात्सुष्ठूक्तं ‘प्रदीपच्छाया[द्वय]कर्मालापावतारोऽपि नोपपद्यत’ इति\Dn{}}
\Or{\AtKey{oG16.35-36}}{\hyperlink{eG16.35-36}{\color{Ochre}}}{इयं च धरित्री गोलाकारा पठ्यते\Dn{} तेन तत्पृष्ठवर्तिनामस्माकं वक्रत्वात्परिधेः शङ्कुच्छाया भुजकोटिकर्मपरिकल्पनाऽत्र [न] प्रवर्तते, यतः सलिलसमीकृते प्रदेशे शङ्कुच्छायया भुजाकोटिकर्णक्षेत्रसंस्थानं, न चैतावत्या भुवः शक्यते समीकरणं कर्तुम्\Dn{} अथाभ्युपगम्येदमुदाह्रियते~— विषुवत्युज्जयिन्यां दिनार्धवर्तिन्युष्णदीधितौ छाया पञ्चाङ्गुला\Dn{} तयाऽक्षो लब्धो भागा द्वाविंशतिर्लिप्तास्सप्तत्रिंशत्\Dn{} अनेनाक्षेण लङ्कोज्जयिन्यन्तरालयोजनानि लब्धानि सप्ताम्बरयमसङ्ख्यानि २०७\Dn{}}
\Or{\AtKey{oG16.40-42}}{\hyperlink{eG16.40-42}{\color{Ochre}}}{तत उज्जयिन्या उत्तरेण विषुवत्येव मध्याह्नच्छाया स्थानेश्वरे सप्ताङ्गुला\Dn{} तया चाक्षो लब्धो भागास्त्रिंशत् सपादाः\Dn{} अनेनाक्षेण लङ्कास्थानेश्वरान्तरालयोजनानि लब्धानि शराद्रियमसङ्ख्यानि २७५\Dn{}}
\Or{\AtKey{oG16.43-45}}{\hyperlink{eG16.43-45}{\color{Ochre}}}{अत्रैतेषां योजनानां विशेषोऽष्टषष्टिः शङ्कुद्वयविवरं, छाययोरन्तरेण द्वाभ्यां युक्ताऽष्टषष्टिः, छायाग्रविवरं सप्ततिः\Dn{} अत्र गणितकर्म “छायागुणितं छायाग्रविवरम्” इत्यादिकर्मणा कोटियोजनानि लभ्यन्ते\Dn{} तैश्च द्वितीयच्छायया नीयमानैर्लङ्कास्थानेश्वरान्तरालयोजनैरेव भवितव्यम् , यस्मात्तस्मिन् काले विवस्वदधोवस्थितो देशो लङ्का\Dn{}}
\Or{\AtKey{oG16.46-47}}{\hyperlink{eG16.46-47}{\color{Ochre}}}{\LeafS{96}यदि विवस्वान् भुजा यदि वा विवस्वतो य उच्छ्रायः, तस्मात् कोटेर्लङ्कास्थानेश्वरान्तरालयोजनसङ्ख्यानत्वाद् गणितकर्माप्यत्र न क्रामति\Dn{} अत्र च यया कोट्या भुजा साध्यते सा च तावन्न सिद्धा, तयाऽसिद्धया सिद्धभुजा साध्यते इत्येतदयुक्तम्\Dn{} अन्यच्च यच्छाया द्वादशाङ्गुलस्य शङ्कोः प्रत्यक्षमस्माभिरुपलब्धा तयाऽऽङ्गुलप्रमाणया योजनैः कर्म क्रियत इत्येतच्च नोपपद्यते\Dn{}}
\Or{\AtKey{oG16.49-50}}{\hyperlink{eG16.49-50}{\color{Ochre}}}{अथ द्वादशयोजनप्रमाणस्य शङ्कोः पञ्चयोजना सप्तयोजना च छायेत्येतदपि तावतः शङ्कोर्लम्बकेन ऋजुस्थितिरशक्या ज्ञातुं, न चोत्क्षेपणस्थापने\Dn{} छाया च समायामवनौ साध्यते तावत्सु योजनेषु निम्नोन्नतसरिदित्यादिविषमता तेन तदवगतिर्न शक्यते\Dn{} तस्माद्यथागमसिद्धावेव सहस्रमरीचेरुच्छ्रायविष्कम्भौ\Dn{} ततो नात्रेयं गणितप्रक्रियाप्रकारवागुरा प्रसारणीयेति\DDn\,१६\DDn{}}
\OrVerse{o-s29}{श्लोकः १७}{कर्णवर्गः शरसंवर्गश्च}
\Or{\AtKey{oG17.1}}{\hyperlink{eG17.1}{\color{Ochre}}}{कर्णानयनार्थमाह—}
\VerseAs{\AtKey{oG17.2}}{यश्चैव भुजावर्गः कोटीवर्गश्च कर्णवर्गः सः\Dn{}}
\Or{\AtKey{oG17.3}}{\hyperlink{eG17.3}{\color{Ochre}}}{यश्च भुजावर्गः यश्च कोटिवर्गः एतौ वर्गौ एकत्र कर्णवर्गो भवति\Dn{}}
\LabS{\AtKey{oG17.4}}{उद्देशकः—}
\VerseQs{\AtKey{oG17.5}}{त्रिचतुष्कभुजाकोट्योः षडष्टसङ्ख्यानयोस्तयोश्चापि\Dn{}\\\relax द्वादशकनवकयोश्च क्रमेण कर्णा विनिर्देश्याः\DDn\,१\DDn{}}
\LabS{\AtKey{oG17.6}}{\LeafS{97}न्यासः—}
\FigWith{\SAset}{\AtKey{oG17.10-12}}{\hyperlink{eG17.10-12}{\color{Ochre}}}{करणम्—एते भुजाकोटी ३,४; एतयोर्वर्गौ ९,१६; एकत्र कर्णवर्गः २५, अस्य मूलं कर्णः ५\Dn{} एवमध्यर्धाश्रिक्षेत्रे आयतचतुरश्रक्षेत्रे वा कर्णो योज्यः\Dn{} एवं परिशिष्टक्षेत्रयोः कर्णौ लब्धौ १०, १५\DDn{}}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (0,0) -- (0,8.1) -- (10.8,0) -- cycle;
\draw[line width=0.5pt] (19.8,0) -- (19.8,16.2) -- (41.4,0) -- cycle;
\draw[line width=0.5pt] (50.4,0) -- (50.4,32.4) -- (74.7,0) -- cycle;
\node[inner sep=0pt] at (-2.5,4.05) {\FZ{३}};
\node[inner sep=0pt] at (5.4,-2.8) {\FZ{४}};
\node[inner sep=0pt] at (17.3,8.1) {\FZ{६}};
\node[inner sep=0pt] at (30.6,-2.8) {\FZ{८}};
\node[inner sep=0pt] at (47.9,16.2) {\FZ{१२}};
\node[inner sep=0pt] at (62.55,-2.8) {\FZ{९}};
\end{tikzpicture}}{}{53}
\Or{\AtKey{oG17.13}}{\hyperlink{eG17.13}{\color{Ochre}}}{वृत्तक्षेत्रावगाहज्यानयनायार्यापश्चार्धमाह—}
\VerseAs{\AtKey{oG17.14}}{वृत्ते शरसंवर्गोऽर्धज्यावर्गः स खलु धनुषोः\DDn\,१७\DDn{}}
\Or{\AtKey{oG17.15-16}}{\hyperlink{eG17.15-16}{\color{Ochre}}}{वृत्ते क्षेत्रे, शरयोः संवर्गः शरसंवर्गः, सः अर्धज्यावर्गो भवति\Dn{} स खलु धनुषोः, तयोरेव धनुषोरर्धज्यावर्गो भवति\Dn{}}
\LabS{\AtKey{oG17.17}}{उद्देशकः—}
\VerseQs{\AtKey{oG17.18}}{क्षेत्रे दशविष्कम्भे द्विकाष्टसङ्ख्यौ शरौ मया दृष्टौ\Dn{}\\\relax तत्रैव नवैकमितावर्धज्ये तु क्रमाद् वाच्ये\DDn\,१\DDn{}}
\LabS{\AtKey{oG17.19}}{न्यासः~—}
\FigWith{\SAset}{\AtKey{oG17.22-25}}{\hyperlink{eG17.22-25}{\color{Ochre}}}{\LeafS{98}करणम्~— एतौ द्वौ शरौ २, ८\Dn{} एतयोः संवर्गोऽर्धज्यावर्गः १६\Dn{} अस्य मूलम् ४, इयमर्धज्या\Dn{} द्वितीयोद्देशकेऽपि लब्धाऽर्धज्या ३\Dn{}}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (16,0) circle[radius=16];
\draw[line width=0.5pt] (16,-16) -- (16,16);
\draw[line width=0.5pt] (3.2,9.6) -- (28.8,9.6);
\draw[line width=0.5pt] (57,0) circle[radius=16];
\draw[line width=0.5pt] (57,-16) -- (57,16);
\draw[line width=0.5pt] (47.4,12.8) -- (66.6,12.8);
\node[inner sep=0pt] at (18.1,12.8) {\FZ{२}};
\node[inner sep=0pt] at (18.1,-3.2) {\FZ{८}};
\node[inner sep=0pt] at (13.2,0) {\FZ{१०}};
\node[inner sep=0pt] at (59.1,14.4) {\FZ{१}};
\node[inner sep=0pt] at (59.1,-1.6) {\FZ{९}};
\node[inner sep=0pt] at (54.2,0) {\FZ{१०}};
\end{tikzpicture}}{}{48}
\Or{\AtKey{oG17.26-28}}{\hyperlink{eG17.26-28}{\color{Ochre}}}{अत्रैव श्येनमूषिकोद्देशान् व्यावर्णयन्ति\Dn{} तद्यथा—अर्धज्या भुजा, अर्धज्यामण्डलकेन्द्रान्तरालं कोटिः, तद्वर्गयोगमूलं कर्णो मण्डलव्यासार्धम्\Dn{} तत्तु प्रदर्श्यते—}
\LabS{\AtKey{oG17.29}}{न्यासः—}
\FigWith{\SAset}{\AtKey{oG17.31-32}}{\hyperlink{eG17.31-32}{\color{Ochre}}}{इयमर्धज्या श्येनस्थानोच्छ्रायः, अर्धज्यापरिध्यन्तरालं मूषिकप्रचारभूमिः, विष्कम्भार्धं कर्णः श्येनमार्गः\Dn{} मण्डलकेन्द्रं मूषिकवधप्रदेशः\Dn{} तत्र श्येनस्थानोच्छ्रायोऽर्धज्या इति तद्वर्गो, मूषिकप्रचारभूमिः शर इति तेन विभज्यते, लब्धं द्वितीयः शरः\Dn{} तेन ‘अन्तरयुक्तं हीनं’ इत्येतं कृत्वा लब्धं मूषिकावासप्राप्यभूमिः श्येन[गति]कर्णप्रमाणं च\Dn{}}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (0,0) circle[radius=17];
\draw[line width=0.4pt] (-17,0) -- (17,0);
\draw[line width=0.9pt] (-11.5,0) -- (17,0);
\draw[line width=0.9pt] (-11.5,-12.52) -- (-11.5,12.52);
\draw[line width=0.9pt] (0,0) -- (-11.5,12.52);

\end{tikzpicture}}{}{50}
\Or{\AtKey{oG17.35-37}}{\hyperlink{eG17.35-37}{\color{Ochre}}}{य एव द्वितीयो महाशरः स एव वंशभङ्गपदे अर्धत्र्यश्रिक्षेत्राकारेण व्यवस्थितः\Dn{} तच्च प्रदर्शितम्\Dn{} एवं गणितं बीजमात्रमुपदिष्टम्\Dn{}}
\LabS{\AtKey{oG17.38}}{[उद्देशकः]—}
\Or{\AtKey{oG17.39-42}}{\hyperlink{eG17.39-42}{\color{Ochre}}}{द्वादशहस्तोच्छ्रितस्य प्राकारस्योपरि श्येनो व्यवस्थितः\Dn{} तेन प्राकारमूलाच्चतुर्विंशतिहस्तनिष्क्रान्तो मूषिको [दृष्टः; तेन] मूषिकेन च श्येनः\Dn{} \LeafS{99}तत्र मूषिकस्तद्भयात् प्राकारावस्थितमात्मीयालयं द्रुततरं प्रस्थितोऽन्तरे श्येनेन कर्णगतिना व्यापादितः\Dn{} तत्रेच्छामो ज्ञातुं [कि]यदन्तरमाखुना प्राप्तं, कियद्वा श्येनेनायातमिति\DDn\,२\DDn{}}
\LabS{\AtKey{oG17.43}}{न्यासः—}
\FigWith{\SAset}{\AtKey{oG17.45-46}}{\hyperlink{eG17.45-46}{\color{Ochre}}}{करणम्— श्येनोच्छ्रायवर्गः १४४, एतदनेन मूषिकप्रचारभूमिप्रमाणेन २४ विभज्य लब्धम् ६, अनेनान्तरेण मूषिकप्रचारभूमिर्युक्ता ३०, अपचिता १८\Dn{} एतयोरर्धं श्येनगतिर्मूषिकावासान्तरालं च यथाक्रमेण १५, ९.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.6pt] (0,22.8) -- (0,0) -- (45.6,0);
\draw[line width=0.6pt] (0,22.8) -- (17.1,0);
\draw[->,line width=0.4pt,dash pattern=on 1.6pt off 1.4pt] (20.2,-3.6) -- (0,-3.6);
\draw[->,line width=0.4pt,dash pattern=on 1.6pt off 1.4pt] (25.4,-3.6) -- (45.6,-3.6);
\node[inner sep=0pt] at (-2.8,11.4) {\FZ{१२}};
\node[inner sep=0pt] at (22.8,-3.6) {\FZ{२४}};
\end{tikzpicture}}{}{44}
\LabS{\AtKey{oG17.47}}{उद्देशकः—}
\VerseQs{\AtKey{oG17.48}}{अष्टादशकोच्छ्राये श्येनः स्तम्भे स्थितो ह्याखुः\Dn{}\\\relax आवासान्निष्क्रान्तस्त्वेकाशीत्या भयाच्छ्येनात्\DDn{}}\RunOn 
\VerseQs{\AtKey{oG17.49}}{गच्छन्नालयदृष्टिः क्रूरेण निपातितस्ततो मार्गे\Dn{}\\\relax कियता प्राप्नोति बिलं श्येनगतिर्वा तदा वाच्यम्\DDn\,३\DDn{}}
\LabS{\AtKey{oG17.50}}{न्यासः—}
\FigWith{\SAset}{\AtKey{oG17.52}}{\hyperlink{eG17.52}{\color{Ochre}}}{लब्धमाखोरागतभूमिः \Stk{८\\१\\२}, श्येनगतिः \Stk{४२\\१\\२} .}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.6pt] (0,12.96) -- (0,0) -- (58.32,0);
\draw[line width=0.6pt] (0,12.96) -- (27.72,0);
\draw[->,line width=0.4pt,dash pattern=on 1.6pt off 1.4pt] (26.56,-3.6) -- (0,-3.6);
\draw[->,line width=0.4pt,dash pattern=on 1.6pt off 1.4pt] (31.76,-3.6) -- (58.32,-3.6);
\node[inner sep=0pt] at (-2.8,6.48) {\FZ{१८}};
\node[inner sep=0pt] at (29.16,-3.6) {\FZ{८१}};
\end{tikzpicture}}{}{34}
\Or{\AtKey{oG17.53}}{\hyperlink{eG17.53}{\color{Ochre}}}{अनेनैव प्रकारेण वंशभङ्गोद्देशकः—}
\VerseQs{\AtKey{oG17.54}}{अष्टादशकोच्छ्रायो वंशो वातेन पातितो मूलात्\Dn{}\\\relax षड्गत्वाऽसौ पतितस्त्रिभुजं कृत्वा क्व भग्नः स्यात्\DDn\,४\DDn{}}
\LabS{\AtKey{oG17.55}}{\LeafS{100}न्यासः—}
\FigWith{\SAset}{\AtKey{oG17.57}}{\hyperlink{eG17.57}{\color{Ochre}}}{वंशः १८, मूलाद्योऽपसारः तत्प्रमाणमर्धज्या ६, तस्य वर्गः ३६, वंशप्रमाणेनानेन १८ भक्तो लब्धं २, पूर्ववत् “अन्तरयुक्तं हीनं दलितम्” इति वंशशकले १०, ८.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.6pt] (0,39.6) -- (0,0) -- (13.2,0) -- (0,17.6);
\draw[->,line width=0.4pt,dash pattern=on 1.6pt off 1.4pt] (-4.6,17.4) -- (-4.6,0);
\draw[->,line width=0.4pt,dash pattern=on 1.6pt off 1.4pt] (-4.6,22.2) -- (-4.6,39.6);
\node[inner sep=0pt] at (-4.6,19.8) {\FZ{१८}};
\node[inner sep=0pt] at (6.6,-2.8) {\FZ{६}};
\end{tikzpicture}}{}{60}
\LabS{\AtKey{oG17.58}}{उद्देशकः—}
\VerseQs{\AtKey{oG17.59}}{षोडशहस्तो वंशः पवनेन निपातितः स्वमूलात्तत्\Dn{}\\\relax अष्टौ गत्वा पतितः कस्मिन् भग्नो मरुत्वतो वाच्यः\DDn\,५\DDn{}}
\LabS{\AtKey{oG17.60}}{न्यासः—}
\FigWith{\SAset}{\AtKey{oG17.62}}{\hyperlink{eG17.62}{\color{Ochre}}}{लब्धे वंशशकले १०, ६.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.6pt] (0,35.2) -- (0,0) -- (17.6,0) -- (0,13.2);
\draw[->,line width=0.4pt,dash pattern=on 1.6pt off 1.4pt] (-4.6,15.2) -- (-4.6,0);
\draw[->,line width=0.4pt,dash pattern=on 1.6pt off 1.4pt] (-4.6,20) -- (-4.6,35.2);
\node[inner sep=0pt] at (-4.6,17.6) {\FZ{१६}};
\node[inner sep=0pt] at (8.8,-2.8) {\FZ{८}};
\end{tikzpicture}}{}{56}
\Or{\AtKey{oG17.63-65}}{\hyperlink{eG17.63-65}{\color{Ochre}}}{कमलोद्देशकेषु दृश्यकमलप्रमाणमेकः शरः\Dn{} कमलनिमज्जनभूमिरर्धज्या\Dn{} अत्र पूर्ववदर्धज्यावर्गे शरहृते महाशरो लभ्यते तत्र दृश्यकमलसंक्रमणेन जलप्रमाणं कमलप्रमाणं च\Dn{}}
\LabS{\AtKey{oG17.66}}{\LeafS{101}उद्देशकः—}
\VerseQs{\AtKey{oG17.67}}{कमलं जलात्प्रदृश्यं विकसितमष्टाङ्गुलं निवातेन\Dn{}\\\relax नीतं मज्जति हस्ते शीघ्रं कमलाम्भसी वाच्ये\DDn\,६\DDn{}}
\LabS{\AtKey{oG17.68}}{न्यासः—}
\FigWith{\SAset}{\AtKey{oG17.70}}{\hyperlink{eG17.70}{\color{Ochre}}}{दृश्यकमलस्य [प्रमाणं] ८, निमज्जनभूमिः २४\Dn{}}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\filldraw[line width=0.5pt,fill=black!12] (0,0) circle[radius=21];
\draw[line width=0.35pt] (-21,0) -- (21,0);
\draw[line width=0.35pt] (-12.6,16.8) -- (12.6,16.8);
\draw[line width=0.8pt] (0,0) -- (0,21);
\draw[line width=0.8pt] (0,0) -- (12.6,16.8);
\begin{scope}[shift={(0,19.8)}]\filldraw[fill=white,line width=.35pt] (0,0) .. controls (-1.7,.7) and (-1.4,2) .. (0,2.7) .. controls (1.4,2) and (1.7,.7) .. (0,0);\draw[line width=.3pt] (0,0) .. controls (-2.6,.2) and (-2.4,1.5) .. (-1.7,2) (0,0) .. controls (2.6,.2) and (2.4,1.5) .. (1.7,2);\end{scope}
\begin{scope}[shift={(12.6,16)}]\filldraw[fill=white,line width=.35pt] (0,0) .. controls (-1.7,.7) and (-1.4,2) .. (0,2.7) .. controls (1.4,2) and (1.7,.7) .. (0,0);\draw[line width=.3pt] (0,0) .. controls (-2.6,.2) and (-2.4,1.5) .. (-1.7,2) (0,0) .. controls (2.6,.2) and (2.4,1.5) .. (1.7,2);\end{scope}
\node[inner sep=0pt] at (-2.6,18.9) {\FZ{८}};
\node[inner sep=0pt] at (6.3,14.4) {\FZ{२४}};
\end{tikzpicture}}{}{59}
\Or{\AtKey{oG17.71-73}}{\hyperlink{eG17.71-73}{\color{Ochre}}}{करणम्— अर्धज्यायाश्चतुर्विंशतेर्वर्गः ५७६, तद् दृश्यकमलेनाष्टाभिर्भागलब्धम् ७२\Dn{} एतद् दृश्यकमलयुक्तं ८०, विहीनं च ६४\Dn{} एते दलिते कमलप्रमाणं जलप्रमाणं च ४०, ३२\Dn{}}
\LabS{\AtKey{oG17.74}}{उद्देशकः—}
\VerseQs{\AtKey{oG17.75}}{अङ्गुलषट्कं कमलं मज्जति हस्तद्वयं गतं मूलात्\Dn{}\\\relax इच्छामि तत्र बोद्धुं पङ्कजमम्भःप्रमाणं च\DDn\,७\DDn{}}
\LabS{\AtKey{oG17.76}}{\LeafS{102}न्यासः—}
\FigWith{\SAset}{\AtKey{oG17.78-79}}{\hyperlink{eG17.78-79}{\color{Ochre}}}{दृश्यं ६, निमज्जनभूमिः ४८\Dn{} लब्धं पूर्ववत् पङ्कजप्रमाणम् १९५, अम्भः प्रमाणम् १८९.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\filldraw[line width=0.5pt,fill=black!12] (0,0) circle[radius=21];
\draw[line width=0.35pt] (-21,0) -- (21,0);
\draw[line width=0.35pt] (-12.6,16.8) -- (12.6,16.8);
\draw[line width=0.8pt] (0,0) -- (0,21);
\draw[line width=0.8pt] (0,0) -- (12.6,16.8);
\begin{scope}[shift={(0,19.8)}]\filldraw[fill=white,line width=.35pt] (0,0) .. controls (-1.7,.7) and (-1.4,2) .. (0,2.7) .. controls (1.4,2) and (1.7,.7) .. (0,0);\draw[line width=.3pt] (0,0) .. controls (-2.6,.2) and (-2.4,1.5) .. (-1.7,2) (0,0) .. controls (2.6,.2) and (2.4,1.5) .. (1.7,2);\end{scope}
\begin{scope}[shift={(12.6,16)}]\filldraw[fill=white,line width=.35pt] (0,0) .. controls (-1.7,.7) and (-1.4,2) .. (0,2.7) .. controls (1.4,2) and (1.7,.7) .. (0,0);\draw[line width=.3pt] (0,0) .. controls (-2.6,.2) and (-2.4,1.5) .. (-1.7,2) (0,0) .. controls (2.6,.2) and (2.4,1.5) .. (1.7,2);\end{scope}
\node[inner sep=0pt] at (-2.6,18.9) {\FZ{६}};
\node[inner sep=0pt] at (6.3,14.4) {\FZ{४८}};
\end{tikzpicture}}{}{59}
\Or{\AtKey{oG17.80}}{\hyperlink{eG17.80}{\color{Ochre}}}{मत्स्यबकोद्देशकेष्वप्येवमेवायतचतुरश्रक्षेत्रस्यैको बाहुरर्धज्या, बाहुद्वयं महाशरः, शेषं मूषिकोद्देशकवत् कर्म\Dn{}}
\LabS{\AtKey{oG17.81}}{उद्देशकः~—}
\VerseQs{\AtKey{oG17.82}}{षड्द्वादशिका वापी तस्यां पूर्वोत्तरे स्थितो मत्स्यः\Dn{}\\\relax वायव्ये कोणे स्याद्बकः स्थितस्तद्भयात्तूर्णम्\DDn{}}\RunOn 
\VerseQs{\AtKey{oG17.83}}{भित्वा वापीं मत्स्यः कर्णेन गतो दिशं ततो याम्याम्\Dn{}\\\relax पार्श्वेनागत्य हतो बकेन वाच्यं तयोर्यातम्\DDn\,८\DDn{}}
\LabS{\AtKey{oG17.84}}{न्यासः—}
\FigWith{\SAset}{\AtKey{oG17.86-89}}{\hyperlink{eG17.86-89}{\color{Ochre}}}{\LeafS{103}बकमत्स्यकरणम्— वापीपार्श्वमर्धज्येति तस्य वर्गः ३६, पार्श्वद्वयं महाशर इति जातम् १८\Dn{} अनेन भागलब्धम् २\Dn{} एतेनाष्टादशभिः संक्रमणेन लब्धं मत्स्यबकगतिप्रमाणं वापीपार्श्वशेषश्च १०, ८\Dn{} पार्श्वशेषे पार्श्वपतिते शेषो दक्षिणापरकोणप्राप्तिर्मत्स्यस्य\Dn{}}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.6pt] (0,0) -- (38.4,0) -- (38.4,19.2) -- (0,19.2) -- cycle;
\draw[line width=0.5pt] (38.4,19.2) -- (12.8,0);
\draw[->,line width=0.5pt] (38.4,19.2) -- (24.64,8.88);
\draw[->,line width=0.5pt] (0,19.2) -- (0,9.6);
\draw[->,line width=0.5pt] (0,0) -- (6.72,0);
\node[inner sep=0pt] at (-2.4,9.6) {\FZ{६}};
\node[inner sep=0pt] at (19.2,21.8) {\FZ{१२}};
\node[inner sep=0pt] at (19.2,25.8) {\FZ{उ}};
\node[inner sep=0pt] at (41.8,9.6) {\FZ{पू}};
\node[inner sep=0pt] at (19.2,-3.4) {\FZ{द}};
\end{tikzpicture}}{}{48}
\LabS{\AtKey{oG17.90}}{उद्देशकः—}
\VerseQs{\AtKey{oG17.91}}{द्वादशदशिका वापी ह्याग्नेयस्थो बकोऽथ मत्स्योऽपि\Dn{}\\\relax ऐशान्यामपराशागतो हतोऽसौ कियद् वाच्यम्\DDn\,९\DDn{}}
\LabS{\AtKey{oG17.92}}{न्यासः—}
\FigWith{\SAset}{\AtKey{oG17.94-97}}{\hyperlink{eG17.94-97}{\color{Ochre}}}{पूर्ववल्लब्धं दक्षिणापरकोणाद् बकेन गतम् \Stk{३\\३\\११}\Dn{} पश्चिमबाहोरनुप्रविष्ट मत्स्यगतिः \Stk{८\\८\\११}\Dn{} विलोमबीजकरणेनैतत्सर्वमनुष्ठितम्\Dn{}}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.6pt] (0,0) -- (34.8,0) -- (34.8,29) -- (0,29) -- cycle;
\draw[line width=0.5pt] (0,29) -- (25.31,0);
\draw[->,line width=0.5pt] (0,29) -- (12.65,14.5);
\draw[->,line width=0.5pt] (34.8,29) -- (34.8,14.5);
\draw[->,line width=0.5pt] (34.8,0) -- (29.87,0);
\node[inner sep=0pt] at (17.4,26.4) {\FZ{१२}};
\node[inner sep=0pt] at (31.6,12.18) {\FZ{१०}};
\node[inner sep=0pt] at (17.4,32.2) {\FZ{पू}};
\node[inner sep=0pt] at (38,14.5) {\FZ{द}};
\node[inner sep=0pt] at (17.4,-3.4) {\FZ{प}};
\node[inner sep=0pt] at (-3.2,14.5) {\FZ{उ}};
\end{tikzpicture}}{}{55}
\Or{}{}{प्रत्ययकरणं च सर्वेष्वेव क्षेत्रेषु ‘यश्चैव भुजावर्गः कोटीवर्गश्च कर्णवर्गः सः’ इत्यनेनैवेति\DDn\,१७\DDn{}}
\OrVerse{o-s30}{श्लोकः १८}{ग्राससम्पातशरौ}
\Or{\AtKey{oG18.1}}{\hyperlink{eG18.1}{\color{Ochre}}}{वृत्तावगाहशरानयनायाह—}
\VerseAs{\AtKey{oG18.2}}{ग्रासोने द्वे वृत्ते ग्रासगुणे भाजयेत्पृथक्त्वेन\Dn{}\\\relax ग्रासोनयोगलब्धौ संपातशरौ परस्परतः\DDn\,१८\DDn{}}
\Or{\AtKey{oG18.3-6}}{\hyperlink{eG18.3-6}{\color{Ochre}}}{\LeafS{104}ग्रासेन ऊने ग्रासोने\Dn{} के ? द्वे वृत्ते, ग्राह्यग्राहकमण्डलद्वयम्\Dn{} ग्रासगुणे, ग्रासो गुणो ययोस्ते ग्रासगुणे\Dn{} भाजयेत्पृथक्त्वेन, एकैकम्\Dn{} केन ? ग्रासोनयोगलब्धौ\Dn{} ग्रासोनयोर्योगः ग्रासोनयोगः, तयोरेव वृत्तयोग्रासविवर्जितयोः समासः ; तेन ग्रासोनयोगेन लब्धौ ग्रासोनयोगलब्धौ\Dn{}}
\Or{\AtKey{oG18.9-10}}{\hyperlink{eG18.9-10}{\color{Ochre}}}{सम्पाते शरौ सम्पातशरौ, अवगाहशराविति यावत्\Dn{} परस्परतः, अन्योन्यतः\Dn{} यस्मान् महाविष्कम्भस्याल्पः शरः महत्वान्मण्डलस्य, अल्पव्यासस्य महान् शरः\Dn{} यस्मादल्पस्य मण्डलस्याल्पोऽप्यवयवोऽतिवक्र उपलभ्यते, न तथा महतः\Dn{} तस्मात्तौ संपातशरौ परस्परतो भवतः\Dn{}}
\LabS{\AtKey{oG18.14}}{उद्देशकः—}
\VerseQs{\AtKey{oG18.15}}{अशीतिविष्कम्भतमोमयेन द्वात्रिंशदिन्दोः स्थगिता यदाऽष्टौ\Dn{}\\\relax ज्ञातुं तदिच्छामि शरौ कियन्तौ राहोरथेन्दोः परिपूर्णमूर्त्तेः\DDn\,१\DDn{}}
\LabS{\AtKey{oG18.16}}{न्यासः—}
\FigWith{\SAset}{\AtKey{oG18.18-21}}{\hyperlink{eG18.18-21}{\color{Ochre}}}{\LeafS{105}करणम्~—ग्रासोने द्वे वृत्ते ७२, २४\Dn{} ग्रासगुणे ५७६, १९२\Dn{} ग्रासोनयोगः ९६\Dn{} अनेन लब्धौ शरौ चन्द्रमसः ६, राहोः २, परस्परत इति\DDn\,१८\DDn{}}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (9.92,0) circle[radius=9.92];
\draw[line width=0.5pt] (39.68,0) circle[radius=24.8];
\draw[line width=0.4pt] (0,0) -- (64.48,0);
\node[inner sep=0pt] at (7.44,2.4) {\FZ{३२}};
\node[inner sep=0pt] at (17.36,2.4) {\FZ{८}};
\node[inner sep=0pt] at (39.68,2.4) {\FZ{८०}};
\end{tikzpicture}}{}{66}
\OrVerse{o-s31}{श्लोकः १९}{श्रेढीगणितम्}
\Or{\AtKey{oG19.1}}{\hyperlink{eG19.1}{\color{Ochre}}}{अथेदानीं श्रेढीगणितानयनायाह—}
\VerseAs{\AtKey{oG19.2}}{इष्टं व्येकं दलितं सपूर्वमुत्तरगुणं समुखं मध्यम्\Dn{}\\\relax इष्टगुणितमिष्टधनं त्वथवाऽऽद्यन्तं पदार्धहतम्\DDn\,१९\DDn{}}
\Or{\AtKey{oG19.3-5}}{\hyperlink{eG19.3-5}{\color{Ochre}}}{इष्टम् , ईप्सितम्\Dn{} विगतमेकेन व्येकम्\Dn{} दलितम्, अर्धितम्\Dn{} सपूर्वम्, इष्टात्पदाद्यानि प्रागवस्थितानि [पदानि] तानि पूर्वशब्देनोच्यन्ते, सह पूर्वेण वर्तत इति सपूर्वम्\Dn{} उत्तरो गुणो यस्य तदुत्तरगुणम्\Dn{} समुखं, मुखमादिः, सह मुखेन वर्तत इति समुखम्\Dn{} मध्यधनं भवति\Dn{} इष्टगुणितम् , इष्टेन गुणितमिष्टगुणितम्\Dn{} इष्टधनम् , इष्टस्य गच्छस्य धनं भवति\Dn{}}
\Or{\AtKey{oG19.12-14}}{\hyperlink{eG19.12-14}{\color{Ochre}}}{अत्र बहूनि सूत्राणि मुक्तकव्यवस्थितानि, तेषां यथासंयोगं सम्बन्धः\Dn{} ‘इष्टं व्येकं दलितमुत्तरगुणं समुखम्’ इति मध्यधनानयनार्थं सूत्रम्\Dn{} ‘मध्यमिष्टगुणितमिष्टधनम्’ इति गच्छधनानयनार्थम्\Dn{}}
\Or{\AtKey{oG19.15-18}}{\hyperlink{eG19.15-18}{\color{Ochre}}}{‘इष्टं व्येकं सपूर्वमुत्तरगुणं समुखम्’ इत्यन्त्योपान्त्यादिधनानयनार्थम्\Dn{} ‘इष्टं व्येकं दलितं सपूर्वमुत्तरगुणं समुखमिष्टगुणितमिष्टधनम्’ इत्यवान्तरयथेष्टपदसङ्ख्यानयनार्थम्\Dn{} एवमेतानि पादोनयाऽऽर्यया प्रतिबद्धानि\Dn{} तानि यथाक्रमेणोद्देशकेष्वेव प्रतिपादयिष्यामः\Dn{}}
\LabS{\AtKey{oG19.19}}{उद्देशकः—}
\VerseQs{\AtKey{oG19.20}}{आदिर्द्वितयं दृष्टं श्रेढ्याः प्रवदन्ति चोत्तरं त्रीणि\Dn{}\\\relax गच्छः पञ्च निरुक्तो मध्याशेषे धने ब्रूहि\DDn\,१\DDn{}}
\Or{\AtKey{oG19.21}}{\hyperlink{eG19.21}{\color{Ochre}}}{न्यासः— आदिः २, उत्तरं ३, गच्छः ५\Dn{}}
\Or{\AtKey{oG19.22-23}}{\hyperlink{eG19.22-23}{\color{Ochre}}}{करणम्~— इष्टं गच्छः ५, व्येकं ४, दलितम् २, उत्तरगुणं ६, समुखम् ८, एतन्मध्यधनम्\Dn{} एतदेवेष्टगच्छेन गुणितं सर्वधनं जातम् ४०\Dn{}}
\LabS{\AtKey{oG19.24}}{\LeafS{106}उद्देशकः—}
\VerseQs{\AtKey{oG19.25}}{अष्टावादिर्यस्याः पञ्च प्रवदन्ति चोत्तरं श्रेढ्याः\Dn{}\\\relax गच्छोऽष्टादश दृष्टो मध्याशेषे धने वाच्ये\DDn\,२\DDn{}}
\Or{\AtKey{oG19.26-27}}{\hyperlink{eG19.26-27}{\color{Ochre}}}{न्यासः~— आदिः ८, उत्तरं ५, गच्छः १८\Dn{}}
\Or{}{}{पूर्ववल्लब्धं मध्यधनं \Stk{५०\\१\\२}, सर्वधनम् ९०९\Dn{}}
\Or{\AtKey{oG19.28}}{\hyperlink{eG19.28}{\color{Ochre}}}{अन्त्योपान्त्यादिधनानयने उद्देशकः—}
\VerseQs{\AtKey{oG19.29}}{एकादशोत्तरायाः सप्तादेः पञ्चविंशतिर्गच्छः\Dn{}\\\relax तत्रान्त्योपान्त्यधने वद शीघ्रं विंशतेश्च कियत्\DDn\,३\DDn{}}
\Or{\AtKey{oG19.30}}{\hyperlink{eG19.30}{\color{Ochre}}}{न्यासः— आदिः ७, उत्तरं ११, गच्छः २५\Dn{}}
\Or{\AtKey{oG19.31}}{\hyperlink{eG19.31}{\color{Ochre}}}{करणम्— इष्टं पञ्चविंशतिः २५, पूरणं पदमेकमिति एकं रूपं १, एतदेव व्येकं शून्यम् ०, एतदेव सपूर्वमिति शून्येन क्षिप्ता चतुर्विंशतिः २४, उत्तरगुणं २६४, समुखं २७१, एतदन्त्यधनम्\Dn{} उपान्त्यधनानयने अत्र पूर्वाणि पदानि त्रयोविंशतिः २३\Dn{} एतैः पूर्वकरणेनोपान्त्यधनं लब्धम् २६०\Dn{} विंशतेस्तु पूर्वपदानि एकोनविंशतिः\Dn{} एतैः पूर्ववद्विंशतितमस्य पदस्य धनम् २१६\Dn{}}
\Or{\AtKey{oG19.36}}{\hyperlink{eG19.36}{\color{Ochre}}}{अवान्तरे यथेष्टपदसङ्ख्याधनानयने उद्देशकः~—}
\VerseQs{\AtKey{oG19.37}}{द्व्यादित्र्युत्तरसङ्ख्यं दिने दिने कार्तिके क्रमान्मासे\Dn{}\\\relax प्रददाति महीपालः पञ्चदशाहे गते विप्रः\DDn{}}\RunOn 
\VerseQs{\AtKey{oG19.38}}{ब्रह्मिष्ठः सम्प्राप्तस्तस्मै दत्ता दशाहधनसङ्ख्या\Dn{}\\\relax पञ्चदिनोत्थाऽन्यस्मै कथय धनं किं तयोस्तत्र\DDn\,४\DDn{}}
\Or{\AtKey{oG19.39}}{\hyperlink{eG19.39}{\color{Ochre}}}{न्यासः—आदिः २, उत्तरं ३, गच्छः ३०\Dn{} अत्र पञ्चदशाहे गते ब्रह्मिष्ठ आगतस्तस्मै षोडशाहात्प्रभृति यदुपचितं दशाहधनं तद्दत्तमिति दश १० इष्टं, व्येकमिति जातं ९, दलितमिति \Stk{४\\१\\२}, एतत् सपूर्वमिति \Stk{१९\\१\\२}, उत्तरगुणितमिति \Stk{५८\\१\\२}, समुखमिति \Stk{६०\\१\\२}, इष्टगुणितमिष्टधनमिति दशगुणितं जातं ६०५\Dn{} \LeafS{107}द्वितीयस्यापि ४१५\Dn{}}
\LabS{\AtKey{oG19.42}}{उद्देशकः—}
\VerseQs{\AtKey{oG19.43}}{पञ्चदशादिर्यस्मिन्नुत्तरमष्टादशोच्यते गच्छः\Dn{}\\\relax त्रिंशन्मध्यदशानां धनसङ्ख्यां गण्यतां शीघ्रम्\DDn\,५\DDn{}}
\Or{\AtKey{oG19.44-46}}{\hyperlink{eG19.44-46}{\color{Ochre}}}{न्यासः—}
\Or{}{}{[आदिः] १५, उत्तरं १८, गच्छः ३०, दशसु व्यतिरिक्तेषु च शेषेषु मध्यस्थितानि पदानि १०\Dn{} लब्धं पूर्वकरणेन २७६०\Dn{}}
\Or{\AtKey{oG19.47}}{\hyperlink{eG19.47}{\color{Ochre}}}{सर्वधनानयने उपायान्तरं पुनरप्यार्यापादेनाह—}
\VerseQs{\AtKey{oG19.48}}{त्वथवाऽऽद्यन्तं पदार्धहतम्\Dn{}}
\Or{\AtKey{oG19.49-52}}{\hyperlink{eG19.49-52}{\color{Ochre}}}{अथवा अयमपरः प्रकारः\Dn{} आदिश्च अन्तश्च आद्यन्तम्\Dn{} आदिशब्देनादिधनं परिगृह्यते, अन्तशब्देनान्त्यधनम्\Dn{} तदाद्यन्तम्\Dn{} पदं गच्छः, तस्यार्धं पदार्धं, पदार्धेन हतं पदार्धहतम्\Dn{} तदाद्यन्तं पदार्धगुणितमिष्टधनमित्यनुवर्तनादिष्टधनं भवति\Dn{}}
\LabS{\AtKey{oG19.55}}{उद्देशकः—}
\VerseQs{\AtKey{oG19.56}}{पञ्चभिराद्यः शङ्खः पञ्चोनशतेन यो भवेदन्त्यम्\Dn{}\\\relax एकादशशङ्खानां यत्तन्मूल्यं त्वमाचक्ष्व\DDn\,६\DDn{}}
\Or{\AtKey{oG19.57-58}}{\hyperlink{eG19.57-58}{\color{Ochre}}}{न्यासः—}
\Or{}{}{आदिशङ्खमूल्यं ५, अन्त्यस्य ९५, शङ्खाः ११\Dn{}}
\Or{\AtKey{oG19.59}}{\hyperlink{eG19.59}{\color{Ochre}}}{करणम्—आद्यन्तधने १००, पदार्धं \Stk{५\\१\\२} अनेन गुणितं सर्वशङ्खमूल्यम् ५५०\Dn{}}
\LabS{\AtKey{oG19.60}}{\LeafS{108}उद्देशकः—}
\VerseQs{\AtKey{oG19.61}}{आदिधनमेकमुक्तं ह्यन्त्यधनं प्रोच्यते शतं सद्भिः\Dn{}\\\relax पदमपि तावत्प्रोक्तं सर्वधनं तत् कियद् दृष्टम्\DDn\,७\DDn{}}
\Or{\AtKey{oG19.62-64}}{\hyperlink{eG19.62-64}{\color{Ochre}}}{न्यासः—}
\Or{}{}{आदिधनं १, अन्त्यधनं १००, गच्छोऽप्येतदेव १००\Dn{} सर्वधनं पूर्ववत् ५०५०\DDn\,१९\DDn{}}
\OrVerse{o-s32}{श्लोकः २०}{गच्छानयनम्}
\Or{\AtKey{oG20.1}}{\hyperlink{eG20.1}{\color{Ochre}}}{गच्छानयनार्थमाह—}
\VerseAs{\AtKey{oG20.2}}{गच्छोऽष्टोत्तरगुणिताद् द्विगुणाद्युत्तरविशेषवर्गयुतात्\Dn{}\\\relax मूलं द्विगुणाद्यूनं स्वोत्तरभजितं सरूपार्धम्\DDn\,२०\DDn{}}
\Or{\AtKey{oG20.3-5}}{\hyperlink{eG20.3-5}{\color{Ochre}}}{गच्छः इत्यनेन [प]दधनं परिगृह्यते\Dn{} अष्टोत्तरगुणिताद् अष्टाभिरुत्तरेण च गुणितं अष्टोत्तरगुणितम्\Dn{} तस्मादष्टोत्तरगुणितात्\Dn{}}
\Or{\AtKey{oG20.6}}{\hyperlink{eG20.6}{\color{Ochre}}}{द्विगुणाद्युत्तरविशेषवर्गयुतात्, द्विगुणश्चासावादिश्च द्विगुणादिः, द्विगुणादेरुत्तरस्य च विशेषः द्विगुणाद्युत्तरविशेषः, द्विगुणाद्युत्तरविशेषस्य वर्गः द्विगुणाद्युत्तरविशेषवर्गः, द्विगुणाद्युत्तरविशेषवर्गेण युतं द्विगुणाद्युत्तरविशेषवर्गयुतं, तस्मात् द्विगुणाद्युत्तरविशेषवर्गयुतात् गच्छधनात् [सर्वधनात्] अष्टोत्तरगुणितान्मूलं, द्विगुणाद्यूनं द्विगुणश्चासावादिश्च द्विगुणादिः, तेन द्विगुणादिना ऊनं द्विगुणाद्यूनं, स्वोत्तरेण भजितं स्वोत्तरभजितं, सह रूपेण वर्तत इति सरूपं, अर्धं दलितं, गच्छो भवति\Dn{}}
\LabS{\AtKey{oG20.7}}{उद्देशकः—}
\VerseQs{\AtKey{oG20.8}}{आदिः पञ्च प्रोक्तः सप्ताख्यञ्चोत्तरं भवेच्छ्रेढ्या\Dn{}\\\relax पञ्चोनशतं द्रव्यं गच्छो वाच्यः कियांस्तस्य\DDn\,१\DDn{}}
\Or{\AtKey{oG20.9-10}}{\hyperlink{eG20.9-10}{\color{Ochre}}}{न्यासः~—}
\Or{}{}{आदिः ५, उत्तरं ७, सर्वधनम् ९५\Dn{}}
\Or{\AtKey{oG20.11-12}}{\hyperlink{eG20.11-12}{\color{Ochre}}}{\LeafS{109}करणम्— गच्छधनादष्टोत्तरगुणितादिति गच्छधनमष्टाभिरुत्तरेण च गुणितं जातं ५३२०\Dn{} द्विगुणः आदिः १०, एतदुत्तरविशेषितं ३, एतस्य वर्गः ९, अनेन युक्तं जातं ५३२९, एतस्मान्मूलं ७३, द्विगुणाद्यूनं ६३, स्वोत्तरेणानेन ७ भजितं ९, सरूपम् १०, अर्धं गच्छः ५\Dn{}}
\LabS{\AtKey{oG20.13}}{उद्देशकः—}
\VerseQs{\AtKey{oG20.14}}{नवकाष्टौ वृद्धिमुखे यत्र यत्कीर्त्यते धनं क्रमशः\Dn{}\\\relax रामाष्टशरं दृष्टं पदप्रमाणं त्वया वाच्यम्\DDn\,२\DDn{}}
\Or{\AtKey{oG20.15-17}}{\hyperlink{eG20.15-17}{\color{Ochre}}}{न्यासः—}
\Or{}{}{आदिः ८, उत्तरं ९, गच्छधनम् ५८३\Dn{} पूर्ववल्लब्धं पदप्रमाणम् ११\DDn\,२०\DDn{}}
\OrVerse{o-s33}{श्लोकः २१}{चितिघनः}
\Or{\AtKey{oG21.1}}{\hyperlink{eG21.1}{\color{Ochre}}}{सङ्कलनासङ्कलनानयनायाह—}
\VerseAs{\AtKey{oG21.2}}{एकोत्तराद्युपचितेर्गच्छाद्येकोत्तरत्रिसंवर्गः\Dn{}\\\relax षड्भक्तः स चितिघनस्सैकपदघनो विमूलो वा\DDn\,२१\DDn{}}
\Or{\AtKey{oG21.3-7}}{\hyperlink{eG21.3-7}{\color{Ochre}}}{उत्तरं च आदिश्च उत्तरादी\Dn{} एकमुत्तरादी यस्याः सैकोत्तरादिः\Dn{} एकोत्तरादिश्चासौ उपचितिश्च एकोत्तराद्युपचितिः\Dn{} उपचितिः श्रेढी एकोत्तरादित्वेन विशेष्यते\Dn{} सैव एकोत्तराद्युपचितिः सङ्कलनेत्युच्यते\Dn{}}
\Or{\AtKey{oG21.8-10}}{\hyperlink{eG21.8-10}{\color{Ochre}}}{तस्या एकोत्तराद्युपचितेः सङ्कलनासंज्ञितायाः गच्छात्प्रभृति एकोत्तरत्रिसंवर्गः एकोत्तराणां त्रयाणां गच्छादेः संवर्गः\Dn{} तद्यथा— गच्छः, स एकोत्तरं, पुनरप्येकोत्तरम्\Dn{} एतदुक्तं भवति— गच्छः, स एवैकोत्तरः, स एव गच्छो द्व्युत्तरः, तेषां त्रयाणां संवर्गः, षड्भक्तः षड्भिर्विभाजितः, स चितिघनः चितेर्घनश्चितिघनः सङ्कलनासङ्कलनेत्यर्थः\Dn{}}
\Or{\AtKey{oG21.11-12}}{\hyperlink{eG21.11-12}{\color{Ochre}}}{अथान्यः करणोपायः— सैकपदघनः, सैकं च तत्पदं च सैकपदं, सैकपदस्य घनः सैकपदघनः, विगतो मूलेन विमूलः षड्भक्तः इत्यनुवर्तते\Dn{} वा सैकस्य पदस्य घनगणितं वा स्वमूलविरहितं षड्भिर्भक्तं चितिघनो भवति\Dn{}}
\LabS{\AtKey{oG21.13}}{उद्देशकः—}
\VerseQs{\AtKey{oG21.14}}{पञ्चानामष्टानां चतुर्दशानां च याः क्रमाच्चितयः\Dn{}\\\relax गच्छस्तरास्त्रिकोणा [रूपविधानं च] मे वाच्यम्\DDn\,१\DDn{}}
\LabS{\AtKey{oG21.15}}{\LeafS{110}न्यासः—}
\FigWith{\SAset}{\AtKey{oG21.19}}{\hyperlink{eG21.19}{\color{Ochre}}}{यथाक्रमेण गच्छाः ५, ८, १४\Dn{}}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (0,0) -- (9.5,0) -- (4.75,8.23) -- cycle;
\draw[line width=0.4pt] (4.75,2.74) -- (0,0);
\draw[line width=0.4pt] (4.75,2.74) -- (9.5,0);
\draw[line width=0.4pt] (4.75,2.74) -- (4.75,8.23);
\draw[line width=0.5pt] (18.5,0) -- (33.7,0) -- (26.1,13.16) -- cycle;
\draw[line width=0.4pt] (26.1,4.39) -- (18.5,0);
\draw[line width=0.4pt] (26.1,4.39) -- (33.7,0);
\draw[line width=0.4pt] (26.1,4.39) -- (26.1,13.16);
\draw[line width=0.5pt] (42.7,0) -- (69.3,0) -- (56,23.04) -- cycle;
\draw[line width=0.4pt] (56,7.68) -- (42.7,0);
\draw[line width=0.4pt] (56,7.68) -- (69.3,0);
\draw[line width=0.4pt] (56,7.68) -- (56,23.04);
\node[inner sep=0pt] at (4.75,-2.8) {\FZ{५}};
\node[inner sep=0pt] at (26.1,-2.8) {\FZ{८}};
\node[inner sep=0pt] at (56,-2.8) {\FZ{१४}};
\end{tikzpicture}}{}{43}
\Or{\AtKey{oG21.20-24}}{\hyperlink{eG21.20-24}{\color{Ochre}}}{करणम्— गच्छः पञ्च ५\Dn{} अयमेकोत्तरः ६\Dn{} पुनरयमेकोत्तरः ७\Dn{} एतेषां त्रयाणां संवर्गः २१०\Dn{} अयं षड्भक्तः सङ्कलनासङ्कलना भवति ३५\Dn{}}
\Or{\AtKey{oG21.25-26}}{\hyperlink{eG21.25-26}{\color{Ochre}}}{द्वितीयोपायकरणम्— सैकपदं ६, अस्य घनः २१६, अयं विमूल इति षड्भिरेव रहितः २१०, पूर्ववत् षड्भक्तः सङ्कलनासङ्कलना भवति ३५\Dn{}}
\Or{}{}{शेषयोरपि लब्धं यथाक्रमेण १२०, ५६०\DDn\,२१\DDn{}}
\OrVerse{o-s34}{श्लोकः २२}{वर्गचितिघनो घनचितिघनश्च}
\Or{\AtKey{oG22.1}}{\hyperlink{eG22.1}{\color{Ochre}}}{वर्गघनसङ्कलनानयनायाह—}
\VerseAs{\AtKey{oG22.2}}{सैकसगच्छपदानां क्रमात् त्रिसंवर्गितस्य षष्ठोंऽशः\Dn{}\\\relax वर्गचितिघनः स भवेच्चितिवर्गो घनचितिघनश्च\DDn\,२२\DDn{}}
\Or{\AtKey{oG22.3-7}}{\hyperlink{eG22.3-7}{\color{Ochre}}}{सह एकेन वर्तत इति सैकः\Dn{} सह गच्छेन वर्तत इति सगच्छः\Dn{} अनन्तरप्रकृतः सैकसगच्छः\Dn{} पदं गच्छस्तत्र सैकं च [सैक]सगच्छं च पदं च सैकसगच्छपदानि\Dn{} तेषां सैकसगच्छपदानां क्रमादानुपूर्व्यात्\Dn{} त्रयाणां संवर्गितं त्रिसंवर्गितम्\Dn{} केषां त्रयाणाम् ? प्रकृतानां सैकसगच्छपदानाम्\Dn{} षष्ठोंऽशः\Dn{} तस्य त्रिसंवर्गितस्य षष्ठोंऽशः षष्ठो भागः\Dn{}}
\Or{\AtKey{oG22.12-14}}{\hyperlink{eG22.12-14}{\color{Ochre}}}{वर्गचितिघनः स भवेत्\Dn{} वर्गस्य चितिः वर्गचितिः वर्गचितेर्घनः वर्गचितिघनः\Dn{} वर्गसङ्कलनेत्यर्थः\Dn{} चितिवर्गो घनचितिघनश्च\Dn{} चितेर्वर्गः सङ्कलनावर्ग इति यावत्\Dn{} स एव चितिवर्गः घनचितिघनो भवति\Dn{}}
\LabS{\AtKey{oG22.18}}{\LeafS{111}उद्देशकः—}
\VerseQs{\AtKey{oG22.19}}{सप्तानामष्टानां सप्तदशानां चतुर्भुजाश्चितयः\Dn{}\\\relax एकविधानं वाच्यं पदस्तरास्ता हि वर्गाख्याः\DDn\,१\DDn{}}
\LabS{\AtKey{oG22.20}}{न्यासः—}
\FigWith{\SAset}{\AtKey{oG22.24-26}}{\hyperlink{eG22.24-26}{\color{Ochre}}}{करणम्—पदं ७, सैकं ८, एतदेव सगच्छम् १५\Dn{} एतेषां त्रयाणां संवर्गः ८४०, षड्भक्तः वर्गचितिघनप्रमाणम् १४०\Dn{} शेषयोरपि यथाक्रमेण लब्धं २०४, १७८५\Dn{}}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.5pt] (0,0) -- (11.9,0) -- (11.9,11.9) -- (0,11.9) -- cycle;
\draw[line width=0.4pt] (0,0) -- (11.9,11.9);
\draw[line width=0.4pt] (11.9,0) -- (0,11.9);
\draw[line width=0.5pt] (20.9,0) -- (34.5,0) -- (34.5,13.6) -- (20.9,13.6) -- cycle;
\draw[line width=0.4pt] (20.9,0) -- (34.5,13.6);
\draw[line width=0.4pt] (34.5,0) -- (20.9,13.6);
\draw[line width=0.5pt] (43.5,0) -- (72.4,0) -- (72.4,28.9) -- (43.5,28.9) -- cycle;
\draw[line width=0.4pt] (43.5,0) -- (72.4,28.9);
\draw[line width=0.4pt] (72.4,0) -- (43.5,28.9);
\node[inner sep=0pt] at (5.95,-2.8) {\FZ{७}};
\node[inner sep=0pt] at (27.7,-2.8) {\FZ{८}};
\node[inner sep=0pt] at (57.95,-2.8) {\FZ{१७}};
\end{tikzpicture}}{}{49}
\Or{\AtKey{oG22.27}}{\hyperlink{eG22.27}{\color{Ochre}}}{घनचितावुद्देशकः—}
\VerseQs{\AtKey{oG22.28}}{चतुरश्रघनाश्चितयः पञ्चचतुर्नवस्तरा विनिर्देश्याः\Dn{}\\\relax एकावघटितास्ताः समचतुरश्रेष्टकाः क्रमशः\DDn\,२\DDn{}}
\LabS{\AtKey{oG22.29}}{न्यासः—}
\FigPair{68}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.4pt] (10.4,10.4) -- (15.6,10.4) -- (15.6,15.6) -- (10.4,15.6) -- cycle;
\draw[line width=0.4pt] (7.8,7.8) -- (18.2,7.8) -- (18.2,18.2) -- (7.8,18.2) -- cycle;
\draw[line width=0.4pt] (5.2,5.2) -- (20.8,5.2) -- (20.8,20.8) -- (5.2,20.8) -- cycle;
\draw[line width=0.4pt] (2.6,2.6) -- (23.4,2.6) -- (23.4,23.4) -- (2.6,23.4) -- cycle;
\draw[line width=0.4pt] (0,0) -- (26,0) -- (26,26) -- (0,26) -- cycle;
\draw[line width=0.4pt] (0,0) -- (26,26);
\draw[line width=0.4pt] (26,0) -- (0,26);
\draw[line width=0.4pt] (46.8,7.8) -- (52,7.8) -- (52,13) -- (46.8,13) -- cycle;
\draw[line width=0.4pt] (44.2,5.2) -- (54.6,5.2) -- (54.6,15.6) -- (44.2,15.6) -- cycle;
\draw[line width=0.4pt] (41.6,2.6) -- (57.2,2.6) -- (57.2,18.2) -- (41.6,18.2) -- cycle;
\draw[line width=0.4pt] (39,0) -- (59.8,0) -- (59.8,20.8) -- (39,20.8) -- cycle;
\draw[line width=0.4pt] (39,0) -- (59.8,20.8);
\draw[line width=0.4pt] (59.8,0) -- (39,20.8);
\node[inner sep=0pt] at (13,-2.8) {\FZ{५}};
\node[inner sep=0pt] at (49.4,-2.8) {\FZ{४}};
\end{tikzpicture}}{}{63.8mm}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,>=stealth]
\draw[line width=0.4pt] (18.4,18.4) -- (23,18.4) -- (23,23) -- (18.4,23) -- cycle;
\draw[line width=0.4pt] (16.1,16.1) -- (25.3,16.1) -- (25.3,25.3) -- (16.1,25.3) -- cycle;
\draw[line width=0.4pt] (13.8,13.8) -- (27.6,13.8) -- (27.6,27.6) -- (13.8,27.6) -- cycle;
\draw[line width=0.4pt] (11.5,11.5) -- (29.9,11.5) -- (29.9,29.9) -- (11.5,29.9) -- cycle;
\draw[line width=0.4pt] (9.2,9.2) -- (32.2,9.2) -- (32.2,32.2) -- (9.2,32.2) -- cycle;
\draw[line width=0.4pt] (6.9,6.9) -- (34.5,6.9) -- (34.5,34.5) -- (6.9,34.5) -- cycle;
\draw[line width=0.4pt] (4.6,4.6) -- (36.8,4.6) -- (36.8,36.8) -- (4.6,36.8) -- cycle;
\draw[line width=0.4pt] (2.3,2.3) -- (39.1,2.3) -- (39.1,39.1) -- (2.3,39.1) -- cycle;
\draw[line width=0.4pt] (0,0) -- (41.4,0) -- (41.4,41.4) -- (0,41.4) -- cycle;
\draw[line width=0.4pt] (0,0) -- (41.4,41.4);
\draw[line width=0.4pt] (41.4,0) -- (0,41.4);
\node[inner sep=0pt] at (20.7,-2.8) {\FZ{९}};
\end{tikzpicture}}{}{56.0mm}
\Or{\AtKey{oG22.33-34}}{\hyperlink{eG22.33-34}{\color{Ochre}}}{\LeafS{112}करणम्—चितिसङ्कलना\Dn{} सा च ‘अथवाद्यन्तं पदार्धहतम्’ इत्यनेनानीयते\Dn{} अत्रादिरेकः १ अन्त्यधनं पञ्च ५, एकत्र षट् ६, पदार्धेन पञ्चानामर्धेन हतं सङ्कलनाचितिः पञ्चानां जाता १५, अस्य वर्गः घनचितिघनो भवति\Dn{} स च २२५\Dn{} शेषयोरपि यथाक्रमेण लब्धं १००, २०२५\DDn\,२२\DDn{}}
\OrVerse{o-s35}{श्लोकः २३}{संवर्गानयनम्}
\Or{\AtKey{oG23.1}}{\hyperlink{eG23.1}{\color{Ochre}}}{द्वयो राश्योस्संवर्गानयन उपायान्तरमाह—}
\VerseAs{\AtKey{oG23.2}}{सम्पर्कस्य हि वर्गाद्विशोधयेदेव वर्गसम्पर्कम्\Dn{}\\\relax यत्तस्य भवत्यर्धं विद्याद् गुणकारसंवर्गम्\DDn\,२३\DDn{}}
\Or{\AtKey{oG23.3-6}}{\hyperlink{eG23.3-6}{\color{Ochre}}}{सम्पर्कः समासः\Dn{} येन द्वयो राश्योः सम्पर्को भवतीति द्वयोरेव सम्पर्कः परिगृह्यते\Dn{} तस्य सम्पर्कस्य\Dn{} हि पादपूरणे\Dn{} वर्गात्, कृतेः\Dn{} विशोधयेदेव, अपनयेदेव\Dn{} किमित्याह – वर्गसम्पर्कम्\Dn{} वर्गीकृतयोः सम्पर्कः वर्गसम्पर्कः वर्गसमासः, तं वर्गसम्पर्कं सम्पर्कस्य वर्गाद्विशोधयेत्\Dn{}}
\Or{\AtKey{oG23.11-13}}{\hyperlink{eG23.11-13}{\color{Ochre}}}{यत्तस्य भवत्यर्धं, तस्य शुद्धशेषस्य अर्धं दलं यद् भवति\Dn{} विद्याद्, अवबुद्ध्यात्\Dn{} गुणकारसंवर्गं, गुणकारयोः संवर्गः गुणकारसंवर्गः, तं गुणकारसंवर्गं विद्यात्\Dn{}}
\LabS{\AtKey{oG23.14}}{उद्देशकः—}
\VerseQs{\AtKey{oG23.15}}{पञ्चानां च चतुर्णां सप्तनवानां च को भवेद् घातः\Dn{}\\\relax अष्टानां च दशानां पृथक् पृथग्वाच्यतां शीघ्रम्\DDn\,१\DDn{}}
\Or{\AtKey{oG23.16}}{\hyperlink{eG23.16}{\color{Ochre}}}{\LeafS{113}न्यासः— \Stk{५\\४} \Stk{७\\९} \Stk{८\\१०}}
\Or{\AtKey{oG23.17-20}}{\hyperlink{eG23.17-20}{\color{Ochre}}}{करणम्~— पञ्चानां चतुर्णां च सम्पर्कः ९, अस्य वर्गः ८१; पञ्चानां वर्गः २५, चतुर्णां वर्गः १६, एकत्र ४१, सम्पर्कवर्गादिमं पञ्चवर्गचतुर्वर्गसम्पर्कं विशोधयेत्\Dn{} तत्र शेषः ४०\Dn{} अस्यार्धं पञ्चानां चतुर्णां च संवर्गो लब्धः २०\Dn{} शेषयोरपि यथाक्रमेण ६३, ८०\DDn\,२३\DDn{}}
\OrVerse{o-s36}{श्लोकः २४}{गुणकारद्वयानयनम्}
\Or{\AtKey{oG24.1}}{\hyperlink{eG24.1}{\color{Ochre}}}{गुणकारयोरानयनायाह—}
\VerseAs{\AtKey{oG24.2}}{द्विकृतिगुणात् संवर्गाद् द्व्यन्तरवर्गेण संयुतान्मूलम्\Dn{}\\\relax अन्तरयुक्तं हीनं तद्गुणकारद्वयं दलितम्\DDn\,२४\DDn{}}
\Or{\AtKey{oG24.3-4}}{\hyperlink{eG24.3-4}{\color{Ochre}}}{द्वयोः कृतिः द्विकृतिः, द्विकृतिर्गुणो यस्य स द्विकृतिगुणः, तस्माद् द्विकृतिगुणात्\Dn{} कस्मादित्याह— संवर्गात्\Dn{} द्व्यन्तरवर्गेण संयुतात्\Dn{} द्वयोरप्यन्तरं द्व्यन्तरं, द्व्यन्तरस्य वर्गः द्व्यन्तरवर्गः, तेन द्व्यन्तरवर्गेण संयुतात्\Dn{} द्विकृतिगुणात् संवर्गाद् द्वयोरप्यन्तरवर्गेण मिश्रिताद्यन्मूलम्\Dn{} तदन्तरयुक्तं अन्तरेण युक्तं अन्तरयुक्तम्\Dn{} हीनं विरहितम्\Dn{} तद्गुणकारद्वयं तस्य संवर्गस्य गुणकारद्वयम्\Dn{} दलितं अर्धितम्\Dn{}}
\LabS{\AtKey{oG24.12}}{उद्देशकः—}
\VerseQs{\AtKey{oG24.13}}{संवर्गोऽष्टौ दृष्टो व्यक्तं तत्रान्तरं भवेद् द्वितयम्\Dn{}\\\relax अष्टादशके मुनयो गुणकारौ तौ तयोर्वाच्यौ\DDn\,१\DDn{}}
\Or{\AtKey{oG24.14-15}}{\hyperlink{eG24.14-15}{\color{Ochre}}}{न्यासः—संवर्गः ८, अन्तरं २\Dn{} संवर्गः १८, अन्तरं ७\Dn{}}
\Or{\AtKey{oG24.16-18}}{\hyperlink{eG24.16-18}{\color{Ochre}}}{करणम्— संवर्गः ८, एतद् द्विकृतिगुणं ३२; द्व्यन्तरं २, अस्य वर्गः ४, अनेन संयुक्तः ३६\Dn{} अस्य मूलं ६, एतत्तेनान्तरेण युक्तं ८, हीनम् ४\Dn{} यथाक्रमेण दलितौ परस्परगुणकारौ ४, २\Dn{}}
\Or{\AtKey{oG24.19-20}}{\hyperlink{eG24.19-20}{\color{Ochre}}}{द्वितीयोद्देशकेऽपि गुणकारौ लब्धौ ९, २\Dn{}}
\Or{}{}{अत्र गुण्यगुणकारयोरविशेषात् गुणकारद्वयमित्युच्यते\DDn\,२४\DDn{}}
\OrVerse{o-s37}{श्लोकः २५}{मूलफलानयनम्}
\Or{\AtKey{oG25.1}}{\hyperlink{eG25.1}{\color{Ochre}}}{\LeafS{114}मूलफलानयनार्थमाह—}
\VerseAs{\AtKey{oG25.2}}{मूलफलं सफलं कालमूलगुणमर्धमूलकृतियुक्तम्\Dn{}\\\relax तन्मूलं मूलार्धोनं कालहृतं स्वमूलफलम्\DDn\,२५\DDn{}}
\Or{\AtKey{oG25.3-5}}{\hyperlink{eG25.3-5}{\color{Ochre}}}{मूलं शतादि, फलं वृद्धिः, मूलस्य फलं मूलफलम्\Dn{} सह फलेन वर्तत इति सफलं, आत्मीयया वृद्ध्या युक्तं मूलफलमिति यावत्\Dn{} कालमूलगुणं, कालं च मूलं च कालमूले, कालमूले गुणौ यस्य मूलफलस्य तत् कालमूलगुणं मूलफलम्\Dn{} अर्धमूलकृतियुक्तं, मूलस्य कृतिः मूलकृतिः\Dn{} अर्धं मूलकृतेः अर्धमूलकृतिः, कृतेरर्धं चतुर्थो भागः, कृतित्वाद् द्वयोर्वर्गेणेति चतुर्विभागः, तया अर्धमूलकृत्या युक्तं अर्धमूलकृतियुक्तम्\Dn{}}
\Or{\AtKey{oG25.7-10}}{\hyperlink{eG25.7-10}{\color{Ochre}}}{तन्मूलं, तस्य एव निष्पादितस्य मूलं तन्मूलम्\Dn{} मूलार्धोनं, मूलस्य शतादेरर्धेन ऊनं मूलार्धोनम्\Dn{} कालहृतं, कालेन हृतम् कालहृतम्\Dn{} स्वमूलफलं, स्वस्य मूलस्य फलं स्वमूलफलम्\Dn{}}
\LabS{\AtKey{oG25.11}}{उद्देशकः—}
\VerseQs{\AtKey{oG25.12}}{जानामि शतस्य फलं न च किन्तु शतस्य यत्फलं सफलम्\Dn{}\\\relax मासैश्चतुर्भिराप्तं षड् वद वृद्धिं शतस्य मासोत्थाम्\DDn\,१\DDn{}}
\Or{\AtKey{oG25.13}}{\hyperlink{eG25.13}{\color{Ochre}}}{न्यासः— \Stk{१००\\१\\०} \Stk{०\\४\\६} मासः ४, फलम् ६\Dn{}}
\Or{\AtKey{oG25.14-16}}{\hyperlink{eG25.14-16}{\color{Ochre}}}{करणम्— मूलफलं सफलं ६, कालमूलगुणम् २४००\Dn{} अर्धमूलकृतिः २५००, अनया युक्तम् ४९००\Dn{} एतस्य मूलं ७०, मूलार्धोनं २०, कालहृतं [स्व]मूलफलं जातम् ५\Dn{}}
\Or{\AtKey{oG25.17}}{\hyperlink{eG25.17}{\color{Ochre}}}{प्रत्ययकरणं पञ्चराशिकेन~— यदि शतस्य मासिकी वृद्धिः पञ्च तदा चतुर्भिर्मासैः शतवृद्धेः [पञ्चधनस्य] का वृद्धिरिति\Dn{}}
\Or{\AtKey{oG25.18-20}}{\hyperlink{eG25.18-20}{\color{Ochre}}}{\LeafS{115}न्यासः— \Stk{१\\१००\\५} \Stk{४\\५\\०}}
\Or{}{}{लब्धं १\Dn{} एतत्सहिता शतवृद्धिः षड् रूपाणि ६\Dn{}}
\Or{\AtKey{oG25.21-24}}{\hyperlink{eG25.21-24}{\color{Ochre}}}{उद्देशकः—}
\Or{}{}{पञ्चविंशतेर्मासिकी वृद्धिर्न ज्ञायते\Dn{} या पञ्चविंशतेर्मासिकी वृद्धिः सा तेनैवार्घेणान्यत्र प्रयुक्ता, सह वृद्ध्या पञ्चभिर्मासैर्दृष्टा रूपत्रयं पञ्चभागोनम्\Dn{} तत्रेच्छामो ज्ञातुं का पञ्चविंशतेर्मासिकी वृद्धिः, का वा पञ्चविंशतिवृद्धेः पञ्चमासप्रयुक्ताया वृद्धिरिति\DDn\,२\DDn{}}
\Or{\AtKey{oG25.25-26}}{\hyperlink{eG25.25-26}{\color{Ochre}}}{न्यासः— \Stk{२५\\१\\०} \Stk{०\\५\\२\\४\\५}}
\Or{}{}{लब्धं पूर्वकरणेन पञ्चविंशतेर्मासिकी वृद्धिः २, पञ्चविंशतिवृद्धेश्च पञ्चानां मासानां वृद्धिः \Stk{०\\४\\५}\Dn{}}
\Or{\AtKey{oG25.27-30}}{\hyperlink{eG25.27-30}{\color{Ochre}}}{उद्देशकः—}
\Or{}{}{शतस्य मासिकी वृद्धिर्न ज्ञायते\Dn{} किन्तु शतवृद्धिरन्यत्र प्रयुक्ता पञ्चभिर्मासैः सह वृद्ध्या दृष्टा रूपपञ्चदशकम्\Dn{} तत्रेच्छामो ज्ञातुं का च शतस्य मासिकी वृद्धिः का वा शतस्य वृद्धेः पञ्चमासप्रयुक्ताया वृद्धिरिति\DDn\,३\DDn{}}
\Or{\AtKey{oG25.31-33}}{\hyperlink{eG25.31-33}{\color{Ochre}}}{न्यासः— \Stk{१००\\१\\०} \Stk{०\\५\\१५}}
\Or{}{}{मासाः ५, सफलं १५\Dn{}}
\Or{}{}{लब्धम्— पूर्ववत् शतवृद्धिः १०, शतवृद्धेः पञ्चमासप्रयोगाद् वृद्धिः ५\DDn\,२५\DDn{}}
\OrVerse{o-s38}{श्लोकौ २६, २७}{त्रैराशिकम्}
\Or{\AtKey{oG26.1}}{\hyperlink{eG26.1}{\color{Ochre}}}{त्रैराशिकप्रतिपादनार्थमध्यर्धार्यामाह –}
\VerseAs{\AtKey{oG26.2}}{त्रैराशिकफलराशिं तमथेच्छाराशिना हतं कृत्वा\Dn{}\\\relax लब्धं प्रमाणभजितं तस्मादिच्छाफलमिदं स्यात्\DDn\,२६\DDn{}}
\VerseAs{\AtKey{oG26.3}}{\LeafS{116}छेदाः परस्परहता भवन्ति गुणकारभागहाराणाम्\Dn{}}
\Or{\AtKey{oG26.4-7}}{\hyperlink{eG26.4-7}{\color{Ochre}}}{त्रयो राशयः समाहृताः त्रिराशिः\Dn{} त्रिराशिः प्रयोजनमस्य गणितस्येति त्रैराशिकः\Dn{} त्रैराशिके फलराशिः त्रैराशिकफलराशिः\Dn{} तं त्रैराशिकफलराशिम्\Dn{} अथशब्दः परिज्ञानवस्तुपरिग्रहे उत्तरग्रन्थप्रतिपादने वर्तते\Dn{} अत्रैवंप्रकारोऽर्थः कोऽत्र प्रतिपादितः ? उच्यते— परिभाषा\Dn{} सा च लोकव्यवहारात् प्रतिविषयं भिन्नेति लोकप्रयोगादेव प्रदर्शिता\Dn{}}
\Or{\AtKey{oG26.11-13}}{\hyperlink{eG26.11-13}{\color{Ochre}}}{अन्यथा हि प्रतिविषयं भिन्नाः परिभाषाः विषयाश्च संख्यातीताः\Dn{} तेनोपदेष्टुमशेषतः सा न शक्यते\Dn{} अतः अथशब्देन लोकप्रसिद्धां परिभाषां प्रतिपादयति\Dn{} इच्छाराशिना हतं कृत्वा, योऽसौ फलराशिः स इच्छाराशिना हतः क्रियते, तमिच्छाराशिना हतं गुणितं कृत्वा\Dn{} लब्धं, लब्धमाप्तम्\Dn{} कथमित्याह— प्रमाणभजितं, प्रमाणराशिना भजितं प्रमाणभजितम्\Dn{}}
\Or{\AtKey{oG26.17-19}}{\hyperlink{eG26.17-19}{\color{Ochre}}}{तस्मादेवंविधाद्राशेः प्रमाणभजितात्\Dn{} इच्छाफलं, इच्छायाः फलं, इच्छाफलं, इच्छाराशिफलमित्यर्थः\Dn{} इदमिति लब्धं प्रत्यक्षीकृत्योक्तम्\Dn{}}
\Or{\AtKey{oG26.20-22}}{\hyperlink{eG26.20-22}{\color{Ochre}}}{अत्र त्रैराशिकमेव केवलमभिहितमाचार्यार्यभटेन, पञ्चराशिकादयोऽनुपातविशेषाः कथमवगन्तव्याः ? उच्यते— अनुपातबीजमात्रमेवाचार्येणोपदिष्टम् ; तेनानुपातबीजेन सर्वमेव पञ्चराश्यादिकं सिद्ध्यति\Dn{} कुतः ? पञ्चराशिकादीनां त्रैराशिकसङ्घातत्वात्\Dn{} कस्मात् पञ्चराश्यादयस्त्रैराशिकसंहताः ? पञ्चराशिके त्रैराशिकद्वयं संहतं, सप्तराशिके त्रैराशिकत्रयं, नवराशिके त्रैराशिकचतुष्टयमित्यादि उद्देशकेष्वेवोपदेक्ष्यामः\Dn{}}
\Or{\AtKey{oG26.23}}{\hyperlink{eG26.23}{\color{Ochre}}}{यदा पुनः राशयः सच्छेदाः स्युस्तदा कथं कर्तव्यमित्याह—}
\VerseQs{\AtKey{oG26.24}}{छेदाः परस्परहता भवन्ति गुणकारभागहाराणाम्\Dn{}}
\Or{\AtKey{oG26.25-29}}{\hyperlink{eG26.25-29}{\color{Ochre}}}{छेदाः परस्परस्य हताः अन्योन्यहताः\Dn{} केषामित्यत आह— गुणकारभागहाराणाम्\Dn{} गुण्यगुणकारयोः परस्परापेक्षया गुणकारत्वम् , यस्माद् गुण्यो गुणकारेण गुण्यते, गुणकारोऽपि गुण्येन, न कश्चित्फलविशेषः\Dn{} तेनोक्तं गुण्यगुणकारौ गुणकारशब्देन\Dn{} गुणकारौ च भागहारश्च गुणकारभागहाराः\Dn{}}
\Or{\AtKey{oG26.30-32}}{\hyperlink{eG26.30-32}{\color{Ochre}}}{अतस्तेषां गुणकारभागहाराणां छेदाः परस्परहताः ये गुणकारच्छेदाः भागहारहतास्ते भागहारा भवन्ति, भागहारच्छेदाश्च गुणकारहताः गुणकारा भवन्तीत्येतदनुक्तमप्यवगम्यत एव, यस्मात्तद्धर्माय छेदाः परस्परं नीयन्ते\Dn{} भागहाराणां संवर्गो भागहारः\Dn{} गुणकाराणां संवर्गो गुणकार इत्यर्थादवगम्यते\Dn{}}
\LabS{\AtKey{oG26.33}}{\LeafS{117}उद्देशकः—}
\VerseQs{\AtKey{oG26.34}}{चन्दनपलानि पञ्च क्रीतानि मया हि रूपकैर्नवभिः\Dn{}\\\relax चन्दनमेकेन तदा लभ्यं [किं] रूपकेणैव\DDn\,१\DDn{}}
\Or{\AtKey{oG26.35-36}}{\hyperlink{eG26.35-36}{\color{Ochre}}}{तत्र यथाक्रमेण स्थापना\Dn{} उक्तं च— आद्यन्तयोस्तु सदृशौ विज्ञेयौ स्थापनासु राशीनाम्\Dn{}}
\Or{}{}{असदृशराशिर्मध्ये त्रैराशिकसाधनाय बुधैः\DDn{}}
\Or{}{}{इति\Dn{}}
\Or{\AtKey{oG26.39}}{\hyperlink{eG26.39}{\color{Ochre}}}{न्यासः— ९ ५ १}
\Or{\AtKey{oG26.40-42}}{\hyperlink{eG26.40-42}{\color{Ochre}}}{करणम्— रूपकैर्नवभिः पञ्चचन्दनपलानीति नव प्रमाणराशिः, पञ्च फलराशिः\Dn{} एकेन रूपेण किमित्येकं इच्छाराशिः\Dn{} तेनैकेनेच्छाराशिना फलराशिर्गुणितः ५, प्रमाणराशिना नवकेन विभज्यते \Stk{५\\९}\Dn{} तत्र पलेषु भागं न प्रयच्छतीति “चतुष्कर्षं पलम्” इति चतुर्भिर्गुणितं \Stk{२०\\९}\Dn{} लब्धं कर्षद्वयं कर्षभागौ च [नवानाम्]\Dn{} कर्षः २ कर्षभागः \Stk{२\\९}\Dn{}}
\LabS{\AtKey{oG26.46}}{उद्देशकः—}
\VerseQs{\AtKey{oG26.47}}{आर्द्रकभारो दशभिः सपञ्चभागैर्यदाभिविक्रीतः\Dn{}\\\relax पलशतमूल्यं शीघ्रं सार्धपलस्यात्र मे वाच्यम्\DDn\,२\DDn{}}
\Or{\AtKey{oG26.48-49}}{\hyperlink{eG26.48-49}{\color{Ochre}}}{न्यासः— २००० \Stk{१०\\१\\५} \Stk{१००\\१\\२}}
\Or{}{}{सवर्णिते स्थापना— २००० \Stk{५१\\५} \Stk{२०१\\२}}
\Or{\AtKey{oG26.50-53}}{\hyperlink{eG26.50-53}{\color{Ochre}}}{‘छेदाः परस्परहता’ इति गुणकारयोश्छेदा भागहारं गताः\Dn{} ५, २ एताभ्यां छेदाभ्यां भागहारो गुणितो जातः २००००\Dn{} [२०१ × ५१ =] १०२५१\Dn{} पूर्ववल्लब्धं विंशोपकाः १०, विंशोपकभागाश्च \Stk{२५१\\१०००}\Dn{}}
\LabS{\AtKey{oG26.54}}{\LeafS{118}उद्देशकः—}
\VerseQs{\AtKey{oG26.55}}{अष्टाभिः सत्र्यंशैर्मृगनाभ्या लभ्यते पलं सदलम्\Dn{}\\\relax कृतवीर्येण विगण्यं सपञ्चभागेन किं मया लभ्यम्\DDn\,३\DDn{}}
\Or{\AtKey{oG26.56-58}}{\hyperlink{eG26.56-58}{\color{Ochre}}}{न्यासः— [ \Stk{८\\१\\३} \Stk{१\\१\\२} \Stk{१\\१\\५} ]}
\Or{}{}{सवर्णितेन— [ \Stk{२५\\३} \Stk{३\\२} \Stk{६\\५} ]}
\Or{}{}{[पूर्ववत्करणेन] कृतवीर्यलब्धं मृगनाभ्या माषकाः १३, गुञ्जाः ४, गुञ्जाभागाः \Stk{३\\२५}\Dn{}}
\LabS{\AtKey{oG26.59}}{उद्देशकः—}
\VerseQs{\AtKey{oG26.60}}{नागो विंशतिहस्तः प्रविशत्यर्धाङ्गुलं मुहूर्त्तेन\Dn{}\\\relax प्रत्येति च पञ्चांशं कतिभिरहोभिर्बिलं प्राप्तम्\DDn\,४\DDn{}}
\Or{\AtKey{oG26.61-64}}{\hyperlink{eG26.61-64}{\color{Ochre}}}{न्यासः— सर्पः ४८० अङ्गुलात्मकः, प्रविशत्यर्धाङ्गुलम् \Stk{१\\२}, प्रत्येति [चाङ्गुलपञ्चभागः \Stk{१\\५}]\Dn{}}
\Or{}{}{अत्र पञ्चभागविशुद्धमर्धाङ्गुलं सर्पस्य मौहूर्त्तिकी गतिरिति पञ्चभागमर्धाद्विशोध्य स्थापना—}
\Or{}{}{\Stk{३\\१०}, मुहूर्तः १, सर्पप्रमाणाङ्गुलानि ४८०\Dn{}}
\Or{}{}{लब्धं दिवसाः \Stk{५३\\१\\३}}
\Or{\AtKey{oG26.65-67}}{\hyperlink{eG26.65-67}{\color{Ochre}}}{मिश्रराशिष्वप्येतदेवानुपातबीजम्\Dn{} तद्यथा—}
\Or{}{}{उद्देशकः—}
\VerseQs{\AtKey{oG26.68}}{अष्टौ दान्तास्त्रयो दम्या इति गावः प्रकीर्तिताः\Dn{}\\\relax एकाग्रस्य सहस्रस्य कति दान्ताः कतीतरे\DDn\,५\DDn{}}
\Or{\AtKey{oG26.69-71}}{\hyperlink{eG26.69-71}{\color{Ochre}}}{न्यासः— अष्टौ दान्ताः ८, त्रयो दम्याः ३, दान्तदम्यानामेकोत्तरं सहस्रं १००१\Dn{}}
\Or{}{}{\LeafS{119}अत्रायं त्रैराशिकन्यासः—}
\Or{}{}{दान्तदम्याः ११, दान्ताः ८, सर्वसमुदायः १००१\Dn{}}
\Or{\AtKey{oG26.72}}{\hyperlink{eG26.72}{\color{Ochre}}}{अत्रेयं वाचो युक्तिः— एकादशभिर्दान्तदम्यैः अष्टौ दान्ता लभ्यन्ते, तदैकाग्रेण सहस्रेण कियन्तो दान्ताः इति लब्धा दान्ताः ७२८ तथैव दम्याः २७३\Dn{}}
\Or{\AtKey{oG26.73}}{\hyperlink{eG26.73}{\color{Ochre}}}{एवं प्रक्षेपकरणेष्वप्युद्देशकः—}
\VerseQs{\AtKey{oG26.74}}{समवायकास्तु वणिजः पञ्चैकैकोत्तरादिमूलधनाः\Dn{}\\\relax लाभः सहस्रसंख्यो वद कस्मै तत्र किं देयम्\DDn\,६\DDn{}}
\Or{\AtKey{oG26.75-76}}{\hyperlink{eG26.75-76}{\color{Ochre}}}{न्यासः— धनानि १, २, ३, ४, ५\Dn{} लाभः सहस्रं १०००\Dn{}}
\Or{\AtKey{oG26.77-78}}{\hyperlink{eG26.77-78}{\color{Ochre}}}{करणम्— प्रक्षेपकधनेनानेन १५, अयं लाभः १०००\Dn{} यथाक्रमेण एकेन द्वाभ्यामित्यादि लब्धाः लाभाः [प्रथमस्य] \Stk{६६\\२\\३}, द्वितीयस्य \Stk{१३३\\१\\३}, तृतीयस्य २००, चतुर्थस्य \Stk{२६६\\२\\३}, पञ्चमस्य \Stk{३३३\\१\\३}\Dn{}}
\Or{\AtKey{oG26.79}}{\hyperlink{eG26.79}{\color{Ochre}}}{भिन्नेऽप्युद्देशकः—}
\VerseQs{\AtKey{oG26.80}}{अर्धेन तृतीयेन प्रक्षेपेणाष्टमेन ये वणिजः\Dn{}\\\relax सप्ततिरेकेनोना लाभस्तेषां कियान् कस्य\DDn\,७\DDn{}}
\Or{\AtKey{oG26.81-82}}{\hyperlink{eG26.81-82}{\color{Ochre}}}{न्यासः— \Stk{१\\२} \Stk{१\\३} \Stk{१\\८}\Dn{} लाभः ६९\Dn{}}
\Or{\AtKey{oG26.83-86}}{\hyperlink{eG26.83-86}{\color{Ochre}}}{अत्र भिन्नगणितन्यायेन ‘छेदगुणः सच्छेदमि’ति सवर्णिते जाताः \Stk{१२\\२४} \Stk{८\\२४} \Stk{३\\२४}\Dn{} छेदैः प्रयोजनं नास्तीत्यंशाः केवलाः १२, ८, ३\Dn{} एतेषां पूर्ववत्प्रक्षेपन्यायेन एकत्र [योगः] २३\Dn{} अनेन प्रक्षेपेणास्य लाभस्य ६९ भागः स्वांशैः पृथक् पृथग्गुणितस्य त्रैराशिकविभागेन लब्धा भागाः ३६, २४, ९\Dn{}}
\Or{\AtKey{oG26.87}}{\hyperlink{eG26.87}{\color{Ochre}}}{पञ्चराशिके उद्देशकः—}
\VerseQs{\AtKey{oG26.88}}{शतवृद्धिर्मासे स्यात् पञ्च कियान् मासषट्प्रयुक्तायाः\Dn{}\\\relax वृद्धिं वद विंशत्या यदि भटगणितं त्वया बुद्धम्\DDn\,८\DDn{}}
\Or{\AtKey{oG26.89}}{\hyperlink{eG26.89}{\color{Ochre}}}{\LeafS{120}न्यासः— \Stk{१००\\१\\५} \Stk{२०\\६}}
\Or{\AtKey{oG26.90-92}}{\hyperlink{eG26.90-92}{\color{Ochre}}}{करणम्— प्रथमत्रैराशिकं १००, ५, २०\Dn{} लब्धं रूपकः १\Dn{} द्वितीयत्रैराशिकम्— यदि मासेन रूपकः, षड्भिः कियन्त इति लब्धं रूपकाः षट्\Dn{}}
\Or{\AtKey{oG26.93-97}}{\hyperlink{eG26.93-97}{\color{Ochre}}}{एतदेव गणितं युगपत् क्रियमाणं पञ्चराशिकं भवति\Dn{} तत्रापि शतस्य मासे इति [शतं रूपं च] प्रमाणराशिद्वयम्, पञ्चेति फलराशिः विंशत्या षड्भिर्मासैः किमिति विंशतिः षट् च इच्छाराशिः\Dn{} तत्र पूर्ववदेव इच्छाराशिः फलराशिना गुणितः प्रमाणराशिभ्यां विभज्यते, फलं पूर्ववदेव\Dn{} त्रैराशिकमेवैतद् द्विधा व्यवस्थितम्\Dn{} छेदा अपि पूर्ववद् गुणकारभागहाराणां परस्परं गच्छन्ति\Dn{}}
\Or{\AtKey{oG26.98-100}}{\hyperlink{eG26.98-100}{\color{Ochre}}}{[उद्देशकः]—}
\Or{}{}{[शतस्य मासद्वय]प्रयुक्तस्य वृद्धिः पञ्च\Dn{} पञ्चविंशतेः पञ्चमासप्रयुक्तायाः का वृद्धिरिति\DDn\,९\DDn{}}
\Or{\AtKey{oG26.101}}{\hyperlink{eG26.101}{\color{Ochre}}}{न्यासः— \Stk{१००\\२\\५} \Stk{२५\\५} लब्धम् \Stk{३\\१\\८}}
\Or{\AtKey{oG26.102-104}}{\hyperlink{eG26.102-104}{\color{Ochre}}}{उद्देशकः—}
\Or{}{}{[शतस्यार्धचतुष्क] मासप्रयुक्तस्य वृद्धिरर्धपञ्चका रूपकाः\Dn{} तदा पञ्चाशतो दशमासप्रयुक्तस्य का वृद्धिरिति\DDn\,१०\DDn{}}
\Or{\AtKey{oG26.105-106}}{\hyperlink{eG26.105-106}{\color{Ochre}}}{न्यासः— \Stk{१००\\३\\१\\२\\४\\१\\२} \Stk{५०\\१०}}
\Or{}{}{लब्धं रूपकाः षट् ६, सप्तभागास्त्रयश्च \Stk{३\\७}\Dn{}}
\LabS{\AtKey{oG26.107}}{\LeafS{121}उद्देशकः—}
\VerseQs{\AtKey{oG26.108}}{विंशत्याः सार्धायाः सत्र्यंशो रूपको भवेद् वृद्धिः\Dn{}\\\relax मासे सपञ्चभागे पादोनानां तु सप्तानाम्\DDn{}}\RunOn 
\VerseQs{\AtKey{oG26.109}}{मासैः षड्भिर्वाच्यं दशभागयुतैस्तु का भवेद् वृद्धिः\Dn{}\\\relax ज्ञात्वा छेदविकल्पं सम्यग्भटतन्त्रसूत्रेण\DDn\,११\DDn{}}
\Or{\AtKey{oG26.110-111}}{\hyperlink{eG26.110-111}{\color{Ochre}}}{सवर्णिते स्थापना— \Stk{४१\\२\\६\\५\\४\\३} \Stk{२७\\४\\६१\\१०\\०}}
\Or{}{}{लब्धं रूपकद्वयं [२, विंशोपकाः] ४, विंशोपकभागाश्च \Stk{३६\\४१}\Dn{}}
\Or{\AtKey{oG26.112}}{\hyperlink{eG26.112}{\color{Ochre}}}{सप्तराशिके उद्देशकः—}
\VerseQs{\AtKey{oG26.113}}{सप्तोच्छ्रितस्य करिणस्त्रिंशत्परिधेर्नवायतस्य यदा\Dn{}\\\relax नव कुडुवा लभ्यन्ते नित्यं संशुद्धशालिपृथुकानाम्\DDn{}}\RunOn 
\VerseQs{\AtKey{oG26.114}}{पञ्चोच्छ्रितस्य वाच्यं सप्तायामस्य दन्तिनः किं स्यात्\Dn{}\\\relax अष्टाविंशतिपरिधेर्वाच्या पृथुकास्तदा लभ्याः\DDn\,१२\DDn{}}
\Or{\AtKey{oG26.115-116}}{\hyperlink{eG26.115-116}{\color{Ochre}}}{स्थापना— \Stk{७\\३०\\९\\९} \Stk{५\\२८\\७\\०}}
\Or{}{}{लब्धं पृथुककुडुवाः ४, सेतिके २, सेतिकभागाः \Stk{२\\३}}
\Or{\AtKey{oG26.117-118}}{\hyperlink{eG26.117-118}{\color{Ochre}}}{उद्देशकः—}
\Or{}{}{हस्त्युत्तमस्य चतुर्हस्तोच्छ्रितस्य षडायतस्य पञ्चपरिणाहस्यार्धतृतीयाः कुडुवा लभ्यन्ते माषानां यदा तदा त्र्युच्छ्रितस्य पञ्चायतस्यार्धपञ्चमपरिणाहस्य किं लभ्यम्\DDn\,१३\DDn{}}
\Or{\AtKey{oG26.119-120}}{\hyperlink{eG26.119-120}{\color{Ochre}}}{\LeafS{122}न्यासः— \Stk{४\\६\\५\\\textperiodcentered{}\\५\\२} \Stk{३\\५\\९\\२\\०}}
\Or{}{}{लब्धं कुडुवः १, सेतिका १, मानकौ २, अर्धमानकम् \Stk{१\\२}\Dn{}}
\Or{\AtKey{oG26.121}}{\hyperlink{eG26.121}{\color{Ochre}}}{एवं नवराश्यादिषु योज्याः\Dn{}}
\Or{\AtKey{oG26.122-125}}{\hyperlink{eG26.122-125}{\color{Ochre}}}{व्यस्तत्रैराशिकमप्येतदेव\Dn{} तत्र गुणकारभागहारविपर्यासे विशेषः\Dn{} तद्यथा—}
\Or{}{}{[उद्देशकः]}
\Or{\AtKey{oG26.126}}{\hyperlink{eG26.126}{\color{Ochre}}}{पञ्चसौवर्णिके पले दृष्टानि षोडश पलानि सुवर्णस्य यदा तदा चतुस्सौवर्णिके कियन्तीति\DDn\,१४\DDn{}}
\Or{\AtKey{oG26.127}}{\hyperlink{eG26.127}{\color{Ochre}}}{न्यासः— ५ १६ ४}
\Or{\AtKey{oG26.128-130}}{\hyperlink{eG26.128-130}{\color{Ochre}}}{अत्र पञ्चसौवर्णिकेन पलेन षोडश पलानीति पञ्चभिः षोडश गुणिताः सुवर्णा भवन्ति\Dn{} एते सुवर्णाश्चतुर्भिर्हृताश्चतुस्सौवर्णिकपलानि भवन्ति\Dn{} एवं लब्धानि पलानि २०\Dn{}}
\Or{\AtKey{oG26.131}}{\hyperlink{eG26.131}{\color{Ochre}}}{स्वसिद्धान्ते च यदि व्यासार्धमण्डले भुजाफलमिदं लभ्यते तदा तत्कालोत्पन्नकर्णविष्कम्भार्धमण्डले किमिति तत्र महति कर्णप्रमाणेऽल्पीयस्यो [भुजाफलकला] भवन्ति, अल्पकर्णे वह्व्य इति व्यासार्धं गुणकारः [कर्णो भागहारः]\Dn{}}
\LabS{\AtKey{oG26.132}}{उद्देशकः—}
\VerseQs{\AtKey{oG26.133}}{अष्टौ पिटका दृष्टाश्चतुर्दशप्रसृतिकेन मानेन\Dn{}\\\relax अष्टप्रसृतिकमाने पिटकाः के स्युस्तदा वाच्याः\DDn\,१५\DDn{}}
\Or{\AtKey{oG26.134-135}}{\hyperlink{eG26.134-135}{\color{Ochre}}}{न्यासः— ८ १४ ८}
\Or{}{}{लब्धं पिटकाः १४\DDn{} २६-२७\DDn{}}
\Or{\AtKey{oG26.136}}{\hyperlink{eG26.136}{\color{Ochre}}}{कलासवर्णोद्देशप्रदर्शनार्थमार्यापश्चार्धमाह—}
\VerseAs{\AtKey{oG26.137}}{छेदगुणं सच्छेदं परस्परं तत् सवर्णत्वम्\DDn\,२७\DDn{}}
\Or{\AtKey{oG26.138-140}}{\hyperlink{eG26.138-140}{\color{Ochre}}}{\LeafS{123}सह छेदेन वर्तत इति सच्छेदम्\Dn{} किं तत् ? राशिरूपम्\Dn{} अत्र सच्छेदं राशिरूपं विन्यस्यैतदुच्यते— ‘छेदगुणं सच्छेदं परस्परम्’ इति\Dn{} छेदो गुणो यस्य राशिरूपस्य तद्राशिरूपं छेदगुणम्\Dn{} परस्परम् अन्योन्यम् , एकेन राशिच्छेदेनेतरो राशिः सच्छेदो गुण्यते, इतरेणापीतरो [राशिस्तद्वद्विन्यस्तः]\Dn{} तत्सवर्णत्वं, तदेव निर्वर्तितं कर्म सवर्णत्वम्\Dn{} सवर्णकयोर्यथेष्टं संयोगो विश्लेषश्च\Dn{}}
\LabS{\AtKey{oG26.145}}{उद्देशकः—}
\VerseQs{\AtKey{oG26.146}}{अर्धं षष्ठं द्वादशभागं चतुर्थभागसंयुक्तम्\Dn{}\\\relax एकत्र कियद्द्रव्यं निर्देश्यं तत्क्रमेणैव\DDn\,१\DDn{}}
\Or{\AtKey{oG26.147}}{\hyperlink{eG26.147}{\color{Ochre}}}{न्यासः— \Stk{१\\२} \Stk{१\\६} \Stk{१\\१२} \Stk{१\\४}}
\Or{\AtKey{oG26.148-151}}{\hyperlink{eG26.148-151}{\color{Ochre}}}{करणम्— द्वयोः \Stk{१\\२} \Stk{१\\६}, एतौ परस्परच्छेदेन गुणितौ सच्छेदौ राशी \Stk{६\\१२} \Stk{२\\१२}\Dn{} एकत्र \Stk{२\\३}\Dn{} पुनस्तृतीयराशिना स्थापना \Stk{२\\३} \Stk{१\\१२}, प्रक्षिप्तेन [\Stk{३\\४}]\Dn{} एवं चतुर्थराशिना \Stk{३\\४} \Stk{१\\४}, लब्धं रूपकम् १\Dn{}}
\LabS{\AtKey{oG26.152}}{उद्देशकः—}
\VerseQs{\AtKey{oG26.153}}{अर्धं षष्ठं भागं तृतीयकेन सहितं कियद् द्रव्यम्\Dn{}\\\relax अर्धं षष्ठो द्वादशको विंशः सपञ्चभागश्च\DDn\,२\DDn{}}
\Or{\AtKey{oG26.154-156}}{\hyperlink{eG26.154-156}{\color{Ochre}}}{न्यासः— \Stk{१\\२} \Stk{१\\६} \Stk{१\\३}}
\Or{}{}{द्वितीयोद्देशके स्थापना— \Stk{१\\२} \Stk{१\\६} \Stk{१\\१२} \Stk{१\\२०} \Stk{१\\५}}
\Or{}{}{लब्धं पूर्वकरणेनोभयत्रैकराशिकं रूपम् १, १\Dn{}}
\LabS{\AtKey{oG26.157}}{उद्देशकः—}
\VerseQs{\AtKey{oG26.158}}{अर्धं षड्भागोनं पञ्चांशञ्चापि सप्तभागोनम्\Dn{}\\\relax त्र्यंशं पादोनं वा गणयत [गणकाः] कियद् द्रव्यम्\DDn\,३\DDn{}}
\Or{\AtKey{oG26.159-160}}{\hyperlink{eG26.159-160}{\color{Ochre}}}{\LeafS{124}न्यासः~— \Stk{१\\२} \Stk{१\Less{}\\६} \Stk{१\\५} \Stk{१\Less{}\\७} \Stk{१\\३} \Stk{१\Less{}\\४}}
\Or{}{}{लब्धं यथाक्रमेण— \Stk{१\\३} \Stk{२\\३५} \Stk{१\\१२}}
\OrVerse{o-s39}{श्लोकः २८}{विपरीतकर्म}
\Or{\AtKey{oG28.1}}{\hyperlink{eG28.1}{\color{Ochre}}}{प्रतिलोमकरणप्रदर्शनार्थमाह—}
\VerseAs{\AtKey{oG28.2}}{गुणकारा भागहरा भागहरास्ते भवन्ति गुणकाराः\Dn{}\\\relax यः क्षेपः सोऽपचयोऽपचयः क्षेपश्च विपरीते\DDn\,२८\DDn{}}
\Or{\AtKey{oG28.3-6}}{\hyperlink{eG28.3-6}{\color{Ochre}}}{गुणकारा भागहराः, ये गुणकारा आसन् ते प्रतिलोमकर्मणि [भागहारा भवन्ति]\Dn{} भागहरास्ते भवन्ति गुणकाराः, [ये] भागहारास्ते गुणकारा भवन्ति\Dn{} यः क्षेपः सोऽपचयः, पूर्वं यः क्षेपः आसीत् स विलोमकर्मण्यपचयो भवति\Dn{} अपचयः क्षेपश्च, योऽपचयः स क्षेपो विपरीतकर्मणि भवति\Dn{}}
\Or{\AtKey{oG28.7-10}}{\hyperlink{eG28.7-10}{\color{Ochre}}}{अत्र ये उद्देशकास्ते प्रायशः प्रदर्शिताः\Dn{} स्वतन्त्रेऽपि च छायानीतशङ्कोर्घटिकानयनं प्रति व्यासार्धं भागहार आसीदिति गुणकारः, लम्बको गुणकार आसीदिति भागहारः\Dn{} तत्रोत्तरगोले [क्षितिज्या क्षिपे]दित्यपनीयते, दक्षिणगोलेऽपनयेदिति प्रक्षिप्यते\Dn{} ततो विपरीतत्वादेव व्यासार्धं गुणकारः, स्वाहोरात्रार्धं भागहारः\Dn{}}
\Or{\AtKey{oG28.11-13}}{\hyperlink{eG28.11-13}{\color{Ochre}}}{लब्धज्या विपरीतकर्मणैव काष्ठीक्रियते\Dn{} तस्मिन् काष्ठे उत्तरगोले चरप्राणाः प्रक्षिप्यन्ते विशोधितत्वाद् , दक्षिणगोले विशोध्यन्ते क्षिप्तत्वादित्यादि\Dn{} एवं सर्वत्र स्वतन्त्रे विपरीतकर्म नियोज्यम्\Dn{}}
\Or{\AtKey{oG28.14}}{\hyperlink{eG28.14}{\color{Ochre}}}{अन्यत्राप्युद्देशकः—}
\VerseQs{\AtKey{oG28.15}}{द्विगुणं रूपसमेतं पञ्चविभक्तं त्रिताडितं भूयः\Dn{}\\\relax द्व्यूनं सप्तविभक्तं लब्धं रूपं कियद् भवेत् पूर्वम्\DDn\,१\DDn{}}
\Or{\AtKey{oG28.16}}{\hyperlink{eG28.16}{\color{Ochre}}}{\LeafS{125}न्यासः— २ गु, १ क्षे, ५ हा, ३ गु, २ ऊ, ७ हा, सप्तभिर्भागलब्धं रूपकम् १\Dn{}}
\Or{\AtKey{oG28.17}}{\hyperlink{eG28.17}{\color{Ochre}}}{करणमेतत्— लब्धं रूपं १, सप्तभिर्गुणितं जातं ७, द्वाभ्यां युक्तं ९, त्रिभिर्भक्तं ३, पञ्चगुणम् १५, एकोनं १४, दलितं लब्धम् ७\Dn{}}
\LabS{\AtKey{oG28.18}}{उद्देशकः—}
\VerseQs{\AtKey{oG28.19}}{त्रिगुणं रूपविहीनं दलितं द्वाभ्यां समन्वितं भूयः\Dn{}\\\relax भक्तं त्रिभिस्तु तस्मात् द्विकहीनं किं भवेद्रूपम्\DDn\,२\DDn{}}
\Or{\AtKey{oG28.20-21}}{\hyperlink{eG28.20-21}{\color{Ochre}}}{न्यासः—३ गु, १ ऊ, २ हा, २ क्षे, ३ हा, २ ऊ, लब्धं रूपम् १\Dn{}}
\Or{}{}{पूर्ववदागतम् ५\DDn\,२८\DDn{}}
\OrVerse{o-s40}{श्लोकः २९}{गच्छधनानयनम्}
\Or{\AtKey{oG29.1}}{\hyperlink{eG29.1}{\color{Ochre}}}{राश्यूनक्रमसङ्कलितानयनमाह—}
\VerseAs{\AtKey{oG29.2}}{राश्यूनं राश्यूनं गच्छधनं पिण्डितं पृथक्त्वेन\Dn{}\\\relax व्येकेन पदेन हृतं सर्वधनं तद् भवत्येवम्\DDn\,२९\DDn{}}
\Or{\AtKey{oG29.3-7}}{\hyperlink{eG29.3-7}{\color{Ochre}}}{राशिना ऊनं राश्यूनम्\Dn{} [राश्यूनं] राश्यूनमित्यनया वीप्सयाऽनन्त्यं गणितकर्म प्रदर्शयति\Dn{} गच्छः पदं पर्यवसानमिति पर्यायाः\Dn{} गच्छस्य धनं गच्छधनं, पदधनम्\Dn{} राश्यूनन्यायेन यावत्पदं तद् गच्छधनमुच्यते\Dn{}}
\Or{\AtKey{oG29.8-12}}{\hyperlink{eG29.8-12}{\color{Ochre}}}{पिण्डितं पृथक्त्वेन\Dn{} पिण्डितमेकत्र कृतम्\Dn{} पृथक्त्वेनेति राश्यूनक्रमलब्धपदानामविनष्टस्थापनां प्रदर्शयति\Dn{} अविनष्टस्थापनाप्रयोजनं च सर्वधनं च सर्वधनादविनष्टस्थापितपदधनेऽपनीते पृथक् पृथक् पदानां धनानि भवन्ति\Dn{} यदि केवलं सर्वधनपरिज्ञानमात्रमेव स्यात्तदा पृथक्त्वेनेत्यनर्थकं स्यात्, यस्मादपृथक्करणेऽपि सर्वधनस्य सिद्धत्वात्\Dn{}}
\Or{\AtKey{oG29.13-17}}{\hyperlink{eG29.13-17}{\color{Ochre}}}{विगतम् एकं व्येकं, तेन व्येकेन, तेन पदेन च\Dn{} व्येकैः पदैरिति बहुवचनेनात्र भवितव्यम्\Dn{} नैष दोषः\Dn{} पदजातिमङ्गीकृत्य “जात्याख्यायामेकस्मिन् बहुवचनमन्यतरस्याम्” इत्येकवचनं कृतम्\Dn{} \LeafS{126}तेन योऽर्थः व्येकैः पदैरिति स एवार्थो व्येकेन पदेनेत्यवगम्यते\Dn{}}
\Or{\AtKey{oG29.18-20}}{\hyperlink{eG29.18-20}{\color{Ochre}}}{हृतं भक्तम्\Dn{} सर्वधनं, सर्वेषां पदानां यथाक्रमेण धनमेकत्र तत् सर्वधनमुच्यते\Dn{} तद् भवत्येवं, यदेवं कृते कर्मणि तत् सर्वधनं भवति\Dn{}}
\LabS{\AtKey{oG29.21}}{उद्देशकः—}
\VerseQs{\AtKey{oG29.22}}{मत्तामत्तकरेणुविक्करचिता यूथा गजानां वने\\\relax एकापायचयेन [येऽत्र] गणितास्त्रिंशद्रसानां कृतिः\Dn{}\\\relax सप्तानामपि सैव चैकसहिता नागाग्रमागण्यतां\\\relax यूथानां च पृथक् पृथक्त्वगणितं निर्वर्ण्यतां तत्त्वतः\DDn\,१\DDn{}}
\Or{\AtKey{oG29.23}}{\hyperlink{eG29.23}{\color{Ochre}}}{न्यासः— ३०, ३६, ४९, ५०\Dn{}}
\Or{\AtKey{oG29.24-27}}{\hyperlink{eG29.24-27}{\color{Ochre}}}{करणम्—एतानि धनान्यविनष्टानि एकत्र १६५\Dn{} व्येकं पदम् ३\Dn{} अनेन लब्धं सर्वधनम् ५५\Dn{} एतस्मात् प्रथमपदमपास्य मत्ताग्रं २५, द्वितीयमपास्यामत्तसङ्ख्या १९, तृतीयमपास्य करेणुसङ्ख्या ६, चतुर्थमपास्य विक्कसङ्ख्या ५\Dn{}}
\LabS{\AtKey{oG29.28}}{उद्देशकः—}
\VerseQs{\AtKey{oG29.29}}{नागाश्वाजखरोष्ट्रवेसरगवामेकैकहीनाः क्रमात्\\\relax अष्टाविंशतिरेकहीनगणिता रूपोनमन्त्यं पुनः\Dn{}\\\relax तेषां सर्वधनं पृथक् च नियमाद् वाच्यं त्वया निश्चितं\\\relax कृत्स्नं चार्यभटप्रणीतगणितं दृष्टं गुरोरन्तिके\DDn\,२\DDn{}}
\Or{\AtKey{oG29.30-32}}{\hyperlink{eG29.30-32}{\color{Ochre}}}{न्यासः— २८, २७, २६, २५, २४, २३, २१\Dn{} लब्धं सर्वधनम् २९\Dn{} पृथक् पृथक् १, २, ३, ४, ५, ६, ८\DDn\,२९\DDn{}}
\OrVerse{o-s41}{श्लोकः ३०}{गुलिकामूल्यम्}
\Or{\AtKey{oG30.1}}{\hyperlink{eG30.1}{\color{Ochre}}}{\LeafS{127}समकरणोद्देशकप्रदर्शनार्थमाह—}
\VerseAs{\AtKey{oG30.2}}{गुलिकान्तरेण विभजेद् द्वयोः पुरुषयोस्तु रूपकविशेषम्\Dn{}\\\relax लब्धं गुलिकामूल्यं यद्यर्थकृतं भवति तुल्यम्\DDn\,३०\DDn{}}
\Or{\AtKey{oG30.3-6}}{\hyperlink{eG30.3-6}{\color{Ochre}}}{गुलिकाशब्देनाविज्ञातमूल्यवस्त्वभिधीयते\Dn{} गुलिकानामन्तरं गुलिकान्तरं तेन गुलिकान्तरेण, अविज्ञातमूल्यवस्तूनामन्तरेणेत्यर्थः\Dn{} विभजेत् द्वयोः पुरुषयोस्तु रूपकविशेषम्\Dn{} द्वयोरित्यनेन द्वयोरेवेदं कर्म न त्र्यादीनामित्येतत् प्रदर्शयति\Dn{} रूपकविशेषमित्यनेन च निर्ज्ञातसङ्ख्यं धनं परिगृह्यते\Dn{} रूपकं दीनारादिकम्\Dn{} लब्धं गुलिकामूल्यम्, यदत्र लब्धं तत् गुलिकामूल्यम्\Dn{} यद्यर्थकृतं भवति तुल्यं, येनार्थेन कृतं तत्तुल्यं सदृशं भवति\Dn{}}
\LabS{\AtKey{oG30.11}}{उद्देशकः—}
\VerseQs{\AtKey{oG30.12}}{अश्वा लक्षणयुक्ता वणिजो नित्यं बलान्विताः सप्त\Dn{}\\\relax प्रथमस्य मया दृष्टं द्रव्यशतं चैव हस्तगतम्\DDn{}}
\VerseQs{\AtKey{oG30.13}}{नव तुरगा निर्दिष्टा द्रव्याशीतिर्धनं द्वितीयस्य\Dn{}\\\relax वाच्यं घोटकमूल्यं तुल्यार्घेणैव तुल्यधनौ\DDn\,१\DDn{}}
\Or{\AtKey{oG30.14}}{\hyperlink{eG30.14}{\color{Ochre}}}{न्यासः— \Stk{७\\९} \Stk{१००\\८०}}
\Or{\AtKey{oG30.15-16}}{\hyperlink{eG30.15-16}{\color{Ochre}}}{करणम्— गुलिकान्तरं २, रूपकविशेषम् २०, एतद्गुलिकान्तरेण विभक्तं घोटकस्यैकस्य मूल्यद्रव्यं दश १०\Dn{} अनेनार्घेण प्रथमस्य घोटकानां मूल्यं ७०, द्वितीयस्य ९०, [स्व]स्वहस्तगतेनानेन [च] गतौ तुल्यधनौ १७० उभयोरपि\Dn{}}
\LabS{\AtKey{oG30.17}}{उद्देशकः—}
\VerseQs{\AtKey{oG30.18}}{कुङ्कुमपलानि चाष्टावेकस्य धनस्य रूपका नवतिः\Dn{}\\\relax द्वादश पलानि विद्यादन्यस्य धनस्य रूपकास्त्रिंशत्\DDn{}}
\VerseQs{\AtKey{oG30.19}}{\LeafS{128}तुल्यार्घेण च क्रीतं कुङ्कुमं द्वाभ्यां कियत् पलार्घेण\Dn{}\\\relax इच्छामि तत्र बोद्धुं मूल्यं वित्तं च तुल्यमेव तयोः\DDn\,२\DDn{}}
\Or{\AtKey{oG30.20-22}}{\hyperlink{eG30.20-22}{\color{Ochre}}}{न्यासः— \Stk{८\\१२} \Stk{९०\\३०}}
\Or{}{}{लब्धं पूर्ववत् कुङ्कुमपलस्यैकस्य मूल्यम् १५\Dn{} तुल्यधनम् २१० उभयोः\Dn{}}
\Or{\AtKey{oG30.23-26}}{\hyperlink{eG30.23-26}{\color{Ochre}}}{एत एव गुलिका अज्ञातप्रमाणा यावत्तावन्त उच्यन्ते, रूपका एव तत्रापि\Dn{} यावत्तावत्संज्ञयापि उद्देशका अभिधीयन्ते\Dn{} तद्यथा—}
\Or{}{}{[उद्देशकः]}
\Or{\AtKey{oG30.27}}{\hyperlink{eG30.27}{\color{Ochre}}}{सप्त यावत्तावत् सप्त च रूपकाः समा द्वयोर्यावत्तावतोर्द्वादशानां [च] रूपकाणां, कियन्तो यावत्तावत्प्रमाणाः\DDn\,३\DDn{}}
\Or{\AtKey{oG30.28}}{\hyperlink{eG30.28}{\color{Ochre}}}{न्यासः— \Stk{७\\२} \Stk{७\\१२}}
\Or{\AtKey{oG30.29-33}}{\hyperlink{eG30.29-33}{\color{Ochre}}}{करणम्— पूर्ववद् गुलिकानां यावत्तावतां विशेषः उपरि शुद्धे ५\Dn{} अधः शुद्धे रूपकविशेषः ५\Dn{} यावत्तावद्विशेषेण रूपकविशेषस्य भागलब्धं यावत्तावत्प्रमाणम् १\Dn{} एतेन यावत्तावत्प्रमाणेन यावत्तावन्तो गुलिका जाताः क्रमेण ७, २; स्वान् स्वान् रूपान् प्रक्षिप्य समाः\Dn{} प्रथमस्य १४, द्वितीयस्य तदेव १४\Dn{}}
\LabS{\AtKey{oG30.34}}{उद्देशक :—}
\VerseQs{\AtKey{oG30.35}}{नव गुलिकाः सप्त [च] रूपकास्समास्त्रयाणां [तु] गुलिकानाम्\Dn{}\\\relax त्रयोदशानां च रूपकाणां तदा किं गुलिकामूल्यम्\DDn\,४\DDn{}}
\Or{\AtKey{oG30.36-37}}{\hyperlink{eG30.36-37}{\color{Ochre}}}{न्यासः— \Stk{९\\३} \Stk{७\\१३}}
\Or{}{}{लब्धं गुलिकामूल्यम् १\Dn{}}
\Or{\AtKey{oG30.38-39}}{\hyperlink{eG30.38-39}{\color{Ochre}}}{यदा पुनः रूपकाः शोध्या भवन्ति तदा—}
\Or{}{}{उद्देशकः—}
\VerseQs{\AtKey{oG30.40}}{नव गुलिका रूपकाश्चतुर्विंशतिः ऋणं द्वे गुलिके [च]\Dn{}\\\relax अष्टादश रूपकास्समाः [कथय] किं गुलिकामूल्यम्\DDn\,५\DDn{}}
\Or{\AtKey{oG30.41-43}}{\hyperlink{eG30.41-43}{\color{Ochre}}}{\LeafS{129}न्यासः— \Stk{९\\२} \Stk{२४\Less{}\\१८}}
\Or{}{}{अत्र गुलिका उपरि शुद्ध्यन्ते, रूपका अधः शोध्या न शुद्ध्यन्ति\Dn{} ततः—}
\VerseQs{\AtKey{oG30.44}}{सोज्झं भूणारधणं अणं अणदो नयमदो नयमदो सोज्झम्\Dn{}\\\relax विपरीते साधणए सोज्झं वा किं व गुहोळं\DDn{}}
\Or{\AtKey{oG30.45-47}}{\hyperlink{eG30.45-47}{\color{Ochre}}}{अत्र गुलिका उपरि शोध्या गुलिकाभ्यः शुद्ध्यन्ते; अधःशोध्या रूपका न, शोध्यत्वाच्च विपरीतं प्रक्षिप्यन्ते\Dn{} प्रक्षिप्ते सति जाताः ४२\Dn{} गुलिकाविशेषैः सप्तभिर्भागलब्धं षट् ६\Dn{} [प्रथमस्य यावत्ता]वत्प्रमाणं ९, षड्गुणितं ५४, ऋणगतरूपकाश्चतुर्विंशतिः शुद्धाः शेषं त्रिंशत् ३०\Dn{} [ द्वितीयस्य ] द्वे गुलिके षड्भिर्गुणिते १२, अष्टादशयुक्ते ३०\Dn{} एवं समधनाः\Dn{}}
\Or{\AtKey{oG30.51}}{\hyperlink{eG30.51}{\color{Ochre}}}{समकरणेषु [एवं] सर्वत्र योज्यम्\DDn\,३०\DDn{}}
\OrVerse{o-s42}{श्लोकः ३१}{ग्रहयोगकालः}
\Or{\AtKey{oG31.1}}{\hyperlink{eG31.1}{\color{Ochre}}}{योगकालानयनार्थमाह—}
\VerseAs{\AtKey{oG31.2}}{भक्ते विलोमविवरे गतियोगेनानुलोमविवरे द्वौ\Dn{}\\\relax गत्यन्तरेण लब्धौ द्वियोगकालावतीतैष्यौ\DDn\,३१\DDn{}}
\Or{\AtKey{oG31.3-6}}{\hyperlink{eG31.3-6}{\color{Ochre}}}{\LeafS{130}भक्ते, हृते\Dn{} विलोमविवरे, एको गच्छति अपरस्तत्प्रतिमुखं प्रत्यागच्छति तद्विलोमविवरम् , अनुलोमगतेर्विलोमगतेश्चान्तरमिति\Dn{} अत्रानुलोमशब्दो लुप्तनिर्दिष्टः प्रत्येतव्यः\Dn{} अथवा विलोमविवरमेवंप्रकारमेव परिगृह्यते, यदि द्वावपि विलोमगती स्यातां, तदाऽनुलोमविवरमेव स्यात्\Dn{}}
\Or{\AtKey{oG31.7-10}}{\hyperlink{eG31.7-10}{\color{Ochre}}}{तस्मिन् विलोमविवरे भक्ते\Dn{} केनेत्याह—गतियोगेन\Dn{} गत्योर्योगः गतियोगः, तेन गतियोगेन\Dn{} अनुलोमविवरे, अनुलोमगत्योर्विवरं अनुलोमविवरम्\Dn{} द्वौ इति द्वयोः प्रतिलोमानुलोमयोगकालयोः परमंशं करोति\Dn{} गत्यन्तरेण, गत्योरन्तरं [गत्यन्तरं] गतिविशेषः, तेन गत्यन्तरेण\Dn{}}
\Or{\AtKey{oG31.13-15}}{\hyperlink{eG31.13-15}{\color{Ochre}}}{लब्धौ द्वियोगकालौ, द्वयोर्योगः द्वियोगः, द्वियोगस्य कालौ द्वियोगकालौ\Dn{} अतीतैष्यौ अतीतश्च एष्यश्च अतीतैष्यौ\Dn{} अतीतः अतिक्रान्तः, एष्यो भावि\Dn{}}
\Or{\AtKey{oG31.16-20}}{\hyperlink{eG31.16-20}{\color{Ochre}}}{तद्यथा—यदैको ग्रहः पुरस्तात् स्थितो वक्री, [अन्यः] पश्चादवस्थितश्चारेण गच्छति, तयोरन्तराललिप्ता विलोमविवरम्\Dn{} तत्रैकस्यानुलोमचारिणः, अपरस्य प्रतिलोममागच्छतोऽल्पेन कालेन योगो भविष्यतीति तयोर्भुक्तियोगेन भागो ह्रियते, यस्मात्तावानेव तयोराह्निको भोगः\Dn{} तेन त्रैराशिकं क्रियते— यद्यनेनाह्निकेन भोगेनैको दिवसो लभ्यते, तदाऽनेन विलोमविवरेण किमिति\Dn{} दिवसा घटिका वा लभ्यन्ते\Dn{} तावान् कालः अतिक्रान्ते योगेऽतीतः, भाविनि योगे एष्यः\Dn{}}
\Or{\AtKey{oG31.21-23}}{\hyperlink{eG31.21-23}{\color{Ochre}}}{तत्र समलिप्ताविधानं भुक्त्या त्रैराशिकम्— यदि षष्ट्या घटिकाभिः ग्रहस्फुटगतिर्लभ्यते, तदा विलोमोत्पन्नघटिकाभिः का भुक्तिरिति लब्धमनुलोमगतौ ग्रहे प्रक्षिप्यते विलोमगतेरपनीयते\Dn{} एवं तौ समलिप्तौ ग्रहाविष्टकालसम्भवौ भवतः\Dn{} अथ वक्रगतिः पश्चादवतिष्ठते, पुरस्तादनुलोमगतिस्तदा लब्धं फलं वक्रगतौ प्रक्षिप्यतेऽतिक्रान्तत्वात् , अनुलोमगतेर्विशोध्यतेऽतिक्रान्तत्वादेव\Dn{}}
\Or{\AtKey{oG31.24-26}}{\hyperlink{eG31.24-26}{\color{Ochre}}}{यदा पुनरनुलोमगती एतौ भवतस्तदा भुक्तिविशेषेणानुलोमविवरस्य भागः, यस्माद् भुक्तिविशेषतुल्यमाह्निकं गत्यन्तरं तयोः\Dn{} ततोऽनेन गत्यन्तरेण भुक्तिविशेषेण जनितेन षष्टिर्नाड्य उपलभ्यन्ते तदा अनुलोमविवरेण किमिति घटिका लभ्यन्ते\Dn{} ताभिश्च ग्रहस्फुटभुक्त्या सह त्रैराशिकम्— यदि षष्ट्या स्फुटभुक्तिर्लभ्यते, आभिर्घटिकाभिः किमिति\Dn{}}
\Or{\AtKey{oG31.27-30}}{\hyperlink{eG31.27-30}{\color{Ochre}}}{लब्धं शीघ्रगतौ पश्चाद् व्यवस्थिते उभयमुभयत्र स्वं स्वं प्रक्षिप्यते\Dn{} शीघ्रगतौ पुरःस्थिते तदुभयमुभयस्मादपनीयते\Dn{} एवं द्वियोगकालावतीतैष्यौ भवतः\Dn{} यदा च द्वावपि वक्रगती भवतस्तदाप्येवमेव कर्म\Dn{} \LeafS{131}इदमेव कर्मास्माभिः कर्मनिबन्धे उक्तम्—}
\VerseQs{\AtKey{oG31.32}}{ग्रहयोरन्तरं भाज्यं प्रतिलोमानुलोमयोः\Dn{}\\\relax भुक्तियोगेन वाऽन्यत्र भोगविश्लेषसङ्ख्यया\DDn{}}
\VerseQs{\AtKey{oG31.33}}{दिनादिर्लभ्यते कालो योगिनां योगकारकः\Dn{}\\\relax भुक्तेरनेकरूपत्वात् स्थूलः कालः स गम्यते\DDn{}}
\Or{\AtKey{oG31.34-35}}{\hyperlink{eG31.34-35}{\color{Ochre}}}{समलिप्तावतो युक्त्या कुर्यात्तन्त्रस्य वेदिता\Dn{}}
\Or{}{}{सोपदेशाद् गुरोर्नित्यमभ्यासाद्वाऽवगम्यते\DDn{}}
\Or{}{}{इति\Dn{}}
\Or{\AtKey{oG31.36}}{\hyperlink{eG31.36}{\color{Ochre}}}{सूर्याचन्द्रमसोरपि—}
\VerseQs{\AtKey{oG31.37}}{गन्तव्ययाततिथिशेषहते रवीन्द्वोर्भुक्ती क्रमेण दिनभुक्तिविशेषभक्ते\Dn{}\\\relax लब्धेन युक्तरहितौ शशितिग्मरश्मी ज्ञेयौ समौ सकललोकविधानहेतू\DDn{}}
\Or{\AtKey{oG31.38}}{\hyperlink{eG31.38}{\color{Ochre}}}{लौकिकगणितेऽप्युद्देशकः—}
\VerseQs{\AtKey{oG31.39}}{सार्धं योजनमेको वलभीतो यात्यसौ दिनेनैव\Dn{}\\\relax आगच्छति हरुकच्छात् पादयुतं योजनं ह्यपरः\DDn{}}
\VerseQs{\AtKey{oG31.40}}{अन्तरमनयोर्दृष्टं त्वष्टादश योजनानि पथिकेन\Dn{}\\\relax वाच्यं योगः कियता कालेनाभूत्तयोर्गणक\DDn\,१\DDn{}}
\Or{\AtKey{oG31.41}}{\hyperlink{eG31.41}{\color{Ochre}}}{न्यासः—वलभीप्रस्थितस्य [गतिः] \Stk{३\\२}, हरुकच्छादागच्छतः [गतिः] \Stk{५\\४}, तयोर्विलोमविवरम् १८\Dn{}}
\Or{\AtKey{oG31.42-43}}{\hyperlink{eG31.42-43}{\color{Ochre}}}{करणम्— अनयोर्गतियोगः \Stk{११\\४}\Dn{} अनेन विलोमविवरस्य भागलब्धं दिवसाः ६, दिवसभागाश्च \Stk{६\\११}\Dn{}}
\Or{\AtKey{oG31.44}}{\hyperlink{eG31.44}{\color{Ochre}}}{अनुलोमविवरोद्देशकः—}
\VerseQs{\AtKey{oG31.45}}{वलभीतो याति नरो गङ्गां दिवसेन योजनं सार्धम्\Dn{}\\\relax अपरस्त्रिभागहीनं शिवभागपुरात् तदा याति\Dn{}\\\relax अष्टौ त्रिगुणानि तयोरन्तरमुक्तं च योजनानि बुधैः\Dn{}\\\relax एकेन पथा यातौ कियता कालेन संयुक्तौ\DDn\,२\DDn{}}
\Or{\AtKey{oG31.46}}{\hyperlink{eG31.46}{\color{Ochre}}}{\LeafS{132}न्यासः— वलभीप्रस्थितस्य गतिः \Stk{३\\२}, शिवभागपुरप्रस्थितस्य गतिः \Stk{२\\३}, अनुलोमविवरं २४\Dn{}}
\Or{\AtKey{oG31.47-48}}{\hyperlink{eG31.47-48}{\color{Ochre}}}{करणम्— एतयोर्गतिविशेषः \Stk{५\\६}, अनुलोमविवरम् २४\Dn{} अस्य गतिविशेषेण भागलब्धं दिवसाः २८, दिवसभागाश्च \Stk{४\\५}\DDn\,३१\DDn{}}
\OrVerse{o-s43}{श्लोकौ ३२, ३३}{कुट्टाकारः}
\Or{\AtKey{oG32.1-2}}{\hyperlink{eG32.1-2}{\color{Ochre}}}{इदानीं कुट्टाकारगणितमभिधीयते\Dn{} तत्रार्यासूत्रद्वयम्—}
\VerseAs{\AtKey{oG32.3}}{अधिकाग्रभागहारं छिन्द्यादूनाग्रभागहारेण\Dn{}\\\relax शेषपरस्परभक्तं मतिगुणमग्रान्तरे क्षिप्तम्\DDn\,३२\DDn{}}
\VerseAs{\AtKey{oG32.4}}{अधउपरिगुणितमन्त्ययुगूनाग्रच्छेदभाजिते शेषम्\Dn{}\\\relax अधिकाग्रच्छेदगुणं द्विच्छेदाग्रमधिकाग्रयुतम्\DDn\,३३\DDn{}}
\Or{\AtKey{oG32.5-9}}{\hyperlink{eG32.5-9}{\color{Ochre}}}{अधिकाग्रभागहारं छिन्द्यात्\Dn{} अग्रं शेषः\Dn{} अधिकाग्रं यस्य सोऽयमधिकाग्रः\Dn{} अधिकाग्रश्चासौ भागहारश्च अधिकाग्रभागहारः\Dn{} तं अधिकाग्रभागहारम् , छिन्द्यात् विभजेदित्यर्थः\Dn{}}
\Or{\AtKey{oG32.10-14}}{\hyperlink{eG32.10-14}{\color{Ochre}}}{केनेत्याह—ऊनाग्रभागहारेण\Dn{} शेषपरस्परभक्तम्\Dn{} लब्धेन नास्ति प्रयोजनम्, शेषेण सह कर्म क्रियते\Dn{} परस्परेण भक्तं परस्परभक्तं, इतरेतरभक्तमित्यर्थः\Dn{} शेषेण सह परस्परभक्तं शेषपरस्परभक्तम्\Dn{}}
\Or{\AtKey{oG32.15-18}}{\hyperlink{eG32.15-18}{\color{Ochre}}}{मतिगुणं, स्वबुद्धिगुणमित्यर्थः\Dn{} कथं पुनः स्वबुद्धिगुणः क्रियते ? अयं राशिः केन गुणितमिदमग्रान्तरं प्रक्षिप्य विशोध्य वा अस्य राशेः शुद्धं भागं दास्यतीति\Dn{} अग्रान्तरे क्षिप्तम्\Dn{} समेषु क्षिप्तं विषमेषु शोध्यमिति सम्प्रदायाविच्छेदाद् व्याख्यायते\Dn{}}
\Or{\AtKey{oG32.19-22}}{\hyperlink{eG32.19-22}{\color{Ochre}}}{एवं परस्परेण लब्धानि पदान्यवस्थाप्य, मतिश्चाधः, पश्चिमलब्धं च मत्या अधः\Dn{} अधउपरिगुणितम् , अधःस्थितेन राशिना उपरिराशिर्गुणितः\Dn{} अन्त्ययुक् , अन्त्येन राशिना पश्चिमलब्धेन सहितः\Dn{} एवं भूयो भूयः कर्म यावत् कर्मपरिसमाप्तिमिति\Dn{}}
\Or{\AtKey{oG32.23-27}}{\hyperlink{eG32.23-27}{\color{Ochre}}}{ऊनाग्रच्छेदभाजिते शेषम्, ऊनाग्रस्य यच्छेदं तेन भाजिते शेषं, तेन ऊनाग्रच्छेदेन पूर्वगणितकर्मणा निष्पन्नराशेर्विभक्तशेषं परिगृह्यते\Dn{} अधिकाग्रच्छेदगुणम् , अधिकाग्रच्छेदेन अभ्यस्तम्\Dn{} द्विच्छेदाग्रं, द्वयोश्छेदयोरग्रम् , अग्रं सङ्ख्या\Dn{} \LeafS{133}अधिकाग्रयुतम् , अधिकाग्रेण युतम् अधिकाग्रयुतम्\Dn{} एतदुक्तं भवति— ऊनाग्रच्छेदभाजिते शेषम् अधिकाग्रच्छेदेनाभ्यस्तमधिकाग्रसहितं तद्द्वयोरपि छेदयोर्भाज्यराशिर्भवतीति\Dn{}}
\Or{\AtKey{oG32.28-30}}{\hyperlink{eG32.28-30}{\color{Ochre}}}{एवं साग्रकुट्टाकारो व्याख्यातः\Dn{} निरग्रकुट्टाकारोऽप्युत्तरत्र वक्ष्यति\Dn{}}
\Or{}{}{उद्देशकः—}
\VerseQs{\AtKey{oG32.31}}{पञ्चभिरेकं रूपं द्वे रूपे चैव सप्तभागेन\Dn{}\\\relax अवशिष्यते तु राशिर्विगण्यतां तत्र का सङ्ख्या\DDn\,१\DDn{}}
\Or{\AtKey{oG32.32-34}}{\hyperlink{eG32.32-34}{\color{Ochre}}}{न्यासः— \Stk{१\\५} \Stk{२\\७}}
\Or{}{}{करणम्— अधिकाग्रच्छेदं सप्त ७, ऊनाग्रच्छेदेन पञ्चकेन ५, भाजिते शेषमुपरि द्वौ २ अधः पञ्च ५\Dn{} अल्पो राशिरित्यत्रैव मतिः कल्प्यते\Dn{}}
\Or{\AtKey{oG32.35-38}}{\hyperlink{eG32.35-38}{\color{Ochre}}}{अयं [उपरि]राशिः केन गुणितः रूपमग्रान्तरं प्रक्षिप्य पञ्चभिः शुद्धं भागं दास्यतीति लब्धा मतिः द्वे रूपे\Dn{} भागलब्धम् एकम् १, शेषम् ०\Dn{} अस्य स्थापना \Stk{२\\१}\Dn{} तृतीयपदस्यासम्भवाद् एतदेव सञ्जातम्\Dn{} ऊनाग्रच्छेदभाजिते शेषम् २, अधिकाग्रच्छेदेन सप्तकेन गुणितं जातम् १४, अधिकाग्र[२]सहितम् १६\Dn{} एतदेव द्विच्छेदाग्रम्\Dn{} अयमेव राशिः पञ्चभिर्भागं ह्रियमाणः एकाग्रः, सप्तभिर्द्व्यग्र इति\Dn{}}
\LabS{\AtKey{oG32.42}}{उद्देशकः—}
\VerseQs{\AtKey{oG32.43}}{द्वादशभिः पञ्चाग्रः सप्ताग्रः स च पुनर्मया दृष्टः\Dn{}\\\relax एकत्रिंशद्भक्तः कोऽसौ राशिर्भवेदेकः\DDn\,२\DDn{}}
\Or{\AtKey{oG32.44-47}}{\hyperlink{eG32.44-47}{\color{Ochre}}}{न्यासः— \Stk{५\\१२} \Stk{७\\३१}}
\Or{}{}{करणम्— ‘अधिकाग्रभागहारं छिन्द्यादूनाग्रभागहारेण’ इति शेषमुपरि सप्त, अधो द्वादश\Dn{} एतयोः परस्परभक्ते लब्धमेकं, पुनरेकमेव, शेषमुपरि द्वौ अधः पञ्च\Dn{} अत्र मतिः\Dn{} समानि पदानीति अयं राशिः केन गुणितः रूपद्वयमग्रान्तरं प्रक्षिप्य पञ्चभिः शुद्धं भागं दास्यतीति लब्धं रूपं चतुष्कं मतिः\Dn{} \LeafS{134}तां पूर्वलब्धस्याधो व्यवस्थापयेत्\Dn{} भागलब्धं च रूपद्वयमित्येवं लब्धमधो व्यवस्थाप्यः\Dn{}}
\Or{\AtKey{oG32.51-52}}{\hyperlink{eG32.51-52}{\color{Ochre}}}{‘अधउपरिगुणितमन्त्ययुगि’त्यनेन न्यायेन लब्धं १०\Dn{} एतदेव ‘ऊनाग्रच्छेदभाजिते शेषम् अधिकाग्रच्छेदगुणं’ जातं ३१०, ‘अधिकाग्रयुतं द्विच्छेदाग्रं’ तच्चेदम् ३१७\Dn{}}
\LabS{\AtKey{oG32.53}}{उद्देशकः—}
\VerseQs{\AtKey{oG32.54}}{अष्टाभिः पञ्चाग्रः चतुरग्रः कीर्तितो नवभिरेव\Dn{}\\\relax सप्तभिरेकाग्रोऽसौ विगण्यतां को भवेद्राशिः\DDn\,३\DDn{}}
\Or{\AtKey{oG32.55-56}}{\hyperlink{eG32.55-56}{\color{Ochre}}}{न्यासः— \Stk{५\\८} \Stk{४\\९} \Stk{१\\७}}
\Or{}{}{करणम्—\Stk{५\\८} \Stk{४\\९}. एतयोः कुट्टाकारेण [लब्धं] रूपं १, राशिश्च त्रयोदश\Dn{} अत्र छेदयोरभ्यासो भागहार इति स्थापना \Stk{१३\\७२} \Stk{१\\७}\Dn{} एतयोः पूर्ववल्लब्धो राशिः ८५\Dn{} अयं राशिरष्टाभिर्भागं ह्रियमाणः पञ्चाग्रः, नवभिश्चतुरग्रः, सप्तभिरेकाग्र इति\Dn{}}
\LabS{\AtKey{oG32.60}}{उद्देशकः—}
\VerseQs{\AtKey{oG32.61}}{द्व्याद्यैः षट्पर्यन्तैरेकाग्रः योऽवशिष्यते राशिः\Dn{}\\\relax सप्तभिरेव स शुद्धो वद शीघ्रं को भवेद् गणक\DDn\,४\DDn{}}
\Or{\AtKey{oG32.62-65}}{\hyperlink{eG32.62-65}{\color{Ochre}}}{न्यासः— \Stk{१\\२} \Stk{१\\३} \Stk{१\\४} \Stk{१\\५} \Stk{१\\६} \Stk{०\\७}}
\Or{}{}{अत्रेच्छयाऽधिकाग्रो राशिः परिकल्पनीयः\Dn{} लब्धं पूर्ववद्राशिप्रमाणम् ३०१\Dn{} एवं साग्रकुट्टाकारो व्याख्यातः\Dn{}}
\Or{\AtKey{oG32.66}}{\hyperlink{eG32.66}{\color{Ochre}}}{\LeafS{135}इदानीं त एव सूत्रे निरग्रकुट्टकार्थं व्याख्यास्यामः\Dn{} अधिकाग्रभागहारं छिन्द्यात् अपवर्तयेदित्यर्थः\Dn{} केनेत्याह—ऊनाग्रभागहारेण\Dn{} अग्रं सङ्ख्या, ऊनं च तदग्रं च ऊनाग्रं, ऊनाग्रं च तद् भागहारश्च स ऊनाग्रभागहारः, तेन ऊनाग्रभागहारेण, अपवर्तयेदित्यर्थः\Dn{} यथैकविंशतिः सप्तभिरपवर्त्यते\Dn{} येन भागहारोऽपवर्तितः तेनैव भाज्योऽप्यपवर्तनीयः\Dn{} कथमिदमवगम्यते येनैव भागहारोऽपवर्तितस्तेनैव भाज्योऽप्यपवर्तनीय इति ? सम्प्रदायाविच्छेदात्\Dn{} अथवा न्याय एषः, अपवर्तितस्य भागहारस्यापवर्तितेनैव भाज्येन भवितव्यमिति, यथा सप्तभिरेकविंशतिर्भागाः अपवर्तिताः त्रिभागाः\Dn{} अथवा भागहारस्यापवर्तनं ब्रुवता आचार्येण भाज्यस्याप्यपवर्तनमभिहितमेव\Dn{} कुतः ? भागहारभाज्ययोः सहचारित्वात्\Dn{} यथा स्थलानि परिमृज्यन्तामित्युक्ते सरकाण्यपि परिमृज्यन्ते\Dn{} अधिकाग्रभागहारमित्यादिना ग्रन्थेनैतत्प्रतिपादयति—अपवर्तितयोर्भागहारभाज्ययोः कुट्टाकार इति\Dn{} शेषपरस्परभक्तं, भागहारभाज्ययोः परस्परभक्तमिति\Dn{} मतिगुणम् इत्येतत् पूर्वेण समानम्\Dn{} अग्रान्तरे क्षिप्तम्, अग्रं सङ्ख्या, अग्रस्यान्तरमग्रान्तरं सङ्ख्यान्तरमित्यर्थः\Dn{} तच्चेच्छापरिकल्पितमिदं सङ्ख्यान्तरं प्रक्षिप्यापनीय वा अस्य राशेः शुद्धं भागं दास्यतीति\Dn{} अधउपरिगुणितमन्त्ययुग् इत्येतत्सर्वं पूर्वेण समानम्\Dn{} ऊनाग्रच्छेदभाजिते शेषम्, अपवर्तितभागहारशेषमित्यर्थः\Dn{} कुट्टाकारो भवतीति वाक्यशेषः\Dn{} उपरि[राशिः]भागहारेण भक्तः [कार्यः], अधोराशिर्भाज्यराशिना भाज्यः\Dn{} गणितेऽप्युक्तम्—}
\VerseQs{\AtKey{oG32.67}}{उपरि च भागहारेण भक्ते हि राशिर्भवेद्वा\Dn{}}
\Or{\AtKey{oG32.68-70}}{\hyperlink{eG32.68-70}{\color{Ochre}}}{इत्येवमादिना ग्रन्थेन\Dn{} शेषे कुट्टाकारभागलब्धे भवतः इति\Dn{} अधिकाग्रच्छेदगुणम् इत्यादि न निरग्रकुट्टाकारेषु [उपयुज्यते]\Dn{}}
\LabS{\AtKey{oG32.71}}{तद्यथा उद्देशकः—}
\VerseQs{\AtKey{oG32.72}}{अष्टौ केनाभ्यस्ताः षड्रूपयुता हृतास्त्रयोदशभिः\Dn{}\\\relax दद्युः शुद्धं भागं को गुणकारः किमाप्तं च\DDn\,५\DDn{}}
\Or{\AtKey{oG32.73-76}}{\hyperlink{eG32.73-76}{\color{Ochre}}}{\LeafS{136}न्यासः— \Stk{८\\१३} ६}
\Or{}{}{भाज्योऽष्टौ, भागहारस्त्रयोदश, अग्रान्तरं षट्\Dn{}}
\Or{}{}{करणम्— भाज्यभागहारराशी रूपेणापवर्तितौ \Stk{८\\१३} ‘शेषपरस्परभक्त’मिति जातम् \Stk{१\\१\\१\\१}\Dn{} परस्परभक्तशेषम् \Stk{१\\२}\Dn{} ‘मतिगुणमग्रान्तरे क्षिप्त’मित्ययमेको राशिः केन गुणितः षड्रूपाणि प्रक्षिप्य द्वाभ्यां शुद्धं भागं दास्यतीति मतिर्द्वे २, मत्या गुणितं जातम् \Stk{२\\२}\Dn{} एतत्षड्रूपयुतम् \Stk{८\\२}\Dn{} लब्धं रूपचतुष्कम् ४\Dn{} एतत्सर्वं यथाक्रमेण \Stk{१\\१\\१\\१\\२\\४}\Dn{}}
\Or{\AtKey{oG32.81-83}}{\hyperlink{eG32.81-83}{\color{Ochre}}}{‘अधउपरिगुणितमन्त्ययुगि’ति जातम् \Stk{२२\\१४}\Dn{} ‘ऊनाग्रच्छेदभाजिते शेष’मिति ऊनाग्रभागहारभाज्यभक्तशेषं स्थापितम् \Stk{९\\६}\Dn{} अयं कुट्टाकारो भागलब्धं च\Dn{}}
\LabS{\AtKey{oG32.84}}{उद्देशकः—}
\VerseQs{\AtKey{oG32.85}}{एकादश केन हतास्त्रिकरहितास्ते हृतास्त्रिविंशत्या\Dn{}\\\relax दद्युः शुद्धमथांशं लब्धं गुणकं च मे ब्रूहि\DDn\,६\DDn{}}
\Or{\AtKey{oG32.86-87}}{\hyperlink{eG32.86-87}{\color{Ochre}}}{न्यासः— \Stk{११\\२३}}
\Or{}{}{[त्रिक]रहिताल्लब्धं पूर्वक्रमेणैव कुट्टाकारो भागलब्धं च \Stk{१७\\८}\Dn{}}
\Or{\AtKey{oG32.88-93}}{\hyperlink{eG32.88-93}{\color{Ochre}}}{अथेदानीं ग्रहगणिते कुट्टाकारो योज्यते— रविभगणाः केन गुणिता मण्डलशेषमपनीय भूदिवसानां शुद्धं भागं दद्युरिति रविभगणा भूदिवसाश्च न्यस्यन्ते \Stk{४३२००००\\१५७७९१७५००}\Dn{} \LeafS{137}एतावूनाग्रच्छेदार्थं परस्परेण भाज्यौ\Dn{} शेषमूनाग्रच्छेदः पञ्चसप्ततिशतानि ७५००\Dn{} अनेनापवर्तितौ \Stk{५७६\\२१०३८९}\Dn{} एतावूनाग्रच्छेदभाजितौ शेषौ\Dn{} एतयोर्भगवतो भास्करस्य कुट्टाकारः साध्यः\Dn{}}
\LabS{\AtKey{oG32.94}}{उद्देशकः—}
\VerseQs{\AtKey{oG32.95}}{मध्यं रवेर्मृगपतौ धनुरंशकार्धे\\\relax दृष्टं मया दिनकरोदयकालजातम्\Dn{}\\\relax आगण्यतां दिनगणो भटशास्त्रसिद्धो\\\relax याताश्च तस्य भगणाः कलिकालसिद्धाः\DDn\,७\DDn{}}
\Or{\AtKey{oG32.96-98}}{\hyperlink{eG32.96-98}{\color{Ochre}}}{न्यासः— [मध्यमरविः] ४\Dn{} २८\Dn{} २०\Dn{}}
\Or{\AtKey{oG32.99-102}}{\hyperlink{eG32.99-102}{\color{Ochre}}}{‘गुणकारा भागहराः’ इति मण्डलशेषानयनम्\Dn{} तद्यथा— सवितारं लिप्तीकृत्य जातम् ८९००\Dn{} एतदनेन २१०३८९ गुणितं खखषड्घनेन [२१६००] भक्तं, लब्धं मण्डलशेषम् ८६६८८\Dn{} इदमेव मण्डलशेषमग्रान्तरं परिकल्प्य कुट्टाकारः क्रियते\Dn{}}
\Or{\AtKey{oG32.103-106}}{\hyperlink{eG32.103-106}{\color{Ochre}}}{[न्यासः] \Stk{५७६\\२१०३८९} अग्रान्तरम् ८६६८८}
\Or{}{}{लब्धं कुट्टाकारन्यायेन— \Stk{८२०१०६८५६५\\२२४५२७६८}}
\Or{}{}{ऊनाग्रभागहारभाज्यभक्तशेषौ— [ \Stk{१०५३४५\\२८८} ]}
\Or{}{}{[२८८] एतत्कलियातम् , अहर्गणश्च~— १०५३४५\Dn{}}
\Or{\AtKey{oG32.107-110}}{\hyperlink{eG32.107-110}{\color{Ochre}}}{अथवा एकरूपापचयेन कुट्टाकारं कृत्वाऽहर्गणो मण्डलानि चानीयन्ते\Dn{} तद्यथा— एकापचयेन कुट्टाकारभागलब्धौ— \Stk{९४६०२\\२५९}}
\Or{}{}{अनेन मण्डलशेषेण च त्रैराशिकम्— यद्येकरूपापचयेनायं कुट्टाकारः मण्डलशेषापचयेन कियानिति न्यासः— १, ९४६०२, ८६६८८\Dn{} अत्र लब्धं निरपवर्तितदिवसैर्विभक्तशेषमहर्गणः पूर्वलिखित एव\Dn{}}
\Or{\AtKey{oG32.111-112}}{\hyperlink{eG32.111-112}{\color{Ochre}}}{\LeafS{138}मण्डलानयने एकरूपापचयेनेदं भागलब्धं, मण्डलशेषापचयेन कियदिति न्यासः— १, २५९, ८६६८८\Dn{} अत्र लब्धं निरपवर्तितमण्डलैर्विभक्तं शेषं मण्डलानि पूर्वलिखितान्येव\Dn{}}
\Or{\AtKey{oG32.113-114}}{\hyperlink{eG32.113-114}{\color{Ochre}}}{अथवा निरपवर्तितभागहारभाज्यराशी [मण्डलगन्तव्यं] [क्षेपश्च] परिकल्प्य कुट्टाकारः क्रियते\Dn{} तद्यथा—}
\VerseQs{\AtKey{oG32.115}}{गन्तव्यं रविणाष्टमस्य भवनस्याहुः कलानां शतं\\\relax सञ्चिन्त्याशु वदाश्मकस्य गणितं ज्ञातं त्वया चेद्यदि\Dn{}\\\relax यावन्त्यद्य कलेर्गतानि मतिमन् वर्षाणि सर्वाणि मे\\\relax त्वह्नां यश्च गणः स चैव विशदं वाच्यं कलेर्यो गतम्\DDn\,८\DDn{}}
\Or{\AtKey{oG32.116-118}}{\hyperlink{eG32.116-118}{\color{Ochre}}}{न्यासः— गन्तव्यं रविणा— \Stk{७\\१\\४०}}
\Or{}{}{अनेन मण्डलगन्तव्येन ‘गुणकारा भागहरा’ इति मण्डलगन्तव्यं १२३७०१\Dn{} अनेनोपचयाग्रेण पूर्ववदहर्गणः कलियातं च \Stk{१०५३४५\\२८८}\Dn{}}
\Or{\AtKey{oG32.119-120}}{\hyperlink{eG32.119-120}{\color{Ochre}}}{एकरूपोपचयेन कुट्टाकारो भागलब्धं च \Stk{११५७८७\\३१७}\Dn{} पूर्ववदनेनापि यदि एकरूपोपचयेनायं कुट्टाकारो भागलब्धं वा मण्डलगन्तव्योपचयेन [१२३७०१] कः कुट्टाकारो भागलब्धं चेति लब्धं निरपवर्तितभागहारभाज्यभक्तशेषमहर्गणो भागलब्धं च\Dn{}}
\Or{\AtKey{oG32.121-123}}{\hyperlink{eG32.121-123}{\color{Ochre}}}{अत्र मण्डलगन्तव्यप्रक्षेपादेकमधिकं भवति\Dn{} अतो मण्डलमेकमपनीयते\Dn{} एवं मण्डलकुट्टाकारो व्याख्यातः\Dn{}}
\Or{\AtKey{oG32.124-126}}{\hyperlink{eG32.124-126}{\color{Ochre}}}{इदानीं तु राशिकुट्टाकार उच्यते\Dn{} तद्यथा—}
\Or{}{}{उद्देशकः—}
\VerseQs{\AtKey{oG32.127}}{वात्या हृताः सभगणा दिवसस्य भर्त्तु-\\\relax र्ये राशयो दिवसराशिवशेन लब्धाः\Dn{}\\\relax शेषं त्रिसप्त नवपञ्च च भागलिप्ता\\\relax वाच्यं दिवाकरगतं दिनराशिसाकम्\DDn\,९\DDn{}}
\Or{\AtKey{oG32.128-132}}{\hyperlink{eG32.128-132}{\color{Ochre}}}{\LeafS{139}न्यासः— \Stk{०\\०\\२१\\५९}}
\Or{}{}{करणम्— ‘गुणकारा भागहरा’ इति राशिशेषं लब्धम् १५४१६८\Dn{} अपवर्तितरविभगणा द्वादशगुणा राशय इति स्थापना \Stk{६९१२\\२१०३८९}\Dn{} राशिशेषम् १५४१६८\Dn{}}
\Or{}{}{लब्धं कुट्टाकारक्रमेणाहर्गणो भागलब्धं च— \Stk{१७६५६४\\५८००}}
\Or{\AtKey{oG32.133-136}}{\hyperlink{eG32.133-136}{\color{Ochre}}}{भागलब्धं द्वादशभिर्विभज्य लब्धं भुक्तभगणाः\Dn{} शेषं राशयः\Dn{} ते च ४८३, [४]\Dn{} अहर्गणः [१७६५६४\Dn{} अथवा] यावदभिरुचितं पृच्छकाय\Dn{}}
\Or{\AtKey{oG32.137-139}}{\hyperlink{eG32.137-139}{\color{Ochre}}}{एकरूपापचयेनापि कुट्टाकारं कृत्वा लब्धम्— \Stk{११३०७८\\३७१५}}
\Or{}{}{एताभ्यामपि त्रैराशिकेनाहर्गणो भागलब्धं च— \Stk{१७६५६४\\५८००}}
\Or{}{}{शेषं समानम्\Dn{}}
\Or{\AtKey{oG32.140-143}}{\hyperlink{eG32.140-143}{\color{Ochre}}}{अन्ये पुनर्द्वादशानां भूदिवसानां च एकापनयेन कुट्टाकारं कृत्वा त्रैराशिकं कुर्वन्ति\Dn{} यस्मान्मण्डलशेषस्य द्वादश गुणकारः\Dn{} तत्र गता राशयो मण्डलशेषं च लभ्यन्ते\Dn{} तद्यथा—}
\Or{\AtKey{oG32.144-146}}{\hyperlink{eG32.144-146}{\color{Ochre}}}{न्यासः— \Stk{१२\\२१०३८९}}
\Or{}{}{अत्र लब्धं कुट्टाकारो भागलब्धं च~— \Stk{१२२७२७\\७}}
\Or{}{}{शेषमुक्तत्वान्नोक्तम्\Dn{}}
\Or{\AtKey{oG32.147}}{\hyperlink{eG32.147}{\color{Ochre}}}{\LeafS{140}भागशेष उद्देशकः—}
\VerseQs{\AtKey{oG32.148}}{भगणभवनभागा वातनीताः समस्ता\\\relax दिनकरपरिभुक्ता लिप्तिकाः पञ्च दृष्टाः\Dn{}\\\relax वद यदि दिनराशिं वेत्सि चेदाश्मकीयं\\\relax गतमपि दिनभर्त्तुर्मण्डलाद्यं क्षणेन\DDn\,१०\DDn{}}
\Or{\AtKey{oG32.149-152}}{\hyperlink{eG32.149-152}{\color{Ochre}}}{न्यासः— \Stk{०\\०\\०\\५}}
\Or{}{}{[लब्धं] भागशेषम्— १७५३२}
\Or{}{}{पूर्ववल्लब्धमहर्गणो भागलब्धं च— \Stk{६२७१५\\६१८१२}}
\Or{}{}{यदा पुनरेकापनयेन कुट्टाकारं कृत्वा त्रैराशिकं क्रियते तदापि स एवाहर्गणः, तदेव भागलब्धम्\Dn{} तद्यथा— एकापनयेनापि कुट्टाकारभागलब्धे स्याताम्\Dn{} ते च— \Stk{५९८७३\\५१०११}}
\Or{}{}{अनेन त्रैराशिकेन पूर्ववल्लब्ध एवाहर्गणो भागलब्धं च\Dn{} भागलब्धे षष्टिशतत्रयभक्ते गतमण्डलानि राशिभागाश्च जाताः १७१, ८, [१२]\Dn{}}
\Or{\AtKey{oG32.157-162}}{\hyperlink{eG32.157-162}{\color{Ochre}}}{अन्ये पुनस्त्रिंशतो निरपवर्तितभूदिनानां च कुट्टाकारं कृत्वा त्रैराशिकेन गतभागान् राशिशेषं चानयन्ति\Dn{} तद्यथा~—}
\Or{}{}{[न्यासः]— \Stk{३०\\२१०३८९}}
\Or{}{}{[अत्र] कुट्टाकारो भागलब्धं च— \Stk{७०१३\\१}}
\Or{}{}{अनेन त्रैराशिकं कृत्वा राशिशेषं गतभागाश्च— \Stk{८४७४०\\१२}}
\Or{}{}{अनेन राशिशेषेणाहर्गणानयनस्याभिहित्वान्नोक्तम्\Dn{}}
\Or{\AtKey{oG32.163-165}}{\hyperlink{eG32.163-165}{\color{Ochre}}}{\LeafS{141}एवं लिप्ताशेषं दृष्ट्वा कुट्टाकारः क्रियते\Dn{} तद्यथा—}
\Or{}{}{उद्देशकः—}
\VerseQs{\AtKey{oG32.166}}{मण्डलर्क्षलवलिप्तिका हृता मारुतेन [विकला प्रदृश्यते]\Dn{}\\\relax कथ्यतां दिनगणो विवस्वतो भुक्तमण्डलगृहांशलिप्तिकाः\DDn\,११\DDn{}}
\Or{\AtKey{oG32.167-169}}{\hyperlink{eG32.167-169}{\color{Ochre}}}{न्यासः— \Stk{०\\०\\०\\०\\१}}
\Or{}{}{पूर्ववल्लब्धं लिप्तिकाशेषम्— ३५०६}
\Or{}{}{करणम्— खखषड्घनेनापवर्तितरविभगणान् संगुणय्य स्थापना— \Stk{१२४४१६००\\२१०३८९}}
\Or{\AtKey{oG32.170-172}}{\hyperlink{eG32.170-172}{\color{Ochre}}}{अत्र भागहारेण भाज्यं विभज्य लब्धं पृथगविनष्टं स्थापयेत्\Dn{} शेषस्य भूदिवसानां च कुट्टाकारं कृत्वा लब्धस्योपरिराशिं कुट्टाकारमविनष्टस्थापितेन पृथक् संगुणय्य भागलब्धं प्रक्षिपेत्\Dn{} भागलब्धं भवति\Dn{} अनेन क्रमेण लब्धमहर्गणो भागलब्धं च\Dn{} स्थापना— \Stk{१२५३४२\\७४१२२४६}}
\Or{}{}{भागलब्धे खखषड्घनभक्ते गतमण्डलानि राशिभागलिप्ताश्च— \Stk{३४३\\१\\२७\\२६}}
\Or{\AtKey{oG32.176-178}}{\hyperlink{eG32.176-178}{\color{Ochre}}}{अथवा एकापनयेन कुट्टाकारं कृत्वा त्रैराशिकं क्रियते\Dn{} तद्यथा— एकापनयेन कुट्टाकारो भागलब्धं च— \Stk{८१६४७\\४८२८२९१}}
\Or{}{}{शेषमुक्तत्वान्नोक्तम्\Dn{}}
\Or{\AtKey{oG32.179-181}}{\hyperlink{eG32.179-181}{\color{Ochre}}}{\LeafS{142}अथवा षष्ट्या भूदिवसानां च एकापनयेन कुट्टाकारं कृत्वा भागशेषं गतलिप्ताश्च लभ्यन्तेऽनुपातेन\Dn{} तद्यथा— एकापनयेन षष्ट्या भूदिवसानां च कुट्टाकारो भागलब्धं च— \Stk{१०८७०१\\३१}}
\Or{}{}{एवं लिप्तातत्पराशेषयोरपि योज्यम्\Dn{}}
\Or{\AtKey{oG32.182}}{\hyperlink{eG32.182}{\color{Ochre}}}{अथ कश्चित् सूर्यमुद्दिश्य कियता कालेन पुनरेवंविधः सूर्यो भविष्यतीति पृच्छति, स एवं वक्तव्यः— निरपवर्तितभूदिनतुल्यैरिति, यस्मान्निरपवर्तितभूदिनैः क्षिप्तः सूर्यस्तादृगेव भवति\Dn{}}
\Or{\AtKey{oG32.183-184}}{\hyperlink{eG32.183-184}{\color{Ochre}}}{अथ कश्चित् सूर्यदिने सूर्यमुद्दिश्य पुनः कियता कालेन सूर्यदिने सोमदिनेऽन्यस्य वा ग्रहवारदिवसे सूर्य एवं भविष्यतीति पृच्छति, तद्यथा— निरपवर्तितभूदिनेषु सप्तहृतावशिष्टेषु कुट्टाकारः क्रियते\Dn{} ग्रहवारो यो निर्दिष्टस्तस्माद्य[दु]त्तरो ग्रहवारस्ततः प्रभृति एकोत्तरया वृद्ध्यापचयं परिकल्प्य एवं लब्धं कुट्टाकारो निरपवर्तितभूदिनानां गुणकारस्तेन गुणितेषु निरपवर्तितभूदिनेषु निर्दिष्टसूर्येणानीतमहर्गणं प्रक्षिप्य जातदिवसतुल्यः काल आदेष्टव्यः\Dn{}}
\LabS{\AtKey{oG32.185-186}}{तद्यथा—
उद्देशकः—}
\VerseQs{\AtKey{oG32.187}}{धन्विन्यंशाः शरकृतिसमाः षट्कृतिर्मौरिकाणां\\\relax मध्यं भानोर्दश च विकलासंयुतं वर्णयन्ति\Dn{}\\\relax रात्रेःपातुस्तनुजदिवसे केन कालेन तुल्यो\\\relax भावी सूर्यः कथय विशदं जीवशुक्रज्ञवारे\DDn\,१२\DDn{}}
\Or{\AtKey{oG32.188-192}}{\hyperlink{eG32.188-192}{\color{Ochre}}}{बुधदिवसे अयं सूर्यमध्यमः— \Stk{८\\२५\\३६\\१०}}
\Or{}{}{अनेन सूर्येण पूर्वकरणेन लब्धमहर्गणः १०००\Dn{} अस्मिन्नहर्गणे बुधवारः\Dn{} अथ कुट्टाकारानयनम्\Dn{} निरपवर्तितभूदिवसेषु सप्तभक्तेषु शेषः ४\Dn{} \LeafS{143}जीवदिनार्थं कुट्टाकारः एकापनयेन २, अनेन निरपवर्तितभूदिवसाः गुणिता जाताः ४२०७७८, अस्मिन् पूर्वलब्धा[हर्गणयुते जातः] कालः ४२१७७८\Dn{} शुक्रदिनार्थं कुट्टाकारे द्वावपनीयते\Dn{} लब्धं पूर्ववत्कालः ८४२५५६\Dn{} बुधदिनार्थं कुट्टाकारः ७\Dn{} कालश्च १४७३७२३\Dn{}}
\Or{}{}{एवं सर्वेष्वेव दिवसवारेषु युक्त्या कालः कुट्टाकारश्च योज्यः\Dn{}}
\Or{\AtKey{oG32.199-201}}{\hyperlink{eG32.199-201}{\color{Ochre}}}{य उपचयाग्रः कुट्टाकारः स च राशिभागलिप्ताशेषेष्वपि योज्यः\Dn{} तद्यथा—}
\Or{}{}{उद्देशकः—}
\VerseQs{\AtKey{oG32.202}}{ये भुक्ताः पवनहृताः सराशिभागा\\\relax दृश्यन्ते दिवसकरेण भोग्यलिप्ताः\Dn{}\\\relax तन्मात्रा विषयकृतिः शिवैः समेताः\\\relax वाच्योऽह्नामथ च गणो दिवाकरश्च\DDn\,१३\DDn{}}
\Or{\AtKey{oG32.203-206}}{\hyperlink{eG32.203-206}{\color{Ochre}}}{न्यासः— \Stk{०\\०\\३६}}
\Or{}{}{अत्रापवर्तितभगणान् भागीकृत्योपचयाग्रेण सह पूर्ववत् कुट्टाकारलब्धोऽहर्गणो भागलब्धश्च \Stk{६६०२७\\६५०७७}\Dn{} अत्र भागलब्धमेकेनाधिकं भवति\Dn{} एकमपनीय शेषे षष्टिशतत्रयभक्ते रवेर्भगणा राशयो भागाश्च प्रतिवक्तव्याः\Dn{}}
\Or{\AtKey{oG32.207-209}}{\hyperlink{eG32.207-209}{\color{Ochre}}}{एकरूपोपचयेनापि कुट्टाकारं कृत्वा गन्तव्याग्रेणानेन १२६२३३ त्रैराशिकम्\Dn{} अनेनापि लब्धमहर्गणो भागलब्धं च पूर्वलिखितमेव\Dn{} एवमन्येषामपि ग्रहाणां कुट्टाकारो योज्यः\Dn{}}
\Or{\AtKey{oG32.210-213}}{\hyperlink{eG32.210-213}{\color{Ochre}}}{अथ कश्चिदेवं पृच्छति— सूर्याचन्द्रमसौ सूर्यदिने सोमदिने वा इयत्सङ्ख्यौ\Dn{} एतौ पुनः कियता कालेनैतावत्सङ्ख्यावेव भविष्यत इति\Dn{} अत्र कुट्टाकारक्रमः— कश्चिद्राशिः सूर्यस्य निरपवर्तितभूदिवसैर्भागं ह्रियमाणः शून्याग्रः, चन्द्रस्यापि शून्याग्र एव सः\Dn{} अस्मिन्नुद्देशने द्वयोरपि सम्बन्धो द्विच्छेदाग्रसंवर्गो हि नाम सदृशीकरणं राशेः\Dn{}}
\Or{\AtKey{oG32.214-219}}{\hyperlink{eG32.214-219}{\color{Ochre}}}{\LeafS{144}अत्र च सूर्यस्य निरपवर्तितदिवसा अनेन ३४४९ अपवर्तिता लब्धम् ६१\Dn{} चन्द्रस्यापि तेनैवापवर्तनेन जाताः ६२५\Dn{} ततः सूर्यस्य निरवर्तितदिनानां अपवर्तितचन्द्रदिवसा गुणकारः\Dn{} ते चात्र लिखिता एव\Dn{} गुणिते जातम् १३१४९३१२५\Dn{} चन्द्रस्यापि सूर्यापवर्तितदिवसैर्गुणिते जातम् १३१४९३१२५\Dn{} अनेन राशिना पूर्ववत् ग्रहकुट्टाकारो योज्यः\Dn{} तद्यथा—}
\Or{}{}{उद्देशकः—}
\VerseQs{\AtKey{oG32.223}}{सूर्याचन्द्रमसौ तुलाधरनरे दृष्टौ मया तत्त्वतो\\\relax भागैर्द्वादशभिर्द्वयेन च युतौ सूर्यस्य वारोदये\Dn{}\\\relax लिप्ताभिः शशि-शून्यसागरयुतौ जीवस्य वारे पुनः\\\relax शुक्रस्याथ शनैश्चरस्य दिवसे तुल्यौ कियद्भिर्दिनैः\DDn{}}
\VerseQs{\AtKey{oG32.224}}{विलिप्ताभिरधिकोऽर्को विज्ञेयो भूधरेन्दुभिः\Dn{}\\\relax शोधयेच्च निशानाथाद् विलिप्ता धृतिसम्मिताः\DDn\,१४\DDn{}}
\Or{\AtKey{oG32.225-226}}{\hyperlink{eG32.225-226}{\color{Ochre}}}{न्यासः— \Stk{सू०\\६\\१२\\१\\१७} \Stk{चं०\\६\\२\\३९\\४२}}
\Or{}{}{लब्धमाभ्यामहर्गणः— ७५००\Dn{}}
\Or{\AtKey{oG32.227-229}}{\hyperlink{eG32.227-229}{\color{Ochre}}}{करणम्— सूर्याचन्द्रमसोः निरपवर्तितदिवसानां ग्रहभक्तशेषम् \Stk{१\\७}\Dn{} निर्दिष्टवारादुत्तरतश्चतुर्थो जीवः, पञ्चमः शुक्रः, षष्ठः शनैश्चर इति एतैरेवं त्विमे ग्रहभक्तशेषाद् यथाक्रमेण लब्धा जीवस्य ४, शुक्रस्य ५, शनैश्चरस्य ६\Dn{} एत एव सूर्याचन्द्रमसोर्निरपवर्तितदिवसानां गुणकाराः\Dn{} गुणकारगुणितेषु आनीताहर्गणं प्रक्षिप्य क्रमेण—}
\Or{}{}{[ ५२५९८००००, ६५७४७३१२५, ७८८९६६२५० दिवसाः ]}
\Or{\AtKey{oG32.232-234}}{\hyperlink{eG32.232-234}{\color{Ochre}}}{अथ कश्चिद् द्वौ ग्रहावेकत्र कृत्वाऽहर्गणं पृच्छति तस्यायमुपायः— निर्दिष्टग्रहभगणानां समासितानां भूदिवसानां चापवर्तनं कृत्वा कुट्टाकारः करणीयः\Dn{} तद्यथा—}
\Or{}{}{\LeafS{145}उद्देशकः—}
\VerseQs{\AtKey{oG32.235}}{त्रिंशत्पञ्चशशाङ्काः संयुक्तौ शशिदिवाकरौ दृष्टौ\Dn{}\\\relax दिनराशिं ब्रूहि गतं चक्राणि च यानि भुक्तानि\DDn\,१५\DDn{}}
\Or{\AtKey{oG32.236-240}}{\hyperlink{eG32.236-240}{\color{Ochre}}}{न्यासः— \Stk{१\\५\\३०}}
\Or{}{}{करणम्— चन्द्रादित्यभगणाः ६२०७३३३६\Dn{} [युगकुदिनप्रमाणं च] १५७७९१७५००\Dn{} एतौ द्वादशभागेनापवर्तितौ जातौ— \Stk{५१७२७७८\\१३१४९३१२५}}
\Or{}{}{मण्डलशेषम्— १२९६६६८३\Dn{} अत्र लब्धं पूर्ववदहर्गणो भागलब्धं च— \Stk{८७९४२८८६\\३४५९५६५}}
\Or{}{}{एकापनयेनापि त्रैराशिकं कृत्वा स एवाहर्गणो भागलब्धं च लभ्यते\Dn{} तद्यथा—}
\Or{}{}{एकरूपापचयेनापि कुट्टाकारो भागलब्धं च— \Stk{५७६९९६९२\\२२६९८३५} [\ldots{}]}
\Or{\AtKey{oG32.245-246}}{\hyperlink{eG32.245-246}{\color{Ochre}}}{एवमन्येषामपि समासप्रश्नेषु कुट्टाकारः कल्पनीयः, राशिभागलिप्ताशेषेष्वपि\Dn{} एवमेव त्रिचतुःसमासेष्वपि विस्तरेण व्याख्येयम्\Dn{}}
\Or{\AtKey{oG32.247-249}}{\hyperlink{eG32.247-249}{\color{Ochre}}}{अथ कश्चिद् दिवसकरमण्डलशेषपरिसमाप्तिकाले जनितं दिविचरमुद्दिश्य दिवसकरं दिविचरभगणान् पृच्छति, तस्यायमुपायः— निर्दिष्टदिविचरं रविभगणांश्चापवर्त्य कुट्टाकारो योज्यः\Dn{} तद्यथा—}
\Or{}{}{उद्देशकः—}
\VerseQs{\AtKey{oG32.250}}{भानुमण्डलसमाप्तिकालजो मेदिनीहृदयजोऽभिलक्षितः\Dn{}\\\relax द्वि-त्रिपञ्च-विषया गृहादयो ब्रूहि मण्डलगतं कुजार्कयोः\DDn\,१६\DDn{}}
\Or{\AtKey{oG32.251-255}}{\hyperlink{eG32.251-255}{\color{Ochre}}}{\LeafS{146}न्यासः— \Stk{२\\१५\\५}}
\Or{}{}{करणम्— कुजार्कभगणाः— \Stk{२२९६८२४\\४३२००००}}
\Or{}{}{एतौ चतुर्विंशतिभिरपवर्तितौ— \Stk{९५७०१\\१८००००}}
\Or{}{}{मण्डलशेषमिदम् ३७५४२\Dn{} लब्धं रविकुजयोर्यातभगणाः ६८१४२, ३६२२९\Dn{}}
\Or{\AtKey{oG32.256-259}}{\hyperlink{eG32.256-259}{\color{Ochre}}}{एकापनयेनापि कुट्टाकारं कृत्वा त्रैराशिकेन त एव भगणाः\Dn{} तद्यथा— एकापनयेन कुट्टाकारो भागलब्धं च— \Stk{१७४३०१\\९२६७१}}
\Or{}{}{एवमेवान्येषामपि ग्रहाणाम्\Dn{}}
\Or{}{}{अथवा ग्रहमुद्दिश्य ग्रहमेवान्यं [पृच्छति तत्र]ापि भागहारभाज्यपरिकल्पनया कुट्टाकारः कल्पनीयः\Dn{}}
\Or{\AtKey{oG32.260-262}}{\hyperlink{eG32.260-262}{\color{Ochre}}}{अथ मण्डलपरिसमाप्तिकालादन्यकालसम्भूतग्रहभगणादीनुद्दिश्यते तथा [ग्रह]भगणात् तत्र रविभगणराशिभागलिप्तांश्च पृच्छति, तस्यापि कुट्टाकारानयनस्यायमुपायः— रविभगणान् खखषड्घनेन संगुणय्य निर्दिष्टभगणैस्सहापवर्त्य कुट्टाकारविधिरिति\Dn{} तद्यथा—}
\Or{}{}{उद्देशकः—}
\VerseQs{\AtKey{oG32.263}}{स्वोच्चांशकार्धमधिरूढमहेन्द्रसूरौ\\\relax तेजोवितानविमलीकृतदिङ्मुखेन\Dn{}\\\relax सूर्येण यातमिह पृच्छति चाश्मकीये\\\relax वाच्यं किमाशु वद तस्य विशालबुद्धे\DDn\,१७\DDn{}}
\Or{\AtKey{oG32.264-268}}{\hyperlink{eG32.264-268}{\color{Ochre}}}{न्यासः— \Stk{०\\३\\४\\३०}}
\Or{}{}{\LeafS{147}करणम्— [गुरुभगणाः] खखषड्घनगुणितसूर्यभगणैः सहापवर्तिते द्विनवत्युत्तरशतभागेन जातौ \Stk{१८९७\\४८६००००००}}
\Or{}{}{शेषमपचयः १२७५७५०००\Dn{} लब्धं सूर्ययात[लिप्ताः गुरु]भगणाश्च ७८९७५०००, [३०८]\Dn{} लिप्ताः खखषड्घनभक्ता मण्डलानि राशयो भागा लिप्ताश्च सूर्यस्य \Stk{३६५६\\३\\०\\०}}
\Or{\AtKey{oG32.269-271}}{\hyperlink{eG32.269-271}{\color{Ochre}}}{एकापनयेनापि कुट्टाकारं कृत्वा त्रैराशिकेन एतदेव लभ्यते\Dn{} तद्यथा— एकापनयेनापि कुट्टाकारो भागलब्धं च— \Stk{१३५०१४२३३\\५२७}}
\Or{}{}{एवं राश्यादिशेषेष्वपि योज्यम्\Dn{}}
\Or{\AtKey{oG32.272-275}}{\hyperlink{eG32.272-275}{\color{Ochre}}}{अथ वेलाकुट्टाकारः\Dn{} कश्चित् ग्रहमुदयकालादन्यकालजनितं प्रदर्श्य दिवसगणं पृच्छति, तस्यायमानयनोपायः— इष्टकालच्छेदगुणितान्निरपवर्तितभूदिवसान् कृत्वा पूर्ववत् कुट्टाकारं निष्पाद्य इष्टकालच्छेदभक्तोऽहर्गणः\Dn{} तद्यथा—}
\Or{}{}{उद्देशकः—}
\VerseQs{\AtKey{oG32.276}}{रात्र्यर्धकालजनितो दिवसस्य भर्तु-\\\relax र्दृष्टो मृगार्धसहितोऽष्टचतुष्कलाग्रः\Dn{}\\\relax लिप्तात्रिभागशकलद्वितयेन युक्तः\\\relax शीघ्रं दिनादि भगणांश्च वदाश्मकीयम्\DDn\,१८\DDn{}}
\Or{\AtKey{oG32.277-281}}{\hyperlink{eG32.277-281}{\color{Ochre}}}{न्यासः— \Stk{९\\१५\\३२\\४०}}
\Or{}{}{करणम्— अहर्गणश्चतुर्भागेनोन इति चत्वारि निरपवर्तितदिनानां गुणकार इति चतुर्भागेन रविभगणानपवर्त्य स्थापना \Stk{१४४\\२१०३८९}\Dn{} मण्डलशेषम् १६६८७६\Dn{} \LeafS{148}लब्धं पूर्ववत् कुट्टाकारः [७००३]\Dn{} अस्य चतुर्थांशादहर्गणः [१७५०]\Dn{}}
\Or{\AtKey{oG32.282}}{\hyperlink{eG32.282}{\color{Ochre}}}{एवमास्तमयिक उद्देशकः—}
\VerseQs{\AtKey{oG32.283}}{अस्ताद्रेस्तुङ्गशृङ्गव्यवहितवपुषस्तिग्मरश्मेर्गतानां\\\relax चक्राद्यङ्कावलीनां क्रमगणितचयो विस्मृतः सर्व एव\Dn{}\\\relax दृष्टो लिप्ताग्रशेषो गुणवियदुडुपाः स्पष्ट एवाङ्कराशिः\\\relax शीघ्रं वाच्यो गणोऽह्नां कलियुगगणितो मण्डलादिश्च भास्वान्\DDn\,१९\DDn{}}
\Or{\AtKey{oG32.284-286}}{\hyperlink{eG32.284-286}{\color{Ochre}}}{न्यासः— \Stk{२८८$\times$२१६००\\२१०३८९} शेषम् १०३}
\Or{}{}{अनेनापचयेन पूर्ववदहर्गणस्थापना— ९९२७५}
\Or{}{}{भागलब्धं रवेर्यातमण्डलराशिभागलिप्ताः— \Stk{२७१\\९\\१६\\१३}}
\Or{\AtKey{oG32.287-288}}{\hyperlink{eG32.287-288}{\color{Ochre}}}{एकापनयेन कुट्टाकारो भागलब्धं च \Stk{१६३२९४\\४८२८२९१}\Dn{} अनेनापि त्रैराशिकेन पूर्वानीतोऽहर्गणो भागलब्धं च मण्डलादि [पूर्वोक्तमेव]\Dn{}}
\Or{\AtKey{oG32.289}}{\hyperlink{eG32.289}{\color{Ochre}}}{माध्याह्निक उद्देशकः—}
\VerseQs{\AtKey{oG32.290}}{[यच्छेषं मण्डलानां ख]नवनगचतुर्भूतशीतांशुतुल्यं\\\relax मध्यं यातस्य भानोः पटुतरनिकरद्योतिताशामुखस्य\Dn{}\\\relax दृष्टं वाच्यो गणोऽह्नां गतभगण[चयो योऽपि कालेन] सिद्धः\\\relax कुट्टाकारोपदेशो विधिवदधिगतो येन तेनाश्मकीयः\DDn\,२०\DDn{}}
\Or{\AtKey{oG32.291-294}}{\hyperlink{eG32.291-294}{\color{Ochre}}}{न्यासः— [\Stk{१४४\\२१०३८९}] मण्डलशेषम् १५४७९०\Dn{}}
\Or{}{}{अनेन मण्डलशेषेण पूर्वकरणेन लब्धं [कुट्टाकारो] भागलब्धं च \Stk{३९९७\\२}, कुट्टाकारस्य चतुर्थोंशोऽहर्गणः ९९९\Dn{}}
\Or{}{}{\LeafS{149}एकापनयेन कुट्टाकारो भागलब्धं च \Stk{१६८०१९\\११५}\Dn{} अनेन त्रैराशिकेन पूर्ववदहर्गणानयनम्\Dn{}}
\Or{\AtKey{oG32.295-297}}{\hyperlink{eG32.295-297}{\color{Ochre}}}{तथा च याममुहूर्तनाडीविनाडिकाकालेष्वपि यथायोगं युक्त्या कुट्टाकारो विकल्पनीयः\Dn{} तद्यथा—}
\Or{}{}{उद्देशकः—}
\VerseQs{\AtKey{oG32.298}}{नाडीभिः कियतीभिरप्युपचितादह्नां गणादागत-\\\relax स्तिग्मांशोर्भगणादिकोऽत्र विलयं नीतोऽधुना वात्यया\Dn{}\\\relax दृष्टः सप्ततिरेकरूपसहिता शेषः कलानां मया\\\relax वक्तव्यो द्युगणो गतश्च सवितुः स्पष्टाश्च या नाडिकाः\DDn\,२१\DDn{}}
\Or{\AtKey{oG32.299-303}}{\hyperlink{eG32.299-303}{\color{Ochre}}}{लिप्ताशेषः ७१\Dn{}}
\Or{}{}{करणम्— अपवर्तितरविभगणान् षष्ट्या सहापवर्तयेत्\Dn{} षष्ट्या द्वादशभागेन पञ्च\Dn{} अपवर्तितरविभगणानां द्वादशभागेनाष्टचत्वारिंशत्\Dn{} पञ्चभिर्भूदिनानि [शेषं च] संगुणय्य स्थापना—}
\Or{\AtKey{oG32.304-307}}{\hyperlink{eG32.304-307}{\color{Ochre}}}{\Stk{४८$\times$२१६००\\१०५१९४५} शेषम् ७१[×५]}
\Or{}{}{[= \Stk{२०७३६०\\२१०३८९}, ७१]}
\Or{}{}{पूर्ववत्कुट्टाकारं कृत्वा लब्धोऽहर्गणः— ७२०, नाड्यः ३\Dn{}}
\Or{}{}{रवियातभगणादयश्च— \Stk{१\\११\\१९\\४१}}
\Or{\AtKey{oG32.308-309}}{\hyperlink{eG32.308-309}{\color{Ochre}}}{एकापनयनेनापि कुट्टाकारो भागलब्धं च— \Stk{५९८७३\\५९०११}}
\Or{}{}{पूर्ववत् त्रैराशिकेनाहर्गणो भागलब्धं च\Dn{}}
\Or{\AtKey{oG32.310-312}}{\hyperlink{eG32.310-312}{\color{Ochre}}}{अथ पुनर[न]पवर्तितमेव शेषमुद्दिश्याहर्गणं यातं च पृच्छति, तस्याप्ययमानयनोपायः\Dn{} भागहारभाज्याग्राणामेकेनापवर्तनच्छेदेनापवर्तनं कृत्वा पूर्ववत् कुट्टाकारः क्रियते\Dn{} \LeafS{150}अथ पुनरेतानि भागहारभाज्याग्राणि छेदेनैकेनापवर्तनं न प्रयच्छन्ति यथा तथासावुद्देशकः, तादृशश्चैको राशिरेव नास्त्यतो न आनीयते\Dn{}}
\LabS{\AtKey{oG32.313}}{उद्देशकः—}
\VerseQs{\AtKey{oG32.314}}{शरयमवसवः शताभिनिघ्ना दिनकरमण्डलशेषराशिसङ्ख्या\Dn{}\\\relax अविकृतभगणक्षमादिनोत्था कथय तया दिनराशिमण्डलानि\DDn\,२२\DDn{}}
\Or{\AtKey{oG32.315-316}}{\hyperlink{eG32.315-316}{\color{Ochre}}}{न्यासः— \Stk{४३२००००\\१५७७९१७५००} शेषम्— ८२५००}
\Or{}{}{एते राशयश्च खाकाशशरमुनिभिरपवर्त्य कुट्टाकारेणाहर्गणो रवियातमण्डलानि च— \Stk{१९९०६६\\५४५}\Dn{}}
\Or{\AtKey{oG32.317-318}}{\hyperlink{eG32.317-318}{\color{Ochre}}}{अथ कश्चित् [द्वि]च्छेदाग्रन्यायेन एकमहर्गणं ग्रहयोर्भिन्नाग्रभगणशेषाभ्यां पृच्छति, तस्याप्य‘धिकाग्रभागहारं छिन्द्या’दित्यनेन द्विच्छेदाग्रानयनम्\Dn{}}
\Or{}{}{उद्देशकः—}
\VerseQs{\AtKey{oG32.319}}{अर्काङ्गारकवासरैरपहृतः कश्चिद्दिनानां गणो\\\relax लब्धौ [तत्र न वेद्मि] नैव च तयोः शेषौ मया लक्षितौ\Dn{}\\\relax यौ तौ मण्डलताडितावथ पुनर्भक्तौ दिनैः स्वैः पृथक्\\\relax तत्राप्तं मरुतापनीत[मधुना चाग्रे तयोस्ति]ष्ठतः\DDn{}}
\VerseQs{\AtKey{oG32.320}}{अर्कस्याश्विनगाब्धिनागशिखिनः शेषः कुजस्योच्यते\\\relax भूताश्व्यङ्गनभोऽष्टशीतकिरणक्षोणीधरक्ष्माभृतः\Dn{}\\\relax एताभ्यां पृथग[र्कभूमिसुतयोरह्नां]गणौ तद्गतौ\\\relax द्व्यग्रं चापि तयोर्विगण्य गणका व्यावर्णयध्वं क्रमात्\DDn\,२३\DDn{}}
\Or{\AtKey{oG32.321-324}}{\hyperlink{eG32.321-324}{\color{Ochre}}}{न्यासः— अर्कस्य ३८४७२}
\Or{}{}{भौमस्य ७७१८०६२५}
\Or{}{}{\LeafS{151}एताभ्यां मण्डलशेषाभ्यां पृथक् पृथक् पूर्वेण क्रमेण कुट्टाकारं कृत्वाऽहर्गणौ लब्धौ, अर्कस्य ८८३३, भौमस्य ६४००००\Dn{} एताभ्यामग्राभ्या‘मधिकाग्रभागहारं छिन्द्यादूनाग्रभागहारेणे’त्यनेन कुट्टाकारः क्रियते\Dn{}}
\Or{\AtKey{oG32.325-329}}{\hyperlink{eG32.325-329}{\color{Ochre}}}{तथा च न्यासः—}
\Or{}{}{[अर्कस्य] \Stk{८८३३\\२१०३८९} [भौमस्य] \Stk{६४००००\\१३१४९३१२५}}
\Or{}{}{अग्रान्तरम्— ६३११६७}
\Or{}{}{एतयोः छेदाग्रान्तराणामनेन २१०३८९ अपवर्तनं कृत्वा स्थापना—}
\Or{}{}{\Stk{१\\६२५} ३}
\Or{\AtKey{oG32.330-333}}{\hyperlink{eG32.330-333}{\color{Ochre}}}{अत्र ऊनाग्रच्छेद एकस्तेन सर्व एव राशिः शुद्ध्यत इत्यतो राशिविपर्ययाद् व्याख्यायते\Dn{} तथा च न्यासः १\Dn{} अत्र रूपं विद्यते\Dn{} अयमेको राशिः केन गुणितोऽग्रान्तरं त्रीण्यपनीय [शरयमर्तुभिर्भागे हृते] शुद्धं भागं प्रयच्छतीति लब्धो राशिस्त्रीणि रूपाणि\Dn{}}
\Or{\AtKey{oG32.334-336}}{\hyperlink{eG32.334-336}{\color{Ochre}}}{अस्य विपर्यस्तराशिक्रमेणैव शरयमर्तुभिर्भागे हृते शेषः कुट्टाकारस्त्रिकः तेनाधिकाग्रच्छेदेन गुणितो जातः १८७५\Dn{} अनेनाधिकाग्रच्छेदोऽयं १३१४९३१२५ गुणितः अधिकाग्रयुतो द्विच्छेदाग्रं संजातं शराद्रिगुणनवाब्धिद्विवियद्भूतशररसाब्धिनेत्राणि, अङ्कैरपि न्यासः २४६५५०२४९३७५\Dn{} अयं राशिर्द्विच्छेदाग्रः\Dn{}}
\Or{\AtKey{oG32.337-339}}{\hyperlink{eG32.337-339}{\color{Ochre}}}{एवमन्येन छेदाग्रेण सह कुट्टाकारे क्रियमाणे द्विच्छेदाग्रसंवर्गः हारतां प्रतिपद्यते\Dn{} द्विच्छेदाग्रराशिभ्यां सह कुट्टाकारेण त्रिच्छेदाग्रानयनम्\Dn{} एवं चतुरग्राण्यपि स्वधियाभ्यूह्यानीति\Dn{}}
\Or{\AtKey{oG32.340}}{\hyperlink{eG32.340}{\color{Ochre}}}{अथ कक्ष्याहर्गणेषूद्देशकः—}
\VerseQs{\AtKey{oG32.341}}{कक्ष्याप्रक्रमसङ्ख्यया गणितयोः शेषौ रवीन्द्वो रवे-\\\relax र्द्व्यष्टेष्वब्धिकृताब्धिखेषुभुवनच्छिद्रेन्दवः कीर्तिताः\Dn{}\\\relax नन्दाङ्गाश्विनिशाकराः कृतिहताः सम्यक् सहस्रस्य ते\\\relax द्व्यग्रं वाच्यमहर्गणः कलिभुजो याताश्च तत्पर्ययाः\DDn\,२४\DDn{}}
\Or{\AtKey{oG32.342-345}}{\hyperlink{eG32.342-345}{\color{Ochre}}}{\LeafS{152}न्यासः— \Stk{१९३५०४४४५८२\\४९७९७८१३९६६} रवेः}
\Or{}{}{\Stk{१२६९००००००\\३७२४९२००००} चन्द्रस्य}
\Or{}{}{अग्रान्तरम् १८०८१४४४५८२\Dn{} एते भागहाराग्रराश्योरपवर्तनं प्रयच्छन्ति\Dn{} वेदनवर्तुशून्ययमैः [ २०६९४ ] अपवर्त्य स्थापना\Dn{} २०६९४ एतैरपवर्तिता रविकक्ष्या २४०६३८९\Dn{} चन्द्रस्यापि १८००००\Dn{} अग्रान्तरमपवर्तितं ८७३७५३\Dn{}}
\Or{\AtKey{oG32.350-352}}{\hyperlink{eG32.350-352}{\color{Ochre}}}{एतैरपवर्तितभागहाराग्रान्तरराशिभिः कुट्टाकारन्यायेन लब्धो राशिः गुणयमाद्रिपुष्करर्तुशरांगाद्रीन्दुयमाः, अङ्कैरपि २१७६५६३७२३\Dn{} ‘ऊनाग्रच्छेदभाजिते शेष’मिति\Dn{} अयं राशिरूनाग्रच्छेदेनानेन १८०००० भक्तः शेषम् [३७२७]\Dn{}}
\Or{\AtKey{oG32.353-356}}{\hyperlink{eG32.353-356}{\color{Ochre}}}{[अनेन] शेषेणाधिकाग्रच्छेदो[ऽयं २४०६३८९] गुणितो जातः सप्तोदधियमाङ्गाष्टनन्दाष्टशरनन्दवसवः, अङ्कैरपि ८९५८९८६२४७\Dn{} अयं राशिरपवर्तनेनानेन [२०६९४ गुणितो जा]तः वस्विन्दूदधिभूतरन्ध्राग्नीन्दुरसयमाद्रिनन्दाग्निशरधृतयः, अङ्कैरपि १८५३९७२६१३९५४१८\Dn{} अयमेवाधिकाग्रेण युतो [वियदभ्रखखा]ब्धिवसुरुद्ररसाङ्गेन्दूदधिशरधृतयः, अङ्कैरपि १८५४१६६११८४००००\Dn{} अयं राशिर्द्विच्छेदाग्रः\Dn{}}
\Or{\AtKey{oG32.357-360}}{\hyperlink{eG32.357-360}{\color{Ochre}}}{अस्य भूदिनैः सहापवर्तित[खकक्ष्यया भागे कृते]ऽहर्गणो लभ्यते\Dn{} कथं पुनः खकक्ष्याया भूदिनस्य चापवर्तनम् ? उच्यते— कक्ष्याभिर्ग्रहानयने खकक्ष्याया अहर्गणो गुणकारः, स्वकक्ष्याभूदिनसंवर्गो भागहार इति खकक्ष्याया भूदिनानां चापवर्तनेन वियदम्बरतिथिनन्दैर्लब्धं खकक्ष्यातः कृतोदधिनगशररामाग्निरसगुणेन्दवः, अङ्कैरपि १३६३३५७४४\Dn{} भूदिनेभ्योऽपि शराब्धियमाद्रीन्दवः, अङ्कैरपि १७२४५\Dn{} अनेन भूदिनलब्धेन यथा स्वग्रहकक्ष्या गुणिता, अहर्गणापवर्तितखकक्ष्याभ्यासस्य भागहारा भवन्ति\Dn{}}
\Or{\AtKey{oG32.361-364}}{\hyperlink{eG32.361-364}{\color{Ochre}}}{पूर्वलिखितद्विच्छेदाग्रराशिरपवर्तितखकक्ष्याहर्गणसंवर्ग इत्यतः स्वभागहाराभ्यां विभज्य लब्धं सूर्याचन्द्रमसोर्यातभगणाः\Dn{} रवेः ३७२३, चन्द्रस्य ४९७७७\Dn{} यावत्र शेषौ तयोर्मण्डलशेषौ यथाक्रमेण निर्दिष्टौ भवतः\Dn{} अस्मिन्नेव द्विच्छेदाग्रे अपवर्तितखकक्ष्यया विभक्ते लब्धमहर्गणः रसविश्वाश्शतवर्गगुणिताः, अङ्कैरपि १३६००००\Dn{}}
\LabS{\AtKey{oG32.365}}{उद्देशकः—}
\VerseQs{\AtKey{oG32.366}}{कक्ष्याख्यातविधिक्रमेण गणितौ शेषौ कलानां क्रमात्\\\relax द्व्यङ्गेष्वब्धिशिलीमुखत्रिकनभोभूतेन्द्रियाष्ट्यो रवेः\Dn{}\\\relax चन्द्रस्यायुतताडिताः कृतरसा वस्वग्नयः सूक्ष्मका\\\relax वाच्यास्तद्भगणादयो दिनगणो द्व्यग्रं च ताभ्यां तयोः\DDn\,२५\DDn{}}
\Or{\AtKey{oG32.367-368}}{\hyperlink{eG32.367-368}{\color{Ochre}}}{\LeafS{153}न्यासः— रवेः \Stk{१६५५०३५४५६२\\४९७९७८१३९६६}}
\Or{}{}{चन्द्रस्यापि \Stk{२४३८६४००००\\३७२४९२००००}}
\Or{\AtKey{oG32.369-372}}{\hyperlink{eG32.369-372}{\color{Ochre}}}{अत्र कुट्टाकारस्य युगपत्सम्पादयितुमशक्यत्वात् पृथक् पृथक् कुट्टाकारेण सूर्याचन्द्रमसोर्मण्डलशेषावपवर्तनीयौ स्वच्छेदाभ्या‘मधिकाग्रभागहारं छिन्द्यादूनाग्रभागहारेणे’त्यनेन क्रमेणाहर्गणानयनम्\Dn{} तद्यथा— रवेः शेषभागहारावपवर्तितौ षड्भिः— \Stk{२७५८३९२४२७\\८२९९६३५६६१} एताभ्यामपवर्तितशेषभागहाराभ्यां कुट्टाकारश्चिन्त्यते\Dn{} तत्र भागशेषं षष्ट्या सङ्गुणय्यानेनैवापवर्तितभागहारेण भागं हृत्वा रवेर्लिप्ता लभ्यन्ते, लिप्ताशेषश्चातिरिच्यते\Dn{} स लिखित एव\Dn{}}
\Or{\AtKey{oG32.373-377}}{\hyperlink{eG32.373-377}{\color{Ochre}}}{तत्रेदं चिन्त्यते— षष्टिः केन गुणिता लिप्ताशेषमपनीयापवर्तितभागहारस्य शुद्धं भागं दास्यतीति\Dn{} एवं भागशेष उपलभ्यते\Dn{} स च ७३७७३१८०४१\Dn{} अथवा षष्टिः केन गुणिता एकमपनीय षड्भिरपवर्तितभागहारेण हृता शुद्धं भागं दास्यतीति एकापनयनकुट्टाकारमप्यानीय तेन भागशेषानयनं लिप्तानयनं च\Dn{} एकरूपापनयनेन कुट्टाकारो भागलब्धं च— \Stk{८१६१३०८४००\\५९}}
\Or{\AtKey{oG32.378-381}}{\hyperlink{eG32.378-381}{\color{Ochre}}}{अनेन कुट्टाकारेण पूर्वलिखितो भागशेषो लभ्यते\Dn{} ततः पुनरपि तेन भागशेषेण त्रिंशता च कुट्टाकारः क्रियते\Dn{} त्रिंशत् केन गुणिता भागशेषमप[नीय] षड्भिरपवर्तितभागहारस्य शुद्धं भागं दास्यतीति राशिशेष उपलभ्यते\Dn{} स च ५५०२३४६५२०\Dn{} एवं पुनरप्यनेन कुट्टाकारः क्रियते\Dn{} द्वादश केन गुणिता राशिशेषमपनीय तस्यैव षड्भिरपवर्तितभागहारस्य शुद्धं भागं दास्यतीति मण्डलशेष उपलभ्यते\Dn{} स च ३२२५०७४०९७\Dn{} अयमपवर्तितभागहारभाज्याभ्यामुत्पन्न इति षड्भिर्गुणितः प्रागुपन्यस्तोद्देशकमण्डलशेषो भवतीति सः पूर्वलिखित एव\Dn{}}
\Or{\AtKey{oG32.386-387}}{\hyperlink{eG32.386-387}{\color{Ochre}}}{एकापनयनेन [कुट्टाकारो] भागलब्धं च \Stk{७६०७९९९३५६\\११}\Dn{} भागलब्धैः पृथक् पृथग् राशिभागलिप्तानयनम्\Dn{}}
\Or{\AtKey{oG32.388-391}}{\hyperlink{eG32.388-391}{\color{Ochre}}}{\LeafS{154}एवं चन्द्रस्यापि शेषभागहारराशी क्रमेणायुतगुणिताष्टोत्तरशतेनापवर्त्य स्थापना— \Stk{२२५८\\३४४९}}
\Or{}{}{आभ्यां क्रमेण कुट्टाकारः पूर्ववत्\Dn{} षष्ट्या च भागशेषो लभ्यते, स च २२२२\Dn{} एकापनयनेनापि कुट्टाकारो भागलब्धं च \Stk{१७८२\\३१}\Dn{} पुनरपि भागशेषापनयनेन त्रिंशता च कुट्टाकारं कृत्वा राशिशेषो लभ्यते\Dn{} स च ३०४\Dn{} एकापनयनेनापि कुट्टाकारो भागलब्धं च \Stk{११५\\१}\Dn{}}
\Or{\AtKey{oG32.395-397}}{\hyperlink{eG32.395-397}{\color{Ochre}}}{ततः पुनरपि राशिशेषापनयनेन द्वादशानां च कुट्टाकारं कृत्वा मण्डलशेषो लभ्यते, स च ११७५\Dn{} एकापनयनेनापि कुट्टाकारो भागलब्धं च \Stk{२०१२\\७}\Dn{}}
\Or{}{}{अत्र चानीतो मण्डलशेष एवाष्टोत्तरशतेनायुतगुणितेनाभ्यस्तः प्रागुपन्यस्तोद्देशकमण्डलशेषो भवति ‘चन्द्रस्यायुतताडिताः कृतरसाः’ इत्यादि पूर्वलिखिता एव\Dn{}}
\Or{\AtKey{oG32.398}}{\hyperlink{eG32.398}{\color{Ochre}}}{एवं मण्डलशेषौ सूर्याचन्द्रमसोरवगम्य ‘अधिकाग्रभागहारं छिन्द्यादूनाग्रभागहारेणे’त्यनेन पूर्वक्रमेण गतमण्डलान्यहर्गणश्च पूर्वलिखित एव\Dn{}}
\Or{\AtKey{oG32.399-400}}{\hyperlink{eG32.399-400}{\color{Ochre}}}{अथवा योऽसौ पूर्वमण्डलशेषराशिनाऽनेन क्रमेणानीतः खखषड्घनेन गुणितः स्वकक्ष्याभागहारेणापहृतो यथाविहितलिप्ताशेषराशिरित्यत इदं विचिन्त्य[ते— खख]षड्घनः केन गुणितः सूर्याचन्द्रमसोः पृथक् पृथगभिहितलिप्ताशेषमपनीय स्वकक्ष्योक्तभागहाराभ्यामपहृतं पृथक् शुद्धं भागं प्रयच्छतीत्येवं कुट्टाकारे कृते सूर्याचन्द्रमसोः पृथक् पृथग्गतमण्डलानि तयोर्मण्डलशेषराशी च लभ्येते\Dn{} तानि मण्डलानि मण्डलशेषराशी च पूर्वलिखित एव\Dn{}}
\Or{\AtKey{oG32.401-403}}{\hyperlink{eG32.401-403}{\color{Ochre}}}{एवं त्र्यग्रकुट्टाकारोऽपि विगण्यते\Dn{} तद्यथा—}
\Or{}{}{उद्देशकः—}
\VerseQs{\AtKey{oG32.404}}{तिग्मांशोर्गगनाग्निदस्रगगनं सूर्याब्धिरामेषवो\\\relax रामाङ्गाब्धिवियत्कृशानुदहनाः शेषः स्मृतो माण्डलः\Dn{}\\\relax इन्दोरम्बरशून्यवेदगगनं रामाब्धिदस्रद्विकं\\\relax रन्ध्राद्र्यम्बरसप्तभूतयमलाः शेषो गुरोरुच्यते\DDn{}}
\VerseQs{\AtKey{oG32.405}}{\LeafS{155}व्योमाभ्राब्धिशरार्थसप्तगिरयो वस्वङ्कषट्षट्कका\\\relax भूतेन्द्वङ्करसाग्निदृष्टनिचयः कक्ष्याभिधानादयम्\Dn{}\\\relax त्र्यग्राहर्गणमण्डलानि विधिव[द् वाच्यानि] तत्सङ्ख्यया\\\relax कुट्टाकारविचित्रता परिगता यद्यश्मकोक्तक्रमात्\DDn\,२६\DDn{}}
\Or{\AtKey{oG32.406-409}}{\hyperlink{eG32.406-409}{\color{Ochre}}}{न्यासः—}
\Or{}{}{रवेः \Stk{३३०४६३५३४१२०२३०\\४७२३३२२६५४६७५१०}}
\Or{}{}{चन्द्रस्य \Stk{२५७०७९२२४३०४००\\३५३३०८६६२०००००}}
\Or{}{}{गुरोः \Stk{३६९१५६६९८७७५५४००\\५६०२२५४०७११७५०००}}
\Or{\AtKey{oG32.410-412}}{\hyperlink{eG32.410-412}{\color{Ochre}}}{अत्रैतयो [रविचन्द्रा]ग्रयोरन्तरं व्योमाग्निवसुनवाष्टषड्रुद्ररसशरभूताद्रिकृताम्बराग्नयः, अङ्कैरपि ३०४७५५६११६८९८३०\Dn{}}
\Or{}{}{[भागहाराग्रा]णां शून्याङ्कशरयमवसुदस्ररसनवेन्दुभिरपवर्तनम् , अङ्कैरपि १९६२८२५९०\Dn{} अनेनापवर्तिते रवेर्नवाष्टाग्निरसाम्बराब्धियमाः, अङ्कैरपि २४०६३८९ ; चन्द्रस्य शून्याम्बराकाशवियदष्टेन्दवः, अङ्कैरपि १८००००; अग्रान्तरमपवर्तितम् १५५२६३७\Dn{}}
\Or{\AtKey{oG32.413-415}}{\hyperlink{eG32.413-415}{\color{Ochre}}}{एताभ्यामपवर्तितभागहाराभ्यामपवर्तिताग्रान्तरेण कुट्टाकारो लब्धः स्वराङ्गाद्रिरामाङ्गरसाद्रिरसवसुलोकाः, अङ्कैरपि ३८६७६६३७६७\Dn{} अयमूनाग्रच्छेदेनापवर्तितेनापहृतः सन् अवशिष्टः स्वराङ्गाद्रिदहनाः ३७६७\Dn{} अयमपवर्तिताधिकाग्रभागहारेण गुणितः भूयश्चापवर्तनेन शून्याङ्कशरयमवसुदस्ररसनवेन्दुभिः [गुणितो] अधिकाग्रेण युतो जातो द्विच्छेदाग्रराशिः शून्याम्बरोदधिवियदग्नियमाकाशशरशराद्रिशून्येन्दुरसाम्बराङ्गाङ्काद्रिस्वरेन्दवः, अङ्कैरपि १७७९६०६१०७५५०२३०४००\Dn{}}
\Or{\AtKey{oG32.416-418}}{\hyperlink{eG32.416-418}{\color{Ochre}}}{अस्य द्विच्छेदाग्रस्य तृतीयच्छेदाग्रेण सह कुट्टाकारे क्रियमाणे निवृत्तकर्मच्छेदयोरभ्यासः छेदो भवति यमरसेन्दुमुनिशराश्विरसाद्रिजलधिशरमुनिरूपदहनाद्रिशून्याष्टाम्बरनवमुनिवस्वङ्गाष्टयः, अङ्कैरपि न्यासः— १६६८७९०८०७३१७५४७६२५७१\Dn{} अत्रोपन्यस्ततृतीयच्छेदेनाधिकाग्रच्छेदस्य भागस्तत्र शून्यमवशिष्यते\Dn{} तदेव शून्यं कुट्टाकार इति पूर्वनिष्पन्नं द्विच्छेदाग्रं त्र्यग्रं तत्पूर्वलिखितमेव\Dn{}}
\Or{\AtKey{oG32.419-420}}{\hyperlink{eG32.419-420}{\color{Ochre}}}{\LeafS{156}तस्य खकक्ष्योत्पन्नयोजनानामेवाङ्कराशिनाऽनेनाकाशोदधिवसुरूपशिखिशरकृतमनु लोकाङ्करविभागः १२९३१४४५३१८४०\Dn{} लब्धमहर्गणः शरवसुरूपाङ्गाद्रिविश्वाः १३७६१८५\Dn{}}
\Or{\AtKey{oG32.421}}{\hyperlink{eG32.421}{\color{Ochre}}}{एवमयं कुट्टाकारविधिर्विचिन्त्यमानो महोदधिजलतरणवदप्रमेय इति विरम्यते\Dn{}}
\Or{\AtKey{oG32.422-423}}{\hyperlink{eG32.422-423}{\color{Ochre}}}{एते ग्रहकुट्टाकाराः श्लोकैरप्युपनिबध्यन्ते\Dn{} तद्यथा—}
\VerseQs{\AtKey{oG32.424}}{भास्करादिशरीराय भास्करायुततेजसे\Dn{}\\\relax जगदुत्पत्तिसंहारहेतवे शम्भवे नमः\DDn\,१\DDn{}}
\VerseQs{\AtKey{oG32.425}}{कुट्टाकारश्च लाभश्च द्वन्द्वतो भगणादितः\Dn{}\\\relax निर्दिश्यते क्रमादत्र तद्विदां प्रीतये मया\DDn\,२\DDn{}}
\VerseQs{\AtKey{oG32.426}}{तिग्मांशो[र्नयन]नभोरसाब्धिनन्दाः [९४६०२]\\\relax तल्लब्धं भगणभवं नवेषुदस्राः [२५९]\Dn{}\\\relax राशीनां वसुनगखं गुणाः शिवाश्च [११३०७८]\\\relax लाभः स्याच्छरशशिनोऽद्रिरामसङ्ख्या [३७१५]\DDn\,३\DDn{}}
\VerseQs{\AtKey{oG32.427}}{रामाद्रिनागनवभूत[५९८७३]समांशकस्य\\\relax लब्धो[ऽत्र रुद्र]वियदङ्कशराः [५९०११] प्रदिष्टाः\Dn{}\\\relax लैप्तोऽद्रिवेदरसरूपमतङ्गजो[८१६४७]ऽधो\\\relax रूपाङ्कदस्रभुजगद्विकनागवेदाः [४८२८२९१]\DDn\,४\DDn{}}
\VerseQs{\AtKey{oG32.428}}{\LeafS{157}एकाद्रिरन्ध्रखरसास्तु [६०९७१] विलि[प्तिकानां\\\relax सञ्जातमेव] गुणकारमतोऽत्र लब्धम्\Dn{}\\\relax शीतांशुरन्ध्रकृतबाणगुणाग्निषट्क-\\\relax चन्द्राश्वि[२१६३३५४९१]सङ्ख्यमनु तस्य च तत्पराणाम्\DDn\,५\DDn{}}
\VerseQs{\AtKey{oG32.429}}{दस्रनाग[मुनिवेदपयोधिरूप १४४७८२ म]त्र गुणकारमुशन्ति\Dn{}\\\relax रूपनन्दजलधीन्दुनगाङ्गद्विद्विनागवियदग्नि[३०८२२६७१४९१]मधश्च\DDn\,६\DDn{}}
\VerseQs{\AtKey{oG32.430}}{षड्विंशतिर्जलधिरन्ध्र[९४२६]समानसङ्ख्यो\\\relax ज्ञेयः [प्रतत्परभवो] गुणकारराशिः\Dn{}\\\relax शीतांशुरन्ध्रमनुनन्दशशाङ्कदस्र-\\\relax व्योमाब्धिशून्यरवयः [१२०४०२१९१४९१] खलु तत्र लब्धम्\DDn\,७\DDn{}}
\VerseQs{\AtKey{oG32.431}}{एक एव स्मृतश्छेदश्चक्रादीनां विवस्वतः\Dn{}\\\relax प्रतत्परान्तमा[नानां] खाम्बरेषुमहीभृतः [७५००]\DDn\,८\DDn{}}
\VerseQs{\AtKey{oG32.432}}{शीतरश्मि[भगणैः] प्रकुट्टिते\\\relax सप्तरामवसुषट्स्वराद्रयः [७७६८३७]\Dn{}\\\relax लब्धराशिनिचयो व्यवस्थितः\\\relax पुष्कराग्निकृतनागबाहवः [२८४३३]\DDn\,९\DDn{}}
\VerseQs{\AtKey{oG32.433}}{राशितोऽपि रसदस्रतापसा\\\relax व्योमवेदगगनाश्विनो [२०४०७२६] गुणः\Dn{}\\\relax तत्र लब्धनिचयो विकथ्यते\\\relax रुद्रवह्निरसनन्दपन्नगाः [८९६३११]\DDn\,१०\DDn{}}
\VerseQs{\AtKey{oG32.434}}{चन्द्रसूर्यगगनाब्धिपावका [३४०१२१]\\\relax भागशेषगुणकारसंज्ञितः\Dn{}\\\relax भूतबाणशरचन्द्रकुञ्जराः\\\relax सागराम्बुनिवहाश्च [४४८१५५५] लब्धकः\DDn\,११\DDn{}}
\VerseQs{\AtKey{oG32.435}}{\LeafS{158}नागबाणशिवदस्र[२११५८]सम्मितो\\\relax लिप्तिकासु विगणय्य कीर्त्यते\Dn{}\\\relax नन्दरुद्रगिरयोऽश्विभूधरा\\\relax [अष्टयोऽत्र १६७२७११९] गणितेन लभ्यते\DDn\,१२\DDn{}}
\VerseQs{\AtKey{oG32.436}}{वेदविश्वरसरूप[१६१३४]सम्मितं\\\relax शीतरश्मिविकलासमुद्भवः\Dn{}\\\relax बाणरूपगुणशक्रपावका\\\relax भूतषट्कमुनयः [७६५३१४३१५] परः स्मृतः\DDn\,१३\DDn{}}
\VerseQs{\AtKey{oG32.437}}{तत्परेषु धृतिभूतषट्कका [६५१८]\\\relax निर्दिशन्ति गुणकारसङ्ख्यया\Dn{}\\\relax ऋक्षनन्दशशिरामकुञ्जर-\\\relax व्योमबाणशरधार्तवो[१८५५०८३१९२७]ऽपरः\DDn\,१४\DDn{}}
\VerseQs{\AtKey{oG32.438}}{तत्परेषु परतश्च कीर्तिता\\\relax रामनन्दयमदस्रकाः [२२९३] क्रमात्\Dn{}\\\relax रुद्रबाणगिरिदस्रसागरा\\\relax भूतषट्कतिथिनन्दविक्रमाः [३९१५६५४२७५११]\DDn\,१५\DDn{}}
\VerseQs{\AtKey{oG32.439}}{अंशादारभ्य शीतांशोः पञ्च [५] पञ्च [५] गुणः परः\Dn{}\\\relax छेदः कल्प्यः क्रमादत्र दन्तशैल[७३२]समन्वितः\DDn\,१६\DDn{}}
\VerseQs{\AtKey{oG32.440}}{नन्दर्षिनागागरसा रसाष्ट-\\\relax प्रालेयरश्म्यद्रि[७१८६६७८७९]समानसङ्ख्यः\Dn{}\\\relax इन्दूच्च[कस्य गुणकोऽत्र] भचक्रदृष्टः\\\relax चन्द्राङ्गलोकयमदस्रयमाश्च [२२२३६१] लब्धः\DDn\,१७\DDn{}}
\VerseQs{\AtKey{oG32.441}}{\LeafS{159}अब्धीषु[दस्राश्विनभो यमेन्दु-]\\\relax षट्क[६१२०२२५४]प्रमाणो गुणकारराशिः\Dn{}\\\relax लब्धोऽद्रिलोकाश्विनगाश्विदस्रा [२२७२३७]\\\relax राशिक्रमादत्र विगण्यमानः\DDn\,१८\DDn{}}
\VerseQs{\AtKey{oG32.442}}{वेदाष्टबाणाङ्गरसा नवाष्ट-\\\relax प्रालेयरश्मि[१८९६६५८४]क्रमसङ्ख्ययोक्तः\Dn{}\\\relax अंशक्रमादग्नियमाङ्गसूर्य-\\\relax शीतांशुदस्रा [२११२६२३] गणितेन लब्धः\DDn\,१९\DDn{}}
\VerseQs{\AtKey{oG32.443}}{लिप्तागतो दन्तनभोद्रिनाग-\\\relax व्योमेषवो[५०८७०३२]ऽस्मिन् गुणकारराशिः\Dn{}\\\relax नक्षत्रषट्पर्वतनन्दरन्ध्र-\\\relax लोकाग्नि[३३९९७६२७]सङ्ख्यः कथितोऽत्र लब्धः\DDn\,२०\DDn{}}
\VerseQs{\AtKey{oG32.444}}{विलिप्तिकाया शशिसप्तदन्त-\\\relax क्षोणीधराः [७३२७१] स्युर्गुणकारसंख्या\Dn{}\\\relax लोकाङ्गदिङ्नागकृशानुनन्दा\\\relax दस्रान्विता [२९३८१०६३] लाभमुशन्ति तज्ज्ञाः\DDn\,२१\DDn{}}
\VerseQs{\AtKey{oG32.445}}{अष्टाङ्गधात्रीधररामनन्द[९३७६८]-\\\relax सङ्ख्यासमानोऽत्र हि तत्परोत्थम्\Dn{}\\\relax तन्मात्रनन्दाग्निशशाङ्करूप-\\\relax व्योमाङ्गबाणाश्वियमाश्च [२२५६०११३९५] लब्धः\DDn\,२२\DDn{}}
\VerseQs{\AtKey{oG32.446}}{प्रतत्प[रायाः] क्रमशोऽब्धिशैल-\\\relax वस्वङ्कषट्केन्दु[१६९८७४]समानसङ्ख्यः\Dn{}\\\relax लब्धश्च रुद्राष्टशशाङ्कलोक-\\\relax शून्येषुदस्राश्विशराब्धिदस्राः [२४५२२५०३१८११]\DDn\,२३\DDn{}}
\VerseQs{\AtKey{oG32.447}}{\LeafS{160}राश्यादीनां क्रमा[\ldots{}]\Dn{}\\\relax द्वादश[१२]श्च ततः पञ्च[५] [पञ्च ५ यावत्तु] तत्परम्\DDn\,२४\DDn{}}
\VerseQs{\AtKey{oG32.448}}{सप्ताद्रिचन्द्राङ्गनभोङ्गबाण-\\\relax दस्राङ्ग[६२५६०६१७७]सङ्ख्यं गुणकारमाहुः\Dn{}\\\relax [लाभश्च पातस्य] गणेषु सम्यक्\\\relax दस्राश्वशून्याश्विनवप्रमाणः [९२०७२]\DDn\,२५\DDn{}}
\VerseQs{\AtKey{oG32.449}}{शीतांशुशून्याब्धिकृशानुषट्क-\\\relax पञ्चेषुरुद्रं [११५५६३४०१] प्रवदन्ति तज्ज्ञाः\Dn{}\\\relax त्रिच्छिद्रशून्याब्धिनभो यमाश्च [२०४०९३]\\\relax लाभो[ऽत्र] राशिक्रमसम्प्रभूतः\DDn\,२६\DDn{}}
\VerseQs{\AtKey{oG32.450}}{शीतांशुसप्ताङ्गकृशानुवेद-\\\relax षट्लोकदस्रा [२३६४३६७१] गुणकारभूताः\Dn{}\\\relax हिमांशुनन्दाङ्गयमेषुसूर्या [१२५२६९१]\\\relax लाभोऽनु भागक्रमसङ्ख्ययोक्तम्\DDn\,२७\DDn{}}
\VerseQs{\AtKey{oG32.451}}{अष्टेषुवस्विन्दुषडेकवेदाः [४१६१८५८]\\\relax प्रोक्ताः कलानां गुणकारसंख्याः\Dn{}\\\relax पञ्चाग्निदस्राम्बरलोकदस्र-\\\relax विश्वैः [१३२३०२३५] समानं प्रवदन्ति लब्धम्\DDn\,२८\DDn{}}
\VerseQs{\AtKey{oG32.452}}{वेदाङ्कभूभृद्यमसप्तनागा [८७२७९४]\\\relax राशिर्विलिप्तागुणकारयुक्त्या\Dn{}\\\relax लब्धः क्रमेणात्र नगाम्बराष्ट-\\\relax दस्राद्रिवेदाङ्गरसेन्दवः [१६६४७२८०७] स्युः\DDn\,२९\DDn{}}
\VerseQs{\AtKey{oG32.453}}{\LeafS{161}यस्तत्परेभ्यो गुणकारराशि-\\\relax र्वस्वङ्गषट्सप्तकृशानवो[३७६६८]ऽत्र\Dn{}\\\relax लब्धोऽपि सप्ताम्बरबाण[सप्त]-\\\relax सप्ताम्बरेन्द्वग्निकृत[४३१०७७५०७]प्रमाणः\DDn\,३०\DDn{}}
\VerseQs{\AtKey{oG32.454}}{नन्दाग्निनन्दवसुषट्कशशाङ्क[१६८९३९]सङ्ख्यं\\\relax प्रतत्पराणां प्रवदन्ति गुण्यम्\Dn{}\\\relax एकाद्रिबाणाद्रिनवेषुचन्द्र-\\\relax शून्याम्बराष्टी शशिनश्च [११६००१५९७५७१] लब्धः\DDn\,३१\DDn{}}
\VerseQs{\AtKey{oG32.455}}{भगणानां द्विक[२]च्छेदो राशीनां द्वादशो[१२]च्यते\Dn{}\\\relax अंशादिनिचयानां तु पञ्चकः [५] कथ्यते बुधैः\DDn\,३२\DDn{}}
\VerseQs{\AtKey{oG32.456}}{भौमस्य विश्वार्कदिगष्टयः [१६१०१२१३] स्यु-\\\relax र्भपर्ययाणां गुणकारजातः\Dn{}\\\relax लब्धोऽत्र सप्ताग्निसमुद्रलोक-\\\relax दस्र[२३४३७]प्रमाणं कथितं क्रमेण\DDn\,३३\DDn{}}
\VerseQs{\AtKey{oG32.457}}{नन्दाब्धिशून्येषुशशाङ्कदस्र-\\\relax वेदाग्नयो[३४२१५०४९]ऽस्मिन् गुणकारमानम्\Dn{}\\\relax राशिक्रमाल्लोककृताङ्गसप्त-\\\relax नन्देषवो [५९७६४३] लब्धिचयं निरुक्तम्\DDn\,३४\DDn{}}
\VerseQs{\AtKey{oG32.458}}{भागप्रमाणं कृतशून्यवेद-\\\relax नन्देन्दुविश्वं [१३१९४०४] प्रवदन्ति गुण्यम्\Dn{}\\\relax लब्धस्य चन्द्राङ्ककृशानुचन्द्र-\\\relax च्छिद्राङ्ग[६९१३९१]तुल्या विहिताऽत्र सङ्ख्या\DDn\,३५\DDn{}}
\VerseQs{\AtKey{oG32.459}}{\LeafS{162}[लैप्तस्तु] दस्राङ्कशशाङ्कलोक-\\\relax षण्णागरूपाणि [१८६३१९२] गुणो गुणज्ञैः\Dn{}\\\relax दृष्टाऽत्र लब्धिस्तु शशाङ्कलोक-\\\relax [सप्ताम्बराष्टेषु]गजेषु [५८५८०७३१]तुल्यम्\DDn\,३६\DDn{}}
\VerseQs{\AtKey{oG32.460}}{विलिप्तिकानां रसषट्कदस्र-\\\relax पञ्चेषुरूपाणि [१५५२६६] गुणः प्रतीतः\Dn{}\\\relax लाभः शरार्थाङ्गकृशानुशून्य-\\\relax रन्ध्राश्विनन्दद्विक[२९२९०३६५५]तुल्यमाहुः\DDn\,३७\DDn{}}
\VerseQs{\AtKey{oG32.461}}{लोकाङ्गदस्राष्टधृति[१८८२६३]प्रमाणं\\\relax गुण्यं क्रमात्तत्परसङ्ख्ययाऽस्मिन्\Dn{}\\\relax बाणाग्निषट्सप्तनगाम्बराङ्क-\\\relax शून्याग्निशीतांशुयमाश्च [२१३०९०७७६३५] लब्धः\DDn\,३८\DDn{}}
\VerseQs{\AtKey{oG32.462}}{दस्राश्विसप्ताष्टकृत[४८७२२]प्रमाणं\\\relax प्रतत्पराणां निचयो गुणस्य\Dn{}\\\relax रूपेषुषट्काग्निनभोश्विवेद-\\\relax वस्वष्टशून्याग्निगुणाश्च [३३०८८४२०३६५१] लब्धः\DDn\,३९\DDn{}}
\VerseQs{\AtKey{oG32.463}}{मण्डलानां गृहाणां च छेदो द्वादशकः [१२] स्मृतः\Dn{}\\\relax पञ्च[५]पञ्च[५] परेषां तु भागादीनामिति स्थितिः\DDn\,४०\DDn{}}
\VerseQs{\AtKey{oG32.464}}{\LeafS{163}अङ्गाद्रिदस्रक्षिति[\ldots{}\\\relax २३५८७२७६ \ldots{}]जस्य गुण्यः\Dn{}\\\relax भपर्ययाणां नवसूर्यनाग-\\\relax षड्दस्र[२६८१२९]सङ्ख्यं क्रमशश्च लब्धः\DDn\,४१\DDn{}}
\VerseQs{\AtKey{oG32.465}}{राशिक्रमे[णाङ्क]शशाङ्कनाग-\\\relax षण्णन्दनागेषुसमो[५८९६८१९] गुणः स्यात्\Dn{}\\\relax सप्ताष्टलोकाब्धिनभस्सनाग[८०४३८७]-\\\relax निर्दिष्टसंख्यो विधिवच्च लब्धः\DDn\,४२\DDn{}}
\VerseQs{\AtKey{oG32.466}}{भागेषु वेदाश्विसमुद्रनन्द-\\\relax बाणाष्टचन्द्रान् [१८५९४२४] गुणकारमाहुः\Dn{}\\\relax छिद्राग्निलोकाङ्कनभोऽङ्गशैल[७६०९३३९]-\\\relax संख्याप्रमाणं खलु तत्र लब्धम्\DDn\,४३\DDn{}}
\VerseQs{\AtKey{oG32.467}}{सिद्धं कलानां यमबाणनन्द-\\\relax वेदेषुचन्द्रान् [१५४९५२] गुणकारमाहुः\Dn{}\\\relax लाभः शराङ्काङ्गरसाब्धिशून्य-\\\relax वस्वग्नि[३८०४६६९५]सङ्ख्यो गणकैर्निरुक्तः\DDn\,४४\DDn{}}
\VerseQs{\AtKey{oG32.468}}{राशिर्विलिप्तागुणकारसंज्ञो\\\relax दस्राद्रिचन्द्राग्नितिथि[१५३१७२]प्रमाणम्\Dn{}\\\relax नन्दाद्रिचन्द्राष्टगिरीषुषट्क-\\\relax भूताश्विदस्रा [२२५६५७८१७९] विधिनाऽत्र लब्धः\DDn\,४५\DDn{}}
\VerseQs{\AtKey{oG32.469}}{\LeafS{164}उक्तो गुणस्तत्परसङ्ख्ययाऽत्र\\\relax पूर्णाङ्कसंस्कारधृतिं [१८४८९०] वदन्ति\Dn{}\\\relax चन्द्राङ्कशून्येषुरसाब्धिचन्द्र-\\\relax लोकाब्धिलोकाष्टि [१६३४३१४६५०९१] समश्च लाभः\DDn\,४६\DDn{}}
\VerseQs{\AtKey{oG32.470}}{षट्सप्तदस्राष्टनभः सरूपं [१०८२७६]\\\relax प्रतत्पराणां गुणनाऽथ लब्धम्\Dn{}\\\relax चन्द्राङ्कवस्वेषुषडेकदस्र-\\\relax षट्पञ्चदस्राब्धिशिलोच्चयार्थान् [५७४२५६२१६५८९१]\DDn\,४७\DDn{}}
\VerseQs{\AtKey{oG32.471}}{विंशति[२०]श्च तथा षष्टि[६०]श्छेदो मण्डलराशिजः\Dn{}\\\relax भागादीनां क्रमात् पञ्च[५] प्रवदन्ति मनीषिणः\DDn\,४८\DDn{}}
\VerseQs{\AtKey{oG32.472}}{अष्टौ गुणव्योमकृशानुभूत-\\\relax शून्याङ्गशैला [७६०५३०३८] गुणजः समूहः\Dn{}\\\relax पञ्चेषुभूताद्रिसुधामयूखा [१७५५५]\\\relax लब्धो गुरोः स्याद् भगणक्रमेण\DDn\,४९\DDn{}}
\VerseQs{\AtKey{oG32.473}}{वेदाद्रिदस्राग्निशराश्विनाग-\\\relax दस्रा [२८२५३२७४] गुणो राशिविधानदृष्टः\Dn{}\\\relax लब्धोऽङ्कतत्त्वाष्टनग[७८२५९]प्रमाणो\\\relax निरुच्यतेऽस्मिन् गणितप्रसिद्धेः\DDn\,५०\DDn{}}
\VerseQs{\AtKey{oG32.474}}{नन्दाद्रिवस्वष्टनभोऽद्रिवेदा [४७०८८७९]\\\relax राशिर्गुणाख्यः खलु भागजातः\Dn{}\\\relax भूताङ्कतिग्मांशुनवाग्नि[३९१२९५]तुल्यं\\\relax लाभप्रमाणं प्रवदन्ति तज्ज्ञाः\DDn\,५१\DDn{}}
\VerseQs{\AtKey{oG32.475}}{सप्तेन्दुशैलाम्बरलोकनागान् [८३०७१७]\\\relax लिप्ताक्रमात् गुण्यमुशन्ति तज्ज्ञाः\Dn{}\\\relax नन्देन्दुधृत्यब्धिशशाङ्कवेदा [४१४१८१९]\\\relax लाभः कलानां कथितो विगण्य\DDn\,५२\DDn{}}
\VerseQs{\AtKey{oG32.476}}{\LeafS{165}विलिप्तिकानां शशिषट्कनागा\\\relax दस्राष्टषड्भि[६८२८६१]र्गुणकारजातम्\Dn{}\\\relax रूपाङ्कनन्दाद्रिनगाश्विवेद-\\\relax शून्याश्विनो[२०४२७७९९१]ऽस्मिन् प्रवदन्ति लब्धम्\DDn\,५३\DDn{}}
\VerseQs{\AtKey{oG32.477}}{दन्ताङ्गनन्दाद्रिसुधामयूख [१७९६३२]-\\\relax सङ्ख्यो गुणश्चात्र हि तत्पराणाम्\Dn{}\\\relax सप्ताम्बराद्र्यष्टियमाब्धिदस्रान्\\\relax दन्तैः समेतान् [३२२४२१६७०७] कथयन्ति लब्धम्\DDn\,५४\DDn{}}
\VerseQs{\AtKey{oG32.478}}{एकाग्निरामेषुधृति[१८५३३१]प्रमाणं\\\relax प्रतत्पराणां गुणनाऽत्र लब्धम्\Dn{}\\\relax रूपाद्रिशीतांशुनगाष्टवेद-\\\relax व्योमाङ्कतन्मात्रनवाङ्कचन्द्राः [१९९५९०४८७१७१]\DDn\,५५\DDn{}}
\VerseQs{\AtKey{oG32.479}}{मण्डलानां च राशीनां छेदो द्वादशकः[१२] स्मृतः\Dn{}\\\relax भागलिप्तादिराशीनां छेदः पञ्चैव[५] कथ्यते\DDn\,५६\DDn{}}
\VerseQs{\AtKey{oG32.480}}{नन्दाब्धिशून्याङ्गकृताभ्रशून्य-\\\relax शैला [७००४६०४९] भृगूच्चस्य गुणो गणानाम्\Dn{}\\\relax लाभोऽब्धिरामाद्रिशिवाग्नि[३११७३४]तुल्यः\\\relax सङ्ख्याविधानक्रमसङ्ख्ययोक्तम्\DDn\,५७\DDn{}}
\VerseQs{\AtKey{oG32.481}}{पक्षेषुवेदाम्बरचन्द्रशैल-\\\relax नागाग्नयो [३८७१०४५२] राशिगुणः प्रदिष्टः\Dn{}\\\relax लब्धो निशानाथहुताशनाग्नि-\\\relax शैलाङ्गशून्याश्विसमः [२०६७३३१] समूहः\DDn\,५८\DDn{}}
\VerseQs{\AtKey{oG32.482}}{\LeafS{166}दस्रापगानाथशिलोच्चयेन्दु-\\\relax [शराब्धिषट् ६४५१७४२ सङ्ख्य]समोंऽशगुण्यः\Dn{}\\\relax तन्मात्रभूताङ्गरसाग्निलोक-\\\relax व्योमेन्दवो [१०३३६६५५] राशिरथात्र लब्धः\DDn\,५९\DDn{}}
\VerseQs{\AtKey{oG32.483}}{अङ्गाङ्गपक्षोदधिचन्द्रशक्रा [१४१४२६६]\\\relax राशिः कलानां गुणकारजातः\Dn{}\\\relax [शशाङ्क]लोकाङ्कशशाङ्कबाण-\\\relax च्छिद्रेषुलोकेन्दु[१३५९५१९३१]समोऽत्र लाभः\DDn\,६०\DDn{}}
\VerseQs{\AtKey{oG32.484}}{अष्टाश्विनागाग्निकृताङ्ग[६४३८२८]तुल्यं\\\relax प्राहुर्गुणाख्यं विकलासु जातम्\Dn{}\\\relax लब्धश्च रूपाद्रिविवस्वदग्नि-\\\relax वेदाग्निशीतांशुनगाग्नयः [३७१३४३१२७१] स्युः\DDn\,६१\DDn{}}
\VerseQs{\AtKey{oG32.485}}{सङ्ख्याक्रमात्तत्परराशिगुण्यः\\\relax पक्षाष्टभूभृद्दहनार्क[१२३७८२]सङ्ख्यः\Dn{}\\\relax लोकाष्टपक्षाङ्कयमेषुषट्क-\\\relax रामाष्टपक्षाब्धि[४२८३६५२९२८३]समोऽत्र लाभः\DDn\,६२\DDn{}}
\VerseQs{\AtKey{oG32.486}}{प्रतत्पराणां गुणकारराशिः\\\relax अङ्गक्षमाभृद्गगनाङ्क[९०७६]सङ्ख्यः\Dn{}\\\relax रूपेषुवस्वङ्गषडद्रिपक्ष-\\\relax पञ्चाब्धिनागान् धृतिकञ्च [१८८४५२७६६८५१] लब्धः\DDn\,६३\DDn{}}
\VerseQs{\AtKey{oG32.487}}{मण्डलानां सराशीनां छेदो द्वादशकः [१२] स्मृतः\Dn{}\\\relax शक्रारिपूज्यभागादेः पञ्च[५]पञ्चैव [५] [कल्प्यते]\DDn\,६४\DDn{}}
\VerseQs{\AtKey{oG32.488}}{\LeafS{167}रुद्राश्वि[भूताङ्गनभोग्निरुद्रा ११३०६५२११]\\\relax गु[णः प्रदि]ष्टो भगणेषु तज्ज्ञैः\Dn{}\\\relax तिग्मद्युतेरात्मजलब्धराशिः\\\relax दस्राभ्रबाणाम्बररात्रिनाथाः [१०५०२]\DDn\,६५\DDn{}}
\VerseQs{\AtKey{oG32.489}}{वेदाष्टभूताङ्ककृशानुरूप-\\\relax चन्द्रर्तवो[६११३९५८४]ऽस्मिन् गुणकारराशिः\Dn{}\\\relax राशिक्रमाल्लब्धसमस्तु सङ्ख्यः\\\relax सप्ताब्धिचन्द्राष्टरसा [६८१४७] निरुक्ताः\DDn\,६६\DDn{}}
\VerseQs{\AtKey{oG32.490}}{छिद्राग्निचन्द्राङ्गशराङ्कनाग-\\\relax प्रालेयरश्मि[१८९५६१३९]प्रभवो गुणाख्यः\Dn{}\\\relax अंशावधेरग्निरसाष्टलोक-\\\relax रामर्तवो [६३३८६३] लाभभवः समूहः\DDn\,६७\DDn{}}
\VerseQs{\AtKey{oG32.491}}{सप्ताब्धिशैलोदधिषट्कदस्राः [२६४७४७]\\\relax दृष्टः समूहो गुणकारजन्मा\Dn{}\\\relax लिप्ताक्रमादत्र विगण्यमानो\\\relax रामाङ्गरुद्राग्निशरा[५३११६३]श्च लाभः\DDn\,६८\DDn{}}
\VerseQs{\AtKey{oG32.492}}{शीतांशुदस्राम्बररुद्रनागा [८११०२१]\\\relax राशिर्विलिप्ताप्रभवो गुणस्य\Dn{}\\\relax सप्ताष्टनेत्राङ्कयमाङ्गसप्त-\\\relax नन्द[९७६२९२८७]प्रमाणा विहिताऽत्र लब्धिः\DDn\,६९\DDn{}}
\VerseQs{\AtKey{oG32.493}}{\LeafS{168}निर्दिश्यते तत्परराशिगुण्यः\\\relax सूर्याग्निशून्याङ्क[निशाधिनाथाः १९०३१२]\Dn{}\\\relax लाभोऽद्रिशून्येषु[शराङ्ग]भूत-\\\relax वेदाद्रिरामामृतसन्मयूखाः [१३७४५६५५०७]\DDn\,७०\DDn{}}
\VerseQs{\AtKey{oG32.494}}{प्रतत्पराणां नवशून्यबाण-\\\relax भूताष्टचन्द्रा [१८५५०९] गुणनाऽथ लाभः\Dn{}\\\relax रुद्राश्विवेदाङ्कसमुद्रपक्ष-\\\relax च्छिद्राग्निशून्यं फणिभृत्समेतम् [८०३९२४९४२११]\DDn\,७१\DDn{}}
\VerseQs{\AtKey{oG32.495}}{चतुष्को [४] भगणच्छेदो राशीनां द्वादशैव [१२] च\Dn{}\\\relax छेदः क्रमेण पञ्चो[५]क्तः सौरस्य लवतः स्फुटः\DDn\,७२\DDn{}}
\VerseQs{\AtKey{oG32.496}}{अग्नीषुनन्दाग्निशशाङ्कसूर्य-\\\relax वेदाग्नयः [३४१२१३९५३] स्युर्भगणोत्थगुण्यः\Dn{}\\\relax शीतांशुकेन्द्रस्य गुणाङ्करूप-\\\relax रामाष्टलोकार्क[१२३८३१९३]समश्च लब्धः\DDn\,७३\DDn{}}
\VerseQs{\AtKey{oG32.497}}{तद्राशितो रामनभोऽद्रिसप्त-\\\relax दस्राश्विवस्वद्रि[७८२२७७०३]समो गुणः स्यात्\Dn{}\\\relax लब्धोऽश्विनागाम्बरपन्नगाङ्ग-\\\relax शून्याब्धिरामा [३४०६८०८२] गणकैर्निरुक्तः\DDn\,७४\DDn{}}
\VerseQs{\AtKey{oG32.498}}{रामाङ्गदस्राद्रिभुजङ्गचन्द्र-\\\relax षट्काश्वि[२६१८७२६३]सङ्ख्योंऽशकजो गुणः स्यात्\Dn{}\\\relax रूपाङ्गसप्तेषुगुणेन्दुदस्र-\\\relax वेदाग्नि[३४२१३५७६१]सङ्ख्यं प्रवदन्ति लब्धम्\DDn\,७५\DDn{}}
\VerseQs{\AtKey{oG32.499}}{\LeafS{169}लिप्तागतोऽस्मिन् गुणकारराशिः\\\relax वेदाश्विनागाग्निनगाग्निवेदाः [४३७३८२४]\Dn{}\\\relax पञ्चेन्दुरामाश्विगुणा[ङ्गनाग-\\\relax नेत्राब्धि]लोकाः[३४२८६३२३१५] खलु तत्र लब्धः\DDn\,७६\DDn{}}
\VerseQs{\AtKey{oG32.500}}{विलिप्तिकानां गुणकारराशिः\\\relax सप्ताग्निनागाग्निशशाङ्क[१३८३७]तुल्यः\Dn{}\\\relax नन्दाद्रिनागस्वरशून्यनाग-\\\relax शून्येषुषट्[६५०८०७८७९]तुल्यकमत्र लब्धम्\DDn\,७७\DDn{}}
\VerseQs{\AtKey{oG32.501}}{दृष्टो गुणस्तत्परराशिलब्धः\\\relax शून्याष्टनागाग्निरवि[१२३८८०]प्रमाणम्\Dn{}\\\relax रुद्राम्बराद्र्यङ्गकृताग्निरन्ध्र-\\\relax बाणाङ्कवेदाः सगुणाश्च [३४९५९३४६७०११] लब्धः\DDn\,७८\DDn{}}
\VerseQs{\AtKey{oG32.502}}{प्रतत्पराणां जिनवह्निदस्र-\\\relax शक्रा [१४२३२४] गुणस्तत्र [तु] लब्धराशिः\Dn{}\\\relax रूपेषुदस्राङ्कवसुस्वराश्वि-\\\relax नागेषुनागाङ्कनभो जिनाश्च [२४०९८५८२७८९२५१]\DDn\,७९\DDn{}}
\VerseQs{\AtKey{oG32.503}}{छेदोऽपवर्तको ज्ञेयो राशीनां द्वादशात्मकः [१२]\Dn{}\\\relax भागादीनां क्रमाच्छेदाः पञ्च [५] दृष्टाः क्रमाद् बुधैः\DDn\,८०\DDn{}}
\VerseQs{\AtKey{oG32.504}}{रन्ध्रशून्येषुदस्राद्रिषट्क[६७२५०९]तुल्योऽधिको गुणः\Dn{}\\\relax लब्धराशिः क्रमाद् व्योम[सप्ताङ्ग]ाम्बरदस्रकाः [२०६७०]\DDn\,८१\DDn{}}
\VerseQs{\AtKey{oG32.505}}{\LeafS{170}चन्द्राग्न्यम्बरसप्ताब्धियमषट्को[६२४७०३१]ऽवमो गुणः\Dn{}\\\relax लब्धोऽपि नववेदाद्रिशैलरन्ध्राणि [९७७४९] कीर्त्यते\DDn\,८२\DDn{}}
\VerseQs{\AtKey{oG32.506}}{अपक्रमस्य सप्ताब्धिपुष्कराणि [३४७] गुणः क्रमात्\Dn{}\\\relax लब्धराशिः क्रमाद् दृष्टो [रूपवेद]निशाकरः [१४१]\DDn\,८३\DDn{}}
\VerseQs{\AtKey{oG32.507}}{युगाधिमासैर्मुनिचन्द्रलोक-\\\relax व्योमाम्बराङ्को धृतयश्च [१८९००३१७] दृष्टः\Dn{}\\\relax गुण्योऽत्र लब्धोऽपि शराष्टशून्य-\\\relax नवेन्दवो[१९०८५]ऽस्मिन् भगणेषु नित्यम्\DDn\,८४\DDn{}}
\VerseQs{\AtKey{oG32.508}}{शीतांशुरन्ध्राग्निनभःशिवाश्वि-\\\relax सूर्यैः [१२२११०३९१] समानो गुणकारराशिः\Dn{}\\\relax लोकाब्धिषण्णन्दमुनीन्द्र[१४७९६४३]सङ्ख्यो\\\relax लब्धोऽत्र राशिः खलु राशिजातः\DDn\,८५\DDn{}}
\VerseQs{\AtKey{oG32.509}}{रसाग्निवस्वब्धिकृशानुसप्त-\\\relax वेदाश्विनः [२४७३४८३६] स्युर्गुणकारराशिः\Dn{}\\\relax रूपेषुभूतैकनवाङ्कनागा [८९९१५५१]\\\relax लब्धः क्रमेणांशककर्मसिद्धः\DDn\,८६\DDn{}}
\VerseQs{\AtKey{oG32.510}}{वस्वद्रिवेदेन्द्रगजाग्नि[३८१४४७८]सङ्ख्यो\\\relax लिप्तासु दृष्टो गुणकारराशिः\Dn{}\\\relax नन्देन्दुनागाद्रिनवैकलोक-\\\relax नाग[८३१९७८१९]प्रमाणं प्रवदन्ति लब्धम्\DDn\,८७\DDn{}}
\VerseQs{\AtKey{oG32.511}}{\LeafS{171}नन्दाब्धिपञ्चाश्विमनु[१४२५४९]प्रमाणं\\\relax दृष्टो विलिप्तागुणकारसिद्धिः\Dn{}\\\relax रुद्राद्रिसंस्कारशराङ्गनाग-\\\relax प्रालेयरश्मिं [१८६५४८७११] प्रवदन्ति लाभम्\DDn\,८८\DDn{}}
\VerseQs{\AtKey{oG32.512}}{सङ्ख्या [गुणस्या]पि च तत्पराणां\\\relax रसा नभोऽङ्गाब्धिकृशानुचन्द्राः [१३४६०६]\Dn{}\\\relax लोकाष्टषण्णन्दकृशानुदस्र-\\\relax च्छिद्राङ्गबाणाः सदिशश्च [१०५६९२३९६८३] लब्धः\DDn\,८९\DDn{}}
\VerseQs{\AtKey{oG32.513}}{प्रतत्परेभ्योऽर्ककृताग्निनन्द [९३४१२]-\\\relax राशिर्निरुक्तो गुणकारजातः\Dn{}\\\relax एकाग्निभूताष्ट[त्रिभूप]नाग-\\\relax व्योमाभ्रवेदाब्धि[४४००८१६३८५३१]समोऽत्र लाभः\DDn\,९०\DDn{}}
\VerseQs{\AtKey{oG32.514}}{भगणानां सराशीनां द्वादशै[१२]वापवर्तकः\Dn{}\\\relax पञ्च [५] पञ्चैव [५] शेषाणां छेदोऽस्मिन्नपवर्तने\DDn\,९१\DDn{}}
\ColoS{\AtKey{oG32.515}}{इति भास्करस्य कृतौ आर्यभटतन्त्रभाष्ये
गणितपादः समाप्तः\DDn{}}
\OrPart{o-kala}{The Reckoning of Time (Sanskrit)}{कालक्रियापादः}
\OrVerse{o-s44}{श्लोकः १}{कालविभागः}
\VerseQs{\AtKey{oK01.1}}{\LeafS{172}सूर्येन्दुखाग्निमरुदप्क्षितिदीक्षिताख्यं\\\relax मूर्त्यष्टकं सकललोकहितार्थभावम्\Dn{}\\\relax योऽभूत् स्वयं हि करुणातनुरप्रमेय-\\\relax स्तस्मै नमस्त्रिभुवनस्थितये शिवाय\DDn{}}
\Or{\AtKey{oK01.2-5}}{\hyperlink{eK01.2-5}{\color{Ochre}}}{अथ गणितानन्तरं कालक्रिया प्रस्तूयते\Dn{} अथ कः कालः, का वा क्रिया ? अत्र केचिद् वदन्ति— ‘क्रियाव्यतिरिक्तः कालः’\Dn{} अपरे— ‘क्रिया कालः’ इति\Dn{} क्रियाव्यतिरिक्तोऽस्तु कालः [क्रिया वा], किमेतेन\Dn{}}
\Or{\AtKey{oK01.6-8}}{\hyperlink{eK01.6-8}{\color{Ochre}}}{अस्माकं तु सूर्याचन्द्रमसोर्यः परो विप्रकर्षः सोऽर्धमासः\Dn{} यश्च तयोः सन्निकर्षः स मासः\Dn{} एवं द्वादश मासाः संवत्सर इत्यादि कालः\Dn{} क्रिया व्यापारः\Dn{} कालस्य क्रिया कालक्रिया\Dn{} कालपरिज्ञानार्था क्रियेति यावत्\Dn{} सा च क्रिया गतिः\Dn{} तया क्रियया कालो ज्ञायत इत्येतत्प्रतिपादयिष्यति\Dn{} तद्यथा—}
\VerseAs{\AtKey{oK01.15}}{वर्षं द्वादशमासास्त्रिंशद्दिवसो भवेत् स मासस्तु\Dn{}\\\relax षष्टिर्नाड्यो दिवसः षष्टिश्च विनाडिका नाडी\DDn\,१\DDn{}}
\Or{\AtKey{oK01.16-20}}{\hyperlink{eK01.16-20}{\color{Ochre}}}{वर्षम् अब्दः समाः संवत्सर इति पर्यायाः\Dn{} अयं वर्षशब्दो नपुंसकलिङ्गः समायां वर्तते\Dn{} तस्य वर्षस्य प्रमाणं द्वादश मासाः\Dn{} द्वौ च दश च द्वादश\Dn{} मासाः संवत्सरस्य शाखाः\Dn{} त्रिंशद्दिवसो भवेत् स मासस्तु\Dn{} त्रिंशत् सङ्ख्या\Dn{} \LeafS{173}दिवसाः दिनान्यहानीति पर्यायाः\Dn{} भवेत् स्यात्\Dn{} स योऽसौ मासः अभिहितः सः त्रिंशद्दिवस इत्यर्थः\Dn{} षष्टिर्नाड्यो दिवसः\Dn{} तस्य दिवसस्यैकस्य प्रमाणं षष्टिर्नाड्यः\Dn{} नाड्यो घटिकाः\Dn{} षष्टिश्च विनाडिका नाडी\Dn{} तस्या नाड्याः प्रमाणं विनाड्यः षष्टिः\Dn{} विनाड्यो विघटिकाः\Dn{}}
\Or{\AtKey{oK01.32-34}}{\hyperlink{eK01.32-34}{\color{Ochre}}}{अत्रोच्यते— ‘वर्षं द्वादश मासा’ इत्यादि नारब्धव्यं, लोकप्रसिद्धत्वात्\Dn{} सर्वेष्वेवायं न्यायः लोकवेदप्रसिद्ध्या अङ्गीकरणीयः\Dn{} ‘वर्षं द्वादशमासा’ इत्यादि विनापि लक्षणेन लोको जानीते, तथा च भृतकेभ्यो भुक्तवेतनं ददाति\Dn{}}
\Or{\AtKey{oK01.35-37}}{\hyperlink{eK01.35-37}{\color{Ochre}}}{यदि लोकप्रसिद्धमप्यभिधीयते तदाऽत्र बहु वक्तव्यं जायते\Dn{} ‘नृषि योजनं’, ‘स्चाङ्गुलो घहस्तो ना’ इत्यत्र यव-सर्षप-यूक-लिक्षा-वालाग्र-रथरेणु-त्रसरेणुस्थूलसूक्ष्मपरमाणूनां प्रमाणं वक्तव्यम्\Dn{} त्रैराशिके चानेकजनपदव्यवहारात्मिका परिभाषा वक्तव्या\Dn{}}
\Or{\AtKey{oK01.38-39}}{\hyperlink{eK01.38-39}{\color{Ochre}}}{अथ यद्यपि लोकप्रसिद्धिरङ्गीक्रियते तथापि तु ‘वर्गाक्षराणि वर्गे’ इत्यत्र वर्गावर्गाक्षरस्वरनिरूपणं वक्तव्यमेव\Dn{} कुतः ? लोकाप्रसिद्धेः\Dn{}}
\Or{\AtKey{oK01.40}}{\hyperlink{eK01.40}{\color{Ochre}}}{[यद्येवं तदा] व्याकरणे वर्गावर्गाक्षर[स्वरनिरूपणमनर्थ]कम्\Dn{}}
\Or{\AtKey{oK01.41-43}}{\hyperlink{eK01.41-43}{\color{Ochre}}}{नैष दोषः\Dn{} लोकः पूर्वाचार्या अबाह्यशास्त्राणां प्रणेतार इत्युक्तम्\Dn{} ‘वर्गाक्षराणि वर्गे’ इत्यत्र वर्गावर्गाक्षरस्वरनिरूपणायां व्याकरणमबाह्यं शास्त्रम्\Dn{}}
\Or{\AtKey{oK01.44}}{\hyperlink{eK01.44}{\color{Ochre}}}{‘गुर्वक्षराणि षष्टिर्विनाडिका’ इत्यत्र गुर्वक्षराणां लक्षणं वक्तव्यम्\Dn{} यदि ‘वर्षं द्वादश मासा’ इत्यादि ग्रन्थो नारभ्यते तदेतत्सर्वं लोकप्रसिद्ध्या सेत्स्यति\Dn{} तस्मादप्रत्यायनमेवास्तु\Dn{}}
\Or{\AtKey{oK01.47-49}}{\hyperlink{eK01.47-49}{\color{Ochre}}}{नैष दोषः\Dn{} अनारभ्यमाणायामस्यां परिभाषायां सावनस्यैव मानस्यैते भेदाः स्युर्न सौर-चान्द्र-नाक्षत्राणां, यस्मात् सावनमेवैकं मानं लोकप्रसिद्धम्, न सौरचान्द्रनाक्षत्राणि\Dn{} तत् सर्वेष्वेव मानेष्वियमेव परिभाषा यथा स्यादिति [ सूत्रमारब्धव्यम् ]\Dn{}}
\Or{\AtKey{oK01.50-51}}{\hyperlink{eK01.50-51}{\color{Ochre}}}{अन्यथा हि ‘रविमासेभ्योऽधिकास्तु ये चान्द्राः’ इत्यत्र रविभगणानां द्वादश गुणकारो न लभ्येत, ‘शशिदिवसा विज्ञेया भूदिवसोनास्तिथिप्रलयाः’ इत्यत्र शशिदिवसानां त्रिंशत्को गुणकारो न लभ्येत, ‘षष्टिर्नाड्यो दिवस’ इत्यत्रापि होराशास्त्राविरोधेन षष्टिर्नाड्यः परिकल्पिताः\Dn{} \LeafS{174}अन्यथा हि इच्छया विभागो दिवसस्य शक्यते परिकल्पयितुम्\Dn{}}
\Or{\AtKey{oK01.52}}{\hyperlink{eK01.52}{\color{Ochre}}}{इच्छया विभागे परिकल्प्यमाने कः पुनर्होराशास्त्रविरोधः ? उच्यते—}
\VerseQs{\AtKey{oK01.53}}{आद्यन्तराश्योरुदयप्रमाणं द्वौ द्वौ मुहूर्तौ नियतं प्रदिष्टौ\Dn{}}
\OrVerse{o-s45}{श्लोकः २}{गुर्वक्षराणि प्राणाश्च}
\Or{\AtKey{oK02.1-3}}{\hyperlink{eK02.1-3}{\color{Ochre}}}{इत्यत्र द्विनाडिको मुहूर्तो व्याख्यायते\Dn{} सा च नाडिका दिवसस्य षष्टिभाग इति\Dn{} अन्यथा परिकल्प्यमानेऽयमर्थोऽन्यथा स्यात्\Dn{}}
\Or{\AtKey{oK02.4}}{\hyperlink{eK02.4}{\color{Ochre}}}{कथं पुनर्दिवसस्य षष्टिभागः साध्यते इत्यत्राभिधीयते— अत्र केचिद् ब्रुवते— “सुवर्णरजतताम्राणामन्यतमं पात्रमर्धवृत्ताकारं षष्टिपलपानीयाधारकं पूरकं निस्रावकं वा घटिके”ति\Dn{} नैष नियमः\Dn{} यावत् पलानि षष्टिः पानीयं प्रस्रवत्यापूर्यते वा, तावता नाडिकाकाल इति\Dn{}}
\Or{\AtKey{oK02.7-8}}{\hyperlink{eK02.7-8}{\color{Ochre}}}{प्राज्ञास्तु नैवमिति मन्यन्ते\Dn{} कथं तर्हि ? अहोरात्रप्रस्रुतस्य पानीयस्य षष्टिभागो घटिकाप्रमाण इति स्थूलः कल्पः, सूक्ष्मस्तु समायामवनौ निर्दिष्टाकारस्य शङ्कोर्घटिकाछायामङ्कयित्वा घटिका साध्यते, घटिकाछिद्रं च छायाकालवशाद्युक्त्या योजयितव्यम्\DDn\,१\DDn{}}
\VerseAs{\AtKey{oK02.9}}{गुर्वक्षराणि षष्टिर्विनाडिकार्क्षी षडेव वा प्राणाः\Dn{}\\\relax एवं कालविभागः क्षेत्रविभागस्तथा भगणात्\DDn\,२\DDn{}}
\Or{\AtKey{oK02.10-12}}{\hyperlink{eK02.10-12}{\color{Ochre}}}{गुर्वक्षराणि षष्टिर्विनाडिकार्क्षी\Dn{} गुरूणि च तान्यक्षराणि च गुर्वक्षराणि, षष्टिर्विनाडिका आर्क्षी\Dn{} यावता कालेन षष्टिर्गुर्वक्षराणि पठितानि तावान् कालो विनाडीसंज्ञितः\Dn{} ‘गुर्वक्षराणि षष्टिर्विनाडिके’त्यनेन सर्वेषामेव सौरसावननाक्षत्रचान्द्राणां मानानां विनाडिकाकालतुल्यतायां प्रसक्तायां तद्विषयनिरूपणार्थमाह— आर्क्षी\Dn{} कतमा विनाडिका गुर्वक्षराणि षष्टिः ? आर्क्षी, न शेषाः\Dn{}}
\Or{\AtKey{oK02.15-18}}{\hyperlink{eK02.15-18}{\color{Ochre}}}{ऋक्षाणि नक्षत्राणि\Dn{} नक्षत्रशब्देन नाक्षत्रं मानं परिगृह्यते\Dn{} ऋक्षाणामयं काल आर्क्षः\Dn{} अयं च कालो विनाडिकाभिधीयमानः स्त्रीत्वं प्रतिपद्यत इति स्त्रीलिङ्गनिर्देशेन विनाडिकेत्युक्तम्\Dn{}}
\Or{\AtKey{oK02.19-22}}{\hyperlink{eK02.19-22}{\color{Ochre}}}{\LeafS{175}षडेव वा प्राणाः, प्राणा उच्छ्वासाः, आर्क्ष्यविनाडिकायाः प्रमाणम्\Dn{} आर्क्ष्यं च मानं भचक्रभ्रमणकालम्\Dn{} यत आह— ‘प्राणेनैति कलां भम्’ इति\Dn{} उच्छ्वासकालेन भचक्रं कलां पर्येति, ऋक्षचक्रमित्यर्थः\Dn{} अत्र आर्क्षी विनाडिका षड् वा प्राणाः [तुल्याः]\Dn{} आर्क्षीभिर्विनाडिकाभि[र्दशभि]रेकांशकः\Dn{} अतो ज्योतिश्चक्रसम्बन्धिनः प्राणा लिप्तासङ्ख्या इति प्राणैर्ज्यादिकर्म प्रवर्तते\Dn{} अन्यथा हि “[फ छ] कलार्धज्याः” इत्युक्तत्वात् प्राणैर्ज्याग्रहणं न प्राप्नोति\Dn{}}
\Or{\AtKey{oK02.27-29}}{\hyperlink{eK02.27-29}{\color{Ochre}}}{अन्यच्च— सामान्येनैव ‘षड् वा प्राणा विनाडिके’त्युच्यमाने सर्वमानानामेव विनाडिकाकालस्य तुल्यताप्रसङ्गः\Dn{} अवशिष्टानां मानानां विनाडिकायाः प्रमाणं नाडिकायाः षष्टिभाग एव\Dn{} न तस्या विनाडिकाया अवयवप्रमाणाभिधानं क्रियते, प्रयोजनाभावात्\Dn{}}
\Or{\AtKey{oK02.30-33}}{\hyperlink{eK02.30-33}{\color{Ochre}}}{गुर्वक्षरेषु मध्यमवृत्तिग्रहणम्\Dn{} ‘गुर्वक्षराणि षष्टि’रित्यत्र मध्यमायां वृत्तौ षष्टिर्गुर्वक्षराणि विनाडिकाकाल इति वक्तव्यम्\Dn{} अन्यथा हि तिसृष्वपि वृत्तिष्वविशेषेण ग्रहणं प्राप्नोति\Dn{} तद्यथा— द्रुतायां वृत्तौ षष्टिर्गुर्वक्षराणि अल्पेन कालेन पठ्यन्ते, विलम्बितायां महता कालेन इति, मध्यमायां पुनर्नाल्पेन, न महता कालेन\Dn{}}
\Or{\AtKey{oK02.34}}{\hyperlink{eK02.34}{\color{Ochre}}}{तत्तर्हि मध्यमवृत्तिग्रहणं कर्तव्यम्\Dn{}}
\Or{\AtKey{oK02.35-36}}{\hyperlink{eK02.35-36}{\color{Ochre}}}{कथमनुच्यमानमवगम्यते ? लोकप्रसिद्धेः\Dn{} तद्यथा— लोके अनिर्दिष्टेषु कार्येषु मध्यमप्राप्तिः\Dn{} एवमत्रापि—‘मासान्ते पक्षस्यान्ते स ह्याकाशे देशे स्वं मिश्रं वक्रं कान्तं वृत्तं पूर्णं चन्द्रं सत्त्वाद्रात्रौ ते क्षुत्क्षाम प्रादन्ते श्वेतो प्राज्यो क्रूरस्तस्माद्वान्ते हर्म्यस्यान्तः संसुप्तस्यैकान्ते कर्तव्या’\Dn{} एतानि षष्टिर्गुर्वक्षराणि विनाडिकाकालः\Dn{} षडेव वा प्राणाः\Dn{} प्राणा उच्छ्वासाः\Dn{} ते वा षट्, तस्या एवार्क्ष्यविनाडिकायाः कालः\Dn{}}
\Or{\AtKey{oK02.42-45}}{\hyperlink{eK02.42-45}{\color{Ochre}}}{अत्रापि स्वस्थस्याश्रान्तस्य नीरुजस्य योगिनः प्राणाः परिगृह्यन्ते\Dn{} अत्रापि स्वस्थो न महता कालेनोच्छ्वसिति\Dn{} एवं [अ]श्रान्तोऽपि\Dn{} योगी न पुनर्व्यानवशान्महता कालेनोच्छ्वसिति\Dn{}}
\Or{\AtKey{oK02.46-47}}{\hyperlink{eK02.46-47}{\color{Ochre}}}{अत्र त्रुटि-त्रुट्यवयवादयः कालावयवाः कस्मान्नोच्यन्ते ? एवं मन्यन्ते— तैर्व्यवहारो नास्तीति\Dn{} व्यवहारार्थं च कालावयवग्रहणमिति\Dn{}}
\Or{\AtKey{oK02.48-49}}{\hyperlink{eK02.48-49}{\color{Ochre}}}{एवं कालविभागः\Dn{} एवं वर्षमासदिवसघटिकाप्राणाः कालविभागः\Dn{}}
\Or{\AtKey{oK02.50-53}}{\hyperlink{eK02.50-53}{\color{Ochre}}}{किमर्थमिदमभिधीयते— ‘एवं कालविभाग’ इति\Dn{} ननु च कालविभागो निर्दिष्टः\Dn{} \LeafS{176}एवं तस्य निर्दिष्टस्य ग्रहणं ‘एवं कालविभाग’ इति\Dn{} अस्यानभिधानाच्छक्यते ज्ञातुं यथाऽप्रपञ्चितप्रमाणः कालविभाग इति\Dn{}}
\Or{\AtKey{oK02.54-56}}{\hyperlink{eK02.54-56}{\color{Ochre}}}{नैष दोषः\Dn{} ‘एवं कालविभागः’ एवंप्रकारः कालविभाग इत्यर्थः\Dn{} प्रकारार्थे तु व्याख्यायमाने अन्येऽपि कालविभागाः परिगृहीता भवन्ति\Dn{} तद्यथा— पञ्चसंवत्सरा युगं, द्वादशमासास्संवत्सरः, द्वौ मासावृतुस्ते च वसन्त-ग्रीष्म-वर्षा-शरद्-हेमन्तशिशिराख्याः, ऋतुत्रयमयनं, मासार्धं पक्षः शुक्लः कृष्णश्च, दिवसरात्रिचतुर्भागो यामः, द्विनाडिको मुहूर्तः, इत्येवमादि\Dn{}}
\Or{\AtKey{oK02.58-61}}{\hyperlink{eK02.58-61}{\color{Ochre}}}{क्षेत्रविभागस्तथा भगणात्\Dn{} क्षेत्रं भगोलः\Dn{} तस्य क्षेत्रस्य विभागः\Dn{} तथा तेनैव प्रकारेण\Dn{} यथा कालस्य विभागः, क्षेत्रस्यापि भगणात्\Dn{} कालस्य वर्षात्प्रभृति विभाग उक्तः, क्षेत्रस्य तु भगणात् प्रभृति प्रवृत्तेः\Dn{} तद्यथा— द्वादशराशयो भगणः, राशिस्त्रिंशद् भागाः, षष्टिर्लिप्ता भागः, षष्टिर्विलिप्ता लिप्ता, षष्टिस्तत्परा विलिप्तेतीदृशः\Dn{} उद्देशकः—}
\VerseQs{\AtKey{oK02.66}}{भगणो राशिर्भागः कला च विकला च तत्परा चैव\Dn{}\\\relax क्षेत्रस्यैताः संज्ञाः कालविभागेन तुल्याः स्युः\DDn{}}
\OrVerse{o-s46}{श्लोकः ३}{योगा व्यतीपाताश्च}
\Or{\AtKey{oK03.1}}{\hyperlink{eK03.1}{\color{Ochre}}}{द्वियोगपरिज्ञानायार्यापूर्वार्धमाह—}
\VerseAs{\AtKey{oK03.2}}{भगणा द्वयोर्द्वयोर्ये विशेषशेषा युगे द्वियोगास्ते\Dn{}}
\Or{\AtKey{oK03.3-5}}{\hyperlink{eK03.3-5}{\color{Ochre}}}{भगणा निर्दिष्टा एव ग्रहाणां गीतिकासु\Dn{} द्वयोर्द्वयोरिति वीप्साग्रहणं त्र्यादिनिवृत्त्यर्थम्\Dn{} ये विशेषशेषाः, द्वयोर्द्वयोर्ग्रहयोर्भगणानां ये विशेषशेषा भगणाः, तावन्तस्तयोर्युगे द्वियोगा बभूवुर्भविष्यन्ति वा\Dn{}}
\Or{\AtKey{oK03.6-9}}{\hyperlink{eK03.6-9}{\color{Ochre}}}{\LeafS{177}अत्र द्वयोर्द्वयोर्भगणविशेषा एव तयोर्योगा इति कथमवसीयते, न पुनस्तयोरभ्यासः योगो वा ? उच्यते\Dn{} तद्यथा~— द्वावश्वौ च परिमण्डलारोहे परिकल्पितौ\Dn{} तत्रैकस्य कक्ष्या षष्टिः धनुषाम् , अपरस्य त्रिंशत्\Dn{} तौ पञ्चदण्डगती\Dn{} महति मण्डले यावन्मण्डलचतुर्भागं गच्छति तावदल्पे मण्डलेऽर्धं गच्छति\Dn{} यावन्महति मण्डलेऽर्धं गच्छति तावत् सकलमल्पमण्डलं गच्छति\Dn{} एवं यावन्महति मण्डल एकः परावर्तस्तावदल्पे मण्डले परावर्तद्वयं, तावति च तयोरेको योगः\Dn{} एवं ग्रहेष्वपि योज्यम्\Dn{} युज्यत एतद् यदि ग्रहाः समगतयः\Dn{}}
\Or{\AtKey{oK03.15}}{\hyperlink{eK03.15}{\color{Ochre}}}{समगतयो ग्रहा इति प्रतिपादयिष्यति\Dn{}}
\Or{\AtKey{oK03.16}}{\hyperlink{eK03.16}{\color{Ochre}}}{उद्देशकः— गुरोरङ्गारकस्य च युगे कियन्तो योगा इति\Dn{}}
\Or{\AtKey{oK03.17-18}}{\hyperlink{eK03.17-18}{\color{Ochre}}}{लब्धं योगा गगन[जल]दरसयमाग्निरन्ध्रशशाङ्काः [१९३२६००]\Dn{} एवं सर्वेषामपि\Dn{}}
\Or{\AtKey{oK03.19-22}}{\hyperlink{eK03.19-22}{\color{Ochre}}}{कः पुनरत्र द्वियोगानां विनियोगः ? उच्यते\Dn{} यदि चतुर्युगाहर्गणेन इष्टग्रहयोर्द्वियोगा लभ्यन्ते, [तर्हि] कलियाताहर्गणेन कियन्त इति लब्धं समतिक्रान्ता द्वियोगाः\Dn{} शेषं गतगन्तव्यं कृत्वा युगद्वियोगैर्विभजेत्\Dn{} लब्धं गतगन्तव्यदिवसा इत्येको विनियोगः\Dn{}}
\Or{\AtKey{oK03.23-24}}{\hyperlink{eK03.23-24}{\color{Ochre}}}{[\ldots{}] यदि चतुर्युगाहर्गणेन इष्टग्रहयोर्द्वियोगा लभ्यन्ते [तर्हि] कलियाताहर्गणेन कियन्त इति लब्धं समतिक्रान्ता द्वियोगाः\Dn{} शेषे द्वादशादिगुणिते राश्यादिलब्धिः\Dn{} तैर्द्वियोगराश्यादिभिर्मन्दगतिग्रहो युक्तः शीघ्रगतिग्रहो भवति\Dn{} शीघ्रगतिश्च द्वियोगराश्यादिहीनो मन्दगतिर्भवतीत्यपरो विनियोगः\Dn{}}
\Or{\AtKey{oK03.27}}{\hyperlink{eK03.27}{\color{Ochre}}}{द्वियोगैश्च राश्यादीनानीय तयोरपि भगणसमासेनापि भगणसमासगतभगणराश्यादीन् विधाय ‘अन्तरयुक्तं हीनम्’ इत्यनेन एकत्र क्षिपेदेकत्र विशोधयेत् , क्षिप्तविशोधितयोरर्धं तयोर्गतभगणराशिभागलिप्ता इत्यन्यो विनियोगः\Dn{} कुट्टाकारविनियोगस्तु प्रदर्शित एवेति\Dn{}}
\Or{\AtKey{oK03.29}}{\hyperlink{eK03.29}{\color{Ochre}}}{\LeafS{178}व्यतीपातज्ञानायार्यापश्चार्धमाह—}
\VerseAs{\AtKey{oK03.30}}{रविशशिनक्षत्रगणाः सम्मिश्राश्च व्यतीपाताः\DDn\,३\DDn{}}
\Or{\AtKey{oK03.31-34}}{\hyperlink{eK03.31-34}{\color{Ochre}}}{नक्षत्राणां गणाः नक्षत्रगणाः\Dn{} नक्षत्राण्यश्विन्यादीनि\Dn{} रविश्च शशी च रविशशी\Dn{} रविशशिनो नक्षत्रगणाश्चन्द्रादित्यभगणा इति यावत्\Dn{} ते च रसदहनशिखिगुणशैलाकाशयमर्तवः [६२०७३३३६]\Dn{} एते व्यतीपाताः\Dn{} सम्मिश्राश्च व्यतीपाताः\Dn{} सम्मिश्रा एकीकृताः\Dn{} केन संमिश्राः? अन्यस्याश्रुतत्वात्, रविशशिभगणाः नक्षत्रगणैरेव\Dn{} त एव व्यतीपाता द्विगुणिता इत्यर्थः\Dn{} ते च द्विशैलरसर्तुमनुकृतरवयः [१२४१४६६७२]\Dn{}}
\Or{\AtKey{oK03.42-44}}{\hyperlink{eK03.42-44}{\color{Ochre}}}{अथैतौ व्यतीपातावभिहितौ द्वादशषड्राश्यात्मकौ\Dn{} अत्रेदं प्रष्टव्यम्— [किमिदं] व्यतीपातयोरुदाहरणमाहोस्विल्लक्षणमिति ? यदीदमुदाहरणं तदा सर्वमिष्टं सेत्स्यति, तदस्तूदाहरणमिति\Dn{} तद्यथा— चन्द्रादित्यौ स्फुटीकृतौ यद्येकत्र द्वादशराशयस्तदा व्यतीपातः\Dn{} ननु च लोके द्वादशराशिको वैधृत इति प्रसिद्धम् ? नैष दोषः\Dn{}}
\Or{\AtKey{oK03.46-47}}{\hyperlink{eK03.46-47}{\color{Ochre}}}{संज्ञाकृतो भेदः न फलं प्रति, यस्माद् व्यतीपातस्य वैधृतस्य च तुल्यं फलं भगवद्भिर्गर्गादिभिरुपदिष्टम्\Dn{} तावेव सूर्याचन्द्रमसौ स्फुटावेकत्र यदि षड्राशयस्तदापि व्यतीपातः\Dn{}}
\Or{\AtKey{oK03.48}}{\hyperlink{eK03.48}{\color{Ochre}}}{अथ व्यतीपातस्यातीतैष्यपरिज्ञानार्थं त्रैराशिकम्— यदि सूर्याचन्द्रमसोः स्फुटभुक्तिसमासेन षष्टिघटिका लभ्यन्ते, [तदा]नेनातीतैष्येण कियत्य इति लब्धं घटिका विघटिकाश्च\Dn{}}
\Or{\AtKey{oK03.49-50}}{\hyperlink{eK03.49-50}{\color{Ochre}}}{अथवाऽतीतैष्यव्यतीपातकालिकौ सूर्याचन्द्रमसौ ज्ञातुमिच्छति, तदाऽतीतैष्येण सह त्रैराशिकम्—यदि सूर्याचन्द्रमसोः स्फुटभुक्तिसमासेन सूर्यभुक्तिश्चन्द्रभुक्तिर्वा लभ्यते, [तदा]नेनातीतैष्यसूर्याचन्द्रमसोर्भुक्तिसमासेन किमिति भुक्तिर्लभ्यते\Dn{} तेन रहितौ सहितौ सूर्याचन्द्रमसौ व्यतीपातकालिकौ\Dn{} एवं स्थूला व्यतीपातभुक्तिः\Dn{} यथा सूक्ष्मा भवति तथा प्रदर्श्यते\Dn{} \LeafS{179}उक्तं च—}
\VerseQs{\AtKey{oK03.54}}{नानायने व्यतीपातस्तुल्यापक्रमयोस्तयोः\Dn{}\\\relax उद्देशस्तस्य चक्रार्धं विक्षेपं चाधिकोनकम्\DDn{}}
\Or{\AtKey{oK03.55-57}}{\hyperlink{eK03.55-57}{\color{Ochre}}}{इति\Dn{} सूर्याचन्द्रमसौ नानायने तुल्यापक्रमौ यदा भवतस्तदा व्यतीपातः, चन्द्रस्य विक्षेपसहितो रहितो वापक्रमः\Dn{} अस्मिन् किल व्यतीपातयोगे क्षीरतरुशाखावच्छेदे विगतक्षीरता\DDn\,३\DDn{}}
\OrVerse{o-s47}{श्लोकः ४}{उच्चनीचपरिवर्ता गुर्वब्दाश्च}
\Or{\AtKey{oK04.1}}{\hyperlink{eK04.1}{\color{Ochre}}}{उच्चनीचपरिवर्तज्ञानार्थमाह—}
\VerseAs{\AtKey{oK04.2}}{स्वोच्चभगणाः स्वभगणैर्विशेषिताः स्वोच्चनीचपरिवर्ताः\Dn{}}
\Or{\AtKey{oK04.3-4}}{\hyperlink{eK04.3-4}{\color{Ochre}}}{स्वोच्चभगणाः स्वभगणैर्विशेषिताः\Dn{} स्वकीयमुच्चं स्वोच्चं, तस्य स्वोच्चस्य भगणाः स्वोच्चभगणाः\Dn{} अत्र ग्रहाणामुच्चद्वयं, मन्दोच्चं शीघ्रोच्चं च\Dn{} अत्र कतरदुच्चं परिगृह्यते ? शीघ्रोच्चमित्याह\Dn{} मन्दोच्चस्य यद्यपि गतिरभ्युपगता तथापि युगभगणस्य व्यवहारो नास्तीति शीघ्रोच्चभगणा एव परिगृह्यन्ते\Dn{}}
\Or{\AtKey{oK04.8-11}}{\hyperlink{eK04.8-11}{\color{Ochre}}}{स्वभगणैर्विशेषिताः स्वोच्चनीचपरिवर्ताः\Dn{} उच्चभगणानां स्वभगणानां च यो विशेषः स उच्चनीचपरिवर्तः\Dn{} यस्मान्नैरंश्याद्यावन्नैरंश्यं तावदुदयास्तमय-वक्रानुवक्रा भवन्तीत्युच्चपरिवर्तः परिकल्पितः\Dn{} ये निरंशद्वयान्तरे दिवसास्ते परिवर्तस्य दिवसाः\Dn{}}
\Or{\AtKey{oK04.12-14}}{\hyperlink{eK04.12-14}{\color{Ochre}}}{परिवर्ता ग्रहाश्च युगादौ मेषादितः प्रवृत्ताः\Dn{} मीनान्ते शीघ्रभगणपरिसमाप्तिः\Dn{} ग्रहभोगाधिकः शीघ्रभोगः परिकल्पितः\Dn{} उच्चनीचपरिवर्ताः\Dn{} उच्चपरिवर्ता नीचपरिवर्ताश्च तावन्त एव, यस्मादेकस्मिन्निरंशद्वयान्तरेषु ग्रहस्योच्चनीचप्राप्ती संभवतः\Dn{}}
\Or{\AtKey{oK04.17-18}}{\hyperlink{eK04.17-18}{\color{Ochre}}}{अथ कः पुनरुच्चः, को वा नीच इति ? यत्र ग्रहाः सूक्ष्मा लक्ष्यन्ते कर्णस्य महत्त्वात् स आकाशप्रदेश उच्चसंज्ञितः\Dn{} यत्रासावेव ग्रहो महाबिम्बो लक्ष्यते कर्णस्याल्पत्वात् स आकाशप्रदेशो नीचसंज्ञित इति\Dn{}}
\Or{\AtKey{oK04.19-20}}{\hyperlink{eK04.19-20}{\color{Ochre}}}{अथ परिवर्तैरप्युच्चं केन्द्रं वा आनीयते\Dn{} कथम्? यदि चतुर्युगाहर्गणेनैते उच्चनीचपरिवर्ता लभ्यन्ते, तदा कलियाताहर्गणेन कियन्त इति लब्धं समतिक्रान्ताः परिवर्ताः, शेषे द्वादशा[दिगुणिते] राश्यादिकः परिवर्तभोगः\Dn{}}
\Or{\AtKey{oK04.21-24}}{\hyperlink{eK04.21-24}{\color{Ochre}}}{\LeafS{180}परिवर्तभोगरहितो ग्रहो ग्रहसहितो वा परिवर्तभोगः उच्चभोगः\Dn{} उच्चभोगसहितः परिवर्तभोगः [परिवर्तभोगरहितो वा उच्चभोगः] ग्रहभोगः\Dn{} परिवर्तभोग एव केन्द्रभोगः\Dn{} अन्यच्च द्वियोगाभिहितेन समानम्\Dn{}}
\Or{\AtKey{oK04.25}}{\hyperlink{eK04.25}{\color{Ochre}}}{अथ ‘भगणा द्वयोर्द्वयोर्ये विशेषशेषा युगे द्वियोगास्ते’ इत्यस्यामेव कारिकायां ननु गतोऽयमर्थः किमत्राभिधीयते ? उच्चनीचपरिवर्तसंज्ञार्थमयमारम्भः\Dn{} तत्र द्वियोगमात्रमेव प्रतिपादितम्\Dn{} अथ च तद्द्वयोर्द्वयोर्ग्रहयोर्भगणविशेष इत्यभिहितः\Dn{} नोच्चग्रहभगणविशेष इति [पृथगुक्तिः]\Dn{}}
\Or{\AtKey{oK04.29}}{\hyperlink{eK04.29}{\color{Ochre}}}{गुरुवर्षनिरूपणायाह~—}
\VerseAs{\AtKey{oK04.30}}{गुरुभगणा राशिगुणा अश्वयुजाद्या गुरोरब्दाः\DDn\,४\DDn{}}
\Or{\AtKey{oK04.31-33}}{\hyperlink{eK04.31-33}{\color{Ochre}}}{गुरुभगणा राशिगुणाः\Dn{} गुरोर्भगणाः गुरुभगणाः, बृहस्पतिभगणा इति यावत्\Dn{} राशिगुणा द्वादशगुणा इति यावत्\Dn{} अश्वयुजाद्या गुरोरब्दाः\Dn{} अश्वयुक् अब्दः, आदौ भवति [इति] आद्यः, अश्वयुक् आद्यः येषां ते अश्वयुजाद्याः\Dn{} गुरोरब्दाः गुरोः संवत्सरा इत्यर्थः\Dn{} ते च अश्वयुक्-कार्तिक-मार्गशीर्ष-पौषमाघ-फाल्गुन-चैत्र-वैशाख-ज्येष्ठ-आषाढ-श्रावण-प्रौष्ठपदाख्याः\Dn{}}
\Or{\AtKey{oK04.38-40}}{\hyperlink{eK04.38-40}{\color{Ochre}}}{अत्र त्रैराशिकम्— यदि चतुर्युगाहर्गणेनैते गुरोरब्दाः वसुवसुरसाकाशमुनिदहनकृता [४३७०६८८] [लभ्यन्ते, तदा] कलियाताहर्गणेन कियन्त इति\Dn{} लब्धाः समतिक्रान्ताः समाः\Dn{} लब्धासु समासु द्वादशभक्ते, शेषा अश्वयुजाद्याः समाः\Dn{}}
\Or{\AtKey{oK04.41}}{\hyperlink{eK04.41}{\color{Ochre}}}{\LeafS{181}कथमिदं विज्ञायते अश्वयुजाद्यास्समा इति ? उच्यते—‘अश्वयुजाद्या गुरोरब्दाः’ इति वचनात्\Dn{}}
\Or{\AtKey{oK04.42-43}}{\hyperlink{eK04.42-43}{\color{Ochre}}}{ननु तदेव वचनमस्माभिश्चोदितं परिहारोऽप्यस्माभिरुच्यते\Dn{} यस्माद्युगादावश्विन्याममरपतिगुरुरुदयशिखरिशिखरमधिरूढस्तस्मादश्वयुजाद्याः गुरोस्समाः\Dn{}}
\Or{\AtKey{oK04.44}}{\hyperlink{eK04.44}{\color{Ochre}}}{उक्तं च—}
\VerseQs{\AtKey{oK04.45}}{यस्मिन्नुदेति नक्षत्रे प्रवासोपगतोऽङ्गिराः\Dn{}\\\relax संवत्सरस्तदृक्षादिर्बार्हस्पत्यः प्रगण्यते\DDn{}}
\Or{\AtKey{oK04.46-48}}{\hyperlink{eK04.46-48}{\color{Ochre}}}{इति\Dn{}}
\Or{}{}{अथ वसुवसुरसाकाशमुनिदहनकृतसङ्ख्यै[४३७०६८८]स्त्रैराशिकेन बृहस्पतिरप्यानीयते\Dn{} कथम् ? यदि चतुर्युगाहर्गणेन वसुवस्वादयो बृहस्पतिराशयो लभ्यन्ते, [तदा] कलियाताहर्गणेन कियन्त इति लब्धा राशयः\Dn{} शेषे त्रिंशदादिगुणिते भागलिप्ता[दयः]\Dn{} एवमिदमर्थादापन्नं भवति\Dn{} ये समतिक्रान्ता गुरो राशयस्ते समतिक्रान्ता गुरोरश्वयुजाद्याः संवत्सराः, शेषे च वर्तमान इति\Dn{}}
\Or{\AtKey{oK04.52-54}}{\hyperlink{eK04.52-54}{\color{Ochre}}}{अथ वसुवस्वादयो गुरोः संवत्सरा इत्यभिधीयन्ते\Dn{} ननु च तैर्युगसंवत्सरैस्तुल्यैर्भवितव्यम् ? नेत्याह\Dn{} ये युगसंवत्सरास्ते सौर्येण मानेन दृष्टाः, अमी च ये गुरोरब्दास्ते गुरुमानेन\Dn{} तदेव युगं सौर्येणानुमीयमानं गगनजलदबिन्दुमे[घ]यमहुताशकृत[४३२००००]सङ्ख्यम्\Dn{} तदेव बार्हस्पत्येन वसुवस्वादि [४३७०६८८] सङ्ख्यम्\Dn{} बार्हस्पत्याब्दं बृहस्पते राशिभोग इति न सौर्यबार्हस्पत्यौ तुल्याविति\DDn\,४\DDn{}}
\OrVerse{o-s48}{श्लोकः ५}{सौरचान्द्रसावननाक्षत्राणि}
\Or{\AtKey{oK05.1}}{\hyperlink{eK05.1}{\color{Ochre}}}{सौर-चान्द्र-सावन-नाक्षत्रमानप्रदर्शनार्थमाह—}
\VerseAs{\AtKey{oK05.2}}{रविभगणा रव्यब्दा रविशशियोगा भवन्ति शशिमासाः\Dn{}\\\relax रविभूयोगा दिवसा भावर्ताश्चापि नाक्षत्राः\DDn\,५\DDn{}}
\Or{\AtKey{oK05.3-5}}{\hyperlink{eK05.3-5}{\color{Ochre}}}{रविभगणा रव्यब्दाः\Dn{} रवेर्भगणाः, रविभगणाः, रव्यब्दाः, रविवर्षाणीति यावत्\Dn{} य एव रविभगणास्त एव रव्यब्दाः\Dn{} तथेदमनुक्तमपि गम्यते रविराशि-भाग-लिप्ता रविमास-दिवस-नाड्य इति\Dn{} \LeafS{182}यस्माद् द्वादशराशयो भगणः, त्रिंशद्भागा राशिः, भागषष्ट्यवयवो लिप्ता, षड्राशयोऽयनमुत्तरं दक्षिणं च मकरकुलीरादित इति\Dn{}}
\Or{\AtKey{oK05.8}}{\hyperlink{eK05.8}{\color{Ochre}}}{कथमिदमवसीयते मकरकुलीरादित इति न पुनर्धनिष्ठादेराश्लेषार्धादिति, यस्मादुक्तम्—}
\VerseQs{\AtKey{oK05.9}}{अर्धाश्लेषाच्छ्रविष्ठादेः प्रवृत्ते दक्षिणोत्तरे\Dn{}\\\relax क्षेमसस्यसुभिक्षाख्ये त्वयने घर्मतेजसः\DDn{} इति\Dn{}}
\Or{\AtKey{oK05.10-12}}{\hyperlink{eK05.10-12}{\color{Ochre}}}{अत्रोच्यते— श्रुत्योर्भिन्नवाक्यता\Dn{} शक्यत एव तद्वक्तुम्, अदृष्टार्थत्वात्\Dn{} “श्रुत्यर्थानुष्ठानफलस्य सर्वशाखाप्रत्ययमेकं कर्मे’ति\Dn{}}
\Or{\AtKey{oK05.13-14}}{\hyperlink{eK05.13-14}{\color{Ochre}}}{श्रुतिस्मृत्योः पुनर्भेदे या च स्मृतिः प्रत्यक्षाविरुद्धा सा परिगृह्यते\Dn{} इयमस्माकं स्मृतिः प्रत्यक्षाव्यभिचारिणी, यतः प्रत्यक्षेणैवोत्तरदक्षिणप्रवृत्तिर्मकरकर्कटादित एवोपलक्ष्यते\Dn{}}
\Or{\AtKey{oK05.15-17}}{\hyperlink{eK05.15-17}{\color{Ochre}}}{कथम् ? यस्माद् धनुषोऽन्ते मकरादिस्थिते विध्वस्ताशेषध्वान्तसंघाते भगवति भास्करे दिनमध्यंगते सर्वमध्याह्नच्छायाभ्यो महती मध्याह्नच्छाया लक्ष्यते\Dn{} सा च क्रमेणापचीयमाना मकरादित एव, न श्रविष्ठादेः\Dn{} यच्च कर्कटादौ सर्वमध्याह्नच्छायाभ्यः स्वल्पीयसी मध्याह्नच्छाया, सा च क्रमेणोपचीयमाना कर्कटादित एव, नाश्लेषार्धादित्यतः प्रत्यक्षसिद्धमयनम्\Dn{}}
\Or{\AtKey{oK05.18-20}}{\hyperlink{eK05.18-20}{\color{Ochre}}}{अथवायमन्यार्थपर एव ग्रन्थः\Dn{} कर्कटादेर्दक्षिणायनं मकरादेश्च उत्तरायणमित्येतस्याभ्युपगमादेव उच्यते— यदा भगवान् भास्करः अर्धाश्लेषाद्दक्षिणं मार्गं प्रवर्तते पुनर्वस्वोश्चतुर्थांशादिं परित्यज्यते तदा क्षेमसस्यसुभिक्षा भवन्ति\Dn{} यदा च मकरादिं परित्यज्य श्रविष्ठादेरुत्तरं [मार्गं] प्रतिपद्यते तदा च तत्फलार्थत्वमिति\Dn{}}
\Or{\AtKey{oK05.21-23}}{\hyperlink{eK05.21-23}{\color{Ochre}}}{अथायं विवस्वान् कथमेवं प्रवर्तत इति ? उच्यते— ग्रहाणां द्वयी गतिः, सङ्ख्यानुगता औत्पातिकी च\Dn{} यदौत्पातिकी गतिरेवं प्रकारा भवति तदा क्षेमसस्यसुभिक्षाख्ये अयने [भवतः]\Dn{} यदा पुनः कर्कटमकरादिमप्राप्त्वैव दक्षिणोत्तरप्रवृत्तिनिवृत्ती भवतस्तदा अक्षेमा असस्या असुभिक्षा इत्येतत् प्रदर्शयति\Dn{}}
\Or{\AtKey{oK05.24}}{\hyperlink{eK05.24}{\color{Ochre}}}{\LeafS{183}अप्यत्र अविदितपरमार्था रोमकाः पठन्ति—}
\VerseQs{\AtKey{oK05.25}}{वसुदैवादिसार्पार्धादयनं मुनयो जगुः\Dn{}\\\relax मृगकर्क्यादितो दृष्टं कथं तद्धि गतेर्विना\DDn{}}
\Or{\AtKey{oK05.26-27}}{\hyperlink{eK05.26-27}{\color{Ochre}}}{इत्यादिग्रन्थेन\Dn{} क्षुद्रविद्रावणोपन्यासक्रमेण युगभगणानाहुः—}
\VerseQs{\AtKey{oK05.28}}{तस्मादत्र वियद्रुद्रकृतनन्दधृती(१८९४११०)र्युगम्\Dn{}\\\relax भगणान् सप्तविश्वाख्यानादित्यान्त्योत्क्रमात् क्रमात्\DDn{} इति\Dn{}}
\Or{\AtKey{oK05.29-31}}{\hyperlink{eK05.29-31}{\color{Ochre}}}{अत्र कथमिदं घटते यद्युत्क्रमेण क्रमाद्वा पुनर्वस्वोर्मेषादेरपि दक्षिणायनं प्रवर्तते न कर्कटादावेव ? तथा च वर्षाऋतुर्मेषादेः प्रवर्तेत [मकरादे]र्वसन्तः\Dn{} तथा च कालविपर्यासः प्रसज्येत\Dn{} एवं च श्रुत्यर्थो नानुष्ठितो भवति\Dn{} “वसन्ते यजेत”, चैत्रवैशाखौ वसन्तः, “मधुश्च माधवश्च वासन्तिकावृतू”\Dn{} तथा च “शरदि वाजपेयेन यजेत”, अश्वयुक्कार्तिकौ शरत्, “इषश्चोर्जश्च शारदावृतू” इति\Dn{}}
\Or{\AtKey{oK05.34-37}}{\hyperlink{eK05.34-37}{\color{Ochre}}}{इदं च ज्योतिषामयनमङ्गं वेदस्य\Dn{} तस्मान्नायनस्य गतिः\Dn{} मकरकर्कटादित अयनमिति\Dn{} सर्वसिद्धान्तगुरुराचार्यलाटदेव आह—}
\VerseQs{\AtKey{oK05.38}}{मकरादावुदगयनं दक्षिणमयनं च चन्द्रभवनादौ\Dn{}}
\Or{\AtKey{oK05.39-40}}{\hyperlink{eK05.39-40}{\color{Ochre}}}{इति\Dn{}}
\Or{}{}{\LeafS{184}ऋतुनिश्चयायाह—}
\VerseQs{\AtKey{oK05.41}}{ऋतवः शिशिर-वसन्त-ग्रीष्म-घनागम-शरद्-हिमागमनाः\Dn{}\\\relax मकराद्राशिद्वयगतदिनकरभोगस्थितिसमानाः\DDn{}}
\Or{\AtKey{oK05.42-46}}{\hyperlink{eK05.42-46}{\color{Ochre}}}{इति\Dn{}}
\Or{}{}{अन्यच्च—अपक्रमवृद्धिर्धनुर्मिथुनान्त एवेति\Dn{} रात्रिदिवसयोर्महती वृद्धिर्मकरकर्कटादावेव, नान्यत एव इति\Dn{} प्रत्यक्षसिद्धमिदमिति\Dn{} अतोऽयनयुगभगणपरिकल्पना मुधा\Dn{}}
\Or{\AtKey{oK05.47-49}}{\hyperlink{eK05.47-49}{\color{Ochre}}}{अथेदं प्रष्टव्यम्—स्फुटगत्या परिगह्यन्ते आहोस्विन्मध्यमगत्या इति\Dn{} यदि मध्यमगत्या, [तदा] यानि सौर्यमानाभिहितानि प्रयोजनानि तानि मध्यमगत्या प्राप्नुवन्ति, स्फुटगत्या चेष्यन्ते\Dn{} कानि पुनस्तानि प्रयोजनानीति ? उच्यते—}
\VerseQs{\AtKey{oK05.50}}{वायोर्मूर्च्छनमभ्राणामुत्पत्तिश्चक्षुषोर्बलम्\Dn{}\\\relax शीतोष्णवर्षप्राप्तिश्च प्रसादः सलिलस्य च\DDn{}}\RunOn 
\VerseQs{\AtKey{oK05.51}}{सत्त्वानां मदलाभाः स्युरार्तवश्चापि योषिताम्\Dn{}\\\relax फलपुष्पोद्गमं चैव पत्राङ्कुरविरोहणम्\DDn{}}\RunOn 
\VerseQs{\AtKey{oK05.52}}{अयनाना[मृतूनां] च मुहूर्तानां च दर्शनम्\Dn{}\\\relax परिवेषपरीधानं परिधीनां तथैव च\DDn{}}\RunOn 
\VerseQs{\AtKey{oK05.53}}{गन्धर्वनगराणां च तथेन्द्रधनुषामपि\Dn{}\\\relax उल्कानामशनीनां च सन्ध्ययोर्विद्युतां तथा\DDn{}}\RunOn 
\VerseQs{\AtKey{oK05.54}}{भूरथाभ्रनिनादानां धिष्ण्यानां पतनस्य च\Dn{}\\\relax ज्योतिषां वर्णभेदस्य ग्रहाणां चेष्टितस्य च\DDn{}}\RunOn 
\VerseQs{\AtKey{oK05.55}}{अग्नेरौष्ण्यस्य शक्त्योश्च विलयस्योद्भवस्य च\Dn{}\\\relax सौरं मानं विजानीयात् प्रवर्तकनिवर्तकम्\DDn{}}
\Or{\AtKey{oK05.56}}{\hyperlink{eK05.56}{\color{Ochre}}}{\LeafS{185}इत्यादि प्रयोजनानि\Dn{}}
\Or{\AtKey{oK05.57-58}}{\hyperlink{eK05.57-58}{\color{Ochre}}}{यदि स्फुटगत्या तदेतानि प्रयोजनानि परिगृहीतानि भवन्ति, इदं तु न सिद्ध्यति अधिकावमानां ग्रहणम्\Dn{} यस्मादधिकावमानां ग्रहणं मध्यमेन मानेन\Dn{}}
\Or{\AtKey{oK05.59-60}}{\hyperlink{eK05.59-60}{\color{Ochre}}}{अथ कथं स्फुटार्थं वचनं मध्यमगतिप्रतिपत्तये भविष्यति\Dn{} अथ मध्यमगतिप्रतिपत्तये स्फुटार्थं कथमिति\Dn{}}
\Or{\AtKey{oK05.61-64}}{\hyperlink{eK05.61-64}{\color{Ochre}}}{नैष दोषः\Dn{} ‘शाल्यर्थं कुल्याः प्रणीयन्ते, ताभ्यश्च पानीयं पीयते, तासु चोपस्पृश्यते’ इति सिद्धम्\Dn{} एतदुभयग्रहणादुभयमत्र परिगृह्यत इति मध्यमगत्या स्फुटगत्या च\Dn{} मध्यमगत्या अधिकावमानां ग्रहणं सिद्धं, स्फुटगत्या च संहिताकाराभिहितानि प्रयोजनानि\Dn{}}
\Or{\AtKey{oK05.65-67}}{\hyperlink{eK05.65-67}{\color{Ochre}}}{रविशशियोगा भवन्ति शशिमासाः\Dn{} रवेः शशिनश्च योगा रविशशियोगाः\Dn{} भवन्ति शशिमासाः\Dn{} ये युगे रविशशियोगा अभिहितास्ते शशिमासाः\Dn{} ते च प्राग्यथा सिद्ध्यन्ति तथा व्याख्यातम्\Dn{} शशिमासैः शशिदिवसघटिकाः व्याख्याताः\Dn{} शशिमानेन कानि पुनः प्रयोजनानि ?}
\VerseQs{\AtKey{oK05.72}}{दर्शं च पौर्णमासं च तथेज्याद्याः क्रिया भुवि\Dn{}\\\relax पर्वाणां च परिज्ञानं तिथीनां प्रत्ययस्तथा\DDn{}}\RunOn 
\VerseQs{\AtKey{oK05.73}}{प्राबल्यमौषधीनां च रसानां व्यक्तिरेव च\Dn{}\\\relax पूरणं हीनता चेन्दोस्तथैव लवणाम्भसः\DDn{}}\RunOn 
\VerseQs{\AtKey{oK05.74}}{गर्भाणां जीवनं चापि तथाप्यायनमेव च\Dn{}\\\relax राहोरागमनप्राप्ति[श्चै]न्दवं मानमाश्रिताः\DDn{}}
\Or{\AtKey{oK05.75}}{\hyperlink{eK05.75}{\color{Ochre}}}{एवमादीनि प्रयोजनानि\Dn{}}
\Or{\AtKey{oK05.76-78}}{\hyperlink{eK05.76-78}{\color{Ochre}}}{रविभूयोगा दिवसाः\Dn{} रवेर्भुवश्च योगाः रविभूयोगाः\Dn{} ये युगे रविभूयोगास्ते युगे भूदिवसाः\Dn{} भूदिवसो नाम रवेरर्धोदयात्प्रभृति पुनरर्धोदयम् इति\Dn{} \LeafS{186}सावनो दिवसः भूदिवस इत्युच्यते\Dn{} रोमकैः स एव भूदिवसो रव्युदय इति संज्ञितः\Dn{} कानि पुनः सावनमानस्य प्रयोजनानि ?}
\VerseQs{\AtKey{oK05.83}}{यज्ञकालपरिज्ञानं यज्ञेषु सवनानि च\Dn{}\\\relax व्रतो दीक्षणकालश्च चूडोपनयनानि च\DDn{}}\RunOn 
\VerseQs{\AtKey{oK05.84}}{आयुषां चापि निर्लेखा प्रयोगाणां च वृद्धयः\Dn{}\\\relax ग्रहचारपरिज्ञानमादेशगमनानि च\Dn{}\\\relax यानि चाप्येवमादीनि सङ्ख्योद्दिष्टानि तानि वै\Dn{}\\\relax सावनेनैव मानेन गण्यन्त इति निश्चयः\DDn{}}
\Or{\AtKey{oK05.85}}{\hyperlink{eK05.85}{\color{Ochre}}}{एतानि प्रयोजनानि\Dn{}}
\Or{\AtKey{oK05.86-88}}{\hyperlink{eK05.86-88}{\color{Ochre}}}{भावर्ताश्चापि नाक्षत्राः\Dn{} भानामावर्ताः भावर्ताः, भचक्रभ्रमणानि\Dn{} तच्च भचक्रं किमादिरित्येतद्विचार्यम्\Dn{}}
\Or{\AtKey{oK05.89-90}}{\hyperlink{eK05.89-90}{\color{Ochre}}}{यदि मेषादिः स्यात् [तदा] मेषादिस्थे सवितरि सवितृभचक्राद्योः युगपदुदयः, द्वितीयः पुनरनुदित एव सवितरि भचक्राद्युदयः, न च भचक्रादिद्वयोदयान्तरे षष्टिर्नाड्यः\Dn{} तथा च ‘प्राणेनैति कलां भम्’ इति चक्रलिप्तानामहोरात्रघटिकाप्रमाणलिप्तानां च तुल्यता नोपपद्यते, यस्मादपूर्ण एवाहोरात्रे भचक्रादिरुदेति\Dn{}}
\Or{\AtKey{oK05.91-93}}{\hyperlink{eK05.91-93}{\color{Ochre}}}{यदा पुनरादित्योदयो भचक्रादिः परिगृह्यते तदाहोरात्रप्राणाः स्वदेशराश्युदयप्राणतुल्याः\Dn{} ते च खखषड्घनतुल्याः\Dn{} भचक्रलिप्ताश्च तावत्यः इत्येतदुपपन्नम्\Dn{}}
\Or{\AtKey{oK05.94-96}}{\hyperlink{eK05.94-96}{\color{Ochre}}}{अन्यच्च— उदयलग्नविधिः सूर्यादेव प्रवर्तते, औदयिकाच्च रवेः\Dn{} स चेष्टकाले स्वाभीष्टकालादित्य[राशेः विचार्य]माणः यावत् पुनरुदय इति तावन्नान्तरं विदधाति\Dn{} \LeafS{187}तस्माद् रव्युदय एव भचक्रादिः, व्यवहारप्रसिद्ध्यर्थम्\Dn{}}
\Or{\AtKey{oK05.97-98}}{\hyperlink{eK05.97-98}{\color{Ochre}}}{यद्येवं ग्रहभुक्तराशयो रव्याक्रान्तराशिप्रदेशादेव प्राप्नुवन्ति ? नैष दोषः, ‘बुधाह्न्यजार्कोदयाच्च लङ्कायाम्’ इत्येषामजादिनिरूपणात्\Dn{} कुभगणाश्च युगाद्यन्तयोरजार्कोदयादेव प्रतिपरिसमाप्ता इति तेषां चाजादिता सिद्धा\Dn{} त एव युगभचक्रावर्ता नाक्षत्रदिवसाः भूदिवसा इति, दिवसग्रहणानुवर्तनात्\Dn{} के पुनस्ते भावर्ताः ? ये कुभगणाः, ‘कु ङिशिबुण्लृष्खृ’ [१५८२२३७५००] इति गीतिकासु उक्ताः\Dn{}}
\Or{\AtKey{oK05.101-104}}{\hyperlink{eK05.101-104}{\color{Ochre}}}{कथमेते कुभगणा भावर्ता इत्युक्ताः ? भचक्रप्रतिवद्धानि नक्षत्राणि\Dn{} तस्य प्रवहाक्षेपादपरां दिशमासादयन्ति\Dn{} नक्षत्राणि भुवं स्वगत्या प्राङ्मुखं भ्रमन्तीमिव पश्यन्तीत्यनया गत्या भुवो भगणनिर्देशः\Dn{} तेनोक्तम्— ‘भावर्ताश्चापि नाक्षत्राः’ इति\Dn{}}
\Or{\AtKey{oK05.105-106}}{\hyperlink{eK05.105-106}{\color{Ochre}}}{अन्ये पुनः ‘क्वावर्ताश्चापि नाक्षत्राः’ इति पठन्ति\Dn{} तेषां पाठादेव हि सर्वमुपपन्नम्\Dn{}}
\Or{\AtKey{oK05.107}}{\hyperlink{eK05.107}{\color{Ochre}}}{अथ अन्ये पुनरन्यथा वर्णयन्ति—}
\VerseQs{\AtKey{oK05.108}}{दर्शाद्दर्शश्चान्द्रस्त्रिंशद्दिवसास्तु सावनो मासः\Dn{}\\\relax सौर्योऽर्कराशिभोगो नाक्षत्रश्चेन्दुमण्डलकम्\DDn{}}
\Or{\AtKey{oK05.109-112}}{\hyperlink{eK05.109-112}{\color{Ochre}}}{दर्शाद्दर्शश्चान्द्र इति सूर्याचन्द्रमसोर्यः परः सन्निकर्षः स दर्शशब्देनोच्यते, स च तयोर्योगः\Dn{} ‘रविशशियोगा भवन्ति शशिमासा’ इति तुल्यं लक्षणम्\Dn{} त्रिंशद्दिवसास्तु सावनो मास इत्येतदपि ‘रव्युदयास्त्रिंशदि’ति तुल्यम्\Dn{} सौर्योऽर्कराशिभोग इति ‘रविभगणाः रव्यब्दाः’, ‘रवेः राशयोऽपि रविमासाः’ इत्येतदपि तुल्यं लक्षणम्\Dn{}}
\Or{\AtKey{oK05.113-117}}{\hyperlink{eK05.113-117}{\color{Ochre}}}{‘नाक्षत्रं चेन्दुमण्डलकम्’ इति इन्दोर्मण्डलं नाक्षत्रो मास इति\Dn{} तत्र प्रत्यहं यश्चन्द्रभोगः स तन्मासावयव इति\Dn{}}
\Or{}{}{\LeafS{188}नक्षत्राण्यपि विभज्यन्ते\Dn{} तद्यथा— यश्चन्द्रभगणस्य त्रिंशद्भागः स नाक्षत्रो दिवसः\Dn{} एवं नवनक्षत्रदशभागो नाक्षत्रो दिवस इत्येतद् भिन्नं लक्षणम्\Dn{}}
\Or{\AtKey{oK05.118-119}}{\hyperlink{eK05.118-119}{\color{Ochre}}}{अस्माकमाचार्येण स्वतन्त्रान्तराविरुद्धप्रक्रियाप्रतिपादनार्थमिदमुक्तं ‘भावर्ताश्चापि नाक्षत्राः’ इति\Dn{} का च स्वतन्त्रान्तरप्रक्रिया ? ‘प्राणेनैति कलां भम्’ इति, प्राणेन कलां भं गच्छतीति ज्योतिश्चक्रलिप्तानां भावर्तप्राणानां च तुल्यत्वे ज्यादयो विधयः सिद्ध्यन्ते, नान्यथा इतीयं प्रक्रिया\Dn{}}
\Or{\AtKey{oK05.120-122}}{\hyperlink{eK05.120-122}{\color{Ochre}}}{येषां च ‘नाक्षत्रं चेन्दुमण्डलकमि’ति लक्षणं, तैः संहिताकाराभिहितप्रयोजनसिद्ध्यर्थमुक्तम्\Dn{} अत्रैकेन लक्षणेन प्रयोजनस्यापरिग्रहात् लक्षणद्वयमिदमिष्यते\Dn{} कथम् ? तत्र आवृत्तिरेकशेष इति, भावर्तशब्दस्यैकशेषव्याख्यानात् भावर्ताश्च भावर्ताश्च, भावर्ताः\Dn{}}
\Or{\AtKey{oK05.123-126}}{\hyperlink{eK05.123-126}{\color{Ochre}}}{भानि ज्योतींषि अश्विन्यादीनि\Dn{} तेषां आवर्ता भावर्ताः, भपर्यया इत्यर्थः\Dn{} पर्ययश्च नक्षत्राणां चन्द्रविषय एव परिगृह्यते, लोकव्यवहारात्\Dn{} लोको हि चन्द्राक्रान्तनक्षत्रैरेव व्यवहरति\Dn{}}
\Or{\AtKey{oK05.127-128}}{\hyperlink{eK05.127-128}{\color{Ochre}}}{अथवा अन्यार्थं प्रकृतमन्यार्थमपि भवति, “शाल्यर्थं कुल्याः प्रणीयन्ते, तासु चोपस्पृश्यते” इति\Dn{} अथवा ‘भावर्तश्च नाक्षत्र’ इत्येकवचनेन सिद्धे ‘भावर्ताश्च नाक्षत्रा’ इति बहुवचननिर्देशं कुर्वन्नाचार्यो ज्ञापयति नाक्षत्रस्यानेकलक्षणमिति\Dn{} अथवा चकारोऽत्र प्रयुक्तः, न तेनात्र कश्चिदर्थः साध्यते, अथ च प्रयुक्तेन मन्यामहे नाक्षत्रस्यानेकं लक्षणमिति\Dn{} तच्चानेकं लक्षणं यथा व्यवस्थितं तथा व्याख्यातमित्यतो लक्षणद्वयमपि स्वसिद्धान्तसिद्धम्\Dn{}}
\Or{\AtKey{oK05.131}}{\hyperlink{eK05.131}{\color{Ochre}}}{अथ नाक्षत्रस्य मानस्य कानि प्रयोजनानि ?}
\VerseQs{\AtKey{oK05.132}}{संवत्सराणां मासानामृतूनां पर्वणां तथा\Dn{}\\\relax अयनानां च सर्वेषां समाप्तिप्रतिपत्तयः\DDn{}}\RunOn 
\VerseQs{\AtKey{oK05.133}}{\LeafS{189}शुभाशुभं च लोकानां मानमुन्मानमेव वा\Dn{}}
\Or{\AtKey{oK05.134}}{\hyperlink{eK05.134}{\color{Ochre}}}{इत्येवमादीनि प्रयोजनानि\Dn{}}
\Or{\AtKey{oK05.135}}{\hyperlink{eK05.135}{\color{Ochre}}}{अथेयमुक्तिर्वाग्वागुरा क्षुद्रविद्रावणपरा नाक्षत्रमानप्रदर्शितप्रयोजनैर्लक्ष्यते ‘संवत्सराणां मासानामृतूनामि’ति\Dn{} संवत्सराणां तावत् प्रतिपच्छेदनिमित्तं नाक्षत्रं [न] भवति, यतः संवत्सरः शास्त्रे चैत्रशुक्लादेः प्रवर्तते\Dn{} स च चैत्रशुक्लादिश्चान्द्रेणोपलक्ष्यते\Dn{} संहिताकाराणां च बृहस्पतिचारे यः संवत्सरः बृहस्पतेर्नक्षत्रोदयात् प्रवर्तते—}
\VerseQs{\AtKey{oK05.139}}{यस्मिन्नुदेति नक्षत्रे प्रवासोपगतोऽङ्गिराः\Dn{}}
\Or{\AtKey{oK05.140-143}}{\hyperlink{eK05.140-143}{\color{Ochre}}}{इति\Dn{} मासानामपि न भवति\Dn{} यस्मिन् कृत्तिकाभिर्युतश्चन्द्रमाः, अस्मिन् मासे अर्धमासे चेति कार्तिको मासः\Dn{} स चन्द्रनक्षत्रयोगविशेषश्चान्द्रो मानविशेषः\Dn{} ऋतूनामयनानां [च ज्ञानं] सौर्येण मानेनेति प्रदर्शितमेवास्माभिः\Dn{} तस्मादेतन्न नाक्षत्रमानम्\Dn{}}
\Or{\AtKey{oK05.146}}{\hyperlink{eK05.146}{\color{Ochre}}}{यै‘र्नाक्षत्रं चेन्दुमण्डलकम्’ इत्यस्यानुवर्तनात् ‘भावर्ताश्च नाक्षत्रा’ इत्यस्य शब्दार्थव्याख्याने नैकशेषबहुवचननिर्देशः [कृतः] ‘च’-शब्दादिति बुधैरेव विदितपरमार्थैर्मुखमायासितम्\Dn{} तस्मादस्माकमाचार्येणातीन्द्रियार्थदर्शिनाऽभिहितमाचार्यार्यभटेन तदेव नाक्षत्रमानम्\Dn{} तस्मात् ‘इयमुक्तिर्वाग्वागुरा क्षुद्रविद्रावणपरा नाक्षत्रमानप्रदर्शितप्रयोजनैर्लक्ष्यते’ इति सुष्ठूक्तम्\Dn{}}
\Or{\AtKey{oK05.149-151}}{\hyperlink{eK05.149-151}{\color{Ochre}}}{अथैतानि सौर्य-सावन-चान्द्र-नाक्षत्राणि मानानि मध्यमगत्या प्रतिपादितानि\Dn{} तत्प्रयोजनार्थं स्फुटगत्या प्रतिपत्तव्यानीति प्रदिष्टम्\Dn{} आचार्यलाटदेवेन तु स्फुटगत्यैव प्रतिपादितानि—}
\VerseQs{\AtKey{oK05.152}}{दर्शाद्दर्शश्चान्द्रस्त्रिंशद्दिवसास्तु सावनो मासः\Dn{}}
\Or{\AtKey{oK05.153}}{\hyperlink{eK05.153}{\color{Ochre}}}{इत्यादिग्रन्थेनेति\Dn{}}
\Or{\AtKey{oK05.154}}{\hyperlink{eK05.154}{\color{Ochre}}}{अत्र चायं प्रश्नः— ‘अवमाधिमासकैर्विना द्युगणमि’ति\Dn{} यातवर्षाणि मासीकृत्य वर्तमानमासैः संयोज्य त्रैराशिकम्— यदि युगरविमासैर्युगचान्द्रमासा लभ्यन्ते, [तदा] एतैः [रवि]र्मासैः कियन्तश्चान्द्रमासा इति, लब्धं चान्द्रमासाः\Dn{} \LeafS{190}ते त्रिंशद्गुणा वर्तमानतिथियुक्ताः कार्याः\Dn{} ततस्त्रैराशिकम्— यदि युगचान्द्रदिवसैर्युगाहर्गणो लभ्यते [तदा] एतैश्चान्द्रदिवसैः किमिति, अहर्गणो लभ्यते\Dn{} तत्रैकः प्रक्षेपः\Dn{}}
\Or{\AtKey{oK05.159-161}}{\hyperlink{eK05.159-161}{\color{Ochre}}}{अथ कश्चासावेकः प्रक्षेपः ? उच्यते— योऽसौ लभ्यतेऽहर्गणः स अतीतः\Dn{} शेषो वर्तमानः\Dn{} वर्तमानेनाहर्गणो भवतीत्येकः प्रक्षेपः\Dn{} ‘तेन दिवाकरोडुपौ’ इत्येतदुत्तरत्र वक्ष्यते\Dn{} ताभ्यां स्फुटपर्वदर्शनमिति\Dn{}}
\Or{\AtKey{oK05.164-167}}{\hyperlink{eK05.164-167}{\color{Ochre}}}{चन्द्रादित्याभ्यां विना स्फुटतिथ्यानयनम्\Dn{} तद्यथा— ‘[यदि] युगाहर्गणेन चन्द्रवर्षाणि वसुमुनिगिरियमविषयकृतवेद [ ४४५२७७८ ] तुल्यानि लभ्यन्ते, तदानेनेष्टाहर्गणेन कियन्तीति वर्षाणि लभ्यन्ते\Dn{} शेषे द्वादशा[दि]गुणिते मास-दिवस-घटिका-विघटिकाश्च लभ्यन्ते\Dn{} एवं मध्यमा तिथिर्भवति\Dn{} अथ शश्युच्चनीचपरिवर्तैस्त्रैराशिकम्— यदि युगाहर्गणेन शश्युच्चनीचपरिवर्ता लभ्यन्ते, [तदाऽ]नेनेष्टाहर्गणेन कियन्त इति, अतीताः परिवर्ताः लभ्यन्ते\Dn{} शेषे द्वादशादिगुणिते राश्यादयो लभ्यन्ते\Dn{} त्रिराशिरहितं शशिकेन्द्रम्\Dn{}}
\Or{\AtKey{oK05.171-173}}{\hyperlink{eK05.171-173}{\color{Ochre}}}{ततः फलं शशिभुक्तिश्चानीयते\Dn{} फलस्य द्वादशभिर्भागे नाड्यो विनाड्यश्च लभ्यन्ते\Dn{} तावन्मध्यमतिथौ यथान्यायेन ऋणं धनं वा कर्तव्यम्\Dn{} सूर्यानयनार्थं त्रैराशिकम्— यदि युगाहर्गणेन वसुमुनिगिरियमदहनेन्दु [१३२७७८]तुल्यान्यधिकवर्षाणि लभ्यन्ते, तदा कलियाताहर्गणेन कियन्तः इति, वर्ष-मास-दिवस-घटिका लभ्यन्ते\Dn{} प्रतिराशितमध्यमतिथिवर्षादिभ्यस्ते शोध्याः शेषं रविवर्षादयः\Dn{} तेभ्यो मासद्वयम् [२] च अष्टादश [१८] च दिवसानपनीय रविकेन्द्रं भवति\Dn{}}
\Or{\AtKey{oK05.177-181}}{\hyperlink{eK05.177-181}{\color{Ochre}}}{तेन फलानयनं भुक्त्यानयनं च\Dn{} फलस्य द्वादशभिर्भागे लब्धा नाड्यो विनाड्यश्च\Dn{} तिथावेव ऋणधनव्यत्यासं कुर्यात्\Dn{} अथ किमिति ऋणधनव्यत्यासः क्रियते ? उच्यते— सूर्यस्य यदृणं तत्तिथेरुपचयः, धनं यत्तदपचय इति\Dn{} एवं तिथिर्निष्पन्ना भवति\Dn{} तत इदं क्रियते— यदि मध्यमभुक्त्यन्तरेण षष्टिर्नाड्यो लभ्यन्ते, [तदा] स्फुटगत्यन्तरेण कियत्य इति, गत्यन्तरनाड्यः उपलभ्यन्ते\Dn{} ताभिस्त्रैराशिकम्— यद्येताभिर्गत्यन्तरनाडिकाभिष्षष्टिर्नाड्यो लभ्यन्ते, [तदा] अनेन तिथिशेषेण कियत्य इति तिथिनाड्यो विनाड्यश्च लभ्यन्ते\Dn{}}
\Or{\AtKey{oK05.184-185}}{\hyperlink{eK05.184-185}{\color{Ochre}}}{अथवा त्रैराशिकद्वयं भङ्क्त्वा इदं कर्म क्रियते\Dn{} मध्यमभुक्त्यन्तरेण तिथिशेषं गुणयित्वा स्फुटभुक्त्यन्तरेण भागसिद्धं घटिकाविघटिकाश्च\Dn{}}
\Or{\AtKey{oK05.186-189}}{\hyperlink{eK05.186-189}{\color{Ochre}}}{कथं पुनस्त्रैराशिकद्वयं भिन्नम् ? उच्यते— यदि मध्यमभुक्त्यन्तरेण षष्टिर्नाड्यो लभ्यन्ते [तदा] स्फुटभुक्त्यन्तरेण कियत्य इत्येकं त्रैराशिकम्\Dn{} \LeafS{191}पुनः— लब्धेन फलेन यदि षष्टिर्नाड्यः, [तदा] अनेन तिथिशेषेण कियत्य इति\Dn{} यः पूर्वत्रैराशिके गुणकारः स इहार्थाद् भागहार इति\Dn{} अथ देशान्तरविशेषेण चाक्षविशेषेण च यत्फलमुपजायते तदपि युक्त्या योजयितव्यमिति\DDn\,५\DDn{}}
\OrVerse{o-s49}{श्लोकः ६}{अधिमासा अवमदिनानि च}
\Or{\AtKey{oK06.1}}{\hyperlink{eK06.1}{\color{Ochre}}}{अधिमासावमपरिज्ञानायाह—}
\VerseAs{\AtKey{oK06.2}}{अधिमासका युगे ते रविमासेभ्योऽधिकास्तु ये चान्द्राः\Dn{}\\\relax शशिदिवसा विज्ञेया भूदिवसोनास्तिथिप्रलयाः\DDn\,६\DDn{}}
\Or{\AtKey{oK06.3-6}}{\hyperlink{eK06.3-6}{\color{Ochre}}}{ये रविमासेभ्योऽधिकाश्चान्द्रमासास्ते युगे अधिमासा भवन्ति, ये च भूदिवसोनाः शशिदिवसास्ते युगे तिथिप्रलयाः\Dn{} प्रलयो विनाशः\Dn{} तिथीनां प्रलयाः तिथिप्रलयाः\Dn{} अवमरात्राणीत्यर्थः\Dn{} एवं ब्रुवता एतत् प्रदर्शितं भवति— सौर्यचान्द्रान्तरमधिमासभोगः, सावमं सावनं चान्द्रं मानमिति\Dn{} अधिकावमयोर्मध्यमगत्या उपचय इत्युक्तम्\Dn{} यदि स्फुटगत्या स्यात्तदा द्वितीयायां प्रवृत्तायां प्रतिपत्तृतीया[नि]वृत्तिप्रवृत्ती न स्तः\Dn{}}
\Or{\AtKey{oK06.10}}{\hyperlink{eK06.10}{\color{Ochre}}}{अधिमासावमैः किं निर्वर्त्यते ? अहर्गण इत्याह\Dn{}}
\Or{\AtKey{oK06.11}}{\hyperlink{eK06.11}{\color{Ochre}}}{नैतदस्ति, विनाप्यधिमासावमैरहर्गणस्य निर्वर्तितत्वात्\Dn{}}
\Or{\AtKey{oK06.12-14}}{\hyperlink{eK06.12-14}{\color{Ochre}}}{नैष दोषः, उपायान्तरत्वात्\Dn{} अधिमासावमैर्विना अहर्गणस्य साधनं प्रदर्शितम्\Dn{} येन चाधिमासावमैरहर्गणो लभ्यते स उपायः प्रदर्शयितव्यः\Dn{}}
\Or{\AtKey{oK06.15-18}}{\hyperlink{eK06.15-18}{\color{Ochre}}}{नैतदस्ति, एकोपायत्वात्\Dn{} स चायं चैक उपायः\Dn{} कथमेकोपायता ? ये चान्द्रमासास्ते साधिकास्तेषां साधिकत्वात् साधिक एव मासराशिर्लभ्यते\Dn{} पुनरपि च भूदिवसानां रहितावमत्वात् त्रैराशिकेन रहितावमोऽहर्गणो लभ्यते\Dn{}}
\Or{\AtKey{oK06.19-21}}{\hyperlink{eK06.19-21}{\color{Ochre}}}{अथ कश्चिल्लघूकरणार्थी गुणकाराद् भागहारमपनयेत् तस्य शेषगुणिते लब्धं प्रतिराशितगुण्ये [क्षिपेत्]\Dn{} यदि भागहारादवशिष्यते तत्र शेषगुणिते लब्धं गुण्यात् प्रतिराशितादपनीयमित्येष गणितन्यायः\Dn{} अथात्र गुणकाराधिकत्वान्मासाः क्षिप्यन्ते भागहाराधिकत्वाद्दिवसा अपचीयन्त इत्येकोपायता\Dn{}}
\Or{\AtKey{oK06.22-24}}{\hyperlink{eK06.22-24}{\color{Ochre}}}{तस्मान्नार्थोऽनया कारिकया, तथापि लोकव्यवहारार्थमधिमासावमानामुपदेशः कर्तव्यः\Dn{} \LeafS{192}लोकश्चाधिमासावमैर्व्यवहरति\Dn{} उक्तं च— “करणाधिष्ठितमधिमासकं कुर्यात्”, “त्रिशतं सचतुष्पञ्चाश[तम]होरात्राणां कर्म सांवत्सरः” इति\Dn{} अधिमासार्थं त्रैराशिकम्— यदि युगवर्षैर्मासैर्वा युगाधिमासका लभ्यन्ते, ततो यातवर्षादिभिः कियन्त इति अधिमासकलब्धिः\Dn{} एवमेवावमानां चान्द्रदिवसैरिति\Dn{}}
\Or{\AtKey{oK06.27}}{\hyperlink{eK06.27}{\color{Ochre}}}{अत्र चायं प्रश्नः— ‘तेन दिवाकरोडुपा’विति अहर्गणेन विना चन्द्रादित्यानयनम्\Dn{} तद्यथा— यातवर्षेषु द्वादशगुणितेषु गतमासान् क्षिपेत्\Dn{} ततस्त्रिंशद्गुणितेषु दिवसान् प्रक्षिप्य त्रैराशिकम्— यदि पूर्णवियदम्बरजलधरपयोधरयमशरविषयेषुचन्द्रै [१५५५२०००००] र्युगसौरदिवसैर्युगाधिमासका लभ्यन्ते, तत एतैर्दिवसैः कियन्त इति, लब्धमधिमासकाः\Dn{}}
\Or{\AtKey{oK06.30-31}}{\hyperlink{eK06.30-31}{\color{Ochre}}}{शेषे क्षेप उच्यते— यदि भूदिवसतुल्येनावमशेषेण युगाधिमासतुल्य उपचय अधिमासकशेषस्य लभ्यते, तदानेनावमशेषेण कियानिति\Dn{} यल्लब्धं तदधिमासकशेषे प्रक्षिप्य युगचान्द्रमासैः रसरामाग्निहुताशनत्रिकृतत्रिविषयै[५३४३३३३६]र्भागलब्धं भागाः, षष्टिगुणिते लिप्ताः\Dn{}}
\Or{\AtKey{oK06.32-33}}{\hyperlink{eK06.32-33}{\color{Ochre}}}{त्रिंशगुणाधिकयुतं दिवसराशिं कृत्वा त्रैराशिकं— यदि युगचान्द्रदिनैर्युगावमदिनानि लभ्यन्ते, तत एतैः किमिति लब्धमवमः\Dn{} शेषं षष्ट्या संगुण्य भूदिवसैः पूर्णाम्बरशरनगशशिरन्ध्रमुनिगिरिविषयरूपै[१५७७९१७५००]र्विभजेत्, लब्धं घटिकाः\Dn{}}
\Or{\AtKey{oK06.34-35}}{\hyperlink{eK06.34-35}{\color{Ochre}}}{अथ किमर्थमधिकावमशेषयोः शशिमास-भूदिवसैर्भागो ह्रियते ? उच्यते— योऽसावधिमासशेषः स चान्द्रमासावयवः\Dn{} अतस्तेन सच्छेदेन त्रैराशिकम्— यदि युगशशिमासैः सूर्यभगणा लभ्यन्ते, ततोऽनेन शशिमासावयवेन कियन्त इति\Dn{}}
\Or{\AtKey{oK06.36-39}}{\hyperlink{eK06.36-39}{\color{Ochre}}}{तत्र शशिमासावयवच्छेदेन सह रविभगणेनापवर्तनम्— रविभगणानां रविभगणभागेनैको गुणकारः, छेदस्य तावद्भागेन षष्टिशतत्रयम्\Dn{} तत्र भगणेषु भागं न प्रयच्छतीति द्वादश त्रिंशच्च गुणकारः\Dn{} तत्र षष्टिशतत्रयभागेन रूपम्, तावद्भागेनैव छेदस्यापि रूपमेव\Dn{} शशिमासा एव केवला भागहारा इति\Dn{}}
\Or{\AtKey{oK06.40-42}}{\hyperlink{eK06.40-42}{\color{Ochre}}}{\LeafS{193}अवमशेषोऽपि भूदिनावयव इति त्रैराशिकम्— यदि भूदिनैश्चान्द्रदिवसा लभ्यन्ते, ततोऽनेन भूदिवसावयवेन चान्द्रदिवसच्छेदेन किमिति\Dn{} तत्र गुणकारभागहारयोस्तुल्यत्वान्नाशः\Dn{} शेषे षष्टिगुणे भूदिवसभक्ते घटिका इति\Dn{} अथ यातवर्षाणि भगणाः, मासा राशयः, दिनानि भागा इति परिकल्प्यावमशेषलब्धघटिकाश्च लिप्ताः\Dn{} एभ्योऽधिकशेषलब्धं विशोधयेत्\Dn{} शेषं मध्यमसूर्यः\Dn{} तेभ्य एव त्रयोदशगुणितेभ्योऽधिकशेषफलं विशोधयेत्\Dn{} शेषं मध्यमचन्द्रः\Dn{}}
\Or{\AtKey{oK06.48-49}}{\hyperlink{eK06.48-49}{\color{Ochre}}}{अधिमासकैरप्यवमा आनीयन्ते\Dn{} तद्यथा— अभीष्टवर्षाणि दिनीकृत्य त्रैराशिकम्— [यदि] युगसूर्यदिवसैर्युगाधिमासका लभ्यन्ते, तत एतैरभीष्टसूर्यदिवसैः कियन्त इति, अधिमासकास्समतिक्रान्ता लभ्यन्ते, वर्तमानस्य च शेषः\Dn{}}
\Or{\AtKey{oK06.50-51}}{\hyperlink{eK06.50-51}{\color{Ochre}}}{तदेतत्त्रैराशिकम्— यदि युगाधिमासैर्युगावमरात्रा[णि] लभ्यन्ते तत एतैरधिमासकैरभीष्टैः कियन्त इति गणितन्यायेन सवर्णीकृत्य युगावमैर्गुणयेत्\Dn{} अथवाभीष्टाधिमासराशिमंशराशिं च पृथक् पृथग् युगावमैः संगुणय्यांशराशिं युगसूर्यदिवसैर्विभज्य लब्धमुपरि क्षिप्त्वा युगाधिमासकैर्भागलब्धम् अभीष्टकालावमाः\Dn{}}
\Or{\AtKey{oK06.52-55}}{\hyperlink{eK06.52-55}{\color{Ochre}}}{अथवा त्रैराशिकद्वयं भङ्क्त्वाप्यानीयन्ते—यदि युगसूर्यदिवसैरधिमासका लभ्यन्ते, ततोऽभीष्टदिवसैः कियन्त इत्येकं त्रैराशिकम्\Dn{} ततः पुनरपि— यदि युगाधिमासकैर्युगावमा लभ्यन्ते, ततस्त्रैराशिकन्यायविरचितराश्युत्पन्नाधिमासकैः कियन्त इति\Dn{} तत्र पूर्वत्रैराशिके युगाधिमासको गुणकारः द्वितीयत्रैराशिके भागहारः\Dn{} अतो गुणकारभागहारयोस्तुल्यत्वान्नष्टयोरभीष्टदिवसानां युगावमो गुणकारः, युगसौर्यदिवसो भागहारः, लब्धमभीष्टावमाः\Dn{}}
\Or{\AtKey{oK06.56-59}}{\hyperlink{eK06.56-59}{\color{Ochre}}}{\LeafS{194}अभीष्टावमैरप्यधिमासका आनीयन्ते\Dn{} अभीष्टवर्षमासेषु तदुत्पन्नाधिमासकान् प्रक्षिप्य त्रिंशता संगुणय्य त्रैराशिकद्वयं क्रियते— यदि युगशशिदिवसैर्युगावमा लभ्यन्ते ततोऽभीष्टशशिदिवसैः कियन्त इत्यवमाः\Dn{} एवमेकं त्रैराशिकम्\Dn{} पुनः— यदि युगावमैर्युगाधिमासका लभ्यन्ते ततोऽभीष्टावमैः पूर्वत्रैराशिकविरचितैः कियन्त इति , अधिमासका लभ्यन्ते\Dn{}}
\Or{\AtKey{oK06.60-62}}{\hyperlink{eK06.60-62}{\color{Ochre}}}{तत्र पूर्वत्रैराशिके युगावमा गुणकारः, इह भागहारः\Dn{} अतो गुणकारभागहारयोस्तुल्यत्वान्नष्टयोर्युगशशिदिवसो भागहारः, युगाधिमासको गुणकारः, फलमभीष्टाधिमासकाः\Dn{} पूर्ववद्वा पृथक् पृथक् त्रैराशिकेनापि करणीयम्\Dn{}}
\Or{\AtKey{oK06.63-66}}{\hyperlink{eK06.63-66}{\color{Ochre}}}{अथाधिमासकैरभीष्टग्रहा अप्यानीयन्ते\Dn{} तद्यथा—यदि युगाधिमासकैरभीष्टग्रहभगणा लभ्यन्ते, तदा इष्टाधिमासकैः कियन्त इति\Dn{} अधिमासपतनकालावधेरभीष्टग्रहभगणादयो लभ्यन्ते\Dn{} असावेवाभीष्टकालिकः क्रियते\Dn{}}
\Or{\AtKey{oK06.67-68}}{\hyperlink{eK06.67-68}{\color{Ochre}}}{कथम् ? अधिमासक[शेषेणा]भीष्टग्रहभगणान् संगुणय्याधिमासकैर्गुणितशशिदिवसैर्विभजेत्\Dn{} तत्र भगणादयो लभ्यन्ते, [ते] पूर्वलब्धाधिमासकग्रहभगणेषु योज्यन्ते तदावमरात्रपतनकालावधेर्भवति\Dn{} ततः पुनरप्यवमरात्रशेषं षष्ट्या संगुणय्य शशिदिवसैरेव विभजेत्\Dn{} लब्धं घटिकाः\Dn{} ततो—यदि षष्टिघटिकाभिरभीष्टग्रहभुक्तिर्लभ्यते, [तदा] आभिर्घटिकाभिः किमिति\Dn{} लब्धं पूर्वस्थापिते ग्रहे दद्यात्, अभीष्टदिवसस्योदयकालावधे[र्ग्रहो] भवति\Dn{}}
\Or{\AtKey{oK06.73-74}}{\hyperlink{eK06.73-74}{\color{Ochre}}}{अथावमैरपि— यदि युगा[वमैरभीष्टग्रहभगणा] लभ्यन्ते ततो यातावमैः कियन्त इति\Dn{} अवमरात्रपरिसमाप्तिकालावधेरभीष्टग्रहभगणादयो लभ्यन्ते, तत इष्टदिवसौदयिकः क्रियते\Dn{}}
\Or{\AtKey{oK06.75-78}}{\hyperlink{eK06.75-78}{\color{Ochre}}}{कथम् ? अवमरात्रशेषेणाभीष्टग्रहभगणान् संगुणय्य युगावमभूदिवससंवर्गेण विभजेत्\Dn{} लब्धं भगणादयः\Dn{} तान् पूर्वलब्धभगणादिषु क्षिपेत्\Dn{} औदयिको ग्रहो भवति\Dn{}}
\LabS{\AtKey{oK06.79}}{\LeafS{195}अत्रायं प्रश्नः—}
\VerseQs{\AtKey{oK06.80}}{अवमैर्योऽधिकमासानवमानि च यः करोत्यधिकमासैः\Dn{}\\\relax ताभ्यां वा ग्रहमिष्टं तस्याहं शिष्यतां यामि\DDn\,१\DDn{}}
\Or{\AtKey{oK06.81-84}}{\hyperlink{eK06.81-84}{\color{Ochre}}}{इति\Dn{}}
\Or{}{}{अधिमासावमशेषाभ्यां सूर्याचन्द्रमसोरानयनमुक्तम्\Dn{} इदानीमवमशेषादेव सर्वग्रहानयनमभिधास्यते\Dn{} तद्यथा— युगावमं षष्ट्याऽपवर्त्य स्थापना— ४१८०४३\Dn{} अथादित्यानयने तावदेतेऽपवर्तितावमाः केन गुणिता अपवर्तितादित्यभगणानपनीय तदपवर्तितभूदिनानां तु शुद्धं भागं दद्युरिति कुट्टाकारः क्रियते\Dn{} तत्र लब्धं कुट्टाकारः सप्तेन्दुरसाद्रिवसवः, अङ्कैरपि ८७६१७\Dn{} अनेनावमशेषं संगुणय्य अपवर्तितभूदिनैरेव विभजेत्\Dn{} शेषं तत्र रवेर्मण्डलशेषः\Dn{} एतेनादित्यानयनं व्याख्यातम्\Dn{}}
\LabS{\AtKey{oK06.90}}{उद्देशकः—}
\VerseQs{\AtKey{oK06.91}}{षट्सप्तबाणेन्दुशराद्रिशून्यदस्रप्रमाणोऽवमजातशेषः\Dn{}\\\relax एतेन शेषो रविमण्डलानां वाच्यो विवस्वांश्च कलान्तसङ्ख्यम्\DDn\,२\DDn{}}
\Or{\AtKey{oK06.92-95}}{\hyperlink{eK06.92-95}{\color{Ochre}}}{अवमशेषः २०७५१५७६\Dn{} लब्धं रवेर्मण्डलशेषः ४९६६५, रविश्च २\Dn{} २४\Dn{} ५८\Dn{}}
\Or{\AtKey{oK06.96-98}}{\hyperlink{eK06.96-98}{\color{Ochre}}}{चन्द्रस्यापि कुट्टाकारानयनं पूर्ववदेव\Dn{} अपवर्तितावमाः केन गुणिता अपवर्तितचन्द्रभगणानपनीयापवर्तित[भू]दिनानां शुद्धं भागं प्रयच्छन्तीति कुट्टाकारन्यायेन लब्धं कुट्टाकारः २११९२३६\Dn{} \LeafS{196}उद्दिष्टावमशेषेण चन्द्रानयनम्\Dn{}}
\Or{\AtKey{oK06.99-100}}{\hyperlink{eK06.99-100}{\color{Ochre}}}{अथवा मध्यमात् सूर्यात् सहयातभगणैर्लिप्तीकृत्य त्रैराशिकम्— यदि युगरविलिप्ताभिर्युगशशिभगणा लभ्यन्ते, [तदा] एताभिर्यातरविलिप्ताभिः कियन्त इति\Dn{} लब्धं भगणाः, शेषे द्वादशादिगुणिते मध्यमश्चन्द्रो लभ्यते\Dn{} अथवा खखषड्घनेन यदा युगरविलिप्ता अपवर्तिता भवन्ति [तदा] रविभगणा भागहारः, शशिभगणा यातरविलिप्तानां गुणकारः, फलं मध्यमचन्द्रलिप्ताः\Dn{}}
\Or{\AtKey{oK06.102-103}}{\hyperlink{eK06.102-103}{\color{Ochre}}}{एवमनेन न्यायेन चन्द्रादभीष्टग्रहाद्वा इष्टग्रह आनीयते\Dn{} कथम् ? निर्ज्ञातग्रहयातलिप्तानामभीष्टग्रहभगणा गुणकारः निर्ज्ञातग्रहयुगलिप्ता भगणा वा भागहारः, फलं [भगणा] लिप्ता [वा]\Dn{}}
\LabS{\AtKey{oK06.104}}{अत्रायं प्रश्नः—}
\VerseQs{\AtKey{oK06.105}}{सवितुः शशिनं करोति यः शशिनः स्थितितस्तारकग्रहान्\Dn{}\\\relax अस्मत्सिद्धान्तवर्जितात् कालज्ञप्रवरः स उच्यते\DDn\,३\DDn{}}
\Or{\AtKey{oK06.106}}{\hyperlink{eK06.106}{\color{Ochre}}}{इति\DDn\,६\DDn{}}
\OrVerse{o-s50}{श्लोकः ७}{मनुष्यपितृदिव्यवर्षाणि}
\Or{\AtKey{oK07.1}}{\hyperlink{eK07.1}{\color{Ochre}}}{मानुषपितृदेवानां वर्षप्रमाणनिरूपणायाह—}
\VerseAs{\AtKey{oK07.2}}{रविवर्षं मानुष्यं तदपि त्रिंशद्गुणं भवति पित्र्यम्\Dn{}\\\relax पित्र्यं द्वादशगुणितं दिव्यं वर्षं विनिर्दिष्टम्\DDn\,७\DDn{}}
\Or{\AtKey{oK07.3-6}}{\hyperlink{eK07.3-6}{\color{Ochre}}}{\LeafS{197}रविवर्षं, रवेर्वर्षं रविवर्षम्\Dn{} रविवर्षस्य च प्रमाणमभिहितम्— ‘रविभगणा रव्यब्दाः’ इति\Dn{} रवेर्भगणभोगो मानुषाणां वर्षम्\Dn{} यदेव रवेर्वर्षं तदेव मानुषाणां वर्षमिति\Dn{} तदपि त्रिंशद्गुणं भवति पित्र्यम्\Dn{} तन्मानुष्यं वर्षं त्रिंशद्गुणितं पित्र्यं वर्षं भवति, यस्मात् मासस्तेषामहोरात्रम्\Dn{} उक्तं च— ‘शशिमासार्धं पितरः’ इति\Dn{}}
\Or{\AtKey{oK07.10-12}}{\hyperlink{eK07.10-12}{\color{Ochre}}}{पित्र्यं द्वादशगुणितं दिव्यं वर्षं विनिर्दिष्टम्\Dn{} पितृणां यद् वर्षं तद् द्वादशगुणितमेकं वर्षं देवानां, यस्मात् पित्र्यं वर्षं मासो देवानाम्\Dn{} यथाक्रमेणैक-त्रिंशत्-षष्टिशतत्रय [गुणं] च [रविवर्षं] मनुज-पितृ-देवानां [वर्षाणि]\DDn\,७\DDn{}}
\OrVerse{o-s51}{श्लोकः ८}{ग्रहयुगं ब्रह्मदिवसश्च}
\Or{\AtKey{oK08.1}}{\hyperlink{eK08.1}{\color{Ochre}}}{चतुर्युगब्रह्मदिनज्ञापनार्थमाह—}
\VerseAs{\AtKey{oK08.2}}{दिव्यं वर्षसहस्रं ग्रहसामान्यं युगं द्विषट्कगुणम्\Dn{}\\\relax अष्टोत्तरं सहस्रं ब्राह्मो दिवसो ग्रहयुगानाम्\DDn\,८\DDn{}}
\Or{\AtKey{oK08.3-6}}{\hyperlink{eK08.3-6}{\color{Ochre}}}{यदेतद् दिव्यं वर्षं तद् द्वादशभिः सहस्रेण गुणितं ग्रहसामान्यं युगम्\Dn{} ग्रहाणां सामान्यं ग्रहसामान्यम्\Dn{} किं तत् ? युगम्\Dn{} यस्मात् सर्वे ग्रहाः सहशीघ्रोच्चैर्युगपन्मीनमेषसन्धौ भवन्ति, तस्मात् युगं ग्रहसामान्यम्\Dn{} तच्च वियदम्बराकाशशून्ययमरामवेदाः [४३२००००]\Dn{} एतदेव कृत-त्रेता-द्वापरकलिवर्षाणां प्रमाणम्\Dn{} अस्माकं तु युगपादाः सर्व एव च तुल्यकालाः\Dn{} पौराणिकैस्तु भिन्नकाला व्याख्याताः—}
\VerseQs{\AtKey{oK08.11}}{चत्वार्याहुः सहस्राणि वर्षाणां यत् कृतं युगम्\Dn{}\\\relax तस्य तावच्छती सन्ध्या सन्ध्यांशश्च तथाविधः\DDn{}}
\VerseQs{\AtKey{oK08.12}}{इतरेषु ससन्ध्येषु ससन्ध्यांशेषु च त्रिषु\Dn{}\\\relax एकापायेन वर्तन्ते सहस्राणि शतानि च\DDn{}}
\Or{\AtKey{oK08.13-18}}{\hyperlink{eK08.13-18}{\color{Ochre}}}{इति\Dn{} कृतप्रमाणं वियदम्बराकाशवसुयममुनिचन्द्राः [१७२८०००]\Dn{} त्रेताप्रमाणं वियदम्बराकाशरसनवार्काः [ १२९६००० ]\Dn{} द्वापरप्रमाणं वियदम्बराकाशवेदरसवसवः [८६४०००]\Dn{} कलिप्रमाणं वियदम्बराकाशयमरामवेदाः [४३२०००]\Dn{} समासितानि वियदम्बराकाशशून्ययमरामवेदाः [४३२००००]\Dn{} \LeafS{198}किं पुनरत्र युक्तम्—पुराणकारैर्यथा भिन्नप्रमाणानि कृतादीनि व्याख्यातानि तथा प्रतिपत्तुम् , आहोस्वित् यथास्माकमाचार्येण प्रतिपादितानि समप्रमाणानीति ? यथास्माकं प्रसिद्धानि तथेत्याह\Dn{}}
\Or{\AtKey{oK08.20-23}}{\hyperlink{eK08.20-23}{\color{Ochre}}}{यदि पुराणप्रक्रियाप्रसिद्धानि युगपादप्रमाणानि परिगृह्यन्ताम्, तदा कलियुगादौ ग्रहाः मीनमेषसन्धौ युगपन्मध्यमगत्या न स्युः\Dn{} कथम् इत्युच्यते\Dn{} युगपादानां त्रयाणामेकत्रप्रमाणं वियदम्बराकाशाष्टवसुवसुरामा [३८८८०००] इत्येतैरहर्गणमुत्पाद्य यथाविहितमध्यमग्रहगणितप्रक्रियायां युगपन्मीनमेषसन्धौ मध्यमग्रहा न लभ्यन्ते\Dn{} अनयैव प्रक्रियया इदानीमपि ग्रहगत्यां साध्यमानायामेवेष्टग्रहाणां गतिर्न लभ्यते\Dn{}}
\Or{\AtKey{oK08.24-25}}{\hyperlink{eK08.24-25}{\color{Ochre}}}{यदि पुनः सममेव कृतादीनां प्रमाणं तदिदं त्रयाणामपि युगपादानां प्रमाणं वियदम्बराकाशशून्यकृतयमाग्नयः [३२४००००], अनेन यातेन सर्वमिष्टमुपपद्यते\Dn{} तस्माद् ‘यथास्माकं प्रसिद्धानी’ति सुष्ठूक्तम्\Dn{}}
\Or{\AtKey{oK08.26-28}}{\hyperlink{eK08.26-28}{\color{Ochre}}}{अष्टोत्तरं सहस्रं ब्राह्मो दिवसो ग्रहयुगानाम्\Dn{} ग्रहयुगमिति यदेतद् ग्रहसामान्यं युगं तत् परिगृह्यते\Dn{} तदष्टोत्तरेण सहस्रेण गुणितं प्रजापतेरेकदिवसप्रमाणं भवति\Dn{}}
\Or{\AtKey{oK08.29-30}}{\hyperlink{eK08.29-30}{\color{Ochre}}}{ननु चात्रापि पौराणिकैः सह विरुध्यते\Dn{} कथम् ? पौराणिकैः—}
\VerseQs{\AtKey{oK08.31}}{सहस्रयुगपर्यन्तमहर्यद् ब्रह्मणो विदुः\Dn{}\\\relax रात्रिं युगसहस्रान्तां तेऽहोरात्रविदो जनाः\DDn{}}
\Or{\AtKey{oK08.32-33}}{\hyperlink{eK08.32-33}{\color{Ochre}}}{इति सहस्रयुगपर्यन्तं ब्रह्मणो दिवसप्रमाणमुक्तम्\Dn{} अत्र चाष्टोत्तरं सहस्रं चतुर्युगानामिति\Dn{} अत्र तावद् विचार्यते\Dn{} पौराणिकैः— ‘सहस्रयुगपर्यन्तमहर्यद् ब्रह्मणो विदु’रित्यभिधाय तैरेव एकसप्ततिश्चतुर्युगानां मन्वन्तरं चतुर्दश मनवो ब्राह्मो दिवस इति [अभिहितम् ]\Dn{} अत्रैकसप्ततिश्चतुर्दशगुणिता सहस्रसङ्ख्यां न प्राप्नोति\Dn{} उच्यते च— चतुर्दश मन्वन्तराणि ब्रह्मणो दिवसः, सहस्रं चतुर्युगानामिति स्ववचनविरोधः\Dn{}}
\Or{\AtKey{oK08.38-39}}{\hyperlink{eK08.38-39}{\color{Ochre}}}{अस्माकं तु द्वासप्ततिश्चतुर्युगानां मन्वन्तरं, अष्टोत्तरसहस्रं ब्राह्मो दिवस इति युक्तिसिद्धमेतम्\Dn{} \LeafS{199}कथं पुनरिदं ज्ञायते द्वासप्ततिश्चतुर्युगानां मन्वन्तरमिति ? गीतिकासूक्तत्वात्\Dn{}}
\VerseQs{\AtKey{oK08.40}}{काहो मनवो ढ मनुयुगाः श्ख\Dn{} इति\Dn{}\DDn\,८\DDn{}}
\OrVerse{o-s52}{श्लोकः ९}{उत्सर्पिण्यपसर्पिणी च}
\Or{\AtKey{oK09.1}}{\hyperlink{eK09.1}{\color{Ochre}}}{उत्सर्पिण्यपसर्पिणीसुषमादुष्षमापरिज्ञानायाह—}
\VerseAs{\AtKey{oK09.2}}{उत्सर्पिणी युगार्धं पश्चादपसर्पिणी युगार्धं च\Dn{}\\\relax मध्ये युगस्य सुषमाऽऽदावन्ते दुष्षमेन्दूच्चात्\DDn\,९\DDn{}}
\Or{\AtKey{oK09.3-7}}{\hyperlink{eK09.3-7}{\color{Ochre}}}{उत्सर्पिणी नाम यस्मिन् प्राणिनामायुर्यशोवीर्यसौख्यादीन्युपचीयन्ते स काल उत्सर्पिणीसंज्ञकः\Dn{} तस्य च प्रमाणं युगार्धम्\Dn{} युगस्य अर्धं युगार्धम्\Dn{} युगं त्वभिहितमेव\Dn{} तस्यार्धसङ्ख्याप्रमाणमुत्सर्पिणी वियदम्बराकाशशून्यरसेन्दुयमाः [२१६००००]\Dn{} पश्चादपसर्पिणी युगार्धं च\Dn{} पश्चादित्यनेन उत्सर्पिणीकालानन्तरमपसर्पिणीकालं दर्शयति\Dn{} यस्मात् पूर्वप्रवृत्तस्य पश्चादिति व्यपदेशो भवति\Dn{} यस्मिन् प्राणिनामायुर्यशोवीर्यसौख्यादीन्यपचीयन्ते स अपसर्पिणीसंज्ञकः कालः\Dn{} तस्य च प्रमाणं युगस्य पश्चार्धं वियदम्बराकाशशून्यरसेन्दुयमाः [२१६००००]\Dn{}}
\Or{\AtKey{oK09.13-16}}{\hyperlink{eK09.13-16}{\color{Ochre}}}{एवं च— मध्ये युगस्य सुषमादावन्ते दुष्षमेन्दूच्चात्\Dn{} तस्य पूर्वार्धस्य मध्ये सुषमा दुष्षमा च\Dn{} आदावन्ते च\Dn{} आदौ सुषमा अन्ते दुष्षमा\Dn{} सुषमादुष्षमाप्रमाणं युगचतुर्भागः\Dn{} कथम् ? मध्य इति वचनात्\Dn{} युगार्धस्यार्धं युगचतुर्भाग इति\Dn{} प्रतिग्रहं युगभेदादाह— ‘इन्दूच्चात्’\Dn{} इन्दूच्चान्निष्पन्नाद्युगादेते उत्सर्पिण्यपसर्पिणीसुषमादुष्षमाकाला अवगन्तव्या इति\Dn{}}
\Or{\AtKey{oK09.22-25}}{\hyperlink{eK09.22-25}{\color{Ochre}}}{अथ किमुच्यते इन्दूच्चादिति ? ननु च ग्रहसामान्यं युगमित्यभिहितम्\Dn{} सत्यम्\Dn{} एवमेतत्\Dn{} प्रतिग्रहमपवर्तनविशेषाद् युगभेदः\Dn{} तद्यथा— रवेर्मण्डलानि षण्मुनिशराः [५७६], दिवसप्रमाणेन युगमपि नववसुरामशून्येन्दुयमाः [२१०३८९]\Dn{} चन्द्रस्य दिवसप्रमाणेन युगं शरयमाङ्गविषयेषुरूपदस्राः [२१५५६२५]\Dn{} एवमन्येषामपि\Dn{}}
\Or{\AtKey{oK09.29-30}}{\hyperlink{eK09.29-30}{\color{Ochre}}}{\LeafS{200}अथ युगस्य किं लक्षणम् ? उच्यते— चैत्रशुक्लप्रतिपद्यर्धोदिते सवितरि लङ्कायां मीनमेषसन्धौ प्रवृत्तो ग्रहः पुनर्मीनमेषसन्धौ चैत्रशुक्लप्रतिपदि सवितुरर्धोदये लङ्कायां यावता कालेन प्राप्नोति तावत्कालो युगमिति\Dn{} उक्तं च—}
\VerseQs{\AtKey{oK09.31}}{चैत्रसितादौ सूर्ये विषुवत्यर्धोदिते प्रवृत्तस्य\Dn{}\\\relax मेषादेर्मीनान्तं तथाविधस्यैव संप्राप्तिः\DDn{}}
\Or{\AtKey{oK09.32-33}}{\hyperlink{eK09.32-33}{\color{Ochre}}}{इति\Dn{}}
\Or{}{}{भिन्नाग्रेषु युगेष्वेकाग्रीकरणं कुट्टाकारेणाभिहितम्—‘कश्चिद् द्वाभ्यामेकाग्रस्त्रिभिर्द्व्यग्रः’ इत्यादि\Dn{} अथवा इन्दूच्चान्निमित्तादुत्सर्पिण्यपसर्पिणीसुषमादुष्षमाणां गतगन्तव्यं विज्ञेयमिति\Dn{} कथं पुनर्गतगन्तव्यपरिज्ञानस्येन्दूच्चनिमित्तत्वं प्रतिपद्यत इति ? उच्यते— कुट्टाकारगणितेन, यस्मादिन्दूच्चयाताग्रस्येन्दूच्चभगणा युगवर्षाणि युगदिवसा [वा] भाज्यभागहारतां प्रतिपद्यन्ते\Dn{} तद्यथास्मिन् वस्तुभिर्वा परिकल्पित उद्देशकः—}
\VerseQs{\AtKey{oK09.37}}{निशीथिनीनामधिपस्य तुङ्गजं गतं तु राशित्रितयं यदा भवेत्\Dn{}\\\relax तदा कियद्यातमथाशु गण्यतां युगस्य वर्षाग्रदिनाग्रतां च मे\DDn\,१\DDn{}}
\Or{\AtKey{oK09.38}}{\hyperlink{eK09.38}{\color{Ochre}}}{लब्धं वर्षाग्रं वियदम्बराकाशशून्यकृतयमाग्नयः [३२४००००], दिनाग्रं च शररविवसुवह्निवेदरामवसुरुद्राः [११८३४३८१२५]\Dn{}}
\Or{\AtKey{oK09.39-42}}{\hyperlink{eK09.39-42}{\color{Ochre}}}{अथवाऽयमपरः प्रकारः— उत्सर्पिणी युगार्धम्\Dn{} उत्सर्पतीत्युत्सर्पिणी, उपचीयत इत्यर्थः\Dn{} का सा उत्सर्पिणी ? ग्रहभुक्तिरित्यध्याहार्यम्\Dn{} सा पुनः कियन्तं कालमुत्सर्पिणी इत्याह— युगार्धम्\Dn{} युज्यन्ते अस्मिन् ग्रहा इति युगम्\Dn{} तच्च नक्षत्रचक्रमेव परिगृह्यते, यस्मादेकस्मिन् मण्डले ग्रहस्य ग्रहैः सह योगः सम्भवति\Dn{} तस्य युगस्यार्धं युगार्धम्, षड्राशयः\Dn{} पश्चादपसर्पिणी युगार्धं च\Dn{} पश्चात् पुनरप्यपसर्पिणी युगार्धमेव\Dn{} राशिषट्कमित्यर्थः\Dn{}}
\Or{\AtKey{oK09.49-52}}{\hyperlink{eK09.49-52}{\color{Ochre}}}{मध्ये युगस्य सुषमा, तस्य युगस्य मध्ये अन्तरे इत्यर्थः\Dn{} सुषमा आदितोऽन्ततश्च गण्यमाने सुषमा, एकस्य पदस्यादितोऽपरस्यान्तत इत्यर्थः\Dn{} [आदावन्ते च] दुष्षमा दृष्टा\Dn{} अन्यप्रकारेणेति वाक्यशेषः\Dn{}}
\Or{\AtKey{oK09.53-55}}{\hyperlink{eK09.53-55}{\color{Ochre}}}{\LeafS{201}कथमेताः पुनरुत्सर्पिण्यपसर्पिणीसुषमादुष्षमाग्रहभुक्तयो विज्ञायन्त इत्यत्राह— इन्दूच्चात् , चन्द्रकेन्द्रादित्यर्थः\Dn{} तद्यथा— इन्दोः केन्द्रस्य यदा राशित्रयं द्वौ भागावष्टाविंशतिश्च कलाः, तदा प्रभृति मध्यमभुक्तिरुपचीयते, यावत्केन्द्रं राशिषट्कं संजातमिति\Dn{} ततस्तस्माद् राशिषट्कात् केन्द्रादुपचितानां भुक्तीनामुत्क्रमेणापचयो, यावत् केन्द्रस्याष्टौ राशयः सप्तविंशतिर्भागा द्वात्रिंशल्लिप्ताश्च संजाताः\Dn{}}
\Or{\AtKey{oK09.56-58}}{\hyperlink{eK09.56-58}{\color{Ochre}}}{एता एवोत्क्रमेण द्वितीयपदान्तात् प्रविगण्यमानास्तुल्या इत्यादावन्ते च सुषमा\Dn{} अथवा आदावन्ते च, द्वितीयपदनिर्दिष्टकेन्द्रात्प्रभृति क्रमेण या भुक्तयो याश्च तृतीयपदनिर्दिष्टकेन्द्रादुत्क्रमेण भुक्तयस्तास्तुल्याः, एवं चतुर्थप्रथमपदयोरपि, इत्यादावन्ते च सुषमा\Dn{} अन्यथा दुष्षमा\Dn{}}
\Or{\AtKey{oK09.59-60}}{\hyperlink{eK09.59-60}{\color{Ochre}}}{अत्रेन्दुकेन्द्रमुद्दिश्य आचार्येण उत्सर्पिण्यपसर्पिणीसुषमादुष्षमाः प्रदर्शिताः\Dn{} एतद्विधानमन्येषामपि ग्रहाणां प्रतिपत्तव्यम्\Dn{} तद्यथा— सूर्यस्य यदा केन्द्रं राशित्रयं सचतुष्पञ्चाशल्लिप्तं, तदा सूर्यस्य व्यासार्धतुल्यः कर्णः, भुक्तिश्च मध्यमा\Dn{} यदा चाष्टौ राशयः एकोनत्रिंशद्भागा लिप्ताश्च षट् गताः [तदापि] व्यासार्धतुल्यः [कर्णः], मध्यमा भुक्तिश्च\Dn{} कुजा[दीनामपि] व्यासार्धतुल्यं भूताराग्रहविवरं भवति\Dn{} तथा ‘[कक्ष्याप्रतिमण्डलगाः]’ इत्यस्यां कारिकायां वक्ष्यते\DDn\,९\DDn{}}
\OrVerse{o-s53}{श्लोकः १०}{आर्यभटस्य जन्मकालः}
\Or{\AtKey{oK10.1}}{\hyperlink{eK10.1}{\color{Ochre}}}{आचार्यार्यभटः स्वजन्मकालज्ञानार्थमाह—}
\VerseAs{\AtKey{oK10.2}}{षष्ट्यब्दानां षष्टिर्यदा व्यतीतास्त्रयश्च युगपादाः\Dn{}\\\relax त्र्यधिका विंशतिरब्दास्तदेह मम जन्मनोऽतीताः\DDn\,१०\DDn{}}
\Or{\AtKey{oK10.3-6}}{\hyperlink{eK10.3-6}{\color{Ochre}}}{\LeafS{202}षष्ट्यब्दानां षष्टिः\Dn{} षष्टिः अब्दाः षष्टिगुणा इत्यर्थः\Dn{} यदा व्यतीताः\Dn{} यदा यस्मिन् काले, व्यतीताः व्यतिक्रान्ताः\Dn{} त्रयश्च युगपादाः\Dn{} युगस्य पादाः युगपादाः, ते च यदा त्रिसङ्ख्या व्यतीताः\Dn{} त्र्यधिका विंशतिरब्दाः\Dn{} त्रिभिरधिकाः त्र्यधिका विंशतिरब्दाः\Dn{} तदा\Dn{} तस्मिन् काले\Dn{} मम जन्मनः अतीताः\Dn{}}
\Or{\AtKey{oK10.14-15}}{\hyperlink{eK10.14-15}{\color{Ochre}}}{एतदेव आचार्यार्यभटः शास्त्रव्याख्यानसमये वा पाण्डुरङ्गस्वामि-लाटदेवनिशङ्कु-प्रभृतिभ्यः प्रोवाच\Dn{} अथात्रेदं प्रष्टव्यम्— अस्य व्याख्यानं किमुपकरोति इति ? उच्यते— अनेनातीतेन कालेन परिज्ञातेन सुखमादित्यादीनां कालोऽतीतोऽनागतो वा पठ्यते\Dn{}}
\Or{\AtKey{oK10.16}}{\hyperlink{eK10.16}{\color{Ochre}}}{अथ च सम्प्रदायाविच्छेदाद् व्यतीतः कालो विज्ञायते\Dn{}}
\Or{\AtKey{oK10.17-20}}{\hyperlink{eK10.17-20}{\color{Ochre}}}{नैतदस्ति\Dn{} अनभिधाने बह्वत्र स्मरणीयम्\Dn{} त्रयाणां युगपादानां वर्षसङ्ख्या शून्याम्बराकाशवियद्वेदयमाग्नयः [३२४००००]\Dn{} गतं च कलियुगस्य\Dn{} एकस्याभिधाने एतावतस्तावत् सम्प्रदायाविच्छेदादरो न कर्तव्यः\Dn{} किन्तु आचार्यजन्मकालावधेर्य उत्तरः काल अस्यैव सम्प्रदायाविच्छेदोऽधिगन्तव्यः\Dn{}}
\Or{\AtKey{oK10.23-27}}{\hyperlink{eK10.23-27}{\color{Ochre}}}{अन्यच्च ‘षष्ट्यब्दानां षष्टि’रित्यस्याभिधाने प्रयोजनमभिधास्यते\Dn{} अयमस्याभिप्रायः— कृतयुगादेरहर्गणः साध्यः\Dn{} अन्यथा क्षेपः शश्युच्चपातयोर्जायत इति\Dn{} कृतयुगादेः पुनरहर्गणे क्रियमाणे शश्युच्चपातयोर्नैव क्षेपः\Dn{} ‘बुधाह्न्यजार्कोदयाच्च लङ्कायाम्’ इति बुधादिरहर्गणो दिवसवारः\Dn{}}
\Or{\AtKey{oK10.28-31}}{\hyperlink{eK10.28-31}{\color{Ochre}}}{इदानीं तु लघुगणितव्यवहारार्थं कलियुगाहर्गणः क्रियते\Dn{} शुक्रादिदिवसवारः\Dn{} चन्द्रोच्चस्य राशित्रयं, राशिषट्कं च राहोः क्षेपः, तमसश्च मण्डलाद् विलोमत्वाद् विशोध्यते\Dn{} अथवा करणागतमेव तमो यथेष्टस्फुटचन्द्रमसि प्रक्षिप्य दक्षिणोत्तरदिग्विधेर्विक्षेपानयनमिति\Dn{}}
\Or{\AtKey{oK10.32-33}}{\hyperlink{eK10.32-33}{\color{Ochre}}}{अथाहर्गणे दृष्टे ग्रहगत्यानयनम्— यदि युगाहर्गणेन ग्रहाणां गीतिकाभिहितभगणा लभ्यन्ते अनेनाहर्गणेन कियन्त इति, लब्धं समतिक्रान्ता भगणाः\Dn{} शेषे द्वादशादिगुणिते राश्यादिमध्यमग्रहसिद्धिः\Dn{}}
\Or{\AtKey{oK10.34-37}}{\hyperlink{eK10.34-37}{\color{Ochre}}}{अथात्र रोमकाः प्रत्यब्दशोधनेनादित्यमानयन्ति\Dn{} तेन चादित्येन सर्वानेव ग्रहान् इति\Dn{} एतदत्रापि प्रदर्श्यम्\Dn{} तद्यथा— प्रत्यब्दशोधनं हि नाम चैत्रशुक्लप्रतिपद्यर्धोदयादारभ्य यावदादित्यौदयिकस्य मण्डलगन्तव्यस्य भोगकालः\Dn{}}
\Or{\AtKey{oK10.38-39}}{\hyperlink{eK10.38-39}{\color{Ochre}}}{\LeafS{203}स युगान्ते युगरविभगणैः प्रमाणेच्छाभूतैर्दिवससङ्ख्या एव भवन्ति\Dn{} यथेष्टरविभगणैस्त्रैराशिकं क्रियते, तद्यथा— ‘यदि युगरविभगणैर्भूदिवससङ्ख्योऽहर्गणो लभ्यते इष्टरविभगणैः कियानिति अहर्गणो लभ्यते, शेषे षष्ट्यादिगुणिते घटिकादय इति रविभगणसमाप्तिकालावधेरहर्गणो लभ्यते\Dn{}}
\Or{\AtKey{oK10.40}}{\hyperlink{eK10.40}{\color{Ochre}}}{तस्माच्चैत्रशुक्लावधिनिष्पन्नवर्षान्तिकोऽहर्गणः शोध्यते, चैत्रशुक्लादेरुपरिष्टाद् रविभगणसमाप्तिकालावधयो भविष्यन्ति\Dn{}}
\Or{\AtKey{oK10.41-44}}{\hyperlink{eK10.41-44}{\color{Ochre}}}{अथवा वर्षान्तिकेनाहर्गणेन त्रैराशिकम्— यदि चतुर्युगाहर्गणेन ख्युघृ-तुल्याः सूर्यभगणाः लभ्यन्ते, अनेन कलियाताहर्गणेन कियन्त इति लब्धं भगणाः\Dn{} शेषाद् गतगन्तव्यं कृत्वा गतगन्तव्यराशेर्युगसूर्यभगणैर्भागलब्धं दिवसाः\Dn{} शेषे षष्ट्यादिगुणिते घटिकादयः\Dn{} चैत्रशुक्लादेरुपरिष्टादधो वा रविभगणसमाप्तिकालावधयो दिवसादयो भवन्ति\Dn{} एतदेव प्रत्यब्दशोधनम् अस्माभिः कर्मनिबन्धे लघुतरं प्रतिपादितम्\Dn{} तद्यथा—}
\VerseQs{\AtKey{oK10.47}}{रुद्रैः सहस्रहतषट्छकलैश्च हत्वा\\\relax वर्षाणि रन्ध्रवसुवह्निसमानसङ्ख्यैः\Dn{}\\\relax युक्त्वा सदा प्रविगणय्य खरामभक्ते\\\relax मासा भवन्ति दिवसाश्च हृतेऽवशिष्टाः\DDn{}}
\VerseQs{\AtKey{oK10.48}}{संहत्य रन्ध्रयमलैः रसरामभागो\\\relax भूयोऽग्निवेदगुणितेषु हरेच्च भागम्\Dn{}\\\relax खव्योमखद्विमुनिभिः प्रलयास्तिथीनां\\\relax संयोज्य भूतयमरुद्रहृते दिनानि\DDn{}}
\VerseQs{\AtKey{oK10.49}}{वर्षेषु रन्ध्रकृतचन्द्रसमाहतेषु\\\relax षट्सप्तपञ्चविहृतेषु दिनादिलाभः\Dn{}\\\relax ते योजिता दशहतासु समासु संज्ञां\\\relax सम्प्राप्नुवन्ति रविजा इति निश्चयो मे\DDn{}}
\VerseQs{\AtKey{oK10.50}}{\LeafS{204}रविजदिवसयोज्याश्चावमा येऽत्र लब्धाः\\\relax सततमधिकमासाञ्छोधयेत् खाग्निनिघ्नान्\Dn{}\\\relax भवति यदवशिष्टं शोधनीयं समायां\\\relax यदि तदधिकशुद्धं क्षेप्यमेवोपदिष्टम्\DDn{} इति\Dn{}}
\Or{\AtKey{oK10.51-52}}{\hyperlink{eK10.51-52}{\color{Ochre}}}{एवं प्रत्यब्दशोधनमानीय ततोऽर्कः साध्यते\Dn{} कथम् ? एतदपि तत्रोक्तमेव—}
\VerseQs{\AtKey{oK10.53}}{मधुसितदिवसाद्यो हीनहीनो गणोऽह्नां\\\relax दिविचरहृतशिष्टो वारमाहाब्दपादिम्\Dn{}\\\relax तत इदमपि शोध्यं शोधनीयं समायां\\\relax पतितसमतिरिक्तो गृह्यते नापरोऽत्र\DDn{}}
\VerseQs{\AtKey{oK10.54}}{सप्तत्या दिवसाद्याः शरभागा द्विगुणिता विघटिकाश्च\Dn{}\\\relax तद्रहितो ग्रहदेहो रविबुधभृगवश्च निर्दिष्टाः\DDn{} इति\Dn{}}
\Or{\AtKey{oK10.55-59}}{\hyperlink{eK10.55-59}{\color{Ochre}}}{एवं सूर्यः सिद्धः\Dn{} [तस्माद् भगणेषु] द्वादशगुणितेषु सूर्यभुक्तराशयः प्रक्षिप्यन्ते\Dn{} ततस्त्रिंशद्गुणितेषु भागा इति\Dn{} एवं सूर्याहर्गणः सिद्धः\Dn{} सूर्याहर्गण[तुल्य]मंशमादित्यो भुङ्क्ते\Dn{}}
\Or{\AtKey{oK10.60-62}}{\hyperlink{eK10.60-62}{\color{Ochre}}}{अथ सर्वेषां ग्रहाणां सूर्यदिवसभोगानयनम्\Dn{} युगरव्यब्दाः षष्टिशतत्रयगुणिताः युगरविदिवसाः\Dn{} यद्येतैरभीष्टग्रहभगणा लभ्यन्ते, तदैकेन रविदिवसेन कियन्त इति त्रैराशिकन्यायेन [लब्धं भगणात्मिका ग्रहगतिः]\Dn{}}
\Or{\AtKey{oK10.63-65}}{\hyperlink{eK10.63-65}{\color{Ochre}}}{राशिभागलिप्तानयने द्वादश-त्रिंशत्-षष्टिश्च गुणकाराः\Dn{} तेषां संवर्गः खखषड्घनः\Dn{} अतः खखषड्घनस्य खखषड्घनभागे एकं, युगरविदिवसानां खखषड्घनभागेन द्वासप्ततिः सहस्राणि, इत्यतो द्वासप्ततिसहस्रैः प्रतिस्वस्वग्रहभगणानां भागः, लभ्यन्ते ग्रहाणां सूर्यदिवसभुक्तयोऽतश्च यथालब्धा लिख्यन्ते— चन्द्रमसो लिप्ता द्वाविंशतिः लिप्तात्रिसहस्रभागाः नववसुरामाः, भौमस्य लिप्ता एकत्रिंशत् लिप्तात्रिसहस्रभागा रूपखमुनिपक्षाः, बृहस्पतेर्लिप्ताः पञ्च लिप्तापञ्चसप्तत्युत्तरत्रिशतभागाः द्वाविंशतिः, शनैश्चरस्य लिप्ताद्वयं लिप्ताष्टादशसहस्रभागाः शशिकृतरसाः, बुधोच्चस्य लिप्ता नव लिप्ताषट्त्रिंशच्छतभागाः शशीषुवेदाः, भृगोर्लिप्ता सप्तत्रिंशत् लिप्ताषट्सहस्रभागा नवनवेन्दुरामाः\Dn{}}
\Or{\AtKey{oK10.66-68}}{\hyperlink{eK10.66-68}{\color{Ochre}}}{\LeafS{205}एवं यथाविलिखितसूर्यदिवसग्रहभुक्तिभिः सूर्याहर्गणं गुणयेत् , सूर्यभुक्तलिप्ताभिश्च त्रैराशिकेन यदवाप्तं फलं प्रक्षिप्य खखषड्घनेन विभजेत् , शेषं ग्रहभुक्तलिप्ताः\Dn{} इयांस्तत्र विशेषः चन्द्रमसि त्रयोदशगुणः सूर्यः क्षेपः, बुधोच्चे चतुर्गुणः, शुक्रोच्चे रूपगुणित इति\Dn{} एतदप्यशेषग्रहानयनं कर्म लघुतरमेव कर्मनिबन्धे प्रदर्शितं तत्रैवावगन्तव्यमिति\DDn\,१०\DDn{}}
\OrVerse{o-s54}{श्लोकः ११}{कालप्रवृत्तिः}
\Or{\AtKey{oK11.1}}{\hyperlink{eK11.1}{\color{Ochre}}}{कालप्रवृत्यानन्त्यप्रतिपादनायाह—}
\VerseAs{\AtKey{oK11.2}}{युगवर्षमासदिवसाः समं प्रवृत्तास्तु चैत्रशुक्लादेः\Dn{}\\\relax कालोऽयमनाद्यन्तो ग्रहभैरनुमीयते क्षेत्रे\DDn\,११\DDn{}}
\Or{\AtKey{oK11.3-5}}{\hyperlink{eK11.3-5}{\color{Ochre}}}{युगं च वर्षं च मासश्च दिवसश्च युगवर्षमासदिवसाः, एते समं प्रवृत्ताः युगपत्प्रवृत्ता इत्यर्थः\Dn{} कस्मादित्याह— चैत्रशुक्लादेः\Dn{} चैत्रो मासः, तस्य [यः] शुक्लः पक्षः, तस्य शुक्ल[पक्ष]स्य य आदिः, [स] अर्धोदय इत्यर्थः, तस्मात् चैत्रशुक्लादेर्युगादयः ये ते युगपत् प्रवृत्ताः\Dn{}}
\Or{\AtKey{oK11.6-7}}{\hyperlink{eK11.6-7}{\color{Ochre}}}{ननु च युगे चैत्रशुक्लादेः प्रवृत्ते सर्व एव समं प्रवृत्ताः स्युः\Dn{} तस्माद् युगं चैत्रशुक्लादेः प्रवृत्तमित्येतदेवास्तु\Dn{}}
\Or{\AtKey{oK11.8-9}}{\hyperlink{eK11.8-9}{\color{Ochre}}}{नेत्याह\Dn{} शास्त्रान्तरे वर्षादीनामन्यस्मात् प्रवृत्तिरभिहिता—}
\VerseQs{\AtKey{oK11.10}}{प्रथमे वासवस्यांशे द्वितीयांशे त्वजस्य तु\Dn{}\\\relax रेवतीनां तृतीयांशे चतुर्थांशे यमस्य च\DDn{}}\RunOn 
\VerseQs{\AtKey{oK11.11}}{\LeafS{206}सौम्यस्य प्रथमांशे च द्वितीयांशे पुनर्वसोः\Dn{}\\\relax सार्पस्यांशे तृतीये तु चतुर्थांशे भगस्य च\DDn{}}\RunOn 
\VerseQs{\AtKey{oK11.12}}{त्वाष्ट्रस्याद्यांशके चैव द्वितीयांशे विशाखयोः\Dn{}\\\relax ऐन्द्रस्यांशे तृतीये च आप्यस्यांशे चतुर्थके\DDn{}}\RunOn 
\VerseQs{\AtKey{oK11.13}}{यदा समानामधिपो बृहस्पतिरतोत्थितः\Dn{}\\\relax उदयत्यंशकान्ते वा प्रथमः पर्ययो भवेत्\DDn{}}
\Or{\AtKey{oK11.14-16}}{\hyperlink{eK11.14-16}{\color{Ochre}}}{इति\Dn{}}
\Or{}{}{एवं वर्षाणां प्रवृत्तिरतिदूरभिन्ना\Dn{} तस्यां च वर्षप्रवृत्तौ भिन्नायां मासदिवसप्रवृत्ती अपि भिन्न एव भवतः\Dn{} अथवैवं स्यात्—इयं वर्षाणां प्रवृत्तिर्नानाप्रकारा फलार्थिभिः संहिताकारैरुपदिष्टा\Dn{} नैषा प्रसिद्धा लोके, न परतन्त्रेषु\Dn{} तस्माद् या परतन्त्रेषु लोके च प्रसिद्धा प्रवृत्तिस्तस्याः ग्रहणं भविष्यतीति\Dn{}}
\Or{\AtKey{oK11.20-22}}{\hyperlink{eK11.20-22}{\color{Ochre}}}{एतदपि न\Dn{} तद्यथा— सुराष्ट्रासु कार्तिकशुक्लप्रतिपदः प्रवृत्तिर्वर्षमासदिवसानाम् , आश्वयुजः [कृष्ण]पञ्चदश्यां निवृत्तिः\Dn{} तथा च मगधासु आषाढे कृष्णप्रतिपदः समामासदिवसानां प्रवृत्तिः, आषाढसितपञ्चदश्यां निवृत्तिः\Dn{} तथा च अर्थशास्त्रेऽप्यभिहितम्—“त्रिशतं सचतुष्पञ्चाशतमहोरात्राणां कर्म सांवत्सरः, तमाषाढीपर्यवसानमूनं पूर्णं वा दद्यादि”ति\Dn{} सिंहराजेन सहस्राक्षरे निबद्धम्—}
\VerseQs{\AtKey{oK11.25}}{रव्युदये लङ्कायामाषाढीपौर्णमास्यां तु सोमदिने\Dn{}\\\relax कृतकृतवर्षैर्यातैः शकेन्द्रकालाद् युगस्यादिः\DDn{}}
\Or{\AtKey{oK11.26-27}}{\hyperlink{eK11.26-27}{\color{Ochre}}}{इति\Dn{}}
\Or{}{}{युगादीनां चैत्रशुक्लादेः प्रवृत्त्यभिधानं सिद्धमेवैतत्\Dn{}}
\Or{\AtKey{oK11.28}}{\hyperlink{eK11.28}{\color{Ochre}}}{इदानीं प्रष्टव्यम्—सिंहराजेन न शुक्लान्तो मासः स्वतन्त्रे प्रतिपादितः, तथा च लोके शुक्लान्त एव प्रसिद्धः, होरायामपि—}
\VerseQs{\AtKey{oK11.29}}{चन्द्रयुतान्नवभागान्मासः शुक्लान्तनामसमः\Dn{}}
\Or{\AtKey{oK11.30-31}}{\hyperlink{eK11.30-31}{\color{Ochre}}}{इति\Dn{}}
\Or{}{}{\LeafS{207}अत्रोच्यते—यत्तु सिंहराजेनाभिहितं तत् स्वाभिप्रायेणाधिकमासकावमानां युगपत्प्रवृत्तत्वाद् आषाढपौर्णमासी[त आरभ्य चतुर्दशी]पर्यन्तावसानं संवत्सर इति परिकल्पितः\Dn{} यद्यप्युच्यते ‘शुक्लान्तो मासो लोके प्रसिद्धः’ इति, तन्न\Dn{} ननु सर्वेष्वेव देशेषु मासाः\Dn{} सन्ति च देशाः कृष्णान्तमासव्यवहाराः सुराष्ट्रप्रभृतयः\Dn{} यदप्युच्यते—}
\VerseQs{\AtKey{oK11.36}}{चन्द्रयुतान्नवभागान्मासः शुक्लान्तनामसमः\Dn{}}
\Or{\AtKey{oK11.37-41}}{\hyperlink{eK11.37-41}{\color{Ochre}}}{इति, अस्याप्यन्य एवार्थः\Dn{} चन्द्रयुतान्नवभागात् प्रष्टुर्मासो वाच्यः\Dn{} [स शुक्लान्तेन] नाम्ना सदृशः\Dn{} शुक्लान्ते[न] हि मासस्य नामपरिज्ञानम्\Dn{} कृत्तिकासु युक्तश्चन्द्रमा अस्मिन् सति कार्तिको मास इत्यादि\Dn{}}
\Or{\AtKey{oK11.42}}{\hyperlink{eK11.42}{\color{Ochre}}}{अन्यच्च— शुक्लान्तेन मासेन न कदाचिदपि मीनमेषसन्धौ मासस्य वर्षस्य वान्ते ग्रहाः स्युः\Dn{}}
\Or{\AtKey{oK11.43}}{\hyperlink{eK11.43}{\color{Ochre}}}{अत्राह यवनेश्वरः—}
\VerseQs{\AtKey{oK11.44}}{मासे तु शुक्लप्रतिपत्प्रवृत्ते पूर्वे शशी मन्दबलो दशाहे\Dn{}}
\Or{\AtKey{oK11.45-47}}{\hyperlink{eK11.45-47}{\color{Ochre}}}{इति शुक्लादिर्मासः\Dn{} यदा पुनः शुक्लादिर्मासस्तदा पुनः श्रुत्यर्थोऽनुष्ठितो भवति\Dn{} एवं हि श्रुतौ पठ्यते—}
\VerseQs{\AtKey{oK11.48}}{एषा ह वै संवत्सरस्य प्रथमा रात्रिर्यत् फाल्गुनी पौर्णमासी योत्तरा\Dn{}}
\Or{\AtKey{oK11.49-50}}{\hyperlink{eK11.49-50}{\color{Ochre}}}{इति\Dn{} [यदि] कृष्ण[प्रतिपद]ादिर्मासः स्यात्, तदा कथमियमुत्तरा पौर्णमासी फाल्गुनी भवति, यदुत तच्चैत्रमासः स्यात् ? कुतः ? फाल्गुन्यां पौर्णमास्यां फाल्गुनो मासः पूर्णः, तदोत्तरा पौर्णमासी चैत्र[मासस्य], प्रतिपत्कृष्णादित्वान्मासस्य\Dn{} \LeafS{208}ततो मन्यामहे नाद्यापि फाल्गुनो मासः समाप्यत इति\Dn{} यस्मादाह—}
\VerseQs{\AtKey{oK11.53}}{फाल्गुनी पौर्णमासी योत्तरा\Dn{}}
\LabS{\AtKey{oK11.54-55}}{इति\Dn{}
अन्यच्च—}
\VerseQs{\AtKey{oK11.56}}{[याऽसौ] वैशाखस्यामावास्या तस्यामग्निमादधीत, सा रोहिण्या सम्पद्यते\Dn{}}
\Or{\AtKey{oK11.57-60}}{\hyperlink{eK11.57-60}{\color{Ochre}}}{इति\Dn{}}
\Or{}{}{यदि शुक्लान्तो मासः परिकल्प्यते तदा न वैशाखस्यामावास्यायां रोहिण्या चन्द्रमसो योगो विद्यते\Dn{} यस्मात् चैत्रपौर्णमास्यां चित्रायां सोमो युज्यते, तस्यां चैत्र्यां व्यतीतायां वैशाखप्रतिपत्\Dn{} ततश्च स्वात्यादिषु नक्षत्रेषु प्रतिपत्[प्रभृति] गण्यमानामावास्या भरण्या युज्यते, न रोहिण्या\Dn{} अथ चन्द्रगतिविशेषादिति [चेत्, न]\Dn{} नक्षत्रार्धस्य सकलस्य वा ह्रासवृद्धी भवतः, न नक्षत्रद्वयस्य\Dn{}}
\Or{\AtKey{oK11.63-64}}{\hyperlink{eK11.63-64}{\color{Ochre}}}{शुक्लादौ पुनर्मासे वैशाखपौर्णमास्यां व्यतीतायां वैशाखस्यैवामावास्या भविष्यति\Dn{} ततः कृष्णपक्षप्रतिपत्प्रभृत्यनुराधादिषु गण्यमानासु रोहिण्या अमावास्यायाश्च योगः संभवति\Dn{}}
\Or{\AtKey{oK11.65}}{\hyperlink{eK11.65}{\color{Ochre}}}{अन्यच्च—}
\VerseQs{\AtKey{oK11.66}}{सोऽपरपक्षेऽप ओषधीः प्रविशति\Dn{}}
\Or{\AtKey{oK11.67-70}}{\hyperlink{eK11.67-70}{\color{Ochre}}}{इति\Dn{}}
\Or{}{}{शतपथ [११.१.५.३] एवं पठ्यते\Dn{} तत्रापरपक्षः कृष्णः, [न] शुक्लः\Dn{} अन्यच्च स्मार्तवचनम्—}
\VerseQs{\AtKey{oK11.71}}{अपरपक्षे श्राद्धं कुर्वीतोर्ध्वं वा चतुर्थ्याः\Dn{}}
\Or{\AtKey{oK11.72-74}}{\hyperlink{eK11.72-74}{\color{Ochre}}}{इत्यत्र कृष्णादि[मासत्वात्] पूर्वपक्षः कृष्णः, अपरः शुक्लः\Dn{} अपरत्वाच्छुक्लपक्षस्य शुक्लपक्ष एव श्राद्धविधिः प्राप्नोति न कृष्णे, इष्यते च शुक्ले[तरे], तस्माच्छुक्लादिर्मास इति\Dn{} \LeafS{209}ततो ‘युगवर्षमासदिवसाः समं प्रवृत्तास्तु चैत्रशुक्लादे’रिति\Dn{}}
\Or{\AtKey{oK11.75-79}}{\hyperlink{eK11.75-79}{\color{Ochre}}}{अत्रोत्प्रेक्षितपूर्वपक्षो द्रष्टव्यः\Dn{} युगादीनां चैत्र[शुक्लादितो प्रवृत्ति]त्वात् कालस्यादिमत्ताप्रसङ्ग इत्याह— कालोऽयमनाद्यन्तः\Dn{} अयं कालोऽस्माभिर्युगादिरभिहितः, चैत्रशुक्लादेः प्रवृत्त इति\Dn{} नास्यान्तो नास्यादिः\Dn{} व्यवहारार्थमादिरन्तश्च परिकल्पितः\Dn{}}
\Or{\AtKey{oK11.80-81}}{\hyperlink{eK11.80-81}{\color{Ochre}}}{यदि कालस्यादिः स्यात्ततः किं स्यात् ? आह— संसारस्यादिमत्ता प्राप्नोति, इष्यते चानादिः संसार इति\Dn{} तस्माद् युक्तं ‘कालोऽयमनाद्यन्त’ इति\Dn{}}
\Or{\AtKey{oK11.82-84}}{\hyperlink{eK11.82-84}{\color{Ochre}}}{कथं पुनरस्यादिर्व्यवहारार्थं परिकल्पित इत्याह— ग्रहभैरनुमीयते क्षेत्रे\Dn{} ग्रहाश्च भानि च ग्रहभानि\Dn{} तैर्ग्रहभैरनुमीयते आदिरन्तश्च\Dn{} ‘माङ् माने’ इत्ययं धातुः धूमादग्न्यनुमानमित्यत्र माने वर्तते\Dn{} अत्र पुनर्ग्रहभैरनुमीयत इति मानार्थ एव\Dn{} व्रीह्यादिराशयः प्रस्थादिभिरनुमीयन्ते, कुङ्कुमादयो वा पलादिभिः, एवं ग्रहभैरिति\Dn{}}
\Or{\AtKey{oK11.88-89}}{\hyperlink{eK11.88-89}{\color{Ochre}}}{यदा सर्व एव ग्रहाः युगपन्मीनमेषसन्धौ क्षितिसंयुक्तास्तदा युगस्यादिरिति\Dn{} को भुवो ग्रहस्य च योगः, द्वयोरत्यन्तविप्रकृष्टयोः ? नैष दोषः\Dn{}}
\Or{\AtKey{oK11.90-92}}{\hyperlink{eK11.90-92}{\color{Ochre}}}{मुख्यस्य योगस्यासंभवाद् गौणो योगः परिगृह्यते\Dn{} यत्र भूलग्न इव ग्रहो लक्ष्यते स भूग्रहयोर्योगः\Dn{} स चोदयास्तमययोः संभवतीत्युदयास्तमययोर्वा परिगृह्यते\Dn{}}
\Or{\AtKey{oK11.93-95}}{\hyperlink{eK11.93-95}{\color{Ochre}}}{अन्ये पुनरन्यथा व्यावर्णयन्ति—ग्रहभैरनुमीयत इति\Dn{} ग्रहैश्च नक्षत्रैश्च कालस्यादिरन्तश्च परिकल्प्यते\Dn{} तद्यथा—}
\VerseQs{\AtKey{oK11.96}}{उदेति यस्मिन्नक्षत्रे प्रवासोपगतोङ्गिराः\Dn{}\\\relax तस्मात् संवत्सरो मासाद् बार्हस्पत्यः प्रगण्यताम्\DDn{} इति\Dn{}}
\Or{\AtKey{oK11.97-98}}{\hyperlink{eK11.97-98}{\color{Ochre}}}{\LeafS{210}बृहस्पतिचारवशात्कालस्यादिः परिकल्पितः\Dn{} लोके च एवं वक्तारो भवन्ति— ‘स्वातावुदिते प्रस्थास्यामहे उदय’ इति, ‘शुक्रेऽस्तं गते प्रस्थित’ इति, ‘अद्य कृत्तिकासु मध्यस्थितासु दारुको [गतः]’ इत्यादि\Dn{} क्षेत्रे\Dn{} क्षेत्रं भगोलः, तस्मिन् भगोले, नक्षत्रग्रहचारवशादादिरन्तश्च परिकल्पितः\DDn\,११\DDn{}}
\OrVerse{o-s55}{श्लोकः १२}{ग्रहाणां समा गतिः}
\Or{\AtKey{oK12.1}}{\hyperlink{eK12.1}{\color{Ochre}}}{ग्रहाणां समगतिप्रतिपादनायाह—}
\VerseAs{\AtKey{oK12.2}}{षष्ट्या सूर्याब्दानां प्रपूरयन्ति ग्रहा भपरिणाहम्\Dn{}\\\relax दिव्येन नभःपरिधिं समं भ्रमन्तः स्वकक्ष्यासु\DDn\,१२\DDn{}}
\Or{\AtKey{oK12.3-4}}{\hyperlink{eK12.3-4}{\color{Ochre}}}{षष्ट्या सूर्याब्दानां आदित्यवर्षाणां षष्ट्या ग्रहाः नक्षत्रकक्ष्यां प्रपूरयन्ति, नक्षत्रकक्ष्यातुल्यानि योजनानि स्वासु स्वासु कक्ष्यासु गच्छन्तीत्यर्थः\Dn{} [कियद्योजनानि] पुनर्नक्षत्रकक्ष्यायां ग्रहाः सूर्याब्दानां षष्ट्या पूरयन्ति ? उच्यते— वसुवियदम्बराकाशरसयमत्रिशैलचन्द्राः [१७३२६०००८]\Dn{} नैतदस्माभिर्नक्षत्रकक्ष्याप्रमाणं दृष्टम्\Dn{} किं तर्हि ? कैषा प्रतिपादितेति ? उच्यते— ‘भवांशेऽर्कः’ इति\Dn{}}
\Or{\AtKey{oK12.7-10}}{\hyperlink{eK12.7-10}{\color{Ochre}}}{अत्र कथं पुनरेतेनैव नक्षत्रकक्ष्यातुल्यानि योजनानि गच्छन्तीति उच्यते ? यदि ख्युघृ-तुल्यैरर्कवर्षैः स्वान्-स्वान् भगणान् ग्रहाः भुञ्जन्ते [तदा] षष्ट्या सूर्याब्दैः कियन्त इति\Dn{} षष्टिभागेनापि षष्ट्यैकः, पुनः षष्टिभागेनैते[षां] ख्युघृ-तुल्यानामर्कवर्षाणां द्वासप्ततिसहस्राणि\Dn{} एवं यथाभागेनाविनष्टराशयः स्थाप्याः\Dn{} ततः पुनरपि— यद्येकेन भगणेन प्रतिस्वकक्ष्या लभ्यते [तदा] षष्ट्यब्दभोगेन केति सर्वग्रहेभ्यो नक्षत्रकक्ष्या लभ्यते\Dn{}}
\Or{\AtKey{oK12.11-14}}{\hyperlink{eK12.11-14}{\color{Ochre}}}{दिव्येन नभःपरिधिम्\Dn{} दिवि भवं दिव्यम् , युगमित्यर्थः\Dn{} कथं पुनर्दिव्यशब्देन युगमभिधीयते ? यस्माद् दिवि सञ्चरतां ग्रहाणामेकत्र योगो भवति, अतो [दिव्यं युगमुक्तं तेन] दिव्येन नभःपरिधिम्\Dn{} \LeafS{211}नभसः परिधिः नभःपरिधिः, आकाशकक्ष्येत्यर्थः\Dn{}}
\Or{\AtKey{oK12.15-18}}{\hyperlink{eK12.15-18}{\color{Ochre}}}{कथमिदमुच्यते ? ननु च वियदपरिमितयोजनप्रमाणमिति श्रूयते\Dn{} तस्य परिमितयोजनप्रमाणं कथं कक्ष्या भवेत् ? उच्यते— वियदस्माकं यावद् दिवसकरमरीचिनिधानमवभासयति तावद् वियदिति\Dn{} अतः परमाकाशमप्रमेयमिति\Dn{} अत्र खकक्ष्याभिधानेनैतत् प्रतिपादयति, इयत्प्रमाणं वियदर्कमरीचयः प्राप्नुवन्तीति\Dn{}}
\Or{\AtKey{oK12.19-21}}{\hyperlink{eK12.19-21}{\color{Ochre}}}{समं भ्रमन्तः\Dn{} तुल्यया [गत्या] भ्रमन्त इत्यर्थः\Dn{} यावन्ति योजनानि स्वकक्ष्यायां शशी संचरति तावन्त्येव योजनानि आर्किरपि स्वकक्ष्यायां सञ्चरति\Dn{} तद्यथा—यद्येकेन भगणेन स्वकक्ष्या लभ्यते [तदा] युगभगणैः किमिति खकक्ष्या लभ्यते\Dn{} अथवा—षष्ट्यब्दभोगेन नक्षत्रकक्ष्या लभ्यते स्वैर्युगभगणैः किमिति खकक्ष्या लभ्यते\Dn{} एवं योजनगतेन ग्रहास्तुल्यगतयः\Dn{}}
\Or{\AtKey{oK12.25}}{\hyperlink{eK12.25}{\color{Ochre}}}{कक्ष्यातो ग्रहाणां मध्यमानयनम्— यदि [युग]भूदिनैः सर्व एव स्वासु कक्ष्यासु समगत्या भ्रमन्तः [ख]कक्ष्यातुल्यानि योजनानि प्रयान्ति, एकेनाह्ना कियन्तीति सर्वग्रहाणां योजनगता दिनभुक्तिर्लभ्यते इति, खकक्ष्यायां भूदिनैर्भागे हृते योजनगता ग्रहाणां दिनभुक्तिर्लभ्यते\Dn{}}
\Or{\AtKey{oK12.26-28}}{\hyperlink{eK12.26-28}{\color{Ochre}}}{तया त्रैराशिकं भङ्क्त्वा मध्यमग्रहा आनीयन्ते—यदि स्वकक्ष्यायोजनैर्भगणो लभ्यते तदा गतियोजनैः किमित्याह्निकी भुक्तिर्लभ्यते, ततः पुनरपि— यद्येकेनाह्ना भुक्तिर्लभ्यते अहर्गणेन किमिति\Dn{} अत्रैकः पूर्वत्रैराशिके गुणकारः, [अपरे भागहारः\Dn{}] अतो गुणकारभागहारयोस्तुल्यत्वान्नष्टयोरहर्गणस्य दिन[गति]योजनानि गुणकारः स्थितः, [स्वकक्ष्यायोजनानि भागहारः, लब्धि]र्भगणादयः\Dn{} [उक्तं च]—}
\VerseQs{\AtKey{oK12.29}}{अम्बरकक्ष्या भूदिनहृता फलं तत्र योजनानि तेषु\Dn{}\\\relax गताहसंगुणितेषु स्वग्रहकक्ष्याप्तभगणाद्यम्\DDn{}}
\Or{\AtKey{oK12.30-31}}{\hyperlink{eK12.30-31}{\color{Ochre}}}{इति\Dn{} अ[थवा खकक्ष्या]हर्गणसंवर्गे स्वकक्ष्याभूदिनसंवर्गहृते भगणादयो भवन्ति\DDn\,१२\DDn{}}
\OrVerse{o-s56}{श्लोकः १३}{अल्पमहन्मण्डलानि}
\Or{\AtKey{oK13.1}}{\hyperlink{eK13.1}{\color{Ochre}}}{समगत्या प्रवृत्तग्रहकक्ष्याव्यवस्थाप्रदर्शनार्थमाह—}
\VerseAs{\AtKey{oK13.2}}{मण्डलमल्पमधस्तात् कालेनाल्पेन पूरयति चन्द्रः\Dn{}\\\relax उपरिष्टात् सर्वेषां महच्च महता शनैश्चारी\DDn\,१३\DDn{}}
\Or{\AtKey{oK13.3-4}}{\hyperlink{eK13.3-4}{\color{Ochre}}}{\LeafS{212}मण्डलमल्पमधस्तात्\Dn{} सर्वेषामधो व्यवस्थितं मण्डलमल्पम् अल्पे[न कालेन पूरय]ति चन्द्रमाः\Dn{} अधस्तादित्यनेनैव मण्डलस्याल्पत्वसिद्धिः, अल्पमित्येतन्न वक्तव्यम्\Dn{} कथम् अधस्तादित्येतावत्युच्यमाने मण्डलस्याल्पत्वं गम्यते ? उच्यते—उपर्युपरि कक्ष्या व्यवस्थिताः\Dn{} तासामुपर्युपरि व्यवस्थितानामधो या व्यवस्थिता सा सर्वतनीयसी\Dn{} तस्मादधस्तादि[न्दुः] स्यात्\Dn{}}
\Or{\AtKey{oK13.9-10}}{\hyperlink{eK13.9-10}{\color{Ochre}}}{नैतदस्ति\Dn{} ‘भानामधः शनैश्चर’ इत्यत्र कक्ष्याणामुपर्युपरि व्यवस्थितिं वक्ष्यति\Dn{}}
\Or{\AtKey{oK13.11}}{\hyperlink{eK13.11}{\color{Ochre}}}{ननु चान्ये ब्रुवते— सर्वेषामुपरि चन्द्रमसः कक्ष्येति\Dn{} [तदयुक्तम्\Dn{}] सर्वेषां ग्रहाणामधश्चन्द्रकक्ष्येत्याह\Dn{} यद्युपरि स्यात्तदा चन्द्रस्य ग्रहनक्षत्रभेदे स्फुटकलङ्कहरिणे ग्रहनक्षत्र[तारा दृश्येरन्]\Dn{} सूर्यवशाद् यद्युपरि चन्द्रः स्यात्तदा सूर्येणाराद् व्यवस्थितेन सदा चन्द्रमसोऽपि स्वस्याराद् भागमखण्डं दृश्येत, उपरिस्थितो [नोपलक्ष्यते]\Dn{} तस्मात् सर्वेषामधश्चन्द्रमाः\Dn{}}
\Or{\AtKey{oK13.16}}{\hyperlink{eK13.16}{\color{Ochre}}}{अन्ये पुनः सुगत[मता]वलम्बिनः सूर्याचन्द्रमसोरेकां कक्ष्यामाचक्षते—}
\VerseQs{\AtKey{oK13.17}}{अर्धेन मेरोश्चन्द्रार्कौ पञ्चाशत्सैक[योजनौ]\Dn{}\\\relax अर्धरात्रोऽस्तगमनं मध्याह्न उदयः सकृद्\DDn{} इति\Dn{}}
\Or{\AtKey{oK13.18-19}}{\hyperlink{eK13.18-19}{\color{Ochre}}}{नैवं युज्यते\Dn{} यदि पञ्चाशद् योजनानि चन्द्रः, एकपञ्चाशद् [योजनानि] सूर्यस्तदा किमिति सूर्यो [न] महानुपलभ्यते, तुल्यावेता[वर्धो]दितावर्धास्तमितौ पौर्णमास्यां लक्ष्येते ? अथ विदूरत्वादर्को न महानुपलक्ष्यत इति चेत् न\Dn{} तर्हि मन्दरार्धे सूर्याचन्द्रमसोर्दूरीभूतोऽर्कः\Dn{} अन्यच्च तुल्यकक्ष्याव्यवस्थितत्वात्सूर्याचन्द्रमसोः सूर्यग्रहणं नैव स्यात्\Dn{} न च चन्द्रमसं मुक्त्वा अन्यो राहुरस्ति येन सविता छाद्यते\Dn{} यद्यपि अधश्चन्द्रः स्यात्तथापि महत्त्वात् सूर्यबिम्बस्य नैवार्कः सकलश्छाद्यते\Dn{} नैवार्कश्चन्द्रेण छाद्यत इति चेत्तदप्युत्तरत्र व्याख्यास्यते\Dn{}}
\Or{\AtKey{oK13.25-27}}{\hyperlink{eK13.25-27}{\color{Ochre}}}{कालेनाल्पेन पूरयति चन्द्रः\Dn{} अल्पेन स्तोकेन कालेन पूरयति\Dn{} किम् ? तदल्पं मण्डलमधो व्यवस्थितम्\Dn{} उपरिष्टात् सर्वेषां मण्डलानां महन्मण्डलं महता कालेन शनैश्चरः पूरयति\Dn{} एतावल्पमहत्कक्ष्यामण्डलपरिमाणौ ग्रहावुद्दिष्टौ, अन्येषां च\Dn{} तद्यथा— चन्द्रमा दिवससङ्ख्यया सप्तविंशत्या सार्धैकया मण्डलं गच्छति, बुधशुक्ररवयः किञ्चिदूनेन वर्षेण, भौमः किञ्चिदूनेन वर्षद्व[येन, गुरु]स्तु वर्षैर्द्वादशभिः किञ्चिदूनैः, शनैश्चरस्तु त्रिंशता वर्षैः किञ्चिदूनैरिति\Dn{} \LeafS{213}एवमेते भिन्नकक्ष्यास्था योजनगतेन तुल्यगतयो ग्रहाः व्याख्याताः\Dn{}}
\Or{\AtKey{oK13.32-34}}{\hyperlink{eK13.32-34}{\color{Ochre}}}{अथ यदि तुल्यकक्ष्यास्था योजनगतेन तुल्यगतय एव स्युस्तदैतेषां युगादेः संप्रवृत्तानां न कदाचिद् वियोगः स्यात्\Dn{} अथ [यदि] योजनगतेनैते भिन्नगतयः स्युस्तदैतेषां भुक्तिलिप्तानयने योजनैर्यथास्वं प्रसिद्धभुक्तिलिप्ता नागच्छेयुः\Dn{} तस्माद् भिन्नकक्ष्यास्था अपि ग्रहा योजनगतेन तुल्यगतय एवेति\DDn\,१३\DDn{}}
\OrVerse{o-s57}{श्लोकः १४}{अल्पमहद्राशयः}
\Or{\AtKey{oK14.1}}{\hyperlink{eK14.1}{\color{Ochre}}}{कक्ष्याणामल्पमहत्त्वाद् राशिभागलिप्ता बह्व्योऽल्पा इति सन्देहस्तन्निवृत्त्यर्थमाह—}
\VerseAs{\AtKey{oK14.2}}{अल्पे हि मण्डलेऽल्पा महति महान्तश्च राशयो ज्ञेयाः\Dn{}\\\relax अंशाः कलास्तथैवं विभागतुल्याः स्वकक्ष्यासु\DDn\,१४\DDn{}}
\Or{\AtKey{oK14.3-4}}{\hyperlink{eK14.3-4}{\color{Ochre}}}{अल्पे मण्डलेऽल्पा राशयः महति मण्डले महान्तः, एवम् अंशाः कलाश्च, केवलं तु विभागेन सदृशाः\Dn{} तद्यथा—अल्पे महति च मण्डले मण्डलद्वादशभागो राशिः, षष्टिशतत्रयभागो भागः, खखषड्घनभागो लिप्ता इति, स्वासु स्वासु कक्ष्यासु ज्योतिश्चक्रस्य तुल्यत्वात्\DDn\,१४\DDn{}}
\OrVerse{o-s58}{श्लोकः १५}{कक्ष्याक्रमः}
\Or{\AtKey{oK15.1}}{\hyperlink{eK15.1}{\color{Ochre}}}{कक्ष्याणामुपर्यधोऽव[स्थिति]क्रमपरिज्ञानायाह—}
\VerseAs{\AtKey{oK15.2}}{भानामधः शनैश्चरसुरगुरुभौमार्कशुक्रबुधचन्द्राः\Dn{}\\\relax एषामधश्च भूमिर्मेधीभूता खमध्यस्था\DDn\,१५\DDn{}}
\Or{\AtKey{oK15.3-6}}{\hyperlink{eK15.3-6}{\color{Ochre}}}{भानि ज्योतींषि, अश्विन्यादीनि\Dn{} तेषामधः शनैश्चरः, तस्याप्यधो बृहस्पतिः, ततोऽङ्गारक इत्यादि\Dn{} एषामधश्च भूमिः\Dn{} एषां नक्षत्रादीनां भूरधः\Dn{} मेधीभूता\Dn{} अत्र ‘भूत’-शब्दो बहुष्वर्थेषु वर्तमान इवार्थे प्रतिपत्तव्यः\Dn{} मेधी इव स्थिता\Dn{} खमध्यस्था\Dn{} खमाकाशं तस्य मध्यं खमध्यं, तस्मिन् स्थिता खमध्यस्था\Dn{} एषामधश्च भूमिरिति\Dn{}}
\Or{\AtKey{oK15.13-14}}{\hyperlink{eK15.13-14}{\color{Ochre}}}{अत्रोच्यते— यदा दृश्ये चक्रार्धे ग्रहनक्षत्राणि, तदा तेषामधो भूमिः\Dn{} \LeafS{214}यदाऽतोऽन्येषु ग्रहनक्षत्राणि स्मररिपुसुतहिबुकसहजधनेषु वर्तन्ते तदा कथमधो भूः, यदुत उपरि स्यात्\Dn{} नैवं विज्ञायते\Dn{} यस्मात् सर्वेषामस्मदादीनां भूरधः, उपरि चाकाशः, [तस्मात्] सर्वदा ग्रहा उपरि, भूरधः\Dn{} वक्ष्यति च—}
\VerseQs{\AtKey{oK15.18}}{यद्वत्कदम्बपुष्पग्रन्थिः प्रचितः समन्ततः कुसुमैः\Dn{}\\\relax तद्वद्धि सर्वसत्त्वैर्जलजैः स्थलजैश्च भूगोलः\DDn{} इति\Dn{}}
\Or{\AtKey{oK15.19}}{\hyperlink{eK15.19}{\color{Ochre}}}{[अन्ये त्विमां कल्पनां] दूरविप्रतिपन्नां, भगणशनैश्चरबृहस्पतिकुजरविसितबुधनिशाकरानुपर्युपरिव्यवस्थितांस्तुल्य[गतिकान् मन्यन्ते\Dn{} तद्यथा— या]वदल्पमण्डलं भानि भ्रमन्ति, तावन्महान्ति मण्डलानि शनैश्चरादयो[न] शक्नुवन्ति पूरयितुमिति पृष्ठतो लक्ष्यन्ते, यथाकक्ष्या[मण्डलक्रमेण] इति\Dn{} अत्र परिहारः प्राक् प्रदर्शितः—यद्युपरि स्यात्तदा चन्द्रस्य ग्रहनक्षत्रभेदे स्फुटकलङ्कहरिणे ग्रहनक्षत्रतारा दृश्येरन् इत्यादिना ग्रन्थेन\Dn{}}
\Or{\AtKey{oK15.21-24}}{\hyperlink{eK15.21-24}{\color{Ochre}}}{अन्ये मन्यन्ते—तुल्यकक्ष्यास्था एव भगणशनैश्चरबृहस्पतिकुजरविसितबुधनिशाकराः\Dn{} किन्तु यथाक्रमेण शीघ्रगतयः\Dn{} अतो द्रुतगतिभिर्नक्षत्रैरीषमन्दगतिरीषज्जीयते, अतिमन्दगतिस्तु दूरादिति\Dn{} ईषन्मन्दगतित्वाच्छनैश्चर ईषज्जीयते, अतिमन्दगतित्वाच्चन्द्रमा [दू]रमिति\Dn{}}
\Or{\AtKey{oK15.25-27}}{\hyperlink{eK15.25-27}{\color{Ochre}}}{अत्रापि यदि प्राङ्मुखा ग्रहादयस्तदा प्राङ्मुखैर्द्रुतगतिभिर्नक्षत्रैर्जीयमानोऽश्विन्यां दृष्टो रेवत्यामुपलक्ष्येत, न भरण्याम्\Dn{} वक्रकालेऽपि च, प्रतिलोमगतित्वादश्विन्यां दृष्टो भरण्यामेवोपलक्ष्येत\Dn{} अथैते ग्रहादयोऽपराभिमुखाः कल्प्यन्ते, तथापि वक्रकालेऽश्विन्यां दृष्टः प्रतिलोमगतित्वाद् भरण्यामुपलक्ष्येत\Dn{}}
\Or{\AtKey{oK15.28-31}}{\hyperlink{eK15.28-31}{\color{Ochre}}}{तुल्यकक्ष्याव्यवस्थितानाञ्च लम्बनविशेषो न स्यात्\Dn{} अन्यच्च— अन्योन्यबिम्बच्छादनं न स्यात्\Dn{} ग्रहोपरागोऽपि च तुल्यकक्ष्याव्यवस्थितत्वान्न युज्यते\Dn{} तस्माद् ‘भानामधः शनैश्चर’ इत्यादि सुष्ठूक्तम्\DDn\,१५\DDn{}}
\OrVerse{o-s59}{श्लोकः १६}{होरेशा दिनपाश्च}
\Or{\AtKey{oK16.1}}{\hyperlink{eK16.1}{\color{Ochre}}}{कालहोरादिनाधिपतिज्ञापनायाह—}
\VerseAs{\AtKey{oK16.2}}{सप्तैते होरेशाः शनैश्चराद्या यथाक्रमं शीघ्राः\Dn{}\\\relax शीघ्रक्रमाच्चतुर्था भवन्ति सूर्योदयाद्दिनपाः\DDn\,१६\DDn{}}
\Or{\AtKey{oK16.3-5}}{\hyperlink{eK16.3-5}{\color{Ochre}}}{एते ग्रहाः शनैश्चरादयस्तुल्यगतयोऽपि सन्तो यथाक्रमेण शीघ्रा लक्ष्यन्ते, मण्डलानां यथाक्रमेणाल्पत्वात्\Dn{} त एव होरेशाः यथाक्रमेण\Dn{} तद्यथा— शनैश्चरस्य कालहोरायां निवृत्तायां बृहस्पतेः कालहोरा, ततोङ्गारकस्य, ततो रवेरित्यादि\Dn{} \LeafS{215}एवं सूर्योदयात् प्रभृति यावत् सूर्यस्यार्धास्तमय इति द्वादश कालहोराः\Dn{} ततश्चार्धास्तमयादर्धोदय इति पुनर्द्वादश\Dn{} एवमहोरात्रे चतुर्विंशतिकालहोराः\Dn{} कालहोरा हि नाम लग्नराशेरर्धोदयस्य कालः\Dn{} सा च दिवसे दिवसे दिवसाधिपात् प्रभृति प्रतिपत्तव्या\Dn{} उक्तं च स्फुजिध्वजयवनेश्वरेण—}
\VerseQs{\AtKey{oK16.12}}{आदित्यशुक्रेन्दुजचन्द्रसौरजीवावनेयाः स्युरहर्निशासु\Dn{}\\\relax होरेश्वरास्तद्दिवसाधिपादिक्रमेण तास्तत्र चतुर्गुणाः षट्\DDn{}}
\Or{\AtKey{oK16.13-14}}{\hyperlink{eK16.13-14}{\color{Ochre}}}{एवं दिवसाधिपात्सूर्योदयाद् गण्यमानादुत्तरदिवसस्याधिपादेवार्धोदयात् शीघ्रक्रमाच्चतुर्थो, यः शीघ्रक्रमोऽभिहितः ‘भानामधः शनैश्चर’ इत्यादि तस्माच्चतुर्थो दिवसाधिपतिः\Dn{} तद्यथा— शनैश्चराच्चतुर्थः सूर्यो दिवसाधिपतिः, सूर्यात् सोमश्चतुर्थः, सोमादङ्गारक इत्यादि\Dn{} एवमनेन क्रमेण मासाधिपा अब्दाधिपाश्चावगन्तव्याः\Dn{} कथम् ? प्रथमदिवसे अधिपः स मासाधिपो वर्षाधिपश्च\Dn{}}
\Or{\AtKey{oK16.17-19}}{\hyperlink{eK16.17-19}{\color{Ochre}}}{सूर्योदयाद्दिनपाः\Dn{} सूर्यस्य उदयः सूर्योदयः\Dn{} यद्यपि शेषेणोक्तः सूर्योदयशेषेणार्धोदयः प्रतिपत्तव्यः\Dn{}}
\Or{\AtKey{oK16.20-21}}{\hyperlink{eK16.20-21}{\color{Ochre}}}{कुतः ? इदं बिम्बावयवाभिधानेऽपि तदवयवप्रमाणस्य मानकालावधारणाशक्यत्वादर्धोदयस्य च व्यक्तलक्षणत्वात् सुपरिच्छेदनया अर्धोदय आश्रियते\Dn{} अथवाऽनिर्दिष्टेषु वस्तुषु मध्यमप्रतिपत्तेरर्धोदयादारभ्य पुनरर्धोदय इति\Dn{}}
\Or{\AtKey{oK16.22-24}}{\hyperlink{eK16.22-24}{\color{Ochre}}}{अत्र केचिदर्धास्तमयाद् वारप्रवृत्तिं मन्यन्ते\Dn{} तच्चायुक्तम्\Dn{} यस्मादुक्तम्—}
\VerseQs{\AtKey{oK16.25}}{आसीदिदं तमोभूतमप्रज्ञातमलक्षणम्\Dn{}\\\relax अप्रतर्क्यमविज्ञेयं प्रसुप्तमिव सर्वतः\DDn{}}
\Or{\AtKey{oK16.26-28}}{\hyperlink{eK16.26-28}{\color{Ochre}}}{तत्र जनपदज्योतिश्चक्राभावान्न वारादिव्यवहारः सञ्जातः\Dn{} यदा प्रोत्पन्नः सहस्रकिरणस्तदा प्रभृति वारादिव्यवहारः सञ्जात इति\Dn{} अतः सुष्ठूक्तं सूर्योदयाद्दिनपा इति\DDn\,१६\DDn{}}
\OrVerse{o-s60}{श्लोकः १७}{कक्ष्याप्रतिमण्डले}
\Or{\AtKey{oK17.1}}{\hyperlink{eK17.1}{\color{Ochre}}}{एते ग्रहाः कस्मिन्मण्डले भ्रमन्तीति [न ज्ञायते] अतस्तन्निरूपणायाह—}
\VerseAs{\AtKey{oK17.2}}{कक्ष्याप्रतिमण्डलगा भ्रमन्ति सर्वे ग्रहाः स्वचारेण\Dn{}\\\relax मन्दोच्चादनुलोमं प्रतिलोमं चैव शीघ्रोच्चात्\DDn\,१७\DDn{}}
\Or{\AtKey{oK17.3}}{\hyperlink{eK17.3}{\color{Ochre}}}{\LeafS{216}कक्ष्यायाः प्रतिमण्डलं कक्ष्याप्रतिमण्डलं, तद् गच्छन्तीति कक्ष्याप्रतिमण्डलगाः\Dn{}}
\Or{\AtKey{oK17.4-5}}{\hyperlink{eK17.4-5}{\color{Ochre}}}{अथवा कक्ष्या च प्रतिमण्डलं च कक्ष्याप्रतिमण्डले, ते गच्छन्तीति कक्ष्याप्रतिमण्डलगाः\Dn{} अत्र कक्ष्यागा मध्यमा ग्रहाः, स्फुटाः [प्रति]मण्डलगाः\Dn{}}
\Or{\AtKey{oK17.6-7}}{\hyperlink{eK17.6-7}{\color{Ochre}}}{अथवा कक्ष्याप्रतिमण्डलयोर्यत्र सम्पातः स कक्ष्याप्रतिमण्डलशब्देनोच्यते\Dn{} तं गच्छन्तीति कक्ष्याप्रतिमण्डलगाः\Dn{}}
\Or{\AtKey{oK17.8-11}}{\hyperlink{eK17.8-11}{\color{Ochre}}}{अत्रानेकत्वाद् विग्रहयोगस्य, कतमो विग्रहः परिगृह्यत इति सन्देहे उच्यते— कक्ष्या च प्रतिमण्डलं च कक्ष्याप्रतिमण्डले\Dn{} ते गच्छन्तीति कक्ष्याप्रतिमण्डलगा, इत्ययं परिगृह्यते\Dn{} कथम् ? इष्टत्वाच्छेषविग्रहार्थवाचकत्वाच्चात्रेष्यते\Dn{} कक्ष्यागा मध्यमा ग्रहाः यस्मात्तुल्यभुक्तयः, प्रतिमण्डलगाः स्फुटग्रहाः यतोऽसदृशभुक्तयः\Dn{}}
\Or{\AtKey{oK17.12-13}}{\hyperlink{eK17.12-13}{\color{Ochre}}}{अथ के ते मध्यमाः, के वा स्फुटा ग्रहाः ? ननु च एक एव सूर्यः, एक एव चन्द्रमा, एक एवाङ्गारक इत्यादि\Dn{} मध्यमस्फुटतायां परिगृह्यमाणायां ग्रहद्वयं प्राप्नोति\Dn{} नैवं विज्ञायते मध्यमो ग्रहः स्फुटो ग्रह इति\Dn{} कथं तर्हि ? मध्यमग्रहशब्देन मध्यमग्रहस्य ग्रहगतिरभिधीयते, स्फुटग्रहशब्देन च स्फुटग्रहगतिरिति ? तद्यथा— कश्चित् सांवत्सरं पृच्छति— ‘कः सविते’ति, स तस्मा आह— राशिरेकः पञ्चदश भागाः त्रिंशल्लिप्ता इति\Dn{}}
\Or{\AtKey{oK17.16}}{\hyperlink{eK17.16}{\color{Ochre}}}{तत्र यः परिपृच्छति यश्चाचष्टे तयोरुभयोरभि[प्राय]द्वयप्रसङ्गः\Dn{}}
\Or{\AtKey{oK17.17-21}}{\hyperlink{eK17.17-21}{\color{Ochre}}}{नैष दोषः\Dn{} या मध्यमा गतिः सा स्फुटगतिसाधनस्योपायः\Dn{} अन्यथा अनियतत्वात् स्फुटगतिरशक्या स्याद्विज्ञातुम्\Dn{} एवमेव च [मध्यमग्रहः] प्रतिमण्डलपरिज्ञानार्थं परिकल्पितः\Dn{} यदस्य ग्रहस्य व्यासार्धतुल्यं भूताराग्रहविवरं स तस्मात् प्रदेशात्प्रभृति कक्ष्यामण्डलस्योपर्यधो वावतिष्ठते\Dn{}}
\Or{\AtKey{oK17.22-25}}{\hyperlink{eK17.22-25}{\color{Ochre}}}{अथ कोऽसावयं प्रदेशः ? उच्यते— यदा तृतीये कर्मणि द्वितीये पदे मन्दोच्चकेन्द्रं राशित्रयं द्वौ भागौ पञ्चाशल्लिप्ताः, तदा बृहस्पतेः मन्दोच्चकर्णो व्यासार्धतुल्यः\Dn{} चतुर्थे कर्मणि यदा शीघ्रोच्चकेन्द्रं राशित्रयं पञ्चभागाः विंशतिश्च कला, तदा व्यासार्धतुल्यः शीघ्रोच्चकर्णः\Dn{} अत्र व्यासार्धतुल्यं भूताराग्रहविवरम्\Dn{} अस्मात् प्रदेशात्प्रभृति भूताराग्रहविवरं प्रतिदिनमपचीयते\Dn{}}
\Or{\AtKey{oK17.26-27}}{\hyperlink{eK17.26-27}{\color{Ochre}}}{अनया युक्त्या शेषाणामपि ग्रहाणां व्यासार्धतुल्यं भूताराग्रहविवरमूह्यम्\Dn{}}
\Or{}{}{\LeafS{217}भ्रमन्ति सर्वे ग्रहाः स्वचारेणेत्येतन्निगदव्याख्यानमेव\Dn{} मन्दोच्चादनुलोमम्\Dn{} ‘मन्दोच्चा’दिति हेतौ पञ्चमी\Dn{} तेन मन्दोच्चाद्धेतोरनुलोममिति व्याख्यायते, यस्मान्न मन्दोच्चे वक्रपरिज्ञानम्\Dn{}}
\Or{\AtKey{oK17.31-34}}{\hyperlink{eK17.31-34}{\color{Ochre}}}{प्रतिलोमं चैव शीघ्रोच्चात्\Dn{} शीघ्रोच्चाद्धेतोः प्रतिलोमं, यस्माच्छीघ्रोच्चे वक्रपरिज्ञानम्\Dn{} कथं पुनः शीघ्रोच्चे वक्रपरिज्ञानम् ? उच्यते—यदा शीघ्रोच्चकेन्द्रं द्वितीयपदे तदा सर्वे ग्रहा वक्रिणो भवन्ति, यदा च तृतीयपदे शीघ्रोच्चकेन्द्रं तदा अनुवक्रगतयः\Dn{} उक्तं च—}
\VerseQs{\AtKey{oK17.35}}{ग्रहोनशीघ्रग्रहेषु कृतषड्वसुषु क्रमात्\Dn{}\\\relax भवेद् वक्रातिवक्रा च तथानुकुटिला गतिः\DDn{}}
\Or{\AtKey{oK17.36-37}}{\hyperlink{eK17.36-37}{\color{Ochre}}}{इति\Dn{} सूक्ष्मतर[श्चायं] विधिरिति\Dn{} उच्यते— यदाऽद्यतनाद् ग्रहात् श्वस्तनो ग्रहस्तुल्यो भवति तदा वक्रप्रारम्भः\Dn{} अथवा ह्यस्तनाद् ग्रहादद्यतनो ग्रहस्तुल्यस्तदापि वक्रप्रारम्भः\Dn{} यदाऽद्यतनात् तृतीयपदे श्वस्तनो ग्रहोऽधिकः तदा वक्रस्य निवृत्तिः\Dn{} अथवा ह्यस्तनाद् ग्रहादद्यतनो ग्रहोऽधिकस्तृतीयपदे तदापि वक्रस्य निवृत्तिः\Dn{} यदा ग्रहो बह्वीर्लिप्ता निवर्तते तदाऽतिवक्रगतिः\Dn{}}
\Or{\AtKey{oK17.43}}{\hyperlink{eK17.43}{\color{Ochre}}}{कथं पुनरिदं विधानं शीघ्रोच्चादेव गणकाः प्रजानते, न पुनर्मन्दोच्चादिति ? उच्यते—यस्मात् सूर्यवशाद् ग्रहाणामुदयास्तमयवक्रानुवक्रा गतयः\Dn{} यद्येवम् अत्र कथं बुधशुक्रयोरन्यच्छीघ्रोच्चं, [मध्यः] सूर्यः\Dn{} अत्रापि सूर्यवशादेव तयोरुदयास्तमयपरिज्ञानम्\Dn{} वक्रगतिस्त्वेकत्वादुपायान्तरेण विज्ञायते\Dn{}}
\Or{\AtKey{oK17.47-50}}{\hyperlink{eK17.47-50}{\color{Ochre}}}{अथवा उच्च-नीच-मध्यम-परिधिरित्येवमादि-स्फुटगतिसाधनोपाय[भूतानाञ्च] उपायानां नै[व नियमो]क्तिर्वा विद्यते\Dn{} केवलं तु उपेयसाधका उपायाः\Dn{} तस्मादियं सर्वा प्रक्रिया असत्या, यया ग्रहाणां स्फुटगतिः साध्यते\Dn{} [असत्ये]न सत्यं प्रतिपद्यते\Dn{} तथा हि भिषजो ह्युत्पलनालादिषु वेधादीन्यभ्यस्यन्ते\Dn{} नापिताः पिठरादिषु मुण्डनादीनि, यज्ञशास्त्रविदः शु[ष्केष्ट्या] यज्ञादीनि, शाब्दिकाः प्रकृतिप्रत्ययविकारागमवर्णलोपव्यत्ययादिभिः शब्दान् प्रतिजानते\Dn{}}
\Or{\AtKey{oK17.53-54}}{\hyperlink{eK17.53-54}{\color{Ochre}}}{एवमत्रापि मध्यम-मन्दोच्चशीघ्रोच्च-तत्परिधि-ज्या-काष्ठ-भुजा-कोटि-कर्णादिव्यवहारेण सांवत्सरा ग्रहाणां स्फुटगतिं प्रतिजानते\Dn{} तस्मादुपायेष्वसत्येषु सत्यप्रतिपादनपरेषु न चोद्यमस्ति\Dn{}}
\Or{\AtKey{oK17.55-57}}{\hyperlink{eK17.55-57}{\color{Ochre}}}{अथ किमर्थमिमे ग्रहाः प्रतिदिनं भ्राम्यन्ति\Dn{} अथ च लोके कश्चिद् भ्रमन् कारणेन भ्रमति\Dn{} अन्यच्च— नैवंविधः कश्चिद् दृश्यतेऽनवरतगतिर्यथा इमे ताराग्रहा भ्रमन्तीति दृष्टान्तत्वेनोदाहरणभूत इति\Dn{}}
\Or{\AtKey{oK17.58-59}}{\hyperlink{eK17.58-59}{\color{Ochre}}}{\LeafS{218}उच्यते— सर्गादौ किल भगवान् प्रजापतिः ग्रहानुक्तवान् यद् ‘भवन्तो मेषादिगणेषु प्रजानां शुभाशुभफलाय भ्राम्यते’ति\Dn{} उक्तं च स्फुजिध्वजयवनेश्वरेण~—}
\VerseQs{\AtKey{oK17.60}}{प्रजाः सिसृक्षुः किल विश्वधाता\\\relax प्रजापतिः प्राग्व्रतमाचचार\Dn{}\\\relax स द्वादशाङ्गप्रभवं स्वदेहं\\\relax सृष्ट्वादितो वै भगणं ससर्ज\DDn{}}
\VerseQs{\AtKey{oK17.61}}{तेभ्यः स मेषादिगणान् प्रजज्ञे\\\relax तेभ्यश्च तद्भेदविकल्पतोऽन्यान्\Dn{}\\\relax अतो भवर्गस्य विभुः प्रणेता\\\relax प्रजाभवाभावविधीश्वरत्वम्\DDn{} इत्यादि\Dn{}}
\Or{\AtKey{oK17.62-64}}{\hyperlink{eK17.62-64}{\color{Ochre}}}{अथवा शब्देनार्थानुमानं क्रियते\Dn{} श्रूयन्ते च शब्दा ये चापरेऽत्र गतिवाचकाः\Dn{} तद्यथा— ‘पथः ष्कन्’ इति वर्तमाने ‘पन्थो ण नित्यम्’ इत्यनेन नित्यं पन्थानं गच्छतीत्यस्मिन्नर्थे पान्थ इत्ययं शब्दः\Dn{} अत्र लोके न कश्चिदध्वानमनवरतं गच्छन् दृश्यते, तस्मादमी एव ग्रहाः पान्थाः\Dn{} न चायं शब्दः असत्स्वार्थेषु शशविषाणकूर्मरोमवन्ध्यापुत्रशब्दवत् प्रवृत्तः\Dn{} तस्मात् सुष्ठूच्यते शब्देनार्थानुमानं पान्था ग्रहा इति\Dn{}}
\Or{\AtKey{oK17.68-69}}{\hyperlink{eK17.68-69}{\color{Ochre}}}{अथवाऽयमपरः प्रकारः\Dn{} मन्दोच्चादनुलोमं प्रतिलोमं चैव शीघ्रोच्चात्\Dn{} मन्दोच्चाद्यतो मन्दोच्चकेन्द्रात् प्रतिमण्डलविधानेनानीतं फलं प्रत्यहमुपचीयते\Dn{} क्व ? अन्यस्याश्रुतत्वान्मन्दोच्च एव\Dn{} तस्मान्मन्दोच्चादनुलोमम्\Dn{} प्रतिलोमं चैव शीघ्रोच्चात्\Dn{} यस्मात् प्रतिमण्डलविधानेनानीतं फलं सर्वदा अपचीयते\Dn{} कुतः ? अन्यस्याश्रुतत्वाच्छीघ्रोच्चादेव\Dn{} तस्मात् ‘प्रतिलोमं चैव शीघ्रोच्चादि’ति\DDn\,१७\DDn{}}
\OrVerse{o-s61}{श्लोकः १८}{प्रतिमण्डलमध्यम्}
\Or{\AtKey{oK18.1}}{\hyperlink{eK18.1}{\color{Ochre}}}{\LeafS{219}स्फुटाः प्रतिमण्डले भ्रमन्तीत्युक्तम्, अतस्तज्ज्ञापनायाह—}
\VerseAs{\AtKey{oK18.2}}{कक्ष्यामण्डलतुल्यं स्वं स्वं प्रतिमण्डलं भवत्येषाम्\Dn{}\\\relax प्रतिमण्डलस्य मध्यं घनभूमध्यादतिक्रान्तम्\DDn\,१८\DDn{}}
\Or{\AtKey{oK18.3-5}}{\hyperlink{eK18.3-5}{\color{Ochre}}}{कक्ष्यामण्डलतुल्यम्\Dn{} कक्ष्यामण्डलेन तुल्यं कक्ष्यामण्डलतुल्यम्\Dn{} कक्ष्यामण्डलप्रमाणं ‘शशिराशयष्ठ चक्रम्’ इत्येतस्मिन् सूत्रे व्याख्यातम्\Dn{} स्वं स्वं प्रतिमण्डलं आत्मीयमात्मीयं प्रतिमण्डलं, भवति\Dn{} एषां ग्रहाणाम्\Dn{} प्रतिमण्डलस्य मध्यम्\Dn{} यत् मध्यं केन्द्रं तद् घनभूमध्यादतिक्रान्तम्\Dn{} घना चासौ भूश्च घनभूः, तस्या घनभुवो मध्यं घनभूमध्यं, तस्माद् घनभूमध्यात् , अतिक्रान्तं निर्गतमुपरिस्थितमित्यर्थः\Dn{}}
\Or{\AtKey{oK18.11-12}}{\hyperlink{eK18.11-12}{\color{Ochre}}}{तद्यथा— यावत् प्रमाणपरिकल्पितं षष्टिशतत्रयांशावच्छिन्नं कक्ष्यामण्डलं पूर्वापरमूर्ध्वं विन्यस्य, तादृगेवान्यन्मण्डलमुपर्यधः कक्ष्यामण्डलाद् वक्ष्यमाणेनान्तरेण पूर्वापरयोर्दिशोर्यत्र सम्पातः तत्र यद् बध्यते गोले तत्प्रतिमण्डलं नाम\Dn{} एवमेते कक्ष्याप्रतिमण्डले व्याख्याते\DDn\,१८\DDn{}}
\OrVerse{o-s62}{श्लोकः १९}{उच्चनीचवृत्तम्}
\Or{\AtKey{oK19.1}}{\hyperlink{eK19.1}{\color{Ochre}}}{कक्ष्याप्रतिमण्डलान्तरप्रतिपादनार्थमाह—}
\VerseAs{\AtKey{oK19.2}}{प्रतिमण्डलभूविवरं व्यासार्धं स्वोच्चनीचवृत्तस्य\Dn{}\\\relax वृत्तपरिधौ ग्रहास्ते मध्यमचाराद् भ्रमन्त्येवम्\DDn\,१९\DDn{}}
\Or{\AtKey{oK19.3-5}}{\hyperlink{eK19.3-5}{\color{Ochre}}}{प्रतिमण्डलस्य भूमण्डलस्य च विवरं प्रतिमण्डलभूविवरम्\Dn{} व्यासार्धं स्वोच्चनीचवृत्तस्य\Dn{} उच्चवृत्तं नीचवृत्तं च उच्चनीचवृत्तं, स्वस्योच्चनीचवृत्तं स्वोच्चनीचवृत्तं, तस्य स्वोच्चनीचवृत्तस्य व्यासार्धं प्रतिमण्डलभूविवरम्\Dn{}}
\Or{\AtKey{oK19.6}}{\hyperlink{eK19.6}{\color{Ochre}}}{तद्यथा— ‘झार्धानि मन्दवृत्तमि’त्यधिकृत्य ‘शशिनश्छ’ इति सप्त शशिनो झार्धानि उच्चनीचवृत्तं, सार्धैकत्रिंशद्भागप्रमाणमित्यर्थः\Dn{} यस्य यद् व्यासार्धं तत् त्रैराशिकगणितेन सिद्धम्\Dn{} यदि ‘चतुरधिकं शतमष्टगुणम्’ इत्येवमादेः परिधेः अयुततुल्यं व्यासार्धं लभ्यते तदा सार्धैकत्रिंशद्भागप्रमाणस्य परिधेः किमिति लब्धं भागाः पञ्च, लिप्ता चार्धाधिकेनैका\Dn{}}
\Or{\AtKey{oK19.9}}{\hyperlink{eK19.9}{\color{Ochre}}}{\LeafS{220}सूर्यस्यापि त्रीणि झार्धानि मन्दवृत्तं, सार्धत्रयोदशभागप्रमाणं, तस्य च त्रैराशिकेन स्ववृत्तविष्कम्भार्धं लब्धं भागद्वयम् , अर्धाधिकेन नव लिप्ताः\Dn{} अथवा— यदि षष्टिशतत्रय[भागमित]परिधेः [वसुत्रिकृतवह्निलिप्तामितं] व्यासार्धं लभ्यते तदा उच्चनीचपरिधेः किमिति लब्धं चन्द्रस्योच्चनीचव्यासार्धं लिप्तात्रिशती सार्धाधिकरूपा\Dn{} एवं सूर्यस्यापि शतमेकोनत्रिंशदुत्तरम् [ सार्धम्]\Dn{} तत्र भागप्रमाणेन लिप्ताप्रमाणेन वा कक्ष्याप्रतिमण्डलमध्यान्तरं परिकल्प्यम्\Dn{} एवं सूर्याचन्द्रमसोः\Dn{}}
\Or{\AtKey{oK19.14}}{\hyperlink{eK19.14}{\color{Ochre}}}{अन्यथाऽन्येषां समविषमवृत्तमन्दोच्चशीघ्रोच्चभेदेनानेकप्रतिमण्डलप्रसङ्गभयादुत्तरत्र वक्ष्यति~—‘भूताराग्रहविवरम्’ इति\Dn{} वृत्तपरिधिः कक्ष्यामण्डलं, तस्मिन् वृत्तपरिधौ मध्यमचारं ग्रहा भ्रमन्ति\Dn{} प्रतिमण्डलेषु स्फुटचारं भ्रमन्तीति अर्थादवसीयते\DDn\,१९\DDn{}}
\OrVerse{o-s63}{श्लोकः २०}{अनुलोमप्रतिलोमगती}
\Or{\AtKey{oK20.1}}{\hyperlink{eK20.1}{\color{Ochre}}}{ग्रहभुक्त्यानयनवक्रानुवक्रपरिज्ञानायाह~—}
\VerseAs{\AtKey{oK20.2}}{यः शीघ्रगतिः स्वोच्चात् प्रतिलोमगतिः स्ववृत्तकक्ष्यायाम्\Dn{}\\\relax अनुलोमगतिर्वृत्ते मन्दगतिर्यो ग्रहो भवति\DDn\,२०\DDn{}}
\Or{\AtKey{oK20.3-4}}{\hyperlink{eK20.3-4}{\color{Ochre}}}{शीघ्रा गतिर्यस्य तच्छीघ्रगतिः, शीघ्रगतिश्च तत्स्वोच्चं च शीघ्रगतिः स्वोच्चं, शीघ्रगतिःस्वोच्चाद्यः प्रतिलोमगतिः शीघ्रगतिः\Dn{} स्वोच्चशब्देन स्वशीघ्रोच्चभुक्तिः परिगृह्यते\Dn{}}
\Or{\AtKey{oK20.5-9}}{\hyperlink{eK20.5-9}{\color{Ochre}}}{सा यदि शीघ्रोच्चभुक्तिः स्वकेन्द्रान्तज्या[साधितस्फुटमध्य]मभुक्ते[र्न पतति] तदा सैव स्फुटमध्यमा भुक्तिः स्वकेन्द्रान्तज्यासाधिता स्वशीघ्रोच्चभुक्तेः प्रतिलोमे[न] पात्यते\Dn{} तदा शीघ्रगतिः स्वोच्चगतिरित्युच्यते\Dn{} प्रतिलोमशब्देन च विपरीतपातितशेषलिप्ताः परिगृह्यन्ते\Dn{} एवमयं विग्रहार्थो निष्पन्नो भवति\Dn{} प्रतिलोमा गतिर्यस्य सः प्रतिलोमगतिरिति\Dn{}}
\Or{\AtKey{oK20.10-12}}{\hyperlink{eK20.10-12}{\color{Ochre}}}{आदित एवैतद्भुक्त्यानयनं प्रति वक्ष्यते\Dn{} तद्यथा— मन्दोच्चकेन्द्रान्तज्यां क्रमेणोत्क्रमेण वा निष्पन्नां स्वमध्यमभुक्तिलिप्ताभिर्गुणयेत्\Dn{} \LeafS{221}पुनश्च तत्कालपरिधिना गुणितस्याष्टादशभिः सहस्रैर्भागलब्धं केन्द्रपदवशादर्धीकृत्य ग्रहमध्यमभुक्तिलिप्तासु प्रक्षिप्य विशोध्य वा स्वशीघ्रोच्चभुक्तिलिप्ताभिः शोधयेत्\Dn{}}
\Or{\AtKey{oK20.13-16}}{\hyperlink{eK20.13-16}{\color{Ochre}}}{शेषं स्वशीघ्रोच्चकेन्द्रान्तज्याक्रमोत्क्रमज्यागुणं तत्कालशीघ्रोच्चपरिधिना गुणयेत्\Dn{} भागोऽष्टादशभिः सहस्रैः\Dn{} लब्धं व्यासार्धहतं स्वकर्णेन विभजेत्\Dn{} लब्धस्यार्धं केन्द्रपदवशात् ग्रहमध्यमभुक्तिलिप्तासु क्षिपेद् , विशोधयेद्वा\Dn{}}
\Or{\AtKey{oK20.17-19}}{\hyperlink{eK20.17-19}{\color{Ochre}}}{ततस्तं क्षिप्तविशोधितशेषं गृहीत्वा तृतीयकर्म— मन्दोच्चकेन्द्रान्तज्याक्रमोत्क्रमज्यां तत्कालपरिधिगुणमष्टादशभिः सहस्रैर्विभजेत्\Dn{} लब्धं समस्तमेव ग्रहमध्यमभुक्तिलिप्तासु मन्दकेन्द्रपदवशात् क्षिपेद्, विशोधयेद् वा\Dn{} क्षिप्तं विशोधितशिष्टं वा स्फुटमध्यमभुक्तिलिप्ता अविनष्टास्ताः स्वशीघ्रोच्चभुक्तिलिप्ताभ्यो विशोधयेत्\Dn{}}
\Or{\AtKey{oK20.20-24}}{\hyperlink{eK20.20-24}{\color{Ochre}}}{शेषं [गृहीत्वा] चतुर्थकर्म—शीघ्रोच्चकेन्द्रान्त[ज्याक्रमोत्क्रम]ज्यां तत्कालपरिधिगुणमष्टादशभिः सहस्रैः विभजेत्\Dn{} लब्धं व्यासार्धगुणं कर्णेन विभजेत्\Dn{} तत्र यदवाप्तं तद्यदि क्षेप्यं स्फुटमध्यमभुक्तिलिप्तासु क्षिपेत्, निष्पन्ना ग्रहस्य स्फुटभुक्तिः\Dn{} अथ विशोध्यं सद् यदि स्फुटमध्यमभुक्तितो न पतति तदा प्रतिलोमगतिर्ग्रहः स्फुटमध्यमभुक्तिलिप्ता एव विपरीतं शोध्याः\Dn{} शेषं वक्रभोगः\Dn{} अस्मिन्नर्थे इयं कारिका—}
\VerseQs{\AtKey{oK20.26}}{यः शीघ्रगतिः स्वोच्चात् प्रतिलोमगतिः स्ववृत्तकक्ष्यायाम्\Dn{}}
\Or{\AtKey{oK20.27}}{\hyperlink{eK20.27}{\color{Ochre}}}{प्रतिलोमगतिर्वक्रगतिरित्यर्थः\Dn{}}
\Or{\AtKey{oK20.28-31}}{\hyperlink{eK20.28-31}{\color{Ochre}}}{अनुलोमगतिर्वृत्ते\Dn{} असौ अनुलोमगतिर्भवति\Dn{} यदा शीघ्रोच्चात् शीघ्रोच्चकेन्द्रान्तज्यानिष्पन्ना लिप्ताः स्फुटमध्यमभुक्तिलिप्ताभ्यो विशुद्धाः, तदासौ ग्रहोऽनुवक्री\Dn{} तत्र च विशेषलिप्ता अनुलोमशब्दवाच्याः\Dn{} ततोऽर्थादयं विग्रहोऽवसितः— अनुलोमा गतिर्यस्य स अनुलोमगतिरिति\Dn{} स चाल्पं गच्छतीति मन्दगतिरभिधीयते\DDn\,२०\DDn{}}
\OrVerse{o-s64}{श्लोकः २१}{वृत्तानां गतिः}
\Or{\AtKey{oK21.1}}{\hyperlink{eK21.1}{\color{Ochre}}}{ग्रहाणां स्फुटीकरणप्रकारान्तरमाह—}
\VerseAs{\AtKey{oK21.2}}{अनुलोमगानि मन्दाच्छीघ्रात् प्रतिलोमगानि वृत्तानि\Dn{}\\\relax कक्ष्यामण्डललग्नस्ववृत्तमध्ये ग्रहो मध्यः\DDn\,२१\DDn{}}
\Or{\AtKey{oK21.3-6}}{\hyperlink{eK21.3-6}{\color{Ochre}}}{\LeafS{222}अनुलोमं गच्छतीत्यनुलोमगतिः\Dn{} तदुक्तम्— मन्दात्, उक्तमन्दोच्चावधेर्मध्यमादिति\Dn{} तदत्रापि शीघ्रोच्चावधेः मध्यमादित्येतदेकप्रक्रमेण भवितव्यम्\Dn{} नेत्याह— शीघ्रा[त् प्रतिलोमग]तिः प्रतिलोमावधेः\Dn{}}
\Or{\AtKey{oK21.7-10}}{\hyperlink{eK21.7-10}{\color{Ochre}}}{शीघ्रोच्चस्य प्रतिलोमगतीनि विपरीतगतीनि यानि वृत्तानि परिधयः\Dn{} अत्र वृत्तस्यैकदेशे वृत्तशब्दोप[चारात् परिधयश्च] इति, यथा मन्दशीघ्रकेन्द्रयोः तज्ज्याकाष्ठे धनूंषि\Dn{} अतस्तानि धनूंषि मन्दकेन्द्राज्जातानि क्रमेणोप[चीयन्ते, शीघ्रकेन्द्रात्] जातानि उत्क्रमेणोपचीयन्ते\Dn{} अतः ‘अनुलोमगानि मन्दाच्छीघ्रात् प्रतिलोमगानि वृत्तानि’\Dn{}}
\Or{\AtKey{oK21.11-12}}{\hyperlink{eK21.11-12}{\color{Ochre}}}{कथं पुनर्वृत्तानि मन्दशीघ्रकेन्द्रयोः तज्ज्याधनूंषि क्रमोत्क्रम[गतीनि ? गते]रवस्थावाचकत्वात्\Dn{} यथा—}
\VerseQs{\AtKey{oK21.13}}{गतिरस्तीति भूतानां सुकुमारायते मनः\Dn{}\\\relax [अनस्त्वनिशमेवोढं धुरं] वहति गौरिव\DDn{}}
\LabS{\AtKey{oK21.14}}{तथा—}
\VerseQs{\AtKey{oK21.15}}{दानं भोगो नाशस्तिस्रो गतयो भवन्ति वित्तस्य\Dn{}\\\relax यो न ददाति न भुङ्क्ते तस्य तृतीया गतिर्भवति\DDn{}}
\Or{\AtKey{oK21.16}}{\hyperlink{eK21.16}{\color{Ochre}}}{तस्माद् यान्येव ज्याधनूंषि तान्येव प्रतिलोमानुलोमगतीनि\Dn{}}
\Or{\AtKey{oK21.17-20}}{\hyperlink{eK21.17-20}{\color{Ochre}}}{अथात्रेदं प्रष्टव्यम्— मन्दोच्चज्याधनूंषि मन्दोच्चादुपचीयन्ते, शीघ्रोच्चज्याधनूंषि शीघ्रोच्चादपचीयन्ते\Dn{} कुत एतत् ? सम्प्रदायाविच्छेदात्\Dn{} अथ “व्याख्यानतो विशेषप्रतिपत्तिः, न हि सन्देहादलक्षणम्” इति\Dn{} अथवा मन्दोच्चशीघ्रोच्चश्रवणान्मन्दोच्चशीघ्रोच्चयोरेव प्रतिपत्तिः, अन्यस्याश्रुतत्वाच्च\Dn{}}
\Or{\AtKey{oK21.21-23}}{\hyperlink{eK21.21-23}{\color{Ochre}}}{\LeafS{223}अयमार्यासूत्रार्थो यथा घटते तथा कर्मणा प्रतिपादयिष्यामः\Dn{} इष्टाद् ग्रहात्तन्मन्दोच्चं विशोधयेत्\Dn{} शेषं राश्यादिकं मन्दोच्चात्प्रवृत्तं तत् कक्ष्यामण्डलोत्पन्नमिति प्रतिमण्डले क्रियते, यस्मात् प्रतिमण्डले स्फुटग्रहो भ्रमति\Dn{}}
\Or{\AtKey{oK21.24-28}}{\hyperlink{eK21.24-28}{\color{Ochre}}}{तेन तस्मान्मन्दोच्चादारभ्य यत्काष्ठं तन्महति मण्डलेऽल्पं भवति\Dn{} ‘महति महान्तश्च राशयो ज्ञेयाः\Dn{} अंशाः कलास्तथैवम्’ इति\Dn{} अल्पे प्रतिमण्डले तदेव काष्ठं बहुतरं भवति, मानाल्पत्वात्\Dn{} व्रीह्यादयो महता मानविशेषेण प्रमीयमानाः प्रस्थादिसङ्ख्यया अल्पा भवन्ति, [त] एवाल्पेन मानविशेषेण मीयमानाः प्रस्थादिसङ्ख्यया बहवो भवन्ति एवमत्रापि\Dn{}}
\Or{\AtKey{oK21.29}}{\hyperlink{eK21.29}{\color{Ochre}}}{कथं पुनस्तत् काष्ठं कक्ष्यामण्डलोत्पन्नं प्रतिमण्डले प्रमीयते ? उच्यते— तत्काष्ठस्य पदानि व्यतीतानि प्रत्याकलय्य वर्तमानपदस्य भुजाकोटिज्यया कर्मेदं क्रियते—‘प्रतिमण्डलस्य मध्यं घनभूमध्यादतिक्रान्तम्’ इति प्रतिमण्डलभूविवरं कोट्यां प्रथमचतुर्थयोः पदयोः प्रक्षिप्यते, द्वितीयतृतीययोरपनीयते\Dn{}}
\Or{\AtKey{oK21.30-33}}{\hyperlink{eK21.30-33}{\color{Ochre}}}{एतत्प्रतिपादनार्थं समायामवनौ वृत्तकेन्द्रं निधाय यावत्तावत्प्रमाणपरिकल्पितव्यासार्धप्रमाणेन कर्कटकेन वृत्तमालिखेत्\Dn{} तस्य वृत्तस्य पूर्वापर[दक्षिणोत्तर]लेखे कृत्वा [ तद्वृत्तकेन्द्रादन्त्य ]फल[ ज्या ]प्रमाणं [ सूत्रं मन्दोच्चाभिमुखं ] दक्षिणेन निधाय तत्र कक्ष्यामण्डलव्यासार्धतुल्यकर्कटकेन वृत्तमालिखेत्\Dn{} तत्प्रतिमण्डलमित्युच्यते\Dn{} [ तत् प्रथमचतुर्थपदयोः ] कक्ष्यामण्डलादुपरि अवतिष्ठते, द्वितीयतृतीययोरधः\Dn{}}
\Or{\AtKey{oK21.34-36}}{\hyperlink{eK21.34-36}{\color{Ochre}}}{तत्र या कोटिज्या सा कक्ष्यामण्डलोत्पन्ना कक्ष्यामण्डलभूम्यन्तरालप्रमाणा\Dn{} तेन प्रतिमण्डलभूविवरान्तरालमात्रेण प्रतिमण्डलं प्रथमचतुर्थयोः पदयोः कोटिर्न प्राप्नोति इति प्रक्षिप्यते, द्वितीयतृतीयपदयोस्तावतातीतात् प्रतिमण्डलात् कोटिरित्यपनीयते\Dn{} एवं प्रतिमण्डलोत्पन्ना कोटिर्भवति\Dn{}}
\Or{\AtKey{oK21.37-39}}{\hyperlink{eK21.37-39}{\color{Ochre}}}{अथ यदि कोटि[ज्यातः] प्रतिमण्डलभूविवरं न शुध्यति, तदा प्रतिमण्डलभूविवरात् कोटिज्या शोध्यते\Dn{} तावती प्रतिमण्डलकोटिर्भवति\Dn{} तत्रैवं निष्पन्नायाः कोटेः भुजज्यायाश्च वर्गसमासमूलं कर्णः\Dn{}}
\Or{\AtKey{oK21.40-44}}{\hyperlink{eK21.40-44}{\color{Ochre}}}{तत्सूक्ष्मार्थिभिरविशिष्यते, प्रतिमण्डलकर्णस्य वृद्धिह्रासवशाद् दृष्टिर्भिद्यत इति\Dn{} तद् यदि व्यासार्धतुल्येन प्रतिमण्डलकर्णेन यथोक्तं प्रतिमण्डलभूविवरं लभ्यते तदा तेन प्रतिमण्डलकर्णेन किमिति\Dn{} \LeafS{224}लब्धं पूर्वकोटिज्यायां प्रक्षिप्यते अपनीयते वा\Dn{} ततस्तद्भुजज्यावर्ग[समास]मूलं कर्णः\Dn{} तेन पुनः प्रतिमण्डलभूविवरानयनमिति यावदविशेषः\Dn{}}
\Or{\AtKey{oK21.45-46}}{\hyperlink{eK21.45-46}{\color{Ochre}}}{ततोऽविशिष्टकर्णेन व्यस्तत्रैराशिकं क्रियते— यदि व्यासार्धविष्कम्भस्य कक्ष्यामण्डलस्य इयं भुजज्या लभ्यते, तदा तेन कर्णेन प्रतिमण्डलजेन केति\Dn{} व्यस्तत्रैराशिकत्वाद् व्यासार्धं गुणकारः, कर्णो भागहारः, लब्धं प्रतिमण्डलभुजज्या\Dn{}}
\Or{\AtKey{oK21.47-51}}{\hyperlink{eK21.47-51}{\color{Ochre}}}{तत्काष्ठं मन्दोच्चे प्रक्षिप्य स्फुटो ग्रहो भवति, यस्य मन्दोच्चकेन्द्रं प्रथमपदे\Dn{} द्वितीयपदे षड्भ्यो राशिभ्यो विशोध्य भुजा गृहीतेति षड्भ्योऽपनीयते, शेषं मन्दोच्चे प्रक्षिप्यते\Dn{} तृतीयपदे चक्रार्धाधिकभुजेति तच्चापं चक्रार्धसहितं मन्दोच्चे प्रक्षिप्यते\Dn{} चतुर्थपदे द्वादशेभ्यो विशुद्धशेषं भुजेति चक्रात् तत् काष्ठं विशोध्य शेषं मन्दोच्चे प्रक्षिप्यते\Dn{} एवं स्फुटग्रहो भवति, यस्य शीघ्रोच्चं न विद्यते\Dn{}}
\Or{\AtKey{oK21.52-55}}{\hyperlink{eK21.52-55}{\color{Ochre}}}{येषां पुनः शीघ्रोच्चं विद्यते तेषां कर्मविशेष उच्यते\Dn{} तद्यथा— परिधिचालनाप्रयोगेण स्फुटीकृतपरिधिना व्यासार्धं संगुणय्याशीत्या भागलब्धं प्रतिमण्डलभूविवरं मन्दशीघ्रोच्चयोः\Dn{} तेनानन्तराभिहितमन्दोच्चकर्मणा मन्दोच्च[फलं] साधयेत्\Dn{} [तत्]सकलसंस्कृतो ग्रहो भवति\Dn{}}
\Or{\AtKey{oK21.56-58}}{\hyperlink{eK21.56-58}{\color{Ochre}}}{तदेवं निष्पन्नस्य, मध्यमस्य ग्रहस्य [च] यदन्तरार्धं तन्मध्यमान्मन्दोच्चसिद्धेऽधिके मध्यमग्रहे धनम्, ऊने ऋणम्\Dn{} एवं मन्दोच्चसं[स्करणम् ]\Dn{} एतदेव कर्म ‘शनिगुरुकुजेषु मन्देऽर्धमृणधनं भवति पूर्वम्’ इत्यनेन ग्रन्थेनाभिधीयते\Dn{}}
\Or{\AtKey{oK21.59-60}}{\hyperlink{eK21.59-60}{\color{Ochre}}}{कथम् ? शनिगुरुकुजेषु, मन्दारगुरुषु मध्यमेषु मध्यमकर्मणा सिद्धेषु मन्दारगुरुष्वित्यर्थः\Dn{} ‘अर्धमृणधनं भवति पूर्वम्’ इति कस्यार्धमृणं धनं वा भवतीत्यत्र सम्प्रदायाविच्छेदात् मन्दसिद्धमध्यमान्तरं परिगृह्यते\Dn{} किं तस्यार्धं मध्ये ग्रहे धनमृणं वा पूर्वसिद्धे मन्दोच्चकर्मणि भवति ? इदं च कर्म मन्दोच्चशीघ्रोच्चयोः सामान्येन प्रसिद्धम्\Dn{} कुतः ? विशेषानुवादना[भावा]त्\Dn{}}
\Or{\AtKey{oK21.63-65}}{\hyperlink{eK21.63-65}{\color{Ochre}}}{तद्यथा~— एवमर्धेन फलेन संस्कृतं मध्यमं ग्रहं शीघ्रोच्चाद् ग्रहाद् विशोधयेत्\Dn{} तत्र केन्द्रपदविभागेन भुजाकोटिज्ये गृहीत्वा स्फुटीकृतस्वशीघ्रोच्चपरिधिना व्यासार्धं संगुणय्य अशीत्या भागलब्धप्रतिमण्डलभूविवरेण पूर्वकर्मणैव संस्कृतात् कर्णमानयेत्\Dn{} \LeafS{225}अत्राविशेषाभावादविशेषकर्म न प्रवर्तते\Dn{}}
\Or{\AtKey{oK21.66-69}}{\hyperlink{eK21.66-69}{\color{Ochre}}}{ततो भुजज्यया व्यासार्धं संगुणय्य कर्णेन भागलब्धस्य काष्ठं शीघ्रोच्चकेन्द्रे प्रथमपदे शीघ्रोच्चादपनीयते, द्वितीये पदे षड्भ्यो विशोध्य शेषं शीघ्रोच्चादपनीयते\Dn{} तृतीये पदे चक्रार्धयुक्तं, चतुर्थे पदे द्वादशभ्यो विशुद्धशेषं, ‘शीघ्रात् प्रतिलोमगानि वृत्तानि’ इति वचनात्\Dn{} एवं शीघ्रोच्चसकलफलसंस्कृतो ग्रहो भवति\Dn{} तस्य मन्दोच्चसिद्धस्य च पूर्ववदेवान्तरार्धं मन्दोच्चसिद्धे पूर्वकल्पनयैव धनमृणं वा कुर्यात्\Dn{}}
\Or{\AtKey{oK21.70-73}}{\hyperlink{eK21.70-73}{\color{Ochre}}}{तन्मन्दशीघ्र[सिद्ध]मविनष्टं विधाय तस्मान्मन्दोच्चं विशोध्य पूर्ववदेव मन्दोच्चं साधयेत्\Dn{} तस्य मन्दोच्चसिद्धस्य द्विसंस्कृतस्याविनष्टस्थापितस्य च यो विशेषः तं सकलमेव द्विसंस्कृतहीनमध्यमात् विशोधयेत् , अधिकमध्यमे प्रक्षिपेत्\Dn{} तमेवंकृतं शीघ्रोच्चाद् विशोध्य शीघ्रोच्चप्रसिद्धकर्मणा संसिद्धः स्फुटो ग्रहो भविष्यतीति\Dn{} एतदेव कर्म संक्षेपेणास्माभिः कर्मनिबन्धे उक्तम्—}
\VerseQs{\AtKey{oK21.75}}{प्रतिमण्डलकर्मापि योज्यमत्र विपश्चिता\Dn{}\\\relax मन्दोच्चे पूर्ववत् कुर्याच्छीघ्रोच्चात्तद्विशोध्यते\DDn{}}
\VerseQs{\AtKey{oK21.76}}{तदेव केवलं शोध्यं [चक्रार्धाच्छोध्य तच्चलात्]\Dn{}\\\relax चक्रार्धसंयुतं चापं चक्राच्छुद्धं च शेषयोः\DDn{}}
\VerseQs{\AtKey{oK21.77}}{स्फुटवृत्तगुणां त्रिज्यां भक्त्वाऽशीत्या स्वकोटितः\Dn{}\\\relax त्यक्त्वा पदेषु युक्त्वा वा कर्णः प्राग्वत् प्रसाध्यते\Dn{}\\\relax मन्दोच्चसिद्धतन्मध्यविश्लेषार्धसमन्वितः\Dn{}\\\relax मन्दसिद्धेऽधिके हीने रहितो मध्यमो ग्रहः\DDn{}}
\VerseQs{\AtKey{oK21.78}}{\LeafS{226}स शीघ्रोच्चात् पुनः साध्यः सिद्धयोरन्तरालजम्\Dn{}\\\relax अर्धीकृत्य सकृत्सिद्धे पूर्ववत् परिकल्पयेत्\DDn{}}
\VerseQs{\AtKey{oK21.79}}{एवंकृतस्य भूयोऽपि मन्दसिद्धिं समाचरेत्\Dn{}\\\relax मन्दसिद्धस्य तस्यायं विशेषो योऽभिधास्यते\DDn{}}
\VerseQs{\AtKey{oK21.80}}{द्विसिद्धमन्दसिद्धस्य द्विसिद्धस्य यदन्तरम्\Dn{}\\\relax प्राग्वत्तन्मध्यमे कृत्वा शीघ्रसिद्धः स्फुटो ग्रहः\DDn{}}
\Or{\AtKey{oK21.81-82}}{\hyperlink{eK21.81-82}{\color{Ochre}}}{अत्र शनिगुरुकुजग्रहणं शीघ्रोच्चवद्ग्रहप्रतिपादनार्थम्\Dn{} तेन बुधशुक्रयोरपीदं कर्म क्रियते\Dn{}}
\Or{\AtKey{oK21.83-87}}{\hyperlink{eK21.83-87}{\color{Ochre}}}{कक्ष्यामण्डललग्नस्ववृत्तमध्ये\Dn{} कक्ष्यामण्डले लग्नं कक्ष्यामण्डललग्नम्\Dn{} किं तत् ? स्ववृत्तमध्यं, स्ववृत्तमण्डलमध्यम्\Dn{} कक्ष्यामण्डललग्नं च तत् स्ववृत्तमध्यं च कक्ष्यामण्डललग्नस्ववृत्तमध्यम्\Dn{} तस्मिन् कक्ष्यामण्डललग्नस्ववृत्तमध्ये\Dn{}}
\Or{\AtKey{oK21.88-90}}{\hyperlink{eK21.88-90}{\color{Ochre}}}{ग्रहो मध्यः\Dn{} योऽसौ मध्यो ग्रहः स कक्ष्यामण्डललग्नस्ववृत्तमध्ये भवति\Dn{} एतदुक्तं भवति— कक्ष्याप्रतिमण्डलयोर्यत्र सम्पातस्तत्र योऽसौ मध्यमग्रहः, स एव स्फुट इति\Dn{}}
\Or{\AtKey{oK21.91-93}}{\hyperlink{eK21.91-93}{\color{Ochre}}}{अथ अन्येऽन्यथा व्याख्यानं कुर्वन्ति\Dn{} अनुलोमं गच्छन्तीत्यनुलोमगानि\Dn{} कानि ? वृत्तानि, परिधय इत्यर्थः\Dn{} मन्दात्\Dn{} मन्दोच्चात्प्रभृति यानि मन्दोच्चवृत्तानि मन्दोच्चादारभ्य अनुलोमं गच्छन्ति, यस्मान्मन्दोच्चकेन्द्रमहरहरुपचीयते\Dn{} शीघ्रात् प्रतिलोमगानि\Dn{} शीघ्रात् शीघ्रोच्चादारभ्य यानि शीघ्रोच्चवृत्तानि तानि प्रतिलोमं गच्छन्ति, यस्माच्छीघ्रोच्चकेन्द्रमहरहरपचीयते\Dn{}}
\Or{\AtKey{oK21.98}}{\hyperlink{eK21.98}{\color{Ochre}}}{अत्रेदं प्रष्टव्यम्— कथं वा मन्दोच्चकेन्द्रमहरहरुपचीयते, कथं वा शीघ्रोच्चकेन्द्रमहरहरपचीयते इति ? उच्यते— ग्रहात् पतिते मन्दोच्चे [मन्दकेन्द्र]भुक्तयः उपचीयन्ते, ग्रहात् पतिते शीघ्रोच्चे शीघ्रकेन्द्रभुक्तयः अपचीयन्ते\Dn{}}
\Or{\AtKey{oK21.99-102}}{\hyperlink{eK21.99-102}{\color{Ochre}}}{यद्येवं ग्रहाच्छीघ्रोच्चं न पतति महत्त्वात्तर्हि मण्डलं प्रक्षिप्य पात्यत इति\Dn{} तत्र भगणा भगणेभ्यो विशोध्याः, राशयो राशिभ्यः, भागा भागेभ्यो, लिप्ता लिप्ताभ्य इत्येष क्रमः\Dn{} \LeafS{227}तत्र ग्रहभगणेभ्यः शीघ्रोच्चभगणा एव तावन्न शुद्ध्यन्ति\Dn{} कुतोऽसौ भगणो यं प्रक्षिप्य शीघ्रोच्चं विशोध्यते ? तस्माद् गणितयुक्त्या यान्यपि शीघ्रवृत्तानि तान्यप्यनुलोमगान्येव\Dn{}}
\Or{\AtKey{oK21.103-106}}{\hyperlink{eK21.103-106}{\color{Ochre}}}{आचार्येण तु करणलाघवार्थं ‘प्रतिलोमगानि वृत्तानी’त्युक्तम्\Dn{} किं पुनरत्र करणलाघवम् ? कामचारः\Dn{} यदि ग्रहः शीघ्रोच्चात् पतति तदा ग्रहः शीघ्रोच्चाद् विशोध्यते\Dn{} यदा च शीघ्रोच्चं ग्रहात् पतति तदा ग्रहात् शीघ्रोच्चं विशोध्यत इति\Dn{}}
\Or{\AtKey{oK21.107-109}}{\hyperlink{eK21.107-109}{\color{Ochre}}}{सत्यमेवैतत् , किन्तु ज्यापरिधिकल्पना व्यभिचरति\Dn{} यदा ग्रहाच्छीघ्रोच्चं विशोधितं भवति तदाऽन्यथा ज्या अन्यथा परिधिः, तदानीमेव शीघ्रोच्चाद् विशुद्धे ग्रहे अन्यथा ज्या अन्यथा एव परिधिः\Dn{} अथ मन्यते शीघ्रोच्चविशुद्धे ग्रहे यत् प्रथमपदं तच्चतुर्थपदं, यद् द्वितीयपदं तत् तृतीयपदं, यत् तृतीयपदं तद् द्वितीयपदं, यच्चतुर्थपदं तत् प्रथमपदमिति\Dn{} एवं तर्हि यज्ज्यायसी कल्पना, तस्मान्मन्दोच्चं ग्रहाद्विशोध्यम्\Dn{} ग्रहश्च शीघ्रोच्चात्\Dn{} मन्दशीघ्रवृत्तानि क्रमोत्क्रमेणैव गच्छन्ति\Dn{}}
\Or{\AtKey{oK21.113-117}}{\hyperlink{eK21.113-117}{\color{Ochre}}}{कक्ष्यामण्डललग्नः\Dn{} कक्ष्याया मण्डलं कक्ष्यामण्डलम्\Dn{} अथवा कक्ष्या च सा मण्डलं च तत् कक्ष्यामण्डलम्\Dn{} तेन कक्ष्यामण्डलेन लग्नः कक्ष्यामण्डललग्नः\Dn{} कः ? ग्रहो मध्यः\Dn{} स्ववृत्तमध्ये\Dn{} स्वस्य वृत्तं स्ववृत्तम्\Dn{} तच्च सामान्येन मन्दवृत्तं शीघ्रवृत्तं च परिगृह्यते\Dn{} तस्य स्वमन्दवृत्तस्य [स्वशीघ्र]वृत्तस्य च मध्यं स्ववृत्तमध्यम्\Dn{} तत्र ग्रहस्य मध्यः, स च कक्ष्यामण्डलासक्तः\Dn{}}
\Or{\AtKey{oK21.123-126}}{\hyperlink{eK21.123-126}{\color{Ochre}}}{स्ववृत्तस्य कक्ष्यामण्डले यथा मध्यं भवति तथा बध्नीयात्\Dn{} तस्मिन् स्ववृत्ते यथा कक्ष्यामण्डले ज्या अवतिष्ठते तथैवावतिष्ठमाना द्रष्टव्या\Dn{} कथम् ? यथा कक्ष्यामण्डलस्य षण्णवत्यंशका काष्ठज्या\Dn{} एवमत्रापि षण्णवत्यंशका काष्ठज्या परिकल्पनीया\Dn{} तद्यथा— उच्चादारभ्य भुजज्याकोटिज्याभ्यां त्रैराशिकम् – यदि षष्टिशतत्रयपरिधाविमे भुजज्याकोटिज्ये, [तदा] उच्चनीचपरिधौ के इति\Dn{} अथवा~— व्यासार्धेन इमे भुजज्याकोटिज्ये, ततोऽन्त्यफलतुल्येन उच्चनीचवृत्तव्यासार्धेन के इति\Dn{} लब्धे उच्चनीचवृत्तस्य भुजज्याकोटिज्ये\Dn{}}
\Or{\AtKey{oK21.130-133}}{\hyperlink{eK21.130-133}{\color{Ochre}}}{तत्र प्रथमचतुर्थयोः पदयोर्व्यासार्धादुपरि कोटिसाधनं स्थितमिति व्यासार्धे प्रक्षिप्यते\Dn{} द्वितीयतृतीययोः पदयोः व्यासार्धोनं प्रवृत्तमिति व्यासार्धादपनीयते\Dn{} एवं कोटिका निष्पन्ना भवति, भुजाकोटिवर्गसमासमूलं कर्णः\Dn{} एवं मन्दशीघ्रयोः कर्णोत्पत्तिः\DDn\,२१\DDn{}}
\OrVerse{o-s65}{श्लोकः २२}{ऋणधनविधिः}
\Or{\AtKey{oK22.1}}{\hyperlink{eK22.1}{\color{Ochre}}}{\LeafS{228}ग्रहाणामृणधनप्रतिपादनायाह—}
\VerseAs{\AtKey{oK22.2}}{क्षयधनधनक्षयाः स्युर्मन्दोच्चाद् व्यत्ययेन शीघ्रोच्चात्\Dn{}\\\relax शनिगुरुकुजेषु मन्दादर्धमृणं धनं भवति पूर्वे\DDn\,२२\DDn{}}
\Or{\AtKey{oK22.3-7}}{\hyperlink{eK22.3-7}{\color{Ochre}}}{क्षयधनधनक्षयाः\Dn{} क्षयश्च धनश्च धनश्च क्षयश्च क्षयधनधनक्षयाः\Dn{} एते क्षयधनधनक्षयाः यथासङ्ख्येन पदेषु प्रत्येतव्याः\Dn{} तद्यथा— प्रथमे पदे क्षयः, द्वितीये पदे धनं, तृतीये पदे धनमेव, चतुर्थे पदे क्षय इति\Dn{} अयं क्षयादिक्रमः\Dn{}}
\Or{\AtKey{oK22.8-10}}{\hyperlink{eK22.8-10}{\color{Ochre}}}{पदक्रमश्च कस्मात् परिगृह्यत इत्याह— मन्दोच्चात् प्रवृत्ताद् ग्रहात्\Dn{} कुतः ? उच्यते— ‘मन्दोच्चात्’ इयं पञ्चमी मर्यादाभिधायिनी\Dn{} ततो मन्दोच्चादित्यनेन मन्दोच्चात्प्रवृत्तो ग्रहः परिगृह्यते\Dn{}}
\Or{\AtKey{oK22.11-13}}{\hyperlink{eK22.11-13}{\color{Ochre}}}{स कथं मन्दोच्चात् प्रवृत्तो ग्रहो ज्ञेयः ? उच्यते— नात्र किञ्चिदपि ज्ञेयम्\Dn{} यावद्भिर्मन्दोच्चादधिको ग्रहः तावताऽसौ मन्दोच्चात्प्रवृत्तो ग्रहो ज्ञेयः\Dn{} तेन तत्परिज्ञानार्थं मन्दोच्चं ग्रहात्पात्यते, तत्र शेषेण राश्यादिना मन्दोच्चात् प्रवृत्तोऽसौ ग्रहो भवति\Dn{} तस्मात् प्रथमपदे या क्रमज्या तस्याः फलं त्रैराशिकेनानीयते\Dn{} यदि षष्टिशतत्रयपरिधेरियं ज्या, तदेष्टग्रहपरिधेः केति फलं लभ्यते\Dn{} एतदेव त्रैराशिकम्\Dn{}}
\Or{\AtKey{oK22.17-20}}{\hyperlink{eK22.17-20}{\color{Ochre}}}{झार्धापवर्तमानषष्टिशतत्रयपरिधेरशीतिः , स्वपरिधिभागानां यथोक्ताक्षरसङ्ख्या\Dn{} तेन परिधिना गुणितज्याया अशीतिर्भागहारः\Dn{} स्वपरिध्यक्षरसङ्ख्या गुणकारः\Dn{} लब्धं फलमृणमेव\Dn{} द्वितीयपदे उत्क्रमेण ज्या व्यवस्थिता इति, उत्क्रमज्याफलं धनम्\Dn{} पुनस्तृतीयपदे क्रमेण ज्या व्यवस्थिता इति क्रमज्याफलं धनम्\Dn{} चतुर्थे पदे उत्क्रमेण ज्या व्यवस्थिता इति उत्क्रमज्याफलं क्षयः\Dn{}}
\Or{\AtKey{oK22.24-26}}{\hyperlink{eK22.24-26}{\color{Ochre}}}{तत्र प्रथमपद एव मन्दकेन्द्रं, तदुत्पन्नमेव फलं ग्रहमध्ये क्षयः\Dn{} यदा द्वितीयपदे केन्द्रं तदा प्रथमपदव्यासार्धज्योत्पन्नमशेषफलं क्षयः, द्वितीयपदोत्क्रमज्याफलं धनम्\Dn{} प्रथमद्वितीयपदाभ्यां तृतीयचतुर्थपदे व्याख्याते\Dn{}}
\Or{\AtKey{oK22.27-29}}{\hyperlink{eK22.27-29}{\color{Ochre}}}{अथवा करणलाघवार्थमेवं क्रियते— प्रथमपदे यदुत्पन्नं क्रमेण ज्याफलं क्षयः\Dn{} द्वितीयपदे यदुत्पन्नं पुनर्यद्गतं राश्यादिकमतीतं प्रथमपदसंज्ञितराशित्रयात् क्षयात्मकाद् धनात्मकं तद् द्वितीयपदस्य यद्गतं तद् विशोध्य शेषं तत्र क्षय एवावतिष्ठते, तेन तदुत्पन्नं फलं मध्यमग्रहे क्षयः\Dn{} एवं द्वितीयपदान्ते क्षयधनयोस्तुल्यत्वात् न किञ्चिदवतिष्ठते\Dn{}}
\Or{\AtKey{oK22.30-34}}{\hyperlink{eK22.30-34}{\color{Ochre}}}{तस्मात् सामर्थ्यतोऽयमर्थः संजातः— प्रथमपदे गतज्याफलं क्षयः, द्वितीयपदेऽप्यागतज्याफलं क्षयः\Dn{} एतेन मन्दकेन्द्रफलं मेषादिके क्षयः\Dn{} तदेतत्प्रथमपदे गतं भुजासंज्ञितं द्वितीयपदेऽनागतम्\Dn{} \LeafS{229}कोटिसंज्ञितं [प्रथमपदेऽनागतं] द्वितीयपदे गतम्\Dn{} तृतीयचतुर्थयोश्च\Dn{}}
\Or{\AtKey{oK22.35-38}}{\hyperlink{eK22.35-38}{\color{Ochre}}}{तृतीयपदे क्रमज्याफलं धनम्\Dn{} चतुर्थपदे तृतीयपदराशित्रयाद् धनाद् धनसंज्ञितात् चतुर्थपदराश्यादिगतक्षयसंज्ञितं विशोध्यते, शेषं धनमेवावतिष्ठते\Dn{} एवं चतुर्थपदान्ते धनक्षययोस्तुल्यत्वान्न किञ्चिदवशिष्यते\Dn{} तस्मादत्रापि स एवार्थः तुलादिकेन्द्रे भुजाफलं धनमिति\Dn{}}
\Or{\AtKey{oK22.39-46}}{\hyperlink{eK22.39-46}{\color{Ochre}}}{सुष्ठु खल्वेतदवगम्यते\Dn{} यदि पदेषु सर्वेषु तुल्याः परिधयः तदैवं स्यात्\Dn{} न च तुल्याः परिधयः पठ्यन्ते\Dn{} अतुल्येषु च परिधिषु प्रतिमण्डलस्य चाप्यवस्था विरुध्यते\Dn{} कुतः ? प्रथमपदे शुक्रस्य चतुष्कः परिधिः\Dn{} तत्र द्वितीयपदप्राप्तावेव द्विकः परिधिः\Dn{} तत्रार्धफलं परिहीयते\Dn{} ग्रहस्तु गच्छन् क्रमेण गच्छति, न हरिणप्लुतेन\Dn{} नैष दोषः\Dn{} तुल्याः परिधयः\Dn{}}
\Or{\AtKey{oK22.49}}{\hyperlink{eK22.49}{\color{Ochre}}}{ननु चोक्तम्— न च तुल्याः परिधयः पठ्यन्त इति\Dn{}}
\Or{\AtKey{oK22.50-54}}{\hyperlink{eK22.50-54}{\color{Ochre}}}{नैतदस्ति\Dn{} एवं विज्ञायते— एते परिधय उपचया[पचया]त्मकाः, यतस्तेन तुल्योपचयापचयात्मकत्वात् क्रमोत्क्रमव्यवस्थायाः, यतस्त एव भवन्तीति\Dn{} तेन तुल्या उच्यन्ते\Dn{} तद्यथा~— प्रथमपदे क्रमज्यां परिध्यन्तरेण हत्वा व्यासार्धेन लब्धमूने विषमपदपरिधौ प्रक्षिप्यते, अधिके अपनीयते\Dn{} प्रथमद्वितीयपदाभ्यां तृतीयचतुर्थपदे व्याख्याते\Dn{}}
\Or{\AtKey{oK22.55-59}}{\hyperlink{eK22.55-59}{\color{Ochre}}}{व्यत्ययेन शीघ्रोच्चात्\Dn{} शीघ्रोच्चकेन्द्रात् पदवशात् क्रमोत्क्रमज्याफलं विपरीतम्\Dn{} प्रथमचतुर्थयोः पदयोर्धनं, द्वितीयतृतीययोः क्षय इति विपर्ययः\Dn{} अथवा भुजाफलं शीघ्रक्रमेणानीतं मेषादौ धनं, तुलादावृणम्\Dn{} परिधिचालनाद्यशेषं पूर्ववदेव\Dn{}}
\Or{\AtKey{oK22.60-62}}{\hyperlink{eK22.60-62}{\color{Ochre}}}{अत्र शीघ्रफलं व्यासार्धेन संगुणय्य तदुत्पन्नकर्णेन भागलब्धं फलं धनमृणं वा\Dn{} एतच्च कर्म त्रैराशिकम्~— यदि व्यासार्धमण्डले इदं फलं लभ्यते, तदा शीघ्रोच्चकर्णमण्डले कियदिति व्यस्तत्रैराशिकेन व्यासार्धं गुणकारः, कर्णो भागहारः\Dn{} अत्र किमिति व्यस्तत्रैराशिकम् ? उच्यते— ‘अल्पे हि मण्डलेऽल्पा महति महान्तश्च राशयो ज्ञेयाः’ इत्यनेन\Dn{}}
\Or{\AtKey{oK22.63-66}}{\hyperlink{eK22.63-66}{\color{Ochre}}}{अथ मन्दोच्चफलमेवं कस्मान्न क्रियते ? उच्यते— क्रियमाणेऽपि तावदेव तत्फलं भवतीति न क्रियते\Dn{} कुतः ? मन्दोच्चकर्णोऽविशिष्यते\Dn{} तत्र चाविशेषितेन फलेन व्यासार्धं संगुणय्य कर्णेन भागे हृते पूर्वमानीतमेव फलं भवतीति\Dn{} अथ किमिति शीघ्रोच्चकर्णो नाविशिष्यते? अभावादविशेषकर्मणः\Dn{}}
\Or{\AtKey{oK22.67-68}}{\hyperlink{eK22.67-68}{\color{Ochre}}}{\LeafS{230}अथात्रेदं प्रष्टव्यम्— कक्ष्यामण्डलस्य यथा स्वयोजनकर्णो व्यासार्धः, तच्च स्वलिप्ताभिर्मीयमानो वस्वग्निवेदरामाः [३४३८], प्रतिमण्डलस्याप्येतदेव व्यासार्धमित्येतत्\Dn{} कक्ष्यामण्डलोत्पन्नज्याफललिप्ताभिस्त्रैराशिकाभावः, कक्ष्याप्रतिमण्डलयोः तुल्यव्यासार्धत्वात्\Dn{} अथ मन्यते— तत्कालोत्पन्नभुजाकोटिनिष्पन्नकर्णो व्यासार्धं प्रतिमण्डलस्य\Dn{} तेन त्रैराशिकोपपत्तिः\Dn{} एवं तर्हि न कक्ष्यामण्डलतुल्यं प्रतिमण्डलमिति\Dn{}}
\Or{\AtKey{oK22.72-75}}{\hyperlink{eK22.72-75}{\color{Ochre}}}{अत्रोच्यते— चतुर्थपदादौ कक्ष्याप्रतिमण्डले तुल्ये\Dn{} तेन कक्ष्याप्रतिमण्डलयोस्तुल्यं व्यासार्धम्\Dn{} ततः प्रभृति प्रतिमण्डलव्यासार्धं [क्रमेणोपचीयते]\Dn{} एवं क्रमेणोपचीयमानम् उच्चतुल्यग्रहे स्वोच्चवृत्तविष्कम्भार्धमुपचितं भवति\Dn{} तदेव प्रथमपदादौ प्रभृत्युत्क्रमेणापचीयमानं प्रथमपदान्ते व्यासार्धमेव भवति\Dn{} एवं क्रमेणापचीयमानं द्वितीयपदान्ते उच्चवृत्तविष्कम्भार्धमपचितं भवति\Dn{} तृतीये [पदान्ते] चोत्क्रमेणोपचीयमानमित्येतत् कक्ष्यामण्डलव्यासार्धमेव\Dn{}}
\Or{\AtKey{oK22.79-84}}{\hyperlink{eK22.79-84}{\color{Ochre}}}{ग्रहस्योच्चनीचगतिक्रमादुपचयापचयात्मकं भवतीत्यतः प्रतिमण्डलस्योपदेशः\Dn{} घनभूमध्यादेव ग्रहस्योच्चनीचपरिज्ञानमित्यतो व्यासार्धमेव कोटिफलेनोपचीयते अपचीयते वा\Dn{} अथ यदि प्रतिमण्डलमध्यात् व्यासार्धस्य वृद्धिह्रासौ स्याताम्\Dn{} तदा तृतीयं मण्डलं परिकल्पयितव्यं स्यात्\Dn{} घनभूमध्यात् कर्णस्योपचयापचयौ, तेन तत्कर्णेन व्यस्तत्रैराशिकोपपत्तिरिति\Dn{} एतद् गणितन्यायसिद्धमेव\Dn{}}
\Or{\AtKey{oK22.85-88}}{\hyperlink{eK22.85-88}{\color{Ochre}}}{शनिगुरुकुजेषु\Dn{} शनिश्च गुरुश्च कुजश्च शनिगुरुकुजाः\Dn{} अतस्तेषु शनिगुरुकुजेषु मन्दात् मन्दोच्चात् प्रभृति य[त्फलमुपपद्यते] तदर्धं ऋणं धनं वा भवति\Dn{} पूर्वे पूर्वकर्मणि, मन्दात् प्रभृतीति\Dn{} शीघ्रादपि च यत्फलं तत् तेष्वर्धं क्रियते प्रथमे शीघ्रकर्मणि\Dn{} अन्यत्र द्वितीयकर्मणि मन्दशीघ्रयोः सकलफलमित्यर्थादवसीयते\Dn{} मन्दशीघ्रफलानि काष्ठानि ऋणं धनं वा परिकल्प्यते\Dn{} यतः काष्ठेन ग्रहो भ्रमति\Dn{}}
\Or{\AtKey{oK22.93-96}}{\hyperlink{eK22.93-96}{\color{Ochre}}}{तत् फलं क्व ऋणं क्व वा धनमिति— शनिगुरुकुजेषु\Dn{} अत्र शनिगुरुकुजाः मध्यमा एव परिगृह्यन्ते\Dn{} कुतः ? मध्यमस्य स्फुटीकरणोपायत्वात्\Dn{} तदा ह्येते स्फुटीभवन्ति\Dn{}}
\Or{\AtKey{oK22.97-98}}{\hyperlink{eK22.97-98}{\color{Ochre}}}{यद्येतत् कर्म शनिगुरुकुजेषु मध्यमेषु क्रियते, मन्दोच्चफलार्धेन मध्यमे ऋणधने कृते तस्य ऋणधनीकृतस्य मध्यमत्वं हीयते\Dn{} [अतः] शीघ्रोच्चफलचापार्धस्याविकृतमध्यमे धनर्णे प्राप्नुतः\Dn{}}
\Or{\AtKey{oK22.99-102}}{\hyperlink{eK22.99-102}{\color{Ochre}}}{नैतदस्ति\Dn{} मन्दोच्चफलचापार्धधनर्णीकृत एव भविष्यति\Dn{} \LeafS{231}कुतः ? ‘एकदेशविकृतमनन्यवद् भवती’ति एकदेशविकृतोऽपि मध्य एव\Dn{} यथा देवदत्तः स्वलङ्कृतोऽपि स्वमाख्यानं न जहाति, न च कर्णनासावच्छेदेनापि, एवमत्रापि, द्वे कर्मणी तत्र तत्रैव मध्यमे क्रियेते\Dn{}}
\Or{\AtKey{oK22.103-106}}{\hyperlink{eK22.103-106}{\color{Ochre}}}{अथवा प्रथममध्यमान्मन्दोच्चायातं फलार्धं मध्यमोत्पन्नत्वात् मध्यमे क्रियते\Dn{} यत्पुनः शीघ्रोच्चायातं सकृत्संस्कृतात् फलार्धं तत् सकृत्संस्कृतायातमेवेति कृत्वा सकृत्संस्कृत एव क्रियते\Dn{} तस्मात् द्विकर्मसंसिद्धात् मन्दोच्चफलं तत्सकलमेव मध्यमे ग्रहे क्रियते\Dn{} स स्फुटमध्यमो भवति\Dn{}}
\Or{\AtKey{oK22.107-108}}{\hyperlink{eK22.107-108}{\color{Ochre}}}{अथेदं प्रष्टव्यम्— यदेतत् द्विकर्मसिद्धमन्दोच्चायातं तद् द्विकर्मसंसिद्ध एव कस्मान्न क्रियते\Dn{} उच्यते~— ‘मन्दोच्चात् स्फुटमध्याः’ इति मध्यमे क्रियते\Dn{}}
\Or{\AtKey{oK22.109-113}}{\hyperlink{eK22.109-113}{\color{Ochre}}}{ननु च द्विकर्मसिद्धोऽपि मध्यम एव\Dn{} कुतः ? ‘एकदेशविकृतमनन्यवद् भवती’ति वचनात्\Dn{} एवं तर्हि सिद्धे, पुनः स्फुटमध्यमग्रहणं कुर्वन्नाचार्यो ज्ञापयति अविकृतमध्य इति\Dn{} अन्यथा हि स्फुटमध्यमग्रहणमतिरिच्यते\Dn{} तस्माद् द्वितीयफलं मन्दोच्चायातं तत् सकलमेव मध्यमे ग्रहे क्रियते\Dn{}}
\Or{\AtKey{oK22.114-115}}{\hyperlink{eK22.114-115}{\color{Ochre}}}{शीघ्रोच्चाच्च स्फुटा ज्ञेया इति\Dn{} स एवंकृते स्फुटमध्यमः शीघ्रोच्चकर्मणा स्फुटो भवतीति स्फुटमध्यमे शीघ्रोच्चफलधनुः सकलं क्रियते, स्फुटो भवति\Dn{}}
\Or{\AtKey{oK22.116-119}}{\hyperlink{eK22.116-119}{\color{Ochre}}}{ऋणधनयुक्तिप्रदर्शनार्थं व्यासार्धतुल्येन कर्कटकेन समायामवनौ समवृत्तमण्डलमालिख्य मातृपितृरेखां कुर्यात्\Dn{} तत्कक्ष्यामण्डलं राशिज्यारेखाविरचितम्\Dn{} तन्मण्डलकेन्द्राद्यावत्योऽभीष्टग्रहान्त्यफललिप्तास्तावत्यन्तरे च दक्षिणेन केन्द्रं कृत्वा व्यासार्धतुल्येनैव कर्कटकेन तथैव समवृत्तमण्डलमालिखेत्\Dn{} तत्प्रतिमण्डलम्\Dn{}}
\Or{\AtKey{oK22.120-123}}{\hyperlink{eK22.120-123}{\color{Ochre}}}{[कक्ष्या]मण्डलाद्यावद्भिः प्रतिमण्डलं निष्क्रान्तं तावता व्यासार्धेन कक्ष्यामण्डलदक्षिणोत्तररेखासंपाते केन्द्रं कृत्वा उभयत्र वृत्तद्वयमालिख्य[ते\Dn{} ते नीचोच्च]वृत्ते\Dn{} तयोर्यथा कक्ष्यामण्डले राशिज्याविकल्पः तथा करणीयम्\Dn{} प्रथमचतुर्थयोः पदयोः कक्ष्यामण्डलादुपरिस्थितत्वात् प्रतिमण्डलस्य व्यासार्धे कोटिसाधनं प्रक्षिप्य कर्णः कृतः, तावत्प्रमाणं सूत्रं [प्रतिमण्डलपरिधिं] यत्र स्पृशति तत्र स्थाने स्फुटो ग्रहः\Dn{} कक्ष्यामण्डलज्या च तस्मात् पुरत इत्यर्थः\Dn{}}
\Or{\AtKey{oK22.124-127}}{\hyperlink{eK22.124-127}{\color{Ochre}}}{प्रथमचतुर्थयोः पदयोस्तदुत्पन्नं फलं मध्यमग्रहादपचीयते\Dn{} द्वितीयतृतीययोः पदयोः कक्ष्यामण्डलादधोव्यवस्थितत्वात् प्रतिमण्डलस्य, व्यासार्धात् कोटिसाधनमपनीय कृतः कर्णः, तावत्प्रमाणं सूत्रं कक्ष्यामण्डलमध्यात् प्रतिमण्डलपरिधिं यत्र स्पृशति तत्र स्फुटो ग्रहः\Dn{} \LeafS{232}स च कक्ष्यामण्डलज्याप्रदेशात् पुरतोऽवतिष्ठते\Dn{} तेन तदुत्पन्नं फलं द्वितीयतृतीययोः पदयोः मध्यमग्रहादुपचीयते\Dn{}}
\Or{\AtKey{oK22.128-129}}{\hyperlink{eK22.128-129}{\color{Ochre}}}{शीघ्रोच्चे पुनर्येषां क्षयधनधनक्षयाः स्युर्मन्दोच्चादेवमेव शीघ्रोच्चाद् इत्ययं पाठः तेषामियं ऋणधनोपपत्तिः\Dn{} येषां पुनर्व्यत्ययेन शीघ्रोच्चादित्ययं पाठः तेषामियमेवोपपत्तिर्विपरीता\Dn{}}
\Or{\AtKey{oK22.130-131}}{\hyperlink{eK22.130-131}{\color{Ochre}}}{कथम् ? प्रतिमण्डले स्फुटश्च ग्रहो, मध्यमश्च शीघ्रोच्चपरिकल्पनाय कक्ष्यामण्डले\Dn{} पुनः केन्द्रज्या तेन प्रथमचतुर्थयोः पदयोः पृष्ठतः स्थितत्वान्मध्यमस्य केन्द्रज्याग्रहस्य आनीयमानस्य केन्द्रज्योत्पन्नं फलं धनं भवति पुरःस्थितत्वात् केन्द्रज्याग्रहस्य, द्वितीयतृतीययोः पदयोः पृष्ठतः स्थितत्वात् केन्द्रज्याग्रहस्य तत्फलमपनीयते\Dn{}}
\Or{\AtKey{oK22.132-133}}{\hyperlink{eK22.132-133}{\color{Ochre}}}{अत एवं मन्दशीघ्रयोः परस्परविरुद्धत्वादुपपत्तेः, आचार्येण परमार्थस्फुटग्रहप्रदेशो भूताराग्रहविवरप्रमाणप्रदेशो दर्शितः\Dn{} तेन यावद् भूताराग्रहविवरप्रमाणं सूत्रं कक्ष्यामण्डलमध्यात् प्रतिमण्डलपरिधिं पदविभागेन प्रसारितं यत्र स्पृशति, तत्र स्फुटो ग्रहः\Dn{}}
\Or{\AtKey{oK22.134-136}}{\hyperlink{eK22.134-136}{\color{Ochre}}}{अन्ये पुनरन्यथा पठन्ति—शनिगुरुकुजेषु मन्देऽर्धमृणं धनं भवति पूर्वमिति\Dn{} मन्दे मन्दोच्चे अर्धं फलस्य ऋणं धनं, यदि तद् ग्रहे ऋणं धनं तदा तन्मन्दोच्चे धनमृणमित्यर्थादवसीयते\Dn{} तत्र कियत्तत्फलं मन्दोच्चे ऋणं सद् धनं भवति, धनं सद् ऋणं भवति इत्युच्यते—शीघ्रोच्चफलं यस्मान्मन्दोच्चफलं च फलद्वयमेतत्\Dn{}}
\Or{\AtKey{oK22.137-140}}{\hyperlink{eK22.137-140}{\color{Ochre}}}{तयोः मन्दोच्चमाधारः\Dn{} फलद्वयमाधेयः\Dn{} अतः शीघ्रोच्चफलं क्रियते\Dn{} कर्मचतुष्टयग्रहणात् तदुत्पन्नं च फलं तत्रैव\Dn{} तद्यथा— प्रागेव शीघ्रफलमानीय तदर्धमृणं धनं वा मन्दोच्चे कृत्वा तन्मन्दायातं च तेन फलद्वयसंस्कृतेन मन्दोच्चेन संस्कृतः स स्फुटमध्यो ग्रहो भवति\Dn{} स शीघ्रकर्मणा स्फुट इति प्रक्रियान्तरमेतत्\DDn\,२२\DDn{}}
\OrVerse{o-s66}{श्लोकः २३}{भौमगुरुशनीनां स्फुटीकरणम्}
\Or{\AtKey{oK23.1}}{\hyperlink{eK23.1}{\color{Ochre}}}{ग्रहाणां स्फुटीकरणप्रकारान्तरमाह—}
\VerseAs{\AtKey{oK23.2}}{मन्दोच्चाच्छीघ्रोच्चादर्धमृणं धनं ग्रहेषु मन्देषु\Dn{}\\\relax मन्दोच्चात् स्फुटमध्याः शीघ्रोच्चाच्च स्फुटा ज्ञेयाः\DDn\,२३\DDn{}}
\Or{\AtKey{oK23.3}}{\hyperlink{eK23.3}{\color{Ochre}}}{\LeafS{233}मन्दोच्चात् यत् फलमायातं तस्य चापार्धमृणं धनं वा ग्रहेषु ऋणं धनं [मन्देषु वा कर्तव्यम् ]\Dn{}}
\Or{\AtKey{oK23.4-5}}{\hyperlink{eK23.4-5}{\color{Ochre}}}{एवं तर्हि चकारः कर्तव्यः\Dn{} चकारेण विना ग्रहेषु मन्देषु चेति चार्थो न लभ्यते\Dn{} न चकारः कर्तव्यः\Dn{} अन्तरेणापि चकारं चार्थोऽवगम्यते\Dn{} [कथम् ? ] एवं—}
\VerseQs{\AtKey{oK23.9}}{बाले वृद्धे क्षते क्षीणे क्षीरं युक्त्या प्रयोजयेत्\Dn{}}
\Or{\AtKey{oK23.10-11}}{\hyperlink{eK23.10-11}{\color{Ochre}}}{इत्यत्र चकारेण विना चार्थस्यावगमनात्\Dn{} एवमयमपि\Dn{} ‘स्व’मन्देष्वपि वक्तव्यम् , येन स्वेषु मध्यमेषु स्वेषु च मन्देषु क्रियते\Dn{} ‘स्व’शब्दोऽपि न कर्तव्यः\Dn{} स्वस्य ग्रहस्य यो मध्यमः स्वस्य च यन्मन्दं तत्रैव कर्मसिद्धेः\Dn{} यथा ‘मातरि वक्तव्यं पितरि शुश्रूषितव्य’मिति\Dn{} न च तत्रोच्यते— ‘स्वस्यां मातरि स्वस्मिन् वा पितरी’ति\Dn{} एवमत्रापीति\Dn{}}
\Or{\AtKey{oK23.18-21}}{\hyperlink{eK23.18-21}{\color{Ochre}}}{अथ यदेतन्मन्दोच्चायातं फलार्धं तत् क्षयधनक्रमेण मध्ये ग्रहे धनमृणं वा क्रियते\Dn{} मन्दे पुनः कथं क्रियते, मन्दस्य ऋणधनक्रमस्यानभिधानात् ? उच्यते~—मन्दोच्चं सर्वदैव ग्रहस्य ऋणभूतम्\Dn{} तत्र यद् ग्रहस्य ऋणं तन्मन्दोच्चे प्रक्षिप्यते, ऋणभूतत्वात्\Dn{} यद् ग्रहे धनभूतं तन्मन्दोच्चादपनीयते, मन्दोच्चस्य ऋणभूतत्वादेव\Dn{} अयं च गणितन्यायः—}
\VerseQs{\AtKey{oK23.23}}{ऋण[ऋणयोः धन]धनयोः संक्षेपः ऋणधनयोश्च विशेषः\Dn{}}
\Or{\AtKey{oK23.24-27}}{\hyperlink{eK23.24-27}{\color{Ochre}}}{इति\Dn{} तस्मादनेन क्रमेण मन्दोच्चे फलार्धस्योपचयापचयौ भवतः\Dn{} शीघ्रोच्चाच्च यत्फलार्धं तदप्येवमेव ग्रहवैपरीत्येन मन्दे धनमृणं वा क्रियते\Dn{} ग्रहेषु पुनः प्रयोजनाभावान्न क्रियते\Dn{}}
\Or{\AtKey{oK23.28-31}}{\hyperlink{eK23.28-31}{\color{Ochre}}}{मन्दोच्चात्\Dn{} मन्दोच्चशीघ्रोच्चफलार्धेन संस्कृतं मन्दोच्चं परिगृह्यते\Dn{} कुतः ? कर्मद्वयवृत्तौ मन्दनिर्देशात्\Dn{} तेन तादृग्विधेन मन्देन मध्यमाद् विशोधितेन यत् फलमायातं तत् सकलं मध्येषु ऋणं धनं वा क्रियते\Dn{} स्फुटमध्याः\Dn{} स्फुटस्यान्तर्वर्तित्वात् स्फुटो, येनापि कृतेषु मध्यमेषु फलस्य करणान्मध्यमाः\Dn{} अथवा स्फुटस्य मध्यमाः स्फुटमध्यमाः\Dn{} एकेन कर्मणा निष्पन्ना येन द्वितीयं कर्मान्तरमपेक्षन्ते\Dn{}}
\Or{\AtKey{oK23.36-39}}{\hyperlink{eK23.36-39}{\color{Ochre}}}{शीघ्रोच्चाच्च स्फुटा ज्ञेयाः\Dn{} शीघ्रोच्चादायातं फलं तेन संस्कृताः स्फुटाः\Dn{} चकारः फलयोः समुच्चयमभिधत्ते\Dn{} ज्ञेया अवगन्तव्या बोद्धव्या इति यावत्\DDn\,२३\DDn{}}
\OrVerse{o-s67}{श्लोकः २४}{बुधशुक्रयोः स्फुटीकरणम्}
\Or{\AtKey{oK24.1}}{\hyperlink{eK24.1}{\color{Ochre}}}{\LeafS{234}भृगुबुधयोः कर्माह—}
\VerseAs{\AtKey{oK24.2}}{शीघ्रोच्चादर्धोनं कर्तव्यमृणं धनं स्वमन्दोच्चे\Dn{}\\\relax स्फुटमध्यौ तु भृगुबुधौ सिद्धान्मन्दात् स्फुटौ भवतः\DDn\,२४\DDn{}}
\Or{\AtKey{oK24.3-6}}{\hyperlink{eK24.3-6}{\color{Ochre}}}{शीघ्रोच्चादिति प्राक् शीघ्रोच्चनिष्पन्नं फलं गृह्यते\Dn{} तदेव शीघ्रोच्चफलमग्रे\Dn{} तत्र तदर्धोनम् अर्धमित्यर्थः\Dn{} ऋणधनं कर्तव्यम्\Dn{} यदि ग्रहे ऋणं तदा धनं कर्तव्यम्\Dn{} धनस्य ऋणं कर्तव्यमित्यर्थादवसीयते\Dn{} क्वेत्याह— स्वमन्दोच्चे\Dn{} स्वकीयं मन्दोच्चं स्वमन्दोच्चं, तस्मिन् स्वमन्दोच्चे\Dn{}}
\Or{\AtKey{oK24.11-14}}{\hyperlink{eK24.11-14}{\color{Ochre}}}{स्फुटमध्यौ भृगुबुधौ भवतः\Dn{} कथम् ? सिद्धान्मन्दात्\Dn{} यदेव शीघ्रोच्चफलार्धेन संस्कृतं मन्दोच्चं तत् सिद्धमित्यभिधीयते\Dn{} तस्मात् सिद्धान्मन्दात् स्फुटमध्यौ भवतः\Dn{}}
\Or{\AtKey{oK24.15-16}}{\hyperlink{eK24.15-16}{\color{Ochre}}}{एतदुक्तं भवति— यदेत[त् सिद्धमन्दं तन्मध्यम]ग्रहाद् विशोध्य शेषफलस्य च ऋणधनेन तयोः भृगुबुधयोर्मध्यौ स्फुटमध्यौ भवतः\Dn{} ‘तु’-शब्दात् ‘शीघ्रोच्चाच्च स्फुटा ज्ञेयाः’ इत्येतत् क्रियते\DDn\,२४\DDn{}}
\OrVerse{o-s68}{श्लोकः २५}{भूताराग्रहविवरम्}
\Or{\AtKey{oK25.1}}{\hyperlink{eK25.1}{\color{Ochre}}}{[भूताराग्रहा]न्तरालप्रमाणानयनायाह—}
\VerseAs{\AtKey{oK25.2}}{भूताराग्रहविवरं व्यासार्धहृतः स्वकर्णसंवर्गः\Dn{}\\\relax कक्ष्यायां ग्रहवेगो यो भवति स मन्दनीचोच्चे\DDn\,२५\DDn{}}
\Or{\AtKey{oK25.3-4}}{\hyperlink{eK25.3-4}{\color{Ochre}}}{ताराग्रहाणां भुवश्च यदन्तरं तस्यानयनोपाय उच्यते\Dn{} भूताराग्रहविवरं भुवस्ताराग्रहस्य च यदन्तरं तद् भूताराग्रहविवरं भवतीति वक्ष्यति\Dn{} व्यासार्धहृतः स्वकर्णसंवर्गः\Dn{} व्यासार्धं त्रिज्या\Dn{} त्रिज्यया हृतः व्यासार्धहृतः\Dn{} स्वकर्णयोः संवर्गः स्वकर्णसंवर्गः\Dn{} एतदुक्तं भवति— मन्दोच्चकर्णस्य शीघ्रोच्चकर्णस्य च यो घातः सः स्वकर्णसंवर्गः व्यासार्धहृतः\Dn{}}
\Or{\AtKey{oK25.10-12}}{\hyperlink{eK25.10-12}{\color{Ochre}}}{कक्ष्यायां ग्रहवेगः\Dn{} तावदुच्छ्रितायां [कक्ष्यायां] ग्रहस्य यो मन्दशीघ्रोच्चफलजनितो वेगः स तस्य भूताराग्रहविवरस्याग्रे भवतीति\Dn{} \LeafS{235}अत एव भूताराग्रहविवरं विक्षेपानयने भागहारः\Dn{}}
\Or{\AtKey{oK25.13-15}}{\hyperlink{eK25.13-15}{\color{Ochre}}}{अपर आहुः— न भूताराग्रहविवरं भागहारः\Dn{} कस्तर्हि ? व्यासार्धम्\Dn{} यस्मादेतदत्र त्रैराशिकम्— यदि त्रिज्यया स्वग्रहाभिहितविक्षेपो लभ्यते, अनयाऽभीष्टग्रहस्वपातविवरान्तरालांशज्यया भुजज्यया किमिति\Dn{}}
\Or{\AtKey{oK25.16-18}}{\hyperlink{eK25.16-18}{\color{Ochre}}}{नैतत् सम्यगवसीयते\Dn{} यदीदमेव त्रैराशिकं स्यात्, तदा नक्षत्रताराग्रहशशियोगाः सर्वदा तस्यामेव दिशि तुल्यविक्षेपविवराः स्युः, नक्षत्रताराणामुच्चनीचगत्यसम्भवात्\Dn{} दृश्यन्ते चामी ग्रहनक्षत्राणां दूरासन्न[वशात्] भेदांशुमर्दनसव्यापसव्ययोगगत[यः\Dn{} यदि व्यासार्ध]मेव भागहारः स्यात्तदा सर्व एव तुल्यगतयः स्युः\Dn{}}
\Or{\AtKey{oK25.19-22}}{\hyperlink{eK25.19-22}{\color{Ochre}}}{भूताराग्रहविवरम्\Dn{} भूताराग्रहविवरवशात् विक्षेपोऽल्पो महांश्च नक्षत्रताराग्रहयोगेषु लभ्यते\Dn{} [अल्पे वा] महद्विक्षेपे दक्षिणोत्तरदिग्वशान्नियतविक्षेपान्तरदिशो योगा उपपद्यन्ते\Dn{} तस्माद् भूताराग्रहविवरमेव भागहारः\Dn{}}
\Or{\AtKey{oK25.23-24}}{\hyperlink{eK25.23-24}{\color{Ochre}}}{एतदपि कर्म त्रैराशिकद्वयम्\Dn{} कथम् ? यदि व्यासार्धतुल्यया पातान्तरभुजज्यया यथास्वं विक्षेपोऽल्पो महाँश्च लभ्यते, तदाऽन[या भुज]ज्यया पातान्तरोत्पन्नया क इति विक्षेपो लभ्यते\Dn{}}
\Or{\AtKey{oK25.25-27}}{\hyperlink{eK25.25-27}{\color{Ochre}}}{[अतः] पुनरपि व्यस्तत्रैराशिकम्— यद्ययं विक्षेपः कक्ष्यामण्डले व्यासार्धविष्कम्भे लभ्यते, तदा परमार्थप्रतिमण्डले भूताराग्रहविवरविष्कम्भार्धे कियानिति\Dn{} पूर्वत्रैराशिके व्यासार्धं भागहार आसीत् , तदेव द्वितीयत्रैराशिके व्यस्तत्वाद् गुणकारः\Dn{} अतो गुणकारभागहारयोर्नष्टयोः, पातान्तरभुजज्याया विक्षेपो गुणकारः, भूताराग्रहविवरं भागहारः, फलमिष्टग्रहस्य विक्षेपः\Dn{}}
\Or{\AtKey{oK25.28-31}}{\hyperlink{eK25.28-31}{\color{Ochre}}}{एवमिष्टग्रहयोर्विक्षेपावभिन्नदिक्कौ विशिष्यते, यस्मादपक्रममण्डलात्तौ प्रवृत्तौ\Dn{} ततस्तद्विशेषतुल्यं तयोरन्तरं भवति, तत्रापि तयोरूनाधिकविक्षेपवशात् परस्परापेक्षया [तयोर्याम्योत्तरदिक्त्वम्]\Dn{} भिन्नदिक्कौ विक्षेपौ योज्यते\Dn{} यस्मादेकोऽपक्रममण्डलाद् दक्षिणेनापर उत्तरेण, तस्मात्तदन्तरं [विक्षेपयोग]प्रमाणं भवति\Dn{}}
\Or{\AtKey{oK25.32-34}}{\hyperlink{eK25.32-34}{\color{Ochre}}}{विक्षेपलिप्तान्तरचतुर्भागोऽङ्गुलप्रमाणं वाच्यम्\Dn{} यदा पुनरन्तरलिप्ता न स्युः, अल्पा वा[स्युः] तदा तयोरन्योन्याशेषाच्छादनमेकदेशाच्छादनं वा [भवति]\Dn{} तत्र ग्रहणवदिष्टग्रहसंपर्कार्धतद्विक्षेप[विश्लेषेण योगेन वा] स्थित्यर्धनाडिकानयनम्\Dn{}}
\Or{\AtKey{oK25.35-37}}{\hyperlink{eK25.35-37}{\color{Ochre}}}{\LeafS{236}अथ नक्षत्रताराग्रहयोगेषु नतिलम्बनपरिज्ञानार्थमिदं कर्म क्रियते\Dn{} ‘शशि ङ-ञ-ण-न-मांशकाः’ इत्यत्र शशियोजनकर्णो ङादिभिर्गुणितः शुक्रादीनां भागहारा भवन्तीति व्याख्यातम्\Dn{} तेन शशियोजनकर्णः पञ्चभिर्गुणितः शुक्रस्य योजनकर्णो भवति, दशभिर्गुरोः, पञ्चदशभिर्बुधस्य, विंशत्या शनेः, पञ्चविंशत्याऽङ्गारकस्य\Dn{}}
\Or{\AtKey{oK25.38-40}}{\hyperlink{eK25.38-40}{\color{Ochre}}}{यद्येवं तर्हि ग्रहाणां कक्ष्याभिधानं विरुध्यते\Dn{} नैष दोषः\Dn{} तावत् कक्ष्यास्था एव ग्रहाः, अत्र पुनर्ङादिगुणकारैः दृष्टिपरिकर्म क्रियते इति\Dn{} अयं योजनकर्णः भूताराग्रहविवरगुणितो व्यासार्धहृतः स्फुटो भवति\Dn{} एतदपि त्रैराशिकम्— यदि व्यासार्धलिप्ताभिरेतावन्ति योजनानि लभ्यन्ते भूताराग्रहविवरलिप्ताभिः कियन्तीति, अथवा त्रैराशिकद्वयैकीकरणेनाभीष्टग्रहस्फुटयोजनकर्ण आनीयते\Dn{}}
\Or{\AtKey{oK25.43-46}}{\hyperlink{eK25.43-46}{\color{Ochre}}}{कथम् ? भूताराग्रहविवरानयने व्यासार्धं भागहार आसीत्, इह च भूताराग्रहविवरस्वमध्यमयोजनकर्णाभ्यासस्य व्यासार्धमेव भागहारः\Dn{} अतो भागहारयोः संवर्गः मन्दोच्चशीघ्रोच्चकर्णस्वमध्यमयोजनकर्णाभ्यासस्य भागहारः\Dn{} फलं स्फुटयोजनकर्णः\Dn{} तयोरयमर्थः सञ्जातः— मन्दशीघ्र[कर्ण]गुणितो मध्यमयोजनकर्णो व्यासार्धकृतिविभक्तः स्फुटयोजनकर्णो भवति\Dn{}}
\Or{\AtKey{oK25.47}}{\hyperlink{eK25.47}{\color{Ochre}}}{मन्दनीचोच्चे मन्दस्य मन्दोच्चस्य उच्चे नीचे च आनीतो मन्दकर्ण एवानेन विधिना स्फुटीकृत इति\Dn{}}
\Or{\AtKey{oK25.48-49}}{\hyperlink{eK25.48-49}{\color{Ochre}}}{अथ विवस्वद्धनर्णोदयास्तमयवशात् सामान्यसर्वग्रहाणां स्फुटगणितविधिविशेषोऽभिधास्यते\Dn{} तद्यथा— सवितुर्भुजाफलेन रव्यादिभुक्तयो गुणिताः खखषड्घनेन विभज्याप्तकला ग्रहेषु भुजाफलधनर्णवशात् क्रियते\Dn{}}
\Or{\AtKey{oK25.50-52}}{\hyperlink{eK25.50-52}{\color{Ochre}}}{तद्विचार्यते— इदं कर्मानुपदिष्टं कथमवगम्यते ? नैष दोषः\Dn{} उपदिष्टमेवैतत्— ‘बुधाह्न्यजार्कोदयाच्च लङ्कायाम्’ इति\Dn{} अर्कोदयावधेर्गतेः एतेषां प्रतिपच्छेदावित्युपदेशादर्को हि स्फुटगणितावगतगतेरेवोदयशिखरमध्यास्ते इति स्फुटस्यार्कस्योदयः परिगृह्यते\Dn{}}
\Or{\AtKey{oK25.53-54}}{\hyperlink{eK25.53-54}{\color{Ochre}}}{स्फुटगतिश्च मध्यमैव स्वभुजाफलादिलिप्ताभिरुपचितापचिता वेत्यतो भुजाफललिप्ताभिः प्राणतुल्याभिः त्रैराशिकं क्रियते~— यद्यहोरात्रप्राणैः खखषड्घनतुल्यैः विवस्वदादिस्फुटभुक्तयो लभ्यन्ते, भुजाफललिप्ताभिः प्राणतुल्याभिः किमिति\Dn{} आसां भुजाफललिप्तानां प्राणतुल्यत्वमिति\Dn{}}
\Or{\AtKey{oK25.55-58}}{\hyperlink{eK25.55-58}{\color{Ochre}}}{अत्रोच्यते— रव्युदयादेव ज्योतिश्चक्रादेरप्युदयादिरिति व्याख्यातम्\Dn{} तेन प्रवहाक्षेपात् मध्यमः सर्वदा स्वभुजाफलेनाधिक ऊनो वा भवति\Dn{} यदाधिकस्तदा ज्योतिश्चक्रं भुजाफललिप्तातुल्यं रविगत्या जीयते, [ऊनश्चेद् भुजाफललिप्तातुल्यं रविगत्याऽपचीयते] इति\Dn{} \LeafS{237}अनया परिकल्पनया ज्योतिश्चक्रसम्बन्धिन्यस्तदा भुजाफललिप्ता भवन्ति, ज्योतिश्चक्रलिप्ताः प्राणाश्च तुल्या इति\Dn{}}
\Or{\AtKey{oK25.59-61}}{\hyperlink{eK25.59-61}{\color{Ochre}}}{अतस्तासां प्रा[णतुल्यभुजाफललिप्तानामभावः, अहर्गणादाग]तः [सकलः सूर्यो] यदा स्वोच्चतुल्यः तदैवोदये भवतीति\Dn{} अन्यथा तत्रापि भुजान्तरफलं क्रियत एव\Dn{} अर्को हि स्फुटगणि[तावगतेरेव उदय]शिखरमध्यास्त इति\Dn{}}
\Or{\AtKey{oK25.62-63}}{\hyperlink{eK25.62-63}{\color{Ochre}}}{एवमेतेषां विवस्वदादीनां ग्रहाणां स्फुटगतयः सूर्योदयावधेर्भवन्तीत्यतो रवि[वशादेव उपचयापच]यात्मकं फलं क्रियते\Dn{} देशान्तरचरदलकर्मणी चानयैवोपपत्त्या\Dn{} अर्धरात्रास्तमयदिनमध्यसंस्थितसूर्या[त् त्रैराशिकम्]— यदि षष्ट्या नाडीभिर्यथास्वं मध्यमा भुक्तिर्लभ्यते तदा पञ्चदशभिर्घटिकाभिस्त्रिंशता पञ्चचत्वारिंशद्भिश्च किमिति [फललि]प्ता औदयिकेभ्यो ग्रहेभ्यो विशोध्यन्ते, ततस्तेन रव्यादयस्तात्कालिका भवन्ति\Dn{} तेषां च स्फुटप्रक्रिया पूर्वाभिहितैव\Dn{}}
\Or{\AtKey{oK25.66-69}}{\hyperlink{eK25.66-69}{\color{Ochre}}}{[दिनमध्यार्धरात्रयोश्चर]दलकर्म न प्रवर्तते\Dn{} क्षितिजमण्डलप्राप्त्यतिक्रान्ती रव्युदयास्तमययोरेवेति\Dn{} एवमादित्यगत्यवधयो ग्रहाः\Dn{}}
\Or{}{}{यदा पुनः पर[स्य ग्रहस्य रवेरिव]कल्प्यन्ते तदा चन्द्रोद[यज्ञा]नेनोदयकालमेवावगत्य तदुदयकालावधयः क्रियन्ते\Dn{}}
\Or{\AtKey{oK25.70-72}}{\hyperlink{eK25.70-72}{\color{Ochre}}}{एवं यथोपदिष्टगणितप्रक्रिय[या तिथि]प्रतिपच्छेदपरिज्ञानायोच्यते\Dn{} तद्यथा— स्फुटशशिनः स्फुटो रविरपनीयते, यस्मात् तिथिः शशिमासवशाद् भवति तेन ‘रविशशियोगा भवन्ति [शशिमासाः’ इति स्फुटविधो]रिनोऽपनीयते\Dn{} यथासम्भवमत्र भगणः न सम्भवतीति राश्यादय एव राश्यादिभ्योऽपनीयन्ते\Dn{} अथवा क[ल्पादितो ये रविभगणा] भुक्तास्ते शशिभगणेभ्यो विशोध्यन्ते, राश्यादिभ्यो राश्यादय इति\Dn{} तत्रावशिष्टाः शशिमासादयो भवन्ति\Dn{} [मासानां प्रयोजनाभाव इ]ति मासास्त्यज्यन्ते\Dn{}}
\Or{\AtKey{oK25.76-78}}{\hyperlink{eK25.76-78}{\color{Ochre}}}{तत्र येऽवशिष्टा राश्यादयो वर्तमानशशिमासस्यावयवभूताः तैर्लिप्तीकृतैः त्रैराशि[कम्— यदि खखषड्घन]तुल्येन सूर्याचन्द्रमसोर्विशेषेण शशिमासो लभ्यते तदा आभिश्चन्द्रादित्यविशेषलिप्ताभिः कियच्छशिमास[ा इति सम्पूर्ण]मासं न प्रयच्छतीति दिवसाः क्रियन्ते\Dn{} \LeafS{238}‘त्रिंशद्दिवसो भवेत् स मासः’ इति त्रिंशत्को गुणकारः\Dn{} तत्र गुणकारभागहारयोरपवर्तने [त्रिंशतः त्रिंशद्भागेनैकं] खखषड्घनस्य तावद्भागेन सप्तशतानि विंशत्यधिकानि\Dn{}}
\Or{\AtKey{oK25.79-80}}{\hyperlink{eK25.79-80}{\color{Ochre}}}{सप्तशत्या विंशत्युत्तरया रविचन्द्रविवरलिप्ता विभज्यन्ते\Dn{} [फलं गततिथयः व]र्तमानशशिमासस्य शुक्लप्रतिपत्प्रवृत्ताः, तत्र शेषलिप्ता वर्तमानतिथेर्भुक्ताः, तद्विशुद्धा भागहारलिप्ता भोज्या इति\Dn{}}
\Or{\AtKey{oK25.81-82}}{\hyperlink{eK25.81-82}{\color{Ochre}}}{अतस्ताभिर्भुक्तभोज्यलिप्ताभिः त्रैराशिकम्~— यदि तदहः सूर्याचन्द्रमसोः स्फुटभुक्त्यन्तरलिप्ताभिरेकः शशिदिवसो लभ्यते तत आभिर्भुक्तभोज्यलिप्ताभिः कियान् शशिदिवसस्य लभ्यत इति, तत्र दिवसेषु भागं न प्रयच्छन्तीति नाड्यः क्रियन्ते\Dn{} ‘षष्टिर्नाड्यो दिवसः’ इति षष्ट्या सङ्गुणय्य स्फुटभुक्त्यन्तरलिप्ताभिर्भागलब्धाः भुक्तभोज्यास्तिथेर्नाड्यः सूर्योदयावधेः गता गन्तव्या वा भवन्तीति\Dn{}}
\Or{\AtKey{oK25.83-84}}{\hyperlink{eK25.83-84}{\color{Ochre}}}{इष्टकालावधेर्वा पर्वणि समलिप्ताविधानम्\Dn{} गतगन्तव्यतां पर्वणो विधाय गतगन्तव्यलिप्ताभिस्त्रैराशिकम्\Dn{} तद्यथा— यदि सूर्याचन्द्रमसोस्तद्दिनस्फुटभुक्त्यन्तरलिप्ताभिः सूर्याचन्द्रमसोः स्फुटभुक्तिर्यथास्वं लभ्यते तत आभिर्गतगन्तव्यतिथिलिप्ताभिः कियत्यः स्फुटभुक्तिलिप्ता इति लब्धा लिप्ता रवौ गन्तव्यपर्वणि प्रक्षिप्यन्ते, शशिनि च\Dn{} अथ गतपर्वणि तयोरेव यथास्वं त्रैराशिकायातलिप्ता विशोध्यन्ते\Dn{}}
\Or{\AtKey{oK25.87}}{\hyperlink{eK25.87}{\color{Ochre}}}{एवं गन्तव्यगतपर्वणोः पर्यवसानकालिकौ समलिप्तौ भवत इति गणितपादेऽप्यस्माभिः ‘भुक्तेर्विलोमविवरे’ इत्यस्यामार्यायां संक्षेपतोऽभिहितमिति कृत्वा इह तु विस्तरेण प्रदर्शितम्\Dn{}}
\Or{\AtKey{oK25.88-89}}{\hyperlink{eK25.88-89}{\color{Ochre}}}{चन्द्रयुक्तेन नक्षत्रेण व्यवहार इति प्रत्यहं चन्द्रयुक्तनक्षत्रप्रतिपच्छेद[परिज्ञानं] क्रियते\Dn{} तद्यथा~— शशिलिप्ताभिस्त्रैराशिकम्— यदि मण्डललिप्ताभिः खखषड्घनतुल्याभिः सप्तविंशतिर्नक्षत्राणि लभ्यन्ते तत [आभिश्चन्द्रगतलिप्ताभिः किमिति\Dn{} अत्र गुणकारभागहारयोरप]वर्तनं क्रियते\Dn{} \LeafS{239}सप्तविंशतेः सप्तविंशतिभागेनैकं खखषड्घनस्यापि तावद्भागेनाष्टौ [शतानि, अतः शशिलिप्ता]नामष्टाभिः शतैः भागे नक्षत्राणामश्विन्यादीनां [संख्या] लभ्यते\Dn{} शेषे गतगन्तव्यं कृत्वा वर्तमानस्य नक्षत्रस्य गतगन्तव्या नाड्यः साध्यन्ते\Dn{}}
\Or{\AtKey{oK25.92-93}}{\hyperlink{eK25.92-93}{\color{Ochre}}}{कथम् ? यदि स्फुटभुक्त्या षष्टिर्नाड्यो लभ्यन्ते, आभिर्गतगन्तव्यलिप्ताभिः कियत्य इति गतगन्तव्यनाड्यो लभ्यन्ते\Dn{} शशिभुक्तेरहोरात्रकालावधिनिष्पन्नत्वात्, अहोरात्रस्य च प्रमाणं षष्टिर्नाड्यः इति षष्ट्या त्रैराशिकं क्रियते\DDn\,२५\DDn{}}
\ColoS{\AtKey{oK25.94}}{इति भास्करस्य कृतौ आर्यभटतन्त्रभाष्ये
कालक्रियापादः समाप्तः\DDn{}}
\OrPart{o-gola}{The Sphere (Sanskrit)}{गोलपादः}
\OrVerse{o-s69}{श्लोकः १}{अपमण्डलम्}
\VerseQs{\AtKey{oL01.1}}{\LeafS{240}नमः सन्मङ्गलज्ञानपूर्णकुम्भाय राजते\Dn{}\\\relax सुरासुरशिरोघृष्टपादपीठाय वेधसे\DDn{}}
\Or{\AtKey{oL01.2-4}}{\hyperlink{eL01.2-4}{\color{Ochre}}}{कालक्रियानन्तरं गोलं, ‘त्रीणि गदति गणितं कालक्रियां गोलमि’त्युक्तत्वात्\Dn{} गम्यते ज्ञायतेऽस्मादिति गोलम्\Dn{} किं पुनरस्माद् गम्यते ? ग्रहभ्रमणधरित्रीसंस्थानादीनि सर्वम्\Dn{}}
\Or{\AtKey{oL01.5-6}}{\hyperlink{eL01.5-6}{\color{Ochre}}}{एवं परमार्थजिज्ञासवो ह्यसत्यपूर्वकं सत्यं प्रतिपद्यन्ते\Dn{} तद्यथा भिषजो ह्युत्पलनालादिषु सिरावेधनादीनि प्रतिपद्यन्ते, यज्ञशास्त्रविदः शुष्केष्ट्या यज्ञादीनि [प्रतिपद्यन्ते], वैयाकरणाः प्रकृतिप्रत्ययलोपागमवर्णविकारादिभिः साधुशब्दं प्रतिपद्यन्ते, एवमत्रापि सांवत्सराः वृत्तशलाकासूत्रावलम्बकादिभिः क्षेत्रगणितविशेषैः पारमार्थिकं गोलं प्रतिपद्यन्ते\Dn{}}
\Or{\AtKey{oL01.7-8}}{\hyperlink{eL01.7-8}{\color{Ochre}}}{तस्माद् दिङ्मात्रप्रदर्शनमेवैतदारभ्यते, अशक्यत्वादशेषप्रदर्शनस्य\Dn{} को हि चित्रयन्निमेषोन्मेषाद्यपि चित्रयति\Dn{}}
\Or{\AtKey{oL01.9-12}}{\hyperlink{eL01.9-12}{\color{Ochre}}}{तस्माच्छ्रीपर्णिवञ्चुलकाष्ठयोरन्यतममर्धवृत्तचक्रस्वरूपं क्राकचिकैर्वृत्तमेकं निष्पादयेत्\Dn{} ततः सुघटितार्धवृत्तद्वयेन त्रिभिर्वा सुघटितवृत्तशकलैः वृत्तमेकं निर्मापयेत्\Dn{} तत्र वृत्तशकलसन्धिच्छेदास्त्रयः शरपुङ्खपार्श्वच्छेदावयवार्धच्छेद इति\Dn{} तत्रैतेषामन्यतमेन वृत्तशकलान्यन्योन्यं घटयेत्\Dn{}}
\Or{\AtKey{oL01.13-14}}{\hyperlink{eL01.13-14}{\color{Ochre}}}{ताम्रकीलकैस्तत्रैवं निष्पन्नमेकं वृत्तं पूर्वापरं निधाय द्वितीयं दक्षिणोत्तरमुपर्यधश्च जनितस्वस्तिकं स्वस्तिकसम्पाते च मण्डलद्वयमर्धच्छेदेन छित्वा तथा संयोज्यं यथैकमेव वृत्तं लक्ष्यते\Dn{} तौ विहितार्धच्छेदेन स्वस्तिकचतुष्टयं प्रवेश्य निश्चलं निदध्य ताम्रकीलकैर्निश्चलीक्रियते\Dn{}}
\Or{\AtKey{oL01.15-19}}{\hyperlink{eL01.15-19}{\color{Ochre}}}{\LeafS{241}ततस्तयोर्मण्डलयोर्बहिः परिकरवत् दिक्चतुष्टयजनितस्वस्तिकमन्यं तथैवार्धच्छेदेन स्वस्तिकचतुष्टयं प्रवेश्य निश्चलं निदध्यात्\Dn{} पूर्वापरमण्डलं षष्ट्यङ्काङ्कितं कारयेत्, यथैकैकस्मिंश्चतुर्भागे पञ्चदश पञ्चदशाङ्काः स्युः\Dn{} ते चाहोरात्रघटिकाः\Dn{} एवं परिशेषं मण्डलद्वयमपि, एकैकं षष्टिशतत्रयाङ्कितं [कारयेत् ]\Dn{} तानि विषुवद्[याम्योत्तरक्षितिज]मण्डलानि\Dn{}}
\Or{\AtKey{oL01.20-21}}{\hyperlink{eL01.20-21}{\color{Ochre}}}{तत्तुल्यमेवापरं मण्डलं षष्टिशतत्रयाङ्कितं पूर्वस्वस्तिके अपरस्वस्तिके च तिर्यक् त्रिभागच्छेदं कृत्वा द्वौ त्रिभागौ मण्डलप्रदेशस्य स्वस्तिकं घटयेत्\Dn{} यथा वा मण्डलत्रयसम्पातमेकमेव लक्ष्यते तथावच्छेदः कल्पनीयः\Dn{} पूर्वापरदक्षिणोत्तरमण्डलयोर्योऽधःस्वस्तिकः तस्मादुत्तरेण उत्तरशलाकायां चतुर्विंशतिभागे तथैवार्धच्छेदेन स्वस्तिकं कारयेत्\Dn{} उपर्यपि तथैवोपरिस्वस्तिकाद्दक्षिणेन [दक्षिण]शलाकायां चतुर्विंशतितमे भागे स्वस्तिकं कारयेत्\Dn{} सर्वत्र निश्चलीकरणं ताम्रकीलकैः\Dn{} एवं तिर्यग्राशिपदो व्यवस्थितः\Dn{} स एवापमण्डलमित्युच्यते\Dn{}}
\Or{\AtKey{oL01.27-29}}{\hyperlink{eL01.27-29}{\color{Ochre}}}{तावत्प्रमाणमेवान्यन्मण्डलं सञ्चारि यत्र चन्द्रमसः सम्पातो वर्तते तस्मिन् बध्वा तत उत्तरेण परतो नवतितमे भागे यथा चार्धपञ्चमभागास्तस्य चापक्रममण्डलस्य चान्तरे भवन्ति तथा विधाय पातभागे चक्रार्धान्तरे बध्नीयात्\Dn{} एवं ततो दक्षिणेन नवतितमे भागे अर्धपञ्चमा भागास्तस्यापक्रममण्डलस्य च यथाऽन्तरे भवन्ति तथा निदध्यात्\Dn{} एवं तद् विमण्डलम् , तदेव विक्षेपमण्डलमित्युच्यते\Dn{}}
\Or{\AtKey{oL01.30-32}}{\hyperlink{eL01.30-32}{\color{Ochre}}}{एवमन्येषामपि स्वेभ्यः स्वेभ्यः पातभागेभ्योऽपि मण्डलानि\Dn{} बुधशुक्रयोः शीघ्रोच्चाभ्याम्\Dn{} स्वाहोरात्रमण्डलान्यपि सञ्चारीणि— विषुवत उत्तरेण मेषापक्रमकाष्ठतुल्यान्तरे पूर्वापरायतं मण्डलं मेषस्याहोरात्रमण्डलं, वृषान्तापक्रमतुल्यकाष्ठान्तरे वृषस्य, मिथुनान्तापक्रमतुल्यकाष्ठान्तरे मिथुनस्य, तान्येवोत्क्रमेण कर्कटकसिंहकन्यानाम्; एवं [विषुवतो] दक्षिणेन तुलावृश्चिकधनुषां स्वाहोरात्रमण्डलानि, तान्येवोत्क्रमेण मकरकुम्भमीनानाम्\Dn{}}
\Or{\AtKey{oL01.33-38}}{\hyperlink{eL01.33-38}{\color{Ochre}}}{स्वाहोरात्रमण्डलेषु दक्षिणोत्तरायतानि सूत्राणि बध्नीयात्\Dn{} तेषामर्धान्यपक्रमज्याः\Dn{} मेषस्याहोरात्रमण्डलेनोन्मण्डलस्य यत्र सम्पातस्तत्र सूत्रस्यैकमग्रं बध्वा मीनस्याहोरात्रोन्मण्डलसम्पाते द्वितीयमग्रं बध्नीयात्\Dn{} \LeafS{242}भूमध्यावभेदिसूत्रं विषुवता सह बध्नीयात् , तस्य प्रथमसूत्रस्य च यत्र सम्पातस्तत्र प्रथमसूत्रार्धं भवति\Dn{} एवमन्येषां सूत्राणामर्धानि\Dn{} तानि सर्वाण्यहोरात्रापक्रमज्याः सन्ति\Dn{}}
\Or{\AtKey{oL01.39-41}}{\hyperlink{eL01.39-41}{\color{Ochre}}}{अशक्यत्वात् क्वचित्तु प्रदर्श्यन्ते\Dn{} यानि विक्षेपापक्रमस्वाहोरात्रमण्डलानि व्याख्यातानि [तानि न] प्रदर्श्यन्ते\Dn{} अन्यथा कालसमो गोलो भ्रमयितुं न शक्यते, मण्डलबहुत्वात्\Dn{}}
\Or{\AtKey{oL01.42-46}}{\hyperlink{eL01.42-46}{\color{Ochre}}}{अथ सुश्लक्ष्णामृज्वीमयःशलाकां गोपुच्छायतवृत्तां दक्षिणोत्तरस्वस्तिकावभेदिनीं निर्गतोभयाग्रां पञ्जरभारसहां निदध्यात्\Dn{} तन्मध्ये भुवं समवृत्तां मृदाऽन्येन वा रचयेत्\Dn{} एवमयमेक एव पञ्जरः सर्वेषां ग्रहाणाम्\Dn{} यस्माद् भिन्नकक्ष्यास्था अपि ग्रहाः एककक्ष्यागता एवोपलक्ष्यन्ते, तस्मादयमेवैकः पञ्जरः\Dn{} अथवा सर्वेषामेव पृथक् पृथक् पञ्जराः यावत्तावत्परिच्छिन्नस्वकक्ष्याप्रमाणा एव प्रदर्शयितव्याः\Dn{}}
\Or{\AtKey{oL01.47-48}}{\hyperlink{eL01.47-48}{\color{Ochre}}}{अथवा पञ्जरस्य बहिः [दक्षिणोत्तर]स्वस्तिकयोरयःशलाकायां त्र्यङ्गुलां चतुरङ्गुलां वा श्लक्ष्णां शरदण्डिकां निश्चलां निदध्यात्\Dn{} ततो यावत्तावत्प्रमाणपरिच्छिन्नखकक्ष्यापरिकल्पितमुभयतश्चक्रार्धान्तरकृतवेधं [ मण्डलं ] दक्षिणोत्तरावगाहि निधाय तस्य मध्ये पञ्जरं प्रवेश्य तामयःशलाकामुभयत्र पार्श्ववेधौ प्रवेशयेत् , यथा सा शरदण्डिका पञ्जरद्वयसीमावगाहिनी भवति\Dn{}}
\Or{\AtKey{oL01.49-53}}{\hyperlink{eL01.49-53}{\color{Ochre}}}{तावत्प्रमाणमेवान्यद्वृत्तं पूर्वापरावगाह्युपर्यधश्च जनितस्वस्तिकं पूर्ववन्निदध्यात्\Dn{} तत् सममण्डलम्\Dn{} पुनरपि तावदेवान्यन्मण्डलं परिकरवत् दिक्चतुष्टयजनितस्वस्तिकं दक्षिणोत्तरस्वस्तिकसम्पातकृतवेधमुभयत्र लोहशलाकां प्रवेश्य निश्चलं निदध्यात्\Dn{} तत् क्षितिजमण्डलम्\Dn{} एवमयं गोलो विषुवति सम एवावतिष्ठते\Dn{}}
\Or{\AtKey{oL01.54-56}}{\hyperlink{eL01.54-56}{\color{Ochre}}}{विषुवतः उत्तरेण यावानक्षस्तावत्सु भागेषु खगोलोत्तरस्वस्तिकादुपरि वेधं कारयेत् , दक्षिणतश्च तावत्येवान्तरे [अधः] वेधः\Dn{} पूर्ववेधाभ्यामयःशलाकां निष्कास्य स्वदेशाक्षभागप्रमाणपरिकल्पितवेधयोः प्रवेशयेत्\Dn{} \LeafS{243}एवं स्वविषयाक्षप्रमाणेनावस्थितो गोलः, तत्र सर्वमेव प्रदर्शयेत्\Dn{}}
\Or{\AtKey{oL01.57-61}}{\hyperlink{eL01.57-61}{\color{Ochre}}}{अथ खगोलप्रमाणमेवान्यद्वृत्तमुभयतश्चक्रार्धान्तरकृतवेधमुत्तरतो निर्गतायःशलाकाग्रं प्रवेशयेत्\Dn{} द्वितीयवेधं दक्षिणतो निर्गतायःशलाकाग्रं प्रवेशयेत्\Dn{} तत्र तन्निश्चलं निधाय, तस्य पूर्वापरस्वस्तिकसम्पाते पूर्ववत्तिर्यग्भेदेन पूर्वापरस्वस्तिकयोर्निश्चलं तन्मण्डलं निदध्यात्\Dn{} तदुन्मण्डलमित्याचक्षते\Dn{} सर्वाण्येव वृत्तानि षष्टिशतत्रयभागाङ्कितानि कारयेत्\Dn{}}
\Or{\AtKey{oL01.62-65}}{\hyperlink{eL01.62-65}{\color{Ochre}}}{अन्ये पुनः समायामवनौ खगोलार्धप्रमाणमवटं खात्वा तत्र यथा क्षितिजमण्डलमुपरि भवति तथार्धनिमग्नं खगोलं निधाय दर्शयन्ति\Dn{} एवमयं काष्ठमयो गोलः क्रियते\Dn{} काष्ठासम्भवे परिपक्वाल्पसुषिरश्लक्ष्णवंशशलाकावृत्तैर्वा गोलः क्रियते\Dn{} एवं गोलं बध्वा सर्वमेवावशेषं शास्त्रे व्याख्यायते\Dn{}}
\Or{\AtKey{oL01.66}}{\hyperlink{eL01.66}{\color{Ochre}}}{तत्र आदित एव तावदपक्रममण्डलमाह—}
\VerseAs{\AtKey{oL01.67}}{मेषादेः कन्यान्तं सममुदगपमण्डलार्धमपयातम्\Dn{}\\\relax तौल्यादेर्मीनान्तं शेषार्धं दक्षिणेनैव\DDn\,१\DDn{}}
\Or{\AtKey{oL01.68-70}}{\hyperlink{eL01.68-70}{\color{Ochre}}}{मेषादेः मेषस्य आदिः मेषादिः, तस्मान् मेषादेः; कन्यान्तम् अन्तं पर्यवसानं, कन्याया अन्तं कन्यान्तम्; मेषादेरारभ्य यावत् कन्यान्तम्\Dn{} समं तुल्यम्\Dn{} उदक् उत्तरेण\Dn{} अपमण्डलार्धम्\Dn{} अपमण्डलस्यापक्रममण्डलस्य अर्धम्, अपक्रममण्डलार्धम्\Dn{} अपयातं तिर्यग्व्यवस्थितम्\Dn{}}
\Or{\AtKey{oL01.74-78}}{\hyperlink{eL01.74-78}{\color{Ochre}}}{तौल्यादेः तौलिन आदिः तौल्यादिः, तस्मात् तौल्यादेः, मीनस्यान्तं मीनान्तं; तौल्यादेदारभ्य यावन्मीनान्तम्\Dn{} शेषार्धं शेषं च तदर्धं च शेषार्धम्, अथवा शेषस्य ज्योतिश्चक्रस्य अपमण्डलसंज्ञितस्य अर्धं शेषार्धम्\Dn{} तद् दक्षिणेन, दक्षिणदिग्भागेन तदर्धम्\Dn{} ‘एव’शब्दः आर्यापूरणार्थं प्रतिपादितः\Dn{} अथवा एवमर्धमात्रमपि पश्चार्धे प्रदर्शयति, यथा उत्तरेण सममपक्रममण्डलं तिर्यग् व्यवस्थितम् , एवमत्रापि दक्षिणेन तस्यैवापक्रममण्डलस्यार्धं तिर्यगेवावतिष्ठत इति\Dn{}}
\Or{\AtKey{oL01.79}}{\hyperlink{eL01.79}{\color{Ochre}}}{\LeafS{244}अत्र विनापि ‘सम’शब्देन षड्राशिप्रमाणाभिधानात् उदग्दक्षिणापक्रममण्डलार्धसमत्वं गम्यते, समग्रहणमतिरिच्यते\Dn{}}
\Or{\AtKey{oL01.80-81}}{\hyperlink{eL01.80-81}{\color{Ochre}}}{नातिरिच्यते—प्रतिदेशमक्षविशेषाद्राशीनामुदयकाला विषमा उपलक्ष्यन्ते, तेन समशब्दादृते विषमप्रमाणानां राशीनां ग्रहणं स्यात् , ततश्चाक्षविशेषान्मेषादीनामपक्रमज्याः प्रतिदेशं भिन्नप्रमाणाः स्युः\Dn{} ‘सम’शब्दे पुनः क्रियमाणे तुल्यप्रमाणराशिग्रहणं सिद्धम्, यस्मात् सर्व एव राशिर्ज्योतिश्चक्रद्वादशभागः, स च त्रिंशत्त्रिंशद्भागप्रमाण इति\Dn{}}
\Or{\AtKey{oL01.82-84}}{\hyperlink{eL01.82-84}{\color{Ochre}}}{एवमपक्रममण्डलं विषुवत उत्तरेण मेषादेः कन्यान्तं तिर्यगवतिष्ठते\Dn{} तदेव तौल्यादेर्मीनान्तं दक्षिणेन विषुवतस्तथैवावतिष्ठते\Dn{} कथमिदमनुक्तं गम्यते विषुवत इति\Dn{}}
\Or{\AtKey{oL01.85-90}}{\hyperlink{eL01.85-90}{\color{Ochre}}}{नैष दोषः\Dn{} उदग्दक्षिणेनेति ब्रुवन्नाचार्यः सिद्धमेव विषुवन्मण्डलं प्रदर्शयति\Dn{} अन्यथा ह्युदग्दक्षिणेनेति, एतदनर्थकं स्यात्\Dn{} उदग्दक्षिणशब्दौ च दिग्वाचिनौ, दिग् व्यवस्थापेक्षया भवति\Dn{} अतः पूर्वं विषुवन्मण्डलं बध्वा ततोऽपक्रममण्डलं बध्यते\Dn{} सर्वाण्येव मण्डलानि षष्टिशतत्रयाङ्कितानि क्रियन्ते, यस्मात् षष्टिशतत्रयांशं ज्योतिश्चक्रम्\DDn\,१\DDn{}}
\OrVerse{o-s70}{श्लोकः २}{अपमण्डलचारिणः}
\Or{\AtKey{oL02.1}}{\hyperlink{eL02.1}{\color{Ochre}}}{तस्मिंश्चापक्रममण्डले के भ्रमन्तीत्याह—}
\VerseAs{\AtKey{oL02.2}}{ताराग्रहेन्दुपाता भ्रमन्त्यजस्रमपमण्डलेऽर्कश्च\Dn{}\\\relax अर्काच्च मण्डलार्धे भ्रमति हि तस्मिन् क्षितिच्छाया\DDn\,२\DDn{}}
\Or{\AtKey{oL02.3-4}}{\hyperlink{eL02.3-4}{\color{Ochre}}}{ताराग्रहाः भौमबुधबृहस्पतिशुक्रशनैश्चराः, ताराग्रहेन्दुपाताः भ्रमन्त्यजस्रम् अव्यवच्छेदेन, अपमण्डले अपक्रममण्डले, अर्कश्च न केवलमेते ताराग्रहेन्दुपाताः अपमण्डले भ्रमन्ति, अर्कश्च\Dn{} तत्र अपमण्डले अजस्रमर्कश्च भ्रमति\Dn{} अर्काच्च मण्डलार्धे अर्कात् पुनर्मण्डलार्धे षड्राश्यन्तरे, भ्रमति हि तस्मिन् तत्र मण्डलार्धे, भूच्छाया\Dn{} यथा स्तम्भादीनां प्रदीपवशात् छाया भ्रमति, एवं भुवोऽप्यर्कवशात्, न केवलं ताराग्रहेन्दुपाता इति\Dn{}}
\Or{\AtKey{oL02.7-9}}{\hyperlink{eL02.7-9}{\color{Ochre}}}{\LeafS{245}पातानामपक्रममण्डले गतिरुक्ता\Dn{} तत् किमिदानीमर्कान्मण्डलार्धे भूच्छाया भ्रमतीत्युच्यते\Dn{} न च भूच्छायाव्यतिरिक्तः पातोऽस्ति चन्द्रमसः\Dn{}}
\Or{\AtKey{oL02.10-13}}{\hyperlink{eL02.10-13}{\color{Ochre}}}{नैष दोषः\Dn{} सर्वेषामेव ताराग्रहाणां ये पातास्ते अपक्रममण्डले भ्रमन्ति\Dn{} चन्द्रमसः पुनः पात अर्कान्मण्डलार्धेऽपक्रममण्डले भ्रमतीत्येतदेवार्थम्\Dn{} ‘अर्काच्च मण्डलार्धे भ्रमति हि तस्मिन् क्षितिच्छाये’ति कथयति\Dn{}}
\Or{\AtKey{oL02.14}}{\hyperlink{eL02.14}{\color{Ochre}}}{ननु च बुधादीनां ये पातास्ते निश्चलास्तेषां निश्चलानां कथमपक्रममण्डलगतिरुच्यते ? न ते निश्चलाः, ‘नवराषह गत्वांशकान् प्रथमपाताः’ इत्यत्र ‘गत्वा’-शब्देन तेषां गत्युपदेशात्\Dn{}}
\Or{\AtKey{oL02.15-17}}{\hyperlink{eL02.15-17}{\color{Ochre}}}{‘ताराग्रहेन्दुपाता’ इतीयमार्या किमर्थमारभ्यते ? ताराग्रहादीनां गतिरपक्रममण्डले विज्ञायते\Dn{} उक्तं च ‘भापक्रमो ग्रहांशाः’ इति सर्वे[षां गतिमता]मेते अपक्रमभागा इति\Dn{} यदि च गीतिकोक्तमप्यत्र पुनरुच्यते, तदा तर्हि बह्वत्राभिधेयमिति\Dn{} अथवा रवेश्चक्रार्धे भूच्छाया भ्रमतीत्येतत् प्रदर्शयितव्यं स्यात्, तच्च न प्रदेशान्तरप्रदर्शितत्वात्\Dn{} ‘भूरविविवरं विभजेत्’ इत्यत्र प्रदीपच्छायोपपत्या भूच्छायानयनमुपदिशेत्\Dn{}}
\Or{\AtKey{oL02.20-21}}{\hyperlink{eL02.20-21}{\color{Ochre}}}{रवेश्चक्रार्धे भूच्छाया भ्रमतीत्येतत् प्रदर्शयति, यतो हि शङ्को ऋजुस्थितस्य प्रदीपस्य तदृजुप्रवृत्तच्छाया\Dn{} तस्मादियमार्याऽऽरब्धव्या इति\DDn\,२\DDn{}}
\OrVerse{o-s71}{श्लोकः ३}{विक्षेपः}
\Or{\AtKey{oL03.1}}{\hyperlink{eL03.1}{\color{Ochre}}}{ग्रहाणां विक्षेपमण्डलप्रदर्शनायाह—}
\VerseAs{\AtKey{oL03.2}}{अपमण्डलस्य चन्द्रः पाताद् यात्युत्तरेण दक्षिणतः\Dn{}\\\relax कुजगुरुकोणाश्चैवं शीघ्रोच्चेनापि बुधशुक्रौ\DDn\,३\DDn{}}
\Or{\AtKey{oL03.3-8}}{\hyperlink{eL03.3-8}{\color{Ochre}}}{अपमण्डलस्य\Dn{} अपमण्डलम् अपक्रममण्डलम्\Dn{} अपक्रममण्डलस्य चन्द्रः\Dn{} अपमण्डलसंबन्धी चन्द्रः ‘अपमण्डलस्य चन्द्र’ इत्युच्यते\Dn{} अपमण्डलसंस्थितो वा चन्द्रः अपमण्डलस्य चन्द्रः, यथा— कुसूलस्य व्रीहयः\Dn{} अथवा अधिकरणार्थेयं षष्ठी, यतो ह्येकशतं षष्ठ्यर्थाः, अपमण्डले चन्द्र इत्येतस्मिन्नर्थे\Dn{}}
\Or{\AtKey{oL03.9-11}}{\hyperlink{eL03.9-11}{\color{Ochre}}}{स अपमण्डलव्यवस्थितश्चन्द्रः पाताद् याति गच्छति\Dn{} पातशब्देन चन्द्रमसो विक्षेपापक्रममण्डलयोः संयोगोऽभिधीयते\Dn{} \LeafS{246}तस्य च संयोगस्य प्रतिक्षणं गतिमत्त्वात् , सा गतिः पातशब्देनाभिधीयते, उपचारात्\Dn{}}
\Or{\AtKey{oL03.12-14}}{\hyperlink{eL03.12-14}{\color{Ochre}}}{अतः स गतिसंज्ञितः पातः यस्मिन् राशौ यावतिथे भागे वर्तते तस्मिन् राशौ तावतिथे भागे अपक्रममण्डलप्रमाणमेवान्यन्मण्डलं तस्मिन् बध्वा द्वितीयमर्धं चक्रार्धान्तरे तथैव बध्नीयात् यथा तदपक्रममण्डलादुत्तरेणावतिष्ठते तस्य [प्रथममर्धं], यथा द्वितीयमर्धं वा दक्षिणेनोपलक्ष्यते\Dn{} एवं च प्रथमपातादपक्रममण्डलस्योत्तरेण विक्षेपमण्डलं, द्वितीयपाताच्च दक्षिणेन, उभयत्र चक्रचतुर्भागान्तरे यथार्धपञ्चमा भागास्तस्य चापक्रममण्डलस्यान्तरे भवन्ति तथा बध्नीयाद् विक्षेपमण्डलम्\Dn{} तस्मिंश्चन्द्रमा भ्रमति\Dn{} विषुवत उत्तरेण दक्षिणेन वा तदपक्रममण्डलम्\Dn{} तस्मादपक्रममण्डलादुत्तरेण दक्षिणेन वा विक्षेपमण्डलं प्रदर्शयेत्\Dn{}}
\Or{\AtKey{oL03.17}}{\hyperlink{eL03.17}{\color{Ochre}}}{चन्द्रस्य च विक्षेपमण्डलव्यवस्थितस्य विषुवतश्चान्तरानयने इयं युक्तिः— स्फुटचन्द्रमसो भुजज्यया त्रैराशिकम्— यदि व्यासार्धतुल्यया भुजज्यया चतुर्विंशत्यपक्रमभागज्या लभ्यते ततश्चन्द्रभुजज्यया का इति, अपक्रमभागज्या लभ्यते\Dn{}}
\Or{\AtKey{oL03.18-19}}{\hyperlink{eL03.18-19}{\color{Ochre}}}{ततः पातादपक्रममण्डलव्यवस्थितश्चन्द्रो दक्षिणेनोत्तरेण वा यातीत्युक्तवान्\Dn{} पातावधि परिज्ञानाय स्फुटचन्द्रमसः पातो विशोध्यते, तत्र विशेषस्य या ज्या तया त्रैराशिकम्— यदि व्यासार्धज्यया चन्द्रविक्षेपभागज्या लभ्यते अनयेष्टज्यया का इति, इष्टविक्षेपज्या लभ्यते\Dn{}}
\Or{\AtKey{oL03.20-24}}{\hyperlink{eL03.20-24}{\color{Ochre}}}{तयोर्विक्षेपापक्रमज्ययोः काष्ठीकृतयोस्तुल्यदिक्कयोर्योगः, यस्मादपक्रममण्डलात्परतश्चन्द्रो वर्तते\Dn{} भिन्नदिक्कयोर्विशेषः, यस्मादारादपक्रममण्डला[द् विक्षेपमण्डलं] चन्द्रश्च\Dn{} गोले यथार्थं प्रदर्शयेत्\Dn{} योगविश्लेषभागानां या ज्या तावदन्तरं विषुवतश्चन्द्रमसश्च\Dn{} ज्याप्रमाणेन काष्ठप्रमाणमुक्तम्\Dn{}}
\Or{\AtKey{oL03.25-28}}{\hyperlink{eL03.25-28}{\color{Ochre}}}{कुजगुरुकोणाश्चैवं भौमबृहस्पतिशनैश्चराश्च\Dn{} यथा चन्द्रः स्वस्मात् पातादुत्तरेण दक्षिणेन वा अपक्रममण्डलस्थितो याति, एवमेव कुजगुरुकोणाः\Dn{} \LeafS{247}एतेषां विक्षेपमण्डलानि विक्षेपापक्रमयोगविशेषयुक्तयश्चन्द्रवत् प्रतिपत्तव्याः\Dn{} चकार एतदेवार्थं समुच्चिनोति\Dn{}}
\Or{\AtKey{oL03.29-32}}{\hyperlink{eL03.29-32}{\color{Ochre}}}{शीघ्रोच्चेनापि बुधशुक्रौ\Dn{} शीघ्रोद्भूतेन बुधशुक्रौ पाताद् विक्षेपमण्डलयोर्भ्रमतः\Dn{} एतयोः शीघ्रोच्चावपक्रममण्डले पातभागप्रमाणगती भवतः\Dn{} पातभा[गात् तत्तत्प्रदेशे] विक्षेपमण्डले बध्नीयात्\Dn{}}
\Or{\AtKey{oL03.33-35}}{\hyperlink{eL03.33-35}{\color{Ochre}}}{[एवं तर्हि] एतयोरपक्रमपरिज्ञानमपि शीघ्रोच्चादेव\Dn{} कुतः ? अपक्रममण्डलात् पाताद् विक्षेपं ब्रुवता तदुच्चयोरपक्रममण्डलस्थितिः प्रदर्शिता भवति, यतोऽपक्रममण्डलस्थितो विक्षेपमण्डले प्रवर्तते\Dn{} [ते]न सम्यगिदमवगम्यते— एतयोरपक्रममपि शीघ्रोच्चादिति\Dn{}}
\Or{\AtKey{oL03.36-38}}{\hyperlink{eL03.36-38}{\color{Ochre}}}{कुतः विक्षेपस्यैव केवलस्य ? ‘शीघ्रोच्चेनापि बुधशुक्रा’विति शीघ्रोच्चात् पातप्रवृत्तादेतयोर्विक्षेपपरिज्ञानमुच्यते, नापमपरिज्ञानम्\Dn{} अतः स्वत ए[वै]तयोरपक्रमानयनं शीघ्रोच्चात्\Dn{} एवमपि अपक्रममण्डलस्थितावेतौ विक्षेपमण्डले प्रतर्तते इत्येत[दुपप]न्नमेव\Dn{}}
\Or{\AtKey{oL03.39}}{\hyperlink{eL03.39}{\color{Ochre}}}{एतत् कुतः विक्षेपपरिज्ञानमात्रमेवैतयोः ? उपायान्तरेण विक्षिप्तं पुनः स्वत एवापमण्डलात् प्रत्यक्षेणोपदिष्टं, चन्द्रविक्षेपप्रदर्शितमेवार्थविशेषं संभावयति\Dn{} सर्वेषामेव विक्षेपोऽपक्रममण्डलादुत्तरेण दक्षिणेन च\Dn{} [पातात्] चक्रचतुर्भागान्तरे यथोक्ता [विक्षे]पभागाः विक्षेपापक्रममण्डलयोरन्तरे यथावतिष्ठन्ते तथा प्रदर्श्यन्ते\Dn{}}
\Or{\AtKey{oL03.42-45}}{\hyperlink{eL03.42-45}{\color{Ochre}}}{‘अपमण्डलस्य चन्द्रः पाताद्याती’त्येतदपि गीतिकासूपदिष्ट[पातानुसारेणाव]धेयम्\Dn{} शशी विक्षेपमण्डलस्थितपातात्प्रभृति विक्षेपमण्डले प्रवर्तते, इत्येतदनुक्तं न गम्यते\Dn{} ‘शीघ्रोच्चेनापि बुधशुक्रा’वित्ये[तदपि]वक्तव्यम्\Dn{} अतोऽवश्यमेतदार्यासूत्रं वक्तव्यम्\DDn\,३\DDn{}}
\OrVerse{o-s72}{श्लोकः ४}{दृश्यांशाः}
\Or{\AtKey{oL04.1}}{\hyperlink{eL04.1}{\color{Ochre}}}{ग्रहाणामुदयास्तमयपरिज्ञानायादित्यग्रहान्तरभागानाह—}
\VerseAs{\AtKey{oL04.2}}{चन्द्रोंऽशैर्द्वादशभिरविक्षिप्तोऽर्कान्तरस्थितो दृश्यः\Dn{}\\\relax नवभिर्भृगुर्भृगोस्तैर्द्व्यधिकैर्द्व्यधिकैर्यथा श्लक्ष्णाः\DDn\,४\DDn{}}
\Or{\AtKey{oL04.3-8}}{\hyperlink{eL04.3-8}{\color{Ochre}}}{\LeafS{248}चन्द्रोंऽशैर्द्वादशभिः\Dn{} अयमंशशब्दः सामान्येन विभागमात्रवाची\Dn{} तेन “सामान्यचोदनाश्च विशेषेऽवतिष्ठन्त” इति अंशविशेषेष्ववस्थाप्यन्ते\Dn{} विशेषश्च कालांशता\Dn{} एते कालविभागाः\Dn{} ते कालभागा उच्यन्ते\Dn{} “प्राणेनैति कलां भम्” इत्युक्तम्\Dn{} तेनोच्छ्वासप्राणस्य लिप्तासंज्ञात्वम्\Dn{} ततः प्राणानां सप्तशतस्य विंशत्यधिकस्य [७२०] द्वादश भागाः, घटिकाद्वयमित्यर्थः\Dn{} यतो घटिकाद्वयस्य प्राणाः सप्तशतानि विंशत्यधिकानि [७२०]\Dn{}}
\Or{\AtKey{oL04.13-17}}{\hyperlink{eL04.13-17}{\color{Ochre}}}{अथवा सूर्यात् पश्चात् प्राग्वा कालेनान्तरितो ग्रहो यस्माद् [दृश्यस्तस्मात्] कालांशत्वम्\Dn{} एवं कालभागैर्द्वादशभिरन्तरितश्चन्द्रः\Dn{} अविक्षिप्तः, न विक्षिप्तः अविक्षिप्तः\Dn{} अर्कान्तरस्थितः\Dn{} अर्कादन्तरम् अर्कान्तरं, तस्मिन् अर्कान्तरे द्वादशकालांश-प्रमाणेन अविक्षिप्तो व्यवस्थितः, नभसि व्यपेताभ्रतमसि लक्ष्यते\Dn{}}
\Or{\AtKey{oL04.18-20}}{\hyperlink{eL04.18-20}{\color{Ochre}}}{यदा पुनरसौ विक्षिप्तः घटिकाद्वयादूनाधिके काले दृश्यते, यस्मादर्कादुत्तरेण विक्षिप्तश्चन्द्रो गोलस्योत्तरोन्नतत्वात् ऊनेऽपि घटिकाद्वये काले दृश्यते, दक्षिणविक्षिप्तश्चोन्नतत्वाद् गोलस्य दक्षिणेन घटिकाद्वयाधिककाले दृश्यते\Dn{} तस्मादुक्तमविक्षिप्त इति\Dn{} तस्माद् विक्षेपकर्मकृत्वैतदन्तरमालोच्यते\Dn{}}
\Or{\AtKey{oL04.21-23}}{\hyperlink{eL04.21-23}{\color{Ochre}}}{नवभिर्भृगुः\Dn{} तथैव कालभागैर्नवभिरर्कान्तरस्थित अविक्षिप्तो भृगुः दृश्यते\Dn{} नवभिः कालभागैर्विक्षिप्तस्य विक्षेपकर्म चन्द्रवदेव\Dn{} भृगोस्तैः\Dn{} भृगोः शुक्रस्य ये भागाः\Dn{} नवभिर्भृगुः तैर्द्व्यधिकैर्द्व्यधिकैरित्येतावता सिद्धे पुनर्भृगुग्रहणं कुर्वन्नाचार्यो ज्ञापयति~— भृगोरियं काष्ठभागा नवेति, तेभ्य एव नवभ्यो गुर्वाद्यन्तरभागप्रतिपत्तिः\Dn{} अन्यथा हि अयं भृगुरतो न्यूनेष्वपि त्रिषु चतुर्षु वान्तरितो वक्रकाले उदयास्तमयौ कुर्वन् लक्ष्यत इत्येतत् पुनर्भृगुग्रहणम्\Dn{}}
\Or{\AtKey{oL04.28-29}}{\hyperlink{eL04.28-29}{\color{Ochre}}}{तैर्द्व्यधिकै-र्द्व्यधिकैरिति वीप्साग्रहणं च भागद्वयानन्तरग्रहणार्थम्\Dn{} अन्यथा हि सर्वेषामेव नवैव भागाः स्युः\Dn{}}
\Or{\AtKey{oL04.30-32}}{\hyperlink{eL04.30-32}{\color{Ochre}}}{यथा श्लक्ष्णाः\Dn{} एते ग्रहाः श्लक्ष्णाः परिहीयमानशरीराः प्रतिपादितास्तथा द्व्यधिकैर्द्व्यधिकैरर्कान्तरस्थिता अविक्षिप्तास्सन्तो दृश्यन्ते\Dn{} उक्तश्चैषां यथाश्लक्ष्णक्रमः—}
\VerseQs{\AtKey{oL04.33}}{\LeafS{249}भृगुगुरुबुधशनिभौमाः शशि-ङ-ञ-ण-न-मांशकाः\Dn{}}
\Or{\AtKey{oL04.34-35}}{\hyperlink{eL04.34-35}{\color{Ochre}}}{इति\Dn{} भृगोर्भागैर्द्व्यधिकैर्बृहस्पतिर्दृश्यते षड्भागोनघटिकाद्वयेन, तैर्द्व्यधिकैर्बृहस्पतेस्त्रयोदशभिः षड्भागोत्तरघटिकाद्वयेन बुधः, बुधभागैर्द्व्यधिकैः शनैश्चरः सार्धेन घटिकाद्वयेन, शनैश्चरभागैर्द्व्यधिकैर्भौमः षड्भागोनघटिकात्रयेण, एतावद्भिः कालभागैरन्तरिता दृश्यन्ते इति उक्तम्\Dn{}}
\Or{\AtKey{oL04.36-39}}{\hyperlink{eL04.36-39}{\color{Ochre}}}{अदर्शनं पुनरेषां कथमवगम्यते ? केचित् तावदाहुः—एतावद्भिरेव भागैः\Dn{} कुतः ? तुल्यता संहितायाम्\Dn{} अर्कान्तरस्थितो दृश्योऽदृश्यश्च\Dn{} कथमेतावद्भिरेव भागैर्दृश्योऽदृश्यश्च ? यदाऽर्कान्निष्क्रामति ग्रहस्तदा तावद्भिरेव दृश्यते, यदा स एवार्कं प्रविशति तदा [तावद्भि]रेवान्तरितो न दृश्यते\Dn{}}
\Or{\AtKey{oL04.40-42}}{\hyperlink{eL04.40-42}{\color{Ochre}}}{एतच्च [न]— यावता निष्क्रामतः प्रविशतो वा ग्रहस्य तुल्यमिदमन्तरं, तेन दृश्येन वा ग्रहेण भवितव्यमदृश्येन वा\Dn{} स तावदिष्टकालांशकैर्दृश्य एवोपलभ्यते\Dn{} तस्मात् तुल्यसंहिताव्याख्यानमसदिति\Dn{}}
\Or{\AtKey{oL04.43-44}}{\hyperlink{eL04.43-44}{\color{Ochre}}}{कथं तर्हि ? उच्यते— एतावद्भिरेव भागैरर्कान्तरस्थितो निष्क्रामत् प्रविशद् वा दृश्यते\Dn{} ऊनैरतोऽदृश्यत इत्यर्थादवगम्यते, अधिकैः पुनर्नितरां दृश्यत इत्येतदशास्त्रज्ञोऽपि जानाति\Dn{}}
\Or{\AtKey{oL04.45-47}}{\hyperlink{eL04.45-47}{\color{Ochre}}}{कालानयनं पुनरत्र देशान्तराक्षविशेषराश्युदयप्रमाणैः परिकल्प्यते\Dn{} तद्यथा—यदि त्रिंशता स्वदेशराश्युदयकालो लभ्यते तदेदानीं निष्पन्नार्कग्रहान्तरभागैः क इति, कालो लभ्यते\Dn{} स यद्यभीष्टग्रहान्तरकालेन तुल्यस्तदासौ ग्रहो दृश्यते, ऊनेऽस्तं गतः, अधिके नितरां दृश्यते\Dn{}}
\Or{\AtKey{oL04.48-49}}{\hyperlink{eL04.48-49}{\color{Ochre}}}{अथवा स्वदेशराश्युदयेन त्रिंशता च त्रैराशिकं कृत्वा सर्वराशिष्वन्तरभागानयनम्—यदि राश्युदयकालेन त्रिंशद्भागा लभ्यन्ते तदेष्टग्रहान्तराभिहितकालेन कियन्त इति सर्वराशिष्वन्तरभागा लभ्यन्ते\Dn{} तैर्वा सकृत्सिद्धैरेवान्तरभागैरिष्टदेशे ग्रहस्य दर्शनं वक्तव्यम्\Dn{}}
\Or{\AtKey{oL04.50-51}}{\hyperlink{eL04.50-51}{\color{Ochre}}}{ग्रहाणां पूर्वोदयास्तमययोरिदं कर्म\Dn{} अपरोदयास्तमययोस्तत्सप्तमराश्युदयकालेनैतत् परिकल्पनम् , यस्मादुदयराशिवशादेवास्तं राशयो गच्छन्ति\DDn\,४\DDn{}}
\OrVerse{o-s73}{श्लोकः ५}{स्वच्छाया}
\Or{\AtKey{oL05.1}}{\hyperlink{eL05.1}{\color{Ochre}}}{\LeafS{250}धरित्रीग्रहनक्षत्रताराणां प्रकाशहेतुप्रदर्शनायाह—}
\VerseAs{\AtKey{oL05.2}}{भूग्रहभानां गोलार्धानि स्वच्छायया विवर्णानि\Dn{}\\\relax अर्धानि यथासारं सूर्याभिमुखानि दीप्यन्ते\DDn\,५\DDn{}}
\Or{\AtKey{oL05.3-6}}{\hyperlink{eL05.3-6}{\color{Ochre}}}{भूः पृथिवी\Dn{} ग्रहाः सूर्यादयः\Dn{} भानि ज्योतींषि नक्षत्राणि\Dn{} भूश्च ग्रहाश्च भानि च भूग्रहभानि, तेषां भूग्रहभानाम्\Dn{} गोलार्धानि\Dn{} धरित्र्यादीनां शरीराणि गोलशब्देनोच्यन्ते\Dn{} अतस्तेषां गोलानामर्धानि गोलाकारशरीरार्धानीति यावत्\Dn{}}
\Or{\AtKey{oL05.10}}{\hyperlink{eL05.10}{\color{Ochre}}}{कथमेते ग्रहादयो गोलाकारशरीराणि प्रतिपद्यन्ते ? भुवं तावद् अन्ये शकटाकारां दर्पणवृत्ताकारां च मन्यन्ते\Dn{} नैतदेवम्\Dn{} यथा गोलाकारा भूः प्रतिपद्यते तथोत्तरतो वक्ष्यामि\Dn{}}
\Or{\AtKey{oL05.13-14}}{\hyperlink{eL05.13-14}{\color{Ochre}}}{कथं पुनरत्रामी ग्रहाः गोलाकाराः प्रतिपद्यन्ते ? अथ च दर्पणवृत्ताकारौ सूर्याचन्द्रमसौ लक्ष्येते, एवमन्येऽपि\Dn{} अन्यच्च— स्थित्यर्धादिपरिलेखनप्रक्रिया च गोलाकारशरीरेषु न घटते\Dn{}}
\Or{\AtKey{oL05.15-17}}{\hyperlink{eL05.15-17}{\color{Ochre}}}{नैतदस्ति\Dn{} एते ग्रहादयो गोलशरीरा अपि सन्तो दूरदेशवर्तित्वाद् दर्पणवृत्ताकारा उपलक्ष्यन्ते\Dn{} या स्थित्यर्धादिपरिलेखनप्रक्रिया सा दृग्विषया, तस्या दृग्विषयत्वाद्यथादर्शनगतान्येव बिम्बसंस्थानान्यङ्गीकृत्याचार्येणोक्तम्\Dn{} अथवा गोलाकारेष्वपि स्थित्यर्धाद्युपपत्तिः शक्यते वक्तुम्\Dn{} यस्माद् विक्षेपादयो बिम्बमध्यात्प्रवृत्तास्तावज्ज्ञात्वा गोलकानां बिम्बार्धं दर्पणवृत्ताकार इव यथा भ्रमन् निष्पादितः समुद्गतस्तस्या उदरं दर्पणवृत्ताकारमेवोपलक्ष्यते, तस्माद् गोलाकारादपि स्थित्यर्धाद्युपपत्तिसिद्धिश्च\Dn{}}
\Or{\AtKey{oL05.20-22}}{\hyperlink{eL05.20-22}{\color{Ochre}}}{अतः परमार्थत एव गोलाकाराः, अन्यथा हि चन्द्रमसः सितक्षयवृद्धी दर्पणवृत्ताकारे बिम्बे न संवदेते\Dn{} तस्माद् गोलाकारशरीरा एते\Dn{} उक्तं च—}
\VerseQs{\AtKey{oL05.23}}{सूर्योऽग्निमयो गोलश्चन्द्रोऽम्बुमयः स्वभावतः स्वच्छः\Dn{} इति\Dn{}}
\Or{\AtKey{oL05.24-26}}{\hyperlink{eL05.24-26}{\color{Ochre}}}{स्वच्छायया विवर्णानि\Dn{} स्वा च्छाया स्वच्छाया, तया स्वच्छायया अर्धान्येषां [विवर्णानि\Dn{} नान्यत्कारण]मस्ति वैवर्ण्यस्य\Dn{} \LeafS{251}यथा घटस्यातपस्थस्य एकं पार्श्वं स्वच्छाययैव विवर्णम्, एवमत्रापि\Dn{} या[न्यर्धानि] प्रकाशन्ते तानि सूर्याभिमुखानि\Dn{} अर्धानि\Dn{} तेषां गोलानामर्धानि, यावन्त्यवशिष्टानि स्वच्छायावैवर्ण्यानि व्यतिरिक्तानि\Dn{} यथासारम्\Dn{} अल्पानामल्पानि, महतां महान्ति\Dn{} सूर्याभिमुखानि, आदित्याभिमुखानि\Dn{} दीप्यन्ते चकासन्ति\Dn{}}
\Or{\AtKey{oL05.34-35}}{\hyperlink{eL05.34-35}{\color{Ochre}}}{यद्यर्धानि ग्रहाणां सूर्याभिमुखानि चकासन्ति तदा किमिति चन्द्रमसोऽर्धबिम्बं सर्वदा न चकास्ति ? चकास्त्येव\Dn{} किमिति नोपलभ्यते ? उच्यते— अमावास्यायां चन्द्रमस उपरि आदित्यः तदा तस्य चन्द्रमस उपरि यद् बिम्बार्धं तदशेषमवभासयति\Dn{} चन्द्रस्यामावास्योपलक्षितोपरिबिम्बकेन्द्राद् यथा यथा पश्चादादित्योऽवलम्बते तथा तथा बिम्बकेन्द्रमप्यपरतोऽवलम्बते\Dn{} तत्केन्द्रवशाच्चन्द्रमसो बिम्बार्धं यावदेवामावास्योपलक्षितं बिम्बपरिध्यर्धावधेरवलम्बते तावच्चन्द्रमसो बिम्बमस्माभिरुपलक्ष्यते\Dn{} शेषमुपरिस्थितत्वान्नोपलक्ष्यते\Dn{} सूर्याभिमुखमपि सवितृकरा[च्छादितमपि न दृश्यते]\Dn{}}
\Or{\AtKey{oL05.40-42}}{\hyperlink{eL05.40-42}{\color{Ochre}}}{तस्माद् यावद्यावच्चन्द्रमसो बिम्बं सवितृबिम्बात् श्लक्ष्णमवलम्बते तावान् स्वच्छश्चन्द्रमसः शुक्ल उपलक्ष्यते\Dn{} तेन चामी ज्योत्स्नावितानावभासिनश्चन्द्रकराः\Dn{} तेन तर्हि सवितृमरीचयस्तु स[लिल]मये स्वभावादेव [स्वच्छ]चन्द्रबिम्बे सम्मूर्च्छिता नैशं ध्वान्तमवध्वंसयन्ति, यथा दर्पणे जले वा दिवसकराः सम्मूर्च्छितास्सन्तो गृहान्तर्गतं तमः क्षपयन्ति\Dn{}}
\Or{\AtKey{oL05.43-44}}{\hyperlink{eL05.43-44}{\color{Ochre}}}{अन्यच्च—यो यश्चन्द्रबिम्बप्रदेशः सवितृमार्ग ऋजुत्वेन व्यवस्थितः स एव शृङ्गोन्नतावुपलभ्यते, नेतरः\Dn{} तथा च तज्जिज्ञासवः कर्म कुर्वन्ति\Dn{}}
\Or{\AtKey{oL05.45-48}}{\hyperlink{eL05.45-48}{\color{Ochre}}}{तद्यथा— शुक्लप्रतिपदादिषु सूर्यार्धास्तमयकालिकौ सूर्याचन्द्रमसौ कृत्वा सूर्योनचन्द्रोत्क्रमज्या गृह्यते\Dn{} सा यस्मात् प्रतिदिवसमुपचीयमाना, चन्द्रमसः शुक्लमुपचीयते\Dn{} उत्क्रमज्या चोपचीयमानप्रमाणा\Dn{} तेन तयोत्क्रमज्यया त्रैराशिकम्—यदि व्यासार्धतुल्यया उत्क्रमज्यया स्फुटचन्द्रबिम्बार्धमुपलभ्यते, तदाऽनयोत्क्रमज्यया कियदिति, तत्कालसितमानं लभ्यते\Dn{}}
\Or{\AtKey{oL05.49-51}}{\hyperlink{eL05.49-51}{\color{Ochre}}}{शुक्लाष्टम्याः परतो या सितवृद्धिः सा क्रमज्यावशादुपचीयमाना लक्ष्यत इति क्रमज्या गृह्यते\Dn{} ताः क्रमज्याः पूर्वोपचितव्यासार्धज्यासु प्रक्षिप्य त्रैराशिकं क्रियते\Dn{} अथवा— ताभिरेव क्रमज्याभिश्चन्द्रबिम्बार्धेन त्रैराशिकं कृत्वा यल्लब्धं चन्द्रबिम्बार्धे प्रक्षिप्तं सितमानं भवति\Dn{}}
\Or{\AtKey{oL05.52-53}}{\hyperlink{eL05.52-53}{\color{Ochre}}}{\LeafS{252}शुक्लप्रतिपदादिषु यथा चन्द्रमसः सितमानं वर्धते तथा कृष्णप्रतिपत्प्रभृतिभ्यः सितमानमुत्क्रमेणापचीयते\Dn{} तेन सूर्याचन्द्रमसोर्विशेषाद्राशिषट्कमपनीय तथैव कर्म क्रियते\Dn{}}
\Or{\AtKey{oL05.54-55}}{\hyperlink{eL05.54-55}{\color{Ochre}}}{दर्शनकालो हि यावन्तं कालं चन्द्रो दृश्यते\Dn{} यावता कालेनोदेति तदानयनोपायः— शुक्लपक्षे तावदुदयराशिवशादेव ज्योतिश्चक्रगतिरित्यतो यावन्तः सूर्याच्चन्द्रराशिभागास्तावन्त एवोदयावधेः स्वदेशराश्युदयप्राणाः परिगृह्यन्ते\Dn{}}
\Or{\AtKey{oL05.56-59}}{\hyperlink{eL05.56-59}{\color{Ochre}}}{तद्यथा— आस्तमयिके सवितरि षड्राशयः परिक्षिप्यन्ते स सूर्यात् सप्तमो राशिर्भवति\Dn{} तथा च चन्द्रमसि षड्राशयः परिक्षिप्य सूर्यगतराशिभागांस्त्रिंशता विशोधयेत् शेषं सूर्यस्यागतराशिभागः\Dn{} तत् षड्राशियुतसूर्यवर्तमानराश्युदयेन सङ्गुणय्य त्रिंशता विभजेत् , लब्धं प्राणाः\Dn{} तानेकतो विन्यसेत्\Dn{}}
\Or{\AtKey{oL05.60-61}}{\hyperlink{eL05.60-61}{\color{Ochre}}}{सूर्यागतराशिभागांश्च षड्राशियुतसूर्ये प्रक्षिप्य तावत् स्वदेशराश्युदयप्राणाः संकलनीयाः यावत् षड्राशियुतचन्द्रगता भागाः\Dn{} ततः षड्राशियुतचन्द्रगता भागास्तद्राश्युदयप्राणैः सङ्गुण्य त्रिंशता विभजेत्, लब्धं प्राणाः\Dn{} तान् पूर्वसङ्कलितप्राणांश्च सर्वानेकत्र न्यस्तप्राणेषु प्रक्षिप्य षड्भिर्भागः, लब्धं विघटिकाः, षष्ट्या घटिकाः\Dn{} एवं घटिकादिलक्षणो दर्शनकालः\Dn{}}
\Or{\AtKey{oL05.64-66}}{\hyperlink{eL05.64-66}{\color{Ochre}}}{तावता कालेन सूर्याचन्द्रमसोर्गतिविशेषोऽस्तीत्यविशेषकर्म प्रवर्तते\Dn{} तद्यथा— यदि षष्ट्या घटिकाभिः सूर्यभुक्तिश्चन्द्रभुक्तिर्वा लभ्यते ततोऽनेन दर्शनकालेन ते कियत्यौ तयोः भुक्तीति\Dn{} सूर्यभुक्तिलब्धं षड्राशियुक्तसूर्ये प्रक्षिपेत् , चन्द्रभुक्तिलब्धमपि षड्राशियुतचन्द्रमसि प्रक्षिप्य तावदिदं कुर्याद्यावदविशेषः\Dn{} तत्र योऽविशिष्टः कालः स दर्शनकालः\Dn{} तावन्तं कालं शर्वर्यां शशी दृश्यते\Dn{} यश्च षड्राशियुक्तश्चन्द्रोऽविशिष्टस्तस्माच्चक्रार्धमपनयेत् तावांश्चन्द्रो दर्शनकालपरिसमाप्तावस्तमेति\Dn{}}
\Or{\AtKey{oL05.70-74}}{\hyperlink{eL05.70-74}{\color{Ochre}}}{अथ कश्चिद् यदि कियता कालेना[न]स्तमिते सवितरि चन्द्रोदयो भविष्यतीत्येतज्जिज्ञासुः, इदं कर्म कुर्यात्\Dn{} तद्यथा— अविकृतास्तमयकालादित्यभागेभ्यः प्रभृति तावत्प्राणाः संकलनीया यावदविकृतशीतांशोर्गतभागप्राणाः\Dn{} \LeafS{253}तान् पूर्ववद् घटिकाः कृत्वा [दिन]प्रमाणघटिकाभ्यो विशोधयेत्\Dn{} तत्र यः शेषः स दिवसशेषः\Dn{} तावता दिवसशेषेण तदा चन्द्रोदयो भविष्यति\Dn{}}
\Or{\AtKey{oL05.75-78}}{\hyperlink{eL05.75-78}{\color{Ochre}}}{अत्रापि सूर्याचन्द्रमसोरविशेषकर्म प्रवर्तते\Dn{} तद्यथा~— आसां नाडीनां यो यो भोगस्तेनाधिकौ सूर्याचन्द्रमसावित्यतस्ताभ्यामपनीयापनीयाविशेषः क्रियते\Dn{} अविशेषितो दर्शनकालस्तावता कालेन दिवसशेष एव चन्द्रोदयः\Dn{} योऽसावविशिष्टश्चन्द्रस्तावांस्तत्र दिवसशेषोदयकाले चन्द्रः\Dn{}}
\Or{\AtKey{oL05.79-83}}{\hyperlink{eL05.79-83}{\color{Ochre}}}{अथवा प्रथमानीतदिवसशेषचन्द्रोदयकालेन चन्द्रमसो भुक्तिं सङ्गुणय्य षष्ट्या विभजेत्\Dn{} लब्धं चन्द्राद्विशोधयेत्\Dn{} स तावद् दिवसशेषकालिकश्चन्द्रो भवति\Dn{} ततः प्रथमानीतदिवसकालेनोदयलग्नं कुर्यात्\Dn{} तदुदयलग्नं तेन दिवसशेषोदितचन्द्रेण तुल्यं यदा, तदा दिवसशेषं चन्द्रोदयकालः\Dn{}}
\Or{\AtKey{oL05.84-86}}{\hyperlink{eL05.84-86}{\color{Ochre}}}{अथ यदि तस्माल्लग्नादूनश्चन्द्रस्तदा प्रथमतरमुदित इति\Dn{} तयोर्लग्नचन्द्रयोरन्तरालप्राणान् प्रथमानीतदिवसशेषकालाद् विशोधयेत्\Dn{} तेषां च प्राणानां यावती चन्द्रभुक्तिस्त्रैराशिकेन लभ्यते तावती प्रथमदिवसशेषोदितकालचन्द्राद् विशोध्यते तावांश्चन्द्रो दिवसशेषोदितः, तावांश्च दिवसशेषकालः\Dn{}}
\Or{\AtKey{oL05.87-88}}{\hyperlink{eL05.87-88}{\color{Ochre}}}{चन्द्रश्च यदाधिकस्तदा पूर्ववत् तदन्तरप्राणान् दिवसशेषकाले प्रक्षिपेत् तावतां प्राणानां चन्द्रभोगं चन्द्रमसि प्रक्षिपेत्, तावत् कर्म यावदविशेषः\Dn{} अथवा प्रथमास्तमयिकचन्द्रादेवान्तरोत्पन्नदिवसशेषकालभोगश्चन्द्रमसो विशोध्य तत्काललग्नक्रमेणाविशेषकर्म क्रियते\Dn{}}
\Or{\AtKey{oL05.89-91}}{\hyperlink{eL05.89-91}{\color{Ochre}}}{अथ यद्युदयलग्नाच्चन्द्रोऽधिकस्तदा [कियन्]नाड्याऽभ्युदेति चन्द्र इति तदन्तरप्राणान् प्रथमानीतदिवसशेषे प्रक्षिपेत्\Dn{} तद्भुक्तिं चन्द्रमसि प्रक्षिपेत् तावद्यावदविशेषः\Dn{} एवमुदयलग्नं चन्द्रश्च कृतो भवति, दिवसशेषचन्द्रोदयकालश्च\Dn{} एवं यावत् पौर्णमासी तावद् दर्शनकालानयनम्\Dn{} पौर्णमास्यां पुनस्तावदेवान्तरघटिका यदि दिनप्रमाणघटिकाभ्य ऊना भवेयुस्तदा अनस्तमित आदित्ये चन्द्रोदयः, यद्यतिरिक्तास्तदास्तंगते\Dn{} उभयत्राप्यन्तरकालप्रमाणेनाविशेषकर्मानन्तरकर्मवदेव\Dn{}}
\Or{\AtKey{oL05.95-96}}{\hyperlink{eL05.95-96}{\color{Ochre}}}{कृष्णपक्षप्रतिपदादिषु च चन्द्रादित्यान्तरघटिकाभ्यो दिनप्रमाणघटिका विशोध्य शेष[घटिका]भिर्भुक्तिस्त्रैराशिकेन सूर्याचन्द्रमसौ सञ्चार्य पुनस्तयोरन्तरघटिकाभ्यो दिनप्रमाणघटिका विशोधयेत्\Dn{} \LeafS{254}शेषघटिकाभिश्चन्द्रादित्यौ तदन्तरालघटिका इत्याद्यविशेषान्तं कर्म क्रियते, तत्राविशिष्टेन कालेन [\ldots{}] सूर्योदयात् प्राक् चन्द्रोदयः\Dn{}}
\Or{\AtKey{oL05.97-99}}{\hyperlink{eL05.97-99}{\color{Ochre}}}{अथानस्तमिते सवितरि कियता कालेन चन्द्रोऽस्तं यास्यतीत्येतज्जिज्ञासुः इदं कर्म कुर्यात्\Dn{} तद्यथा— सूर्योदयकालोत्पन्नं चन्द्रमसं कृत्वा तत्र राशिषट्कं प्रक्षिपेत्\Dn{} [ततः]प्राक् चन्द्रोदयो [ज्ञातव्यः]\Dn{}}
\Or{\AtKey{oL05.100-104}}{\hyperlink{eL05.100-104}{\color{Ochre}}}{अथ औदयिकाद् आदित्यात् षड्राशियुक्तनिशाकरावधेः स्वदेशराश्युदयविधानेन यावत्यो घटिकास्ता अविशेष्यन्ते\Dn{} कथम् ? तासां त्रैराशिकेन यावच्चन्द्रमसो भुक्तिस्तां चन्द्रमसि प्रक्षिपेदित्यतः पुनरपि तस्मादादित्यात् षड्राशियुक्तचन्द्रावधेः पूर्ववद् घटिकास्तावद्यावदविशेषः\Dn{} तत्र या अविशेषिता घटिकास्तावतीभिर्दिवसे व्यतीताभिश्चन्द्रोऽस्तमेति\Dn{} दिवसप्रमाणाद् विशोध्य शेषं दिनशेषघटिकाश्च\Dn{} अत्र योऽविशिष्टश्चन्द्रः स तस्मिन् काले तावान्, यश्च षड्राशियुक्तश्चन्द्रः स तस्मिन् काले उदयलग्नमिति\Dn{}}
\Or{\AtKey{oL05.105-106}}{\hyperlink{eL05.105-106}{\color{Ochre}}}{अथ कश्चित् कियता कालेन शुक्लाष्टम्या परतश्चन्द्रो गगनमध्यमवगाहते, कियान् वा तत्र चन्द्र इति जिज्ञासुः, इदं कर्म कुर्यात्\Dn{} अथ तत्कालात्परतः स्वधियाऽऽसन्नौ मध्यलग्ननिशाकरावभ्यूह्य, तत्र यदि मध्यलग्ननिशाकरौ तुल्यौ स्यातां तदा तावांश्चन्द्रस्तावतैव कालेन गगनमध्यमारोक्ष्यति\Dn{}}
\Or{\AtKey{oL05.107-110}}{\hyperlink{eL05.107-110}{\color{Ochre}}}{अथ यद्यधिकश्चन्द्रस्तदा नाद्यापि प्राप्नोति गगनमध्यम्\Dn{} तत्र मध्यलग्नचन्द्रान्तरकालं स्वधियाभ्यूहितकाले प्रक्षिप्य मध्यलग्नचन्द्रौ कुर्यात् यावत्तुल्याविति\Dn{} अथ मध्यलग्नादूनश्चन्द्रस्तदा तदन्तरालकालं स्वधियाभ्यूहित[कालाद् विशोध्य] मध्यलग्नचन्द्रौ तावत् कुर्यात् यावन्मध्यलग्नचन्द्रौ तुल्यौ स्याताम्\Dn{} एवं प्रसाधितगगनमध्याधिरूढामृतदीधितेरपक्रमविक्षेपाक्षैर्मध्यच्छाया प्रसाध्यते\Dn{}}
\Or{\AtKey{oL05.111-114}}{\hyperlink{eL05.111-114}{\color{Ochre}}}{अथ चन्द्राग्रा-चन्द्रशङ्क्वग्रयोस्तुल्यदिक्कयोर्योगः, भिन्नदिक्कयोर्विशेषः, तद्योगविशेषतुल्यमिष्टकाले [बाहु]श्चन्द्रमसः\Dn{} स चान्तरालतः सूर्याग्रया सहैकदिक्कं विशेष्यते, यतोऽर्कादेवोत्तरेण दक्षिणेन वा चन्द्रः साध्यते, न विषुवतः\Dn{} \LeafS{255}विदिक्कयोर्योज्यते यस्माद् योगोऽर्कचन्द्रान्तरम्\Dn{} एतच्छेद्यके गोले वा प्रदर्श्यम्\Dn{}}
\Or{\AtKey{oL05.115-119}}{\hyperlink{eL05.115-119}{\color{Ochre}}}{एवं परिनिष्ठितप्रमाणं भुजा सूर्याद् याम्योत्तरायता प्रसार्यते\Dn{} चन्द्रशङ्कुः कोटिः\Dn{} सा यदि सूर्यादुत्तरेण चन्द्रस्तदा भुजोत्तराग्रतः पूर्वापरायता प्रसार्यते\Dn{} यदा दक्षिणेन चन्द्रः सूर्यात्तदा तस्या भुजाया दक्षिणाग्रतः पूर्वापरायता\Dn{} एवं भुजकोटी यथागतप्रमाणेन विन्यस्य भुजाकोटिमस्तकावगाही कर्णो दूरनिर्गताग्रः प्रसार्य कोट्यग्रकर्णसम्पाते केन्द्रं विरच्य चन्द्रबिम्बमालिखेत्\Dn{}}
\Or{\AtKey{oL05.120-125}}{\hyperlink{eL05.120-125}{\color{Ochre}}}{तस्य चन्द्रबिम्बपरिधेरपरतः कर्णानुसारेण सितमानं नीत्वा बिन्दुं कुर्यात्\Dn{} चन्द्रबिम्बकेन्द्रपूर्वापरे कर्णः, तन्मत्स्यविधानाद् दक्षिणोत्तरे साध्ये\Dn{} दक्षिणोत्तररेखाचन्द्रपरिधिसम्पाते बिन्दू क्रियेते\Dn{} ततस्ताभ्यां पूर्वविहितबिन्दुना च तथा छेद्यकविधानेन तद्बिन्दुत्रयशिरःस्पृग्वृत्तमालिखेत्\Dn{} तस्य वृत्तस्य चन्द्रबिम्बपरिधेश्च यदन्तरं तच्चन्द्रमसः शुक्लः\Dn{} तथैव शृङ्गोन्नतिर्नभस्युपलक्ष्यते\Dn{}}
\Or{\AtKey{oL05.126-131}}{\hyperlink{eL05.126-131}{\color{Ochre}}}{शुक्लाष्टम्याः परतोऽस्तकालोदयलग्नाग्रज्ययाऽर्काग्रावत् कर्म [क्रियते]\Dn{} चन्द्रोदयलग्नान्तरप्राणोत्पन्नः शङ्कुः, कोटिरपराभिमुखी तथैव प्रसार्यते\Dn{} तत्र यथागतं सितमानं चन्द्रबिम्बप्रमाणाद् विशोध्यं शेषमसितं भवति\Dn{} तत्कर्णानुसारेण चन्द्रपरिधिपूर्वभागाद् बिम्बान्तरेऽसितमानं नीत्वा बिन्दुं कुर्यात्\Dn{} तेन दक्षिणोत्तरबिन्दुभ्यां च पूर्ववत् बिन्दुत्रयशिरःस्पृग्वृत्तमालिखेत्\Dn{} तस्य चन्द्रबिम्बपरिधेश्च यदन्तरं तदसितम्\Dn{}}
\Or{\AtKey{oL05.132-133}}{\hyperlink{eL05.132-133}{\color{Ochre}}}{कृष्णप्रतिपदादिषु चापराभिमुखप्रसारितकोटिकर्णाग्रलिखितचन्द्रपरिध्यपरभागात् कर्णानुसारेणासितमन्तः पूर्वाभिमुखं प्रवेश्य बिन्दुं कुर्यात्\Dn{} तेन दक्षिणोत्तरेण बिन्दुद्वयेन च पूर्ववद् वृत्तमालिखेत्\Dn{} इष्टकाले तु यथा प्रत्यासन्नास्तोदयलग्नज्यामर्काग्रां परिकल्प्य तत्कालचन्द्रशङ्क्वग्रमापाद्य इष्टलग्नचन्द्रान्तरप्राणोत्पन्नशङ्कुकोट्या चन्द्रः परिलेखनीयः\Dn{} एवं सर्वत्र क्षितिजादुपरि व्यवस्थितस्य चन्द्रस्य परिलेखनप्रक्रिया\Dn{}}
\Or{\AtKey{oL05.136-138}}{\hyperlink{eL05.136-138}{\color{Ochre}}}{\LeafS{256}अथ शङ्कुभुजाकोटिकर्णप्रमाणपरिकल्पितयन्त्राग्रे गृहपटलबिम्बान्तरे शिशिरदीधितिगणितसितप्रमाणशृङ्गोन्नतिः प्रदृश्यते\Dn{} तद्यथा— सम्यक्प्रसिद्धगृहोदरे पूर्वापररेखात उत्तरेण दक्षिणेन वा परिकल्पिताङ्गुलप्रमाणमर्काग्रासूत्रं पूर्ववत् प्रसार्य बिन्दुं कुर्यात्\Dn{} सोऽर्कबिन्दुः\Dn{}}
\Or{\AtKey{oL05.139-142}}{\hyperlink{eL05.139-142}{\color{Ochre}}}{पूर्वापररेखाया एव दक्षिणोत्तरतश्चन्द्राग्रतच्छङ्क्वग्रयोर्योगविशेषज्याङ्गुलतुल्यं सूत्रं यथागतदिशं प्रसार्य बिन्दुं कुर्यात्\Dn{} स शशिबिन्दुः\Dn{} अर्केन्दुबिन्द्वोरन्तराङ्गुलतुल्या भुजा\Dn{} तत्काल[चन्द्र]शङ्कुतुल्या कोटिरवलम्बकः\Dn{}}
\Or{\AtKey{oL05.143-145}}{\hyperlink{eL05.143-145}{\color{Ochre}}}{तदनुसारेणावलम्बकस्थित्या चन्द्रबिम्बानुसारिण्या गृहपटलं विदारयेत्\Dn{} तत्र शङ्क्वग्रायतदण्डशिरसि यथालिखितं तच्छेद्यकसितशृङ्गोन्नतिमर्कबिन्दुन्यस्तदृष्टिः कर्णानुसारेणोत्क्षिप्तावलम्बकाङ्गुलप्रमाणमस्तकासक्तं शशलक्ष्माणं पश्यति\Dn{} एवमेव ग्रहा अपि गृहोदरव्यवस्थितैर्दर्शनीया इति\Dn{}}
\Or{\AtKey{oL05.146-147}}{\hyperlink{eL05.146-147}{\color{Ochre}}}{क्षितिजमण्डलाक्रान्तार्धबिम्बस्य चन्द्रमसः कोटेरभावान्न परिलिख्यते\Dn{} तत्रोदयास्तज्याचन्द्राग्रे शृङ्गस्योन्नतिः परिकल्प्यते\Dn{} तद्यथा~— यदि चन्द्राग्रा दक्षिणेन उदयज्या उत्तरेण तदा चन्द्रमस उत्तरशृङ्गं प्राक् प्रदृश्यते, यतो भवृत्तचन्द्रो दक्षिणेन व्यवस्थितः\Dn{} भवृत्तचन्द्रानुसारेण च सूर्यमरीचयश्चन्द्रबिम्बं कर्णगत्याऽवगाहन्ते\Dn{} यदा पुनश्चन्द्राग्रा उत्तरेण उदयज्या दक्षिणेन तदा चन्द्रमसः दक्षिणशृङ्गं प्राक् प्रदृश्यते\Dn{} यस्माच्चन्द्रमसो दक्षिणेन भवृत्तः स्थितः\Dn{} भवृत्तानुसारेण च सूर्यमरीचयश्चन्द्रबिम्बमवगाहन्ते\Dn{}}
\Or{\AtKey{oL05.153-155}}{\hyperlink{eL05.153-155}{\color{Ochre}}}{दक्षिणेन तुल्यदिक्कयोर्विशेषः, चन्द्राग्रा यदाऽतिरिच्यते तदा चन्द्रमस उत्तरशृङ्गं प्राक् प्रदृश्यते, अन्यथा दक्षिणम्\Dn{} उत्तरेण यदा चन्द्राग्राऽतिरिच्यते तदा दक्षिणशृङ्गं प्राक् प्रदृश्यते, अन्यथा उत्तरम्\Dn{} यदा पुनः विशेषेण न किञ्चिदन्तरं तदा युगपदुभयशृङ्गदर्शनम्\Dn{} यदा च उदयज्या चन्द्राग्रे न भवतस्तदा चास्तमये चन्द्रमसोऽस्तलग्नज्यया चन्द्राग्रया च शृङ्गस्य प्राक् पश्चाद् वास्तमयं परिकल्पनीयम्\Dn{}}
\Or{\AtKey{oL05.157-158}}{\hyperlink{eL05.157-158}{\color{Ochre}}}{\LeafS{257}एवं चन्द्रमसः सितासितशृङ्गोन्नतिदर्शनकालादयः सवितृवशादेव\Dn{} एवं च निरुक्ते पठ्यते—}
\VerseQs{\AtKey{oL05.159}}{तस्यैको रश्मिश्चन्द्रमसं प्रति दीप्यते\Dn{}}
\Or{\AtKey{oL05.160-161}}{\hyperlink{eL05.160-161}{\color{Ochre}}}{न हि तेनोपेक्षितव्यम्\Dn{} आदित्यतोऽस्य दीप्तिर्भवति\Dn{}}
\VerseQs{\AtKey{oL05.162}}{सुषुम्णः सूर्यरश्मिचन्द्रमा गन्धर्वः\Dn{}}
\Or{\AtKey{oL05.163}}{\hyperlink{eL05.163}{\color{Ochre}}}{इत्यपि च निगमो भवतीति\Dn{} तस्मादेतेनैव लिङ्गेन चन्द्रमार्गादुपरि सूर्यमार्ग इति, अन्यथानुपपत्या\Dn{} परिशिष्टाश्च ताराग्रहाः सूर्यमार्गादुपरि दूरेण व्यवस्थिताः\Dn{} तेन तेषामारात्स्थितानि गोलार्धानि सर्वदा सकलान्येव चकासते\Dn{} ऊर्ध्वमुखाः सूर्यमरीचयः सदा आराद्भागं प्रकाशयन्तीति\Dn{} बुधशुक्रयोश्च प्रत्यासन्नवर्तित्वात् सर्वतो बिम्बमवगाहन्तेऽर्कमरीचयः प्रदीपप्रत्यासन्नगोलवत् तेन तयोरप्यसकलबिम्बताभावः\Dn{}}
\Or{\AtKey{oL05.169-172}}{\hyperlink{eL05.169-172}{\color{Ochre}}}{यद्येवम् अस्तमिते सवितरि कथमेते ग्रहादयश्चकासते सवितृकराभावात् ? नैष दोषः\Dn{} भूमेर्दूरेण सूर्यमार्गः\Dn{} तेनोपरिमुखानां सूर्यमरीचीनां न व्यवधानाय भूर्वर्तते\Dn{} यथा घटस्योपर्यधो दूरेणावस्थितस्य प्रदीपस्य घटो न व्यवधानकारणम्\Dn{} कृष्णपक्षप्रतिपदादिषु चन्द्रमसो बिम्बपूर्वभागः प्रत्यासन्नः सवितुरिति तेन तच्छुक्लमुपलभ्यते\Dn{} रत्नानां चादित्यकरा एव दीप्तिकारणत्वं प्रपद्यते\Dn{} तेन तान्यपि रात्रौ न प्रकाशात्मकानि\Dn{} उक्तं च रत्नपरीक्षायाम्—}
\VerseQs{\AtKey{oL05.177}}{भानोश्च भासामनुवेधयोगमासाद्य रश्मिप्रकरेण दूरम्\Dn{}\\\relax पार्श्वाणि सर्वाण्यनुरञ्जयन्ति गुणैरुपेताः स्फटिक[ादयो हि]\DDn{}}
\Or{\AtKey{oL05.178}}{\hyperlink{eL05.178}{\color{Ochre}}}{[यद्] उपाख्यानादिषु रत्नान्येव ध्वान्तं ध्वंसयन्तीति श्रूयते तदुपाख्यान[मर्थवादमात्र]मेव\Dn{}}
\Or{\AtKey{oL05.179}}{\hyperlink{eL05.179}{\color{Ochre}}}{\LeafS{258}अन्ये पुनरन्यथा मन्यन्ते—}
\VerseQs{\AtKey{oL05.180}}{स्वच्छाययार्कसामीप्याद् विकलेन्दुसमीक्षणम्\Dn{}}
\Or{\AtKey{oL05.181-182}}{\hyperlink{eL05.181-182}{\color{Ochre}}}{इति\Dn{} स्वच्छायया चन्द्रः शुक्ल उपलभ्यते, तस्य शुक्लस्य चन्द्रमसः सवितृसन्निकर्षाद् वैवर्ण्यं भवतीति\Dn{}}
\Or{\AtKey{oL05.183-185}}{\hyperlink{eL05.183-185}{\color{Ochre}}}{कुत एतत् ? यदि स्वभावतः शुक्लस्य चन्द्रमसः सूर्यसन्निकर्षाद् वैवर्ण्यं स्यात् तदा शुक्लप्रतिपदादिषु चन्द्रस्यापरभागो विवर्णः स्यात् सूर्यसन्निकर्षात्, न पूर्वभागः\Dn{} तथा चावाङ्मुखं चन्द्रबिम्बमुपलक्ष्यते\Dn{} तस्मान्मिथ्याज्ञानमेवैतत् यत् सौगतैरुच्यते\DDn\,५\DDn{}}
\OrVerse{o-s74}{श्लोकः ६}{भूगोलः}
\Or{\AtKey{oL06.1}}{\hyperlink{eL06.1}{\color{Ochre}}}{भादिकक्ष्याभूसंस्थानप्रदर्शनायाह—}
\VerseAs{\AtKey{oL06.2}}{वृत्तभपञ्जरमध्ये कक्ष्यापरिवेष्टितः खमध्यगतः\Dn{}\\\relax मृज्जलशिखिवायुमयो भूगोलः सर्वतो वृत्तः\DDn\,६\DDn{}}
\Or{\AtKey{oL06.3-5}}{\hyperlink{eL06.3-5}{\color{Ochre}}}{भानि ज्योतींषि नक्षत्राणि\Dn{} तेषां भानां पञ्जरो भपञ्जरः\Dn{} यस्माद् [भानि] समन्ततः वियति पञ्जरस्थानीव लक्ष्यन्ते ततोऽनेन दर्शनेनैतदुक्तम्\Dn{} वृत्तश्चासौ भपञ्जरश्च वृत्तभपञ्जरः\Dn{} वृत्तभपञ्जरमध्यं, मध्यमन्तः, तस्य वृत्तभपञ्जरस्य\Dn{} तत्र वृत्तभपञ्जरमध्ये\Dn{}}
\Or{\AtKey{oL06.9-10}}{\hyperlink{eL06.9-10}{\color{Ochre}}}{कक्ष्यापरिवेष्टितः कक्ष्याभिः ग्रहाणां परिवेष्टितः कक्ष्यापरिवेष्टितः\Dn{} खमध्यगतः, खम् आकाशं, तस्य मध्यं खमध्यं, खमध्यंगतः खमध्यगतः, आकाशमध्यस्थ इति यावत्\Dn{}}
\Or{\AtKey{oL06.11}}{\hyperlink{eL06.11}{\color{Ochre}}}{कथमाकाशमध्ये निरालम्बना भूरवतिष्ठते ? [उच्यते—स्वभाव]प्राधान्यात्; यथा सलिलाग्निवायवः क्लेददहनप्रेरणात्मकाः, न तेषामन्योऽस्ति कश्चित् क्लेददहनप्रेरणप्रयोजकः, एवमियमपि भूर्धारणात्मिका, न च धार्यमाणात्मिका\Dn{}}
\Or{\AtKey{oL06.12-14}}{\hyperlink{eL06.12-14}{\color{Ochre}}}{अथवा पतन्ती भूः, ‘पततु अध’ इत्याह\Dn{} अथ किमिदमधो नाम\Dn{} यथास्मदीयानां पृथिव्यधः, एवं पृथिव्याः किमधः ? ‘अधः’-शब्दश्च दिग्वाची, दिशश्च व्यवस्थापेक्षया भवन्ति\Dn{} यथा यत्र विवस्वानुदेति सा प्राची, यत्रास्तमेति सा परा, यस्यामदृश्यो गच्छति सोत्तरा, शेषा दक्षिणा\Dn{} आसामन्तरालेष्वेव विदिशः\Dn{} एवमुपर्यधश्च पृथिव्यपेक्षया भवतः\Dn{} तेन तस्याः पृथिव्या न किञ्चिदुपरि, नाधः, तस्माद् पतनाभावो भुवः\Dn{} एवं च पृथिव्या अर्धं परिवेष्ट्यावस्थितः समुद्रो न पतति\Dn{}}
\Or{\AtKey{oL06.20-21}}{\hyperlink{eL06.20-21}{\color{Ochre}}}{पतन्त्यां च भुवि लोष्टशिलीमुखादयो वियति क्षिप्ता न भुवमासादयेयुः\Dn{} \LeafS{259}भूर्मन्दं पततीति चेत्, साध्यते चैतन्मायाविद्भिश्च, वियति खातकीलकोऽनाश्रयो भवेत्\Dn{}}
\Or{\AtKey{oL06.22-25}}{\hyperlink{eL06.22-25}{\color{Ochre}}}{अथ अन्ये मन्यन्ते— शेषेणान्येन [वा] भूर्ध्रियत इति\Dn{} तदयुक्तम्\Dn{} शेषादीनामप्यवश्यमाधारविशेषः कश्चित् कल्पनीयः, [तस्यान्य आ]धारः स्या[त्तस्याप्यन्य] इत्यनवस्था\Dn{} अथ ते स्वशक्त्यैवावतिष्ठन्त इति चेत्, भुव एव कस्मात् सा शक्तिर्न परिकल्प्यते\Dn{}}
\Or{\AtKey{oL06.26}}{\hyperlink{eL06.26}{\color{Ochre}}}{तस्माज्जगतो धर्माधर्मापेक्षया सर्वभूतधात्री भूर्निश्चलाकाशे तिष्ठति\Dn{} मृज्जलशिखिवायुमयो भूगोलः, प्रत्यक्षं यत उपलभ्यते\Dn{} सर्वतो वृत्तः\Dn{} मृदादिना काष्ठादिना वा अयःशलाकायां मध्ये समवृत्तवदवगन्तव्यः\Dn{} अस्य बहिश्चन्द्रादीनां कक्ष्या दर्शयितव्याः\DDn\,६\DDn{}}
\OrVerse{o-s75}{श्लोकः ७}{भूगोलप्राणिनः}
\Or{\AtKey{oL07.1}}{\hyperlink{eL07.1}{\color{Ochre}}}{भूगोलप्रदर्शनायाह—}
\VerseAs{\AtKey{oL07.2}}{यद्वत्कदम्बपुष्पग्रन्थिः प्रचितः समन्ततः कुसुमैः\Dn{}\\\relax तद्वद्धि सर्वसत्त्वैर्जलजैः स्थलजैश्च भूगोलः\DDn\,७\DDn{}}
\Or{\AtKey{oL07.3-4}}{\hyperlink{eL07.3-4}{\color{Ochre}}}{यद्वत्कदम्बपुष्पग्रन्थिः [समन्तात् केसरैः] प्रचितः, व्याप्त इत्यर्थः, तथायं भूगोलः समन्तात् जलजैः स्थलजैश्च प्राणिभिरावृतः\Dn{} अथ ये भुवि व्यवस्थिताः प्राणिनः पर्वतादयस्तेषां कथमवस्थानं तदुच्यते—यत्र यत्र प्राणिनो गच्छन्ति तत्र तत्र तेषां भूरेवाधः, वियदुपरि प्रतिभाति यथाऽस्माकम्\DDn\,७\DDn{}}
\OrVerse{o-s76}{श्लोकः ८}{भूमेर्वृद्धिरपचयश्च}
\Or{\AtKey{oL08.1}}{\hyperlink{eL08.1}{\color{Ochre}}}{भूवृद्ध्यपचयज्ञानायाह—}
\VerseAs{\AtKey{oL08.2}}{ब्रह्मदिवसेन भूमेरुपरिष्टाद्योजनं भवति वृद्धिः\Dn{}\\\relax दिनतुल्ययैकरात्र्या मृदुपचिताया भवति हानिः\DDn\,८\DDn{}}
\Or{\AtKey{oL08.3-4}}{\hyperlink{eL08.3-4}{\color{Ochre}}}{\LeafS{260}तृणकाष्ठभस्मादिरूपेण विद्यमानाया [भुवः] योजनवृद्धिर्भवति\Dn{} अत एव गृहपादपतडागादिखातेषु घटपिटकाद्युपर्युपर्यवयवा लभ्यन्ते\Dn{}}
\Or{\AtKey{oL08.5-7}}{\hyperlink{eL08.5-7}{\color{Ochre}}}{दिनतुल्ययैकरात्र्या ब्रह्मदिवसतुल्यया रात्र्या\Dn{} मृदुपचिताया भवति हानिः\Dn{} मृदा उपचिता मृदुपचिता, तस्या मृदुपचितायाः हानिर्भवति\Dn{}}
\Or{\AtKey{oL08.8}}{\hyperlink{eL08.8}{\color{Ochre}}}{केन पुनः कारणेन यदुपचितं भुवस्तत् परिक्षीयते ? ब्रह्मदिवसावसाने किल संवर्तकाभिधानैर्जलधरैरविच्छिन्नधाराभिमुक्तेन पयसा यदुपचितं भुवः तत्परिक्षीयते\DDn\,८\DDn{}}
\OrVerse{o-s77}{श्लोकः ९}{नौदृष्टान्तः}
\Or{\AtKey{oL09.1}}{\hyperlink{eL09.1}{\color{Ochre}}}{भूभ्रमणवाचकपूर्वोत्तरपक्षप्रतिपादनायाह—}
\VerseAs{\AtKey{oL09.2}}{अनुलोमगतिर्नौस्थः पश्यत्यचलं विलोमगं यद्वत्\Dn{}\\\relax अचलानि भानि तद्वत् समपश्चिमगानि लङ्कायाम्\DDn\,९\DDn{}}
\Or{\AtKey{oL09.3-6}}{\hyperlink{eL09.3-6}{\color{Ochre}}}{अनुलोमगतिर्नौस्थः, कश्चिदनुलोमगतिः नौस्थः, पश्यत्यचलं, न चलं वस्तुगत्याऽपि स्थिरं, विलोमगं यथा पश्यति सरित्सागरोभयतटस्थितं वृक्षादिकम्, [तथैव] च भूमौ प्राङ्मुखं भ्रमन्त्यामुपरि[स्थिता जनाः] नभस्थितान्यचलानि भानि प्रतिलोमगान्यपरगानि पश्यन्ति\Dn{} तथा हि लङ्कास्था भानि समपश्चिमगानि पश्यन्ति\Dn{} लङ्का उपलक्षणमात्रम्\Dn{} एवमन्येऽपि पश्यन्ति\Dn{}}
\Or{\AtKey{oL09.7-10}}{\hyperlink{eL09.7-10}{\color{Ochre}}}{तस्मादियं भूरेव प्राङ्मुखं भ्रमति\Dn{} निश्चलं ज्योतिश्चक्रम्\Dn{} भूगत्या तदुपरिस्थितो यो भचक्रप्रदेशः पुरस्ताद् स उदयन्निव च लक्ष्यते, यस्तु मध्ये स गगनमध्यस्थित इव, यो हि दूरेण सोऽस्तं गच्छन्निव लक्ष्यते\Dn{} अन्यथा हि निश्चलस्य भचक्रस्योदयास्तासम्भवः स्यात्\Dn{}}
\Or{\AtKey{oL09.11-15}}{\hyperlink{eL09.11-15}{\color{Ochre}}}{इदमस्यादर्शनम्\Dn{} भूमण्डले भ्रमति [सति] जगज् जलधिनाऽऽप्लावेत्, भूगोलवेगजनितप्रभञ्जनेनाक्षिप्तास्तरुशिखरप्रासादादयो विशीर्येरन्\Dn{} पक्षिणोऽपि वियत्युत्पतन् न स्वनीडमासादयेयुः\Dn{} तस्माद्धरित्रीभ्रमणे न किञ्चिल्लिङ्गमस्ति\Dn{} तस्मादन्यथा व्याख्येयं सूत्रम्\Dn{} यथानुलोमगतिर्नौस्थः पुरुषः चलवस्तूनि विलोमगं पश्यति, एवं भानि चलानि प्रवहानिलाक्षिप्तानि वेगवशात् लङ्कायां यानि वस्तूनि तानि प्रतिलोमगानि पश्यन्ति; अधोव्यवस्थितां भुवं निश्चलां भ्रमन्तीमिव पश्यन्ति\Dn{} प्रत्यक्षेऽपि नक्षत्राणि प्रागुदितान्यपरां दिशमासादयन्ति\DDn\,९\DDn{}}
\OrVerse{o-s78}{श्लोकः १०}{प्रवहवायुः}
\Or{\AtKey{oL10.1}}{\hyperlink{eL10.1}{\color{Ochre}}}{भ्रमणकारणमाह—}
\VerseAs{\AtKey{oL10.2}}{उदयास्तमयनिमित्तं नित्यं प्रवहेण वायुना क्षिप्तः\Dn{}\\\relax लङ्कासमपश्चिमगो भपञ्जरः सग्रहो भ्रमति\DDn\,१०\DDn{}}
\Or{\AtKey{oL10.3}}{\hyperlink{eL10.3}{\color{Ochre}}}{\LeafS{261}उदयश्च अस्तमयश्च [उदयास्तमयौ\Dn{} तयोः] उदयास्तमययोर्निमित्तं नित्यं प्रवहेण प्रवहसंज्ञितेन वायुना क्षिप्तो भपञ्जरो, भपञ्जरोऽपि नित्यगतिरेव, लङ्कायां समपश्चिमो यो दिक्प्रदेशः स लङ्कासमपश्चिमः, तं गच्छतीति लङ्कासमपश्चिमगः, सह ग्रहैर्वर्तत इति सग्रहः, भ्रमति क्षणमपि नावतिष्ठते\Dn{}}
\Or{\AtKey{oL10.4}}{\hyperlink{eL10.4}{\color{Ochre}}}{यद्यपि ग्रहाः प्राङ्मुखं व्रजन्ति तथापि भपञ्जरापेक्षया अपरदिक्सङ्क्रमणं कुर्वन्ति, महता भपञ्जरगत्या नीयमाना लक्ष्यन्ते, कुलालचक्रस्थाः कीटा इव\DDn\,१०\DDn{}}
\OrVerse{o-s79}{श्लोकः ११}{मेरुः}
\Or{\AtKey{oL11.1}}{\hyperlink{eL11.1}{\color{Ochre}}}{मेरुप्रमाणमाह—}
\VerseAs{\AtKey{oL11.2}}{मेरुर्योजनमात्रः प्रभाकरो हिमवता परिक्षिप्तः\Dn{}\\\relax नन्दनवनस्य मध्ये रत्नमयः सर्वतो वृत्तः\DDn\,११\DDn{}}
\Or{\AtKey{oL11.3-6}}{\hyperlink{eL11.3-6}{\color{Ochre}}}{योजनं मात्रा यस्य स योजनमात्रः, प्रमाणे मात्रन्-प्रत्ययः\Dn{} प्रभाकरः, प्रभां करोतीति प्रभाकरः\Dn{} [हिमवता परिक्षिप्तः], हिमवता पर्वतेन समन्ताद् वेष्टितः\Dn{} [नन्दनवनस्य मध्ये], नन्दनं वनं [देवानां] क्रीडास्थानं, तस्य मध्ये\Dn{} रत्नमयः\Dn{} रत्नानि [सुवर्ण-रजत]-मुक्ता-प्रवालपद्मराग-मरकत-प्रभृतीनि, तैर्निर्मितो रत्नमयः\Dn{} [सर्वतः] समन्तात्\Dn{} वृत्तो गोलकाकार इत्यर्थः\Dn{}}
\Or{\AtKey{oL11.11-12}}{\hyperlink{eL11.11-12}{\color{Ochre}}}{अथ पौराणिकैः लक्षयोजनप्रमाणो मेरुः पठ्यते तद् युक्तिरहितम्\Dn{} [\ldots{}] यत् सपञ्चाशत्सहस्रं योजनानां भूव्यासमानमक्षोन्नतिप्रसाधितं तत्सोपपत्तिकम्\Dn{} ग्रहोदयास्तमयमध्याह्नच्छायावनतिलम्बनादिभिः सिद्धमुत्सृज्य किमन्यदुपलभ्यते\Dn{}}
\Or{\AtKey{oL11.14-16}}{\hyperlink{eL11.14-16}{\color{Ochre}}}{किञ्च पुराणेषु पुष्करद्वीपस्योपरिगतो विवस्वान् मध्याह्नं करोतीति पठ्यते\Dn{} लक्षयोजनानां किल जम्बूद्वीपः, [ततो द्विगुणोत्तराः] समुद्रा [द्वीपाश्च] सप्त, सप्तमश्च पुष्करद्वीपः\Dn{} तदनेकैर्योजनसहस्रैरन्तरैर्व्यवस्थितम्\Dn{} तत्र यदि मध्याह्नः विवस्वतः स्याद् अस्माकमुत्तरगोलभूतत्वात् शङ्कोश्छायानाशः [न] स्यात्\Dn{} \LeafS{262}दृश्यते तच्छायानाशः\Dn{} तस्माद् विषुवति लङ्कामध्ये सविता गच्छतीति सिद्धम्\Dn{} [\ldots{}] तस्मात् ध्रुवोन्नत्या [आनीतमेव] भुवः प्रमाणं सिद्धम्\Dn{} तत्र महाप्रमाणस्य मेरोः अवस्थानमेव नास्ति\Dn{}}
\Or{\AtKey{oL11.22}}{\hyperlink{eL11.22}{\color{Ochre}}}{[\ldots{}] दूरत्वान्मेरुरस्माभिर्न दृश्यते, अथवा निष्प्रभत्वात्तन्न दृश्यते, न तर्हि रत्नमयः\Dn{}}
\Or{\AtKey{oL11.23-24}}{\hyperlink{eL11.23-24}{\color{Ochre}}}{किञ्च यदि महाप्रमाणो मेरुः स्यात् मेरुशिखरान्तरितत्वाद्ध्रुवादुत्तरेण तारका न दृश्येरन्\Dn{} तस्मात्तस्य कनकगिरेरुपरिशिखरप्रदेश एव सर्वरत्नमयो मेरुशब्देनोच्यते\DDn\,११\DDn{}}
\OrVerse{o-s80}{श्लोकः १२}{मेरुवडवामुखे}
\Or{\AtKey{oL12.1}}{\hyperlink{eL12.1}{\color{Ochre}}}{क्व भूप्रदेशे मेरुः, क्व वा बडवामुखमित्याह—}
\VerseAs{\AtKey{oL12.2}}{स्वर्मेरू स्थलमध्ये नरको बडवामुखं च जलमध्ये\Dn{}\\\relax अमरमरा मन्यन्ते परस्परमधःस्थिता नियतम्\DDn\,१२\DDn{}}
\Or{\AtKey{oL12.3-6}}{\hyperlink{eL12.3-6}{\color{Ochre}}}{स्वः स्वर्गोपलक्षितो, मेरुश्च, स्थलमध्ये\Dn{} नरको बडवामुखं च जलमध्ये\Dn{} अमरमरा अमरा देवाः, मरा नरकस्थाः, ते परस्परमधःस्था मन्यन्ते\Dn{} यतः सर्वेषां भूरधः, अतोऽन्योन्यमधःस्थिता मन्यन्ते\Dn{}}
\Or{\AtKey{oL12.7}}{\hyperlink{eL12.7}{\color{Ochre}}}{यत्रोत्तरेणायःशलाका भुवं भित्वा निर्गता तत्र प्रदेशे स्वर्गो मेरुः, यत्र दक्षिणेन निर्गता तत्र नरको बडवामुखं च\DDn\,१२\DDn{}}
\OrVerse{o-s81}{श्लोकः १३}{उदयास्तमयमध्याह्नार्धरात्राणि}
\Or{\AtKey{oL13.1}}{\hyperlink{eL13.1}{\color{Ochre}}}{प्रकृष्टदेशान्तरव्यवस्थितान् देशानाह—}
\VerseAs{\AtKey{oL13.2}}{उदयो यो लङ्कायां सोऽस्तमयः सवितुरेव सिद्धपुरे\Dn{}\\\relax मध्याह्नो यमकोट्यां रोमकविषयेऽर्धरात्रः स्यात्\DDn\,१३\DDn{}}
\Or{\AtKey{oL13.3}}{\hyperlink{eL13.3}{\color{Ochre}}}{लङ्कानिवासिनां य उदयः स एव सिद्धपुरनिवासिनामस्तमयः, [\ldots{}]\Dn{} मध्याह्नो यमकोट्यां, य एव लङ्कापुरनिवासिनामुदयः स एव यमकोटिनिवासिनां मध्याह्नः, यतो लङ्काप्रदेशात् पूर्वस्यां भूपरिधिचतुर्भागे यमकोटिः\Dn{}}
\Or{\AtKey{oL13.5}}{\hyperlink{eL13.5}{\color{Ochre}}}{यो लङ्कानिवासिनामुदयः स रोमकनिवासिनामर्धरात्रः, यतो लङ्कातोऽपरभागे भूपरिधिचतुर्भागे रोमकम्\Dn{} एवमेते भूचतुर्थभाग[ान्तराल]व्यवस्थिताः स्थलजलसन्धिवर्तिनो देशाः परस्परमहोरात्रचतुर्भागकालदेशान्तरप्रमाणाः प्रदर्शयितव्याः\DDn\,१३\DDn{}}
\OrVerse{o-s82}{श्लोकः १४}{लङ्कोज्जयिन्यौ}
\Or{\AtKey{oL14.1}}{\hyperlink{eL14.1}{\color{Ochre}}}{\LeafS{263}देशान्तरप्रदर्शनार्थमाह—}
\VerseAs{\AtKey{oL14.2}}{स्थलजलमध्याल्लङ्का भूकक्ष्याया भवेच्चतुर्भागे\Dn{}\\\relax उज्जयिनी लङ्कायाः तच्चतुरंशे समोत्तरतः\DDn\,१४\DDn{}}
\Or{\AtKey{oL14.3-5}}{\hyperlink{eL14.3-5}{\color{Ochre}}}{स्थलमध्यान्मेरोरारभ्य जलमध्याच्च बडवामुखात् लङ्का भूकक्ष्यायाश्चतुर्थभागे व्यवस्थिता\Dn{} भूपरिधिः \Stk{३२९८\\१७\\२५}, चतुर्भागः \Stk{८२४\\६७\\१००}\Dn{} एतावत्यन्तरे व्यवस्थिता\Dn{} उज्जयिनी स्थलजलसन्धिवर्तिलङ्कायाः समोत्तरे दिग्भागे व्यवस्थिता\Dn{} तच्चतुरंशे, तस्य भूचतुर्थभागस्य चतुर्थभागे\Dn{} भूपरिधेः षोडशभागः \Stk{२०६\\६७\\४००}\Dn{} एतावत्यन्तरे लङ्कातो उज्जयिनी\Dn{}}
\Or{\AtKey{oL14.10-11}}{\hyperlink{eL14.10-11}{\color{Ochre}}}{लङ्कोज्जयिनीसमदक्षिणोत्तररेखायां वात्स्यगुल्म-चकोरपुर-प्रभृतीनि स्थानानि व्यवस्थितानि\Dn{} उज्जयिन्या उत्तरेण दशपुर-मालवनगर-चट्टशिवस्थानेश्वर-प्रभृतीनि यावन् मेरुरिति\Dn{}}
\Or{\AtKey{oL14.12-14}}{\hyperlink{eL14.12-14}{\color{Ochre}}}{सर्वे ग्रहाः करणागताः भूमध्य-समदक्षिणोत्तररेखायां भवन्ति\Dn{} पूर्वभागव्यवस्थिताः प्रथमतरमेव रविं पश्यन्ति, अतो देशान्तरफलमपनीयते\Dn{} पश्चिमभागे [व्यवस्थिताः] चिरेण पश्यन्ति, अतस्तत्र देशान्तरफलं क्षिप्यते\Dn{}}
\Or{\AtKey{oL14.15-18}}{\hyperlink{eL14.15-18}{\color{Ochre}}}{स्वदेशाक्ष-समरेखाक्षविवरभागैः त्रैराशिकम्— यदि चक्रांशकैर्भूपरिधियोजनानि लभ्यन्ते \Stk{३२९८\\१७\\२५}, तदा अक्षांशविवरभागैः किमिति, समदक्षिणोत्तररेखान्तरालयोजनानि भवन्ति कोट्यात्मकानि\Dn{} स्वदेशस्थानतो तिर्यग्व्यवस्थितोज्जयिन्यादिस्थानम्\Dn{} तस्यान्तरालयोजनानि लोकादवगतानि कर्णः\Dn{} कर्णकोटिवर्गविशेषमूलं भुजयोजनानि\Dn{}}
\Or{\AtKey{oL14.19-20}}{\hyperlink{eL14.19-20}{\color{Ochre}}}{ततो यदि व्यासार्धतुल्यावलंबके[न \ldots{} यदि] स्पष्टभूपरिधिना ग्रहभुक्तिर्लभ्यते देशान्तरयोजनैः का भुक्तिरिति देशान्तरफलं लभ्यते\Dn{} पूर्ववद्धनमृणमिति\DDn\,१४\DDn{}}
\OrVerse{o-s83}{श्लोकः १५}{भगोलदृश्यार्धम्}
\Or{\AtKey{oL15.1}}{\hyperlink{eL15.1}{\color{Ochre}}}{भगोलदृश्यादृश्यज्ञापनायाह—}
\VerseAs{\AtKey{oL15.2}}{भूव्यासार्धेनोनं दृश्यं देशात् समाद् भगोलार्धम्\Dn{}\\\relax अर्धं भूमिच्छन्नं भूव्यासार्धाधिकं चैव\DDn\,१५\DDn{}}
\Or{\AtKey{oL15.3-7}}{\hyperlink{eL15.3-7}{\color{Ochre}}}{\LeafS{264}भुवो व्यासः भूव्यासस्तस्यार्धं भूव्यासार्धम्, ५२५\Dn{} तेनोनं भगोलार्धं दृश्यमुपलभ्यते\Dn{} कस्मात् ? समाद् देशात्\Dn{} अनन्तरितः समः, महाद्रिद्रुमाद्युन्नतपदार्थरहितो देशः सम इति\Dn{} अर्धं भूमिच्छन्नं न दृश्यते भूव्यासार्धेनाधिकमदृश्यम्\Dn{}}
\Or{\AtKey{oL15.8-12}}{\hyperlink{eL15.8-12}{\color{Ochre}}}{एतज्जिज्ञासुः भूगोलपृष्ठावगाहि सूत्रं प्रसार्य पूर्वक्षितिजेऽपरक्षितिजे [च] बध्नीयात्\Dn{} भूपृष्ठस्थितस्य द्रष्टुः प्रसारितसूत्रानुसारिणी दृष्टिर्याति\Dn{} तत्र [पूर्व]प्रदेशे ज्योतींषि अर्धोदितानि पश्यति, पश्चादर्धास्तमितानि [पश्यति]\Dn{} एवं भूव्यासार्धेनोनं [गोलार्धं] गोलसूत्रान्तरालस्थितं दृश्यम्\Dn{} यदेतददृश्यं गोलार्धं गोलसूत्रान्तरालं तद् भूव्यासार्धाधिकम्\Dn{}}
\Or{\AtKey{oL15.13-16}}{\hyperlink{eL15.13-16}{\color{Ochre}}}{एतत्समायां भुवि\Dn{} यः पुनर्द्रष्टा तुंगशैलमस्तके भवति तच्छैलप्रमाणाधिकं तस्यादृश्यं भवति\Dn{} विद्याधरादयो वियति दूरे स्थिताः प्रभूतं ज्योतिश्चक्रं पश्यन्ति, [यस्माद्] उपरि दूरस्थितस्य निर्विरोधप्रसारणा दृष्टिर्भवति\Dn{} अतिदूरे स्थितो ब्रह्मा सर्वदा विवस्वन्तं पश्यति\Dn{}}
\Or{\AtKey{oL15.17-18}}{\hyperlink{eL15.17-18}{\color{Ochre}}}{[\ldots{}] त्रैराशिकम्— यदि रविकक्ष्यायां षष्टिर्नाड्यो लभ्यन्ते तदा भूव्यासार्धयोजनैः ५२५ कियत्यः\Dn{} लब्धेन द्विगुणेन सर्वदा हीनो दिवसोऽधिका रात्रिः\DDn\,१५\DDn{}}
\OrVerse{o-s84}{श्लोकः १६}{मेरुवडवामुखयोर्भगोलभ्रमणम्}
\Or{\AtKey{oL16.1}}{\hyperlink{eL16.1}{\color{Ochre}}}{मेरुबडवामुखनिवासिनां दर्शनार्थमाह—}
\VerseAs{\AtKey{oL16.2}}{देवाः पश्यन्ति भगोलार्धमुदङ्मेरुसंस्थिताः सव्यम्\Dn{}\\\relax अर्धं त्वपसव्यगतं दक्षिणबडवामुखे प्रेताः\DDn\,१६\DDn{}}
\Or{\AtKey{oL16.3-4}}{\hyperlink{eL16.3-4}{\color{Ochre}}}{[उदङ् मेरुस्थिता देवाः भगोलस्य उत्तरं] अर्धं सव्यं प्रदक्षिणगतिं पश्यन्ति\Dn{} द्वितीयमर्धं दक्षिणं ज्योतिश्चक्रस्यापसव्यमप्रदक्षिणगतिं बडवामुख[स्थिताः] प्रेताः पश्यन्ति\Dn{} [\ldots{}] सूर्यगत्यपेक्षया प्राच्यादिव्यवहारः\Dn{} यत्र विवस्वानुदेति सा प्राची, [यत्रास्तमेति सा परा]\Dn{} [\ldots{}]}
\Or{\AtKey{oL16.8-10}}{\hyperlink{eL16.8-10}{\color{Ochre}}}{देशान्तरव्यवधानादन्यथा भचक्रार्धदर्शनं भवति\Dn{} कश्चित्पुरुषः उत्तरेण गतो देशान्तरमेति तथात्वे ध्रुवमुपर्यारोहितं पश्यति, क्रमेण मेरुं प्राप्तस्योपरि ध्रुवो भवति\Dn{} मेरोरुत्तरेण दक्षिणेन ध्रुवोऽवलम्बते\Dn{} एतदुत्तरायःशलाकाग्रस्वस्तिकमुपरि निधाय दक्षिणायःशलाकाग्रस्वस्तिकं चाधोमुखं निधाय दर्शयेत्\Dn{} \LeafS{265}तथा लङ्कास्थस्य यो विषुवन्मार्गप्रदेशः पूर्वापरः प्रतिभासते स मेरुस्थानां क्षितिजासक्तः\Dn{} एवं बडवामुखस्थानामपि चक्रवत् भास्करः प्रतिभासते\DDn\,१६\DDn{}}
\OrVerse{o-s85}{श्लोकः १७}{देवासुरपितृनराणां दिनानि}
\Or{\AtKey{oL17.1}}{\hyperlink{eL17.1}{\color{Ochre}}}{मेरुबडवामुखस्थाः कियन्तं कालं रविं पश्यन्तीत्याह—}
\VerseAs{\AtKey{oL17.2}}{रविवर्षार्धं देवाः पश्यन्त्युदितं रविं तथा प्रेताः\Dn{}\\\relax शशिमासार्धं पितरः शशिगाः, कुदिनार्धमिह मनुजाः\DDn\,१७\DDn{}}
\Or{\AtKey{oL17.3-4}}{\hyperlink{eL17.3-4}{\color{Ochre}}}{देवा मेरुनिवासिनो मेषादिषु षट्सु राशिषु समुद्गतं सूर्यं रविवर्षार्धं पश्यन्ति षण्मासान्यावदित्यर्थः, प्रदक्षिणं चक्रवद् भ्रमन्तं क्षितिजासक्तं क्रमेण चतुर्विंशतिक्रान्तिभागान्यावत् परित्यक्तक्षितिजं पश्यन्ति\Dn{} एवं प्रेता अपि रविवर्षार्धमेव सकृदुद्गतं सूर्यं पश्यन्ति दक्षिणगोले षट्सु राशिषु\Dn{}}
\Or{\AtKey{oL17.5-7}}{\hyperlink{eL17.5-7}{\color{Ochre}}}{शशिमासार्धं पितरः शशिगाः, शशिनं गच्छन्तीति शशिगाः, चन्द्रलोकनिवासिनः पितरः शशिनो मासार्धं पञ्चदशतिथयः एतावन्तं कालं पश्यन्ति\Dn{} पितॄणाममावास्यायामुपरि सविता भवति\Dn{} [तत्] तेषामहर्मध्यम्\Dn{} ततो यथा यथा सविता प्रतिपदादिषु परतोऽवलम्बते तथा तथा पितॄणां मध्याह्नोत्तरभागः, राशित्रयान्तरितोऽस्तमेति, अस्तमितः पक्षेण राशिषडन्तरितः प्राच्यामुदेति\Dn{} अतस्तेषां पक्षोऽहः, पक्षो रात्रिरिति\Dn{}}
\Or{\AtKey{oL17.10-12}}{\hyperlink{eL17.10-12}{\color{Ochre}}}{कुदिनार्धमिह मनुजाः\Dn{} कुदिनं भूदिनं रव्युदयाद्रव्युदयं यावत्, तदर्धमिह मनुजाः पश्यन्ति\Dn{} सर्वं यथावत् स्थितं गोले प्रदर्शयेदिति\DDn\,१७\DDn{}}
\OrVerse{o-s86}{श्लोकः १८}{पूर्वापरदक्षिणोत्तरक्षितिजानि}
\Or{\AtKey{oL18.1}}{\hyperlink{eL18.1}{\color{Ochre}}}{खगोले क्षितिजमण्डलप्रदर्शनायाह—}
\VerseAs{\AtKey{oL18.2}}{पूर्वापरमधऊर्ध्वं मण्डलमथ दक्षिणोत्तरं चैव\Dn{}\\\relax क्षितिजं समपार्श्वस्थं भानां यत्रोदयास्तमयौ\DDn\,१८\DDn{}}
\Or{\AtKey{oL18.3-5}}{\hyperlink{eL18.3-5}{\color{Ochre}}}{पूर्वापरमण्डलं तदिह खगोलप्रमाणम्\Dn{} स एव ऊर्ध्वम् उपर्यधोवगाहि सर्वभपञ्जराणाम्\Dn{} तथा दक्षिणोत्तरं अन्यन्मण्डलं तावत्प्रमाणं, दक्षिणोत्तरावगाहि याम्योत्तरमण्डलमुपर्यधश्च जनितस्वस्तिकम्\Dn{} क्षितिजं समपार्श्वस्थं तथाऽन्यत् मण्डलं तावदेव\Dn{} समपार्श्वावगाहि परिकरवद् दिक्चतुष्टयजनितस्वस्तिकं क्षितिज इत्युच्यते\Dn{} भानां यत्रोदयास्तमयौ\Dn{} यत्र मण्डले भानामुदयास्तमयौ लक्ष्येते\Dn{}}
\Or{\AtKey{oL18.10-11}}{\hyperlink{eL18.10-11}{\color{Ochre}}}{\LeafS{266}हरिजमिति कैश्चिदुच्यते\Dn{} अयं खगोलः सर्वभपञ्जराणां बहिरवतिष्ठते\DDn\,१८\DDn{}}
\OrVerse{o-s87}{श्लोकः १९}{उन्मण्डलम्}
\Or{\AtKey{oL19.1}}{\hyperlink{eL19.1}{\color{Ochre}}}{उन्मण्डलप्रदर्शनायाह—}
\VerseAs{\AtKey{oL19.2}}{पूर्वापरदिग्लग्नं क्षितिजादक्षाग्रयोश्च लग्नं यत्\Dn{}\\\relax उन्मण्डलं भवेत् तत् क्षयवृद्धी यत्र दिवसनिशोः\DDn\,१९\DDn{}}
\Or{\AtKey{oL19.3-5}}{\hyperlink{eL19.3-5}{\color{Ochre}}}{दक्षिणोत्तरक्षितिजस्वस्तिकाद् याम्योत्तरमण्डले स्वदेशाक्षभागतुल्येऽन्तरे वेधे कृत्वा लोहशलाकाग्रे प्रवेश्य गोलं निदध्यात्\Dn{} तत्र उन्मण्डलं दर्शयेत्\Dn{} पूर्वापरदिग्लग्नं पूर्वापरयोर्दिशोर्लग्नम्\Dn{} क्षितिजादक्षाग्रयोश्च लग्नं यत्\Dn{} दक्षिणोत्तरक्षितिजस्वस्तिकयोरुपर्यधः स्वदेशाक्षभागतुल्येऽन्तरे लग्नं कारयेत्\Dn{} तदुन्मण्डलम्\Dn{} उदयमण्डलमुन्मण्डलम्\Dn{} यत्र मण्डले दिवसस्य रात्रेश्च क्षयवृद्धी लक्ष्येते\Dn{}}
\Or{\AtKey{oL19.11-15}}{\hyperlink{eL19.11-15}{\color{Ochre}}}{विषुवति उन्मण्डलक्षितिजयोरेकत्वाद्दिवसनिशोः क्षयवृद्धी न स्तः\Dn{} विषुवत उत्तरेणोन्मण्डलमुपरि क्षितिजमधोऽवतिष्ठते\Dn{} तस्मादुत्तरगोलेऽप्राप्त एवोन्मण्डलं [सविता] चरदलघटिकाप्रमाणेनोदेति\Dn{} पश्चादुन्मण्डलमतिक्रान्तोऽस्तमेति\Dn{} अतो दिवस उत्तरगोले वर्धते\Dn{}}
\Or{\AtKey{oL19.16-19}}{\hyperlink{eL19.16-19}{\color{Ochre}}}{दक्षिणगोले उन्मण्डलमतिक्रान्तः क्षितिजादुदेति\Dn{} अप्राप्त एवास्तमेति\Dn{} अतो दक्षिणगोले रात्रिरुपचीयते\Dn{} अतस्तत्तुल्या दिवसनिशोः क्षयवृद्धी\Dn{} तदर्थं त्रैराशिकम्— यदि षष्ट्या ग्रहभुक्तिर्लभ्यते, तदा चरदलघटिकाभिः कियतीति\Dn{} लब्धमुत्तरगोले रवावुदये विशोधयेत्\Dn{} याम्ये विपरीतम्\Dn{} एवमुत्तरदिशि व्यवस्थितानां क्रमेण दिवसनिशोर्महत्यौ क्षयवृद्धी भवतः\Dn{}}
\Or{\AtKey{oL19.24-26}}{\hyperlink{eL19.24-26}{\color{Ochre}}}{यत्र देशे रविर्मिथुनान्तस्थो नास्तमेति, षष्टिर्नाड्यो दिवसः, तत्र त्रिंशद्घटिकाश्चरं, पञ्चदशघटिकाश्चरार्धम्\Dn{} तस्य काष्ठस्य ज्या चरज्या\Dn{} तया विपरीतकर्मणा क्षितिज्याऽऽनीयते— यदि व्यासार्धस्येयं [व्यासार्धतुल्या] चरज्या तदा मिथुनान्तस्वाहोरात्रार्धस्य केति मिथुनान्तस्वाहोरात्रार्धतुल्या क्षितिज्या लभ्यते\Dn{}}
\Or{\AtKey{oL19.27-29}}{\hyperlink{eL19.27-29}{\color{Ochre}}}{तस्याः क्षितिज्याया मिथुनान्तापक्रमज्यायाश्च वर्गयुतेर्मूलमर्काग्रा त्रिज्यातुल्या\Dn{} तेन तत्र देशे याम्योत्तरे क्षितिजादुपरि क्रमेण [सम]मण्डलमवगाह्य खमध्याद्दक्षिणेन द्विचत्वारिंशद्भागे [याम्योत्तरमतिक्रम्य] ततः प्रथमोदये पुनः क्षितिजमाप्नोति चैव\Dn{} तत्र षष्टिर्नाड्यो दिवस उपलक्ष्यते\Dn{}}
\Or{\AtKey{oL19.30-31}}{\hyperlink{eL19.30-31}{\color{Ochre}}}{स्वार्काग्रतः [\ldots{}]— अर्काग्रया इष्टतुल्यया क्षितिज्या लभ्यते व्यासार्धेन किमिति\Dn{} गुणकभाजकयोस्तुल्यत्वान्नष्टयोः क्षितिज्याप्रमाणाऽक्षज्या भवति\Dn{}}
\Or{\AtKey{oL19.32-34}}{\hyperlink{eL19.32-34}{\color{Ochre}}}{तत्कथम् ? अक्षः षट्षष्टिभागाः\Dn{} तत्र देशे व्यभिचाराद् ग्रहगतिः\Dn{} उत्तरेण तस्मादियं व्यवस्था नास्तीति\DDn\,१९\DDn{}}
\OrVerse{o-s88}{श्लोकः २०}{द्रष्टृमध्यम्}
\Or{\AtKey{oL20.1}}{\hyperlink{eL20.1}{\color{Ochre}}}{\LeafS{267}प्राच्यादिव्यवस्थाप्रतिपादनायाह—}
\VerseAs{\AtKey{oL20.2}}{पूर्वापरदिग्रेखाधश्चोर्ध्वा दक्षिणोत्तरस्था च\Dn{}\\\relax एतासां सम्पातो द्रष्टा यस्मिन् भवेद् देशे\DDn\,२०\DDn{}}
\Or{\AtKey{oL20.3-5}}{\hyperlink{eL20.3-5}{\color{Ochre}}}{पूर्वापररेखा, अधश्चोर्ध्वा च या रेखा, दक्षिणोत्तरस्था च\Dn{} च[कारः] समुच्चये\Dn{} एतासां रेखाणां सम्पातः एकत्र योगः, यस्मिन् देशे द्रष्टा तत्र तत्र तासां सम्पातः\Dn{}}
\Or{\AtKey{oL20.6-8}}{\hyperlink{eL20.6-8}{\color{Ochre}}}{तस्मात् द्रष्टृवशात् दिग्व्यवस्था\Dn{} यत्र द्रष्टा रविमुद्गच्छन् पश्यति सा प्राची, यत्र [रविः] मध्याह्नं करोति सा दक्षिणा, यत्रास्तमेति सा परा, यत्रार्धरात्रं करोति सोत्तरा\Dn{} सर्वेषामुत्तरो मेरुः\Dn{} लङ्कानिवासिनां यदा मध्याह्ने रविर्भवति रोमकनिवासिनामुदेति\Dn{} तत्र लङ्काप्रदेशे तेषां प्राची\Dn{} तदपेक्षया स्वस्थानादुत्तरो मेरुः प्रतिभासते\Dn{} यदा रोमके मध्याह्नः तदा सिद्धपुरनिवासिनामुदयः [तत्र रोमकप्रदेशे तेषां प्राची]\Dn{} तदपेक्षया तेषां स्वस्थानादुत्तरो मेरुः\Dn{} एवं यमकोट्यामपि\Dn{}}
\Or{\AtKey{oL20.15-19}}{\hyperlink{eL20.15-19}{\color{Ochre}}}{भूमौ यावत्तावत्प्रमाणं वृत्तमालिख्य पूर्वाह्णे[ऽपराह्णे च] छायां लक्षयेत्\Dn{} यत्र प्रदेशे शङ्कुच्छाया वृत्तं प्रविशति सा पश्चिमा\Dn{} यत्र निर्याति सा प्राची\Dn{} तदग्रयोर्मत्स्यमुत्पाद्य तन्मुखपुच्छस्पृक्सूत्रं प्रसारयेत्\Dn{} सा दक्षिणोत्तरा दिग्भवति\Dn{} अथवा त्रिच्छायाग्रमत्स्यद्वयमुखपुच्छस्पृक्सूत्रद्वयसम्पात उत्तरा दक्षिणा च\Dn{} [अथवा दिक्] प्रसाधनीया चित्रास्वात्योः\DDn\,२०\DDn{}}
\OrVerse{o-s89}{श्लोकः २१}{दृङ्मण्डलं दृक्क्षेपमण्डलं च}
\Or{\AtKey{oL21.1}}{\hyperlink{eL21.1}{\color{Ochre}}}{[दृङ्मण्डल-दृक्क्षेपमण्डलस्वरूपमाह—]}
\VerseAs{\AtKey{oL21.2}}{ऊर्ध्वमधस्ताद् द्रष्टुर्ज्ञेयं दृङ्मण्डलं ग्रहाभिमुखम्\Dn{}\\\relax दृक्क्षेपमण्डलमपि प्राग्लग्नं स्यात् त्रिराश्यूनम्\DDn\,२१\DDn{}}
\Or{\AtKey{oL21.3-5}}{\hyperlink{eL21.3-5}{\color{Ochre}}}{दृङ्मण्डलं [द्रष्टुः ऊर्ध्वमधस्तात्] ग्रहाभिमुखम् [भवति]\Dn{} यत्र द्रष्टा भवति तत्रास्य मध्यं, यत्र ग्रहस्तत्रास्य परिधिः, यावान् दृग्ग्रहयोरन्तरं तावता विष्कम्भार्धेन दृङ्मण्डलं प्रदृश्यम्\Dn{} तदेव मध्याह्नस्थिते ग्रहे दृक्क्षेपमण्डलं भवति\Dn{} दृक्क्षेपमण्डलमपि\Dn{} सममण्डलमध्याद्दक्षिणेन उत्तरेण वा यत्र ग्रहाभिमुखं दृष्टेः क्षेपस्तत्र यो महाप्रमाणकक्ष्यो ग्रहः स स्तोकतरं क्षिप्यते, अल्पप्रमाणकक्ष्यो बहुतरं क्षिप्यत इति\Dn{} एतन्मध्याह्ने दृग्ज्याप्रमाणव्यासार्धेन सममण्डलमध्याद् बध्नीयात्\Dn{}}
\Or{\AtKey{oL21.9-12}}{\hyperlink{eL21.9-12}{\color{Ochre}}}{अस्यानयनोपायः—प्राग्लग्नं स्यात् त्रिराश्यूनम्\Dn{} पर्वकालघटिकाः पूर्वाह्णे दिनार्धाच्छोधयेत्\Dn{} शेषप्राणांस्त्रैराशिकानीतरविभुक्तलङ्कोदयप्राणैरूनीकुर्यात्\Dn{} शेषेभ्यो यावल्लङ्कोदयप्राणाः शुध्यन्ति तावच्छोध्याः\Dn{}}
\Or{\AtKey{oL21.13-16}}{\hyperlink{eL21.13-16}{\color{Ochre}}}{\LeafS{268}तावन्त एव राशयो विशोध्यन्ते\Dn{} शेषप्राणांस्त्रिंशता गुणयेत्, अशुद्धलङ्कोदयेन विभजेत्, लब्धं भागादि पूर्वविशोधितैरेव शोधयेत्\Dn{} पूर्वाह्णे मध्यलग्नं भवति\Dn{} अपराह्णेऽधिकत्वाद्रवेः यावन्तो लङ्कोदया विशुध्यन्ति तावन्तः प्रक्षिप्य लग्नं क्रियते\Dn{}}
\Or{\AtKey{oL21.17-18}}{\hyperlink{eL21.17-18}{\color{Ochre}}}{आचार्येण स्थूलप्रकृत्या इष्टघटिकाभिः पूर्वलग्नं लग्नविधिना कृत्वा त्रिराश्यूनं क्रियते, मध्यलग्नं भवतीति\Dn{} राशयो लङ्कोदयैर्मध्यमवगाहन्त इति लङ्कोदयैर्यन्मध्यलग्नं तत् सूक्ष्ममिति\Dn{} तस्यापक्रमकाष्ठं स्वदेशाक्षभागयुतं समदिशोर्भिन्नदिशोर्विशुद्धं खमध्यरविकक्ष्यान्तरालं भवति\Dn{} तस्य जीवा मध्यज्येति उच्यते\Dn{}}
\Or{\AtKey{oL21.21-23}}{\hyperlink{eL21.21-23}{\color{Ochre}}}{चन्द्रस्यापक्रमकाष्ठं विक्षेपयुतं वियुतं क्रियते\Dn{} यतो विमण्डले चन्द्रः ततोऽक्षभागयुतवियुतस्य ज्या चन्द्रमध्यज्या भवति\Dn{} अनयाऽत्र मध्यज्या व्याख्याता\DDn\,२१\DDn{}}
\OrVerse{o-s90}{श्लोकः २२}{गोलयन्त्रम्}
\Or{\AtKey{oL22.1}}{\hyperlink{eL22.1}{\color{Ochre}}}{स्वयंवहगोलयन्त्रप्रतिपादनायाह—}
\VerseAs{\AtKey{oL22.2}}{काष्ठमयं समवृत्तं समन्ततः समगुरुं लघुं गोलम्\Dn{}\\\relax पारततैलजलैस्तं भ्रमयेत् स्वधिया च कालसमम्\DDn\,२२\DDn{}}
\Or{\AtKey{oL22.3-7}}{\hyperlink{eL22.3-7}{\color{Ochre}}}{काष्ठैर्निर्मितं काष्ठमयं श्रीपर्ण्यादिभिः पूर्ववत्\Dn{} समवृत्तम्\Dn{} सर्वेषु प्रदेशेषु [समं], न हीनाधिकमिति\Dn{} समगुरुम्\Dn{} समन्ततः समा गुरुता कार्या\Dn{} यद्यतिमात्रगुरुर्भवति पाषाणवन्निश्चलस्स्यात्, [अतः] समवृत्तं समगुरुम्\Dn{} लघुम् अत्रापि समशब्दो प्रयोक्तव्यः\Dn{}}
\Or{\AtKey{oL22.10-13}}{\hyperlink{eL22.10-13}{\color{Ochre}}}{एतद्गुणविशिष्टं गोलं कथं भ्रमयेत् ? पारततैलजलैरिति\Dn{} स्वधिया च स्वकीयप्रज्ञया च तं भ्रमयेत्\Dn{} कालसमं कालेन समं कालसमम्\Dn{} कालसममहोरात्रसमं यथा भ्रमति तथा भ्रमयेत्\Dn{} तद्यथा— षष्टिघटिकाङ्कितस्वाहोरात्रमण्डले कन्यातुलासन्धिप्रदेशे कीलकमीषदुन्नतमेकं कारयेत्\Dn{} सिद्धपूर्वापरदक्षिणोत्तरस्थाने जलपात्रमेकं स्थापयेत्\Dn{} पात्रं च समं वत्तं दीर्घं [तल]मध्यनिहितसूक्ष्मच्छिद्रं घटिकाषष्ट्या जलपूर्णं यथा रिक्तं भवति तथा स्वधिया प्रसाध्य ततः कर्म क्रियते\Dn{}}
\Or{\AtKey{oL22.17-19}}{\hyperlink{eL22.17-19}{\color{Ochre}}}{यावत् पात्रादुदकं स्रवति तावद् गुरुत्वादलाबु जलवशादधोगच्छन् गोलमाकर्षति\Dn{} एवं सकृद्युक्तो गोलः परमार्थभगोलवदहोरात्रे भ्रमति\Dn{} प्रथमं ताम्रकीलके पाशकसूत्रस्यैकमग्रं बध्वा गोलयन्त्रमधस्तात् प्रभृति परिवेष्ट्य तत्रैव प्रदेशे सूत्रं प्रापयेद् इति क्रमः\DDn\,२२\DDn{}}
\OrVerse{o-s91}{श्लोकः २३}{अक्षावलम्बकौ}
\Or{\AtKey{oL23.1}}{\hyperlink{eL23.1}{\color{Ochre}}}{विषुवज्ज्याप्रदेशप्रतिपादनायाह—}
\VerseAs{\AtKey{oL23.2}}{दृग्गोलार्धकपाले ज्यार्धेन विकल्पयेद् भगोलार्धम्\Dn{}\\\relax विषुवज्जीवाक्षभुजा तस्यास्त्ववलम्बकः कोटिः\DDn\,२३\DDn{}}
\Or{\AtKey{oL23.3-6}}{\hyperlink{eL23.3-6}{\color{Ochre}}}{\LeafS{269}दृग्गोलार्धं घट-कपाल-वदवस्थितत्वाद् दृग्गोलार्धकपालम्\Dn{} भगोलार्धमेव केवलं दृश्यते\Dn{} येन व्यवहारो दृश्यः\Dn{} भगोलार्धं जातावेकवचनम्\Dn{} ज्यार्धेन विकल्पयेत्\Dn{} भूमौ वृत्तमालिख्य पूर्वापरदक्षिणोत्तरदिक्चिह्नितं कृत्वैकैकस्मिन् चतुर्थभागे राशित्रयमङ्कयेत्\Dn{} पुनरेकैको राशिरष्टधा विभजेत्\Dn{} तत्र सूत्राणि प्रसारयितव्यानि\Dn{} तानि ज्यासूत्राणि\Dn{} तदर्धानि ज्यार्धानि\Dn{}}
\Or{\AtKey{oL23.13-16}}{\hyperlink{eL23.13-16}{\color{Ochre}}}{अथवाऽन्यो विकल्पक्रमः\Dn{} विषुवज्जीवाक्षभुजा\Dn{} सममण्डलस्य विषुवत उत्तरेण अक्षतुल्यान्तरेऽवस्थितत्वादक्ष इत्युच्यते\Dn{} तस्याक्षकाष्ठस्य भुजा, अक्षज्या विषुवज्ज्येति पर्यायाः\Dn{} व्यासार्धं कर्णः\Dn{} भुजाकर्णकृतिविशेषमूलमवलम्बकः\Dn{} सा कोटिरिति\Dn{} एतद् गोले प्रदर्शयेत्\Dn{}}
\Or{\AtKey{oL23.21-24}}{\hyperlink{eL23.21-24}{\color{Ochre}}}{सममण्डलमध्यात् दक्षिणेनाक्षज्यातुल्येऽन्तरे सूत्रस्यैकमग्रं बध्वा ग्रहं प्रापयेत्\Dn{} सोऽवलम्बकः\Dn{} भुजाकोटिवर्गयोगस्य मूलं कर्णो व्यासार्धमिति\Dn{} एवमन्यत्रापि दृग्गोलार्धे कल्पितज्यार्धेषु भुजाकोटिकर्णव्यवस्था कल्पनीया\DDn\,२३\DDn{}}
\OrVerse{o-s92}{श्लोकः २४}{स्वाहोरात्रार्धम्}
\Or{\AtKey{oL24.1}}{\hyperlink{eL24.1}{\color{Ochre}}}{अपक्रमादिभिर्भुजादिकल्पनामाह—}
\VerseAs{\AtKey{oL24.2}}{इष्टापक्रमवर्गं व्यासार्धकृतेर्विशोध्य यन्मूलम्\Dn{}\\\relax विषुवदुदग्दक्षिणतस्तदहोरात्रार्धविष्कम्भः\DDn\,२४\DDn{}}
\Or{\AtKey{oL24.3-4}}{\hyperlink{eL24.3-4}{\color{Ochre}}}{सूर्यस्येष्टापक्रमज्यायाश्चन्द्रस्येष्टापक्रमज्यायाश्च यो वर्गः स इष्टापक्रमवर्गः\Dn{} तं व्यासार्धकृतेर्विशोध्य [शेषस्य] यन्मूलं तद् विषुवत उत्तरेण दक्षिणेन वा अहोरात्रस्य विष्कम्भो भवति\Dn{} क्रान्तिज्या भुजा\Dn{} व्यासार्धं कर्णः\Dn{} तयोर्यद्वर्गविशेषमूलं तत्स्वाहोरात्रार्धविष्कम्भः\Dn{} पूर्वविधिना तद् उत्तरगोले उत्तरेण, दक्षिणगोले दक्षिणेन प्रदर्शयेत्\DDn\,२४\DDn{}}
\OrVerse{o-s93}{श्लोकः २५}{लङ्कोदयप्राग्ज्याः}
\Or{\AtKey{oL25.1}}{\hyperlink{eL25.1}{\color{Ochre}}}{लङ्कोदयप्राणानयनमाह—}
\VerseAs{\AtKey{oL25.2}}{इष्टज्यागुणितमहोरात्रव्यासार्धमेव काष्ठान्त्यम्\Dn{}\\\relax स्वाहोरात्रार्धहृतं फलमजाल्लङ्कोदयप्राग्ज्याः\DDn\,२५\DDn{}}
\Or{\AtKey{oL25.3-5}}{\hyperlink{eL25.3-5}{\color{Ochre}}}{इष्टज्या इति मेषवृषमिथुनान्तज्या गृह्यन्ते\Dn{} एताभिर्गुणितम् अहोरात्रव्यासार्धं स्वाहोरात्रार्धविष्कम्भ इत्यर्थः\Dn{} काष्ठस्य अन्तः काष्ठान्तः, तत्र भवं काष्ठान्त्यम्\Dn{} नवतिर्भागाः यस्मिन् [काष्ठे तस्यान्ते भवं] यत् स्वहोरात्रार्धं तदेव [इष्ट]ज्याभिर्गुणितं स्वहोरात्रार्धहृतं स्वकीयस्वकीयाहोरात्रार्धहृतं फलमिष्टलङ्कोदयप्राग्ज्याः\Dn{} अजान्मेषात्प्रभृति काष्ठं भवतीति काष्ठीक्रियते\Dn{}}
\Or{\AtKey{oL25.8-11}}{\hyperlink{eL25.8-11}{\color{Ochre}}}{\LeafS{270}[मिथुनान्त]प्राग्ज्याकाष्ठाद् वृषान्तप्राग्ज्याकाष्ठं विशोधयेत्\Dn{} शेषं मिथुनस्य लङ्कोदयप्राणाः\Dn{} [एवं] वृषान्तप्राग्ज्याकाष्ठात् [मेषान्तप्राग्ज्याकाष्ठं विशोधयेत्\Dn{} शेषं वृषभस्य लङ्कोदयप्राणाः]\Dn{} स्वरूपत एव मेष[लङ्को]दयप्राणा भवन्ति\DDn\,२५\DDn{}}
\OrVerse{o-s94}{श्लोकः २६}{क्षितिज्या}
\Or{\AtKey{oL26.1}}{\hyperlink{eL26.1}{\color{Ochre}}}{दिननिशोः क्षयवृद्धिप्रतिपादनायाह—}
\VerseAs{\AtKey{oL26.2}}{इष्टापक्रमगुणितामक्षज्यां लम्बकेन हृत्वा या\Dn{}\\\relax स्वाहोरात्रे क्षितिजा क्षयवृद्धिज्या दिननिशोः सा\DDn\,२६\DDn{}}
\Or{\AtKey{oL26.3-5}}{\hyperlink{eL26.3-5}{\color{Ochre}}}{इष्टापक्रमेण गुणितां इष्टापक्रमगुणिताम्\Dn{} [इष्टापक्रमगुणिताम्] अक्षज्यां लम्बकेन हृत्वा फलं स्वाहोरात्रमण्डले क्षितिज्या भवति\Dn{} तत्रेष्टापक्रमज्या कोटिः, क्षितिज्या भुजा, तद्वर्गयुतिमूलं कर्णः अर्काग्रा भवतीति\Dn{}}
\Or{\AtKey{oL26.6-9}}{\hyperlink{eL26.6-9}{\color{Ochre}}}{पूर्वापरस्वस्तिकयोरर्काग्रयोस्सूत्रं बध्वा भुजकोटिवासना प्रदर्श्या\Dn{} क्षितिजोन्मण्डलयोरन्तरं क्षितिजेति\Dn{} तया दिननिशोः क्षयवृद्धी\Dn{} पूर्वक्षितिजादुपर्यधोव्यवस्थितोन्मण्डल[क्षितिजयोर्मध्ये ज्या]वत् सा प्रदर्श्यते\DDn\,२६\DDn{}}
\OrVerse{o-s95}{श्लोकः २७}{स्वदेशराश्युदयाः}
\Or{\AtKey{oL27.1}}{\hyperlink{eL27.1}{\color{Ochre}}}{राश्युदयकालप्रतिपादनायाह—}
\VerseAs{\AtKey{oL27.2}}{उदयति हि चक्रपादश्चरदलहीनेन दिवसपादेन\Dn{}\\\relax प्रथमोऽन्त्यश्चाथान्यौ तत्सहितेन क्रमोत्क्रमशः\DDn\,२७\DDn{}}
\Or{\AtKey{oL27.3-6}}{\hyperlink{eL27.3-6}{\color{Ochre}}}{उदयति दर्शनं याति, अर्धम् उपरि चक्रपादः, त्रयो राशयः\Dn{} चरदलहीनेन दिवसपादेन इत्यनेन लङ्कोदयास्त्रयः परिगृह्यन्ते\Dn{} यतस्त्रिभिर्मेषादिलङ्कोदयैः पञ्चदशघटिकास्ता स्वाहोरात्रचतुर्थोंशः, ततः क्रमेण व्यवस्थितलङ्कोदयप्राणेभ्यो मेषादिचरदलप्राणान् स्वदेशाक्षोत्पन्नान् स्वकीयान् विशोधयेत्\Dn{} मेषादीनां स्वदेशोदया भवन्ति\Dn{}}
\Or{\AtKey{oL27.7-11}}{\hyperlink{eL27.7-11}{\color{Ochre}}}{अन्त्यश्चक्रपादो मीनकुम्भमकराः\Dn{} एतेऽपि चरदलहीनेन चक्रपादेनोदयन्ति\Dn{} चरदलसहितेन दिवसपादेन\Dn{} अत्रापि दिवसपादग्रहणेन कर्कटसिंहकन्याया उत्क्रमेण लङ्कोदया गृह्यन्ते\Dn{} तेन कर्कटसिंहकन्यायाश्चरप्राणैरुत्क्रमेण सहिता उदयन्ति\Dn{} क्रमोत्क्रमश इति\Dn{} क्रमोत्क्रमगत्या क्रमेण चरदलहीना मेषवृषमिथुनाः, उत्क्रमेण सहिताः कर्कटसिंहकन्याः\Dn{} एत एवोत्क्रमेण तुलावृश्चिकधनूंषि\Dn{} ततो मकरकुम्भमीना उत्क्रमेण चरदलहीनाः\Dn{}}
\Or{\AtKey{oL27.16-21}}{\hyperlink{eL27.16-21}{\color{Ochre}}}{मेषवृषमिथुनाः क्रमेण अपमण्डले तिर्यग्व्यवस्थिताः, तेन मेषः शीघ्रमुदेति अतश्चरदलासुभिरपचीयते\Dn{} \LeafS{271}एवं वृषो मिथुनश्च\Dn{} एतैर्मकरादयो व्याख्याताः\Dn{} कर्कटसिंहकन्याः [तद्भिन्न]संस्थानत्वात् चिरेणोद्गच्छन्ति\Dn{} अतश्चरदलप्राणैरुपचीयन्ते\Dn{} एतैस्तुलादयो व्याख्याताः\Dn{}}
\Or{\AtKey{oL27.22-23}}{\hyperlink{eL27.22-23}{\color{Ochre}}}{क्षितिज्या व्यासार्धगुणा स्वाहोरात्रार्धहृता चरज्या, तत्काष्ठं चरदलप्राणाः\Dn{} पृथग् मेषादीनां लङ्कोदयवदुत्पाद्याः\Dn{}}
\Or{\AtKey{oL27.24-28}}{\hyperlink{eL27.24-28}{\color{Ochre}}}{स्वदेशराश्युदयैः इष्टकाललग्नार्थं सूर्योदयात्प्रभृति घटिकाः प्राणीकृत्य सूर्यभोग्यराश्युदयप्राणास्तेभ्यो विशोधयेत्\Dn{} सूर्ये भोग्यांशं क्षेप्यम्\Dn{} पुनर्यावन्तो राश्युदयाश्शुद्ध्यन्ति तावन्तो विशोध्य सूर्ये राशयः क्षिप्यन्ते\Dn{} शेषं त्रिंशता गुणितम् अशुद्धोदयभक्तं भागादि वर्धितरवौ क्षिपेत्\Dn{} लग्नं भवति\Dn{}}
\Or{\AtKey{oL27.29-31}}{\hyperlink{eL27.29-31}{\color{Ochre}}}{एवं रात्रावपि रात्रिगतघटिका दिनमानघटिकासु प्रक्षिप्य लग्नमनेन विधिना कर्तव्यम्\Dn{} रात्रिशेषघटिकाभिः विपरीतकर्मणा रवेर्गतभागादिना तदुत्क्रमेण यावन्त उदयप्राणा विशुद्धेयुः तावन्तः शोधनीयाः\Dn{} शेषं त्रिंशता गुणितं वर्तमानोदयभक्तं भागादि शोधितमुदयलग्नम्\Dn{}}
\Or{\AtKey{oL27.32-34}}{\hyperlink{eL27.32-34}{\color{Ochre}}}{अथ रवेर्लग्नस्य चान्तरकालसाधनम्\Dn{} रवेरभुक्तभागैरभ्युदयं संगुण्य त्रिंशता भजेत्\Dn{} लब्धं रवेरभुक्तप्राणाः\Dn{} एवं लग्नभुक्तभागैः तदुदयं संगुण्य त्रिंशता विभजेत्\Dn{} लब्धं लग्नभुक्तप्राणाः\Dn{} अन्तरप्राणयुक्ताः षड्भिर्भक्ता विघटिकाः, षष्ट्या घटिकाः, सूर्योदयादारभ्य भवन्ति\DDn\,२७\DDn{}}
\OrVerse{o-s96}{श्लोकः २८}{इष्टशङ्कुः}
\Or{\AtKey{oL28.1}}{\hyperlink{eL28.1}{\color{Ochre}}}{[इष्टकालशङ्क्वानयनार्थमाह—]}
\VerseAs{\AtKey{oL28.2}}{स्वाहोरात्रेष्टज्यां क्षितिजादवलम्बकाहतां कृत्वा\Dn{}\\\relax विष्कम्भार्धविभक्ते दिनस्य गतशेषयोः शङ्कुः\DDn\,२८\DDn{}}
\Or{\AtKey{oL28.3-6}}{\hyperlink{eL28.3-6}{\color{Ochre}}}{[स्वाहोरात्रे]ष्टज्यानयनं दिनगतशेषघटिकाभ्यः\Dn{} उत्तरगोले क्षितिज[मुन्मण्डला]दधो व्यवस्थितमतश्चरदलघटिकाः [दिनगतशेषघटिकाभ्यः] विशोध्य निष्पन्नाः उन्मण्डलावधेर्भवन्ति\Dn{} ताः प्राणीकृत्य जीवा ग्राह्या\Dn{} चरदलज्यया सौम्येतरगोलयोर्युतवियुता क्षितिजावधेर्भवति\Dn{}}
\Or{\AtKey{oL28.7-9}}{\hyperlink{eL28.7-9}{\color{Ochre}}}{[अतः त्रैराशिकम्]— यदि व्यासार्धमण्डले इयं ज्या भवति स्वाहोरात्रार्धमण्डले कियतीति क्षितिजमण्डलावधेः स्वाहोरात्रेष्टज्याभिधीयते\Dn{} तामिष्टज्यामवलम्बकाहतां कृत्वा विष्कम्भार्धेन व्यासार्धेन विभजेत्\Dn{} दिवसस्य पूर्वाह्णे गतस्य, अपराह्णे शेषस्य शङ्कुर्भवति\Dn{}}
\Or{\AtKey{oL28.10-13}}{\hyperlink{eL28.10-13}{\color{Ochre}}}{चन्द्रशङ्क्वानयनम्\Dn{} रात्रौ चन्द्रच्छाया उपलक्षयेत्\Dn{} तत्र पूर्वकपाले चन्द्रमस इष्टकालघटिकाः, अपरकपाले तु चन्द्रास्तलग्नान्तरालघटिकाः चन्द्रमसः शेषघटिका आनीय इष्टकर्म\Dn{} चन्द्रस्वाहोरात्रार्धं क्षितिज्यां चरदलज्यां चानीय चरदलविपर्ययनिष्पन्नप्राणैः सूर्यवत् कर्म कर्तव्यम्\Dn{}}
\Or{\AtKey{oL28.14-17}}{\hyperlink{eL28.14-17}{\color{Ochre}}}{\LeafS{272}अथ स्वाहोरात्रेष्टज्या द्वादशगुणा विषुवत्कर्णेन भक्ता इष्टशङ्कुर्भवति\Dn{} अथवा चरदलेनाधिकोनघटिकाज्यां चरदलज्याविपर्ययनिष्पन्नां, लम्बकगुणितां स्वाहोरात्रेण संगुण्य त्रिज्यावर्गेण [विभज्य] शङ्कुलब्धिः\Dn{} अथवा तां द्वादशगुणस्वाहोरात्रेण संगुण्य विषुवत्कर्णगुणव्यासार्धेन भजेत्\Dn{} फलं शङ्कुः\Dn{}}
\Or{\AtKey{oL28.18-19}}{\hyperlink{eL28.18-19}{\color{Ochre}}}{दिवसगतघटिकानयने च शङ्कुना गुणितं व्यासार्धं शङ्कुच्छायावर्गयुतिमूलेन भक्तं बृहच्छङ्कुर्भवति\Dn{} त्रिज्यागुणितो लम्बकभक्तः स्वाहोरात्रेष्टज्या लभ्यते\Dn{} तेनोत्तरगोले क्षितिज्या शोध्यते, दक्षिणे क्षिप्यते\Dn{} ततो व्यासार्धेन हत्वा स्वाहोरात्रार्धेन भजेत्\Dn{} लब्धस्य काष्ठमुत्तरगोले चरदलयुतं दक्षिणे हीनं दिनगतशेषप्राणाः [भवन्ति\Dn{} तैः] प्राग्वद् घटिकाः\DDn\,२८\DDn{}}
\OrVerse{o-s97}{श्लोकः २९}{शङ्क्वग्रम्}
\Or{\AtKey{oL29.1}}{\hyperlink{eL29.1}{\color{Ochre}}}{शङ्क्वग्रप्रदर्शनायाह—}
\VerseAs{\AtKey{oL29.2}}{विषुवज्जीवागुणितः स्वेष्टः शङ्कुः स्वलम्बकेन हृतः\Dn{}\\\relax अस्तमयोदयसूत्राद् दक्षिणतः सूर्यशङ्क्वग्रम्\DDn\,२९\DDn{}}
\Or{\AtKey{oL29.3-4}}{\hyperlink{eL29.3-4}{\color{Ochre}}}{स्वेष्टशङ्कुरिष्टकालोत्पन्नशङ्कुः, विषुवज्ज्यया अक्षजीवया गुणितः लम्बकेन भक्तः अस्तोदयसूत्राद्दक्षिणतः सूर्यशङ्क्वग्रं भवति\Dn{} शङ्कोरग्रमन्तरालं शङ्कुमूलात् समोत्तरावगाहिसूत्रं यावदस्तमयोदय[सूत्र]मिति\Dn{}}
\Or{\AtKey{oL29.5-7}}{\hyperlink{eL29.5-7}{\color{Ochre}}}{क्षितिजमण्डले प्राक्स्वस्तिकाद् दक्षिणमुत्तरं वा अर्काग्राकाष्ठतुल्यान्तरे सूत्रस्यैकमग्रं बध्वा, द्वितीयमग्रं तावत् [अर्काग्राकाष्ठतुल्यान्तरे] एवापरभागे बध्नीयात्\Dn{} तत्पूर्वापरायतमुदयास्तसूत्रम्\Dn{} तस्य सूत्रस्य शङ्कुतलस्यान्तरे शङ्क्वग्रम्\Dn{} शङ्कुमूलाद् भूमध्यं यावत् सूत्रं दृग्ज्या\Dn{} भूमध्यादुपरि शङ्कुमस्तकप्रापि यत्सूत्रं कर्णः व्यासार्धमिति\DDn\,२९\DDn{}}
\OrVerse{o-s98}{श्लोकः ३०}{अर्काग्रा}
\Or{\AtKey{oL30.1}}{\hyperlink{eL30.1}{\color{Ochre}}}{अर्काग्रानयनायाह—}
\VerseAs{\AtKey{oL30.2}}{परमापक्रमजीवामिष्टज्यार्धाहतां ततो विभजेत्\Dn{}\\\relax ज्या लम्बकेन लब्धार्काग्रा पूर्वापरे क्षितिजे\DDn\,३०\DDn{}}
\Or{\AtKey{oL30.3-5}}{\hyperlink{eL30.3-5}{\color{Ochre}}}{परमापक्रमज्या चतुर्विंशतिभागज्या १३९७\Dn{} तामिष्टस्य रवेर्भुजज्यया गुणितां [कृत्वा] लम्बकेन विभजेत्, [लब्धा ज्या] अर्काग्रा भवति\Dn{} इयत्यध्वनि विषुवत उत्तरेण दक्षिणेन वा रविरुदेति, पूर्वापरे च क्षितिजमण्डलप्रदेशे\DDn\,३०\DDn{}}
\OrVerse{o-s99}{श्लोकः ३१}{समशङ्कुः}
\Or{\AtKey{oL31.1}}{\hyperlink{eL31.1}{\color{Ochre}}}{\LeafS{273}सममण्डलशङ्क्वानयनायाह—}
\VerseAs{\AtKey{oL31.2}}{सा विषुवज्ज्योना चेद् विषुवदुदग्लम्बकेन सङ्गुणिता\Dn{}\\\relax विषुवज्ज्यया विभक्ता लब्धः पूर्वापरे शङ्कुः\DDn\,३१\DDn{}}
\Or{\AtKey{oL31.3-6}}{\hyperlink{eL31.3-6}{\color{Ochre}}}{सा इत्यनेनापक्रमज्या गृह्यते\Dn{} उत्तरगोले विषुवज्ज्यातुल्या क्रान्तिज्या [यदा] भवति, तदा मध्याह्न एव सविता सममण्डलं विशति\Dn{} विषुवज्ज्या [यदा] क्रान्तिकाष्ठज्यया ऊना [तदा] सममण्डलादुत्तरेण याति\Dn{} [क्रान्तिकाष्ठज्या यदा] विषुवज्ज्यया ऊना तदा सममण्डलं विशति\Dn{} [क्रान्तिकाष्ठज्या] यदोना विषुवज्ज्यया, तदा [पूर्वानीता अर्काग्रा] लम्बकेन गुणिता विषुवज्ज्यया भक्ता सममण्डलशङ्कुर्भवति\Dn{}}
\Or{\AtKey{oL31.8-10}}{\hyperlink{eL31.8-10}{\color{Ochre}}}{पूर्वसममण्डलेनापरसममण्डलेन[च]क्षितिजेऽर्काग्रान्तरेऽस्तमयोदयसूत्रं बध्वा, अर्काक्रान्तराशिभागप्रदेशः समपूर्वापरमण्डले यत्र लग्नं प्राग्बिन्दुतः तत् सममण्डलचापं तथा गोले भ्रमयेत् यथा क्षितिजाधोभागे सममण्डले तावत्यन्तरे लग्नं भवेत्\Dn{} तयोः सममण्डलबिन्द्वोरन्तरे सूत्रं बध्वा तदर्धं शङ्कुः पूर्ववदेव पूर्वापररेखास्पृग्भवति\Dn{} शङ्कोरुत्तरेणास्तमयोदयसूत्रं यावदन्तरं शङ्क्वग्रमर्काग्रातुल्यम्\Dn{}}
\Or{\AtKey{oL31.11-12}}{\hyperlink{eL31.11-12}{\color{Ochre}}}{सममण्डलशङ्कुरक्षज्यया गुणितः परमक्रान्तिज्याभक्तः सूर्यभुजज्या भवति\Dn{} [सूर्ये मेषादिगे] तत्काष्ठमादित्यः, कर्कटकादिगे षड्राशिविशुद्धं, तुलादिगे षड्राशियुतं, मकरादिगे चक्रविशुद्धं रविर्भवति\Dn{}}
\Or{\AtKey{oL31.13-14}}{\hyperlink{eL31.13-14}{\color{Ochre}}}{छेद्यकेऽपि— समायां भूमौ वृत्तमालिख्य दिक्चिह्नितं कृत्वा सूर्यबिम्बोदयेऽस्ते च पूर्वापरयोः बिन्दू कृत्वा पूर्वापररेखायाः दक्षिणे [मध्याह्ननतज्यातुल्येऽन्तरे] तृतीयं बिन्दुं प्रकल्प्य बिन्दुत्रयावगाहि मत्स्यद्वयेन वृत्तमालिखेत्\Dn{} तदर्कभ्रमवृत्तम्\Dn{}}
\Or{\AtKey{oL31.15-17}}{\hyperlink{eL31.15-17}{\color{Ochre}}}{अर्काग्राग्रे सविता उदितः तद्वृत्तानुसारेण सममण्डलमवगाह्य दक्षिणेन नतज्यातुल्येऽन्तरे मध्याह्नं कृत्वा क्रमेणापरभागे सममण्डलान्निष्क्रान्तोऽपराग्राग्रेऽस्तमेति\Dn{} अर्कभ्रमवृत्तस्य प्रागपररेखाया यत्र सम्पातस्तत्र सममण्डले प्रवेशः\Dn{} सममण्डले तु मध्यं यावदन्तरं सममण्डलशङ्कुच्छाया भवति\Dn{} दक्षिणगोले सममण्डलाद्दक्षिणेन याति\Dn{} [तदा] सममण्डलस्य प्रवेशाभावः\DDn\,३१\DDn{}}
\OrVerse{o-s100}{श्लोकः ३२}{मध्याह्नशङ्कुच्छाये}
\Or{\AtKey{oL32.1}}{\hyperlink{eL32.1}{\color{Ochre}}}{मध्याह्नशङ्कुच्छाययोरानयनायाह—}
\VerseAs{\AtKey{oL32.2}}{क्षितिजादुन्नतभागानां या ज्या सा परो भवेच्छङ्कुः\Dn{}\\\relax मध्यान्नतभागज्या छाया शङ्कोस्तु तस्यैव\DDn\,३२\DDn{}}
\Or{\AtKey{oL32.3-4}}{\hyperlink{eL32.3-4}{\color{Ochre}}}{\LeafS{274}क्षितिजादिति समदक्षिणोत्तरस्वस्तिकप्रदेशात् ये उन्नतभागा गोलमध्यस्थिते रवौ लक्षितास्तेषां या ज्या सा परमः शङ्कुर्भवति\Dn{} या मध्यान्नतभागज्या सा परमशङ्कोश्छाया स्यात्\Dn{} इष्टमध्याह्ने रवेरपक्रमभागा अक्षभागेषु दक्षिणगोले प्रयोजयेत्\Dn{} उत्तरे गोले वियोजयेत्\Dn{} ते नतभागा भवन्ति\Dn{} चन्द्रस्य विक्षेपयुतवियुता नतभागा भवन्ति, यतो विमण्डले चन्द्रः\Dn{}}
\Or{\AtKey{oL32.9-12}}{\hyperlink{eL32.9-12}{\color{Ochre}}}{एते नवतेः विशोध्यन्ते\Dn{} शेषम् उन्नतभागाः\Dn{} तेषां [ज्या]उन्नतभागज्या\Dn{} अथवा तद्दिनस्वाहोरात्रार्धं क्षितिज्यया स्वया उदग्याम्ये वियुतयुतं द्वादशगुणं विषुवत्कर्णहृतं महाशङ्कुः तदुन्नतज्या भवति\DDn\,३२\DDn{}}
\OrVerse{o-s101}{श्लोकः ३३}{दृक्क्षेपः}
\Or{\AtKey{oL33.1}}{\hyperlink{eL33.1}{\color{Ochre}}}{दृक्क्षेपप्रतिपादनायाह—}
\VerseAs{\AtKey{oL33.2}}{मध्यज्योदयजीवासंवर्गे व्यासदलहृते यत् स्यात्\Dn{}\\\relax तन्मध्यज्याकृत्योर्विशेषमूलं स्वदृक्क्षेपः\DDn\,३३\DDn{}}
\Or{\AtKey{oL33.3-5}}{\hyperlink{eL33.3-5}{\color{Ochre}}}{मध्यज्या च उदयजीवा च मध्योदयजीवे\Dn{} तयोः संवर्गः परस्परगुणनं व्यासदलहृतं यद् भवति तस्य मध्यज्यायाश्च कृत्योर्विशेषमूलं स्वकीयो दृक्क्षेपः\Dn{} स्वग्रहणेन तु रविचन्द्रकक्ष्ययोर्भिन्नः दृक्क्षेपः\DDn\,३३\DDn{}}
\OrVerse{o-s102}{श्लोकः ३४}{दृग्गतिर्लम्बनं च}
\Or{\AtKey{oL34.1}}{\hyperlink{eL34.1}{\color{Ochre}}}{दृग्गतिज्यानयनायाह—}
\VerseAs{\AtKey{oL34.2}}{दृग्दृक्क्षेपकृतिविशेषितस्य मूलं स्वदृग्गतिः कुवशात्\Dn{}\\\relax क्षितिजे स्वा दृक्छाया भूव्यासार्धं नभोमध्यात्\DDn\,३४\DDn{}}
\Or{\AtKey{oL34.3-5}}{\hyperlink{eL34.3-5}{\color{Ochre}}}{दृग्ज्यादृक्क्षेपकृत्योर्विवरस्य मूलं स्वकीया दृग्गतिर्भवति\Dn{} कुवशात् भूवशादियं भवति\Dn{} मध्यज्योदयजीवयोः संवर्गे व्यासदलहृते यत् तन्मध्यज्याकृत्योर्विशेषान्मूलं दृक्क्षेपो हि भवति\Dn{}}
\Or{\AtKey{oL34.6-7}}{\hyperlink{eL34.6-7}{\color{Ochre}}}{एवं भूवशादुत्पन्नत्रिज्याशङ्कुवर्गविशेषान्मूलं दृग्ज्या भवति\Dn{} अतो भूवशादुत्पन्न[दृग्ज्या]दृक्क्षेपनिष्पन्नत्वात् कुवशादित्युच्यते\Dn{}}
\Or{\AtKey{oL34.8-12}}{\hyperlink{eL34.8-12}{\color{Ochre}}}{‘क्षितिजे स्वा दृक्छाया’ इत्यत्र तु ‘स्वा’ इत्यनेन स्वकीयदृक्क्षेपदृग्गती अभिधीयेते\Dn{} भूव्यासार्धम् ५२५\Dn{} क्षितिजमण्डले स्वा दृक्छाया कस्मादुत्पन्ना ? नभोमध्यात्\Dn{} व्यासार्ध[तुल्य]मेतद् भवति\Dn{} तद्यतः कुदृष्टिवशात् सममण्डलमध्यात् पूर्वापरयोर्दिशोः दृग्गतिः [लम्बनं] ऋणं धनं वेति, तथैव भगोलमध्यात् दक्षिणोत्तरदिशोः दृक्क्षेपस्य ग्रहणेन नतिर्वा स्यात्\Dn{}}
\Or{\AtKey{oL34.13-14}}{\hyperlink{eL34.13-14}{\color{Ochre}}}{ज्यानां विशेषोत्पत्तिं दर्शयति\Dn{} भूव्यासार्ध[तुल्य]मन्तरं क्षितिजे सूर्यकक्ष्यायां चन्द्रकक्षायां च [भवति]\Dn{} सूर्यकक्ष्योत्पन्नमध्यज्यां सूर्यकक्ष्योदयज्यया संगुण्य त्रिज्यया भागलब्धस्य वर्गं मध्यज्यावर्गाद् विशोध्य मूलं रविकक्ष्यायां दृक्क्षेपः, तथा चन्द्रकक्ष्योत्पन्नमध्यज्यां स्वोदयज्यया संगुण्य त्रिज्यया भागलब्धस्य वर्गं स्वमध्यज्यावर्गाद् विशोध्य मूलं चन्द्रकक्ष्यायां दृक्क्षेपः\Dn{}}
\Or{\AtKey{oL34.16-17}}{\hyperlink{eL34.16-17}{\color{Ochre}}}{\LeafS{275}सूर्यस्वाहोरात्रादिभिः साधितदृग्ज्यावर्गात् सूर्यदृक्क्षेपवर्गं विशोध्य मूलं सूर्यकक्ष्यायां दृग्गतिज्या\Dn{} चन्द्रस्वाहोरात्रादिभिस्साधितदृग्ज्यावर्गात् चन्द्रदृक्क्षेपवर्गं विशोध्य मूलं चन्द्रकक्ष्यायां दृग्गतिज्या भवति\Dn{} एवमन्येषामपि ग्रहाणां सममण्डलमध्यात् दृग्गतेर्भावः\Dn{}}
\Or{\AtKey{oL34.19-22}}{\hyperlink{eL34.19-22}{\color{Ochre}}}{उदये [ सूर्य ]ग्रहणे चन्द्रस्य तावदधःस्थितत्वात् चन्द्रकक्ष्यायां सूर्यबिम्बकेन्द्रसूत्रात् पूर्वेण चन्द्रबिम्बं नतं लक्ष्यते\Dn{} अस्तमये तु तथैवापरतः\Dn{} समभूप्रदेशे स्थितस्य द्रष्टुः व्यासार्धतुल्यया दृग्गतिज्यया भूव्यासार्धतुल्यं दृग्गत्यन्तरम्\Dn{} एवमेव दक्षिणोत्तरकपालयोः दृक्क्षेपान्तरम्\Dn{}}
\Or{\AtKey{oL34.23-24}}{\hyperlink{eL34.23-24}{\color{Ochre}}}{[तत्रेदं त्रैराशिकम्]— यदि व्यासार्धतुल्यया दृग्गतिज्यया भूव्यासार्धयोजनतुल्यं दृग्गत्यन्तरं तदेष्टकालोत्पन्नदृग्गतिज्यया कियदिति\Dn{} [पुनश्च त्रैराशिकम्— यदि] स्फुटयोजनकर्णेन त्रिज्यातुल्याः कला लभ्यन्ते, तदा दृग्गतियोजनैः कियत्य इति\Dn{}}
\Or{\AtKey{oL34.25-27}}{\hyperlink{eL34.25-27}{\color{Ochre}}}{अत्र प्रथमे त्रैराशिके त्रिज्या भागहारो द्वितीये गुणकारस्तुल्यत्वात् [ नाशे कृते ] रविचन्द्रयोर्दृग्गतेर्भूव्यासार्धं गुणकारः स्फुटयोजनकर्णो भागहारः, फलं लिप्ताः\Dn{} सूर्यलिप्ताश्चन्द्रलिप्ताभ्यो विशोध्य त्रैराशिकम्— यदि [दिनस्फुट]भुक्त्यन्तरेण षष्टिर्नाड्यः [लभ्यन्ते, तदा] आभिर्लिप्ताभिः कियत्य इति\Dn{} लब्धं नाड्यो भवन्ति, ताः दृग्गतिघटिकाः\Dn{}}
\Or{\AtKey{oL34.28-31}}{\hyperlink{eL34.28-31}{\color{Ochre}}}{पूर्वकपाले पूर्वतो ग्रहः कक्ष्यायां नतः\Dn{} तस्मात् प्राग्योगः अतः ग्रहे अपनीयन्ते\Dn{} अपरकपाले परतो नतत्वात् लम्बनघटिकातुल्यकालेन योगो भविष्यतीति अतः प्रक्षिप्यन्ते\Dn{} एवमेतत्कर्म तावत्क्रियते यावदविशेषः\Dn{}}
\Or{\AtKey{oL34.32-34}}{\hyperlink{eL34.32-34}{\color{Ochre}}}{एवं [रविचन्द्रयोः] दृक्क्षेपलिप्ताः प्राग्वत् त्रैराशिकेन ज्ञाताः\Dn{} यदि रविचन्द्रयोः मध्य[ज्ये] समदिक्स्थे भवतः तदा [रविचन्द्रयोः] नतिलिप्तानां विशेषोऽन्यथा योगः\Dn{} ततोऽवनतिर्भवति\Dn{} ततो मध्यग्रहणचन्द्रात्पातं विशोध्य शेषस्य दक्षिणोत्तरभुजज्या अर्धपञ्चमेन गुणिता त्रिज्याभक्ता विक्षेपः\Dn{} अवनतिविक्षेपयोः समदिशि योगः, भिन्नदिशि वियोगः [स्फुटविक्षेपः]\Dn{} स्फुटविक्षेपोऽवनतिरिति पर्यायः\Dn{}}
\Or{\AtKey{oL34.38-41}}{\hyperlink{eL34.38-41}{\color{Ochre}}}{तया चावनत्या स्थित्यर्धमानीय मध्यतिथेर्विशोध्य शेषः स्पर्शकालः\Dn{} तेन प्राग्वल्लम्बनविधिः\Dn{} स्पर्शमध्यलम्बनघटिकान्तरेण स्थित्यर्धमुपचीयते\Dn{} तत् पुनर्मध्यकालाद् विशोध्य असकृत् स्थित्यर्धमुत्पादयेत् यावत् स्थिरं भवति\Dn{}}
\Or{\AtKey{oL34.42-44}}{\hyperlink{eL34.42-44}{\color{Ochre}}}{मोक्षे पुनः प्रथमानीतस्थित्यर्धं मध्यतिथौ प्रक्षिपेत्\Dn{} पूर्ववत् मोक्षलम्बनमध्यलम्बनघटिकान्तरेण स्थित्यर्धमुपचीयते\Dn{} तत् पुनर्मध्यतिथौ प्रक्षिप्य पूर्ववल्लम्बनघटिका उत्पाद्य तन्मध्यलम्बनान्तरेण स्थित्यर्धमुपचितं कृत्वा तदेव कर्म पुनः क्रियते यावत् स्थिरं भवति\Dn{}}
\Or{\AtKey{oL34.45-47}}{\hyperlink{eL34.45-47}{\color{Ochre}}}{एवं स्थिरीकृतस्थित्यर्धसम्बन्धिनं सूर्येन्दुगतिकलाभोगं मध्यग्रहणसूर्येन्दोः स्पर्शे विशोधयेत् मोक्षे क्षिपेत्\Dn{} स्पर्शमोक्षकालिकौ भवतः\Dn{}}
\Or{}{}{\LeafS{276}अथ प्रागपरकपालद्वयेऽपि लम्बनयोस्तयोर्योगेन युतं स्थित्यर्धं स्फुटं भवति\Dn{}}
\Or{\AtKey{oL34.48-50}}{\hyperlink{eL34.48-50}{\color{Ochre}}}{समायामवनौ [व्यासार्धप्रमाणेन सूत्रेण] वृत्तमालिख्य दिक्चिह्नितं कृत्वा मण्डलपूर्वभागे प्रागपररेखाया उत्तरेण दक्षिणेन वा उदयज्याकाष्ठतुल्येऽन्तरे बिन्दू कृत्वा बिन्दुद्वयशिरस्पृक्सूत्रं प्रसार्य रेखा कुर्यात् उदयज्या भवति\Dn{} [पुनः] मध्यं मण्डलकेन्द्रं कृत्वा मध्यज्यातुल्यसूत्रेण वृत्तं भ्रामयेत्\Dn{} तन्मध्यज्यामण्डलम्\Dn{}}
\Or{\AtKey{oL34.51-53}}{\hyperlink{eL34.51-53}{\color{Ochre}}}{त्रिज्यामण्डलपरिधिबिन्दुद्वयात् सूत्रद्वयं मध्यकेन्द्रमानीय रेखाद्वयं कुर्यात्\Dn{} तदन्तरज्यार्धं मध्यज्यामण्डले तथैव पूर्वापरत उत्तरेण दक्षिणेन वा व्यवस्थाप्यते\Dn{} तन्मध्यज्यावर्गविशेषमूलं दृक्क्षेपज्याकोटिर्मध्यज्यामण्डले भवति\Dn{}}
\Or{\AtKey{oL34.54}}{\hyperlink{eL34.54}{\color{Ochre}}}{[त्रिज्यामण्डले पूर्वापरयोः उदयज्याकाष्ठतुल्येऽन्तरे] बिन्दू कृत्वा [वृत्तकेन्द्रान्मध्याह्न]नतज्यातुल्येऽन्तरे दृक्क्षेपबिन्दुर्दक्षिणेन [प्रकल्प्य] बिन्दुत्रयेण मत्स्यमुत्पाद्य तन्मुखपुच्छस्पृक्सूत्रसम्पातात् बिन्दुत्रयस्पृग्वृत्तं भ्रमयेत्\Dn{} तदर्कभ्रमवृत्तम्\Dn{}}
\Or{\AtKey{oL34.56-57}}{\hyperlink{eL34.56-57}{\color{Ochre}}}{तत्र क्षितिजादूर्ध्वं यत्र प्रदेशे रविस्तन्मध्यकेन्द्रान्तरालसूत्रं दृग्ज्या कर्णः, स्थानीया दृक्क्षेपज्या कोटिः, तदग्रादारभ्य दृग्ज्याग्रं यावत् रविचिह्नोपलक्षितं तदन्तरालं दृग्गतिज्या सा पूर्वापरा\Dn{} एवं विशिष्टं त्र्यश्रं क्षेत्रं निष्पाद्यते\DDn\,३४\DDn{}}
\OrVerse{o-s103}{श्लोकः ३५}{आक्षदृक्कर्म}
\Or{\AtKey{oL35.1}}{\hyperlink{eL35.1}{\color{Ochre}}}{उदयास्तमययोर्विक्षेपवशादृणधनत्वप्रतिपादनायाह—}
\VerseAs{\AtKey{oL35.2}}{विक्षेपगुणाक्षज्या लम्बकभक्ता भवेदृणमुदक्स्थे\Dn{}\\\relax उदये धनमस्तमये दक्षिणगे धनमृणं चन्द्रे\DDn\,३५\DDn{}}
\Or{\AtKey{oL35.3-6}}{\hyperlink{eL35.3-6}{\color{Ochre}}}{अक्षज्या विक्षेपगुणा लम्बकभक्ता फलं लिप्ताः\Dn{} उत्तरविक्षेपे उदयस्थितचन्द्रे ऋणम्, अस्तमये धनम्\Dn{} याम्ये विक्षेपे उदयस्थे चन्द्रे धनम्, अस्तमये ऋणमिति\Dn{} ऋणधनयुक्ती रविचरदलफलोपपत्तितुल्या\DDn\,३५\DDn{}}
\OrVerse{o-s104}{श्लोकः ३६}{आयनदृक्कर्म}
\Or{\AtKey{oL36.1}}{\hyperlink{eL36.1}{\color{Ochre}}}{अयनवशादृणधनत्वप्रतिपादनायाह—}
\VerseAs{\AtKey{oL36.2}}{विक्षेपापक्रमगुणमुत्क्रमणं विस्तरार्धकृतिभक्तम्\Dn{}\\\relax उदगृणधनमुदगयने दक्षिणगे धनमृणं याम्ये\DDn\,३६\DDn{}}
\Or{\AtKey{oL36.3-4}}{\hyperlink{eL36.3-4}{\color{Ochre}}}{\LeafS{277}विक्षेपश्च अपक्रमश्च विक्षेपापक्रमौ\Dn{} [\ldots{}] विक्षेपेण परमापक्रमेण गुणितां राशित्रययुतचन्द्रस्योत्क्रमजीवामित्यर्थः\Dn{}}
\Or{\AtKey{oL36.5-7}}{\hyperlink{eL36.5-7}{\color{Ochre}}}{कथं राशित्रययुतचन्द्रस्य तदुत्क्रमणम् ? उत्क्रमणग्रहणाद्राशित्रयक्षेपोऽवगम्यते\Dn{} [राशित्रययुतचन्द्रस्य] उत्क्रमज्यां गुणयेत्\Dn{} व्यासार्धकृत्या भजेत्\Dn{} फलं लिप्ता उदग्विक्षिप्ते उत्तरायणे ऋणं दक्षिणे धनम्\Dn{} तदेव फलं दक्षिणेऽयने उत्तरविक्षिप्ते धनं, ऋणं याम्ये, विक्षेपे दक्षिणे ऋणं भवेदिति\Dn{}}
\Or{\AtKey{oL36.10-13}}{\hyperlink{eL36.10-13}{\color{Ochre}}}{ऋणे धने युक्तिरपि\Dn{} यस्मात् तुल्यदिग्विक्षेपायनयोर्ग्रहस्तावदधिकः प्राप्यते, उदयास्तमयक्षितिजयोः विशोध्यते; भिन्नायनविक्षेपयोस्तावद् हीन इति क्षिप्यते\Dn{} सर्वग्रहाणां स्वोदयास्तमययोरिदं कर्म प्रवर्तते\Dn{} न मध्याह्नार्धरात्रयोः\DDn\,३६\DDn{}}
\OrVerse{o-s105}{श्लोकः ३७}{ग्राह्यग्राहकौ}
\Or{\AtKey{oL37.1}}{\hyperlink{eL37.1}{\color{Ochre}}}{चन्द्रादिस्वरूपव्यावर्णनायाह—}
\VerseAs{\AtKey{oL37.2}}{चन्द्रो जलमर्कोऽग्निर्मृद्भूच्छायापि या तमस्तद्धि\Dn{}\\\relax छादयति शशी सूर्यं, शशिनं महती च भूच्छाया\DDn\,३७\DDn{}}
\Or{\AtKey{oL37.3}}{\hyperlink{eL37.3}{\color{Ochre}}}{यदेतत् चन्द्रमण्डलं तत् प्रत्यक्षेण जलं, विवस्वानुष्णस्वभावादग्निः, भूः पृथिवी मृण्मयी, भूच्छाया तमः स्वभावादिति\Dn{} शशी चन्द्रः सूर्यं छादयति\Dn{} उपरिस्थितो सूर्यः अधःस्थितेन चन्द्रमसा छाद्यते\Dn{} महती च भूच्छाया शशिनं छादयति\Dn{} ग्राहकभेदश्चानयोरस्ति, यतः कुच्छाया विशाला न्यूनः शशी, शशी न्यूनः विशालो दिनकृत्\DDn\,३७\DDn{}}
\OrVerse{o-s106}{श्लोकः ३८}{ग्रहणमध्यम्}
\Or{\AtKey{oL38.1}}{\hyperlink{eL38.1}{\color{Ochre}}}{कदा ग्रहणे भवतः, तत्प्रतिपादनायाह—}
\VerseAs{\AtKey{oL38.2}}{स्फुटशशिमासान्तेऽर्कं पातासन्नो यदा प्रविशतीन्दुः\Dn{}\\\relax भूच्छायां पक्षान्ते तदाधिकोनं ग्रहणमध्यम्\DDn\,३८\DDn{}}
\Or{\AtKey{oL38.3-5}}{\hyperlink{eL38.3-5}{\color{Ochre}}}{स्फुटः शशिमासः स्फुटशशिमासः, तस्यान्ते परिसमाप्तावमावास्यायाम् अर्कम् आदित्यं, पातासन्नो विक्षेपमार्गगत्या पातासन्नो, यदा प्रविशतीन्दुः यदाऽर्कग्रहणं भवति\Dn{} [पक्षान्ते पौर्णमास्यन्ते पातासन्नो इन्दुः यदा] भूच्छायां प्रविशति\Dn{} तदा अधिकम् ऊनं वा ग्रहणमध्यं भवति\Dn{}}
\Or{\AtKey{oL38.6-7}}{\hyperlink{eL38.6-7}{\color{Ochre}}}{यतः पूर्वकपाले ग्रहणमध्यमधिकं भवति स्फुटतिथिच्छेदजनितं तेन तत्र लम्बनघटिका विशोध्याः तावता कालेनातीतत्वात् ग्रहणमध्यस्य\Dn{} अपरकपाले ग्रहणमध्यमूनं भवति स्फुटतिथिच्छेदजनितं तेन तत्र लम्बनघटिकाः क्षिप्यन्ते, भावित्वाद् ग्रहणमध्यस्य\DDn\,३८\DDn{}}
\OrVerse{o-s107}{श्लोकः ३९}{भूच्छायादैर्घ्यम्}
\Or{\AtKey{oL39.1}}{\hyperlink{eL39.1}{\color{Ochre}}}{\LeafS{278}भूच्छायाप्रमाणमाह—}
\VerseAs{\AtKey{oL39.2}}{भूरविविवरं विभजेद् भूगुणितं तु रविभूविशेषेण\Dn{}\\\relax भूच्छायादीर्घत्वं लब्धं भूगोलविष्कम्भात्\DDn\,३९\DDn{}}
\Or{\AtKey{oL39.3-4}}{\hyperlink{eL39.3-4}{\color{Ochre}}}{भुवो रवेश्चान्तरं भूरविविवरं, रवियोजनकर्णः ४५९५८५, भूगुणितं भूव्यासेन १०५० गुणितं, रविभुवोर्विशेषेण रविभुवोर्व्यासयोः ४४१०, १०५०, अन्तरेण ३३६० विभजेत्\Dn{} तद् भूगोलच्छायादीर्घत्वं भवति १४३६२० भूगोलविष्कम्भात् प्रभृति\Dn{}}
\Or{\AtKey{oL39.5-6}}{\hyperlink{eL39.5-6}{\color{Ochre}}}{अत्रेदं प्रदीपच्छायाकर्म\Dn{} रविव्यासः प्रदीपो भुजा, भूव्यासः शङ्कुः, रविभूव्यासयोरन्तरं रविभूव्यासविशेषः, रवियोजनकर्णः शङ्कुप्रदीपच्छाययोरन्तरमिति प्रदीपच्छायाकर्मसूत्रनिबन्धनम्\Dn{}}
\Or{\AtKey{oL39.7-9}}{\hyperlink{eL39.7-9}{\color{Ochre}}}{उपपत्तिः प्रदीपच्छायाकर्मणैव\Dn{} रविभूगोलवृत्तपार्श्वयोः सूत्रद्वयं तथा सूर्यभूव्याससूत्रद्वयमेकत्र बध्नीयात्\Dn{} भूच्छाया क्रमेणापचीयमाना भूविष्कम्भाल्लक्ष्यते\DDn\,३९\DDn{}}
\OrVerse{o-s108}{श्लोकः ४०}{तमोव्यासः}
\Or{\AtKey{oL40.1}}{\hyperlink{eL40.1}{\color{Ochre}}}{चन्द्रकक्ष्यायां भूच्छायानयनायाह—}
\VerseAs{\AtKey{oL40.2}}{छायाग्रचन्द्रविवरं भूविष्कम्भेण तत् समभ्यस्तम्\Dn{}\\\relax भूच्छायया विभक्तं विद्यात् तमसः स्वविष्कम्भम्\DDn\,४०\DDn{}}
\Or{\AtKey{oL40.3-4}}{\hyperlink{eL40.3-4}{\color{Ochre}}}{भूच्छायाग्रादारभ्य चन्द्रं यावदन्तरं छायाग्रचन्द्रविवरम्\Dn{} भूच्छायादैर्घ्यम् १४३६२० चन्द्रकर्णेन ३४३७७ अनेन हीनं १०९२४३ छायाग्रचन्द्रविवरं जातम्, भूविष्कम्भेण १०५० गुणितं भूच्छायादैर्घ्येण १४३६२० विभक्तं लब्धं तमसो विष्कम्भः ६८९ स्वग्रहणे चन्द्रकक्ष्यायां भूच्छायाविष्कम्भो भवति\Dn{}}
\Or{\AtKey{oL40.5-6}}{\hyperlink{eL40.5-6}{\color{Ochre}}}{यदि चन्द्रयोजनकर्णेन व्यासार्धं ३४३८ लभ्यते तदा तमोविष्कम्भार्धेन कियदिति लब्धं [तमोविष्कम्भार्ध]लिप्ताप्रमाणम् ८००\Dn{} १९\DDn{} एवं स्वकीयस्फुटयोजनकर्णाभ्यां रविचन्द्रयोर्व्यासलिप्तानयनम्\Dn{} रविव्यासः ४४१० व्यासार्ध ३४३८ गुणितः रवियोजनकर्ण ४५७५८५ भक्तः रविबिम्बकलाः ३३\Dn{} \LeafS{279}००\DDn{} चन्द्रव्यासः ३१५ व्यासार्ध ३४३८ गुणितः चन्द्रयोजनकर्ण ३४३७७ हृतश्चन्द्रबिम्बकलाः ३१\Dn{} १०\DDn\,४०\DDn{}}
\OrVerse{o-s109}{श्लोकः ४१}{स्थित्यर्धम्}
\Or{\AtKey{oL41.1}}{\hyperlink{eL41.1}{\color{Ochre}}}{स्थित्यर्धप्रतिपादनायाह—}
\VerseAs{\AtKey{oL41.2}}{तच्छशिसम्पर्कार्धकृतेः शशिविक्षेपवर्गितं शोध्यम्\Dn{}\\\relax स्थित्यर्धमस्य मूलं ज्ञेयं चन्द्रार्कदिनभोगात्\DDn\,४१\DDn{}}
\Or{\AtKey{oL41.3-5}}{\hyperlink{eL41.3-5}{\color{Ochre}}}{छाद्यछादकयोः सम्पर्कार्धं मानैक्यार्धमित्यर्थः\Dn{} तस्य कृतिः तच्छशिसम्पर्कार्धकृतिः\Dn{} तस्याः शशिनो विक्षेपवर्गितं शोध्यम्\Dn{} ग्रहणद्वयेऽपि चन्द्राद् विक्षेप इति\Dn{} रविग्रहणेऽवनतियुतवियुतः स्फुटविक्षेपो गृह्यते\Dn{} तस्य मूलं स्थित्यर्धं भवति\Dn{}}
\Or{\AtKey{oL41.9-11}}{\hyperlink{eL41.9-11}{\color{Ochre}}}{कथम् ? चन्द्रार्कदिनभोगात्\Dn{} चन्द्रार्कदिनभोगशब्देन चन्द्रार्कदिनभुक्तिर्गृह्यते\Dn{} तयोरनुलोमगतिकयोर्दिनगत्यन्तरेण त्रैराशिकं कर्म— यदि रविशशिगतिविशेषेण षष्टिर्नाड्यः लभ्यन्ते, [तदा] स्थित्यर्धलिप्ताभिः कियत्य इति स्थित्यर्धघटिका लभ्यन्ते\DDn\,४१\DDn{}}
\OrVerse{o-s110}{श्लोकः ४२}{विमर्दार्धम्}
\Or{\AtKey{oL42.1-2}}{\hyperlink{eL42.1-2}{\color{Ochre}}}{एवं विमर्दार्धमानेयम्\Dn{} कथम् ?}
\VerseAs{\AtKey{oL42.3}}{चन्द्रव्यासार्धोनस्य वर्गितं यत्तमोमयार्धस्य\Dn{}\\\relax विक्षेपकृतिविहीनं तस्मान्मूलं विमर्दार्धम्\DDn\,४२\DDn{}}
\Or{\AtKey{oL42.4-5}}{\hyperlink{eL42.4-5}{\color{Ochre}}}{इत्येतस्मात्\Dn{} [स्थित्यर्धं] तिथेः स्पर्शे शोध्यं मोक्षे देयं, रविचन्द्रपाता अपि स्पर्शमोक्षकालिकाः स्थित्यर्धघटिकाभिः कृत्वा पुनः स्पर्शमोक्षयोः विक्षेपौ, ताभ्यां स्थित्यर्धे उभे यावदविशेषम्\Dn{}}
\Or{\AtKey{oL42.6-10}}{\hyperlink{eL42.6-10}{\color{Ochre}}}{गणितकर्मणा उपपत्तिर्दृश्यते\Dn{} ग्राह्यबिम्बमानार्धेन वृत्तमालिखेत्\Dn{} तद् ग्राह्यबिम्बम्\Dn{} ततो मानैक्यार्धतुल्येन कर्कटकेन तेनैव केन्द्रेणापरं वृत्तमालिखेत्\Dn{} तद् ग्राह्यग्राहकसम्पर्कार्धमण्डलम्\Dn{}}
\Or{\AtKey{oL42.11-12}}{\hyperlink{eL42.11-12}{\color{Ochre}}}{ततो दक्षिणोत्तररेखायां यथादिशं केन्द्रादुत्तरेण दक्षिणेन वा विक्षेपतुल्यं सूत्रं प्रसार्य बिन्दुं कुर्यात्\Dn{} तन्मत्स्यविधिना पूर्वा[परां रेखां कुर्यात्\Dn{} सूर्यदेवः— तत्र विक्षेपाग्रात् सम्पर्कवृत्तपरिधिप्रापि पश्चिमाभिमुखं यत्सूत्रं प्रसार्यते, तस्य सम्पर्कार्धपरिधेश्च यत्र सम्पर्कः तत्रावश्यं स्पर्शकाले बिम्बकेन्द्रं भवति\Dn{} केन्द्रद्वयप्रापिसूत्रं सम्पर्कार्धवृत्तव्यासार्धं कर्णः\Dn{} विक्षेपो भुजा\Dn{} तद्वर्गविश्लेषमूलं कोटिः\Dn{} \ldots{} ग्राह्याशेषच्छादनकाले ग्राह्यग्राहकबिम्बान्तरार्धतुल्यं तत्केन्द्रान्तरालं भवति\Dn{} स कर्णः\Dn{} विक्षेपो भुजा\Dn{} तदग्राद् यावद् ग्राह्यकेन्द्रं तावत् कोटिः, स्थित्यर्धक्षेत्रवत्\Dn{}]\DDn\,४२\DDn{}}
\OrVerse{o-s111}{श्लोकः ४३}{ग्रासशेषः}
\Or{\AtKey{oL43.1}}{\hyperlink{eL43.1}{\color{Ochre}}}{\LeafS{280}[ग्रस्तशेषप्रमाणानयनायाह—]}
\VerseAs{\AtKey{oL43.2}}{तमसो विष्कम्भार्धं शशिविष्कम्भार्धवर्जितमपोह्य\Dn{}\\\relax विक्षेपाद्यच्छेषं न गृह्यते तच्छशाङ्कस्य\DDn\,४३\DDn{}}
\Or{\AtKey{oL43.3-4}}{\hyperlink{eL43.3-4}{\color{Ochre}}}{[शशिविष्कम्भार्धवर्जितं तमसो विष्कम्भार्धं चन्द्रविक्षेपादपोह्य] यच्छेषं तच्चन्द्रस्य न छाद्यते\Dn{} ग्रहणमध्ये उत्तरेण दक्षिणेन वा यावदेव विक्षेपः, तदा तावदेव तयोः केन्द्रान्तरालं भवति\Dn{}}
\Or{\AtKey{oL43.5-7}}{\hyperlink{eL43.5-7}{\color{Ochre}}}{यदा पुनः विक्षेपः, तस्माच्छशितमसो विष्कम्भार्धविशेषादधिको भवति, तदा तावत्प्रमाणमेव बिम्बकेन्द्रान्तरालस्य द्वितीय पार्श्वतः चन्द्रबिम्बं तमोमध्यात् निष्क्रान्तं लक्ष्यते\Dn{} यावान् भागः चन्द्रस्य न गृह्यते तं चन्द्रबिम्बाद् विशोध्य शेषं ग्रासप्रमाणं स्यात्\Dn{} चन्द्रवदर्केऽपि\DDn\,४३\DDn{}}
\OrVerse{o-s112}{श्लोकः ४४}{इष्टग्रासः}
\Or{\AtKey{oL44.1}}{\hyperlink{eL44.1}{\color{Ochre}}}{इष्टकालग्रासप्रतिपादनायाह—}
\VerseAs{\AtKey{oL44.2}}{विक्षेपवर्गसहितात् स्थितिमध्यादिष्टवर्जितान्मूलम्\Dn{}\\\relax सम्पर्कार्धाच्छोध्यं शेषस्तात्कालिको ग्रासः\DDn\,४४\DDn{}}
\Or{\AtKey{oL44.3-5}}{\hyperlink{eL44.3-5}{\color{Ochre}}}{विक्षेपवर्गः तेन सहितात्, स्थितिः स्पर्शादारभ्य यावन्मोक्षः, तस्य मध्यं स्थित्यर्धं, इष्टकालवर्जितं इष्टवर्जितं, तस्मात्\Dn{} यन्मूलं [तत्] सम्पर्कार्धाच्छोध्यं मानैक्यार्धाद् विशोध्यम्\Dn{} शेषस्तात्कालिको ग्रासो भवति\Dn{}}
\Or{\AtKey{oL44.6-8}}{\hyperlink{eL44.6-8}{\color{Ochre}}}{स्थित्यर्धमिष्टकालहीनं भुक्त्यन्तरगुणं षष्टिहृतं लिप्ताः\Dn{} वर्गस्तावतो विक्षेपस्य लिप्तात्मकस्य वर्गे युक्त्वा मूलीक्रियते, मूलं कर्णः\Dn{} [\ldots{}] तावता कर्णेन प्रविष्टो ग्राहकः\DDn\,४४\DDn{}}
\OrVerse{o-s113}{श्लोकः ४५}{वलनम्}
\Or{\AtKey{oL45.1}}{\hyperlink{eL45.1}{\color{Ochre}}}{वलनज्याप्रतिपादनायाह—}
\VerseAs{\AtKey{oL45.2}}{मध्याह्नोत्क्रमगुणितोऽक्षो दक्षिणतोऽर्धविस्तरहृतो दिक्\Dn{}\\\relax स्थित्यर्धाच्चार्केन्द्वोस्त्रिराशिसहितायनात् स्पर्शे\DDn\,४५\DDn{}}
\Or{\AtKey{oL45.3-7}}{\hyperlink{eL45.3-7}{\color{Ochre}}}{मध्याह्नात्प्रभृति उत्क्रमो मध्याह्नोत्क्रमः\Dn{} मध्याह्नतिथ्यन्तरालघटिका मध्याह्नशब्देनोच्यते\Dn{} तत्र प्राक्कपाले तिथिघटिका दिनार्धाद् विशोध्या, अपरकपाले तेभ्यो दिनार्धम्\Dn{} \LeafS{281}मध्याह्न इत्युपलक्षणम्\Dn{} तथा चेन्दुग्रहणे मध्यरात्रितिथ्यन्तरालघटिका गृह्यन्ते\Dn{}}
\Or{\AtKey{oL45.8-10}}{\hyperlink{eL45.8-10}{\color{Ochre}}}{ताः षड्गुणाः भागास्तेषामुत्क्रमज्या, तयाऽक्षज्या दक्षिणतो व्यवस्थिता गुणनीया, अर्धविस्तरेण व्यासार्धेन भक्ता दिग्भवति\Dn{} दक्षिणत इति अपरकपालमधिकृत्य उक्तमाचार्येण, यतोऽपरकपाले पूर्वभागो दक्षिणेन वलति, अपरभाग उत्तरेण; प्राक्कपाले पुनः पूर्वभाग उत्तरेण, अपरभागो दक्षिणेन वलति\Dn{} एवं बिम्बस्य पूर्वापरभाग उत्तरेण दक्षिणेन वलति, यतो दिक्शब्देन वलनमुच्यते\Dn{}}
\Or{\AtKey{oL45.11-12}}{\hyperlink{eL45.11-12}{\color{Ochre}}}{यत्र चन्द्रो भूच्छायायां प्रविशति तत्र चन्द्रबिम्बे खण्ड्यमाने तद्वलनं प्राक्कपाले चन्द्रबिम्बपूर्वभागे उत्तरेण अवतिष्ठते, अपरभागे दक्षिणेन\Dn{} अपरकपाले विपरीतम्\Dn{}}
\Or{\AtKey{oL45.13-14}}{\hyperlink{eL45.13-14}{\color{Ochre}}}{विक्षेपो रविग्रहणे यथादिशमेव भवति\Dn{} यदा पुनः भूच्छाया ग्राहकत्वेन कल्पिता तदा विक्षेपस्य दिग्विपर्ययः\Dn{}}
\Or{\AtKey{oL45.15-17}}{\hyperlink{eL45.15-17}{\color{Ochre}}}{स्थितेरर्धं स्थित्यर्धम्, विक्षेपः\Dn{} यतः स्थितेरर्धं विक्षेपवशाद् भवति, तेन स्थित्यर्धशब्देन विक्षेप उच्यते\Dn{} तस्माद् विक्षेपवशाद् द्वितीयवलनानयनम्— अर्केन्द्वोरिति\Dn{} अर्कश्चेन्दुश्च अर्केन्दू, तयोरर्केन्द्वोस्त्रिराशिसहितयोर्यदयनम्\Dn{} अयनशब्देन क्रान्तिः, त्रिराशिशब्देन ज्या उत्क्रमेण ग्राह्या\Dn{}}
\Or{\AtKey{oL45.20-24}}{\hyperlink{eL45.20-24}{\color{Ochre}}}{त्रिराशिसहितौ यदा रविचन्द्रौ चक्रार्धादूनौ भवतः तदा [पूर्वकपाले] उत्तरं दिग्वलनम्\Dn{} चक्रार्धादधिकौ तदा [पूर्वकपाले] दक्षिणं दिग्वलनम्\Dn{} उत्क्रमज्या परक्रान्तिगुणा त्रिज्याहृता क्रान्तिवलनज्या\Dn{} तद्बिम्बपूर्वभागे उत्तरेणोत्तरं, दक्षिणेन दक्षिणम्\Dn{} अपरकपाले तु [व्यत्ययेन] दिक्साधनं कर्तव्यम्\Dn{}}
\Or{\AtKey{oL45.25-27}}{\hyperlink{eL45.25-27}{\color{Ochre}}}{सममण्डलमध्याद् दक्षिणेन अक्षतुल्येऽन्तरे पूर्वापरायतमण्डलस्य [नाडीमण्डलस्य] यदन्तरं तदक्षवलनम्\Dn{} तन्मध्यादुत्क्रमेणोपचीयते\Dn{} एतदानयनम्— सममण्डलमध्यान्नतस्योत्क्रमज्यया कर्तव्यम्\Dn{} पूर्वकपाले कर्णगत्या बिम्बपूर्वभागो उत्तरेण प्रतिभासते, अपरभागो दक्षिणेन\Dn{} परकपाले बिम्बपूर्वभागो दक्षिणेनापरभाग उत्तरेण\Dn{} इति गोले प्रदर्शयेत्\Dn{}}
\Or{\AtKey{oL45.31-32}}{\hyperlink{eL45.31-32}{\color{Ochre}}}{अयनवलनं तूत्तरदक्षिणायनादौ भिन्नत्वेन प्रतिभासते, मेषादौ उत्तरं, तुलादौ दक्षिणम्\Dn{} एवम् अक्षवलनत्रयेण परिलेखः क्रियते\Dn{}}
\Or{\AtKey{oL45.33-36}}{\hyperlink{eL45.33-36}{\color{Ochre}}}{प्रथमं समभूमौ ग्राह्यमण्डलं लिखेत्\Dn{} तत्केन्द्रादेव सम्पर्कार्धमण्डलं [व्यासार्धमण्डलं च लिखेत्]\Dn{} व्यासार्धम् इष्टच्छेदेन छिन्नं कर्तव्यम्\Dn{} [व्यासार्धमण्डलं] पूर्वापर-दक्षिणोत्तरदिगङ्कितं [कार्यम्]\Dn{} अक्षायनवलने काष्ठीकृत्य तुल्यदिग्योगो भिन्नदिग्विश्लेषः [च कार्यः]\Dn{} व्यासार्धमण्डले दक्षिणेनोत्तरेण वा अपमण्डलगत्या [पश्चिमभागे] वलनं विधाय बिन्दुं कुर्यात्\Dn{} ततः केन्द्रप्रापि सूत्रं नयेत्\Dn{}}
\Or{\AtKey{oL45.40-43}}{\hyperlink{eL45.40-43}{\color{Ochre}}}{तस्य सूत्रस्य मानैक्यार्धपरिधेर्यत्र सम्पातः तस्मादुत्तरेण दक्षिणेन विक्षेपं चापगत्या परिध्यनुसारेण नीत्वा अग्रे बिन्दुं कुर्यात्\Dn{} \LeafS{282}तस्माद् बिन्दोः केन्द्रप्रापि सूत्रं नयेत्\Dn{} यत्र ग्राह्यबिम्बं स्पृशति तत्र रवेरपरभागे स्पर्शः, चन्द्रस्य बिम्बे पूर्वभागे स्पर्शः\Dn{} [ग्राहकबिम्बकेन्द्रस्तु] सम्पर्कार्धमण्डले भवति\Dn{}}
\Or{\AtKey{oL45.44-47}}{\hyperlink{eL45.44-47}{\color{Ochre}}}{रविग्रहणे स्पर्शवलनं दिग्वशेन मानैक्यार्धपरिधौ पूर्ववत्\Dn{} तदग्रात् विक्षेपं यथादिशं, चन्द्रग्रहणे विपरीतं प्रसारयेत्\Dn{} तदग्रात् केन्द्रप्रापि सूत्रं नयेत्\Dn{} यत्र ग्राह्यपरिधिं स्पृशति तत्र स्पर्शः\Dn{}}
\Or{\AtKey{oL45.48-51}}{\hyperlink{eL45.48-51}{\color{Ochre}}}{मोक्षवलनं रविग्रहणे पूर्वभागे, चन्द्रग्रहणेऽपरभागे व्यस्तं प्रसार्यते\Dn{} ततः मोक्षविक्षेपं यथादिशं सवितुः, चन्द्रस्य विपरीतं प्रसार्य बिन्दुं कुर्यात्\Dn{} तदग्रात्केन्द्रप्रापिसूत्रं नयेत्\Dn{} यत्र ग्राह्यपरिधिं स्पृशति तत्र मोक्षः\Dn{}}
\Or{\AtKey{oL45.52-54}}{\hyperlink{eL45.52-54}{\color{Ochre}}}{मध्यग्रहणे मध्यग्रहणवलनं विक्षेपवशात्\Dn{} सम्पर्कार्धमण्डले दक्षिणविक्षेपे उत्तरं वलनं पूर्वेण, दक्षिणं परेण; उत्तरे विक्षेपे, उत्तरं वलनं परेण, दक्षिणं पूर्वेण प्रसारयेत्\Dn{} [\ldots{}] तदग्रात् याम्योत्तररेखा कार्या\Dn{}}
\Or{\AtKey{oL45.55-58}}{\hyperlink{eL45.55-58}{\color{Ochre}}}{तन्मानैक्यार्धवृत्तसम्पातात् केन्द्रप्रापि सूत्रं नीत्वा रेखां कुर्यात्\Dn{} रेखानुसारेण केन्द्रमध्यात् सवितुर्यथादिशं, चन्द्रस्य विपरीतं, विक्षेपं प्रसार्य तदग्रे बिन्दुं कुर्यात्\Dn{} तस्माद् ग्राहकबिम्बव्यासार्धेन [ग्राह्यबिम्बं] खण्डयेत्\Dn{} ग्राह्यबिम्बं तावद् ग्रस्तं दृश्यते\Dn{}}
\Or{\AtKey{oL45.59-60}}{\hyperlink{eL45.59-60}{\color{Ochre}}}{इष्टपरिलेखे, प्रग्रहणमध्यमोक्षविक्षेपबिन्दुत्रयेण मत्स्यद्वयमुत्पाद्य तन्मुखपुच्छनिर्गतसूत्रसम्पातात् बिन्दुत्रयस्पृक्सूत्रेण वृत्तं भ्रामयेत्\Dn{} [स] ग्राह्यबिम्बकेन्द्रमार्गः\Dn{} तत्रेष्टग्रासकर्णप्रमाणं [सूत्रं] केन्द्राद्यथादिशं ग्राहकमार्गाभिमुखं प्रसार्य यत्र ग्राहकमार्गं स्पृशति तस्माद् ग्राहकार्धेन परिलेखात्तत्कालखण्डग्रहणं दृश्यते\Dn{}}
\Or{\AtKey{oL45.62}}{\hyperlink{eL45.62}{\color{Ochre}}}{निमीलनोन्मीलनयोः विमर्दार्धलिप्ताभिः इष्टग्रासवत्कर्णमानीय इष्टग्रासविधिना निमीलनोन्मीलने दर्शयितव्ये\DDn\,४५\DDn{}}
\OrVerse{o-s114}{श्लोकः ४६}{ग्रहणवर्णाः}
\Or{\AtKey{oL46.1}}{\hyperlink{eL46.1}{\color{Ochre}}}{[ग्राह्यबिम्ब]वर्णप्रतिपादनायाह—}
\VerseAs{\AtKey{oL46.2}}{प्रग्रहणान्ते धूम्रः खण्डग्रहणे शशी भवति कृष्णः\Dn{}\\\relax सर्वग्रासे कपिलः सकृष्णताम्रस्तमोमध्ये\DDn\,४६\DDn{}}
\Or{\AtKey{oL46.3-5}}{\hyperlink{eL46.3-5}{\color{Ochre}}}{प्रग्रहणे स्पर्शे, अन्ते मोक्षे, शशी धूम्रः भवति\Dn{} खण्डग्रहणे कृष्णो भवति\Dn{} खण्डग्रहणं प्रग्रहणादर्धासन्नं सर्वैर्गृह्यते\Dn{} सर्वग्रासे कपिलः सकृष्णताम्रस्तमोमध्ये\Dn{} यदा सकलं बिम्बं छन्नं भवति तदा सर्वग्रासः, तत्र कपिलवर्णः\Dn{} तस्मात् परतो विमर्दकालान्मध्यं यावत् सकृष्णताम्रो भवति\Dn{} सूर्यग्रहणे पुनः सर्वदा कृष्णवर्णः\DDn\,४६\DDn{}}
\OrVerse{o-s115}{श्लोकः ४७}{अनादेश्यग्रहणम्}
\Or{\AtKey{oL47.1}}{\hyperlink{eL47.1}{\color{Ochre}}}{\LeafS{283}ग्रहणोपलब्धिप्रदर्शनायाह—}
\VerseAs{\AtKey{oL47.2}}{सूर्येन्दुपरिधियोगेऽर्काष्टमभागो भवत्यनादेश्यः\Dn{}\\\relax भानोर्भास्वरभावात् स्वच्छतनुत्वाच्च शशिपरिधेः\DDn\,४७\DDn{}}
\Or{\AtKey{oL47.3-7}}{\hyperlink{eL47.3-7}{\color{Ochre}}}{सूर्येन्दुपरिधियोगः सूर्यग्रहणम्\Dn{} अत्रार्कबिम्बस्याष्टमभागः छन्नोऽप्यनादेश्यः\Dn{} भानोर्भास्वरभावात्\Dn{} तीक्ष्णांशोः भास्वरस्वरूपत्वादिति\Dn{} चन्द्रस्यापि स्वच्छतनुत्वादष्टमभागो बिम्बस्य छन्नोऽप्यनादेश्य इति\Dn{} ग्राह्यबिम्बस्याष्टमभागः मानैक्यार्धाद् विशोध्य शेष इष्टग्रासकर्णः\Dn{} तद्वर्गात् स्फुटविक्षेपवर्गोनात् मूलमिष्टोनस्थितिदललिप्ता भवन्ति\Dn{} ताः षष्टिगुणा गत्यन्तरहृता घटिकाः\Dn{}}
\Or{\AtKey{oL47.11-13}}{\hyperlink{eL47.11-13}{\color{Ochre}}}{ताः स्पर्शे तिथ्यन्ते विशोधयेत्\Dn{} मोक्षेऽपि तिथ्यन्ते योजयेत्\Dn{} तौ स्पर्शमोक्षकालौ भवतः\DDn\,४७\DDn{}}
\OrVerse{o-s116}{श्लोकः ४८}{ग्रहाणां साधनम्}
\Or{\AtKey{oL48.1}}{\hyperlink{eL48.1}{\color{Ochre}}}{ग्रहसाधनोपायप्रदर्शनार्थमाह—}
\VerseAs{\AtKey{oL48.2}}{क्षितिरवियोगाद् दिनकृद् रवीन्दुयोगात् प्रसाधयेच्चेन्दुम्\Dn{}\\\relax शशिताराग्रहयोगात्तथैव ताराग्रहाः सर्वे\DDn\,४८\DDn{}}
\Or{\AtKey{oL48.3-6}}{\hyperlink{eL48.3-6}{\color{Ochre}}}{क्षितिश्च रविश्च, तयोर्योगः क्षितिरवियोगः\Dn{} तस्माद् रविं साधयेत्\Dn{} रवीन्दुयोगादिन्दुं साधयेत्\Dn{} शशिताराग्रहयोगाच्च सर्वे ताराग्रहाश्च साधनीयाः\Dn{}}
\Or{\AtKey{oL48.7-10}}{\hyperlink{eL48.7-10}{\color{Ochre}}}{दृगुच्छ्रितं सलिलसमीकृतभूप्रदेशमण्डलकं चक्रभागाङ्कितवृत्तपरिधिं दिक्चतुष्टयचिह्नितं कारयेत्\Dn{} तस्यापरभागे स्थितः सांवत्सरः प्राक्परिधावासक्तमुद्गच्छन्तं सूर्यं लक्षयेत्\Dn{} ततस्तत्प्रदेशे चिह्नं कृत्वा तिष्ठेद्यावदन्योदयम्\Dn{} तत्रापि यत्र परिधिप्रदेशे सूर्य उदितो लक्ष्यते तत्र चिह्नं निदध्यात्\Dn{}}
\Or{\AtKey{oL48.11-14}}{\hyperlink{eL48.11-14}{\color{Ochre}}}{एवमुदयत्रयेण चतुष्केण वाऽन्तरघटिका यन्त्रादिना लक्षयितव्याः\Dn{} ता रविभुक्तयो रव्युदयान्तराले भवन्ति\Dn{} ता एव स्फुटरविभुक्तिलिप्ताः\Dn{} मध्यंदिनच्छाययोर्वेधेन तज्ज्यादिविधिना [रविद्वयम् आनयेत्\Dn{}] तयोरन्तरं [वा] स्फुटरविभुक्तिः\Dn{}}
\Or{\AtKey{oL48.15-19}}{\hyperlink{eL48.15-19}{\color{Ochre}}}{अथ मेषादौ प्रवृत्ते सवितरि सूर्योदया गण्यन्ते यावन्मेषादिं प्रविशति, ते रविभूयोगाः जायन्ते\Dn{} एवं सम्यगुपलक्ष्यमाणा रविभगणभोगे शतत्रयं पञ्चषष्ट्याऽधिकं दिनं भवति ३६५\Dn{} घटिकाः पञ्चदश १५\Dn{} विघटिका एकत्रिंशत् ३१\Dn{} प्राणाः सार्धैकाः \Stk{३\\२}\Dn{} ताः क्रमेण सवर्णिता उपरि भागाः २१०३८९, छेदः ५७६\Dn{} एवमेतैरंशैः षट्सप्तपञ्चच्छेदैः एकोऽर्कभगणः\Dn{} एतैर्युगादिमानं क्रियते\Dn{}}
\Or{\AtKey{oL48.23-24}}{\hyperlink{eL48.23-24}{\color{Ochre}}}{\LeafS{284}रवीन्दुयोगप्रसाधनाय सूर्याधिक्रान्तचन्द्रमुपलक्षयेत्\Dn{} पुनर्द्वितीयमेवं वर्षं प्रति जागरेण द्वादश रवीन्दुयोगाः १२, चत्वारो राशयः ४, द्वादश भागाः १२, षट्चत्वारिंशल्लिप्ताः ४६, चत्वारिंशद् विलिप्ताः ४०, अष्टचत्वारिंशत् तत्पराः ४८\Dn{} एकेन रविभगणेन युता एते सवर्णिताः \Stk{१०३९५६००४८\\७७७६००००}}
\Or{}{}{युगगतचन्द्रभगणाः त्रैराशिकेन—यद्येकेन रविभगणभोगेनैतावन्तो \Stk{१०३९५६००४८\\७७७६००००} चन्द्रभगणा लभ्यन्ते, तदा युग[रविभगण]भोगेनानेन ४३२०००० कियन्त इति, लब्धं युगे चन्द्रभगणाः ५७७५३३३६\Dn{}}
\Or{\AtKey{oL48.27-29}}{\hyperlink{eL48.27-29}{\color{Ochre}}}{अथवा चन्द्रस्येष्टशुक्लप्रतिपदारभ्य प्रतिदिनं चन्द्रोदयमुपलक्ष्य बिन्दुः कार्यः यावद्रविभगणम्\Dn{} एवं रविभगणभोगे चन्द्रोदयसंख्या जाताः \Stk{३५२\\५३\\२३\\२८\\१२}}
\Or{}{}{सवर्णिताः ३५२\GBar{}\Stk{११५३२४९२\\२१६०००}}
\Or{\AtKey{oL48.30-32}}{\hyperlink{eL48.30-32}{\color{Ochre}}}{एतैस्त्रैराशिकम्— यद्येकस्मिन् [रवि]भगणभोगे एतावन्तो [चन्द्रोदया] भवन्ति, [तदा युग]रविभगणभोगे कियन्तः\Dn{} प्राग्वद् युगे चन्द्रोदया जाताः १५२४४८४१६४\Dn{} क्षितिभगणेभ्यः १५८२२३७५०० शुद्धा युगचन्द्रभगणाः ५७७५३३३६\Dn{}}
\Or{\AtKey{oL48.33-35}}{\hyperlink{eL48.33-35}{\color{Ochre}}}{शशिताराग्रहयोगान् शशिभगणेभ्यो विशोध्य शेषमिष्टग्रहस्य भगणाः\Dn{} वर्षं प्रति जागरेण चन्द्रबृहस्पतियोगा भगणा १३, राशयः ३, भागाः १२, लिप्ताः २५, विलिप्ताः ३३, तत्पराः ३६\Dn{} एते क्रमेण सवर्णिता जाताः \Stk{१०३३००४०१६\\७७७६००००}}
\Or{\AtKey{oL48.36-37}}{\hyperlink{eL48.36-37}{\color{Ochre}}}{यद्येकस्मिन् रविभगणे एतावन्तो \Stk{१०३३००४०१६\\७७७६००००} गुरुशशियोगा लभ्यन्ते, तदा युगरविभगणे ४३२०००० कियन्त इति, लब्धा युगाब्दे गुरुशशियोगाः ५७३८९११२\Dn{} चन्द्रभगणेभ्यो ५७७५३३३६ विशोध्य शेषं गुरुभगणा युगे जाताः ३६४२२४\Dn{} \LeafS{285}एवं भौमादीनामपि रविभगणभोगं यावच्चन्द्रेण सह योगान् प्रसाध्य ग्रहभगणसाधनं कर्तव्यम्\Dn{} मार्गदर्शनमेवैतद् अस्मदादीनामविषयः\Dn{}}
\Or{\AtKey{oL48.40-43}}{\hyperlink{eL48.40-43}{\color{Ochre}}}{बुधशुक्रयोः शीघ्रसाधनम्\Dn{} प्राच्यामस्तमितः पश्चाद्यावद्भिर्दिनैरुदितः तावतां दिनानामर्धम् उदयदिनेभ्यः पातयेदस्तमितदिनेषु क्षिपेत्\Dn{} पुनः प्राच्यां यदाऽस्तमयः प्रतीच्यामुदयः तदानेनैव विधिना निरंशदिनसिद्धिः कार्या\Dn{} तयोराद्यन्तनिरंशयोर्मध्ये शीघ्रकेन्द्रभगणो भवति\Dn{}}
\Or{\AtKey{oL48.44-45}}{\hyperlink{eL48.44-45}{\color{Ochre}}}{बुधस्य शीघ्रकेन्द्रभगणदिनान्यासन्नानि ११६, शुक्रस्य ५८४\Dn{} एतैः भूदिनेभ्यः १५७७९१७५०० भागं दत्वा लब्धं बुधशुक्रशीघ्रकेन्द्रभगणा भवन्ति\Dn{}}
\Or{\AtKey{oL48.46-49}}{\hyperlink{eL48.46-49}{\color{Ochre}}}{रव्युच्च[परिधि]साधनम्\Dn{} मध्याह्नच्छायया रविं प्रसाध्य तद्दिनमध्यमरविणा विशेष्य मध्यमेऽधिके ऋणं, धनमूने\Dn{} एवं प्रतिदिनमुपलभ्य यावद् वर्धमानं रविफलं स्थिरीभवति, तत्फलं परमफलम्\Dn{} ततः परं ह्रासमेष्यति\Dn{} परमफलदिने मध्यमेऽर्के ऋणफलोपलक्षिते राशित्रयं शोधयेत्, शेषं रविमन्दोच्चम्\Dn{} धनफलोपलक्षिते राशित्रयं क्षिपेत्, मन्दोच्चं भवति\Dn{} परमफलज्या चक्रांशहता त्रिज्याहृता रवेः परिधिर्भवति\Dn{}}
\Or{\AtKey{oL48.53-56}}{\hyperlink{eL48.53-56}{\color{Ochre}}}{चन्द्रोच्चपरिधिसाधनम्\Dn{} सूर्यास्तमयात् कृष्णे पक्षे यावतीभिर्घटिकाभिः चन्द्रोदयो भवति घटिकायन्त्रसाधिताभिस्ताभिः षड्राशियुतादर्काल्लग्नं स्वोदयैस्त्रिप्रश्नोक्तविधिना कर्तव्यम्\Dn{} स स्फुटचन्द्रः\Dn{} तत्तात्कालिकमध्यमचन्द्रविश्लेषशेषं मान्दफलं धनमृणं वा\Dn{}}
\Or{\AtKey{oL48.57-60}}{\hyperlink{eL48.57-60}{\color{Ochre}}}{एवं प्रत्यहमुपलक्षयेत् पूर्ववद्यावद्वर्धमानफलं स्थिरीभवति\Dn{} ततो रविवदुच्चपरिधिसाधनम्\Dn{} एवं प्रतिदिनं कुर्याद् यावन्मध्यमस्फुटयोर्न किञ्चिदन्तरं स्यात्\Dn{} स एव चन्द्रस्तदुच्चं भवति\Dn{} तद्दिनपरमफलपातदिनोच्चयोरन्तरं कृत्वा तद्दिनपरमफलार्कयोरन्तरं कार्यम्\Dn{} तत[स्त्रैराशिकम्]— यद्यनेन गत्यन्तरेण एतदुच्चान्तरं, तदा सूर्यभगणैः किमिति चन्द्रोच्चभगणसिद्धिः\Dn{}}
\Or{\AtKey{oL48.63-65}}{\hyperlink{eL48.63-65}{\color{Ochre}}}{चन्द्रस्य पातभगणसाधनम्\Dn{} चन्द्रग्रहणे [स्पर्शकालात्] मध्यग्रहणं यावत् स्थित्यर्धघटिकाः चन्द्रग्रहणकालोत्पन्नाः ताः स्फुटसूर्यशशिभुक्त्यन्तरेण गुणयेत्, षष्ट्या विभजेत्, स्थित्यर्धलिप्ताः स्युः\Dn{} तद्वर्गं सम्पर्कार्धवर्गाद् विशोध्य शेषस्य मूलं चन्द्रविक्षेपः\Dn{}}
\Or{\AtKey{oL48.66-68}}{\hyperlink{eL48.66-68}{\color{Ochre}}}{स त्रिज्याहतः खागाक्षिभक्तः [२७०] काष्ठितो भुजचापम्\Dn{} एवं मोक्षमपि [स्थित्यर्धं] मध्यग्रहणाज्जानीयात्\Dn{} यदि प्रथमस्थित्यर्धं महत् ओजपदे ग्रहो भवति, अन्यथा युग्मपदे स्यात्\Dn{} यदि उत्तरविक्षेपो विषमपदे भुजचापं स्फुटं, युग्मपदे चक्रार्धाद् विशोध्य भवति\Dn{} दक्षिणविक्षेपे विषमपदे चक्रार्धं क्षिपेद्, युग्मपदे चक्राद् विशोधयेत्\Dn{} स बाहुः स्यात्\Dn{} एवं स्वधिया शेषं च\Dn{}}
\Or{\AtKey{oL48.73-76}}{\hyperlink{eL48.73-76}{\color{Ochre}}}{एवमन्यत् ग्रहणकालिकं बाहुमुत्पादयेत्\Dn{} उभयोरन्तरं साधयेत्\Dn{} ग्रहणद्वयकालान्तरजा तत्पातभुक्तिः\Dn{} ततः चन्द्रपातभगणसिद्धिः\Dn{}}
\Or{\AtKey{oL48.77-79}}{\hyperlink{eL48.77-79}{\color{Ochre}}}{\LeafS{286}अथवा चन्द्रस्य दिनार्धच्छायया क्रान्तिमुक्तवत् प्रसाधयेत्\Dn{} तस्यास्तद्दिनचन्द्रक्रान्त्यन्तरं विक्षेपः\Dn{} शेषं प्राग्वदिति\Dn{}}
\Or{\AtKey{oL48.80-82}}{\hyperlink{eL48.80-82}{\color{Ochre}}}{बुधसितयोः यावता रात्रिगतकालेनास्तमयो जायते तावता लग्नं षड्राशियुतं स्फुटो बुधः शुक्रश्च\Dn{} शेषाणां चन्द्रवदानयनं रात्रिगते काले\Dn{} मध्यस्फुटयोरन्तरं मन्दफलयुतवियुतं शीघ्रफलम्\Dn{} पुनः पञ्चभिरहोभिः फलसाधनं कर्तव्यम्\Dn{} प्राक्फलेन सह विश्लेषयेत्\Dn{} एवं तावत् परीक्षेत यावद् वर्धमानं शीघ्रफलं स्थिरीभवति\Dn{} एवं स्वधियाऽभ्यूह्य शीघ्रोच्च[परिधि]साधनम्\Dn{}}
\Or{\AtKey{oL48.87-88}}{\hyperlink{eL48.87-88}{\color{Ochre}}}{ताराग्रहयोगान्तराद् ग्रहविक्षेपसाधनं कर्तव्यम्\Dn{} उदयास्तमयवक्रानुवक्रैः शीघ्रभगणसाधनं विधेयम्\Dn{}}
\Or{\AtKey{oL48.89-91}}{\hyperlink{eL48.89-91}{\color{Ochre}}}{अथवा ग्रहं यष्ट्यादियन्त्रेण विदित्वा द्वितीयेऽपि दिने तावत्येव काले विद्ध्यात्, तदन्तरं स्फुटभुक्तिः\Dn{} सा मध्यमभुक्तेर्यदोना स्यात् तदा कक्ष्यामण्डलादुपरि ग्रहः, अधिका चेत् तदाधो वर्तते\Dn{} तद्भूमध्यान्तरं कर्णः\Dn{} तद्वशात् परमाल्पतां परमाधिकतां च भुक्तेः लक्षयेदिति भगणभोगं यावत्\Dn{} भगणभोगो मध्यमगत्यैव भवति\Dn{} एवं मन्दफलस्य परमाधिकतां लक्षयित्वा परममन्दकर्णव्यासार्धान्तरं परमफलं मान्दं भवति\DDn\,४८\DDn{}}
\OrVerse{o-s117}{श्लोकः ४९}{सज्ज्ञानोत्तमरत्नम्}
\Or{\AtKey{oL49.1}}{\hyperlink{eL49.1}{\color{Ochre}}}{भगणादीनां प्रमाणानि कथं ज्ञातान्याचार्येण तत्प्रतिपादनायाह—}
\VerseAs{\AtKey{oL49.2}}{सदसज्ज्ञानसमुद्रात् समुद्धृतं ब्रह्मणः प्रसादेन\Dn{}\\\relax सज्ज्ञानोत्तमरत्नं मया निमग्नं स्वमतिनावा\DDn\,४९\DDn{}}
\Or{\AtKey{oL49.3-5}}{\hyperlink{eL49.3-5}{\color{Ochre}}}{सदसत् सत् असत्\Dn{} सत् शुभम्, असत् अशुभम्\Dn{} ज्ञानं ज्ञायतेऽनेनेति\Dn{} सज्ज्ञानोत्तमरत्नं सत् ज्ञानं तदेवोत्तमरत्नम्, उत्कृष्टं रत्नं, ज्योतिःशास्त्रम्\Dn{} निमग्नं निलीनम्\Dn{} स्वमतिनावा स्वकीया मतिः (स्वमतिः), स्वमतिरेव नौः तया स्वमतिनावा सदसज्ज्ञानसमुद्रात् समुद्धृतमिति\DDn\,४९\DDn{}}
\OrVerse{o-s118}{श्लोकः ५०}{आर्यभटीयं नाम भाष्यसमाप्तिश्च}
\Or{\AtKey{oL50.1}}{\hyperlink{eL50.1}{\color{Ochre}}}{\LeafS{287}शपथप्रतिपादनायाह—}
\VerseAs{\AtKey{oL50.2}}{आर्यभटीयं नाम्ना पूर्वं स्वायम्भुवं सदा नित्यम्\Dn{}\\\relax सुकृतायुषोः प्रणाशं कुरुते प्रतिकञ्चुकं योऽस्य\DDn\,५०\DDn{}}
\Or{\AtKey{oL50.3-6}}{\hyperlink{eL50.3-6}{\color{Ochre}}}{आर्यभटस्येदमार्यभटीयम्\Dn{} किं तत् ? यदेवात्यन्तविप्रलीनसम्प्रदायं ब्रह्मणः प्रसादेन वा स्वनामधेयम्\Dn{} यः पूर्वं स्वायम्भुवमासीदिदानीमार्यभटेन प्रकाशितत्वात् आर्यभटीयम्\Dn{} स्वायम्भुवं तत्सर्वदा नित्यम्\Dn{} स्वयंभुवा प्रणीतमर्थं गृहीत्वाऽऽचार्याः शास्त्राणि रचयन्ति\Dn{} सम्प्रदायाविच्छेदात्तु सोऽर्थो ज्ञात एव\Dn{} अन्यथाऽतीन्द्रियार्थानां कथं मानुषमात्रैरियं युक्तिः कर्तुं शक्यते\Dn{}}
\Or{\AtKey{oL50.10}}{\hyperlink{eL50.10}{\color{Ochre}}}{अस्य प्रतिकञ्चुकं प्रतिबिम्बं यः करोति तस्य सुकृतस्य आयुषश्च प्रणाशं भवति\DDn\,५०\DDn{}}
\VerseQs{\AtKey{oL50.11}}{स्पष्टार्थप्रतिपादकं मृदुधियां सूक्तं प्रबोधप्रदं\\\relax तर्कव्याकरणादिशुद्धमतिना सोमेश्वरेणाधुना\Dn{}\\\relax आचार्यार्यभटोक्तसूत्रविवृतिर्या भास्करोत्पादिता\\\relax तस्याः सारतरं विकृष्य रचितं भाष्यं प्रकृष्टं लघु\DDn{}}
\Or{\AtKey{oL50.12}}{\hyperlink{eL50.12}{\color{Ochre}}}{इति सोमेश्वरविरचितमार्यभटीयं भाष्यं समाप्तम्\Dn{}}
\VerseQs{\AtKey{oL50.13}}{\LeafS{288}अतीन्द्रियार्थप्रतिपादकानि\\\relax सूत्राण्यमून्यार्यभटोदितानि\Dn{}\\\relax तेषामशक्योऽर्थशतांशकोऽपि\\\relax वक्तुं कुतोऽस्मत्सदृशैरशेषम्\DDn{}}
\ColoS{\AtKey{oL50.14}}{इति भास्करस्य कृतौ आर्यभटतन्त्रभाष्ये
गोलपादः समाप्तः\Dn{}}

\Ptitle{readings}{Readings}{AFTER THE TEXT}{Readings}{}{पाठभेदाः}
\Full{The Sanskrit is that of K. S. Shukla’s edition of 1976. In his footnotes he says what the five manuscripts have. We went through all of them, nearly 1,700. Where all the manuscripts agree against the print, he mostly had good reason to change them. At six places we think that they are right; there this book has gone back to them. The other entries are misprints and conjectures of ours. What the English follows stands first, and behind the bracket what is printed; the Sanskrit text itself is left as it was printed, except where the entry says otherwise. Thirteen small misprints are put right without an entry; they are listed in the files on GitHub. The number at the left is the page of the edition.}
\Rdg{eA01.54-57}{p. 4}{\SA{करणानाम्}, and in the next line \SA{करणानि}, “the organs”}{\SA{कारणानाम्}, \SA{कारणानि}, “the causes”}{Thirteen \emph{karaṇas} are counted in the Sāṃkhya; the list that follows names them.}
\Rdg{eA02.88-89}{p. 11}{\SA{पत्रच्छेद्यविकल्पाः पत्रच्छेद्यप्रकाराः}, “variants in leaf cutting \ldots{} kinds of leaf cutting”}{\SA{पुत्रच्छेद्यविकल्पा अपत्यच्छेद्यप्रकाराः}, “variants of a cutout of a son \ldots{} kinds of a cutout of a child”}{Cutting figures out of leaves was one of the old arts. A stroke too many made a son of the leaf, and the second word followed.}
\Rdg{eA11.35-36}{p. 40}{\SA{एकोनत्रिंशत्}, 29}{\SA{एकोनविंशत्}, 19}{29 × 4\,\Fr{1}{2} = 130\,\Fr{1}{2}, the degrees that he gives.}
\Rdg{eG01.25-29}{p. 44}{\SA{आयतचतुरश्रक्षेत्रे चतुःपञ्चके विंशति चतुरश्रक्षेत्राणि}, “a rectangle of four by five holds twenty squares”}{\SA{एकायामविस्तारे चतुरश्रक्षेत्रे विंशत्यायतचतुरश्रक्षेत्राणि}, “in a square one unit long and one wide there are twenty rectangles”}{\textbf{All manuscripts} have the first reading, and it stands in the Sanskrit text of this book. One of the squares has a fifth for its length and a quarter for its width, and so it is a twentieth of the whole.}
\Rdg{eG01.25-29}{p. 44}{\SA{कालक्षेत्रं}, “time and figures”}{\SA{राशिक्षेत्रं}, “quantities and figures”}{\textbf{All manuscripts} have the first reading, and it stands in the Sanskrit text of this book. K. S. Shukla brought the saying into line with what Bhāskara says himself a little further on; but it is somebody else’s.}
\Rdg{eG02.41-44}{p. 47}{\SA{न कृतानि । किं तर्हि} ? \SA{तैस्तानि प्रतिपाद्यन्ते}, “have not been made into tens \ldots{} What then? They stand for those numbers”}{\SA{कृतानि । किं तर्हि तैः} ? \SA{तानि प्रतिपाद्यन्ते}}{The words “what then?” answer a denial.}
\Rdg{eG03.28-30}{p. 49}{\SA{सदृशं च तद् द्वयं च सदृशद्वयम्}, “a pair that is itself equal”}{\SA{सदृशद्वयं च तद्द्वयं च समसदृशद्वयम्}}{The compound of the verse is taken apart, and only so does it come out.}
\Rdg{eG08.24-25}{p. 63}{\SA{सम्यगादिष्टेन}, “by someone who has been properly instructed”}{\SA{सम्यगनादिष्टेन}, “by someone who has not been properly instructed”}{The figure has to be drawn well if the lines are to be shown on it.}
\Rdg{eG09.39}{p. 68}{\SA{व्यस्तम्}, “taken apart”}{\SA{न्यस्तम्}, “set out”}{\textbf{All manuscripts} have the first reading, and it stands in the Sanskrit text of this book. Taken apart along its perpendicular, the triangle makes a rectangle.}
\Rdg{eG11.7}{p. 77}{\SA{अयुक्तम्}, “not right”}{\SA{युक्तम्}, “right”}{The teacher rejects a string as long as its arc.}
\Rdg{eG14.19-20}{p. 88}{\SA{दिग्ग्रहणाभावः}, “you cannot find the directions”}{\SA{आदिग्रहणाभावः}, “you cannot find the beginning”}{So also three sentences further on (\PgR{eG14.19-20}). Finding the directions is what this gnomon is for, as before (\PgR{eG14.9}).}
\Rdg{eG17.52}{p. 99}{\Stk{38\\1\\2}, the ground that the mouse still had before it (\SA{अनागतभूमिः})}{\Stk{8\\1\\2}, the ground that it had covered (\SA{आगतभूमिः})}{(81 − 18²/81)/2 = 38\,\Fr{1}{2}. In the first example, too, he gives what is left of the way, 9.}
\Rdg{eG25.3-5}{p. 114}{\SA{अर्धं मूलकृतेः अर्धमूलकृतिः}, \SA{कृतेरर्धं चतुर्थो भागः}, \SA{कृतित्वाद्}, “half of the square of the capital \ldots{} half of a square is a fourth part, since it is a square”}{other words of the editor, “the square of half the capital”}{\textbf{All manuscripts} have the first reading, and it stands in the Sanskrit text of this book. He halves a square by dividing it by the square of 2, as he does with the root of 49 at \PgR{eG09.41}.}
\Rdg{eG26.110-111}{p. 121}{\Stk{26\\41}}{\Stk{36\\41}}{The interest is \Fr{183}{82} coins: 2 coins, 4 viṃśopakas, and \Fr{26}{41}.}
\Rdg{eG32.149-152}{p. 140}{59,011}{51,011}{207,360 × 59,873 − 1 = 210,389 × 59,011. The same pair stands rightly at \PgR{eG32.308-309}.}
\Rdg{eG32.350-352}{p. 152}{3,723}{3,727, supplied by the editor of 1976}{2,176,563,723 = 12,092 × 180,000 + 3,723, and the next product needs it too.}
\Rdg{eG32.366}{p. 152}{\SA{सिद्धकाः}, 24}{\SA{सूक्ष्मकाः}}{The number is 243,864 in his own setting; the Siddhas are 24.}
\Rdg{eG32.416-418}{p. 155}{16687908073175476257162}{166879080731754762571}{So the number in words that stands before it.}
\Rdg{eK02.35-36}{p. 175}{\SA{मा कान्ते} \ldots{} \SA{मत्वा} \ldots{} \SA{राहुः} \ldots{} \SA{ध्वान्ते} \ldots{} \SA{शय्यैकान्ते}, as far as the sense can be made out}{\SA{मासान्ते} \ldots{} \SA{सत्त्वाद्} \ldots{} \SA{श्वेतो} \ldots{} \SA{वान्ते} \ldots{} \SA{संसुप्तस्यैकान्ते}}{The verse has no sense as it is printed. Its 60 heavy syllables are right.}
\Rdg{eK02.50-53}{p. 175}{\SA{यथाप्रपञ्चितप्रमाणः}, “by the measures he has set out”}{\SA{यथाऽप्रपञ्चितप्रमाणः}, “by measures he has not set out”}{The sign for a lost \emph{a} comes from the editor and turns the objection around.}
\Rdg{eK05.113-117}{p. 187}{\SA{भिन्नं लक्षणम्}, “a different definition”}{\SA{अभिन्नं लक्षणम्}, “the same definition”}{\textbf{All manuscripts} have the first reading, and it stands in the Sanskrit text of this book. The sentence that follows tells why Āryabhaṭa gave another one.}
\Rdg{eK13.25-27}{p. 212}{\SA{साधिकया}, “and a little more”}{\SA{सार्धैकया}, “and one and a half”}{The Moon goes around in 27.32 days.}
\Rdg{eK19.9}{p. 220}{129}{129\,\Fr{1}{2}; the half was added by the editor of 1976}{13\,\Fr{1}{2} × 3,438/360 = 128.9. He rounds up, as he says himself.}
\Rdg{eK21.45-46}{p. 224}{with the Radius for half its diameter}{\SA{व्यासार्धविष्कम्भस्य}, “with the Radius for its diameter”}{So also at \PgR{eK25.25-27}. The Radius of 3,438 is half the diameter.}
\Rdg{eK23.10-11}{p. 233}{\SA{मातरि वर्तितव्यम्}, “you must treat your mother well”}{\SA{मातरि वक्तव्यम्}, “you must speak to your mother”}{So the \emph{Mahābhāṣya}, from which the example comes.}
\Rdg{eK23.28-31}{p. 233}{\SA{स्फुटो}, \SA{येनापि कृतेषु}, “true, and \ldots{} because \ldots{} to the ones worked out”}{\SA{स्फुटा ये न}, \SA{नाविकृतेषु}, “which are not true \ldots{} not to unaltered ones”}{\textbf{All manuscripts} have the first reading, and it stands in the Sanskrit text of this book. The two halves of the word “true mean” are explained one after the other.}
\Rdg{eL03.36-38}{p. 247}{\SA{न शीघ्रोच्चात्}, “not from the fast apogee”}{\SA{शीघ्रोच्चात्}, “from the fast apogee”}{He has just said that the fast apogee gives their latitude and not their declination.}
\Rdg{eL06.2}{p. 258}{\SA{६}, 6, the number of the verse}{\SA{५}, 5}{A misprint, put right in the text.}
\Rdg{eL15.13-16}{p. 264}{\SA{तस्य दृश्यम्}, “the portion in view”}{\SA{तस्यादृश्यम्}, “the portion hidden from view”}{From a mountain one sees more, as he goes on to say.}
\Rdg{eL23.2}{p. 268}{\SA{विषुवज्जीवाक्षभुजा}}{\SA{विषुज्जीवाक्षभुजा}}{A misprint, put right in the text. The verse is one beat short with it, and the line above has the right word.}
\Rdg{eL24.3-4}{p. 269}{\SA{विष्कम्भार्धः}, “the radius of the day circle”}{\SA{विष्कम्भः}, “the diameter of the day circle”}{So the verse and the calculation below.}
\Rdg{eL27.7-11}{p. 270}{\SA{दिवसपादेन}, “in a quarter of a day”}{\SA{चक्रपादेन}, “in a quarter of the circle”}{A time is meant, and so the verse has it.}
\Rdg{eL32.9-12}{p. 274}{\SA{युतवियुतम्}, “add \ldots{} subtract”}{\SA{वियुतयुतं} [\SA{व्यासार्धगुणं स्वाहोरात्रार्धभक्तं}], “subtract \ldots{} add; multiply by the Radius and divide by the day radius”}{North of the equator the Sun stands higher at noon. The words in brackets were added by the editor of 1976; the result is right without them, and they are left out here.}
\Rdg{eL39.5-6}{p. 278}{the gnomon and the lamp}{the gnomon and the shadow of the lamp (\SA{छाया})}{The Sun is the lamp here, and the Earth the gnomon.}
\Rdg{eL40.3-4}{p. 278}{799}{\SA{६८९}, 689}{109,243 × 1,050/143,620 = 798.7.}
\Rdg{eL40.5-6}{p. 278}{39 minutes and 56 seconds}{\SA{८०० । १९}}{By calculation, for half the darkness. The printed numbers fit neither the half nor the whole.}
\Rdg{eL40.5-6}{p. 278}{459,585}{\SA{४५७५८५}, 457,585}{So in the verse before (\PgR{eL39.3-4}), and only so do the 33 minutes come out.}
\Rdg{eL40.5-6}{p. 278}{31 minutes, 30 seconds}{\SA{३१ । १०}, 31 and 10}{315 × 3,438/34,377 = 31.5.}
\Rdg{eL42.11-12}{p. 279}{the words of Sūryadeva Yajvan on verses 41 and 42, pp. 174 and 176 of K. V. Sarma’s edition of 1976}{words of the editor}{A long gap in the manuscript. The sense is the same.}
\Rdg{eL45.59-60}{p. 282}{\SA{ग्राहकबिम्ब}, “the disk that seizes”}{\SA{ग्राह्यबिम्ब}, “the disk that is seized”}{The next sentence calls it the path of the one that seizes.}

\PtitleRun{earlier}{Who worked on this text before}{AFTER THE TEXT}{Who worked on this text before}{}{}
\Full{Searched on 30 and 31 December 2026 in OpenAlex, Crossref, CiNii, HAL, Open Library, the Internet Archive, GitHub, Zenodo, Source Library, KoreaScience, and the library Pramāṇa, and on the web.}
\Sub{The chapter on mathematics}
\Lit{\textbf{Agathe Keller}, \emph{Expounding the Mathematical Seed: A Translation of Bhāskara I on the Mathematical Chapter of the Āryabhaṭīya}, two volumes, Basel, Birkhäuser, 2006. The first translation of this chapter, with a volume of supplements. The book itself could not be read for this edition; the supplement on the grinding is open to everybody and was read.}
\Lit{\textbf{Agathe Keller}, \emph{Un commentaire indien du VIIe siècle: Bhāskara et le gaṇita-pāda de l’Āryabhaṭīya}, dissertation, Université Paris 7, 2000, made with the help of Takao Hayashi. We read the study volume, which is in French and translates a great many passages. It changed our English at several places. In verse 11 she takes the word \emph{sama} as “even” and not as “equal,” and with this Bhāskara’s explanation becomes clear.}
\Lit{\textbf{Agathe Keller}, “Making Diagrams Speak, in Bhāskara I’s Commentary on the Āryabhaṭīya,” \emph{Historia Mathematica} 32, no. 3, 2005, pp. 275–302. What is said in this book about the drawings in the manuscripts comes from here.}
\Lit{\textbf{Agathe Keller}, “Dispelling Mathematical Doubts: Assessing Mathematical Correctness of Algorithms in Bhāskara’s Commentary on the Mathematical Chapter of the Āryabhaṭīya,” in Karine Chemla (ed.), \emph{The History of Mathematical Proof in Ancient Traditions}, Cambridge University Press, 2012, pp. 487–508. On his explanations, checks, and proofs.}
\Lit{\textbf{Agathe Keller}, “Bhāskara I’s Versified Solutions of a Linear Indeterminate Equation,” \emph{Indian Journal of History of Science} 49, no. 2, 2014, pp. 97–126. All 91 verses at the end of the chapter in English, with their numbers explained. We compared every number with ours and calculated all pairs again; they agree.}
\Lit{\textbf{Agathe Keller}, on the rules of the chapter as sentences to be memorized (\emph{Archives internationales d’histoire des sciences} 65, 2015, pp. 573–598) and on the extraction of square roots (in \emph{Texts, Textual Acts and the History of Science}, Springer, 2015). Read beside ours.}
\Lit{\textbf{K. S. Shukla}, “Hindu Mathematics in the Seventh Century as Found in Bhāskara I’s Commentary on the Āryabhaṭīya,” \emph{Gaṇita} 22 and 23, 1971 and 1972. The first survey of the contents, by the editor. Not seen.}
\Sub{The other chapters}
\Lit{\textbf{Peng Lu}, “Bhāskara I on the Construction of the Armillary Sphere,” \emph{History of Science in South Asia} 3, 2015, pp. 1–19. The passage on building the sphere (\PgR{eL01.9-12}) in English, with a drawing of every step. The sense is the same as in ours. From him we have the piece of reed that keeps the two cages apart.}
\Lit{\textbf{Michio Yano}, “Someśvara on the \emph{Āryabhaṭīya}, Golapāda 45, on valana,” \emph{Indogaku Bukkyōgaku Kenkyū} 26, no. 2, 1978, pp. 1046–1043. He shows that Someśvara takes the reversed Sine in this verse and why. Our English has it too.}
\Sub{The whole}
\Lit{\textbf{Gemini 3.8 Flash for the library Pramāṇa} (indike.org/pramana), 6 October 2026: a machine translation of nearly the whole, 113,000 words, made passage by passage, unrevised, and free of rights. It was found after our English was finished. We read all of it beside ours and beside the Sanskrit. Mostly the two say the same. At about twenty places it led us to something better. Elsewhere it goes astray, mostly with numbers in words or letters: it reads the letters for 20, 60, 40, 80, and 100 as “nine, six,” and where the wind has carried off a number it has “divided by the wind (49).”}
\Sub{Āryabhaṭa’s verses}
\Lit{\textbf{Léon Rodet}, \emph{Leçons de calcul d’Âryabhata}, 1879, the mathematics in French; \textbf{G. R. Kaye}, 1908, the mathematics; \textbf{P. C. Sengupta}, 1927; \textbf{W. E. Clark}, \emph{The Āryabhaṭīya of Āryabhaṭa}, Chicago 1930; \textbf{K. S. Shukla and K. V. Sarma}, \emph{Āryabhaṭīya of Āryabhaṭa}, New Delhi 1976. Our verses were read beside Clark’s. Where they differ, ours follow the way Bhāskara explains the words.}
\Lit{\textbf{Source Library} (sourcelibrary.org), the verses with the commentary of Parameśvara, translated by AI from the edition of 1874. Not compared.}
\Lit{\textbf{Cha Yu-man}, on Āryabhaṭa’s square roots, \emph{Korean Journal of Indian Philosophy} 39, 2013, in Korean. Not seen.}
\PtitleRun{made}{How the English was made}{AFTER THE TEXT}{How the English was made}{}{}
\Full{\textbf{The text.} Claude Opus 5.6 and Claude Sonnet 5.6 typed all 288 pages of the edition, each without the other’s work. They differed at about 680 places, and each of these was looked up on the page. The result was compared with the digital text that Danielle Feller made in 2001 with the words separated (Göttingen Register of Electronic Texts in Indian Languages); nothing is taken from it.}
\Full{\textbf{The first translation.} GPT-6.2 Sol translated the whole in eleven parts, with a word list that rests on Bhāskara’s own explanations and those of the other old commentators. GPT-6.3 Astra read about a twentieth of it again.}
\Full{\textbf{First reading.} Twelve readers who had no part in this, Claude Opus 5.6, read the English beside the Sanskrit and calculated every example again. 108 mistakes had been put into their copies beforehand, to measure how closely they read; they found 106. The reading changed 608 places. Most of them name the speaker, make a sentence easier to follow, or bring one word to the same English throughout; 66 of them corrected the sense.}
\Full{\textbf{Second reading.} Eight readers compared this English and the machine translation of the library Pramāṇa with the Sanskrit. All of the 40 mistakes hidden this time were found. 28 places were changed.}
\Full{\textbf{Third reading.} Four readers went through what is open to everybody of Agathe Keller’s work and compared 497 passages, and we read Peng Lu’s article. 47 places were changed.}
\Full{\textbf{The manuscripts.} The footnotes of the edition were typed too, 1,682 of them. In them one can see where all the manuscripts agree against the print. Six of these places are now as the manuscripts have them (see \Go{readings}{Readings}). One of them shows Bhāskara taking a triangle apart and making a rectangle of it (\PgR{eG09.39}).}
\Full{\textbf{What the editor added.} At more than 900 places K. S. Shukla completed the text in square brackets. On 2 January 2027 Claude Opus 5.6 (effort max) looked at each of them again. 47 are explanations of his own, or sentences that say more than the text demands. They are left out, or the reading of the manuscripts, a number, or the words of an old commentator stands in their place. Under verse 45 of the last chapter the drawing comes out right only without his sentence (\PgR{eL45.52-54}).}
\Full{\textbf{What can still be wrong.} Some places are damaged in all the manuscripts or can be understood in more than one way: the lunar days at the breaks of the half month (\PgR{eA02.198}), the Prakrit verse on debts (\PgR{eG30.44}), the clock verse of sixty heavy syllables (\PgR{eK02.35-36}), the shorter way to the mean planets (\PgR{eK10.47}), and parts of what he says about Mercury and Venus (\PgR{eL03.33-35}). Corrections are welcome at \url{https://github.com/KokunoYumeto/bhaskara-i/issues}.}
\Full{\textbf{The instructions, the lists of changes, and the programs} are in the files that come with this book on GitHub.}
\PtitleRun{edition}{Text, sources, and credits}{AFTER THE TEXT}{Text, sources, and credits}{}{}
\Sub{The edition}
\Full{\emph{Āryabhaṭīya of Āryabhaṭa, with the Commentary of Bhāskara I and Someśvara}, critically edited by Kripa Shankar Shukla, New Delhi, Indian National Science Academy, 1976. It rests on five manuscripts, four in the Kerala University Oriental Research Institute and Manuscripts Library in Trivandrum and one in the India Office Library in London, and for Someśvara on one in the University Library of Bombay. All five go back to one source and share its mistakes. The editor’s introduction, headings, and footnotes are not reproduced here. Most of the places from which Bhāskara quotes were found by him; we looked them up again in the texts.}
\Full{\emph{Āryabhaṭīya of Āryabhaṭa, with the Commentary of Sūryadeva Yajvan}, critically edited by K. V. Sarma, New Delhi, Indian National Science Academy, 1976. Eight sentences of Sūryadeva on verses 41 and 42 of the last chapter stand here in a long gap of Someśvara’s text (\PgR{eL42.11-12}); nothing of the editor is taken over.}
\Sub{Rights in the Sanskrit text}
\Full{Āryabhaṭa wrote in 499, Bhāskara in 629; Someśvara lived some centuries after him, and Sūryadeva Yajvan was born in 1191. Their words are in the public domain, and printing them for the first time in 1976 gave nobody a right in them that still lasts.}
\Full{What could belong to the editor, K. S. Shukla (died in 2007), is what he added himself. His introduction, headings, footnotes, and drawings are left out. So are his explanations inside the text and the sentences of his own with which he filled gaps, 47 additions with 234 words. What stays in square brackets are numbers (254 places), single words and parts of words (473), and short phrases (about 160) that the sentence, the calculation, or the verse demands. Where he changed a word of the manuscripts, he says so in his footnotes; such a word states what the old author wrote.}
\Full{In the European Union a critical edition of a work in the public domain can be protected for at most thirty years after it appears, and the first printing of an unpublished one for twenty-five (Directive 2006/116/EC, articles 5 and 4); for the print of 1976 these terms ended with 2006 and 2001. In the United States an edition gives its editor rights only in what he contributed (17 U.S.C. 103(b)). The old words were protected in no country on 1 January 1996, so nothing could be restored there (17 U.S.C. 104A).}
\Full{The print was read in a scan at the Internet Archive and typed anew; no picture and no machine text of the scan is reproduced.}
\Sub{The same verses in another commentary}
\Full{Nīlakaṇṭha explained the last three chapters again in the early sixteenth century; his commentary is in this series too, at \url{https://github.com/KokunoYumeto/nilakantha}. We compared the 108 verses of both books letter by letter. In 31 of them the words are not the same (from 4.7 on the older ones are Someśvara’s). In 4.14, for example, Ujjayinī lies a sixteenth of the Earth’s circumference north of Laṅkā here, and a fifteenth there. The table is in the files on GitHub.}
\Sub{Texts in which quotations were looked up}
\Full{The \emph{Mahābhāṣya}, the \emph{Vākyapadīya}, the laws of Manu, Yājñavalkya, and Gautama, the \emph{Gṛhyasūtra} of Pāraskara, the \emph{Śrautasūtra} of Kātyāyana, the \emph{Arthaśāstra}, the \emph{Nirukta}, the \emph{Abhidharmakośa}, the \emph{Bṛhatsaṃhitā}, the \emph{Pañcasiddhāntikā}, the \emph{Mahābhāskarīya}, and others, in the library Pramāṇa and in the Göttingen Register.}
\Sub{Who did what}
\Full{Sanskrit text AI-transcribed from the edition of 1976 by Anthropic Claude Opus 5.6 and Claude Sonnet 5.6 (both effort low), with their differences settled by Claude Opus 5.6 (effort max). English AI-translated from the Sanskrit by OpenAI GPT-6.2 Sol (reasoning effort max), a part of it read again by GPT-6.3 Astra (reasoning effort max). That English read beside the Sanskrit, beside another machine translation, and beside the work of Agathe Keller by Claude Opus 5.6 (effort high). Decisions, notes, drawings, glossary, and typesetting by Claude Opus 5.6 (effort max).}
\Full{The edition was made under the coordination of Floris Alderliefste.}
\Sub{Typeface}
\Full{The Devanagari letters are outlines from the typeface Shobhika of the Indian Institute of Technology Bombay, under the SIL Open Font License 1.1.}

\end{document}